\documentclass[11pt,oneside,openany]{amsbook}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array,enumitem}
\usepackage{microtype}
\usepackage{mathrsfs,xcolor}
\definecolor{inklink}{RGB}{19,59,89}
\usepackage[colorlinks=true,linkcolor=inklink,citecolor=inklink,urlcolor=inklink,hypertexnames=false]{hyperref}
\usepackage{listings}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Irrzero}{\operatorname{Irr}_0}

\newcommand{\N}{\operatorname{N}}
\newcommand{\C}{\operatorname{C}}
\newcommand{\Z}{\operatorname{Z}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\Syl}{\operatorname{Syl}}
\newcommand{\bl}{\operatorname{bl}}
\newcommand{\wt}{\widetilde}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\GU}{\operatorname{GU}}
\newcommand{\SU}{\operatorname{SU}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\Spin}{\operatorname{Spin}}
\newcommand{\ad}{\operatorname{ad}}

\newcommand{\ind}{\operatorname{Ind}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Lin}{\operatorname{Lin}}

\newcommand{\Bl}{\operatorname{Bl}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Op}{\operatorname{O}}

\allowdisplaybreaks
\usepackage{xurl}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\GSp}{GSp}
\DeclareMathOperator{\Av}{Av}

\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\PSU}{PSU}
\newcommand{\Irrz}{\operatorname{Irr}_0}
\newcommand{\bfG}{\mathbf G}
\newcommand{\bfL}{\mathbf L}
\newcommand{\bfT}{\mathbf T}
\newcommand{\bfC}{\mathbf C}

\newcommand{\Gm}{\mathbb G_m}

\newcommand{\E}{\mathcal E}

\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\St}{\operatorname{St}}

\numberwithin{equation}{section}
\AddToHook{env/longtable/begin}{}
\title{The inductive Alperin--McKay condition for finite groups of Lie type at odd nondefining primes}
\date{}
\dedicatory{Research manuscript}
\hypersetup{pdftitle={The inductive Alperin--McKay condition for finite groups of Lie type at odd nondefining primes},pdfsubject={Modular representation theory of finite groups},bookmarksnumbered=true,bookmarksopen=false}
\begin{document}
\frontmatter
\begin{abstract}
We study how to choose one local subgroup for all blocks with a given
defect group in the inductive Alperin--McKay condition. We give the
fixed-defect constructions for linear, unitary, symplectic and odd
orthogonal groups at the nondefining prime three, and for ordinary and
triality groups of type $D$ at odd nondefining primes. In ordinary type
$D$ the local subgroup is the normalizer of a characteristic abelian
subgroup of the defect group; it need not be the defect normalizer.
For the exceptional $E$-series we give a conditional reduction to
character-stabilizer and toral block comparisons in specified rational
groups. Equal diagonal orbit lengths do not suffice for that reduction;
we give a counterexample and a test for the missing equivariance. For
the opposite-sign principal three-block of type $E_6$ a direct torus
calculation gives the correspondence without those hypotheses.
\end{abstract}
\maketitle
\tableofcontents
\mainmatter

\chapter{The fixed-defect problem}\label{mem:opening}
\section{Height zero and the choice of a local group}
Let $B$ be an $\ell$-block of a finite group $X$, let $D$ be a defect
group of $B$, and let $b$ be its Brauer correspondent in $\N_X(D)$.
The Alperin--McKay conjecture predicts that $B$ and $b$ contain the
same number of ordinary irreducible characters of height zero.  The
inductive condition asks for more.  On the universal cover $U$ of a
nonabelian simple group, the correspondence must respect automorphisms
and central characters, and it must continue to identify blocks after
passage to character stabilizers.  These requirements are what permit
Sp\"ath's reduction from arbitrary finite groups to simple groups
\cite[Theorem C and Definition~7.2]{Sp13}.

The choice of local group precedes the choice of character.  Fix a
noncentral radical $\ell$-subgroup $D$ of $U$.  One seeks a single
$\Aut(U)_D$-stable subgroup $M$ satisfying $\N_U(D)\le M<U$ and a
bijection
\begin{equation}\label{mem:fixed-map}
  \Omega_D:\Irr_0(U\mid D)\longrightarrow\Irr_0(M\mid D).
\end{equation}
Both sides are unions over blocks with defect group $D$.  In particular,
if two blocks of $U$ have the same defect group, a construction in a
different Levi subgroup for each block does not yet define
\eqref{mem:fixed-map}.  The constructions have to return to the same
subgroup $M$.  Even then the bijection is only the first step: the
extensions attached to $\chi$ and $\Omega_D(\chi)$ must satisfy the
block equation~\eqref{common:all-intermediate} at every intermediate
group.  This last quantifier distinguishes the block problem from the
ordinary McKay correspondence.

\section{The families}
Write $q=p^f$, and call $\ell$ nondefining if $\ell\ne p$.
We use the original inductive Alperin--McKay condition in the sense of
\cite[Definition~7.2]{Sp13}.  The formulation by extensions that we
use to verify it is recalled in Definition~\ref{common:iam-definition}.

\begin{theorem}[Main theorem]\label{mem:main}
Let $S$ be a nonabelian finite simple group of Lie type in characteristic
$p$. The following statements concern the original inductive
Alperin--McKay condition on its universal covering group.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{mem:main-a} For types $A_n,{}^2A_n,B_n,C_n$ the condition
  holds at $\ell=3\ne p$.
\item\label{mem:main-d} For $D_n,{}^2D_n$ $(n\ge4)$ and ${}^3D_4$
  it holds at odd $\ell\ne p$, with the preprint input for the cover
  of $\Omega_8^+(2)$ specified in Section~\ref{sec:known-boundaries}.
\item\label{mem:main-e} For $E_6,{}^2E_6,E_7,E_8$ at odd $\ell\ne p$,
  the condition follows if the paired-stabilizer and toral block
  hypotheses \ref{mem:input-diagonal} and \ref{mem:input-toral} hold
  in the indicated quasi-isolated blocks and proper Levi factors.
\end{enumerate}
\end{theorem}

The prime restriction in \ref{mem:main-a} differs from that in
\ref{mem:main-d} and \ref{mem:main-e}.  Also, rational triality
${}^3D_4(q)$ and the order-three diagram action on $D_4(q)$ enter
different arguments.  In the former the diagram is part of the defining
endomorphism; in the latter it acts on characters of a group already
formed by taking fixed points.

\paragraph{Relation with earlier work.}
For a block of cyclic defect at an odd prime the inductive condition is
the theorem of Koshitani and Sp\"ath
\cite[Theorems~1.1 and~6.6 in the preprint]{KS16}.  In type $A$, the
maximal-defect case is due to Cabanes and Sp\"ath
\cite[Theorems~1.1 and~6.1]{CS15}; the maximal-defect hypothesis is
essential to this use of their theorem.  For triality at $\ell\ge5$,
the block classification and the maximal-defect and cyclic-defect
results suffice (Lemma~\ref{lem:known-triality-boundary}).  Sp\"ath's
two papers on type $D$ provide character-extension and automorphism
results \cite{Sp23,Sp25}; an ordinary character extension alone gives
no equality of induced blocks.  There are also recent preprints with
overlapping conclusions: \cite[Theorem~1.1]{TangTrial} for $G_2$ and rational
triality and \cite[Theorem~1.1]{TangFurther} for the classical groups, $F_4$ and
type $D$ in even characteristic.  We distinguish the existence
statements in those works from the particular source maps, targets
and extension data used here. Section~\ref{sec:known-boundaries}
specifies the input from the latter preprint for $\Omega_8^+(2)$.

\section{Three constructions of the correspondence}
\paragraph{Classical groups at three.} Consider a full permutation
torus with three coordinates and an element $s=(123)$.  In additive
notation $(s-1)^2 e_1=e_1-2e_2+e_3$ is nonzero even modulo three.
If a normal abelian subgroup had an element acting as $s$, normality
would put $(s-1)e_1$ in that subgroup and commutativity would force
$(s-1)^2e_1=0$. This rules out the permutation in the full torus.
It is precisely the test that can fail on the sum-zero subspace in
characteristic three: there $(s-1)^2=1+s+s^2$ annihilates every
vector.  This accounts for the separate determinant-one calculation
in Lemma~\ref{c3:augmentation-base}.  The resulting character maps
are constructed first on the standard groups and then on the actual
universal covers (Theorem~\ref{c3:main}).

\paragraph{Ordinary orthogonal groups.} Here the geometry produces a
characteristic subgroup $Q_D$ of the defect group: on the natural
groups it is the unique maximal normal abelian subgroup of $D$.
Consequently $M=\N_G(Q_D)$ depends on $D$ and not on the block.
The difficult point is to obtain all the blockwise maps at this
particular $M$.  A correspondence at a smaller normalizer would not
give one there by inclusion.  The source modules are therefore
constructed with their rational central quotients and the power
relations of their field and diagram operators.  After return from a
proper Levi, Proposition~\ref{prop:ordinary-fixed-defect-map} gives
the single map and Proposition~\ref{prop:ordinary-original-lift}
gives its extensions.  Rational triality at three instead admits a
description at $\N_G(D)$ itself (Section~\ref{sec:chapter-18}).

\paragraph{Exceptional groups.} A toral parameter can identify several
ordinary characters of the same degree without determining their
blocks.  We first identify the local block at the torus and then keep
track of the cuspidal character as well as its stabilizer
(Proposition~\ref{prop:toral-local-block}).  For the nontoral
supports the corresponding extension is made on a representation of
the stabilizer of a functional (Section~\ref{sec:functional-extensions}).
The reduction to arbitrary blocks takes place in a specified rational
Levi.  The finite section argument there uses the type-$D$ conclusion
of this memoir, but needs a target equal to the defect normalizer.
This strengthening is an application of Navarro and Sp\"ath
\cite[Theorem~7.1]{NS14} after the subgroup sections have been
checked in Theorem~\ref{thm:fourteen-inventory}. What remains for the
general $E$-series is to identify the external stabilizers of the
prescribed constituent pairs and the corresponding regular inertia
blocks. Neither equality of orbit lengths nor an agreement of root
lattices determines that information. For the principal three-block
of $E_6^\tau(q)$ with $3\mid q+\tau$, Proposition~\ref{mem:opposite-principal}
avoids the regular-embedding argument altogether.

\section{Passing from blocks to a fixed defect group}
The following observation isolates the step common to the three proofs.
It concerns the assembly of correspondences, not the existence of the
character extensions in Definition~\ref{common:iam-definition}.

\begin{proposition}\label{mem:orbit}
Let $D$ be a defect group in $U$, put $A=\Aut(U)_D$, and suppose
$\N_U(D)\le M\le U$ is $A$-stable. For a block $B$ of $U$ with
defect $D$, denote by $b_B$ the block of $M$ with the same Brauer
correspondent in $\N_U(D)$. Choose one $B$ in each $A$-orbit. If for
each such $B$ there is an $A_B$-equivariant central-character-preserving
bijection $f_B:\Irr_0(B)\to\Irr_0(b_B)$, there is a unique
$A$-equivariant map~\eqref{mem:fixed-map} extending all the $f_B$.
It is bijective, preserves central characters and satisfies
$\bl(\Omega_D(\chi))^U=\bl(\chi)$. If extension witnesses for the
chosen pairs satisfy~\eqref{common:all-intermediate}, the transported
pairs admit such witnesses as well.
\end{proposition}
\begin{proof}
Since $\N_M(D)=\N_U(D)$, Brauer's first main theorem, applied to $U$
and to $M$, makes $B\mapsto b_B$ a bijection; it commutes with $A$
\cite[Chapter~4]{Nav98}.  For $a\in A$ and $\chi\in\Irr_0(B)$ set
$\Omega_D({}^a\chi)={}^a f_B(\chi)$, where
${}^a\chi(x)=\chi(a^{-1}x)$.  If ${}^{a'}\chi'={}^a\chi$ with
$\chi'$ in a representative block, uniqueness of that block gives
$\chi'\in\Irr_0(B)$ and $h=a'^{-1}a\in A_B$.  Thus
$f_B(\chi')={}^h f_B(\chi)$, and the two definitions agree.
Equivariance forces this formula and hence gives uniqueness.
The same formula with $f_B^{-1}$ defines the inverse. Central
characters on both sides are transported by the same $a$; transitivity
of Brauer correspondence gives the asserted block identity.

For the last assertion put $K=\ker(\chi)\cap\Z(U)$.  The automorphism
$a$ identifies $U/K$ with $U/aK$, carries $M/K$ and $DK/K$ to the
corresponding subgroups, and conjugates the two character stabilizers.
Transport the embeddings of the base and local groups in a witness
along these isomorphisms and pull the two extension representations
along the inverse identifications. For each intermediate group the
corresponding restriction has the transported character. Block
induction commutes with isomorphisms, so both sides of
\eqref{common:all-intermediate} are transported by the same map.
Only existence of witnesses is asserted: their uniqueness is neither
required nor implied.
\end{proof}

The propositions that supply $f_B$ occupy most of the memoir.  One can
read their applications first: Section~\ref{c3:assembly} assembles the
classical covers, Section~\ref{sec:final-assembly} passes from the
orthogonal source modules to the original condition, and
Section~\ref{sec:localized} shows where the exceptional hypotheses
enter the induction on rank.

\chapter{Finite character triples and block induction}\label{mem:finite}

\section{The inductive condition and finite character-triple arguments}
\label{common:finite}

Fix an odd prime $\ell$ and a splitting $\ell$-modular system
$(K,\mathcal O,k)$ for the groups under consideration. Thus
$\mathcal O$ is a complete discrete valuation ring, $K$ has characteristic
zero, and $k$ has characteristic $\ell$. A block is a primitive central
idempotent of $\mathcal O X$, or its corresponding idempotent of $kX$.
We identify a block with its set of ordinary irreducible characters.
If $b$ has a defect group $D$, the height $h(\chi)$ is defined by
\[
 v_\ell(\chi(1))=v_\ell(|X:D|)+h(\chi),\qquad \chi\in\Irr(b).
\]
Write $\Irrzero(b)$ for height-zero characters and
$\Irrzero(X\mid D)$ for their union over blocks having the specified
defect group $D$. When $D\leq X$ is fixed, $\N_X(D)$ means the full
normalizer. The notation $b'^X$ denotes block induction, when defined;
it does not denote induction of an ordinary character. For
$\nu\in\Irr(\Z(X))$, the notation $\Irr(X\mid\nu)$ records the
complete central character, including its $\ell$-part.

\subsection{The original inductive Alperin--McKay condition}
\label{common:original-iam}\label{cf:definition}

The universal covering group of a nonabelian simple group $S$ is its
largest perfect central extension $U$. A subgroup $D$ is radical if
$D=\Op_\ell(\N_U(D))$. We use the following sufficient extension criterion for
Sp\"ath's original condition \cite[Definition 7.2]{Sp13}. The implication,
including the normalized-trace clause, is proved in
\cite[Definition 2.1, Proposition 2.2 and Lemma 2.3]{CS15}.

\begin{definition}\label{common:iam-definition}
Let $D$ be a noncentral radical $\ell$-subgroup of $U$. The extension criterion for the original inductive condition at $D$ requires the following data.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item An $\Aut(U)_D$-stable subgroup $M$ with
$\N_U(D)\leq M<U$.
\item An $\Aut(U)_D$-equivariant bijection
\[
 \Omega_D:\Irrzero(U\mid D)\longrightarrow\Irrzero(M\mid D)
\]
such that $\Omega_D$ preserves every central character and
$\bl(\Omega_D(\chi))^U=\bl(\chi)$.
\item For each $\chi$ and $\psi=\Omega_D(\chi)$, put
$Z=\ker(\chi)\cap\Z(U)$, $X=U/Z$, $\overline M=M/Z$ and
$\overline D=DZ/Z$. There is a finite group $A$ and genuine extensions
$\widehat\chi\in\Irr(A)$ and
$\widehat\psi\in\Irr(\overline M\N_A(\overline D))$ such that
\[
 X\unlhd A,\quad \C_A(X)=\Z(A),\quad
 A/\Z(A)\simeq\Aut(U)_\chi,
\]
the extensions restrict to the characters of $X$ and $\overline M$ inflating to $\chi$ and $\psi$, respectively, have the same central character on $\Z(A)$, and, for
every $X\leq J\leq A$,
\begin{equation}\label{common:all-intermediate}
 \bl(\widehat\chi|_J)=
 \bl(\widehat\psi|_{\overline M\N_J(\overline D)})^J.
\end{equation}
\end{enumerate}
By \cite[Proposition~2.2]{CS15}, $S$ satisfies original iAM at $\ell$ if these requirements
hold for every relevant radical subgroup. Central-defect blocks use the
identity map and require no proper local subgroup.
\end{definition}

The allowance of $M$ larger than $\N_U(D)$ matters. A published
verification with such an $M$ is used below only in this original
sense. Whenever a later reduction needs the full normalizer, we supply
a full-normalizer construction or apply the finite reduction theorem
stated below with its complete simple-section hypothesis.

\subsection{Central and block comparisons of character triples}

A character triple $(Y,H,\chi)$ consists of $H\unlhd Y$ and a
$Y$-invariant $\chi\in\Irr(H)$. An associated projective representation
$\mathcal P$ restricts to an ordinary representation of $H$ affording
$\chi$, and satisfies
\[
 \mathcal P(hy)=\mathcal P(h)\mathcal P(y),\qquad
 \mathcal P(yh)=\mathcal P(y)\mathcal P(h)
 \quad(h\in H,y\in Y).
\]
Its factor set consequently comes from $Y/H$. Suppose
$Y=HY'$, $H\cap Y'=M$, and $\psi\in\Irr(M)$ is $Y'$-invariant.
A central comparison, denoted by $\geq_c$, is witnessed by associated
$\mathcal P,\mathcal P'$ with equal factor sets on $Y'$ and equal
scalar matrices on $\C_Y(H)$; in particular $\C_Y(H)\leq Y'$.
This fixes much more than an equality of numbers of characters.

For $H\leq J\leq Y$, set $J'=J\cap Y'$. An irreducible character
above $\chi$ is afforded by $\mathcal P|_J\otimes\mathcal Q$, where
$\mathcal Q$ is an irreducible projective representation of $J/H$
with inverse factor set. The corresponding character above $\psi$ is
afforded by $\mathcal P'|_{J'}\otimes\mathcal Q$, using
$J/H\simeq J'/M$. Denote this bijection by $\sigma_J$. A block
comparison, denoted here by $\sim_b$, adds a common defect group
$D\leq M$, the condition $\N_H(D)\leq M$, and
\begin{equation}\label{common:block-clause}
 \bl(\sigma_J(\vartheta))^J=\bl(\vartheta)
 \quad\text{for all }H\leq J\leq Y,
 \quad\vartheta\in\Irr(J\mid\chi).
\end{equation}
These are the associated-representation and block requirements of
\cite[Definition 3.6 and Remark 3.7]{NS14}. In particular the quantifier
in \eqref{common:block-clause} includes covering characters of positive
height. The intermediate maps are defined by one pair of projective
representations, rather than by unrelated choices in each $J$.

\begin{lemma}[A simultaneous covering family]
\label{common:all-regular}\label{cf:regular-family}
Let $H\unlhd T\unlhd X$, let $c$ be a block of $H$ with defect $D$,
and put $M=\N_H(D)$ and $c_D$ its Brauer correspondent. Suppose an
$\N_X(D)$-equivariant map $\Omega$ on $\Irrzero(H\mid D)$ restricts
to a bijection $\Irrzero(c)\to\Irrzero(c_D)$ and supplies
\begin{equation}\label{common:base-triple}
 (X_\chi,H,\chi)\sim_b
 (\N_X(D)_{\Omega(\chi)},M,\Omega(\chi)).
\end{equation}
There is a compatible family on all intermediate covering characters,
and in particular a bijection
\[
 \widetilde\Omega:\Irr(T\mid\Irrzero(c))
 \longrightarrow\Irr(\N_T(D)\mid\Irrzero(c_D)).
\]
It is equivariant under $\N_X(D)_c$, commutes with quotient linear
twists, and retains the induced-block comparisons and centralizer
scalars of \eqref{common:base-triple}.
\end{lemma}
\begin{proof}
Fix $\chi$, set $\psi=\Omega(\chi)$, $Y=X_\chi$ and
$Y'=\N_X(D)_\psi$. The comparison gives
\[
 Y=HY',\quad H\cap Y'=M,\quad Y/H\simeq Y'/M.
\]
Choose its witnessing pair $\mathcal P,\mathcal P'$. For every
$H\leq J\leq Y$ use the tensor construction preceding the lemma.
The same inverse-factor-set representation $\mathcal Q$ is used on
both sides, so restriction, induction, and tensoring by a linear
character of the quotient are compatible. Equation
\eqref{common:block-clause} is part of the hypothesis for each such
$\mathcal Q$, without a height restriction.

At $J=T_\chi$ the local group is $\N_T(D)_\psi$. Clifford induction
gives bijections from $\Irr(T_\chi\mid\chi)$ to the characters of
$T$ over its orbit, and from $\Irr(\N_T(D)_\psi\mid\psi)$ to the
corresponding local orbit. The two base orbits match: defect conjugacy
gives the block Frattini equality
$T_c=H\N_T(D)_c$, and equivariance of Brauer correspondence gives
$\N_T(D)_c=\N_T(D)_{c_D}$. Since inner $H$ fixes its characters,
$\Omega$ pairs exactly these orbits. Selecting orbit representatives
therefore gives the asserted bijection without repetitions.

Choose witnessing pairs on $\N_X(D)$-orbits and transport both
representations together. Within a stabilizer, the conjugation
operators of the associated representations induce the same changes
of the auxiliary projective representation on the common quotient.
Thus the tensor maps are stabilizer-equivariant. Equivalently this is
the explicit associated-representation construction of
\cite[Proposition 3.9(b)]{NS14}. It also proves that transport is
independent of the chosen representative. If $\mu\in\Irr(T/H)$ is
linear, both auxiliary representations are multiplied by
$\mu|_{T_\chi/H}$, whence
\[
 \widetilde\Omega(\widetilde\chi\mu)=
 \widetilde\Omega(\widetilde\chi)\mu|_{\N_T(D)}.
\]
For an arbitrary $H\leq J\leq T$, do the same at $J_\chi$ and
induce. The block induction comparison persists by the irreducible
induction property of the triple relation
\cite[Theorem 3.14]{NS14}. Scalar matrices on centralizers restrict
unchanged. Finally a genuine extension exists precisely when the
common factor set is a coboundary, so extension transfers on each of
the indicated inertia groups as well.
\end{proof}

\begin{theorem}[Butterfly transport {\cite[Theorems~2.16 and~4.6]{Sp18}}]
\label{common:butterfly}\label{cf:butterfly}
Let $(Y_1,H,\chi)\geq_b(Y'_1,M,\psi)$ be a block comparison,
and let $Y_2$ contain the same normal base $H$. Write
$\varepsilon_i:Y_i\to\Aut(H)$ for conjugation. If
$\varepsilon_1(Y_1)=\varepsilon_2(Y_2)$, set
\[
 Y'_2=\varepsilon_2^{-1}(\varepsilon_1(Y'_1)).
\]
Then $(Y_2,H,\chi)\geq_b(Y'_2,M,\psi)$. The associated comparison
supplies its full tensor family at the indicated target $M$.
\end{theorem}
The target is the inverse image written in the theorem. When it is identified
with a normalizer, both the conjugation image and the inclusion of the kernel
$\C_{Y_2}(H)$ must be checked. Taking associated representations gives the
intermediate families \cite[Lemma~3.11 and Proposition~3.9]{NS14}.

\begin{theorem}[Navarro--Sp\"ath {\cite[Theorem~7.1]{NS14}}]
\label{common:finite-reduction}
Let $H\unlhd X$ be finite groups. If every nonabelian simple subgroup
section of $H$ whose order is divisible by $\ell$ satisfies original
iAM at $\ell$, then, for each defect group $D$, there is an
$\N_X(D)$-equivariant bijection
\[
 \Pi_D:\Irrzero(H\mid D)\longrightarrow
 \Irrzero(\N_H(D)\mid D)
\]
with the block comparisons \eqref{common:base-triple}, for every
character. It restricts to individual Brauer correspondents and
preserves all central characters.
\end{theorem}
Here ``involved in $H$'' means isomorphic to $K/L$ with $L\unlhd K\le H$;
there is no restriction on the simple sections of $X/H$. Taking $J=H$
in the block comparison identifies the individual Brauer correspondents,
and the centralizer scalar clause applies to $\Z(H)$.

\begin{lemma}[Refining an intermediate target]
\label{common:target-refinement}
Let $H\unlhd X$, let $D$ be a defect group, and let
$\N_H(D)\leq M\leq H$ be $\N_X(D)$-stable. Suppose an
$\N_X(D)$-equivariant bijection to the relevant blocks of $M$
supplies block comparisons
\[
 (X_\chi,H,\chi)\sim_b
 ((M\N_X(D))_{\psi},M,\psi).
\]
If every nonabelian simple subgroup section of $M$ of order divisible
by $\ell$ satisfies original iAM, this bijection can be refined to
the actual $\N_H(D)$, preserving its complete character-triple family.
\end{lemma}
\begin{proof}
The appropriate normal base for the second map is $M$ in
$M\N_X(D)$: it is normal there by the stability assumption.
It need not be normal in $\N_X(D)$ or contained in that group.
Apply Theorem~\ref{common:finite-reduction} to this normal pair.
Since $\N_H(D)\leq M$, we have
\[
 \N_M(D)=\N_H(D),\qquad
 \N_{M\N_X(D)}(D)=\N_X(D).
\]
The second map is therefore $\N_X(D)$-equivariant and its triple
comparison has exactly the ambient of the first local triple.
Composition of the associated block comparisons gives the map to
$\N_H(D)$; transitivity of induced blocks gives its individual block
clause. Both bijections are equivariant, so their stabilizers match.
Their associated tensor maps compose on each character inertia, and
Lemma~\ref{common:all-regular} gives the whole covering family.
\end{proof}

\begin{theorem}[Ordinary central-triple input at three]
\label{common:ordinary-three}
If $H\unlhd X$ and $P\in\Syl_3(H)$, there is an
$\N_X(P)$-equivariant bijection
\[
 \Irr_{3'}(H)\longrightarrow\Irr_{3'}(\N_H(P))
\]
giving central comparisons of the full stabilizer triples. Its
associated pair supplies all intermediate maps and preserves the
centralizer characters.
\end{theorem}
\begin{proof}
Rossi's \cite[Corollary C]{Rossi23} proves Conjecture A at three for
an arbitrary finite normal ambient. We explain the full-normalizer
form of that statement. If its subgroup $M$ is larger than
$\N_H(P)$, it contains $P$ as a Sylow subgroup. It is invariant under
$\N_X(P)$, and $M\unlhd M\N_X(P)$. Apply the same theorem to this
normal pair. Its new subgroup contains
$\N_M(P)=\N_H(P)$ and is proper whenever $P$ is not normal in $M$.
Repeat; the order decreases until $P$ is normal. At that point the
base equals $\N_H(P)$, since every group in the sequence contains
this subgroup and its normalizer of $P$ equals it. Composition of the
central comparisons and their equivariant maps gives the desired
map. The tensor construction with the same quotient factor sets
proves compatibility of the composition. This is also the
equivalent normalizer formulation noted after Conjecture A in
\cite{Rossi23}.
\end{proof}

\subsection{Central quotients and finite extension witnesses}

\begin{lemma}\label{common:perfect-central-ell}
If $H$ is perfect and $\chi\in\Irr(H)$ has $\ell'$-degree, then
$\Z(H)_\ell\leq\ker\chi$.
\end{lemma}
\begin{proof}
For a representation $\rho$ affording $\chi$, the determinant is a
homomorphism $H\to K^\times$, hence is trivial. If
$z\in\Z(H)_\ell$, Schur's lemma gives $\rho(z)=\nu(z)I$, so
$1=\det\rho(z)=\nu(z)^{\chi(1)}$. The order of $\nu(z)$ is an
$\ell$-power whereas $\chi(1)$ is prime to $\ell$, proving
$\nu(z)=1$.
\end{proof}

\begin{lemma}[Exact normalizers in a central quotient]
\label{common:central-quotient}\label{cf:central-quotient}
Let $Z\leq\Z(H)$, let $\overline H=H/Z$, and let $\overline D$ be
an $\ell$-subgroup of $\overline H$. Write $E$ for its inverse image
and $D\in\Syl_\ell(E)$. Then
\[
 E=Z_{\ell'}\times D,\quad Z_\ell\leq D,\quad
 \N_H(D)/Z=\N_{\overline H}(\overline D).
\]
If $Z$ is invariant in an ambient $X$, the analogous normalizer
equality holds there. For quotient blocks and inflated characters
of $H$, heights and Brauer correspondence are preserved.
For descent of a block comparison in an ambient $Y$, additionally
assume that its associated representations kill $Z$, that quotient
centralizers satisfy
\begin{equation}\label{common:quotient-centralizer}
 \C_{Y/Z}(H/Z)=\C_Y(H)/Z,
\end{equation}
and that either $|Z|$ is prime to $\ell$, or $Z\leq\Z(Y)$.
Under these hypotheses the comparison and its intermediate family
descend.
\end{lemma}
\begin{proof}
The subgroup $Z_{\ell'}$ is a central Hall $\ell'$-subgroup of $E$.
Schur--Zassenhaus gives a complement, and conjugacy of complements
by $Z_{\ell'}$ gives uniqueness because $Z_{\ell'}$ is central.
This unique complement is $D$ and contains $Z_\ell$. An element
normalizing $\overline D$ normalizes $E$, hence its unique Sylow
$\ell$-subgroup. This proves the two normalizer equalities.

In a quotient block the defect is the image of $D$, and
\[
 |H:D|_\ell=|\overline H:\overline D|_\ell.
\]
Inflation leaves character degrees unchanged, proving the height
assertion. Brauer homomorphisms on the central-character summand
commute with quotient, so the correspondent descends to the
correspondent. This can also be read from uniqueness in Brauer's
first main theorem and the normalizer equality.

For associated representations killing $Z$, the identities
$\mathcal P(xz)=\mathcal P(x)\mathcal P(z)=\mathcal P(x)$ give
representations on the quotient, with the same quotient factor set.
Condition \eqref{common:quotient-centralizer} retains all required
scalar matrices. For the block clause, first suppose $|Z|$ is prime
to $\ell$. For every intermediate group $J$, the element
\[
 e_Z=|Z|^{-1}\sum_{z\in Z}z\in\mathcal O J
\]
is a central idempotent, since $Z\unlhd J$, and
$\mathcal O J e_Z\simeq\mathcal O(J/Z)$. Thus the blocks containing
characters killing $Z$ correspond exactly to quotient blocks.
The same isomorphism on the local group commutes with the Brauer
maps and hence with the induced-block clause. This proves descent
for all $J$ simultaneously, even if $Z$ is not central in $Y$.

If $Z\leq\Z(Y)$, treat its $\ell'$-part as just explained. For
its $\ell$-part use the central quotient block theorem: the
augmentation ideal of $kZ_\ell$ is nilpotent, and quotient blocks
lift uniquely to blocks of $kJ$. The inverse images of their
defects contain $Z_\ell$, and quotient Brauer maps give the same
block induction comparison. This is the block descent in
\cite[Corollary 4.5]{NS14}, with the centralizer hypothesis
\eqref{common:quotient-centralizer} retained. There is no
central-character idempotent for the $\ell$-part; it is the
nilpotent-ideal argument that applies.

For a perfect base $H$, equation
\eqref{common:quotient-centralizer} is automatic. Indeed an ambient
element centralizing $H/Z$ has commutators in $Z\leq\Z(H)$, and
these commutators define a homomorphism $H\to Z$, necessarily
trivial. This observation does not remove the separate block
hypothesis on an $\ell$-kernel that is noncentral in $Y$.
\end{proof}

\begin{lemma}[A finite lift of cyclic inertia]
\label{common:cyclic-lift}
Let $X$ be a finite perfect central extension of a nonabelian simple
group, and let $\chi\in\Irr(X)$ have faithful central character.
If its outer inertia is cyclic of order $m$, there is a finite group
$A$ such that
\[
 X\unlhd A,\quad A/X\simeq C_m,\quad
 \C_A(X)=\Z(A)=\Z(X),\quad
 A/\Z(A)\simeq\Aut(X)_\chi,
\]
and $\chi$ extends to $A$. For a defect group $D$ of its block,
$A$ can be chosen with $\N_A(D)/\N_X(D)\simeq C_m$.
\end{lemma}
\begin{proof}
Choose $\sigma\in\Aut(X)_{\chi,D}$ representing an outer generator;
defect conjugacy supplies the stabilizer of $D$. Write
$\sigma^m=\ad(g_0)$, where $g_0\in\N_X(D)$. Since $\sigma$ commutes
with $\sigma^m$, $\sigma(g_0)g_0^{-1}=z_0\in\Z(X)$. Take a
representation $\rho$ affording $\chi$ and an intertwiner $T$ for
$\sigma$. Schur's lemma gives $T^m=c\rho(g_0)$ for a nonzero scalar
$c$. Commuting $T$ with $T^m$ gives $\rho(\sigma(g_0))=\rho(g_0)$,
so faithfulness of the central character implies $z_0=1$.
Invariance of $\chi$ also implies that $\sigma$ fixes $\Z(X)$
pointwise. In $X\rtimes_\sigma\mathbb Z$, with generator $t$, the
element $g_0^{-1}t^m$ is central. Quotient by the subgroup it generates.
Its powers intersect $X$ trivially, and the resulting finite group is
defined by
\[
 tgt^{-1}=\sigma(g),\quad t^m=g_0,\quad |A|=m|X|.
\]
Rescale $T$ so that $T^m=\rho(g_0)$, obtaining the extension. The
outer order $m$ shows that the kernel of conjugation on $X$ is
exactly $\Z(X)$. Since $t$ normalizes $D$, its local normalizer is
$\N_X(D)\langle t\rangle$. All assertions follow.
\end{proof}

\begin{proposition}[Cyclic character inertia]
\label{common:cyclic-outer}\label{cf:cyclic-outer}
Let $U$ be the universal cover, $b$ a block with defect $D$, and
$b_D$ its correspondent in $\N_U(D)$. Suppose an
$\Aut(U)_{b,D}$-equivariant bijection
$\Omega:\Irrzero(b)\to\Irrzero(b_D)$ preserves every central
character. For any $\chi$ whose outer character inertia is cyclic,
the pair $\chi,\Omega(\chi)$ has the witnesses of
Definition~\ref{common:iam-definition}(iii). In particular the whole
block satisfies that clause if $\Out(U)_b$ is cyclic.
\end{proposition}
\begin{proof}
Pass to $X=U/(\ker\chi\cap\Z(U))$, using
Lemma~\ref{common:central-quotient}. The local character has the same
central kernel. Automorphisms lift uniquely to the universal cover;
uniqueness follows because a central automorphism of a perfect group
defines a homomorphism to its center. Thus the descended character
has the required cyclic inertia and faithful central character.
Lemma~\ref{common:cyclic-lift} gives $A$ and $B=\N_A(D)$, with the
defect now denoting its image in $X$. Equivariance makes the local
character $B$-invariant. It extends to $B$, since an invariant
irreducible character extends across a cyclic quotient. Both
extensions have the prescribed character on $\Z(A)=\Z(X)$.

Here is the block adjustment needed for every intermediate group.
For a block $b$ of a normal subgroup $X$, Dade's ramification group
$A[b]$ is the subgroup of the block inertia characterized by the
following cyclic test. For $a\in A_b$, choose a block $b^{(a)}$
of $\langle X,a\rangle$ covering $b$, and write $\lambda_{b^{(a)}}$
for its modular central character. Then
\[
 A[b]=\{a\in A_b:\lambda_{b^{(a)}}(
       \Cl_{\langle X,a\rangle}(y)^+)\ne0
       \text{ for some }y\in aX\}.
\]
Here $\Cl_J(y)^+$ is the class sum, and the criterion is independent
of the covering block chosen.
This is \cite[Notation 3.1 and Proposition 3.1]{KS13}, equivalently
the character-theoretic definition in \cite{Murai13}. The test gives
\[
 J[b]=J\cap A[b]\quad(X\leq J\leq A),\qquad
 A[b]=A[b][b].
\]
Apply \cite[Theorem C(b)(1)]{KS13} to normal base $X$, ambient
$A[b]$ and local group $B\cap A[b]$. Its centralizer hypothesis
holds because centralizers of $D$ normalize $D$. The chosen local
extension restricts to this group, and the \emph{specified} global
character $\chi$ extends to the inverse image of a Sylow
$\ell$-subgroup of $A[b]/X$, since it already extends to $A$.
The theorem therefore selects an extension $\widehat\chi_0$ of
this particular $\chi$ such that
\[
 \bl(\widehat\chi_0|_J)=
 \bl(\widehat\psi|_{J\cap B})^J
 \quad(X\leq J\leq A[b]).
\]
By Gallagher's theorem its ratio to the restriction of any extension
to $A$ is a linear character of $A[b]/X$. This character extends
to the cyclic group $A/X$. Twisting the extension to $A$ accordingly
gives $\widehat\chi|_{A[b]}=\widehat\chi_0$.

For arbitrary $X\leq J\leq A$, put $J_0=J\cap A[b]$.
For the actual Brauer correspondent, \cite[Corollary 3.15]{Murai13}
gives $A[b]=B[b_D]X$ and $B\cap A[b]=B[b_D]$.
\cite[Theorem 3.5(i)]{Murai13} then gives both identities
\[
 \bl(\widehat\chi|_J)=\bl(\widehat\chi|_{J_0})^J,
 \qquad
 \bl(\widehat\psi|_{J\cap B})=
 \bl(\widehat\psi|_{J_0\cap B})^{J\cap B}.
\]
Transitivity of block induction proves
\eqref{common:all-intermediate}. This establishes the original
extension formulation; its normalized-trace equivalent follows from
\cite[Lemma 2.3]{CS15}. The construction uses only the inertia of
$\chi$, so cyclic block inertia is sufficient but unnecessary.
\end{proof}

\subsection{A centreless symmetric outer group}

\begin{lemma}\label{common:s3-schur}
Every complex projective representation of $S_3$ can be linearized.
Consequently, an invariant irreducible character of a normal subgroup
extends when its quotient is $S_3$.
\end{lemma}
\begin{proof}
Use $S_3=\langle u,t\mid u^3=t^2=1,\ tut^{-1}=u^{-1}\rangle$.
Rescale projective matrices so that $U^3=T^2=1$. The remaining
relation has the form $TUT^{-1}=aU^{-1}$. Cubing gives $a^3=1$.
Replacing $U$ by $aU$ preserves its cube and changes the coefficient
in that relation to $a^3=1$. The matrices satisfy all defining
relations, proving that the factor set is a coboundary. Apply this
to the obstruction factor set of the invariant character.
\end{proof}

\begin{proposition}\label{common:symmetric-outer}
Let $S$ be a nonabelian simple centreless group, let $b$ be an
$\ell$-block with defect group $D$, and let $b_D$ be its Brauer
correspondent in $K=\N_S(D)$. Suppose $\Out(S)_b\leq S_3$ and
there is an $\Aut(S)_{b,D}$-equivariant bijection
\[
 \Omega:\Irrzero(b)\longrightarrow\Irrzero(b_D).
\]
Every paired character has the original iAM extension witnesses
and their block comparisons at every intermediate inertia subgroup.
In an application on a universal cover, this gives the required
witnesses for centre-killing characters after their quotient blocks
and actual normalizers have been identified.
\end{proposition}
\begin{proof}
Fix $\chi$ and put $\psi=\Omega(\chi)$. A proper subgroup of $S_3$
is cyclic. In that case apply Lemma~\ref{common:cyclic-lift}
directly to the perfect quotient $X=S$, and then the ramification
adjustment in the proof of Proposition~\ref{common:cyclic-outer}.
That adjustment uses the chosen perfect quotient and its actual
normalizer, so it also supplies these quotient witnesses when
$S$ itself has a nontrivial universal cover. Assume that inertia
is $S_3$. Identify
$S$ with its inner automorphism group and put
$A=\Aut(S)_\chi$ and $B=\N_A(D)$. Defect conjugacy and
equivariance give
\[
 A=SB,\qquad B/K\simeq A/S=S_3,
 \qquad \C_A(S)=\Z(A)=1.
\]
Lemma~\ref{common:s3-schur} extends $\chi$ to $A$ and $\psi$ to
$B$. Choose a genuine $\widehat\psi\in\Irr(B)$ extending $\psi$.

Use the ramification group $A[b]$ defined in the preceding
subsection. It is normal in $A$, contains $S$, and
$J[b]=J\cap A[b]$ for every $S\leq J\leq A$.
Apply \cite[Theorem C(b)(1)]{KS13} with normal base $S$, local
group $B\cap A[b]$, and local normal base $K$. The required
centralizer $\C_{A[b]}(D)$ lies in this local group because
it normalizes $D$; $\widehat\psi$ restricts to a
genuine extension there; and the particular $\chi$ extends to
the inverse image of a Sylow $\ell$-subgroup of the outer quotient
because it already extends to all $A$. The theorem gives an
extension $\chi_0\in\Irr(A[b])$ with
\begin{equation}\label{common:s3-ramification}
 \bl(\chi_0|_J)=\bl(\widehat\psi|_{J\cap B})^J
 \qquad(S\leq J\leq A[b]).
\end{equation}

The only normal subgroups of $S_3$ are $1,C_3,S_3$. If $A[b]=A$,
equation \eqref{common:s3-ramification} already has a full extension.
If $A[b]=S$, any full extension of $\chi$ has the prescribed
restriction. It remains to treat $A_0=A[b]$ with $A_0/S=C_3$.
The three extensions of $\chi$ to $A_0$ form a torsor under
$\Delta=\Irr(A_0/S)=C_3$. Consider the nonempty subset
\[
 \mathcal T=\{\xi\in\Irr(A_0):\xi|_S=\chi,
     \ \bl(\xi)=\bl(\widehat\psi|_{B\cap A_0})^{A_0}\}.
\]
It contains $\chi_0$. Linear twisting permutes blocks, so
$\mathcal T$ is a coset of a subgroup of $\Delta$, and has size
one or three. Since the only intermediate groups from $S$ to
$A_0$ are these endpoints, its defining equality and the base
Brauer correspondence give every equality in
\eqref{common:s3-ramification}.

Let $t\in B$ lift a transposition. The set $\mathcal T$ is
$t$-stable: $\widehat\psi$ is a character of $B$, and block
induction commutes with conjugation. The action of $t$ on the
three extensions is an affine inversion $j\mapsto c-j$ on
$\mathbb Z/3\mathbb Z$. Indeed $t$ inverts $A_0/S$ and
$t^2\in S$ acts trivially on its characters. This involution
has one fixed point. A nonempty stable coset of size one or
three contains that point. Its corresponding extension
$\chi_1\in\mathcal T$ is $A$-invariant and extends across
$A/A_0=C_2$ to a genuine $\widehat\chi\in\Irr(A)$.
This chooses a full extension retaining
\eqref{common:s3-ramification}; it does not require an arbitrary
linear character of $C_3$ to extend to $S_3$.

For arbitrary $S\leq J\leq A$, put $J_0=J\cap A[b]$.
For the actual Brauer correspondent,
\cite[Corollary 3.15]{Murai13} gives
\[
 A[b]=B[b_D]S,\qquad B\cap A[b]=B[b_D].
\]
The cyclic-membership definition gives
$(J\cap B)[b_D]=(J\cap B)\cap A[b]$.
Both block induction identities of
\cite[Theorem 3.5(i)]{Murai13} consequently read
\[
 \bl(\widehat\chi|_J)=\bl(\widehat\chi|_{J_0})^J,
 \qquad
 \bl(\widehat\psi|_{J\cap B})=
     \bl(\widehat\psi|_{J_0\cap B})^{J\cap B}.
\]
Combine these with \eqref{common:s3-ramification} by transitivity
of block induction. This proves every intermediate equation,
including the transposition subgroups. The genuine extensions,
trivial common centralizer, and block equalities are exactly
\cite[Definition 2.1(c)]{CS15}. Its Lemma 2.3 supplies the
normalized-trace formulation and Lemma 3.11 of \cite{NS14}
supplies the complete associated tensor family. For a
centre-killing universal-cover character, $S$ is the exact
character-kernel quotient in that definition.
\end{proof}

\subsection{The Dade--Glauberman--Nagao interface}
\label{common:dgn}\label{cf:dgn}

\begin{theorem}[Dade--Glauberman--Nagao block interface]
\label{common:dgn-theorem}
Let $K\leq L$ both be normal in a finite ambient $A$, with $L/K$
an $\ell$-group. Let $b$ be an $L$-invariant block of $K$ whose
defect group $D_0$ is central in $L$. Let $B$ be the unique block of
$L$ covering $b$, and let $D$ be an actual defect group of $B$.
Then $L=KD$ and $K\cap D=D_0$. Put $K_0=\N_K(D)$ and
$A_0=\N_A(D)$. There is a canonical correspondence
\[
 \theta\longmapsto\theta^0:\Irr(b)^D\longrightarrow\Irr(b_0)^D,
\]
where $b_0$ is the block of $K_0$ covered by the correspondent of
$B$. If $\theta$ is $A$-invariant, this extends to an
$A_0$-equivariant bijection
\[
 \Irrzero(L\mid\theta)\longrightarrow
 \Irrzero(\N_L(D)\mid\theta^0)
\]
giving full block comparisons of the character stabilizer triples.
\end{theorem}
\begin{proof}
The hypotheses are exactly \cite[Hypothesis 5.1]{NS14}, with its
group called $M$ here denoted by $L$. Theorem 5.2 there identifies
$\theta^0$ as the unique relative-defect-zero constituent of
$\theta|_{K_0}$ having multiplicity $e$ prime to $\ell$.
Moreover $e\equiv\pm1\pmod\ell$ and, for $\ell$-regular
$x\in K$ with $D\in\Syl_\ell(\C_L(x))$, its modular values and
degrees satisfy
\[
 \theta(x)^*=e\theta^0(x)^*,\qquad
 \theta(1)_{\ell'}\equiv
 e|K:K_0|_{\ell'}\theta^0(1)_{\ell'}\pmod\ell.
\]
The extension theorem and its scalar refinement
\cite[Theorem 5.7 and Propositions 5.11--5.12]{NS14} give
associated representations retaining these congruences and the
entire ambient centralizer. The normalized-trace criterion then
gives the block comparison, as proved in
\cite[Theorem 5.13]{NS14}. This gives the displayed bijection.
Taking stabilizers when $\theta$ is not $A$-invariant and transporting
over their orbits is the assembly in
\cite[Corollary 5.14]{NS14}. Lemma~\ref{common:all-regular}
retains its full family at intermediate character inertias.
\end{proof}

The subgroup $D$ in this interface is a \emph{block defect}, not
necessarily a Sylow subgroup of $L$. For example, a defect-zero
residual block may have $\ell\mid|K|$. The proper local applications
below print $K,L,D_0,b,B,D$ before invoking the theorem. The second
normal-subgroup step transferring $\N_L(D\cap L_0)$ to $\N_L(D)$
is used only after these hypotheses have been established.

\subsection{A projective-degree test for simple subgroup sections}
\label{common:sections}\label{cf:section-inventory}

Let $k_0$ be algebraically closed of characteristic $p$. For a finite
group $H$, let $R_{k_0}(H)$ be the least dimension of a nontrivial
projective representation. For a nonabelian simple group $T$, put
\[
 n_T=\min\{n:T\text{ has an irreducible embedding in }\Sp_{2n}(2)\},
\]
with value infinity when no such embedding exists. The minimal-extension
form of the Feit--Tits theorem used here is recalled in
\cite{HL25}: if $\pi:H\to T$ is a minimal finite extension and a
nontrivial projective representation of $H$ has the least possible
dimension $m$, then its kernel is $\ker\pi$, provided
$m<2^{n_T}$ when $p\ne2$. In characteristic two no extra dimension
bound is needed.

\begin{lemma}\label{common:section-degree}
If $B$ has a soluble normal subgroup $C$ and $B/C$ embeds in
$\GL_d(k_0)$, every nonabelian simple subgroup section $T$ of $B$
satisfies
\[
 R_{k_0}(T)\leq d\quad(p=2),\qquad
 \min\{R_{k_0}(T),2^{n_T}\}\leq d\quad(p\ne2).
\]
\end{lemma}
\begin{proof}
First assume $B\leq\GL_d(k_0)$ and write $T=K/L$ for
$L\unlhd K\leq B$. Choose $H\leq K$ minimal subject to mapping onto
$T$. Its derived subgroup also maps onto $T=T'$, so minimality gives
$H'=H$. The natural projectivization of $H$ is nontrivial, since
$H$ is nonabelian. Consequently $m=R_{k_0}(H)\leq d$. Apply
Feit--Tits to a projective representation of this \emph{least}
dimension. In characteristic two its kernel equals the kernel of
$H\to T$, giving $R_{k_0}(T)\leq m\leq d$. In other characteristic,
either $2^{n_T}\leq d$ or $m\leq d<2^{n_T}$, and in the second
case the same argument applies. For general $B$, the image of
$K\cap C$ in $K/L$ is a soluble normal subgroup of a nonabelian
simple group, hence trivial. Thus the same section occurs in $B/C$.
\end{proof}

For $d=14$, the order alternative is especially short: if
$|T|>|\Sp_6(2)|=1451520$, then $n_T\geq4$ and
$2^{n_T}>14$. The degree alternative is checked using
\cite{HM01,Luebeck01}. The defining projective degrees of
$F_4,E_6,{}^2E_6,E_7,E_8$ are at least $25,27,27,56,248$,
respectively, and the cross-characteristic tables also exclude degree
at most fourteen. All five have order greater than $1451520$.
They therefore cannot be simple subgroup sections in this range.
This exclusion uses degree and order, rather than any iAM assertion
about these five families. The remaining section inventory and its
actual-cover qualifications are verified in the family-specific
sections below before Theorem~\ref{common:finite-reduction} is applied.

\chapter{Classical groups at the prime three}\label{mem:classical}

\section{The classical correspondence}\label{c3:introduction}\label{c3:bounded-input}

\begin{theorem}\label{c3:main}
Every nonabelian finite simple group of type
\(\mathrm A\), \({}^2\mathrm A\), \(\mathrm B\) or \(\mathrm C\)
satisfies Sp\"ath's original inductive Alperin--McKay condition
at the prime three whenever three is different from its defining
characteristic, on its actual universal cover with every central
character and its full abstract automorphism group.
The small simple group \(\operatorname{Sp}_4(2)'\) is included in
its characteristic-two realization.
\end{theorem}
The proof separates a geometric assertion for actual standard
simply connected groups from the abstract assertion on universal
covers. For standard groups we construct strong block comparisons
at the actual defect normalizer, retaining every regular covering
character. Exceptional covers use the published maximal-defect
theorem with its stated local target, and explicit nonmaximal
constructions. We do not strengthen an imported original-iAM local
target without a second argument.

Two difficulties at three are addressed directly. A full
permutation toral base remains characteristic, while its
determinant-one counterpart has a critical rank-three exception.
Also a positive-height character in a regular embedding can restrict
to height-zero characters of the special group. The required
regular domain is consequently the set of all characters above
the special height-zero set. Every induction and local descent
below carries that whole family.

The foundational inputs are equivariant Deligne--Lusztig and
Harish--Chandra theory, canonical Jordan block decomposition at good
primes, and the Bonnaf\'e--Dat--Rouquier equivalences. Their precise
application hypotheses are recorded. The later prime-restricted
whole-family conclusions in type A and B/C are not used at three.
Earlier prime-independent extension and equivariant equivalence
results are combined with the finite block arguments proved here.

\subsection{Notation and rational models}
Fix a splitting modular system \((K,\mathcal O,k)\) at three with
\(k\) algebraically closed. The character height is
\[
 v_3\chi(1)=v_3|X|-v_3|D|+h_b(\chi)
 \qquad(\chi\in\Irr(b),\ D\text{ a }b\text{-defect}).
\]
All normalizers of defects refer to actual subgroups.
For a connected reductive group with Frobenius \(F\), put
\(G=\mathbf G^F\) and use \(\widetilde G\) for its finite regular
embedding. A Lang-transported field operator keeps its actual
power relation; an operator whose \(f\)-th power is inner is not
assigned a new pure-field order. Canonical \(d\)-cuspidal pairs are
used under the classical good-prime and Mackey hypotheses in
\cite{Eng13}.

\section{Toral bases and block character triples}\label{c3:finite}
The prime in this section is denoted by \(p\); the application will have
\(p=3\). We use the central and block orderings of character triples
defined in \cite[Sections 3--4]{NS14}. All projective representations
are associated representations: their restrictions to the normal base
are ordinary, and their factor sets are trivial when one argument lies
in that base. The symbol \(\sigma_J\) denotes the resulting bijection on
\emph{all} characters over a selected base character, for an intermediate
inertia group \(J\). In particular, it does not denote just a bijection
on height-zero characters.

\begin{lemma}[A full permutation base]\label{c3:fullbase}
Let \(V=(\mathbb Z/p^a\mathbb Z)^w\), where \(p\) is odd, and let
\(P\leq\mathfrak S_w\) be a \(p\)-group acting faithfully on coordinates.
In any extension \(1\to V\to D\to P\to1\) with this action, every
abelian normal subgroup of \(D\) lies in \(V\). Hence \(V\) is
characteristic in \(D\).
\end{lemma}
\begin{proof}
If \(A\unlhd D\) is abelian and \(x\in A\) has image \(h\in P\), then
\([V,x]\subseteq A\cap V\). Since \(x\) centralizes \(A\), the additive
endomorphism \(h-1\) satisfies \((h-1)^2V=0\).
If \(h\ne1\), take an index \(i\) in a nontrivial cycle. Its length is
a positive power of \(p\), and in particular is at least three. Then
\[
 (h-1)^2e_i=e_{h^2i}-2e_{hi}+e_i
\]
is nonzero modulo \(p^a\), since its three coordinates are distinct and
the coefficient of \(e_i\) is one. This contradiction proves \(h=1\).
The base is itself abelian and normal, so it is the unique maximal
abelian normal subgroup. The proof does not require a split extension.
For a signed monomial \(p\)-group the sign kernel has order prime to \(p\);
the same argument applies after conjugating a nontrivial odd cycle to
an unsigned cycle.
\end{proof}

\begin{lemma}[The augmentation base]\label{c3:augmentation-base}
Put \(V_0=\{(x_i)\in(\mathbb Z/3^a)^e:\sum x_i=0\}\).
For a faithful coordinate three-group acting on \(V_0\), every abelian
normal subgroup of \(V_0\rtimes P\) lies in \(V_0\), except possibly when
\((e,a)=(3,1)\). The same conclusion holds in nonsplit extensions with
this specified action.
\end{lemma}
\begin{proof}
The commutator calculation in Lemma~\ref{c3:fullbase} still gives
\((h-1)^2V_0=0\). If a moved cycle has an index \(j\) outside it, apply
this equation to \(e_i-e_j\). On the cycle of \(i\), its image agrees with the nonzero vector in that lemma, whether or not \(j\) is fixed. Thus a counterexample must consist of one moved cycle on
all coordinates. Applying the equation to \(e_i-e_{hi}\) gives
\(-(h-1)^3e_i\). For a cycle longer than three its four extreme
coordinates do not cancel. For a three-cycle, the result is
\(3(e_{h^2i}-e_{hi})\), nonzero if \(a\geq2\). The only excluded case is
\(e=3,a=1\), the familiar extraspecial Sylow case. It is handled below
by the published critical rank-three correspondence, not by asserting
characteristicity of its toral subgroup.
\end{proof}

\begin{lemma}[Cyclotomic specialization at three]\label{c3:cyclotomic}
Let \(\epsilon\in\{1,-1\}\), \(q\equiv\epsilon\pmod3\), and let
\(F(X)\) be a rational product of a monomial and cyclotomic factors.
If its value at \(\epsilon\) is finite and nonzero after cancellation,
then \(v_3F(q)=v_3F(\epsilon)\).
\end{lemma}
\begin{proof}
Cancel all factors which vanish at \(\epsilon\). The remaining
cyclotomic values at \(\epsilon\) are three-divisible exactly for
indices \(3^j\) if \(\epsilon=1\), and \(2\cdot3^j\) if
\(\epsilon=-1\), where \(j\geq1\). Each such value has valuation one.
LTE gives the same valuation one at \(q\); all other remaining factors
have three-prime values at both arguments. The monomial is a unit.
Taking the sum of valuations with the signed multiplicities of the
factors proves the assertion. This proof applies to negative
multiplicities and therefore to generic degree quotients.
\end{proof}
\subsection{Recognition by a normal toral base}
\label{c3:normalbase}
\begin{lemma}[Block recognition at a normal abelian p-subgroup]
Let $V$ be a normal abelian $p$-subgroup of a finite group $J$.
Then the Brauer map at $V$ is injective on central idempotents
of $kJ$, for an algebraically closed field $k$ of characteristic
$p$. Every block of $\C_J(V)$ belongs to the Brauer image of
exactly one block of $J$.
If $J=NR$, $V\leq N\lhd J$, and
\begin{equation}
 \C_J(V)=V\C_J(N)\leq R,
\label{c3:normalbase:eq-1}
\end{equation}
then $N$ fixes every block of $\C_J(V)$. If blocks of $R$ and
$J$ have a common block of $\C_J(V)$ in their Brauer images,
then any defined induction of the former block to $J$ equals
the latter block.
\end{lemma}
\begin{proof}
Let $\Phi:kJ\to k(J/V)$ be the quotient map. The ideal
$I=\ker\Phi=J(kV)kJ$ is nilpotent because $V$ is normal.
For $z\in\Z(kJ)$, every nonfixed $V$-conjugation orbit in its
support has size divisible by $p$, and all its elements have
the same image modulo $V$. Therefore
\begin{equation}
                  \Phi(z)=\Phi(\operatorname{Br}_V(z)).
\label{c3:normalbase:eq-0}
\end{equation}
If a central idempotent $e$ has zero Brauer image, \eqref{c3:normalbase:eq-0} puts
$e$ in the nilpotent ideal $I$, so $e=0$. Orthogonality of
the images of distinct block idempotents, and their sum being
$1$, now prove the asserted unique recognition of every
centralizer block. Moreover, every simple $kJ$-module has $V$
in its kernel. Equation~\eqref{c3:normalbase:eq-0} shows that a block idempotent and
its Brauer image act identically on every such module
restricted to $\C_J(V)$. Thus the centralizer blocks covered
by that restriction lie in its Brauer image. This proves
the needed recognition statement for reductions of ordinary
characters without a stronger orbit-surjectivity assertion.

Under \eqref{c3:normalbase:eq-1}, $V$ is central in $\C_J(V)$, so its blocks are in
bijection with the blocks of
$\C_J(V)/V\cong\C_J(N)/(V\cap\C_J(N))$. This is the standard
central-$p$ quotient correspondence (Navarro, Theorem 9.10,
also cited in \cite{Ruh21} near its discussion of toral normalizers).
Conjugation by $N$ fixes $\C_J(N)$ pointwise and acts only on
$V$, hence fixes every such block. Since the centralizer of
$V$ is common to $R$ and $J$, defined block induction retains
the common Brauer pair at $V$. The unique-recognition result
then proves the asserted equality.
\end{proof}

\begin{proposition}[A sufficient block upgrade]
Let $(A,N,\theta)\geq_c(B,M,\theta')$ be a central ordering
of character triples, with $A=NB$ and $M=N\cap B$.
Suppose $V\leq M$ is a normal abelian $p$-subgroup of $A$,
\begin{equation}
                  \C_A(V)=V\C_A(N),                     \label{c3:normalbase:eq-2}
\end{equation}
and the blocks of $\theta$ and $\theta'$ have a common defect
group $D\leq M$, with $\N_N(D)\leq M$.
Then the given projective representations realize
$(A,N,\theta)\geq_b(B,M,\theta')$.
\end{proposition}
\begin{proof}
Let $N\leq J\leq A$ and pair $\chi\in\Irr(J\mid\theta)$
with $\chi'\in\Irr(J\cap B\mid\theta')$ using the central
triple isomorphism. Write $\mathcal P,\mathcal P'$ for the
paired associated projective representations and $\mathcal Q$
for the common quotient projective representation used to
produce $\chi,\chi'$. For $C=\C_J(N)$, the central condition
says
\begin{equation}
 \mathcal P(c)=s(c)I,\qquad \mathcal P'(c)=s(c)I
 \quad(c\in C).
\label{c3:normalbase:eq-3}
\end{equation}
Thus the two ordinary representations restricted to $C$ are
positive multiples of exactly the same ordinary representation
$c\mapsto s(c)\mathcal Q(cN)$; the positive multiplicities are
$\theta(1)$ and $\theta'(1)$. They consequently cover precisely
the same $p$-blocks of $C$.

Intersecting \eqref{c3:normalbase:eq-2} with $J$ gives
$\C_J(V)=V C$. This centralizer is contained in $J\cap B$,
because $\C_A(N)\leq B$ is part of the central-triple condition.
Since $V$ is a central $p$-group in $VC$, blocks of $VC$ are
determined through the central-$p$ quotient by the blocks of
$C/(C\cap V)$. Ordinary representations of $V$ reduce to
trivial modular composition factors. Equation~\eqref{c3:normalbase:eq-3} therefore
shows that the restrictions of $\chi$ and $\chi'$ to $VC$
cover the same blocks. No assertion that their restrictions
to $V$ have the same ordinary characters is needed.

Finally, apply the preceding normal-$V$ lemma to
$J=N(J\cap B)$. Its centralizer blocks have the same orbit
under these two groups and recognize their blocks. Hence
\[
                  \bl(\chi')^J=\bl(\chi).
\]
The common-defect and normalizer hypotheses make the required
block induction defined, as in \cite{NS14} Section 3. This is exactly
the block condition for every intermediate $J$ and every paired
character, proving the proposition.
\end{proof}

\paragraph{Actual plain field/graph toral model.}
Let $H=V\rtimes\mathfrak S_e$, $V=(C_{3^a})^e$, and let $E$
act by uniform scalar powers on $V$ while fixing the chosen
permutation lifts. For $A=H\rtimes E$, an element $(v,w)x$
centralizes $V$ only if its monomial action $w r_x$ is the
identity. A scalar matrix can be a permutation matrix only
when both are the identity, so $w=1$ and $r_x=1$.
Then $x$ fixes both $V$ and the permutation lifts, hence
centralizes $H$. Thus $\C_A(V)=V\C_A(H)$ exactly.
The same argument applies to a faithful signed permutation
group in place of $\mathfrak S_e$, allowing cancellation of
the uniform inversion with its central Weyl inversion;
the cancelling graph/field element then centralizes $H$.

The groups $H$ and $\N_H(D)$ have a unique three-block,
since their centralizer of the normal $V$ is the three-group
$V$. Rossi's central-triple McKay theorem therefore supplies
a candidate full-normalizer map, and the proposition supplies
its complete block clause in this plain ambient group.
This conclusion does not require $\mathfrak S_e$ to be solvable.

\subsection{Inflation through unequal prime-to-three kernels}
\label{c3:inflation}
\begin{proposition}\label{c3:trace-inflation}
Let $M\unlhd A$, $K\unlhd A$ with $K\leq M$ a $p'$-group,
and $D\in\Syl_p(M)$. Put
\[
 \bar A=A/K,\quad H=M/K,\quad P=DK/K,\quad
 B=\N_A(D),\quad M_1=\N_M(D).
\]
Suppose a quotient correspondence pairs
$\theta\in\Irr_{p'}(H)$ and
$\theta'\in\Irr_{p'}(\N_H(P))$ with
\begin{equation}
 (\bar A_\theta,H,\theta)\geq_b
 (\N_{\bar A}(P)_{\theta'},\N_H(P),\theta').       \label{c3:inflation:eq-1}
\end{equation}
Inflate $\theta$ to $\psi\in\Irr(M)$ and pull back
$\theta'$ to $\psi'\in\Irr(M_1)$ along the quotient
$M_1\to\N_H(P)$. Then the pulled-back associated
representations give
\begin{equation}
 (A_\psi,M,\psi)\geq_b
 (B_{\psi'},M_1,\psi').                           \label{c3:inflation:eq-2}
\end{equation}
The upstairs characters lie in the $K$-trivial
and $\C_K(D)$-trivial fibers respectively.
In particular \eqref{c3:inflation:eq-2} retains the block equality for every
intermediate inertia group and every associated character.
\end{proposition}
\begin{proof}
The natural map $\N_A(D)\to\N_{\bar A}(P)$ is onto.
Indeed a lift $a$ of an element normalizing $P$ has
$aDa^{-1}$ a Sylow subgroup of $KD$; Sylow conjugacy
in $KD$, followed by removing the $D$ component of a
conjugator, supplies $k\in K$ such that $ka$ normalizes
$D$. Its kernel is
\begin{equation}
 K\cap\N_A(D)=\C_K(D).                            \label{c3:inflation:eq-3}
\end{equation}
For a $k$ in the left side, $[k,D]\leq K\cap D=1$.
The same assertions hold inside $M$. Frattini gives
$A=MB$, and the stabilizer equalities lift from \eqref{c3:inflation:eq-1}
because the inflated/pulled-back characters kill
$K$ and $\C_K(D)$ respectively.

Pull back both associated projective representations.
Their factor sets agree on the actual $B_{\psi'}$.
For $c\in\C_A(M)$, its image centralizes $H$;
the common scalar in \eqref{c3:inflation:eq-1} therefore gives the same
scalar upstairs. Also $c$ centralizes $D$, so it lies
in $B$ as required. The quotient blocks inflate to their
kernel-trivial blocks upstairs by the normal-$p'$ quotient
block correspondence; in particular principal fibers stay
principal. No uniqueness-of-blocks hypothesis is needed.
The degrees are unchanged and
are $p'$ numbers. Consequently the two upstairs
blocks have Sylow defect group $D$ and height zero.

For the remaining block clause let $x$ be $p$-regular
in $B_{\psi'}$ with $D\in\Syl_p(\C_M(x))$.
Since $D$ is Sylow in $M$, this means $[x,D]=1$.
Then $\bar x$ is $p$-regular and centralizes the
Sylow subgroup $P$ of $H$, so it is a trace test
for \eqref{c3:inflation:eq-1}. Write $\mathcal P,\mathcal P'$ for the
pulled-back projective representations. The quotient
trace equation is
\begin{equation}
 \left(\frac{|H|_{p'}\operatorname{tr}\mathcal P(x)}{\theta(1)}\right)^*
 =\left(\frac{|\N_H(P)|_{p'}\operatorname{tr}\mathcal P'(x)}{\theta'(1)}\right)^*.
                                                               \label{c3:inflation:eq-4}
\end{equation}
Here $(\cdot)^*$ is reduction in the local coefficient ring
of \cite{NS14}. The actual group orders are
\begin{equation}
 |M|_{p'}=|K|\,|H|_{p'},\qquad
 |M_1|_{p'}=|\C_K(D)|\,|\N_H(P)|_{p'}.              \label{c3:inflation:eq-5}
\end{equation}
Conjugation by the $p$-group $D$ on the finite set $K$
has fixed set $\C_K(D)$ and all other orbit sizes
divisible by $p$. Thus
\begin{equation}
                      |K|\equiv|\C_K(D)|\pmod p.  \label{c3:inflation:eq-6}
\end{equation}
Both integers are units at $p$. Multiplying \eqref{c3:inflation:eq-4} by
their common residue and using \eqref{c3:inflation:eq-5} gives precisely
the normalized-trace equation for $M,M_1$. \cite[Theorem~4.4]{NS14} proves \eqref{c3:inflation:eq-2}, including all intermediate
block clauses, from the already verified factors,
scalars and common defect.
\end{proof}

\paragraph{Compatible families and retained regular fibers.}
If the quotient map is equivariant in the normalizer ambient,
the surjection in \eqref{c3:inflation:eq-3} proves the upstairs equivariance.
Choose associated witnesses compatibly on orbit representatives
and use the compatible-choice construction of \cite[Proposition~4.7]{NS14}, or its blockwise version used in \cite{Ruh21}. Pullback preserves
its entire associated $\sigma_J$ family. The proof did not
discard any projective quotient representation producing an
intermediate character; Theorem 4.4 checks every such fiber.
Gallagher linear twists remain the same quotient character on
both sides. This is stronger than a base-level correspondence.

\cite[Proposition~2.4(b)]{NS14} remains the correct normal-$p'$
common-kernel induced-block theorem. It is not by itself
applicable with $K$ globally and $\C_K(D)$ locally. The
trace congruence \eqref{c3:inflation:eq-6} is the extra argument closing that gap.
For a required strong central-kernel clause, apply the
proposition anew on that actual central quotient. This
does not assert an arbitrary normal-$p$ block equivalence.

\subsection{Linear signs and vanishing traces}
\label{c3:shear}
\begin{lemma}[Central shear trace upgrade]
Let $H$ be finite, $P\in\operatorname{Syl}_p(H)$, $C$ cyclic,
$\nu\in\Irr(C)$ faithful, and $N=H\times C\unlhd A$, with
$C\leq\Z(A)$. Set $D=P\times C_p$ and
$L=\N_N(D)=\N_H(P)\times C$. Suppose that for every
$p'$-element $x\in\C_A(D)$ one has
\begin{equation}
                         [H,x]\leq C.                  \label{c3:shear:eq-1}
\end{equation}
Then any ordinary central-triple McKay witnesses
\begin{equation}
 (A_\theta,N,\theta)\geq_c
 (\N_A(D)_{\theta'},L,\theta'),
 \quad \theta=\chi\times\nu,\quad\chi\in\Irr_{p'}(H), \label{c3:shear:eq-2}
\end{equation}
already satisfy $\geq_b$. The same witnesses and every
associated intermediate map are retained.
\end{lemma}
\begin{proof}
Central-scalar matching on $C$ in \eqref{c3:shear:eq-2} forces
$\theta'|_C$ to have the same central character $\nu$.
Both characters have $p'$-degree, hence height zero
and full Sylow defect $D$ in their respective blocks.
For a test element $x$ of the published \cite[Theorem~4.4]{NS14},
$D\in\operatorname{Syl}_p(\C_N(x))$ implies $x\in\C_A(D)$.
Define $\delta_x(h)=[h,x]\in C$. Centrality of $C$
makes $\delta_x:H\to C$ a homomorphism. Its kernel
contains $P$, so $H/\ker\delta_x$ has $p'$-order.

If $\delta_x\ne1$, faithful $\nu$ gives some $h$
with $\nu(\delta_x(h))\ne1$. The associated projective
representation $\mathcal P$ in \eqref{c3:shear:eq-2} has an ordinary
restriction on $N$ and factor set trivial whenever
one argument lies in $N$. Therefore conjugating
$\mathcal P(x)$ by the ordinary matrix of $h$ multiplies
it by $\nu(\delta_x(h))$ or its inverse. Its trace is
exactly zero.

The same vanishing holds on the local side. Indeed
the Sylow Frattini argument in the normal subgroup
$\ker\delta_x$ gives
\begin{equation}
                 H=\ker\delta_x\,\N_H(P).              \label{c3:shear:eq-3}
\end{equation}
Thus a nontrivial $\delta_x$ is still nontrivial on
$\N_H(P)$. Conjugation by such a local element gives
$\operatorname{tr}\mathcal P'(x)=0$ as well. The two
normalized trace equations agree exactly in this case.

If $\delta_x=1$, then $x$ centralizes both $H$ and $C$,
so $x\in\C_A(N)$. The two projective matrices are
scalar with the same scalar $s$, by \eqref{c3:shear:eq-2}. Their
normalized traces are $|N|_{p'}s$ and $|L|_{p'}s$.
Since both groups have the same full Sylow $D$,
\begin{equation}
 \frac{|N|_{p'}}{|L|_{p'}}=[H:\N_H(P)]
                     =n_p(H)\equiv1\pmod p.             \label{c3:shear:eq-4}
\end{equation}
The source witnesses have the standard local-integral
finite-root normalization, so reducing \eqref{c3:shear:eq-4} times $s$
gives the required equality. \cite[Theorem~4.4]{NS14} now
proves $\geq_b$ with exactly the witnesses in \eqref{c3:shear:eq-2}.
No replacement of their factor sets or of the maps
$\sigma_J$ is made.
\end{proof}

\begin{lemma}[A concrete sufficient ambient for \eqref{c3:shear:eq-1}]
Let $Q\unlhd H$ be an abelian $p$-subgroup, and let
$H\unlhd A_0$ with
\begin{equation}
                 \C_{A_0}(Q)=Q\C_{A_0}(H).              \label{c3:shear:eq-5}
\end{equation}
Take an $A_0$-stable subgroup $\Delta\leq\Irr_{p'}(H)$
of linear characters, a cyclic $C$ with faithful
$\nu$ large enough to realize every $\delta\in\Delta$
as $\nu\circ\kappa_\delta$, and make $A_0$ fix $C$.
Let $B_0$ be the image of $A_0$ in $\operatorname{Aut}(H)$,
act trivially on $C$, and adjoin in $\operatorname{Aut}(H\times C)$
the actual shears
\begin{equation}
       a_\delta(h,c)=(h,c\kappa_\delta(h)).              \label{c3:shear:eq-6}
\end{equation}
Put $B=\langle B_0,a_\delta:\delta\in\Delta\rangle$ and
$A=(H\times C)\rtimes B$. In this explicitly defined
finite ambient, Equation~\eqref{c3:shear:eq-1} holds. The assertion does not
postulate an extension of each shear to the original group $A_0$.
\end{lemma}
\begin{proof}
Every shear fixes $Q$ and $C$ pointwise. Condition \eqref{c3:shear:eq-5}
implies $(B_0)_Q^{\mathrm{pointwise}}\leq\operatorname{Inn}_H(Q)$.
Indeed a preimage in $A_0$ centralizes $Q$ and so has
the same action on $H$ as some $q\in Q$.
The group $B_0$ normalizes the shear group by stability
of $\Delta$. Its inner automorphisms from $H$ also
belong to $B_0$. Thus the action of any element
centralizing $Q$ in $A$ is a product
$\operatorname{ad}(q)a_\delta$.
The two actions commute because $\delta|_Q=1$.
The first has $p$-power order and the second has
$p'$-order. If $x$ has $p'$-order, its inner-$q$
action must be trivial. Its only remaining action
on $H\times C$ is \eqref{c3:shear:eq-6}, proving $[H,x]\leq C$.
Every $x\in\C_A(D)$ centralizes $Q\leq P\leq D$,
so the first lemma applies.
\end{proof}

\paragraph{The ordinary central-triple input.}
We use the following established form of the McKay theorem at three:
if \(N\unlhd A\) and \(P\in\operatorname{Syl}_3(N)\), there is an
\(\mathrm N_A(P)\)-equivariant McKay bijection, preserving the central
ordering of the full stabilizer triples, to
\(\operatorname{Irr}_{3'}(\mathrm N_N(P))\).
This is \cite[Corollary C and its normalizer iteration]{Rossi23};
the simple-group McKay input is available at all primes by
\cite{CS26}. We apply it to the entire indicated central-character
family, and keep its associated representations. The preceding
lemmas upgrade those same witnesses to the block ordering. No
hypothesis about composition factors of an unbounded symmetric group
is used here.
\subsection{Affine residual extensions and actual normalizers}
\label{c3:affine}
\begin{lemma}[Finite affine Clifford cover]
Let $M\unlhd A$, let $R\unlhd A$ with $R\leq M$, and let
$\lambda\in\Irr(R)$ be $A$-invariant. Suppose that
$\rho\in\Irr(M)$ extends $\lambda$. For each $a\in A$
there is a unique linear character $\delta_a\in\Irr(M/R)$ with
\begin{equation}
         \rho(ama^{-1})=\rho(m)\delta_a(m)
         \quad\text{as character functions}.             \label{c3:affine:eq-1}
\end{equation}
There exists a finite central extension
\[
       1\longrightarrow C\longrightarrow\widehat A
         \overset{\epsilon}{\longrightarrow}A\longrightarrow1
\]
with cyclic $C$, such that $\epsilon^{-1}(M)=M\times C$,
$R$ has a normal lift $R\times1$, and a genuine representation
$\tau$ of $\widehat A$ restricts to $\rho\times\nu$ on
$M\times C$, where $\nu\in\Irr(C)$ is faithful.
The action on $(M/R)\times C$ retains precisely the affine
characters $\delta_a^{-1}$. Moreover
\begin{equation}
 \C_{\widehat A}(M\times C)/C=\C_A(M).                   \label{c3:affine:eq-2}
\end{equation}
If $D\leq M$ and $\delta_a|_D=1$ for every $a$, then
\begin{equation}
 \N_{\widehat A}(D\times C_p)/C=\N_A(D).                 \label{c3:affine:eq-3}
\end{equation}
\end{lemma}
\begin{proof}
Gallagher's theorem gives \eqref{c3:affine:eq-1}, since both characters restrict
irreducibly to $\lambda$. Uniqueness follows from Schur's lemma
on $R$: an intertwiner of $\rho$ and $\rho\delta$ is scalar
on the irreducible $R$-module and hence forces $\delta=1$.
The characters $\delta_a$ are trivial on $R$, and
$\delta_m=1$ for $m\in M$. With the convention in \eqref{c3:affine:eq-1},
\begin{equation}
       \delta_{ab}(m)=\delta_b(m)\delta_a(bmb^{-1}).       \label{c3:affine:eq-4}
\end{equation}

Fix a representation $\mathcal D$ affording $\rho$.
Choose an intertwiner $T_a$ with
\begin{equation}
 T_a\mathcal D(m)T_a^{-1}
   =\mathcal D(ama^{-1})\delta_a(m)^{-1}.                 \label{c3:affine:eq-5}
\end{equation}
Choose $T_m=\mathcal D(m)$ on $M$. Formula \eqref{c3:affine:eq-4} shows
that the matrices satisfying \eqref{c3:affine:eq-5}, paired with their element
$a$, form a group under $(a,T)(b,U)=(ab,TU)$.
Each fiber is a scalar torsor, by irreducibility of $\rho$.
Rescale every selected $T_a$ so its determinant is a finite
root of unity; this already holds for $T_m$ since $M$ is
finite. The scalar in $T_aT_b=s_{a,b}T_{ab}$ then has
$s_{a,b}^{\rho(1)}$ a root of unity, so is itself a root
of unity. The finitely many $s_{a,b}$ generate a finite
cyclic group $C$. The group generated by the pairs
$(a,T_a)$ and $(1,cI)$ is finite, has scalar kernel $C$,
and its preimage of $M$ is exactly
$\{(m,\mathcal D(m)c):m\in M,c\in C\}\simeq M\times C$.
Its second-coordinate representation is the required
genuine $\tau$, with $\nu(c)=c$.

Conjugation of the base pair gives
\begin{equation}
 (a,T)(m,\mathcal D(m)c)(a,T)^{-1}
  =(ama^{-1},\mathcal D(ama^{-1})c\delta_a(m)^{-1}).      \label{c3:affine:eq-6}
\end{equation}
Thus $R\times1$ is normal. If $a\in\C_A(M)$,
uniqueness gives $\delta_a=1$, and \eqref{c3:affine:eq-6} shows that every
lift centralizes $M\times C$. The converse follows by
projection, proving \eqref{c3:affine:eq-2}. Under the condition in \eqref{c3:affine:eq-3},
\eqref{c3:affine:eq-6} carries the unique base lift of $D$ to its actual
conjugate, with no central scalar correction. Since
$C$ is central, normalizing $D\times C_p$ is therefore
equivalent to normalizing $D$ downstairs, proving \eqref{c3:affine:eq-3}.
\end{proof}

\paragraph{Finite hypotheses for the normalizer application.}
Assume $p=3$, $M\unlhd A$, and $R\leq K\leq M$
are normal in $A$. Let $\lambda\in\Irr(R)$ be
$A$-invariant and defect zero; choose a genuine
$\rho\in\Irr(M)$ extending $\lambda$. We require:
\begin{enumerate}
\item $D\leq M$, $D\cap R=1$, and $DR/R$ is a full
Sylow three-subgroup of $M/R$.
The unique block $B$ of $RD$ covering $\lambda$ has
actual defect group $D$. A selected block $c$ of $M$
of defect $D$ has exactly the height-zero characters
$\rho\operatorname{Inf}\xi$, $\xi\in\Irr_{3'}(H)$,
where $H=M/K$.
\item $K/R$ is a three-prime group. The faithful normal
abelian three-base $Q\unlhd H$ is the image of a
subgroup of $D$. The actual quotient ambient satisfies
\begin{equation}
           \C_{A/K}(Q)=Q\C_{A/K}(H).                    \label{c3:affine:eq-7}
\end{equation}
\item Every affine $\delta_a$ from \eqref{c3:affine:eq-1} is trivial on
$K$ and has three-prime order. Consequently it factors
through $H$ and is trivial on $D$. In classical
applications its possible values are the retained
coordinate or permutation signs, not silently zero.
\end{enumerate}
The group $D$ may permute the factors of $R$.
There is deliberately no hypothesis $[D,R]=1$.

\begin{theorem}[Two-stage descent]\label{c3:affine-thm}
Under these finite hypotheses, there is a full strong
block-triple map from the selected characters of $M$
to their partners in $\N_M(D)$, for the actual ambient
$A$ and every intermediate character fiber.
\end{theorem}
\begin{proof}
Use the actual affine cover from the lemma. Since
$\delta_a|_K=1$, $K\times1$ is normal in $\widehat A$.
The quotient base is $H\times C$. For a three-prime
element $x\in\widehat A/K$ centralizing its full
Sylow group, its image in $A/K$ centralizes $Q$.
By \eqref{c3:affine:eq-7}, its action on $H$ is the inner action of
some $q\in Q$. The image of $x$ has three-prime
order, so this inner action, of three-power order,
is trivial. Formula \eqref{c3:affine:eq-6} shows that the only remaining
action on $H$ is its central affine shear into $C$.
Thus $[H,x]\leq C$, exactly the hypothesis of
Section~\ref{c3:shear}.

Apply the ordinary central-triple McKay theorem to
$H\times C\unlhd\widehat A/K$, using the full
faithful-color family $\xi\times\nu^{-1}$.
The central shear trace theorem upgrades the very
same witnesses to $\geq_b$. Retain $C$ and the full
affine ambient at this stage. The normal three-prime
kernel $K/R$ is handled by
Section~\ref{c3:inflation}.
This gives a quotient relation from $(M/R)\times C$
to the preimage of its Sylow normalizer, whose base
is $(M_1/R)\times C$, where
\[
                 M_1=\N_M(RD),\qquad A_1=\N_A(RD).
\]
Here the quotient normalizer is $\N_{A/R}(DR/R)=A_1/R$;
it is not prematurely identified with $\N_A(D)/R$.

Tensor both quotient witnesses with the same genuine
$\tau$ of the affine cover. Its irreducible restriction
to $R$ is $\lambda$. The resulting base characters
are $\rho\operatorname{Inf}\xi\times1_C$ and their
partners on $M_1\times C$, so $C$ lies in both kernels.
All target blocks cover $B$: $M_1/RD$ is three-prime,
and their quotient degree is three-prime. They have
actual defect $D\times C_3$ and height zero.
For each upstairs \cite{NS14} test centralizing that defect,
the quotient test centralizes a full Sylow group;
the common residual normalized trace multiplier is
\[
         |R|_{3'}\operatorname{tr}\tau(x)/\lambda(1)_{3'}.
\]
The argument of the defect-zero tensor lemma
therefore proves all intermediate block clauses on
the preimage-normalizer target. This trace argument
does not require $D$ to centralize $R$: both sides
still contain the identical whole residual group.

Now quotient the central $C$, rather than untensoring
the noninvariant linear base character. Formula \eqref{c3:affine:eq-2}
gives the exact centralizer equality needed by
published \cite[Corollary~4.5]{NS14}. Explicitly each downstairs
three-prime trace-test element has a three-prime lift
through the finite central $C$-extension: take the
three-prime component in its cyclic preimage and adjust
by the inverse exponent modulo its three-prime order.
Condition $\delta_a|_D=1$ makes every such lift
centralize $D\times C_3$ whenever its image centralizes
$D$. The two normalized trace expressions acquire
the same $|C|_{3'}$ unit, which cancels. This retains
all witnesses and yields
the actual strong relation $M\longrightarrow M_1$.

For the last step apply DGN with
$K_{\mathrm{DGN}}=R$ and $M_{\mathrm{DGN}}=RD$
inside $A_1$. Both groups are normal in $A_1$.
The printed \cite[Hypothesis~5.1]{NS14} holds with $D_0=1$:
the block of $\lambda$ has defect zero, its unique
$RD$ cover is $B$, and its defect is exactly $D$.
Theorem 5.13 supplies the full family
\[
 \Irr_0(RD\mid\lambda)\longrightarrow
       \Irr_0(\N_{RD}(D)\mid\Pi_D(\lambda))
\]
with all block-triple witnesses. Since $B$ is
$A_1$-invariant, conjugacy of its defect groups gives
the actual block Frattini equality
$A_1=RD\,\N_{A_1}(D)$.
For published \cite[Proposition~4.7]{NS14} use exactly
\[
\begin{aligned}
 K_{\mathrm{lift}}&=RD,&G_{\mathrm{lift}}&=A_1,&
 H_{\mathrm{lift}}&=\N_{A_1}(D),\\
 M_{\mathrm{lift}}&=\N_{RD}(D),&J_{\mathrm{lift}}&=M_1,&
 D_{0,\mathrm{lift}}&=Q_{\mathrm{lift}}=D.
\end{aligned}
\]
Thus $G_{\mathrm{lift}}=K_{\mathrm{lift}}H_{\mathrm{lift}}$
by block Frattini, $Q_{\mathrm{lift}}\cap K_{\mathrm{lift}}=D$,
and $J_{\mathrm{lift}}\unlhd G_{\mathrm{lift}}$.
This lift parameter $D_{0,\mathrm{lift}}=D$ is distinct
from the DGN Hypothesis 5.1 parameter $D_0=1$.
The proof of Proposition 4.7 is restricted to the
$A_1$-stable selected $\lambda$-family supplied by
Theorem 5.13: its equivariant choice of the associated
representations, and hence every $\sigma_J$, uses
only that family's orbits. Equivalently retain the
complete stable block orbit of this family. No
unproved map for other residual blocks is inserted
into its printed all-$\Irr_0(K\mid D_0)$ statement.
This compatible normal-extension construction lifts
the full selected DGN family
to every character of $M_1$ above its height-zero
$RD$ fibers and to every corresponding intermediate
inertia character. Its local target is precisely
$M_1\cap\N_{A_1}(D)=\N_M(D)$.
The DGN degree/height clause preserves height zero,
and all its induced-block equalities are retained.
Transitivity with the first stage proves the result.
\end{proof}

\subsection{Twist compatibility for solvable local groups}
\label{c3:solvable-shears}
\begin{theorem}
Let $p$ be a prime, $H$ a finite solvable group, $D\leq H$ a
$p$-subgroup, and $E\leq\Aut(H)_D$. Let $\Delta$ be an
$E$-stable subgroup of the linear character group of $H$.
There is an $E$-equivariant bijection
\[
 \Pi:\Irr_0(H\mid D)\longrightarrow\Irr_0(\N_H(D)\mid D)
\]
with all the block character-triple properties of
\cite[Theorem~7.1]{NS14}, and with the additional property
\begin{equation}
 \Pi(\chi\mu)=\Pi(\chi)\,\mu|_{\N_H(D)}
 \quad(\chi\in\Irr_0(H\mid D),\ \mu\in\Delta).
\label{c3:solvable-shears:eq-1}
\end{equation}
The same conclusion holds for a nonsolvable $H$ if every
nonabelian simple subgroup-section of $H$ of order divisible by
$p$ is already iAM-good at $p$.
\end{theorem}

\begin{proof}
Choose a positive integer $m$ divisible by the orders of every
character in $\Delta$, a cyclic group $C$ of order $m$, and a
faithful linear character $\nu:C\to\mathbb C^\times$.
For each $\mu\in\Delta$, there is a unique homomorphism
$\kappa_\mu:H\to C$ satisfying $\nu\circ\kappa_\mu=\mu$.
Define an actual automorphism of $\widehat H=H\times C$ by
\begin{equation}
 a_\mu(h,c)=(h,c\kappa_\mu(h)).
\label{c3:solvable-shears:eq-2}
\end{equation}
The inverse is $a_{\mu^{-1}}$, and
$a_\mu a_\tau=a_{\mu\tau}$. Thus the shears \eqref{c3:solvable-shears:eq-2} form a
finite abelian automorphism group $\Gamma\cong\Delta$.
Let $E$ act on $\widehat H$ through its action on $H$ and
trivially on $C$. Since $\Delta$ is $E$-stable, $E$ normalizes
$\Gamma$. Set
\[
 X=(H\times C)\rtimes\langle E,\Gamma\rangle,
 \qquad\widehat D=D\times C_p.
\]
The group $\widehat H$ is normal in $X$. Both $E$ and $\Gamma$
preserve $\widehat D$: a homomorphism sends every $p$-element
of $D$ to the $p$-part of $C$. In particular,
\begin{equation}
 \N_{\widehat H}(\widehat D)=\N_H(D)\times C.
\label{c3:solvable-shears:eq-3}
\end{equation}

Apply \cite[Theorem~7.1]{NS14} to $\widehat H\lhd X$.

Its simple-section hypothesis is vacuous when $H$ is solvable.
An abelian central direct factor does not add nonabelian simple
sections, so the stated alternative hypothesis also suffices.
The theorem gives an $\N_X(\widehat D)$-equivariant bijection
\[
 \widehat\Pi:\Irr_0(\widehat H\mid\widehat D)
 \longrightarrow
 \Irr_0(\N_H(D)\times C\mid\widehat D),
\]
together with block isomorphisms of the full stabilizer triples.
Its central compatibility preserves the character of $C$, which
is central in $X$ as well as in $\widehat H$.

For a direct product with an abelian group, a character
$\chi\otimes\nu$ has defect $D\times C_p$ and height zero
exactly when $\chi$ has defect $D$ and height zero.
Every target character above $\nu$ is uniquely $\psi\otimes\nu$.
Therefore define $\Pi$ by
\begin{equation}
 \widehat\Pi(\chi\otimes\nu)=\Pi(\chi)\otimes\nu.
\label{c3:solvable-shears:eq-4}
\end{equation}
Equation~\eqref{c3:solvable-shears:eq-4} is a bijection of the indicated sets, since the
central-$\nu$ fiber is preserved in both directions.
Pullback by $a_\mu$ multiplies $\chi\otimes\nu$ by
$\mu\otimes1$. The equivariance of $\widehat\Pi$ under these
actual automorphisms proves \eqref{c3:solvable-shears:eq-1}. If the conventional character
action uses inverse pullback, it gives the same conclusion with
$\mu^{-1}$, and hence \eqref{c3:solvable-shears:eq-1} for all $\mu$ as well.
The same equivariance gives $E$-equivariance.

To retain the block character-triple witnesses, restrict the
ambient stabilizer triples from $X$ to the subgroup
$(H\times C)\rtimes E$. In this subgroup the faithful central
factor character $\nu$ has the canonical extension which is
trivial on $H\rtimes E$. Tensor both paired projective
representations by its inverse. The common central factor $C$
then acts trivially on both sides. Quotient by $C$, using the
central quotient and restriction properties of block-isomorphic
triples in the same source, Sections 3--4. This leaves the desired
block-isomorphic stabilizer triples for $H$ and $\N_H(D)$.
The equality of blocks, their Brauer correspondence, and central
characters survives this common operation. Thus the extra twist
equivariance does not sacrifice the full block witnesses.
\end{proof}

\section{Linear and unitary groups}\label{c3:linear}
Write \(S_n^\epsilon(q)=\operatorname{SL}_n(q)\) if \(\epsilon=1\)
and \(\operatorname{SU}_n(q)\) if \(\epsilon=-1\), and use
\(K_n^\epsilon(q)\) for its GL or GU regular embedding. Throughout
\(3\nmid q\). The signed three-order
\(e_3=\operatorname{ord}_3(\epsilon q)\) is one or two. It must be
distinguished from \(\operatorname{ord}_3(q)\), which occurs in the
positive-field convention for \(d\)-split Levi subgroups.

The geometric assertion proved in this section includes the actual
standard group even when its simple central quotient has a larger
universal cover. An assertion about such a larger cover is made only
in Section~\ref{c3:covers}. The full regular family always means
\(\operatorname{Irr}(\widetilde G\mid\operatorname{Irr}_0(b))\);
its members can have positive height in \(\widetilde G\).

\subsection{Small geometric bases and the order of induction}
\label{c3:small-geometric}
The unipotent argument below is used in a simultaneous induction on
the natural dimension. At dimension $n$ its only dependence on an
all-block result in a smaller dimension is the $\SU_6(2)$ repair
in this subsection. We establish the unipotent inputs at dimension
$n$, then the strictly quasi-isolated inputs at dimension $n$, and
finally all blocks at dimension $n$. Both signs and all field sizes
are included at each step. In particular an assertion for
$\SU_5(2)$ used at the six-dimensional step has already been proved.

\begin{lemma}[Upward reconstruction through a central three-kernel]
\label{c3:upward-three}
Let $H\unlhd A$, let $Z\leq\Z(H)$ be an $A$-normal three-group,
and let $P\in\Syl_3(H)$. Set $\bar A=A/Z$, $\bar H=H/Z$ and
$\bar P=P/Z$. Let $M\leq H$ contain $\N_H(P)$ and be invariant
under $\N_A(P)$; put $B=M\N_A(P)$ and $\bar M=M/Z$.
Assume the paired quotient blocks have common full Sylow defect
$\bar P$. A block comparison between $\bar H$ and $\bar M$
in the quotient ambient pair $\bar A,B/Z$ inflates to a block
comparison between $H$ and $M$ on the families killing $Z$.
The lifted paired blocks have common full Sylow defect $P$.
This assertion is upward inflation; it asserts no
descent of an arbitrary comparison through $Z$.
\end{lemma}
\begin{proof}
The full inverse image of $\bar P$ is $P$, so
$\N_A(P)/Z=\N_{\bar A}(\bar P)$ and likewise for $H$.
Also $B/Z=\bar M\N_{\bar A}(\bar P)$. Central-three block
lifting inside the base groups $H,M$ gives the common full Sylow
defect $P$; centrality only in those bases suffices for this
ordinary block lifting statement.
Inflate the same two associated representations. Their factor
sets and base restrictions agree, and an element centralizing
$H$ maps into the quotient centralizer, so their common-scalar
condition holds upstairs. For every intermediate $J$ and every
three-prime normalized-trace test $x$ centralizing the indicated
Sylow defect, its image is a valid quotient test. The character
traces do not change. Moreover
\[
 |J|_{3'}=|J/Z|_{3'},\qquad
 |J\cap B|_{3'}=|(J\cap B)/Z|_{3'}.
\]
The associated auxiliary projective representations are the same
on the common quotient. Thus the two normalized trace expressions
upstairs are exactly the two quotient expressions. Theorem 4.4 of
\cite{NS14} proves their induced-block equality at every $J$.
The auxiliary inverse-factor-set representations are unchanged,
so the same calculation retains their entire tensor family as in
\cite[Lemma 3.11]{NS14}. Before a target refinement their target
is $M\N_J(P)$, not merely $\N_J(P)$. No lift of a downstairs
centralizer element, and no assertion that $Z$ is central in $A$,
is needed in this direction.
\end{proof}

\begin{lemma}[Maximal source in the actual geometric ambient]
\label{c3:maximal-geometric-source}
Let $H$ be a perfect standard type-A group, with simple central
quotient $S$, and suppose that its actual universal cover differs
from $H$ by a two-primary central kernel. The published maximal
theorem \cite[Theorems 1.1 and 6.1]{CS15} supplies, in every actual
regular/field/graph ambient $A$, a strong maximal-defect comparison
to an invariant proper subgroup $M$ containing $\N_H(P)$, with
all intermediate and regular covering fibres. Here the target
need not be a torus normalizer or the full normalizer.
\end{lemma}
\begin{proof}
By Lemma~\ref{common:perfect-central-ell}, all special height-zero
characters kill the central three-part. The original-condition
witnesses in the published theorem therefore already use the
corresponding character-kernel quotient. The two-primary kernel
from the universal cover to the standard group is handled by the
averaging-idempotent argument in
Lemma~\ref{common:central-quotient}; it may be permuted by outer
automorphisms. Reconstruct any central three-part upward by
Lemma~\ref{c3:upward-three}.

The automorphism image of the actual geometric ambient is a
subgroup of the full image used in the published theorem.
Restrict the witness to that image and apply
Theorem~\ref{common:butterfly}. Its inverse-image target is
$M\N_A(P)_\chi$: the kernel of the actual action centralizes
$H$, hence centralizes $P$, and the published target is
invariant under the defect stabilizer. These are precisely the
inverse-image and centralizer hypotheses of that theorem.
The paired representations are retained, rather than replaced by
unrelated extensions. Their associated-representation definition
and \cite[Lemma 3.11]{NS14} retain the entire tensor family,
including regular characters of positive height and every actual
norm relation. Its target at an intermediate regular group $J$
is $M\N_J(P)$. Only after the following refinement is it the
full normalizer family of Lemma~\ref{common:all-regular}.
\end{proof}

\begin{lemma}[The independent small-section list]
\label{c3:six-sections}
Let $M$ be a proper subgroup of $\SU_6(2)$ containing its centre.
Every nonabelian simple subgroup section of $M$ belongs to
\begin{equation}
\begin{gathered}
 A_5,A_6,A_7,A_8,\quad
 \operatorname{PSL}_2(7),\operatorname{PSL}_2(8),
 \operatorname{PSL}_2(11),\operatorname{PSL}_3(4),\\
 \operatorname{PSU}_3(3),\operatorname{PSU}_4(2),
 \operatorname{PSU}_4(3),\operatorname{PSU}_5(2),
 \Sp_6(2),M_{22}.
\end{gathered}                                                    \label{c3:six-list}
\end{equation}
Every entry has an independent original-iAM input at three,
except that the $\operatorname{PSU}_5(2)$ entry uses the preceding
five-dimensional induction step. For proper subgroups of
$\SU_4(2)$ the list reduces to $A_5,A_6$.
\end{lemma}
\begin{proof}
Work over an algebraically closed field of characteristic two.
The natural representation has degree six. The finite
simple-section bound, Lemma~\ref{common:section-degree}, gives
projective degree at most six for every section; no restriction
of scalars is made. A central soluble kernel introduces no new
nonabelian simple section. The order of every section divides
\begin{equation}
 |\operatorname{PSU}_6(2)|=2^{15}3^6\,5\,7\,11.                 \label{c3:six-order}
\end{equation}
Indeed $M/\Z(H)$ is proper in this simple quotient, so the
quotient itself is excluded even if $|M|$ exceeds its order.

For completeness, the degree and divisibility filter is as
follows. The defining-characteristic degree bounds in
\cite{Luebeck01} leave type A of natural dimension at most six,
type C of rank at most three, $G_2$, and Suzuki groups. Their
order formulae remove all field sizes except
\[
 \operatorname{PSL}_2(4),\operatorname{PSL}_2(8),
 \operatorname{PSL}_3(2),\operatorname{PSL}_3(4),
 \operatorname{PSL}_4(2),\operatorname{PSU}_4(2),
 \operatorname{PSU}_5(2),\operatorname{PSU}_6(2),\Sp_6(2).
\]
The nonsimple small groups give only the listed alternating or
$\operatorname{PSU}_3(3)$ identifications. For example
$G_2(4)$ requires the prime thirteen, $\Sp_4(4)$ requires
seventeen and $5^2$, $\operatorname{PSL}_5(2)$ requires
thirty-one, and the Suzuki group at eight requires thirteen.
Higher field exponents are bounded first by the two-part of
\eqref{c3:six-order}, and then eliminated by the same order
formulae.
Here is the complete finite exponent enumeration; $q=2^f$.
The rank parameter in the two linear rows is natural dimension.
\begin{center}
\begin{tabular}{lll}
\toprule Family & Necessary two-part bound & Survivors of divisibility\\
\midrule
$\operatorname{PSL}_r(q)$, $2\leq r\leq6$ &
$f r(r-1)/2\leq15$ & $(r,f)=(2,2),(2,3),(3,1),(3,2),(4,1)$\\
$\operatorname{PSU}_r(q)$, $3\leq r\leq6$ &
$f r(r-1)/2\leq15$ & $(r,f)=(4,1),(5,1),(6,1)$\\
$\Sp_{2r}(q)$, $r=2,3$ & $f r^2\leq15$ &
$(r,f)=(2,1),(3,1)$\\
$G_2(q)$ & $6f\leq15$ & $f=1$, with simple derived group\\
${}^2B_2(q)$, $f\geq3$ odd & $2f\leq15$ & none\\
\bottomrule
\end{tabular}
\end{center}
The unitary rank-two row is identical to the linear one; the
omitted $\SU_3(2)$ and $\SL_2(2)$ are soluble. In the two
nonsimple surviving rows take $\Sp_4(2)'=A_6$ and
$G_2(2)'=\operatorname{PSU}_3(3)$.
The exact integer divisibility checks and exponent bounds are
reproduced in Appendix~\ref{c3:computations}.

The complete cross-characteristic tables
\cite[Tables 2 and 3]{HM01} leave alternating $A_5$ through
$A_8$, the degree-at-most-six rank-one groups, and
$\operatorname{PSU}_3(3),\operatorname{PSU}_4(3),J_2,M_{22}$.
The rank-one order filter leaves only $5,7,8,9,11$; in particular
$\operatorname{PSL}_2(11)$, of projective degree five, is retained.
$J_2$ requires $5^2$ and is removed. The other table entries
have no degree-at-most-six characteristic-two representation.
This proves \eqref{c3:six-list}; repeating the filter with degree
four and order $2^6 3^4 5$ proves the last assertion.

The exact actual-cover inputs, independent of the six-dimensional
step, are recorded in the following table.
\begin{center}
\begin{tabular}{p{.30\textwidth}p{.61\textwidth}}
\toprule Section & Original condition on the actual universal cover\\
\midrule
$A_5,A_6,A_7,A_8$ & The entries $A_5,A_6,A_7$ in the actual-cover
table of \cite{Breuer}; for $A_8$, \cite[Corollary~8.3(a)]{Sp13}.\\

$\operatorname{PSL}_2(7),\operatorname{PSL}_2(8),
\operatorname{PSL}_2(11)$ & Cyclic three-defects
\cite{KS16}, including the complete cover.\\
$\operatorname{PSL}_3(4)$ & The independent maximal/central
cover argument of Theorem~\ref{c3:l3-thm}.\\
$\operatorname{PSU}_4(2)$ & Maximal theorem \cite{CS15}
and the independent defect census $(4,0,4)$ in
Appendix~\ref{c3:computations}.\\
$\operatorname{PSU}_3(3),\operatorname{PSU}_4(3)$ &
\cite{Humphreys71} gives full or zero defects on the standard
cover; \cite{CS15} handles full defects. The exceptional central
three-kernel at $\operatorname{PSU}_4(3)$ lifts zero defects to
central defects, with the identity comparison.\\
$\operatorname{PSU}_5(2)$ & The already completed
five-dimensional standard induction step; its standard cover is
the actual universal cover by \cite[Chapter 5, Table 1]{HHM15}.\\
$\Sp_6(2)$ & The full small-cover theorem \cite{SF14}.\\
$M_{22}$ & The primary all-Schur-cover, all-prime computation
\cite{Breuer}.\\
\bottomrule
\end{tabular}
\end{center}
No conclusion for a larger symplectic rank, and no input for the
current $\operatorname{PSU}_6(2)$, is used in this table.
\end{proof}

\begin{proposition}[Small standard groups in every geometric ambient]
\label{c3:small-standard}
The maximal-defect geometric inputs at
$\SL_3(4),\SL_4(2),\SU_4(2),\SU_6(2)$ retain actual
normalizers, all regular fibres and all intermediate block equations.
For the last group assume the all-block geometric theorem in natural
dimensions at most five. The nonsimple group $\SU_3(2)$ has the
identity actual-normalizer input in every induced ambient.
\end{proposition}
\begin{proof}
For the first three simple quotients the original condition on the
actual universal cover is independent: respectively
Theorem~\ref{c3:l3-thm}, the $A_8$ computation \cite{Breuer}, and
the maximal theorem \cite{CS15} with the defect census $(4,0,4)$.
Their remaining proper simple sections are the alternating and
rank-one entries just listed. Theorem~\ref{common:finite-reduction}
therefore applies to the standard group in its actual ambient.
The prime-to-three universal-cover kernels use averaging
idempotents; maximal characters kill the central three-part by
Lemma~\ref{common:perfect-central-ell}. The same quotient witness, and
upward reconstruction when needed, retain the complete family.

For $H=\SU_6(2)$ use
Lemma~\ref{c3:maximal-geometric-source}. Let $M$ be its proper
target. Apply Theorem~\ref{common:finite-reduction} with normal
base $M$ and actual ambient $M\N_A(P)$, not with ambient
$\N_A(P)$ alone. The subgroup $M$ is invariant under
$\N_A(P)$ and contains $\N_H(P)$, whence
\[
 \N_M(P)=\N_H(P),\qquad
 \N_{M\N_A(P)}(P)=\N_A(P).
\]
The preceding section list verifies every hypothesis of the finite
theorem without using the current six-dimensional result.
Theorem~\ref{common:target-refinement} composes its full block
comparison with the maximal source map. Now
Lemma~\ref{common:all-regular} retains the same associated
representations at all intermediate groups. In particular it
retains actual field/graph norms and positive-height regular
characters. For the strong three-central clause, start with the
already constructed original maximal witnesses on
$H/\Z(H)_3$. Every maximal character kills $\Z(H)_3$, by
Lemma~\ref{common:perfect-central-ell}. For a subgroup
$Z\leq\Z(H)_3$ reconstruct those quotient witnesses upward on
$H/Z$ with kernel $\Z(H)_3/Z$, and apply the same proper-target
refinement there. This constructs new quotient witnesses; it
does not descend the previously constructed comparison on $H$.

Finally $|\SU_3(2)|=216$ and its standard unitary matrix group has
a normal extraspecial Sylow subgroup of order twenty-seven; its
quotient has order eight. Thus every induced automorphism
normalizes this Sylow subgroup, and its actual normalizer is the
whole standard group. The identity map, with identical associated
representations, retains all regular fibres and norm relations.
The soluble rank-one groups use
Theorem~\ref{common:finite-reduction}; simple rank one uses the
cyclic correspondence and the same finite theorem in the induced
ambient. This proves all the small inputs asserted.
\end{proof}

\subsection{Unipotent sources and the signed linear case}\label{c3:a-unipotent}
When \(e_3=1\), all unipotent blocks of \(K_n^\epsilon(q)\) are
principal. For an actual standard universal cover, the raw construction
in \cite[Section 5, Propositions 5.1--5.4]{CS15}, together with
its criterion in Theorem 4.1, gives the strong special-linear
source correspondence. Its construction
retains every character above the special height-zero set and every
regular quotient twist. In the generic toral case the source target is
the torus normalizer. The exceptional case \(n=3\) and
\(v_3(q-\epsilon)=1\) uses the critical correspondence in the same
published proof. The latter retains the three constituents of the
regular character with eigenvalue labels \(1,\zeta,\zeta^2\); its
regular degree has one additional factor of three. Consequently a
correspondence only on regular height-zero characters would be
insufficient.

The nonuniversal small standard groups use
Proposition~\ref{c3:small-standard}, at the indicated induction
dimension. That proposition refines the original theorem's allowed
target; it does not assert that the published maximal theorem alone
already has a geometric toral target. Prime-to-three kernels use the
invariant averaging idempotent, whereas three-central witnesses are
constructed upward from the literal simple-quotient witnesses.
The soluble and cyclic boundaries were treated in the same proposition.
\subsection{The determinant toral normalizer}
\label{c3:augment}
\begin{proposition}[Central-Sylow enlargement of normal-base recognition]
Suppose $(A,N,\theta)\geq_c(B,M,\theta')$, $A=NB$,
$M=N\cap B$, and $V\leq M$ is a normal abelian
$p$-subgroup of $A$. Suppose
\begin{equation}
 \C_A(V)=U\C_A(N),\qquad
 U\in\operatorname{Syl}_p(\C_A(V)),\qquad
 U\leq\Z(\C_A(V)).                               \label{c3:augment:eq-1}
\end{equation}
Assume the paired blocks have a common defect group
$D\leq M$ and $\N_N(D)\leq M$. Then the same
associated representations give
$(A,N,\theta)\geq_b(B,M,\theta')$.
\end{proposition}
\begin{proof}
Because $U$ is a central Sylow subgroup, its complement
in $\C_A(V)$ is a unique normal $p'$-Hall subgroup $R$.
For example, Schur--Zassenhaus gives a complement and
conjugacy of complements by $U$; centrality makes it
unique. Since $\C_A(V)/\C_A(N)$ is a $p$-group,
$R\leq\C_A(N)$. The centrality of $U$ gives the
actual direct product $\C_A(V)=U\times R$.

For every $N\leq J\leq A$, primary components of
an element of $J\cap(U\times R)$ remain in $J$:
they are powers of that element. Consequently
\begin{equation}
 \C_J(V)=(U\cap J)\C_J(N).                       \label{c3:augment:eq-2}
\end{equation}
The group $U\cap J$ is \emph{central} in
$\C_J(V)$; it therefore has the legitimate central-$p$
block quotient correspondence. The central triple
condition makes the paired ordinary representations
on $\C_J(N)$ positive multiples of the same genuine
representation. Their modular restrictions cover
the same blocks there. Every ordinary representation
of the central $p$-group $U\cap J$ reduces to trivial
composition factors, so \eqref{c3:augment:eq-2} gives the same block
support on $\C_J(V)$.

Use the normal-$V$ Brauer recognition lemma:
the identity
$\Phi(z)=\Phi(\operatorname{Br}_V(z))$ modulo the
nilpotent $V$-augmentation ideal makes the Brauer
map injective on central idempotents. A common
centralizer block recognizes the same induced
block for $J$ and $J\cap B$. The common-defect
and normalizer conditions make induction defined.
Thus the full block equality holds for every
intermediate $J$ and every paired character.
\end{proof}

\paragraph{Actual determinant toral model.}
Let $S=\mathrm{SL}_e^\epsilon(q)$ with
$3\mid q-\epsilon$, $e\geq3$, and put
$a=v_3(q-\epsilon)$. In the principal toral
normalizer remove the normal three-prime torus
$T_{\rm det,3'}$ before using the finite model.
Its base group is
\begin{equation}
 N=V_{\rm det}\rtimes\mathfrak S_e,
 \quad V_{\rm full}=(\mathbb Z/3^a)^e,
 \quad V_{\rm det}=\{(z_i):\sum_i z_i=0\}.        \label{c3:augment:eq-3}
\end{equation}
The permutation representatives are the actual
determinant-one monomial lifts; their two-primary
kernel disappears in the removed torus. Adapted
fields and graphs fix those representatives and
act on $V_{\rm full}$ by the uniform scalar
$r=\pm p^j$. The regular diagonal three-group
is the actual $U=V_{\rm full}$ in this ambient.
Remaining regular diagonal three-prime elements
centralize \eqref{c3:augment:eq-3}, since their commutators with
the permutation representatives lie in the
removed determinant-three-prime torus.

If a permutation $w$ and a uniform unit $r$
fix $V_{\rm det}$ pointwise, they fix each
$e_i-e_j$. Hence $w$ preserves every unordered
pair $\{i,j\}$. For $e\geq3$ this forces $w=1$;
then $r(e_i-e_j)=e_i-e_j$ forces $r=1$
modulo $3^a$. Thus the same element fixes
$V_{\rm full}$ pointwise. In particular
\begin{equation}
 \C_A(V_{\rm det})=V_{\rm full}\C_A(N),
 \qquad V_{\rm full}\leq\Z(\C_A(V_{\rm det})).   \label{c3:augment:eq-4}
\end{equation}

The external field/graph kernel in \eqref{c3:augment:eq-4} is
three-prime. Indeed, if $q=p^f$ and
$d_0=\operatorname{ord}_3(p)$, LTE gives
\[
 v_3(p^{d_0 t}-1)=v_3(p^{d_0}-1)+v_3(t).
\]
For the actual linear field group, and for the
unitary order-$2f$ field group, the scalar image
modulo $3^a$ therefore contains its entire Sylow
three-subgroup. Graph inversion changes only
the two-part. Its kernel has no three-part.
Every remaining regular diagonal three-element
already lies in $V_{\rm full}$. Therefore
$V_{\rm full}$ is exactly the central Sylow
three-subgroup of the centralizer in \eqref{c3:augment:eq-4}.
This proves every hypothesis of \eqref{c3:augment:eq-1} in the
actual plain diagonal/field/graph ambient.

No auxiliary determinant shear cover is inserted
in this calculation: a pure three-primary shear
would centralize $N$ but act on $V_{\rm full}$
through its added central factor. The present
application is the actual automorphism stabilizer
of the SL toral base. Later regular lifts use
the separately common-cover Butterfly
construction at the global source level.

\paragraph{The actual principal SL full normalizer.}
The normal abelian subgroup $V_{\rm det}$ is
self-centralizing in \eqref{c3:augment:eq-3}. Thus \eqref{c3:augment:eq-3} and its
Sylow normalizer have unique three-blocks.
Rossi's ordinary McKay central-triple theorem
gives the actual $\geq_c$ map to that normalizer;
the proposition proves its complete $\geq_b$
clause even with diagonal-three automorphisms.
Inflating the principal toral fiber uses the
exact normalizer quotient
\begin{equation}
 \N_{N_S(T)}(D)/\C_{T_{\rm det,3'}}(D)
   \cong \N_{N}(\overline D),                   \label{c3:augment:eq-5}
\end{equation}
and Proposition~\ref{c3:trace-inflation}. Its two kernels are
$T_{\rm det,3'}$ on the source and
$\C_{T_{\rm det,3'}}(D)$ on the target. The normalized-trace
proof applies despite this inequality of kernels: their orders
are congruent modulo three by the $D$-orbit decomposition.
Sylow conjugacy in $T_{\rm det,3'}D$ proves \eqref{c3:augment:eq-5}.

\paragraph{Three-central kernels and the full strong quotient clause.}
Let $Z\leq\Z(S)_3$ and work on the principal fiber
that kills $Z$. For $e\geq4$, the pointwise-centralizer
calculation also holds on $V_{\rm det}/Z$. Indeed,
the difference between the images of $e_i-e_j$
under $wr$ and under the identity has support
at most four. A nonzero scalar in $Z$ has support
on all $e$ coordinates. For $e>4$ this forces
the difference to vanish before quotienting;
for $e=4$ there is no three-central scalar kernel.
Thus $w=1$ and $r=1$ again, and the full-base
central Sylow subgroup remains central in this
centralizer. Apply the same central-Sylow
recognition argument to the quotient fiber,
retaining every intermediate inertia map.

The global maximal source on this quotient is obtained from
the literal character-kernel witnesses of \cite[Section 4]{CS15}:
for a character killing $Z$, its witness base is
$S/(\ker\chi\cap\Z(S))$, and it is reconstructed upward on
$S/Z$ if the central kernel is larger than $Z$. The local
comparison is the fresh quotient recognition just constructed,
not a deflation of the old block comparison. Compose the two
comparisons on $S/Z$. Every auxiliary character above the base
kills the remaining central kernel, so its associated ordinary
representation factors through its actual character quotient.
Inflation of these quotient witnesses preserves the common
scalars and factor sets; the one-way upward domination statement
\cite[Proposition 2.4(a)]{NS14} preserves the induced-block
equality. No unrestricted downward block comparison through a
three-kernel is used. For $e=3$ the generic toral
quotient is solvable and has the solvable descent; the critical case uses the
known six/ten source. Hence the central-kernel
principal fibers retain the complete strong
clause as well.

For a standard universal cover in the generic toral source
case, compose this full-normalizer local map with the strong
\cite[Section 5]{CS15} principal maximal-defect map
$S\longrightarrow N_S(T)$. The result is a
strong map to the \emph{actual} $\N_S(D)$,
retaining the complete compatible inertia
character-triple maps. It consequently retains
positive-height regular fibers above base
height-zero characters as well.

For the nonuniversal small standard groups,
Proposition~\ref{c3:small-standard} already constructs the
actual-normalizer comparison by proper-target refinement.
No first map to $N_S(T)$ is assumed for those groups.

The critical $(e,a)=(3,1)$ principal source
already targets $\N_S(D)$ by \cite{CS15}'s six/ten
construction and is treated with that map.
Rank two has cyclic defect and its toral
normalizer is already the full Sylow normalizer.
Rank one is an identity case. The rank-two
swap/graph cancellation is therefore not read
into the augmentation calculation \eqref{c3:augment:eq-4}.

\subsection{The signed nonlinear global source}\label{c3:nonlinear-source}
Assume \(e_3=2\), so \(K_n^\epsilon(q)/S_n^\epsilon(q)\) has
three-prime order. A unipotent block has a two-core partition
\(\kappa\) of size \(c\), with \(n=c+2w\).
The prime-independent extension-map and Harish--Chandra statements
\cite[Theorem 1.2, Theorem 5.2 and Proposition 5.5]{A19} apply
to its single-\(d\) cuspidal ancestor. We now verify the block and
height clauses at three, which are not supplied by the later
prime-restricted whole-family theorem.

Let \(Q\) be the Sylow three-subgroup of the ancestor's central torus.
Its independent inverse weights on each paired coordinate and zero
weights on the \(c\)-space give
\(\mathrm C_{\widetilde G}(Q)=\widetilde L\) as actual finite
centralizers. Enguehard's canonical-pair theorem
\cite[Propositions 2.1.6--2.1.7 and 2.1.11]{Eng13} therefore gives
the actual induction block and its Brauer pair. The central-twist
statement \cite[Proposition 2.3.6]{Eng13} gives the same pair for
every central three-power parameter.
For every relative label \(\eta\), the generic degree theorem
\cite[Theorem 4.2]{Malle07} and Lemma~\ref{c3:cyclotomic} give
\[
 v_3D_\eta(q)=v_3\eta(1)-v_3|W|.
\]
This is exactly the local Clifford degree valuation. The containment for height-zero characters of unipotent blocks in the
series supported on the dual Levi center \cite[Theorem 5.2]{A19} applies to
classical groups at three. Thus the global and local parameter sets
are exactly the required height-zero sets, rather than their
unipotent subfamilies. The published global labeling and the
twist-compatible extension map act by the same permutation of
these tuples, including determinant signs on permutation lifts.

For every intermediate \(S\leq J\leq\widetilde G\), covering defects
are shared because \(\widetilde G/S\) is three-prime. Its centralizer
lies in the actual ancestor. A positive-weight \(\mathrm{GL}_1(q^2)\)
factor has a determinant norm of exponent one, hence the centralizer
of the algebraic ancestor maps onto \(\widetilde G/S\).
The finite class-sum argument \cite[Proposition 5.2]{CS15} proves
that every \(J\)-block over the selected \(S\)-block is
\(\widetilde G\)-stable: the centralizer of its three-regular defect
centralizer, together with \(S\), is the whole \(\widetilde G\).
This checks the all-intermediate condition, not just stability at
the top regular embedding. The extension, block, central-character,
and global labeling clauses in \cite[Theorem 2.4]{A19} now provide
the strong global-to-ancestor map. Weight zero is defect zero.
The following detailed local descent makes the target the actual
defect normalizer.
\subsection{The two-core residue and local descent}
\label{c3:twocore}
\paragraph{The actual Levi and its normalizer.}
Let $K=\mathrm{GL}_n^\epsilon(Q)$, $3\nmid Q$, and
$x=\epsilon Q\equiv-1\pmod3$. Write $n=c+2w$, where a
unipotent three-block is labelled by a two-core partition
$\kappa$ of size $c$. Its unipotent two-cuspidal Levi is
\[
 R\times T,\qquad
 R=\mathrm{GL}_c^\epsilon(Q),\quad
 T=(\mathbb F_{Q^2}^{\times})^w.
\]
Its actual finite normalizer is
\begin{equation}
 M=R\times J,\qquad
 J=T\rtimes (C_2\wr\mathfrak S_w).                 \label{c3:twocore:eq-1}
\end{equation}
For $\epsilon=1$, a pair is the natural two-dimensional
$\mathbb F_Q$-space $\mathbb F_{Q^2}$, its torus is
multiplication by $\alpha$, and the involution is
$\alpha\mapsto\alpha^Q$. For $\epsilon=-1$, take a
hyperbolic Hermitian pair, with torus matrices
$\operatorname{diag}(\alpha,\alpha^{-Q})$; exchange of
the two basis vectors sends $\alpha$ to $\alpha^{-Q}$.
The pair exchanges have order two and commute on
different pairs. Pair permutations give exactly \eqref{c3:twocore:eq-1}.
The residual $c$-space commutes with this entire group.

Equivalently use the diagonal algebraic torus with
Frobenius $vF$, where $v$ exchanges the two positions in
each pair. Its relative permutation group centralizes
$v$ and has prime-field permutation lifts. Pure field
automorphisms fix these lifts, and inverse-transpose
fixes permutation matrices as well. This is the rational
model for the actual adapted field/graph stabilizer;
transport back by Lang conjugation changes its action
only by the actual inner adjustment. On $T_3$ these
automorphisms act by uniform powers.

Put $a=v_3(Q^2-1)$ and $V=T_3=(C_{3^a})^w$.
Each pair exchange acts on $V$ by $x=-1$ modulo
$3^a$ (the exponent is $Q$ or $-Q$ respectively).
After quotienting by the normal three-prime torus,
\begin{equation}
 H=J/T_{3'}=V\rtimes(C_2\wr\mathfrak S_w).        \label{c3:twocore:eq-2}
\end{equation}
This is a faithful signed-permutation action. The
normal-base centralizer calculation in the toral block-upgrade certificate applies to \eqref{c3:twocore:eq-2}.

\paragraph{The residual character really has defect zero.}
Let $\lambda=\lambda_\kappa\in\Irr(R)$ be the unipotent
character labelled by $\kappa$. Every hook length of a
two-core is odd. The signed hook formula gives
\begin{equation}
 \lambda(1)=Q^{u(\kappa)}
 \frac{\prod_{i=1}^{c}(Q^i-\epsilon^i)}
      {\prod_{h\in\operatorname{Hooks}(\kappa)}
          (Q^h-\epsilon^h)}
 \quad\text{up to an overall sign}.               \label{c3:twocore:eq-3}
\end{equation}
No denominator in \eqref{c3:twocore:eq-3} is divisible by three, since
$x\equiv-1\pmod3$ and every $h$ is odd. Thus
\begin{equation}
 v_3\lambda(1)=v_3|R|,\qquad |\Z(R)|_3=1.        \label{c3:twocore:eq-4}
\end{equation}
The residual block is defect zero; its sole ordinary
character is $\lambda$. This argument does not treat
$R$ as a central quotient or discard its actual
noncentral representation.

Fields and graphs fix unipotent partition labels.
\cite[Theorem~3.21]{Sp25} supplies a genuine extension of
$\lambda$ to its actual regular semilinear stabilizer.
For equal residual factors, tensor these representations
and use the genuine tensor-flip operators for compatible
factor permutations. The resulting residual operators
are the same globally and locally.

\begin{lemma}[Tensoring a common defect-zero residual factor]
Let $M=R\times J$, let $A$ normalize both direct factors,
and suppose $\lambda\in\Irr(R)$ is $A$-invariant,
has defect zero, and has a genuine extension to $A$
which is trivial on $J$. Let $D\in\operatorname{Syl}_3(J)$.
Suppose a block ordering on the toral quotient gives
matched associated representations for
$\psi\in\Irr_{3'}(J)$ and
$\psi'\in\Irr_{3'}(\N_J(D))$, with local ambient the
preimage of the quotient Sylow normalizer. Then tensoring
both representations by the same residual extension gives
the full block ordering for
$\lambda\otimes\psi$ and $\lambda\otimes\psi'$ on
$M$ and $R\times\N_J(D)$.
\end{lemma}
\begin{proof}
The factor sets still match because the residual
representation is genuine. The common centralizer
scalars match: on the centralizer of $M$, the residual
matrix is scalar by irreducibility on $R$, and it is
the same scalar on both sides.
Both blocks have defect $D$, by \eqref{c3:twocore:eq-4}, and their
characters have height zero. The required normalizer
containment is the actual identity
\begin{equation}
                 \N_M(D)=R\times\N_J(D).         \label{c3:twocore:eq-5}
\end{equation}
For a three-prime local element $y$ centralizing $D$,
its quotient is a three-prime toral trace-test element.
Apply \cite[Theorem~4.4]{NS14} in the quotient. Multiply BOTH
normalized trace equations by the same local integer
\begin{equation}
       \frac{|R|_{3'}\operatorname{tr}\widehat\lambda(y)}
            {\lambda(1)_{3'}}.                   \label{c3:twocore:eq-6}
\end{equation}
The denominator in \eqref{c3:twocore:eq-6} is a three-prime integer.
Since trace of a tensor product is the product of
the traces, the resulting equations are exactly
the \cite{NS14} trace equations for $M$ and \eqref{c3:twocore:eq-5}.
The height-zero denominators are the three-prime
parts of the character degrees; no false assumption
$3\nmid\lambda(1)$ is used. The theorem proves the
full block clause for every intermediate subgroup.
\end{proof}

\paragraph{Application to the actual toral local group.}
Rossi's ordinary McKay central-triple theorem gives
the correspondence on \eqref{c3:twocore:eq-2}, in the actual adapted
field/graph and factor-permutation ambient. The normal-$V$ theorem upgrades it to a block ordering.
The toral quotient and its local normalizer have
unique three-blocks, because $V$ is normal and
$\C_H(V)=V$. The lift back to $J$ uses the precise
normalizer quotient
\begin{equation}
 \N_J(D)/\C_{T_{3'}}(D)\cong\N_H(\overline D),   \label{c3:twocore:eq-7}
\end{equation}
and the normal-prime-to-$p$ trace
inflation in
Section~\ref{c3:inflation}.
The global kernel $T_{3'}$ and local kernel
$\C_{T_{3'}}(D)$ have congruent orders modulo three,
which is the missing unequal-kernel witness argument.
Apply the
lemma with the same genuine residual extension to
obtain the actual local $M\longrightarrow\N_M(D)$
correspondence.

All determinant twists here have three-prime order,
since $3\nmid Q-\epsilon$. A nontrivial twist changes
the central three-prime semisimple parameter of a
unipotent regular block. Its uniform scalar block
label is therefore free. Full compound witnesses for
a central color vector are obtained by conjugating
the entire unipotent stabilizer relation with the
corresponding shear on the one common central cover.
No arbitrary determinant shear is inserted into the
principal normal-$V$ centralizer calculation.

\begin{proposition}\label{c3:a-unip-thm}
Every unipotent three-block of every actual standard
\(S_n^\epsilon(q)\) has a strong geometric correspondence at its
full defect normalizer. It retains all regular, field, graph,
and intermediate character fibers, also after killing a selected
central kernel.
\end{proposition}
\begin{proof}
For the small standard groups in
Proposition~\ref{c3:small-standard}, use its actual-normalizer
construction directly. Their positive-defect unipotent inputs are
maximal, and any remaining weight-zero input is defect zero.
In signed order one compose the published maximal source with
the determinant normalizer construction above, using the critical
rank-three source in its exceptional case. In signed order two
compose the preceding global correspondence with the two-core
residual tensor descent. The regular determinant quotient is
three-prime. Every nontrivial determinant twist changes the central
three-prime semisimple parameter of its regular unipotent block;
there are consequently no selftwists in that quotient. Regular
restriction is irreducible, and all special height-zero characters
have exactly the retained regular fibers. Common genuine residual
operators, factor sets, central scalars and normalized traces were
kept at every stage. The trace inflation lemma is reapplied on each
required actual central quotient. This proves the strong version,
including positive-height regular characters in the signed linear
case.
\end{proof}
\subsection{Disconnected centralizers and well-founded rank descent}
\label{c3:linear-induction}
Put $S_n^\epsilon(q)=\mathrm{SL}_n^\epsilon(q)$,
$\epsilon\in\{1,-1\}$ and $3\nmid q$.
The induction assertion $\mathcal P(n)$ is geometric:
every strictly quasi-isolated three-block of the actual
standard group has a height-zero map to its actual
$\N_{S_n^\epsilon(q)}(D)$ with strong block character
triples in the actual regular, field and graph ambient.
Retain all compatible intermediate-inertia maps, including
their central-kernel versions. This assertion ranges over
both signs and all field sizes simultaneously.
It does not assert anything about faithful blocks of an
exceptional abstract universal cover.

The quasi-isolated reduction is \cite{Ruh21}; its connected-derived,
normal-extension and DGN ingredients are those of \cite{Ruh20}.
The proof labels used below distinguish prime-free
constructions from the source's later $\ell\geq5$
whole-family theorem. That later theorem is not invoked
at three.

\paragraph{Induction bases and isolated blocks.}
The rank-one cyclic or soluble geometric inputs start the induction.
At dimension $n$, first construct the unipotent input of
Proposition~\ref{c3:a-unip-thm}. Its exceptional six-dimensional
repair uses only the preceding five-dimensional all-block assertion,
as specified in Section~\ref{c3:small-geometric}. Then the following
rank descent constructs the strictly quasi-isolated inputs in dimension
$n$, and the final proper-Levi reduction constructs all blocks in
dimension $n$. This is a simultaneous induction, rather than an
independent all-rank unipotent theorem being used as an induction base.
Thus the lower-rank induction does not identify a small
standard group with an exceptional universal cover.
For every $n$, the isolated type-A semisimple label is
central in the adjoint dual and hence is $1$.
Its unipotent input is already available in both signed
three-orders. In signed order one the \cite{CS15} principal
source, the critical six/ten map and the central-Sylow
repair in Section~\ref{c3:augment}
give the actual full Sylow normalizer. In signed order
two use Section~\ref{c3:nonlinear-source} and the
actual residual two-core construction in
Section~\ref{c3:twocore}.
The residual is genuinely defect zero; the full signed
toral base uses the normal-base block upgrade.
The unequal-kernel inflation step is now supplied by
Section~\ref{c3:inflation},
with kernels $K$ and $C_K(D)$, rather than incorrectly
putting $K$ in the actual defect normalizer.
Tensoring the same residual representation and retaining
the source inertia maps gives all regular covering fibers.

\begin{lemma}[The actual rank descent and lower labels]
Let $s$ be a nonidentity strictly quasi-isolated semisimple
three-prime parameter for $S_n^\epsilon(q)$, and let
$m=|A(s)|$. For any prime divisor $r$ of $m$, \cite{Ruh21}'s
6.2 Levi $\mathbf L'$ has
$N'/L'=C_r$ and proper derived components of dimension
$h=n/r<n$. The rational derived-factor parameters
below every block of $L'$ in the $s$-series are strictly
quasi-isolated three-prime parameters in those lower
dimensions.
\end{lemma}
\begin{proof}
\cite{Ruh21} 5.2 and 5.3, together with
the type-A spectral classification, give
\[
 t_m=(1,\zeta,\ldots,\zeta^{m-1})\otimes I_e,
 \qquad n=me,\qquad m\mid q-\epsilon,
 \qquad 3\nmid m.
\]
Here $\zeta$ is a primitive $m$th root. The rational
type is $w=v_m^i$ in the unpinned signed Frobenius model.
In the source's prime-order construction the enlarged
Levi groups the spectral positions $j$ according to
$j\pmod r$. Each group has dimension $h=n/r$ and
internal spectral list
\[
 \zeta^a(1,\zeta^r,\ldots,(\zeta^r)^{m/r-1})
                         \otimes I_e.
\]
Projection to the adjoint derived factor removes the
scalar $\zeta^a$, leaving precisely $t_{m/r}$.
The Frobenius cycles on the $r$ groups have length
$c=1$ or $r$. On a selected rational factor $F^c$
acts through an internal cyclic spectral shift and
the signed field $\epsilon^c q^c$. Since
$\epsilon q\equiv1\pmod m$, its action on the
internal component group $C_{m/r}$ is trivial.
Lang surjectivity on the connected centralizer supplies
rational representatives of all these components.
Their cyclic action is transitive on the internal
equal-multiplicity root spaces, so the rational plus
connected centralizer is not contained in a proper
Levi. This proves strict quasi-isolation.
The central projection is dual to the inclusion of
the simply connected derived group, so the blocks
below the $s$-series have precisely these adjoint
factor parameters, as in the source's
3.7 proof. Their orders divide the
three-prime order of $s$.
\end{proof}

\paragraph{The full actual action on the derived factors.}
Assume $\mathcal P(h)$ for $h<n$.
Let $c_1$ be a block of $L'$ below the geometric
correspondent of a current block $b$ of $S_n^\epsilon(q)$,
and choose $c_0$ below $c_1$ in
$L_0=[\mathbf L',\mathbf L']^F$.
The lemma gives the lower-rank inputs for all its
rational factors. The actual $N'$ action permutes the
algebraic $h$-spaces; its restriction to a rational
factor is an inner-diagonal action, possibly composed
with a field action from a rational cycle. The actual
field/graph ambient adds the corresponding field
powers and inverse-transpose operations. Thus this
action lies in the product of the geometric factor
automorphism groups with their factor permutations.

Choose one lower map per geometric block orbit and
transport the entire associated-representation family
to its other factors. The direct and wreath product
proof of \cite[Proposition 3.8]{Ruh20}, using
\cite[Theorems 2.18, 2.21 and 4.6]{Sp18}, gives a tensor
map on $c_0$ under that full actual action. The maps
include every character-inertia subgroup; equal
characters use the genuine tensor-permutation
operators. Restrict its product ambient to the
actual $N'$ and regular/field/graph stabilizer by
the Butterfly theorem. Mere equivariance under
connected regular conjugation is not substituted
for this full permutation action.

Choose $D_0=D\cap L_0$ for the actual defect $D$
of $c_1$. For noncentral $D_0$ the normal-extension
construction gives the map to $\N_{L'}(D_0)$.
Proposition 3.10 of \cite{Ruh20} then gives the map to
$\N_{L'}(D)$, with its actual block and all retained
character-triple maps. If $D_0$ is central, it is
central in $L'$ because $Z(L_0)\leq Z(L')$.
Use the identity on the central-defect derived
block and the same DGN construction on
$L_0D$, whose quotient by $L_0$ is a three-group,
then normal extension. The intersections and
covered central-defect blocks in that construction
are retained explicitly. No unrestricted DGN
assertion for arbitrary blocks is needed.
In both cases the output is at the actual
$\N_{L'}(D)$; no equality between that group and
$\N_{L'}(D_0)$ is assumed.

\paragraph{Prime-index block inertia and the disconnected map.}
Put $T=N'$ in signed order two, and use exactly
\cite{Ruh21} 10.3 in signed order one.
Then $T=L'$ or $N'$, with the source's chosen
covering block $\hat c$. Since $r\neq3$, every
covering block has the same actual defect as its
covered inertia block, chosen inside $L'$.

If $c_1$ is stable, apply the blockwise normal
extension theorem in the actual block stabilizer
to the just-constructed full $L'$ family.
If it moves, its inertia in $N'$ is $L'$.
Use Fong--Reynolds on $c_1$ and its Brauer
correspondent, and \cite[Theorem~3.14]{NS14} on irreducible
induction, with the following actual groups.
Write $N=T$, let $\theta_1$ be the unique
$c_1$-constituent of $\chi\in\Irr_0(T,\hat c)$,
and let $\psi_1$ be its connected local image.
Put
\[
 \chi=\operatorname{Ind}_{L'}^T\theta_1,
 \quad M=\N_T(D),\quad M_1=\N_{L'}(D),
 \quad \psi=\operatorname{Ind}_{M_1}^M\psi_1.
\]
The local block inertia is $M_1$: if an element
of $M$ outside $L'$ fixed its correspondent,
the equivariant inverse connected map would
fix $c_1$, contradicting its global inertia.
Hence the local induction is also irreducible
Fong--Reynolds induction. Its index can be
$r$; it is not silently replaced by the identity.
In the actual ambient $X$ define
\[
 G=X_\chi,\quad H=\N_G(D)_\psi,
 \quad G_1=G_{\theta_1},\quad H_1=H\cap G_1,
 \quad N_1=L'.
\]
Clifford theory and equivariance give the exact
identities
\[
 G=NG_1=NH,\qquad H=MH_1,\qquad
 N\cap G_1=N_1,\qquad M\cap G_1=M_1.
\]
The equality $G=NH$ uses the defect-aware
orbit statement \cite[Proposition~2.5(f)]{NS14}.
Defect Frattini takes $x\in G$ into
$\N_G(D)$ after multiplication by $N$.
Its conjugate of $\theta_1$ is a Clifford
constituent whose block has the same defect
$D$. Proposition 2.5(f) therefore makes it
$M=\N_T(D)$-conjugate to $\theta_1$.
The equivariant connected family then makes
$\operatorname{Ind}_{M_1}^M\psi_1$ invariant
under that element of $\N_G(D)$. Thus
$H=\N_G(D)$ and $G=NH$ indeed hold.
For $H=MH_1$, an element of $H$ permutes the
$M$-conjugates of $\psi_1$; compensate by an
element of $M$ to fix $\psi_1$. The equivariant
connected correspondence then fixes $\theta_1$.
Thus both the global and local intermediate
Clifford-induction bijections required by
\cite[Theorem~3.14]{NS14} hold, from $Y\cap G_1$ to
$Y$ and from $Y\cap H_1$ to $Y\cap H$,
for every $N\leq Y\leq G$.
Both induction indices divide $r$ and are
three-prime; all relevant defects are $D$,
so the two height differences are zero.
The theorem's retained compatible maps
give the disconnected family
\[
 \varphi:\Irr_0(T,\hat c)\longrightarrow
          \Irr_0(\N_T(D),\hat C_D)
\]
with strong triples under the actual block
stabilizer in $\mathcal N$.
At $T=L'$ use the connected family directly.
Orbit transport supplies the family on every
conjugate block when the regular group moves
the chosen block.

\paragraph{Every regular covering character.}
Retain the isomorphism $\sigma_J^{(\theta)}$
for every $\theta\in\Irr_0(\hat c)$ and every
intermediate character inertia $J$.
Apply it to every character of
$\widetilde T_\theta$ above $\theta$ and induce
to the actual regular local group. The
Clifford correspondent construction is exactly
\cite[Lemma 3.13]{Ruh20} and the all-regular-fiber
family construction in Lemma~\ref{common:all-regular}.
It yields
\[
 \widetilde\varphi:
 \Irr(\widetilde T\mid\Irr_0(\hat c))
 \longrightarrow
 \Irr(\N_{\widetilde T}(D)\mid\Irr_0(\hat C_D)).
\]
For each character inertia, defect conjugacy
and the exact identities above identify its
quotient with the corresponding actual local
character-inertia quotient. One does not need
the blanket equation
$\widetilde T=T\N_{\widetilde T}(D)$ when
the chosen block is moved. Apply the source's
character-transversal and Clifford-induction
construction in Lemma 3.13 of \cite{Ruh20} to these
actual inertia quotients. It assembles all regular
covering fibers. Positive-height regular
characters above height-zero special characters
are included.
The same quotient projective representation
and same central scalar give linear-twist and
automorphism equivariance, central-character
preservation, arbitrary-subgroup extension
transfer, and the block equality for every
actual Clifford correspondent. These are the
source clauses(i)--(iii), rather than a count
of the fibers. Its construction uses the full
actual inertia; it does not require the defect
to be Sylow in the enlarged Levi.

\paragraph{The local geometric extension: two different mechanisms.}
In signed global order two,
$3\nmid |H^1(F,Z(\mathbf G))|$ because
$3\nmid q-\epsilon$. The \cite{Ruh21} theorem
8.3 applies with
$Q=D$. If $\mathbf L'$ is not $1$-split,
the actual quotient $\mathcal N/\widetilde L'$
is abelian by 6.11 and
6.13; the alternative hypothesis
in 8.2 suffices.

If $\mathbf L'$ is $1$-split, use instead
the first paragraph of the proof of
8.3: $M'$ is an
$\ell$-permutation module and
$\mathcal C'=M'$. Its global almost-extension
to the Hall three-prime actual ambient has a
Brauer image at $\Delta D$; the unique
permutation lift gives the local almost-extension.
This argument works even if a nonconstant
two-core vector is moved by $N'/L'$ and the
defect is not $L'$-conjugate under that group.
No equation
$\N_{\widetilde N'}(D)\widetilde L'=
\widetilde N'$ is assumed in this branch.

In signed global order one, the source's
minimal $L$ has principal central-semiparameter
blocks and $D$ is its actual Sylow three-subgroup.
The geometric equivalence identifies it with
the defect of $b$ and $\hat c$. The Frattini
factorization in the paragraph immediately
before 10.4 therefore applies
to this $D$; use $Q=D$, exactly as in that
paragraph. No smaller toral subgroup is used.

\begin{proposition}[Standard type-A conclusion]\label{c3:standard-a}
The assertions $\mathcal P(n)$ hold by rank
induction for all $n$. The localized connected
proper-Levi reduction then gives every standard
type-A three-block a strong actual full-defect
normalizer map in its geometric ambient.
When the standard group is the universal cover
of its simple central quotient, these maps
prove iAM for all its three-blocks.
\end{proposition}
\begin{proof}
The bounded and unipotent inputs start the
induction. Every nonisolated strict parameter
has the proper rank descent of the lemma;
the lower strictly quasi-isolated maps give
the actual derived, connected and disconnected
families above, with all regular fibers.
For signed order two use \cite{Ruh21} 9.2,
whose numerical hypothesis
$3\nmid2|H^1(F,Z(\mathbf G))|$ holds.
For signed order one use 10.4,
whose hypothesis permits three, and its
10.1 intermediate-block proof.
The constructed families satisfy their three
clauses and their actual local cohomology
requirements as just checked.

Before the final universal-cover interpretation,
the proof of the source criterion
9.1 supplies strong triples in the
regular/field/graph ambient and their
central-kernel forms. Thus the output is
precisely $\mathcal P(n)$ for further derived
factor uses, not an assertion about additional
abstract automorphisms of exceptional covers.
Every recursive rank is strictly smaller.

For a parameter which is not strictly
quasi-isolated, localize the connected
\cite{Ruh21} proper-Levi proof to its actual factors,
all of smaller type-A rank, as in
Section~\ref{c3:proper-linear}.
The derived product, normal extension,
DGN and Lemma 3.13 of \cite{Ruh20} constructions again
give every regular fiber and the actual
global full normalizer. The final criterion
uses the explicitly stated universal-cover
premise when concluding iAM.
\end{proof}

\subsection{Parameters outside strict quasi-isolation}\label{c3:proper-linear}
Let a parameter be outside strict quasi-isolation. The minimal actual
dual Levi containing its full centralizer is proper. Projecting its
semisimple parameter to each simply connected derived factor gives
a strictly quasi-isolated parameter in smaller dimension, or one
which descends still further. Termination follows from dimension.
Apply the preceding induction to those actual factors, transport
their full families under the actual factor permutations, and use
the direct/wreath product, normal-extension and DGN constructions
of \cite[Sections 3--4]{Ruh20}. Their hypotheses use the actual
defect and its intersection with the derived group. When that
intersection is central, use the identity central-defect triple on
the derived factor and the central-defect DGN case; otherwise use
the constructed strong factor map. The output is at
\(\mathrm N_L(D)\), not just at the normalizer of a smaller toral
subgroup.

The compatible maps on every character inertia give all regular
covering characters by Clifford correspondence. The common quotient
projective representation gives the same linear twist, common
central scalar, extension transfer and block equation on each
intermediate inertia. The equivariant BDR equivalence and its local
Brauer image then give all three hypotheses of the reduction
criterion \cite{Ruh20,Ruh21}, with \(Q=D\).
This proves the geometric assertion for every standard block and
every required central quotient. Where the standard group is the
actual universal cover, the original condition follows.

\section{Symplectic and odd orthogonal groups}\label{c3:bc}
Let \(G=\mathbf G^F\) be standard simply connected type B at odd
\(q\), or type C, with \(3\nmid q\). For rank at least three its
regular and field image is the full abstract automorphism group,
apart from the exceptional multiplier cases dealt with later.
The argument first constructs a map to the normalizer of a
canonical toral base and then constructs a second strong map to
the actual full defect normalizer. The two steps have distinct
block-theoretic obligations.
\subsection{The first map and the complete regular parameter family}
\label{c3:bc-first}
\paragraph{Setup.}
Let $G=\mathbf G^F$ be the standard universal covering group of a finite
simple group of type $B_n$ or $C_n$, $n\geq2$, $q$ odd and $3\nmid q$.
Set $d=\operatorname{ord}_3(q)\in\{1,2\}$. Let $\mathbf G\hookrightarrow
\wt{\mathbf G}$ be the standard regular embedding, let $E$ be the field
automorphism group, and write $\wt G=\wt{\mathbf G}^F$.
Let $b=b_G(\mathbf L,\lambda)$ be a quasi-isolated three-block with its
three-prime d-cuspidal datum. Put
\[
 Q=\Z(L)_3,\qquad N=\N_G(\mathbf L),\qquad
 \wt L=\wt{\mathbf L}^F,\quad \wt N=N\wt L.
\]
Defect-zero blocks are dealt with by the standard defect-zero instance of the
inductive condition. We therefore assume $\mathbf L\ne\mathbf G$.

\paragraph{The exact local assumption.}
Use \cite[Assumption~4.5]{BC23} for this datum, without changing its
content. After choosing the regular-embedding conjugate of $\lambda$ supplied
by the distinguished-degree constituent, it says:
\begin{enumerate}
\item $(\N_{GE}(\mathbf L)\wt L)_\lambda=
       \N_{GE}(\mathbf L)_\lambda\wt L_\lambda$.
\item There is a $\N_{GE}(\mathbf L)_\lambda$-equivariant extension map
      $\Lambda$ for $L\lhd N$ on all $\theta\in\Irr(b_L(\lambda))$.
\item If $\wt\theta\in\Irr(\wt L_\theta\mid\theta)$ and
      $\eta_0\in\Irr(W(\wt\theta))$, some $\eta\in\Irr(W(\theta)\mid\eta_0)$
      is stable under $\hat W(\theta)_{\eta_0}$ and has multiplicity one over
      $\eta_0$.
\end{enumerate}
In addition use the regular extension map lifted from $\Lambda$ by \cite{BC23}'s
construction before Lemma 4.8; that construction makes the map
compatible with the linear characters of $\wt N/N$.

\begin{proposition}[Criterion at three]
In the preceding setup, if the exact local assumption holds, $b$ satisfies
the inductive Alperin--McKay condition relative to $N$.
\end{proposition}
\begin{proof}
Here is a verification of each hypothesis of \cite[Theorem~2.4]{A19}, including the three-dependent steps.

\emph{Actual defect and normalizer containment.}
\cite[Assumption~2.2.3]{Eng13} applies: three is good for classical B/C, the center
components are two-groups, and the Mackey formula holds for the classical
groups and their closed reductive subgroups. \cite[Proposition~4.1.1]{Eng13} constructs
an actual defect group $D$ and a toral subgroup $Z$ satisfying
\[
 M^*=\C_{\mathbf G^*}^{\circ}(\Z(L_s^*)_3),\qquad
 \mathbf M=\C_{\mathbf G}^{\circ}(Z),\qquad Z=\Z(M)_3.
\]
For a quasi-isolated datum, \cite[Lemma~3.3]{BC23} uses only oddness,
cyclotomic indices dividing $4d$, and the two-primary component centers.
Consequently its proof applies to $d=1,2$ at three and gives
\[
 \Z(L_s^*)_3=\Z(\C_{L^*}(s))_3=\Z(L^*)_3.
\]
The centralizer of the latter toral subgroup is $\mathbf L^*$, so $M^*=L^*$,
$M=L$, and $Z=Q$. In particular this is an identification inside the actual
defect construction, not an arbitrary abstract defect-group isomorphism.
The odd Sylow subgroup of the relative monomial Weyl group acts by
permutations on the full toral coordinates. If $A\lhd D$ is abelian and
$a\in A$ projects to $h\ne1$, normality and abelianness force
$(h-1)^2Q=0$. On a moved coordinate in a cycle of odd length at least three,
\[
 (h-1)^2 e_i=e_{h^2i}-2e_{hi}+e_i\ne0.
\]
The signed action has the same conclusion since its sign kernel is a
two-group. Therefore $Q$ is the unique maximal abelian normal subgroup of
$D$, hence characteristic, and
\[
 \N_G(D)\leq\N_G(Q)=\N_G(\mathbf L)=N.
\]
This also verifies the proper local subgroup required in \cite{A19}.

\emph{The complete height-zero support.}
\cite[Theorem~1.4]{Eng13} and block datum results 2.1.6--2.1.7 give height-preserving
Jordan block decomposition under the same Assumption 2.2.3.
\cite[Theorem~5.2]{A19} itself accepts three in the classical
nontriality situation. It implies that every height-zero character is in a
series $\mathcal E(G,st)$ with $t\in\Z(\C_{L^*}(s))_3=\Z(L^*)_3$.
The canonical Levi block has central defect, and \cite{Eng13} 2.1.11 gives its full
character set
\[
        \Irr(b_L(\lambda))=\{\lambda\alpha_t:t\in\Z(L^*)_3\}.
\]
The three-power element $t$ has connected Levi centralizer since three is
good and the relevant fundamental groups are two-groups. Thus all the
Jordan and Harish--Chandra inductions used in \cite[Proposition~2.3]{BC23}
are within the same applicable classical theorem hypotheses.

\emph{The exact degree test.}
\cite[Theorem~4.2]{Malle07} has a generic degree $D_\eta(X)$ with
$D_\eta(\zeta_d)=\eta(1)/|W|$, finite and nonzero. For $d=1,2$,
$\zeta_d=\pm1$. Cancel the factor $\Phi_d$ in $D_\eta$; the monomial
$q$-power is a three-adic unit, and \cite[Corollary~6.3]{Malle07}
implies that the ratio of every remaining cyclotomic factor at $q$ and
$\zeta_d$ is a three-adic unit. Hence
\[
 v_3 D_\eta(q)=v_3\eta(1)-v_3|W|.
\]
The Jordan degree relation now gives exactly
\[
 R_L^G(\theta)_\eta(1)_3=
  |G:L|_3\theta(1)_3\eta(1)_3/|W(\theta)|_3.
\]
Locally $\Ind_{N_\theta}^N(\Lambda(\theta)\eta)$ has degree
$[N:N_\theta]\theta(1)\eta(1)$. Since
$|D|=|Q||W(\lambda)|_3$, both characters have height zero precisely when
$|W(\theta)|_3=|W(\lambda)|_3$ and $\eta(1)_3=1$.
Thus the complete domain and range of the map below are exactly the required
height-zero fibers. No congruence approximation replaces this valuation test.

\emph{All characters above those fibers.}
\cite{A19} uses the set of all characters of $\wt G$ lying above
$\Irr_0(G,b)$, rather than merely the height-zero characters of a
selected covering block. These sets coincide here after taking the
required orbit of covering blocks. Indeed
$\wt G/G\Z(\wt G)$ has order at most two, and $\Z(G)_3=1$.
The orbit index of any $\chi\in\Irr(G)$ in $\wt G$ is therefore a
power of two. The cyclic regular-embedding quotient gives multiplicity
one in Clifford restriction. A covering block has defect obtained by
adjoining the central subgroup $\Z(\wt G)_3$, hence defect order
$|D|\,|\wt G:G|_3$; its height-zero degree test has the same
three-part as that in $G$. Thus every irreducible character above a
height-zero $G$ character is height zero, and conversely restriction
of a height-zero covering character has height-zero constituents.
The identical argument applies to $N\lhd\wt N$, since
$\wt N/N\Z(\wt G)$ also has order at most two and the same central
three-subgroup supplies its covering defect. This verifies the full
sets $\mathcal G,\mathcal M$ in \cite{A19}, not just smaller selected fibers.

\emph{The map above the covering group.}
For $\wt\theta=\wt\lambda\alpha_t$ and a relative-Weyl label $\eta$ put
\[
 \wt\chi(t,\eta)=R_{\wt L}^{\wt G}(\wt\theta)_\eta,
 \qquad
 \wt\psi(t,\eta)=\Ind_{\wt N_{\wt\theta}}^{\wt N}
                       (\wt\Lambda(\wt\theta)\eta).
\]
The two parametrizations identify tuples precisely under the same local
conjugacy relation, so $\wt\chi(t,\eta)\mapsto\wt\psi(t,\eta)$ is a
bijection. Jordan decomposition and the HC labeling in \cite[Proposition~2.3]{BC23} are equivariant under the normalizer of $Q$ and tensoring by
linear characters of $\wt G/G$. The lifted local extension map has exactly
the same equivariance and twist action. The restriction of each character
to $\Z(\wt G)$ lies over $\wt\theta|_{\Z(\wt G)}$, giving preservation of
central characters as required by \cite{A19} 2.4(ii.1),(ii.3).

\emph{Blocks in the regular embedding.}
Set $\wt Q=\Z(\wt L)_3$. Here
$\C_{\wt G}(\wt Q)=\wt L$ and
$\C_{\wt N}(\wt Q)=\wt L$.
\cite[Proposition~2.1.6]{Eng13}, including its Brauer-pair clause, and Proposition
2.3.6 for the central twist place $\wt\chi(t,\eta)$ in the block with
pair $(\wt Q,b_{\wt L}(\wt\lambda))$.
The unique normalizer block above the latter Levi block has that same pair;
the uniqueness is the covering-block theorem explicitly used in \cite{BC23} before
Proposition 4.7. Its block induction therefore equals the global
block. Explicitly,
\[
     \bl(\wt\psi(t,\eta))^{\wt G}=\bl(\wt\chi(t,\eta)).
\]
This checks \cite{A19} 2.4(ii.2), rather than assuming block compatibility from
equivariance alone.

\emph{Global and local stabilizers and extensions.}
\cite{Sp25} Theorem A supplies $A(\infty)$: an $E$-stable $\wt G$-transversal of
$\Irr(G)$ whose characters extend to $GE_\chi$.
The distinguished-degree constituent and inertia statements \cite{Eng13} 2.4.1,
Proposition 2.4.2, and Appendix Proposition 5.2 verify \cite[Proposition~4.2]{BC23} and its Corollary 4.3 at three. With the exact
local assumption above, the purely Clifford-theoretic proof of \cite[Proposition~4.7]{BC23} supplies the corresponding local split
stabilizers; its Lemma 4.8 gives extension to inertia in
$\wt N$. Since $E$ is cyclic in these odd-characteristic B/C types, the
remaining local inertia quotient is cyclic, so the chosen local character
extends to that inertia group. Global extension to inertia in $\wt G$ is
the usual maximal extendibility for regular embeddings, and local maximal
extendibility is the preceding lemma. Finally $\Out(G)$, and hence the
stabilizer of each covering-group block orbit, is abelian: its diagonal
part has order at most two and the field action on it is trivial.

All clauses of \cite[Theorem~2.4]{A19} now hold. Its proof constructs the compatible
extensions and equalities of induced blocks at every required intermediate
group, using its covering-block lemma and Dade-group argument. That theorem
has no restriction excluding three. It therefore yields the full inductive
AM condition claimed, including its extension and block-triple requirements.
\end{proof}

\paragraph{Verification of the local assumption in the stated sectors.}
For type C, \cite[Theorem~1.2(a)]{Brough22},(b) is prime-free and applies to any actual
$d$-cuspidal $\theta=\lambda\alpha_t$: part (a) gives the equivariant
extension map and part (b) supplies the stable multiplicity-one Weyl
constituent. The preceding \cite{Eng13} distinguished-degree argument supplies the
required $A'(\infty)$ choice of the datum.

For isolated type B, $d_0=d/\gcd(d,2)=1$, so \cite[Table~1]{BC23} contains only
cases (1) and (2). Case (1) invokes the prime-free type-B normalizer theorem
\cite[Theorem~4.2]{CS19}. Case (2) has
\[
      L_0=\SL_2((-1)^{d+1}q)^t\times B_m(q).
\]
The \cite{BC23} root/Tits construction has $N=LV'$, $H'=V'\cap L\leq\Z(L)$,
$V'=C'P'$, and the specialized relations
\[
 [c_i',c_j']=1,\quad(c_i')^2=h_0,\quad
 (p_i')^2=h_{2i-1}h_{2i}h_{2i+1}h_{2i+2},\quad |h_0|=2.
\]
The field group centralizes the supplement. \cite[Proposition~9.2]{BC23} extends the central characters with equal values on each
$c_i'$, then through $P'$. Its Lemma 9.6 reduces the
factor extensions to
$(\SL_2((-1)^{d+1}q)\rtimes C_2)\wr S_t$ and the residual $B_m$.
\cite[Proposition~2.19]{Sp23} and Lemma 4.6 supply the required prime-free
transversal and equivariant tensor/wreath extension maps. \cite[Proposition~9.1]{BC23} and Proposition 9.8 then lift through $H'$ and
the regular embedding. These steps assume odd $q$ and odd $d_0$, not a
modular prime at least five.

For these particular blocks, \cite[Lemma~6.1]{BC23} says that the
canonical labels are not fixed by the nontrivial diagonal automorphism;
this follows from the disconnected involution centralizer in the dual
$\operatorname{PGL}_2$ factors and the analogous residual B factor.
The same inertia conclusion holds for each central three-power twist:
\[
        \wt L_\theta=L\Z(\wt G),\qquad W(\theta)=W(\wt\theta).
\]
Consequently the Weyl constituent condition is automatic. This is a
block-scoped use of the construction: the displayed proof of the printed
full-$\Irr(L)$ Corollary 9.9 invokes the block-specific remark,
so no full-$\Irr(L)$ strengthening is needed or asserted here.

\subsection{Characteristic two: actual sections and their field norm}
\label{c3:even-section}
Let $q=2^f$, let $\ell$ be an odd prime not dividing $q$, and suppose
$d=\operatorname{ord}_{\ell}(q)\in\{1,2\}$.
Write $\epsilon=(-1)^{d+1}$ and $a=v_\ell(q-\epsilon)$.
Let $G=\mathrm{Sp}_{2n}(q)$, $n\geq3$, and let
$(\mathbf L,\lambda)$ be the actual minimal unipotent $d$-cuspidal
pair of a positive-defect block. Its rational structure is
\begin{equation}
 L=(C_{q-\epsilon})^w\times R,\qquad
 R=\mathrm{Sp}_{2m}(q),\qquad w+m=n.
 \label{c3:even-section:eq-1}
\end{equation}
Here $m=r(r+1)$ is the hook/cohook core rank, including $m=0$.
The canonical unipotent residual label $\lambda_R$ has
$\ell$-defect zero. Its full Levi block is
\begin{equation}
 \{\theta_\alpha=\lambda_R\otimes\alpha:
          \alpha\in\Irr((C_{\ell^a})^w)\},
 \label{c3:even-section:eq-2}
\end{equation}
with each $\alpha$ inflated trivially across the toral $\ell'$ part.
These are the classical good-prime canonical-pair and central-defect
statements of Enguehard2013, Assumption2.2.3 and 2.1.11.

\begin{lemma}[An actual rational splitting]
In the actual split or Lang-twisted rational model,
\begin{equation}
 \N_G(\mathbf L)
   =R\times\big((C_{q-\epsilon})^w\rtimes B_w\big),
 \qquad B_w=C_2\wr S_w.
 \label{c3:even-section:eq-3}
\end{equation}
The signed section is fixed by the pure defining-prime field map.
It centralizes $R$ and has no toral square or braid carry.
\end{lemma}
\begin{proof}
Use $w$ mutually orthogonal active symplectic two-spaces and
their orthogonal residual space. For $d=1$ use their split tori.
The plane interchange
$j=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$
is symplectic in characteristic two, inverts its split torus,
and has $j^2=1$. Whole-plane permutation matrices give the
permutation part. They satisfy the signed permutation relations
literally and have entries in $\mathbb F_2$.
They are independent of the block-diagonal residual symplectic group.

For $d=2$ replace the rational endomorphism by $vF_q$,
where $v=j_1\cdots j_w$ on the active space and is the identity
on the residual space. The active torus then has rational points
$(C_{q+1})^w$. The matrix $v$ is central in the signed section.
Thus every signed lift remains $vF_q$-fixed and commutes with
the pure map $F_2$. Equivalently, all characteristic-two
Tits relations have $h_\beta(-1)=1$.
Lang transport to the given standard rational group preserves
this actual splitting and transports the actual field automorphism.
It does not replace the nonsplit field relation by an independent
order relation. In the twisted model the relation is
$F_2^f=\operatorname{Ad}(v^{-1})$ on rational points.

Finally a normalizer of $\mathbf L$ preserves the residual root
subsystem and its complement. On the complement its image is
the full signed permutation group; its kernel is precisely $L$.
The explicit section realizes every such image. This proves \eqref{c3:even-section:eq-3}.
\end{proof}

\begin{lemma}[The entire local assumption, without \cite{Brough22}]
For every $\theta_\alpha$ in \eqref{c3:even-section:eq-2}, define its extension to its
inertia group in \eqref{c3:even-section:eq-3} by
\begin{equation}
 \Lambda(\theta_\alpha)(rtb)
       =\lambda_R(r)\alpha(t)
       \quad(b\in(B_w)_\alpha).
 \label{c3:even-section:eq-4}
\end{equation}
This defines one normalizer/field-equivariant extension map on
the entire canonical Levi block. In the standard conformal
regular embedding it has simultaneous quotient-linear-twist
compatibility, split pair stabilizers, and identical base and
regular relative Weyl groups.
\end{lemma}
\begin{proof}
The product representation in \eqref{c3:even-section:eq-4} is genuine: the signed
inertia fixes $\alpha$ and acts trivially on its one-dimensional
space. The residual representation is unaffected by active
signed lifts. Thus its restriction is irreducible and equals
$\theta_\alpha$. Inner toral conjugations change a signed lift
by a commutator whose $\alpha$ value is one in that inertia.
Signed conjugations transport \eqref{c3:even-section:eq-4} on the whole orbit.
The section is pure-field-fixed, and $\lambda_R$ is
field-invariant, so pure and compensated fields transport the
same formula. Field-invariance, including small residual
standard groups in their geometric ambient, is the unipotent
extension assertion of Sp\"ath2025 Theorem 3.3 and
Lemmas3.4--3.5. It does not invoke \cite{Brough22}.

In characteristic two the conformal group is the actual product
\begin{equation}
 \widetilde G=G\times\Z(\widetilde G),\qquad
 \Z(\widetilde G)=C_{q-1},
 \label{c3:even-section:eq-5}
\end{equation}
because squaring is bijective on $\mathbb F_q^\times$.
The same product description holds for the regular Levi and
its normalizer. Extend \eqref{c3:even-section:eq-4} by every central scalar character.
Multiplication by a quotient linear character multiplies the
same central factor in this extension. Scalar elements act
trivially on $\theta_\alpha$, so the exact pair stabilizer
splits. Every regular covering character restricts irreducibly
and has precisely the same relative Weyl group as
$\theta_\alpha$. The stable multiplicity-one constituent
requirement is therefore the identity requirement.
These verify all three clauses of the \cite{BC23} local assumption
and the simultaneous regular lift, independently of \cite{Brough22}.
\end{proof}

\begin{theorem}[One/two-split first map]\label{c3:even-first-thm}
The geometric unipotent first map for the stated standard
symplectic blocks has all the regular, field, height-zero and
block clauses used in the classical B/C criterion.
At $\ell=3$ it replaces the characteristic-two FIRST-map
dependency of Theorem~\ref{c3:bc-unip-thm}. The independent SECOND map of that
construction then reaches the actual $\N_G(D)$.
\end{theorem}
\begin{proof}
The proof of the criterion in
Section~\ref{c3:bc-first}
is used with \eqref{c3:even-section:eq-4}, rather than its unavailable \cite{Brough22} citation.
All remaining geometric clauses there are independent of
the defining characteristic. Goodness and two-primary
fundamental groups give connected centralizers for every
central $\ell$-power twist, and Enguehard's actual canonical
Brauer pair gives $Q=\Z(L)_\ell$ and the defect
$D=Q\rtimes\operatorname{Syl}_\ell(S_w)$.
The permutation-square argument makes $Q$ characteristic.
The full height-zero support is the same central-twist
Harish--Chandra family, by \cite[Theorem~5.2]{A19} and \cite[Theorem~1.4]{Eng13}.
Malle2007 Theorem 4.2/Corollary 6.3 gives
\begin{equation}
 v_\ell D_\eta(q)=v_\ell\eta(1)-v_\ell|W|;
 \label{c3:even-section:eq-6}
\end{equation}
the $d=1,2$ proof applies to any odd $\ell$, using
$\zeta_d=\pm1$ and the exact cyclotomic specialization.
Consequently global and local height-zero characters are
the complete fibers with full Sylow relative inertia and
$\ell'$-degree $\eta$, not just their $t=1$ subfamilies.
Equation~\eqref{c3:even-section:eq-5} retains every character above these fibers.
The same actual central-twist Brauer pair proves covering-block
induction. The global transversal/extension input is the
prime-independent Sp\"ath2025 TheoremA; local field inertia
has cyclic quotient and hence extension. The regular/base
Weyl equality proved above gives the exact local stable-label
clause. \cite[Theorem~2.4]{A19} therefore supplies every intermediate
block and character-triple comparison for the first map.

At three, compose with the independent second Theorem~\ref{c3:bc-unip-thm},
which uses the actual signed quotient, the genuine common
residual operator, normal-$Q$ block recognition, and identical
normalized traces on both sides. None of those second-map
steps uses \cite{Brough22}. Thus the repaired composition has the actual
full defect-group normalizer as target.
\end{proof}

\subsection{Unipotent residues and full normalizers}
\label{c3:bc-unipotent}
Let $G$ be a standard $B_n(q)$ with $q$ odd or a standard
$C_n(q)$, $n\geq3$, $3\nmid q$. Set
$d=\operatorname{ord}_3(q)\in\{1,2\}$,
$\epsilon=(-1)^{d+1}$, and $a=v_3(q-\epsilon)$.
Take a positive-defect unipotent three-block $b$ with its
actual minimal unipotent $d$-cuspidal pair $(\mathbf L,\lambda)$.
The rational root structure is
\begin{equation}
                 (q-\epsilon)^w B_m(q)
       \quad\hbox{or}\quad(q-\epsilon)^w C_m(q),
                  \qquad w+m=n.                         \label{c3:bc-unipotent:eq-1}
\end{equation}
For a nonprincipal block $m=r(r+1)>0$, the relevant
ordinary or Ennola unipotent residual cusp is nondegenerate
and has three-defect zero. This is the standard hook/cohook
minimal pair of \cite{Eng13}, and the canonical Levi block has central
three-defect. The residual derived center is two-primary,
so its restriction $\lambda_R$ has full degree three-part
$|R|_3$ (\cite{Eng13} 2.1.11); no assertion based only on ordinary
cuspidality at $d=2$ is needed.

\paragraph{The actual product and Spin gluing.}
For type C, the natural symplectic decomposition into
$w$ two-spaces and a residual symplectic space gives
$L=T^w\times R$ with $R=\mathrm{Sp}_{2m}(q)$.
At $d=1$ the active two-spaces are split; at $d=2$
their torus is the norm-one subgroup of
$\mathbb F_{q^2}^{\times}$. In both cases its order is
$q-\epsilon$. The plane inversion lift squares to
the active central involution, and permutation lifts
permute entire two-spaces. Killing the active
three-prime torus kills every Tits carry, including
that square. Thus the actual surjection is
\begin{equation}
 \pi:M=\N_G(Q)\longrightarrow
           H=(C_{3^a}\rtimes C_2)\wr S_w,
                 \qquad Q=\Z(L)_3.                      \label{c3:bc-unipotent:eq-2}
\end{equation}
Its kernel $K$ contains $R$, with $K/R$ three-prime.
For $q$ even the involution square is already one;
the same natural decomposition and quotient hold.

For type B use the natural orthogonal decomposition
into the active planes and a residual odd-dimensional
space. An active odd inversion is compensated by
the scalar $-I$ on that odd residual space, giving
special-orthogonal determinant one. A split residual
torus element provides either spinor norm, so the
spinor constraint does not shrink the signed image
in \eqref{c3:bc-unipotent:eq-2}. Here $m\geq2$ in the nonprincipal branch.
Pulling back through the central Spin two-cover
retains the same three-subgroups and signed quotient.
The remaining active three-prime torus, residual
SO/Omega quotient and Spin two-kernel form $K/R$;
it is three-prime, not necessarily central.

The actual defect group is
$D=Q\cdot P$, $P\in\operatorname{Syl}_3(S_w)$,
by \cite[Proposition~4.1.1]{Eng13}. The full permutation-square
argument makes $Q$ characteristic. The active
odd-order permutation lifts have determinant and
spinor norm one and commute with the residual
derived group. Their unique three-lifts through
the Spin two-cover commute with $R$: any possible
commutator would be a homomorphism from the perfect
$R$ into a central two-group. Thus
\begin{equation}
           [D,R]=1,\quad D\cap R=1,\quad\Z(R)_3=1.      \label{c3:bc-unipotent:eq-3}
\end{equation}
The type-C statement follows directly from block diagonal
matrices. These identities concern the actual subgroups,
not an abstract defect-group isomorphism.

\paragraph{One genuine residual operator on the full actual ambient.}
Put $A=\N_{\wt GE}(Q,b_L)$, with its actual regular
and field action. Every residual unipotent label is
diagonal-invariant; its field label is fixed.
\cite[Theorem~3.3]{Sp25} applied to the connected adjoint
image of the Levi gives a genuine extension of
the canonical unipotent Levi character to this
full actual stabilizer. Pullback retains all Spin
or multiplier kernels, which the unipotent character
kills. Its restriction to $R$ is irreducible, by
the connected dual $1$-centralizer restriction formula.
Choose this same extension $\widehat\lambda$ on both
sides of the second map. \cite{Sp25} Lemmas 3.4--3.5 apply
also to the small standard residual factors.

In the nonsplit active model the actual relation is
$v\widehat F_p^{\,f}$ (with its ordinary or diagram
factor), not an independently imposed field order.
The \cite{Sp25} representation is on the actual group
and hence retains this norm. The same holds in
characteristic two; no odd-characteristic determinant
argument is used to infer a symplectic field relation.

\paragraph{Actual full-Sylow quotient and block upgrade.}
The surjection \eqref{c3:bc-unipotent:eq-2} is stable under $A$. On the
quotient the fields act by uniform $p$-power and
fix the signed Weyl lifts; rational lift discrepancies
are two-primary and vanish in $K/R$. Regular diagonal
three-prime corrections vanish there as well, while
the extra regular central three-part is central.
The full faithful signed base consequently gives
\begin{equation}
                  \C_{A/K}(Q)=Q\C_{A/K}(H).              \label{c3:bc-unipotent:eq-4}
\end{equation}
Indeed a signed coordinate permutation times a
uniform field power fixing $Q$ pointwise has no
nontrivial permutation, and its remaining signs
are uniform and compensate the field scalar.
That simultaneous inversion centralizes every
signed Weyl matrix; its retained Tits corrections
are precisely in the killed three-prime kernel.

The ordinary central-triple McKay theorem at three
and the normal-$Q$ block upgrade give
$\geq_b$ on $H$ to its full Sylow normalizer.
Apply the normal-three-prime trace inflation
to $M/R$ with kernel $K/R$. This is a full-Sylow
quotient, since $DR/R$ is Sylow in $M/R$.
Equation~\eqref{c3:bc-unipotent:eq-3} makes
$\C_{DR}(R)=\Z(R)D$ with unique Sylow three-group $D$;
hence
\begin{equation}
 \N_A(DR)=\N_A(D),\qquad
 \N_{A/R}(DR/R)=\N_A(D)/R.                              \label{c3:bc-unipotent:eq-5}
\end{equation}
The inflated target is therefore the full actual
$\N_M(D)/R$, with its real inertia ambient.

The entire selected local height-zero fiber is
\begin{equation}
        \psi=\widehat\lambda|_M\operatorname{Inf}\xi,
                       \qquad\xi\in\Irr_{3'}(H).        \label{c3:bc-unipotent:eq-6}
\end{equation}
Here the selected $K$-block is the defect-zero block of
$\widehat\lambda|_K$: since $K/R$ is three-prime and
$\lambda_R(1)_3=|R|_3$, this irreducible extension has
degree three-part $|K|_3$. Gallagher exhaustion is over
this fixed canonical kernel color, not over every block
covering $\lambda_R$.
Clifford theory and the irreducible residual restriction
prove its irreducibility and exhaustion. Its reduction
on $\C_M(Q)=L$ covers the canonical Levi block;
normal-$Q$ recognition puts all \eqref{c3:bc-unipotent:eq-6} in the selected
first-map block. There is no omitted residual or
regular covering color.
Tensor both quotient witnesses with the same
$\widehat\lambda$, retaining its common central
scalar. Every upstairs \cite{NS14} trace test for defect
$D$ projects to a full-Sylow quotient test, and
both normalized traces acquire the identical factor
\[
             |R|_{3'}\operatorname{tr}
                \widehat\lambda(x)/\lambda_R(1)_{3'}.
\]
Published \cite[Theorem~4.4]{NS14} proves all intermediate
block equalities, with every $\sigma_J$ retained.
The local block defect is exactly $D$: its intersection
with $R$ is trivial, $D$ is normal in its normalizer,
and the quotient Sylow order gives the matching bound.

\begin{theorem}[Unipotent full-normalizer map]\label{c3:bc-unip-thm}
Every unipotent three-block in the stated standard
B/C scope has the strong map at the actual full
defect-group normalizer, with all regular and field
inertia fibers. The abstract iAM assertion retains
the standard universal-cover hypothesis.
\end{theorem}
\begin{proof}
Compose this actual second map with the odd-characteristic
global first map, and at even $q$ with the direct FIRST-map
Proposition~\ref{c3:even-first-thm}. Its actual splitting, full canonical-block extension
and direct-product regular fiber proof use no \cite{Brough22} assertion at $p=2$. Characteristic $Q$ gives
$\N_G(D)\leq M$, so $\N_M(D)=\N_G(D)$.
For the principal case $R=1$, use directly the
same full signed quotient, normal-base upgrade
and normal-three-prime trace inflation. For a
defect-zero block use its standard identity input.
For every required killed central quotient the
unipotent residual operator factors through that
two-primary kernel. Repeat \eqref{c3:bc-unipotent:eq-2}--\eqref{c3:bc-unipotent:eq-6} and the trace
inflation on the actual quotient; the signed
three-base is unchanged. Thus the strong center
clauses are retained without a false normal-three
block equivalence.
\end{proof}

\subsection{Nonunipotent residues and affine descent}
\label{c3:bc-affine}
Set $d=\operatorname{ord}_3(q)\in\{1,2\}$ and
$\epsilon=(-1)^{d+1}$. Let $b$ be a block in this first-map scope,
$(\mathbf L,\lambda)$ its actual canonical minimal $d$-pair,
$Q=\Z(L)_3$, and $M=\N_G(Q)=\N_G(\mathbf L)$.
The first map has target the actual selected block $c$
of $M$, defect group
\begin{equation}
        D=Q\cdot P,\qquad P\in\operatorname{Syl}_3(W(\lambda)),
             \quad W(\lambda)=\N_M(\lambda)/L.             \label{c3:bc-affine:eq-1}
\end{equation}
It retains all regular-embedding covering fibers and every
Clifford-inertia block equality. Its existence is an input here.

\begin{lemma}[Retain the whole rational residue]
Let $L_{\rm der}=[\mathbf L,\mathbf L]^F$ and let $R$ be
the inverse image of $(L/L_{\rm der})_{3'}$ in $L$. Then
\begin{equation}
                  L=R\times Q.                            \label{c3:bc-affine:eq-2}
\end{equation}
The canonical character is $\lambda=\tau\times1_Q$, with
$\tau\in\Irr(R)$ of defect zero. Both $R$ and $Q$ are
characteristic in $L$, hence normal in its full actual normalizer.
All rational two-primary Lang cosets and all selected residual
Clifford colors are retained inside $R$.
\end{lemma}
\begin{proof}
For isolated B, the primary \cite[Table~1]{BC23} at $d_0=1$ gives
active GL1 or GL2 factors and a residual B factor. For C the
actual minimal Levi factors at $d=1,2$ are active GL1/GL2
and a residual C factor; the \cite{Brough22} rational Levi construction
retains their actual finite central products. The centers of
their derived factors and the kernels/cokernels of their
product-to-Levi isogeny are two-primary. In a GL2 factor,
the central scalar maps to the determinant by its square,
which is an isomorphism on its three-part. The GL1 assertion
is tautological. Consequently $Q$ maps isomorphically onto
$(L/L_{\rm der})_3$. It has trivial intersection with $R$,
and the order formula gives \eqref{c3:bc-affine:eq-2}; $Q$ is central, so this is
an actual internal direct product. This proof includes the
rational isogeny cokernel, rather than replacing rational
points by a product of simply connected derived factors.

The canonical character of a central-defect Levi block has
$Q$ in its kernel. \cite{Eng13} Propositions 2.1.6--2.1.7 and
2.1.11(a,c) identify this block and its canonical character;
its full ordinary character set is $\lambda$ times all
central three-power linear labels. Thus \eqref{c3:bc-affine:eq-2} makes its
irreducible $R$-restriction $\tau$ defect zero:
$\tau(1)_3=|L|_3/|Q|=|R|_3$. The preimage defining $R$
is characteristic, so no ambient diagonal or field action
discards one of its rational colors.
\end{proof}

\paragraph{The genuine extension and its affine ratios.}
Let $M_0=\N_M(\lambda)=\N_M(\tau)$ and let $A$ be the
actual block-stabilizing ambient in the regular embedding
and field group normalizing $Q$. Put $A_0=A_\tau$.
Then $M_0\unlhd A_0$, $R\unlhd A_0$, and the local extension map gives the genuine
\begin{equation}
                \rho=\Lambda(\lambda)\in\Irr(M_0),
                    \qquad \rho|_R=\tau.                 \label{c3:bc-affine:eq-3}
\end{equation}
No invariance of this chosen extension under the full
regular diagonal inertia is assumed. Its actual ratios
$\delta_a$ are unique by irreducibility on $R$, and
vanish on $L$ since $a\in A_0$ fixes $\lambda$.
They factor through $W(\lambda)$.

The rational connected relative Weyl group is a product
of classical signed permutation/reflection groups. At
$d=1,2$ its generators are coordinate inversions and
pair swaps; the possible additional disconnected
component has order at most two in types B/C. Retaining
its Tits lift can give order four, still a two-power.
Thus the full $W(\lambda)$ is generated by elements
of two-power order, and its abelianization is
two-primary. Every $\delta_a$ therefore has three-prime
order and is trivial on $D$. In particular it is not
silently set to one when a diagonal action changes an
extension sign.

\paragraph{The actual quotient and its centralizer.}
All ordinary and rational Tits carries lie in the
two-primary finite part of $L$ and hence in $R$.
The actual quotient is
\begin{equation}
                   H=M_0/R=Q\rtimes W(\lambda).           \label{c3:bc-affine:eq-4}
\end{equation}
The action is faithful: $\C_M(Q)=L$ by the \cite{Eng13} actual
toral centralizer theorem, and $Q\cap R=1$ makes the
quotient-centralizer statement the same statement.
The full three-base is a product of $C_{3^a}$'s in
the active $\Phi_d$ coordinates; repeated GL2 coordinates
give one such coordinate per pair. No determinant-three
constraint is present, since the derived centers are
two-primary.

On this full base an actual ambient action is a signed
coordinate permutation followed by a uniform field
power. Pointwise stabilization forces the permutation
to be trivial and the remaining signs to compensate
that power uniformly. This uniform inversion commutes
with all relative signed matrices. The corresponding
Tits and rational-Lang discrepancies are two-primary
and vanish in $R$; the exact $v\widehat F_p^{\,f}$
relation is retained before taking this quotient.
Regular diagonal corrections have the same two-primary
image; the extra regular central three-part is central.
Thus in the full actual quotient ambient,
\begin{equation}
            \C_{A_0/R}(Q)=Q\C_{A_0/R}(H).                \label{c3:bc-affine:eq-5}
\end{equation}

\paragraph{Fixed blocks and complete source fibers.}
Fong--Reynolds correspondence identifies the selected
block $c_0$ of $M_0$ over the fixed defect-zero block of
$\tau$; induction to $M$ gives $c$. The centralizer
of the normal three-base in $H$ is $Q$. Hence the
normal-$Q$ block recognition lemma gives the unique
principal block of $H$. With the genuine extension \eqref{c3:bc-affine:eq-3},
this identifies the complete height-zero fiber as
\begin{equation}
             \Irr_0(c_0)=
               \{\rho\operatorname{Inf}\xi:
                             \xi\in\Irr_{3'}(H)\}.       \label{c3:bc-affine:eq-6}
\end{equation}
The unique block $B$ of $RD$ above $\tau$ has defect
group $D$. Since $RD/R$ is a three-group and $\tau$ is
invariant, its block idempotent in $k[RD]$ is $e_B=e_\tau$.
The selected $M_0$-block satisfies $e_{c_0}e_\tau=e_{c_0}$.
Applying $\Br_D$ and using $\Br_D(e_{c_0})\ne0$ gives
$\Br_D(e_B)\ne0$. Thus $D$ is contained in an actual
$B$-defect. That defect has trivial intersection with
the defect-zero normal group $R$, and injects into $RD/R$,
whose order is $|D|$. Therefore $D$ is itself a $B$-defect.
This argument does not require $RD$ normal in $M_0$.
It verifies the actual
block required by printed \cite[Hypothesis~5.1]{NS14}.

Equations \eqref{c3:bc-affine:eq-3}--\eqref{c3:bc-affine:eq-6} verify all finite hypotheses of
Section~\ref{c3:affine}, with
$M$ there replaced by $M_0$, and $K=R$. That two-stage theorem gives the actual strong map
\begin{equation}
                  \Irr_0(c_0)\longrightarrow
             \Irr_0(\N_{M_0}(D),c_0'),                  \label{c3:bc-affine:eq-7}
\end{equation}
including every intermediate $\sigma_J$. The permutation
three-group may act nontrivially on $R$; this is handled
by the genuine final DGN stage, not a false equality
$\N_A(RD)=\N_A(D)$.

\begin{lemma}[Exact Fong induction back to the full normalizer]
The map \eqref{c3:bc-affine:eq-7} induces a strong map on the selected block
$c$ of $M$ to its Brauer correspondent in $\N_M(D)$,
with every intermediate fiber retained.
\end{lemma}
\begin{proof}
Let $\tau'=\Pi_D(\tau)$ be the defect-zero DGN
character of $\N_R(D)=\C_R(D)$. Naturality of DGN
and orthogonality of the Brauer images of the distinct
$D$-stable defect-zero $R$-block idempotents show
\begin{equation}
        \N_M(D)_{\tau'}=\N_{M_0}(D).                    \label{c3:bc-affine:eq-8}
\end{equation}
Here injectivity on the orbit is a block assertion:
if two such source blocks had the same local block,
their nonzero Brauer idempotents would have intersecting
support although their product is zero. Since every
source block has its sole character, equality of blocks
is equality of the corresponding $\tau$'s.

Fong induction commutes with this Brauer correspondence
on the actual maximal defect $D$. To see the needed
orbit assertion explicitly, write the Fong idempotent
sum over the $M$-orbit of $c_0$. Its Brauer image at
$D$ receives contributions only from $D$-fixed summands.
For a summand $c_0^m$ with nonzero image, $D$ is a
defect group of that summand because $|D|$ is already
maximal. Its defect group $D^m$ is conjugate to $D$
inside $M_0^m$; adjusting $m$ by that conjugation
places it in $\N_M(D)$. The entire nonzero support
is therefore exactly the local Fong orbit of $c_0'$.
It yields the Brauer correspondent $c'$ of $c$.

For any paired $\psi_0,\psi_0'$ in \eqref{c3:bc-affine:eq-7}, put
$\psi=\operatorname{Ind}_{M_0}^{M}\psi_0$ and
$\psi'=\operatorname{Ind}_{\N_{M_0}(D)}^{\N_M(D)}\psi_0'$.
These inductions are irreducible by \eqref{c3:bc-affine:eq-8} and ordinary
Clifford theory. Their heights stay zero by the Fong
degree formula and the common defect $D$.
Set $G=A_\psi$, $N=M$, $H=\N_G(D)$, $G_1=G\cap A_0$,
$N_1=M_0$, $H_1=H\cap G_1$, and
$M_1=\N_{M_0}(D)$. Since $G$ stabilizes the selected
$c$ and $D$ is its defect group, actual defect conjugacy
in $M$ gives $G=M\N_G(D)=NH$. Clifford theory on $\tau$ gives
$G=NG_1$. The just-proved local Fong orbit and \eqref{c3:bc-affine:eq-8}
give $H=\N_M(D)H_1$.
For every $M\leq J\leq G$, the global and local
inertia groups are $J\cap G_1$ and $J\cap H_1$,
so Clifford induction is a bijection on both full
above-base character fibers, not only on their
height-zero base sets. Both height differences are
zero; the required final-normalizer containment is
the identity $\N_N(D)=\N_M(D)=H\cap N$.
These are exactly all hypotheses of published \cite[Theorem~3.14]{NS14}. Its induced associated representations
and every induced $\sigma_J$ prove the stated
strong map at the actual full normalizer.
\end{proof}

\paragraph{Regular and central-quotient scope.}
The first-map regular covering characters are all
retained; the finite extension, DGN, compatible
\cite{NS14} 4.7 and induction constructions act on their
complete Clifford families. If a required central
two-kernel is killed, repeat \eqref{c3:bc-affine:eq-2}--\eqref{c3:bc-affine:eq-8} on that actual
quotient: $Q$ is unchanged, the selected $\tau$
factors through the killed kernel, and the same
finite affine-cover proof retains its common
central scalars. We do not infer a normal-three
block bijection or identify regular fibers solely
from their central characters.

\begin{theorem}[Affine full-normalizer map]\label{c3:bc-affine-thm}
With the actual rational quotient and Fong
verifications above, every block in the stated
first-map scope has a strong map at its
actual full defect-group normalizer. Composing with
the first map gives the geometric result;
the abstract iAM assertion retains the actual
universal-cover hypothesis.
\end{theorem}

\subsection{The isolated-to-all reduction at the actual defect}
\label{c3:bc-reduction}
\paragraph{Actual connected input.}
Let $G=\mathbf G^F$ have standard simply connected type B at
odd $q$, or type C, with rank at least three and $3\nmid q$.
For every isolated three-block of its actual rational B/C
factors use the full-normalizer strong map from
Section~\ref{c3:bc-affine}, or the characteristic-two unipotent map
Section~\ref{c3:bc-unipotent}. Every actual A factor uses the all-standard-block
input Section~\ref{c3:linear-induction}. These maps include all actual regular covering
characters, common central scalars, compatible intermediate
maps $\sigma_J$, and extension transfer. Rank-one and actual
rank-two geometric boundaries are the known cyclic/defect-zero
or full-toral inputs, as explicitly localized in
Section~\ref{c3:bc-reduction}.

Fix an arbitrary three-block $b$ in the semisimple three-prime
series of $s$. Let $\mathbf L^*$ be the actual minimal Levi
containing $\C_{\mathbf G^*}^{\circ}(s)$, and let $\mathbf L$
be its dual Levi. This is the connected-centralizer Levi,
not the minimal Levi containing the full disconnected
centralizer. Put $L=\mathbf L^F$ and let $N$ be the actual
stabilizer of $(\mathbf L,e_s^L)$ in $G$.
The source BDR construction gives
\begin{equation}
                 |N/L|\leq2.                            \label{c3:bc-reduction:eq-1}
\end{equation}
Theorem 4.2 of \cite{Ruh21} is explicitly stated for B/C with rank greater
than two or odd $q$. It supplies an adapted actual
Frobenius $F_0$ and a Morita equivalence
\begin{equation}
       \Lambda N e_s^L\simeq\Lambda G e_s^G,              \label{c3:bc-reduction:eq-2}
\end{equation}
which lifts to their complete regular and $F_0$ stabilizers.
There is no lower bound $\ell\geq5$ in this theorem.
Let $c$ be the block of $N$ corresponding to $b$.
Since \eqref{c3:bc-reduction:eq-1} is three-prime, its actual defect group $D$
can be taken inside $L$, shared with a covered block
$c_L$ of $L$ and with the corresponding global block
through the splendid equivalence.

The blocks of $L_{\rm der}=[\mathbf L,\mathbf L]^F$
below $c_L$ are isolated: minimality of $\mathbf L^*$
containing the connected centralizer leaves no proper
Levi containing the connected factor centralizer after
projection to any simple derived factor. This is the
explicit isolated-factor argument in the proof of
\cite{Ruh21} 12.5, not a strictly quasi-isolated
substitution. The actual factors are A and B/C, with
field powers and inner rational twists. Actual higher-rank
geometric actions preserve root lengths, so no exceptional
Suzuki endomorphism is inserted in a rank-two factor.

Use \cite{Ruh20}, the proof of branch (b),
Proposition 3.8, Lemma 3.11 and Lemma 3.13 of \cite{Ruh20}, localized to these actual factors.
Strong direct/wreath products and compatible normal
extension give a strong map on $c_L$ to its actual
$\N_L(D)$, with every regular fiber and every paired
Clifford-inertia block equality. Its target is $D$
itself, so the $\ell\geq5$ Cabanes comparison in the
printed final isolated-to-all proof is entirely absent.
We retain this source construction's full compatible
family, not merely its base equivariant bijection.

\begin{lemma}[The actual index-two assembly]
The connected map just described gives the complete strong
map on $c$ at $\N_N(D)$, with all regular fibers and
actual Clifford-inertia block equalities.
\end{lemma}
\begin{proof}
There are two cases. If $c_L$ is not $N$-stable, its
inertia in $N$ is exactly $L$. Global Fong/Clifford
induction is irreducible. Brauer images of its two
orthogonal block idempotents show that the local
inertia of its correspondent in $\N_N(D)$ is
$\N_L(D)$. More explicitly a nonzero maximal-$D$
Brauer summand has a defect conjugate to $D$ inside
its own conjugate inertia; adjusting its representative
places it in $\N_N(D)$. Thus the local induction
is the exact Fong correspondent, not a postulated
normalizer coset equality. For every intermediate
group, the same two block orbits give the global
and local Clifford induction bijections. Both height
differences are zero. Explicitly, for a paired induced
character let $G_{\rm ind}$ be its actual ambient
stabilizer, $N_{\rm ind}=N$, $M_{\rm ind}=\N_N(D)$,
$H_{\rm ind}=\N_{G_{\rm ind}}(D)$,
$G_1=(G_{\rm ind})_{c_L}$ and $H_1=H_{\rm ind}\cap G_1$.
Defect Frattini gives $G_{\rm ind}=N_{\rm ind}H_{\rm ind}$;
global Clifford theory gives $G_{\rm ind}=G_1N_{\rm ind}$;
the exact local Fong orbit gives $H_{\rm ind}=H_1M_{\rm ind}$.
The intersected source bases are $N_1=L$ and
$M_1=\N_L(D)$. These are the printed group identities
in \cite[Theorem~3.14]{NS14}. The final normalizer condition
is $\N_N(D)\leq\N_N(D)$. Published \cite[Theorem~3.14]{NS14} therefore retains the full induced $\geq_b$
relation and every $\sigma_J$, exactly as in the
actual BC affine application.

If $c_L$ is $N$-stable, every actual ambient element
stabilizing $c$ also stabilizes this unique covered
block of $L$. Let that ambient be $\mathcal A$.
Block Frattini gives
$\mathcal A=L\N_{\mathcal A}(D)$.
Use published \cite[Proposition~4.7]{NS14} with
\begin{equation}
 K_{\rm lift}=L,\quad G_{\rm lift}=\mathcal A,
 \quad H_{\rm lift}=\N_{\mathcal A}(D),\quad
 M_{\rm lift}=\N_L(D),\quad J_{\rm lift}=N,
 \quad D_{0,\rm lift}=Q_{\rm lift}=D.                    \label{c3:bc-reduction:eq-3}
\end{equation}
Then $G_{\rm lift}=K_{\rm lift}H_{\rm lift}$,
$H_{\rm lift}=M_{\rm lift}\N_{\mathcal A}(D)$,
$J_{\rm lift}\unlhd G_{\rm lift}$ and
$Q_{\rm lift}\cap K_{\rm lift}=D$.
As in the finite affine theorem, the proof
is restricted to the stable selected $c_L$ family
and its complete block orbit. Its compatible associated
representations supply the map on every character
above that family. Restrict it to the particular
covering block $c$: the $\geq_b$ induced-block equality
puts its image in its unique actual Brauer correspondent
$c_D$. The inverse compatible family gives exhaustion.

The retained $\sigma_J$ on the genuine regular
inertia groups maps all characters above each
height-zero base character, regardless of their
regular height. Their tensor construction commutes
with every linear character of the regular quotient.
It transfers genuine extensions to every actual
subgroup and matches the blocks of their paired
Clifford correspondents. This proves all claimed
regular-fiber clauses in both cases.
\end{proof}

\paragraph{The actual local BDR equivalence at $D$.}
The actual ambient quotient normalizing
$(\mathbf L,e_s^L)$ modulo $\wt L$ is an extension
of the cyclic adapted field group by the component
group $N/L\leq C_2$. The component is central in
this quotient, since it has no nontrivial automorphism.
Every group generated by a cyclic quotient and a
central cyclic kernel is abelian. Thus
\begin{equation}
              \mathcal N/\wt L\quad\hbox{is abelian}.    \label{c3:bc-reduction:eq-4}
\end{equation}
This includes a compensated field lift whose power
is the nontrivial component; it does not impose
an unrelated pure-field order.

Choose $Q=D$ in the local construction. This subgroup
lies in $L$ by \eqref{c3:bc-reduction:eq-1}. The printed \cite[Lemma~8.2]{Ruh21} permits arbitrary such $Q$ provided
either the normalizer-Frattini equality holds OR the
ambient quotient is abelian. Equation~\eqref{c3:bc-reduction:eq-4} verifies
its second alternative. Consequently the local
Morita/character equivalence at the actual $D$
exists, with its full adapted field and regular
action. No Cabanes subgroup, no assumption
$\C_G(D)\subseteq L$, and no artificial field
kernel relation is used.

\paragraph{All three exact reduction clauses.}
\cite{Ruh21} theorem 9.2, with its B/C
9.5 remark,
requires only $3\nmid2|H^1(F,\Z(\mathbf G))|$.
For B/C the algebraic center is two-primary, so
this numerical hypothesis holds. Its three clauses
are supplied by the actual connected and index-two
construction above:
\begin{enumerate}
\item the complete regular map
\[
 \Irr(\wt N\mid\Irr_0(c))\longrightarrow
 \Irr(\N_{\wt N}(D)\mid\Irr_0(c_D))
\]
is equivariant for the actual normalizer and all
linear regular-quotient twists and retains the
same character of $\Z(\wt G)$;
\item the base map is equivariant and transfers
every genuine extension to the corresponding
actual normalizer of $D$, with exact compatibility
of its complete covering fibers;
\item every paired regular Clifford correspondent
has the required induced-block equality, through
the retained $\sigma_J$, for every actual inertia.
\end{enumerate}
The source proof of 9.5 replaces
only the global/local type-A equivalences by \eqref{c3:bc-reduction:eq-2}
and its local version; the final character-triple
criterion is unchanged. It transports these clauses
to $G$, now at its actual full $\N_G(D)$.
Strong killed-center clauses are obtained by
repeating this construction on the actual killed
central two-quotient with the corresponding
factor inputs. No normal-three block correspondence
is inferred.

\begin{theorem}[All standard B/C blocks]\label{c3:standard-bc}
Every standard B/C three-block in the stated scope
has the geometric strong map at its actual full
defect-group normalizer, including all regular and
adapted field inertia fibers. Under the hypothesis
that $G$ itself is the universal cover of its simple
central quotient, the source final criterion gives
the abstract inductive Alperin--McKay condition.
\end{theorem}

Type B in characteristic two is the standard type-C
matrix group. Its even-characteristic first-map and induced rank-two
inputs use the direct construction in Section~\ref{c3:even-section}, including the true nonsplit
field norm and complete central regular fibers, composed with
Theorem~\ref{c3:bc-unip-thm}. The unavailable \cite{Brough22} Section 4.A is not imported. Faithful blocks
of larger exceptional Schur covers remain separate.

\subsection{Rank two and the full automorphism boundary}
\label{c3:ranktwo}
\begin{theorem}\label{c3:ranktwo-thm}
Let $q$ be odd with $3\nmid q$, and let
$S=\operatorname{PSp}_4(q)$. Its actual universal cover
$G=\operatorname{Sp}_4(q)$ satisfies original iAM at three,
with the full abstract automorphism group. The geometric maps
have the actual full defect normalizer as target, and retain
all regular covering and intermediate block-triple fibres.
\end{theorem}
\begin{proof}
The standard group is universal here: the exceptional-multiplier
list in HHM2015, Chapter 5, Table 1 has no rank-two symplectic
exception at odd $q$. Its introduction explicitly explains that
$\operatorname{PSp}_4(3)$ has no exceptional multiplier in its
symplectic realization, although the isomorphic
$\operatorname{SU}_4(2)$ is listed. Here $q=3$ is excluded and
$q\geq5$, so $S$ is simple.
At odd characteristic no exceptional root-length-interchanging
rank-two graph exists. Standard regular conjugation and field
automorphisms give the full $\Aut(G)$, including its diagonal
order-two image and every field power. The exceptional rank-two
graph in characteristic two is not used in this theorem.

Use the \emph{actual rank-two boundary} paragraph of
Section~\ref{c3:bc-reduction}, Theorem~\ref{c3:standard-bc}.
For every quasi-isolated positive-defect datum, the good-prime
canonical pair has toral three-base $Q$ of rank at most two.
The order polynomial has only $\Phi_1,\Phi_2,\Phi_4$, and
the rank-two relative signed groups have order dividing8;
there is no relative three-part. If $Q$ has rank two, the
actual Levi is the full torus and its independent natural
weights give $C_G(Q)=L$. Its actual defect is $D=Q$, so the
full-toral first map already targets $\N_G(D)$.
At odd characteristic its exact local extension, regular
twist and stable-constituent data are supplied by \cite{Brough22}
Theorems1.1--1.2, in the same regular/field ambient. Its
all-cover block map is the criterion proved in
Section~\ref{c3:bc-first}; that argument explicitly
sets $n\geq2$ and $q$ odd. Thus no characteristic-two
extension of \cite{Brough22} Section 4.A is being made. Rank-one $Q$
gives cyclic defect and uses the known odd cyclic-defect
strong input; rank-zero defect uses the identity. These are
the complete quasi-isolated rank-two inputs,
with all actual regular, field and central-kernel fibres.

For an arbitrary block, use \cite{Ruh21}'s prime-independent
connected-centralizer B/C equivalence and reduction.
Theorem 4.2 of \cite{Ruh21} explicitly permits rank two when
$q$ is odd. Its 9.5 remark after
9.2 has no rank-three restriction and
requires only
\[
             3\nmid 2|H^1(F,\Z(\mathbf G))|,
\]
which holds for this two-primary centre. Every proper actual
derived factor has rank one, hence is a type-A cyclic input.
The \cite{Ruh21} direct-product, normal-extension, actual-defect DGN
and Lemma 3.13 of \cite{Ruh20} constructions therefore supply all
regular covering fibres of the actual connected Levi map.

The proof is exactly the Theorem~\ref{c3:standard-bc} index-at-most-two
assembly: choose the actual $D\leq L$, retain both Fong
induction families if the covered $L$-block moves, and
the stable-family \cite[Proposition~4.7]{NS14} witnesses if it is
fixed. The explicit identities $G_{\rm ind}=N_{\rm ind}H_{\rm ind}$,
$G_{\rm ind}=G_1N_{\rm ind}$ and
$H_{\rm ind}=H_1M_{\rm ind}$ follow respectively from
defect Frattini and the two Clifford orbits. Both height
differences vanish at the prime-to-three index.
The actual local ambient modulo the regular Levi is
abelian, as in Section~\ref{c3:bc-reduction}; hence \cite{Ruh21} 8.2 uses its
abelian-quotient alternative with $Q=D$.
Every retained $\sigma_J$ gives the required regular
Clifford-inertia block equality for each intermediate $J$.
None of these steps requires rank at least three.

Finally the actual standard group is the universal cover,
and its geometric automorphism image is the full one.
The source final criterion therefore gives original iAM,
including the character-specific central quotient and
every intermediate block equation. The same construction
on killed central-two quotients retains its strong centre
clause. This is an explicit extension of Section~\ref{c3:bc-reduction} to odd rank two,
not an inference that its printed rank-at-least-three
statement already included this group.
\end{proof}

\section{The actual exceptional universal covers}\label{c3:covers}
The list of exceptional multipliers in \cite[Chapter 5, Table 1]{HHM15}
is used as an exhaustive inventory. The main maximal-defect theorem
\cite[Theorems 1.1 and 6.1]{CS15} is stated for the actual universal
cover and all primes. We use precisely that theorem; a broader
attribution concerning all blocks of exceptional covers is unnecessary.
The following nonmaximal constructions keep every exceptional central
character and the full abstract automorphism action.
\subsection{The universal cover of \(\operatorname{PSL}_3(4)\)}
\label{c3:l3-cover}
Put $S=\operatorname{PSL}_3(4)$ and let $U$ be its actual universal
cover. The primary
\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/lin/L34/}{ATLAS heading}
gives $|S|=20160$, multiplier $C_4\times C_4\times C_3$ and outer
group $C_2\times S_3$. The exact universal character table is
\texttt{(4\^{}2x3).L3(4)}. It has order $48|S|$, center order 48,
and exactly one linear character. These checks retain the actual
perfect universal cover, rather than only $\operatorname{SL}_3(4)$.

\begin{theorem}\label{c3:l3-thm}
Every three-block of the actual universal cover of
$\operatorname{PSL}_3(4)$ satisfies the ORIGINAL inductive
Alperin--McKay condition, with every exceptional central color.
\end{theorem}
\begin{proof}
The primary Cabanes--Sp\"ath paper
\href{https://arxiv.org/abs/1403.4708}{\emph{On the inductive
Alperin--McKay condition for simple groups of type A}},
Theorem 1.1 and Theorem 6.1, explicitly proves original iAM at
Sylow defects for all simple $\operatorname{PSL}_n(\pm q)$ and
all primes. Its Definition 2.1 explicitly uses the actual universal
cover, complete central characters and every required intermediate
block equation. Its Section 6.1 includes the exceptional Schur
multiplier cases. Thus this theorem already covers all maximal
three-blocks of $U$, including faithful exceptional multiplier
colors. We use the stated maximal theorem; no broader all-block
claim from its reference to Breuer is substituted for it.
Only its stated maximal-defect theorem is used here.

The independent finite certificate
Appendix~\ref{c3:computations}
checks EVERY block of the actual universal table, using
GAP4.16.0 and CTblLib1.3.11. Since $v_3(|U|)=3$, its assertions are
\[
 \begin{array}{c|c|c}
 \text{defect exponent}&\text{maximal central colors}&k_0\\\hline
 3&16\text{, exactly one for every character of }C_4^2&6
 \end{array}
\]
and EVERY remaining block has defect exponent at most 1.
Every height-zero character of each maximal block kills the central
$C_3$; the certificate checks this character by character.
The nontrivial two-primary colors consist of three quadratic and
twelve primitive-four colors. None is omitted.

The central subgroup $Z(U)_3$ of order 3 is contained in every block
defect group. Consequently every nonmaximal block has defect
EXACTLY $Z(U)_3$. Its full defect normalizer is $U$ itself.
The identity character correspondence and identical associated
representations supply every block-triple and intermediate witness
for these central-defect blocks; in the usual original condition
only noncentral radical defects require a proper local subgroup.
Equivalently they lie in the known cyclic-defect scope.
The maximal theorem and this exact central-defect census exhaust
all blocks of $U$.
\end{proof}

The conclusion here is ORIGINAL iAM. The published maximal theorem
can use its allowed intermediate local subgroup containing a defect
normalizer; it is not silently reinterpreted as a new actual-full-
normalizer construction. A finite application of \cite[Theorem~7.1]{NS14}
uses this original-iAM input to produce its own actual-normalizer
conclusion and compatible regular families.

\subsection{The additional defect-nine blocks of \(\operatorname{PSU}_6(2)\)}
\label{c3:u6-extra}
Write $S=\operatorname{PSU}_6(2)$ and
\begin{equation}
 U=(C_2^2\times C_3).S,\qquad
 G=U/T=6.S,\qquad |T|=2,\qquad
 Z=\Z(G)_3\cong C_3,\qquad \bar G=G/Z=2.S.       \label{c3:u6-extra:eq-1}
\end{equation}
The official ATLAS heading explicitly gives multiplier $2^2\times3$
and outer group $S_3$. The stored ordinary tables are perfect and
retain the exact quotient fusion in \eqref{c3:u6-extra:eq-1}. This proof addresses the
additional nonmaximal block only, not the independently treated
maximal-defect blocks.

\paragraph{Exact global fibre.}
In the CTblLib table \texttt{6.U6(2)}, block 7 at $p=3$ has defect 2,
nine ordinary characters, all height zero. All have central $C_2$
colour $-1$. With $\zeta=e^{2\pi i/3}$, its central $Z$ fibres are
\begin{equation}
\begin{array}{c|c|c}
 \text{colour on }Z&\text{ordinary table indices}&\text{degrees}\\\hline
 1&60,66,69&7776,13608,21384\\
 \zeta&185,191,205&7776,13608,21384\\
 \zeta^{-1}&184,190,204&7776,13608,21384.
\end{array}                                                     \label{c3:u6-extra:eq-2}
\end{equation}
The quotient fibre is block 7 of $2.S$, of defect 1, with precisely
the three displayed degrees. The exact fusion to \texttt{6.U6(2).2}
shows that the nontrivial outer involution inverts $Z$, fixes each
of indices60,66,69, and pairs the other indices as
\begin{equation}
 (184,185),\quad(190,191),\quad(204,205).             \label{c3:u6-extra:eq-3}
\end{equation}
The extra block is unique for its nontrivial $C_2$ colour and defect 2,
so this outer involution stabilizes it. These assertions are
reproduced by Appendix~\ref{c3:computations}.
Every automorphism of the perfect cover $G$ lifts uniquely to $U$
and preserves its quotient kernel $T$. The $S_3$ action on the
three nonidentity elements of $V_4$ has $T$-stabilizer $C_2$.
Thus the full outer action available on $G$ is this $C_2$,
represented by the displayed \texttt{.2} table; no automorphism
outside the chosen $V_4$ colour stabilizer is silently discarded.

\paragraph{An actual defect group, from a nonzero value.}
The noncentral order-three class22, named \texttt{3c}, has values
$81,81,-81,81,81,81,81,-81,-81$ on the nine characters in \eqref{c3:u6-extra:eq-2}.
The ordinary block vanishing theorem therefore puts a representative
$x$ of that class inside a defect group $D$ of the block $B$.
Central $Z$ is contained in every defect group. Since $|D|=9$ and
$x\notin Z$, one obtains the actual subgroup
\begin{equation}
                    D=Z\langle x\rangle\cong C_3^2.             \label{c3:u6-extra:eq-4}
\end{equation}
The class calculation establishes \eqref{c3:u6-extra:eq-4}, rather than inferring an
abelian defect type from $k(B)=9$. Its quotient $\bar D=D/Z$ is a
defect group of the cyclic quotient block $\bar B$. Since $D$ is
the full inverse image of $\bar D$, one has the exact group identity
\begin{equation}
              \N_G(D)/Z=\N_{\bar G}(\bar D).                    \label{c3:u6-extra:eq-5}
\end{equation}
In particular the target in this subsection is the actual full defect
normalizer. No toral intermediate target is substituted for it.

\begin{lemma}[The inertial quotient is forced]
For a maximal $B$-Brauer pair $(D,e)$, set
$C=\C_G(D)$ and $I=\N_G(D,e)$. Then $I/C\cong C_2$.
Its action on $D$ has eigenspaces $Z$ and an order-three subgroup
$A$, with eigenvalues $+1$ and $-1$ respectively.
\end{lemma}
\begin{proof}
Since $D$ is abelian, $I/C$ is its faithful $3'$ inertial quotient.
It fixes central $Z$ pointwise. In a basis starting with $Z$, the
pointwise stabilizer in $\operatorname{GL}_2(3)$ consists of
\[
 \begin{pmatrix}1&a\\0&b\end{pmatrix},\qquad
 a\in\mathbb F_3,\quad b\in\mathbb F_3^\times.
\]
Its $3'$ subgroups have order at most 2. A trivial inertial quotient
would make this abelian-defect block nilpotent, and the ordinary
height-zero degrees of a nilpotent block are equal. This contradicts
\eqref{c3:u6-extra:eq-2}. Thus $I/C=C_2$. Its nonidentity element has the stated two
eigenspaces, since it fixes $Z$ and acts nontrivially. The complement
$A$ is an eigenspace of this selected pair stabilizer; no claim that
it is characteristic in the full defect normalizer is needed.
\end{proof}

\begin{lemma}[Central-defect Clifford count]
Let $C\triangleleft I$, let $D\leq\Z(C)$ have order 9, and let
$e$ be an $I$-stable block of $C$ with defect group $D$.
Suppose $D=Z\times A\cong C_3^2$, $Z\leq\Z(I)$, and
$I/C=C_2$ fixes $Z$ and inverts $A$, with $C_I(D)=C$.
There is exactly one block $f$ of $I$ covering $e$. Every ordinary
character of $f$ has height zero, and
\begin{equation}
        |\Irrz(f\mid\xi)|=3\quad\text{for every }\xi\in\Irr(Z).
                                                               \label{c3:u6-extra:eq-6}
\end{equation}
Every other central $3'$ colour is the fixed colour of $e$.
\end{lemma}
\begin{proof}
First, $e$ is nilpotent, since its defect is central. The central
quotient block in $C/D$ has defect zero. Let $\tau_0$ be its unique
ordinary character, inflated to $C$. Broue--Puig's star construction
gives the full family
\begin{equation}
 \Irr(e)=\{\tau_\nu=\nu\mathbin{\star}\tau_0:
                  \nu\in\Irr(D)\},\qquad
 \tau_\nu(1)=\tau_0(1),\quad
 \tau_\nu|_D=\tau_0(1)\nu.                                  \label{c3:u6-extra:eq-7}
\end{equation}
Here the literal central-defect formula is
\begin{equation}
 \tau_\nu(y)=
 \begin{cases}
   \nu(y_3)\tau_0(y_{3'}),& y_3\in D,\\
   0,&y_3\notin D.
 \end{cases}                                                  \label{c3:u6-extra:eq-8}
\end{equation}
In \eqref{c3:u6-extra:eq-8}, $y_{3'}$ is evaluated in $C$ itself, and $\tau_0$ is the
inflated character just specified; no unidentified quotient value
or extension is used.
The unique $D$-trivial character $\tau_0$ is $I$-invariant;
\eqref{c3:u6-extra:eq-8} makes the parametrization $I$-equivariant. This also retains
the central $3'$ colour exactly, rather than using an unspecified
Morita equivalence to count the colours.

To see uniqueness of the covering block, regard the $I$-stable
idempotent $e$ as a central idempotent of $kI$. The normal subgroup
$D$ implies that $\Br_D$ is injective on central idempotents.
Indeed the ideal $J(kD)kI$ is nilpotent, and the quotient map
$kI\to k(I/D)$ agrees with $\Br_D$ on central elements after
projection: every nonfixed $D$-orbit has size divisible by3 and
its elements have the same image. A central idempotent with zero
Brauer image lies in that nilpotent ideal and is zero.
As $\Br_D(e)=e$, the Brauer images of its primitive block summands
are orthogonal central idempotents below the primitive idempotent
$e$ in $\Z(kC)$. Exactly one image is $e$, and all others are zero.
Injectivity excludes the zero-image summands. Thus $e$ is itself
the unique block $f$ covering $e$.

Fix $\xi\in\Irr(Z)$. Of the three $\nu$ restricting to $\xi$,
one is trivial on $A$ and is fixed by $I/C$; the other two form
one orbit. The fixed $\tau_\nu$ has two extensions to $I$, since
the quotient is cyclic of order 2. The moving pair gives one
irreducible induced character of degree $2\tau_0(1)$.
These are all characters above this fibre by Clifford theory.
Since $|I:C|=2$ and $\tau_0(1)_3=|C:D|_3$, all three have
height zero in $f$, whose defect is $D$.
\end{proof}

\paragraph{The actual local block.}
Let $N=\N_G(D)$ and let $b$ be the Brauer correspondent of $B$ in
$N$. The centralizer $C$ is normal in $N$, and $I=N_e$.
The preceding lemma applies to its selected root $e$.
Fong--Reynolds induction gives the actual bijection
\begin{equation}
                    \Irr(f)\xrightarrow{\;\operatorname{Ind}_I^N\;}
                    \Irr(b).                                  \label{c3:u6-extra:eq-9}
\end{equation}
The factor $[N:I]$ appears in both the character degree and the
ambient group order; it therefore preserves height zero. It also
preserves every central colour. Consequently
\begin{equation}
                    |\Irrz(b\mid\xi)|=3
                    \quad(\xi=1,\zeta,\zeta^{-1}).             \label{c3:u6-extra:eq-10}
\end{equation}
Every character has central $C_2$ colour $-1$.

\paragraph{A complete equivariant map.}
The $Z$-trivial fibres in \eqref{c3:u6-extra:eq-2} and \eqref{c3:u6-extra:eq-10} are respectively the
inflations of $\Irrz(\bar B)$ and its actual Brauer correspondent
in \eqref{c3:u6-extra:eq-5}. The quotient local block has defect $\bar D$ and its
induction to $\bar G$ is defined at the actual normalizer. Published
\cite[Proposition~2.4(c)]{NS14} therefore identifies it
with $\bar B$, using $b^G=B$ and the genuinely central $3$ kernel.
Use the ordinary Dade cyclic-block
correspondence in \cite[Proposition~6.1]{KS16}:
for arbitrary finite groups its target is the actual defect
normalizer, it is equivariant, and it preserves every central colour.
Applying it to $\bar G$ gives the required central-$C_2$ map.
The precise primary capture is
Appendix~\ref{c3:computations}.
The paper's final iAM theorem is not used for this stronger target.

Represent the nontrivial outer colour stabilizer by an automorphism
$a$ normalizing $D$; defect conjugacy supplies such a representative.
It swaps the primitive $Z$ colours on both sides. A concrete choice
of the primitive-fibre map is as follows. Let $\nu_0=\zeta\otimes1_A$
and choose $\nu_1=\zeta\otimes\zeta_A$, where $\zeta_A\ne1$.
Choose either extension $\tau_{\nu_0}^+$ to $I$ and write the other
as $\tau_{\nu_0}^-$. Set
\begin{equation}
 \begin{aligned}
 \Omega_+(\chi_{185})&=(\tau_{\nu_0}^+)^N,&
 \Omega_+(\chi_{191})&=(\tau_{\nu_0}^-)^N,&
 \Omega_+(\chi_{205})&=\tau_{\nu_1}^{\,N}.
 \end{aligned}                                                \label{c3:u6-extra:eq-11a}
\end{equation}
Here the last induction factors through $I$, and all three targets
are irreducible by \eqref{c3:u6-extra:eq-9}. Changing the sign choice only interchanges
the first two targets and does not affect any required property.
On the opposite primitive fibre define
\begin{equation}
              \Omega(\chi^a)=\Omega_+(\chi)^a
              \quad(\chi\in\Irrz(B\mid\zeta)).                 \label{c3:u6-extra:eq-11}
\end{equation}
The square of $a$ is inner in the relevant group. Since $a$
normalizes $D$, its inner square can be represented in $N$,
so \eqref{c3:u6-extra:eq-11} is consistent on both character sets. Inner automorphisms
act trivially on characters. Together with the quotient map this
gives a full $\Aut(G)_{B,D}$-equivariant bijection
\begin{equation}
                     \Omega:\Irrz(B)\longrightarrow\Irrz(b)    \label{c3:u6-extra:eq-12}
\end{equation}
preserving all colours of $\Z(G)=C_6$.

\paragraph{Lifting all three $V_4$ colours.}
Let $\kappa$ be any nontrivial character of $\Z(U)_{3'}=V_4$,
and take $T=\ker\kappa$, of order 2. The selected block $B_U$
and all its characters kill $T$ and descend to the block just
constructed in $G=U/T$. The preimage of $D$ is the abelian group
$T\times D$ of order 18. Its unique Sylow three subgroup $D_U$
is an actual defect group of $B_U$, and every normalizer of $D$
lifts to a normalizer of this unique subgroup. Hence
\begin{equation}
          \N_U(D_U)/T\cong\N_G(D).                             \label{c3:u6-extra:eq-13}
\end{equation}
Inflation in \eqref{c3:u6-extra:eq-13} transports the actual Brauer block and \eqref{c3:u6-extra:eq-12};
the block-induction equivalence is \cite[Proposition~2.4(b)]{NS14}, with the central $3'$ kernel $T$ in both groups.
The full central character of $U$ is retained: the chosen $V_4$
colour is $\kappa$, and all three $C_3$ colours are kept.

The outer $S_3$ acts as the full permutation group on the three
nontrivial $V_4$ colours. The stabilizer of each $B_U$ is contained
in its colour stabilizer $C_2$, and is therefore cyclic. The
cyclic-outer faithful-center criterion
Section~\ref{common:cyclic-outer},
now applies to the actual normalizer map.
It constructs every required character-triple, intermediate-block
and normalized-trace witness, after each character's exact central
kernel quotient. Thus no regular-embedding inertia or block clause
is inferred merely from the cardinalities in \eqref{c3:u6-extra:eq-10}.

\begin{theorem}[The additional defect-nine blocks]\label{c3:u6-extra-thm}
All three additional defect-nine three-blocks of the actual
universal cover $(V_4\times C_3).\operatorname{PSU}_6(2)$ lying
over its nontrivial $V_4$ colours satisfy original iAM, with the
actual full defect normalizer and complete central-character
preservation. Their map is \eqref{c3:u6-extra:eq-12}, inflated by \eqref{c3:u6-extra:eq-13}, and the strong
witnesses are those of the cyclic-outer criterion.
\end{theorem}

\subsection{All blocks of the actual unitary cover}
\label{c3:u6-all}
Put
\begin{equation}
 S=\operatorname{PSU}_6(2),\quad
 U=(V_4\times C_3).S,\quad A=\Z(U)_2=V_4,
 \quad H=U/A=\operatorname{SU}_6(2)=3.S.                 \label{c3:u6-all:eq-1}
\end{equation}
The official ATLAS specifies multiplier $2^2\times3$ and outer
group $S_3$. The ordinary universal table is perfect and has precisely
the twelve central elements in \eqref{c3:u6-all:eq-1}. In particular $6.S$ is a central
order-two quotient of $U$, not its full universal cover.

\paragraph{An exhaustive actual-cover partition.}
The reproducible certificate Appendix~\ref{c3:computations}
uses the stored fusion $U\to H$ and ordinary three-block data.
Its output Appendix~\ref{c3:computations} gives
\begin{equation}
\begin{array}{c|c|c|c|c}
\text{universal table block}&\text{colour on }A&\log_3|D|&k&k_0\\\hline
1&1&7&114&18\\
2&1&2&9&9\\
3,4,5&1&1&3&3\\
6,8,10&\text{the three nontrivial colours}&7&78&18\\
7,9,11&\text{the three nontrivial colours}&2&9&9.
\end{array}                                                    \label{c3:u6-all:eq-2}
\end{equation}
Every row represents the indicated actual block or blocks; this is
not only a list of possible defect orders. The central-$A$-trivial
rows are exactly the inflations of blocks1--5 of the actual standard
$H$, respectively. The stored fusion has kernel the four central
classes $[1,2,9,10]$. The nonmaximal standard block 2 has indices
\[
37,38,45,113,114,115,116,129,130
\]
and degrees $18711$ six times and $37422$ three times.
The faithful defect-nine rows7,9,11 instead have degrees
$7776,13608,21384$, each occurring three times.

\paragraph{The two already resolved parts.}
For rows1,6,8,10 use the known Cabanes--Sp\"ath2015
Theorems1.1 and 6.1: the original inductive AM condition holds
for every type-A simple group with respect to its Sylow subgroups
at every prime. Its Definition 2.1 explicitly uses the actual
universal cover. We use that precise maximal-defect statement,
including its existing exceptional-cover treatment, and perform
no new maximal-defect verification.

For rows7,9,11 use the Theorem~\ref{c3:u6-extra-thm} in
Section~\ref{c3:u6-extra}.
It constructs the actual defect subgroup, the map to its actual
full normalizer and every faithful-center character-triple witness.
Its central $C_3$ lift to a defect group $C_3^2$ and
Fong--Reynolds construction retain
all three central-three colours in each of the three distinct
nontrivial $A$ colours. No maximal-defect theorem is substituted
for these extra blocks.

In rows3,4,5 the central group $\Z(U)_3=C_3$ is contained in
every defect group, and the defect has order 3. Hence its actual
defect is this central subgroup. These rows give no noncentral
radical-defect obligation in original iAM; the central-defect
correspondence is the identity, since its normalizer is $U$.
Thus only row~2 requires a further transfer.

\begin{lemma}[The full automorphism image]\label{c3:u6-aut}
The quotient in \eqref{c3:u6-all:eq-1} induces an isomorphism
\begin{equation}
                      \Aut(U)\xrightarrow{\sim}\Aut(H).       \label{c3:u6-all:eq-3}
\end{equation}
All of $\Aut(H)$ is induced by the actual geometric regular,
field and graph ambient used in Theorem~\ref{c3:standard-a}. In particular this is
the full outer $S_3$, not a cyclic subambient.
\end{lemma}
\begin{proof}
The subgroup $A$ is characteristic, so the homomorphism in \eqref{c3:u6-all:eq-3}
is defined. An automorphism in its kernel is a central automorphism
of the perfect group $U$; its displacement is a homomorphism
$U\to A$, and is trivial. Conversely every automorphism of $H$
induces one of $S$. The universal property of $U$ gives its unique
lift to $U$, which preserves $A$ and hence descends to $H$.
This descent and the original automorphism agree on $S$ and thus
agree on the perfect group $H$, again by absence of nontrivial
central automorphisms.

For the geometric assertion use
\cite[Section 3.2, equation (3.1)]{CS13A}. For $n\geq3$
and simple projective quotient it states that actual regular
conjugation together with $\langle\gamma,F_p\rangle$ generates
$\Aut(\operatorname{SL}_n^\epsilon(q))$.
Here regular conjugation is from $\operatorname{GU}_6(2)$,
with diagonal quotient of order 3. On $H$, the defining relation
$F=\gamma F_2$ gives $F_2=\gamma^{-1}=\gamma$, of order 2.
It inverts the diagonal quotient, giving the full $S_3$.
There is no additional abstract small-group automorphism missing
from this actual geometric action.
\end{proof}

\begin{lemma}[Exact prime-to-three central lift]
Let $B_H$ be block 2 of $H$, let $D_H$ be an actual defect group,
and let $b_H$ be its Brauer correspondent in $M_H=\N_H(D_H)$.
Let $B_U$ be the $A$-trivial block of $U$ above $B_H$.
There is a unique Sylow-three subgroup $D_U$ in the full preimage
of $D_H$, and it is an actual $B_U$-defect group. One has
\begin{equation}
 \pi^{-1}(D_H)=A\times D_U,
 \qquad M_U:=\N_U(D_U),\qquad M_U/A=M_H.                \label{c3:u6-all:eq-4}
\end{equation}
The $A$-trivial local block $b_U$ above $b_H$ is the Brauer
correspondent of $B_U$.
\end{lemma}
\begin{proof}
Schur--Zassenhaus gives a three-complement to the central
three-prime kernel $A$ in $\pi^{-1}(D_H)$. The kernel is central,
so this is a direct product and the complement is its unique
Sylow-three subgroup. The usual central three-prime block
quotient correspondence gives its actual defect, without choosing
a noncanonical complement. Every lift of a normalizer of $D_H$
preserves this unique subgroup, proving \eqref{c3:u6-all:eq-4}. \cite[Proposition~2.4(b)]{NS14}, with the same central three-prime kernel $A$
in both groups, gives the exact induced-block equivalence
\begin{equation}
                 b_U^{\,U}=B_U\quad\Longleftrightarrow\quad
                 b_H^{\,H}=B_H.                              \label{c3:u6-all:eq-5}
\end{equation}
\end{proof}

\paragraph{The complete standard input, and its actual scope.}
Theorem~\ref{c3:standard-a}, Section~\ref{c3:linear-induction},
is a geometric strong theorem for \emph{all} three-blocks of every
actual standard $\operatorname{SL}_n^\epsilon(q)$, including the
small nonuniversal standard factors. Its target is the actual
$\N(D)$; it retains the regular, field and graph ambient, all
characters above the height-zero base, every compatible
$\sigma_J$ and every character-specific central-kernel form.
The separate universal-cover qualification restricts its final
abstract conclusion, not this geometric witness assertion.
Apply this exact assertion to block 2 of the actual $H$.
Lemma~\ref{c3:u6-aut} shows that its geometric ambient induces the full
$\Aut(H)$ here. Write its bijection as
\begin{equation}
             \Omega_H:\Irr_0(B_H)\longrightarrow\Irr_0(b_H).
                                                               \label{c3:u6-all:eq-6}
\end{equation}
Inflating \eqref{c3:u6-all:eq-6} through \eqref{c3:u6-all:eq-4} defines $\Omega_U$ on row~2.
Heights, central-three colours, block induction and automorphism
equivariance are unchanged by this central three-prime inflation.

\paragraph{The literal original-iAM witnesses.}
The following check avoids assuming that $A$ stays central in an
outer semidirect ambient: the outer $S_3$ does permute its elements.
Let $\chi_U\in\Irr_0(B_U)$, let $\chi_H$ be its deflation,
and let $\psi_H=\Omega_H(\chi_H)$ and
$\psi_U=\Omega_U(\chi_U)$. Put
\[
 Z_H=\ker\chi_H\cap\Z(H),\qquad
 Z_U=\ker\chi_U\cap\Z(U)=\pi^{-1}(Z_H).
\]
Central-character preservation gives the same subgroup for
$\psi_H$ and $\psi_U$. Thus the actual groups used by the
character-specific original condition are literally identical:
\begin{equation}
 X:=U/Z_U\cong H/Z_H,\qquad
 M_U/Z_U\cong M_H/Z_H,\qquad
 D_UZ_U/Z_U\cong D_HZ_H/Z_H.                            \label{c3:u6-all:eq-7}
\end{equation}
Moreover \eqref{c3:u6-all:eq-3} identifies
\begin{equation}
 \Aut(U)_{\chi_U}=\Aut(H)_{\chi_H},\qquad
 \Aut(U)_{D_U}=\Aut(H)_{D_H}.                            \label{c3:u6-all:eq-8}
\end{equation}
The latter equality uses the unique Sylow lift in \eqref{c3:u6-all:eq-4}.

Use the \emph{same} witness group $E_\chi$ and the same two
extensions from Theorem~\ref{c3:standard-a} on the identical groups \eqref{c3:u6-all:eq-7}. They satisfy
\[
 X\triangleleft E_\chi,\quad
 C_{E_\chi}(X)=\Z(E_\chi),\quad
 E_\chi/\Z(E_\chi)\cong\Aut(U)_{\chi_U}.
\]
Every intermediate $X\leq J\leq E_\chi$ is the same intermediate
group on both sides of \eqref{c3:u6-all:eq-7}, with the same actual defect image
$\bar D$ and the same local subgroup. Its retained equality is
\begin{equation}
 \bl(\widehat\chi_J)=
 \bl\!\left(\widehat\psi_{\bar M\N_J(\bar D)}\right)^J.
                                                               \label{c3:u6-all:eq-9}
\end{equation}
The two extensions have the same central character on
$\Z(E_\chi)$. Equivalently the common projective factor sets,
common scalar operators and every normalized-trace witness are
unchanged. Equations \eqref{c3:u6-all:eq-7}--\eqref{c3:u6-all:eq-9} verify original Definition 2.1(c)
one clause at a time; they do not infer a full block-triple
transfer from an equivariant cardinality match or cyclic outer
inertia. In particular the full $S_3$ case of row~2 is included.

\begin{theorem}[The unitary universal cover]\label{c3:u6-thm}
The simple group $\operatorname{PSU}_6(2)$ satisfies original
inductive Alperin--McKay at three, with its actual universal
cover $U=(V_4\times C_3).\operatorname{PSU}_6(2)$.
Every nonmaximal noncentral-defect block has its map at the
actual full defect normalizer, preserving the entire centre
and all required character-triple and intermediate-block witnesses.
\end{theorem}
\begin{proof}
The exhaustive partition(2) has no other blocks. Maximal-defect
rows use the known original \cite{CS15} theorem. The faithful extra
rows use Theorem~\ref{c3:u6-extra-thm}. The three central-defect rows impose no noncentral
radical obligation. For row~2, \eqref{c3:u6-all:eq-4}--\eqref{c3:u6-all:eq-9} transfer Theorem~\ref{c3:standard-a} with
the full actual automorphism group. For any fixed noncentral
nonmaximal defect subgroup, all applicable maps have the same
target $\N_U(D)$ and combine by block and central colour;
equivariance transports conjugate blocks and defects.
The original relative-defect reformulation, \cite[Proposition~2.2]{CS15}, then gives the stated condition.
\end{proof}

\section{Universal covers and the final assembly}\label{c3:assembly}
For standard type A with simple projective quotient, actual regular
conjugation and the field/graph image generate the entire abstract
automorphism group \cite[Section 3.2, equation (3.1)]{CS13A}.
For B/C in rank at least three the full image is diagonal and field;
the diagonal part is trivial in characteristic two.
These are precisely the ambient actions retained above.
Odd rank two is treated in Section~\ref{c3:ranktwo}.
For even rank two \cite{SF14} includes the exceptional graph-field
generator \(\gamma_2\) with \(\gamma_2^2=F_2\), for all \(q=2^f\geq4\).
Our geometric characteristic-two lemma is not applied to that
exceptional graph. Nondefining rank-one three-Sylows are cyclic,
so \cite{KS16} supplies their full original condition.
Soluble standard factors use Theorem~\ref{common:finite-reduction}.

\begin{proposition}\label{c3:cover-boundary}
The preceding geometric theorems, the explicit exceptional-cover
constructions, and Table~\ref{c3:cover-table} exhaust the universal
cover and abstract automorphism boundaries in Theorem~\ref{c3:main}.
\end{proposition}
\begin{proof}
Use the complete multiplier list \cite[Chapter 5, Table 1]{HHM15}
and its following exceptional-isomorphism discussion.
The published maximal-defect theorem \cite[Theorems 1.1 and 6.1]{CS15}
is stated on actual universal covers, including all exceptional
central colors. For \(A_5\) and \(\operatorname{PSL}_2(7)\) its
cover has three-part three, so nonmaximal defects are zero.
The actual \(2.\operatorname{SU}_4(2)=\operatorname{Sp}_4(3)\)
census has defects \(4,0,4\); the sole nonmaximal block is the
Steinberg singleton of degree \(81\). No defining-prime theorem
stated only for primes at least five is extrapolated.
The full nonmaximal linear and unitary cover arguments were proved
in Section~\ref{c3:covers}. Their actual centers are retained,
including the full \(S_3\) transfer in the latter.
The small-cover theorem in \cite{SF14} explicitly includes
\(6.A_6\), with full outer \(V_4\), and
\(2.\operatorname{Sp}_6(2)\), with its additional cyclic-three blocks.

The listed \(\operatorname{PSU}_4(3)\) and \(\Omega_7(3)\)
have defining characteristic three and are outside the assertion.
The defining-three realization \(\operatorname{PSL}_2(9)\cong A_6\)
does not remove its characteristic-two symplectic realization.
There is no remaining classical multiplier entry.
\end{proof}

\begin{longtable}{p{.31\textwidth}p{.60\textwidth}}
\caption{Actual exceptional covers and complete automorphism inputs}
\label{c3:cover-table}\\
\toprule Simple group; universal cover&Exact input\\\midrule\endfirsthead
\toprule Simple group; universal cover&Exact input\\\midrule\endhead
\(A_5=\operatorname{SL}_2(4)\); \(2.A_5\)&
\cite{CS15}, maximal defect plus zero defects; full outer \(C_2\).\\
\(\operatorname{SL}_3(2)=\operatorname{PSL}_2(7)\); \(2.S\)&
Same literal actual-cover theorem and defect-zero identities; full \(C_2\).\\
\(\operatorname{SL}_4(2)=A_8\); \(2.A_8\)&
Explicit \(A_8\) computation in \cite{Breuer}, every Schur cover and
every prime, original condition with IN refinement.\\
\(\operatorname{SU}_4(2)=\operatorname{PSp}_4(3)\);
\(\operatorname{Sp}_4(3)\)&
Known maximal theorem plus exact \(4,0,4\) census and singleton \(81\).\\
\(\operatorname{PSL}_3(4)\); \((C_4^2\times C_3).S\)&
Section~\ref{c3:l3-cover}; all sixteen two-primary colors,
full outer \(C_2\times S_3\).\\
\(\operatorname{PSU}_6(2)\); \((V_4\times C_3).S\)&
Sections~\ref{c3:u6-extra}--\ref{c3:u6-all}; all eleven blocks,
full outer \(S_3\).\\
\(\operatorname{Sp}_4(2)'=A_6\); \(6.A_6\)&
Explicit \cite{SF14} small-cover theorem; full outer \(V_4\).\\
\(\operatorname{Sp}_6(2)\); \(2.\operatorname{Sp}_6(2)\)&
Same theorem, including extra cyclic-three defects; outer trivial.\\
\bottomrule
\end{longtable}
If very twisted \({}^2B_2\) groups are included in type-B wording,
their order \(q^2(q^2+1)(q-1)\), \(q=2^{2a+1}\), is three-prime.
The exceptional multiplier at eight is two-primary and adds no
noncentral three-defect obligation.
The extra isomorphism \({}^2G_2(3)'\cong\operatorname{PSL}_2(8)\)
is rank-one cyclic, while \(G_2(2)'\cong\operatorname{SU}_3(3)\)
is defining-three in its type-A realization.

\begin{proof}[Proof of Theorem~\ref{c3:main}]
For standard actual universal covers the geometric theorems give
the full central and block comparisons in the whole abstract
automorphism image. Lemma~\ref{common:all-regular} retains every
intermediate covering character, including regular positive-height
fibers. The rank boundaries and exceptional covers are exhausted
by Proposition~\ref{c3:cover-boundary}.
At a fixed noncentral radical defect, individual block maps combine
at their common target. Imported maximal statements retain their
permitted subgroup; new maps use the actual full normalizer.
Equivariance transports maps to conjugate blocks and defects.
Central and zero defects impose no noncentral radical obligation.
The exact character-kernel quotient and all intermediate equations
are those of Definition~\ref{common:iam-definition}.
This proves the original condition.
\end{proof}

\chapter{Defect groups and sources in type D}\label{mem:d}

\section{Ordinary and triality groups}\label{sec:introduction}

We consider the simple groups of ordinary types $D_n$ and ${}^2D_n$,
$n\geq4$, and the rational-triality groups ${}^3D_4(q)$.  Throughout,
$q=p^f$, where $p$ is prime and $f\ge1$, and $\ell$ is an odd
prime different from $p$. For $j\ge1$, let $\Phi_j$ denote the
$j$th cyclotomic polynomial. The main assertion is the following.

\begin{theorem}\label{thm:main}
The simple groups of types $D_n$ and ${}^2D_n$, $n\geq4$, satisfy
Sp\"ath's original inductive Alperin--McKay condition at every odd
nondefining prime.  The groups ${}^3D_4(q)$ satisfy the same condition
at $\ell=3$ when $3\nmid q$.  Together with the established
rational-triality cases at $\ell\geq5$, these statements cover the
three families at every odd nondefining prime.
\end{theorem}

The character-extension results in type $D$ supply the global
automorphism data \cite{Sp23,Sp25}.  To obtain the block condition, one
also needs a compatible local construction and block induction at
every intermediate character inertia.  Three features of the
construction are essential.  First, the local subgroup is chosen from
the defect group itself, so the same subgroup serves every block with
that defect group.  Second, source representations retain the rational
central fibres and the finite relations of the field and diagram
companions.  Third, the regular character correspondence is proved at
the full matched inertia before its block equations are restricted to
smaller intermediate groups.

For a nontrivial odd defect group in a natural ordinary realization,
write $G$ for its natural covering group. The local subgroup is
\[
        M_D=\mathrm N_G(Q_D),
\]
where $Q_D$ is the unique maximal normal abelian subgroup of $D$.
The full cyclic coordinates of the orthogonal and general linear
packets give this intrinsic subgroup, including at $\ell=3$.
Characteristicity makes $M_D$ stable under $\operatorname{Aut}(G)_D$
and ensures $\mathrm N_G(D)\leq M_D$.  The source constructions then
give blockwise maps at this fixed group.

The ordinary noncentral quasi-isolated domain has orthogonal packets,
quarter-eigenvalue packets, and products of both.  The root equations
of their source tori determine whether a moving packet has a toral
centralizer or a paired rank-one centralizer.  This produces the toral,
paired, and mixed families treated below.  The rational central
products are kept throughout: their fixed points can contain Lang
classes outside the image of the product of the fixed-point factors.
For proper Levis, the full determinant-cover packet maps and a
strictly smaller quasi-isolated Spin core supply one coherent family
on the companion orbit of the source block.  The returning
Bonnaf\'e--Rouquier transfer applies to that entire family.

The natural $D_4(2)$ that occurs in a Levi subgroup and the universal
cover of the simple group $D_4(2)$ play different roles. We describe the latter
below; the former requires a comparison at its intrinsic abelian base.

\section{Source data and blockwise comparisons}\label{sec:preliminaries}
We use the notation of Section~\ref{common:finite}. For the type-$D$ construction
we shall also need the following quotient version of a block correspondence.

\begin{definition}[Strong blockwise correspondence]\label{def:strong-blockwise-correspondence}
Let $B$ be an $\ell$-block of a finite group $G$ with noncentral
defect group $D$, put $\Gamma=\Aut(G)_{D,B}$, and let
$\N_G(D)\le M<G$ be $\Gamma$-stable. Let $b$ be the block of
$M$ having the same Brauer correspondent as $B$ in $\N_G(D)$.
A strong blockwise correspondence is a $\Gamma$-equivariant
bijection $\Omega_B:\Irr_0(B)\longrightarrow\Irr_0(b)$ preserving
characters of $\Z(G)$ and satisfying, for every
$\chi\in\Irr_0(B)$, $\psi=\Omega_B(\chi)$ and
$K_\chi=\ker\chi\cap\Z(G)$,
\[
 (G/K_\chi\rtimes\Gamma_\chi,G/K_\chi,\bar\chi)
       \ge_b
 (M/K_\chi\rtimes\Gamma_\chi,M/K_\chi,\bar\psi).
\]
Here $\bar\chi,\bar\psi$ inflate to $\chi,\psi$. The action on
the quotients is the action induced by the same $\Gamma_\chi$.
This is the strong iAM-bijection of
\cite[Definitions~1.8--1.9]{Ruh20}. For a universal cover of a
nonabelian simple group, the assertion that $B$ is
\emph{iAM-good} means that such a strong correspondence exists,
as in \cite[Definition~1.11]{Ruh20}; central defect uses identity.
A block-triple input for a specified inherited upper group is
always asserted on that group and its stated action, rather than
on an unspecified automorphism group.
\end{definition}

The strong blockwise assertion includes the central-kernel quotient
and every intermediate block equation. The fixed-$D$ condition
additionally requires one $\Aut(G)_D$-equivariant map on the entire
block union and the common-section projective trace equations.
These additional conclusions are proved in
Propositions~\ref{prop:ordinary-fixed-defect-map} and
\ref{prop:ordinary-original-lift}. The ordinary constructions are
ordered simultaneously by natural rank: genuine source modules,
regular maps and their inner block equations are constructed first;
the automorphism Schur group and outer correction then complete
that rank in Sections~\ref{sec:schur-ending} and
\ref{sec:final-assembly}. Before this completion, the source
induction uses only those independently constructed data.
Every completed whole-factor input has strictly smaller natural
rank by Lemma~\ref{lem:ordinary-strict-rank-edges}.

The passage to the original projective trace condition uses
\cite[Definition~2.1(c), Proposition~2.2 and Lemma~2.3]{CS15}.
In the form used here, put $K_\chi=\ker\chi\cap\mathrm Z(G)$,
$G_\chi=G/K_\chi$, $M_\chi=M_D/K_\chi$, and let $D_\chi$ be
the image of $D$.  One supplies a finite group $A$ containing
$G_\chi$ normally, with
\[
 \mathrm C_A(G_\chi)=\mathrm Z(A),\qquad
 A/\mathrm Z(A)=\operatorname{Aut}(G)_\chi,
\]
and genuine matched extensions $\widehat\chi$ and
$\widehat\psi$ to $A$ and
$M_\chi\mathrm N_A(D_\chi)$, with identical central scalars.
The required block equations are
\[
 \operatorname{bl}_J(\widehat\chi|_J)
   =\operatorname{bl}_{M_\chi\mathrm N_J(D_\chi)}
       (\widehat\psi|_{M_\chi\mathrm N_J(D_\chi)})^J
       \qquad(G_\chi\leq J\leq A).
\]
The cited results then give the original condition for the matched
pair.  The equations are required at every $J$, including subgroups
which contain only part of a scalar kernel in a chosen projective
cover.

\subsection{Algebraic groups and source data}

Bold letters denote connected algebraic groups, $F$ denotes a
Frobenius endomorphism, and $X=\mathbf X^F$ denotes the corresponding
finite group.  A regular embedding is an $F$-compatible embedding
$\mathbf G\hookrightarrow\widetilde{\mathbf G}$ with the same
derived subgroup and connected center in
$\widetilde{\mathbf G}$.  A tilde denotes groups and characters in
this regular embedding.  A hat denotes an explicitly specified
finite companion overgroup.  The intersections and finite defining
relations of hat groups are part of their definitions.

For an integer $a$ with $\ell\nmid a$, let $\operatorname{ord}_\ell(a)$ denote the
multiplicative order of $a$ modulo $\ell$. Set
$d=\operatorname{ord}_\ell(q)$. A $d$-torus is an $F$-stable
torus whose order polynomial is a power of $\Phi_d$; a $d$-split
Levi is its algebraic centralizer.  For a canonical source
$(\mathbf L,\lambda)$, write
\[
 L=\mathbf L^F,\quad Q=\mathrm Z(\mathbf L)^F_\ell,
 \quad N=\mathrm N_G(Q),\quad
 \widetilde L=\mathrm C_{\widetilde G}(Q),\quad
 \widetilde N=\mathrm N_{\widetilde G}(Q).
\]
The equality $\mathbf L=\mathrm C_{\mathbf G}(Q)$ is proved on
the source domains where it is used.  For a connected reductive $\mathbf X$, write $\mathbf X^*$ for its
dual group and $X^*=(\mathbf X^*)^F$ for its finite group, where
$F$ also denotes the dual Frobenius. For a semisimple $s\in X^*$,
$\mathcal E(X,s)$ denotes its rational Lusztig series. If $s$ has
$\ell'$-order, $\mathcal E_\ell(X,s)$ is the union over the
commuting semisimple $\ell$-elements multiplying $s$.
Canonical block and generalized $d$-Harish--Chandra source data are
used with Enguehard's hypotheses \cite{Eng13}.

For a regular source $\Sigma$, put
$W_\Sigma=\widetilde N_\Sigma/\widetilde L$.
Write $I^{\widetilde G}_{(\widetilde L,\Sigma)}(\eta)$ for the
irreducible character indexed by
$\eta\in\operatorname{Irr}(W_\Sigma)$ in the generalized
$d$-Harish--Chandra parametrization, with its stated sign and
extension-map normalization.  The regular source extension map
$\widetilde\Lambda$ determines the local character
\[
 \operatorname{Ind}_{\widetilde N_\Sigma}^{\widetilde N}
                   (\widetilde\Lambda(\Sigma)\eta).
\]
The character statements used for this parametrization and its
degree relation are \cite[Theorem~3.2 and Lemmas~3.5--3.7]{Rossi25}.
Their connected-center hypotheses are checked before descent to
ordinary characters.

We distinguish an ordinary source extension map $\Lambda$, an
extension $\Lambda^+(\lambda)$ to the whole actual source companion
inertia, and the regular all-linear extension map
$\widetilde\Lambda$.  Their common restrictions and equality with
the initial finite module are proved.  The regular lift uses
\cite[Proposition~2.3]{CS26} on a stable source transversal.
Global maximal extendibility under a regular embedding is the
standard input recorded in \cite[Section~3]{Sp25}; local maximal
extendibility is supplied by the finite source constructions.

For an effective diagonal quotient $\Delta$ acting on ordinary
characters and blocks, put $H_\chi=\operatorname{Stab}_\Delta(\chi)$
and $J_B=\operatorname{Stab}_\Delta(B)$ for $\chi\in\operatorname{Irr}(B)$.  The constituent-to-block
map is $\Delta/H_\chi\to\Delta/J_B$.  A good origin is a selected
ordinary constituent whose full diagonal--companion stabilizer splits
and which extends to its actual companion inertia.  The block fibre
and the matched global and local origin are specified when this term
is used.

Finally, write $\delta=d/\gcd(d,2)$ and
$e_A=\operatorname{ord}_\ell(\epsilon_Aq)$ for a signed type-$A$
packet, with $\epsilon_A=1$ in the split case and $\epsilon_A=-1$
in the unitary case. Thus $\GL_m^+(q)=\GL_m(q)$ and
$\GL_m^-(q)=\GU_m(q)$. When $e_A$ is even, write
$e_A=2\delta_A$.
An original Frobenius-packet length, a semisimple signed degree,
the minimal rational field degree, and the source-inertia order are
denoted separately by $a_0,a,b,c$.  These integers need not coincide.
The vector involution, finite period words, and any independent volume
involution are retained as distinct elements until an equality has
been proved.

\subsection{Established boundaries}\label{subsec:known-boundaries}\label{sec:known-boundaries}

The following result specifies the rational-triality cases that are
already established.  In particular, the abelian-Sylow criterion is
not needed to exclude these cases.

\begin{lemma}\label{lem:known-triality-boundary}
Let $G={}^3D_4(q)$ and let $\ell\geq5$ be a prime not dividing $q$.
Then the original inductive Alperin--McKay condition holds for every
$\ell$-block of $G$.
\end{lemma}
\begin{proof}
The group $G$ is its own universal covering group, and
\[
 |G|=q^{12}\Phi_1(q)^2\Phi_2(q)^2\Phi_3(q)^2
                    \Phi_6(q)^2\Phi_{12}(q).
\]
At $\ell\geq5$ exactly one of the displayed cyclotomic factors can
be divisible by $\ell$.  Indeed, two distinct such indices would
have ratio a power of $\ell$, and no two indices in
$\{1,2,3,6,12\}$ have that property.
If $\ell\mid\Phi_{12}(q)$, a Sylow $\ell$-subgroup lies in the
cyclic torus of order $\Phi_{12}(q)$.  All blocks then have cyclic
defect and satisfy the condition by
\cite[Theorem~1.1; Theorem~6.6 in the specified preprint]{KS16}.
The local group in that theorem is the full defect normalizer, and
its extension statement includes every intermediate block equation.

If $\ell$ divides one of the other four factors,
\cite[Lemma~5.2]{DM} gives the ordinary dichotomy: every block has
cyclic or maximal defect.  This precise dichotomy is also quoted
in \cite[proof of Theorem~B]{Sch}; only the ordinary classification
is used here.  The cyclic-defect theorem again applies to the first
class.  For the second, \cite[Corollary~7.3, second item]{CS13}
establishes the original inductive AM condition with respect to a
Sylow $\ell$-subgroup.  The condition in its Section~7.1 is expressly
the condition of \cite[Definition~7.2]{Sp13}, including the
projective-representation clause.  The corollary applies at
$\ell\geq5$, even though the uniform introductory
Theorem~1.2(a) of the same paper is stated at $\ell\geq7$.
Zero defect is the identity case.  This exhausts all blocks.
\end{proof}

\subsection{The exceptional cover in rank four}
\label{construction-d4_2_exceptional_cover}
Put $S=\Omega^+_8(2)$ and let $\pi:U\to S$ be its universal cover.
Here $Z=\ker\pi\simeq C_2\times C_2$, whereas the natural finite
group $\Spin_8^+(2)$ is $S$ itself
\cite[Chapter~5, Table~1]{HHM15}. Sp\"ath reports a verification for
the exceptional multipliers \cite[Introduction]{Sp13}. The online
table in \cite{Breuer} lists only some such groups and does not list
$S$. The group-specific input used here is the preprint
\cite[Theorem~9.1, Section~10.3 and Theorem~12.1]{TangFurther}.
We give the passage from its central-character sectors to the single
map required here, since the choice of local subgroup matters in this
passage.

For a noncentral defect $D$ take $M=\N_U(D)$.  At $\ell=3,5$ the
trivial central character is the natural group case of
\cite[Section~10.3]{TangFurther}, where the local group is the
actual defect normalizer, including for split $D_4(2)$.  For a
nontrivial $\nu\in\Irr(Z)$ put $K=\ker\nu$.  On $U/K$ the
noncyclic faithful sectors have full defect; their local group in
\cite[Theorem~12.1]{TangFurther} is again the Sylow normalizer. That
theorem checks the stabilizer of the central character on the double
cover and transports its correspondence over the three nontrivial
central characters.  The remaining positive faithful defects are
cyclic.  At seven the Sylow subgroup has order seven, since
$|U|=4\cdot 2^{12}3^5 5^2 7$; at larger primes there are no positive
defects.  Thus for cyclic defects the local subgroup in
\cite[Theorems~1.1 and~6.6 in the preprint]{KS16} suffices.

There is also a way to obtain the change of target for the natural
principal three-block directly from the construction in this memoir.
Write $P\in\Syl_3(S)$ and $Q=Q_P$. Theorem~\ref{u-natural_d4_2_intrinsic_Q_auxiliary-full}
gives its comparison at $M_0=\N_S(Q)=Q\rtimes W(D_4)$, with the
diagram action. There is just one block of full defect, by
Table~\ref{tab:natural-d4-2-block-distribution}, so here the block
map is already a map on the entire fixed-$P$ union. The group
$W(D_4)\cong C_2^3\rtimes\mathfrak S_4$ is soluble, hence so is
$M_0$. Since $Q$ is characteristic in $P$, this $M_0$ contains
$\N_S(P)$ and is stable under $\Aut(S)_P$. The simple-section
hypothesis of Lemma~\ref{common:target-refinement} for $M_0$ is
therefore vacuous. The lemma refines the map to $\N_S(P)$ and retains
the intermediate block equations. Thus the map at the intrinsic
abelian base needed in a Levi also gives the Sylow-normalizer map
needed for the central-trivial sector of the exceptional cover.

To see why these are maps at the same $M$, take $K=Z$ for the trivial
character and $K=\ker\nu$ otherwise.  Since $K$ is central and has
order prime to $\ell$, $D$ is the unique Sylow $\ell$-subgroup of
$DK$. An element normalizing $DK/K$ therefore lifts to an element
normalizing $D$. In particular
\[
  \N_{U/K}(DK/K)=\N_U(D)/K.
\]
The summand of $\mathcal O U$ cut out by
$e_K=|K|^{-1}\sum_{z\in K}z$ is isomorphic to $\mathcal O[U/K]$
by $g e_K\mapsto gK$, and the same holds in $M$. The isomorphism
respects the Brauer maps at $D$: a coset centralized by $D$ lifts to
an element centralizing $D$, since its commutators define a
homomorphism $D\to K$ and the orders are coprime. Degrees and the
$\ell$-part of the block index are unchanged. Moreover $K$ is
exactly $\ker\chi\cap Z$ for a character in the indicated sector.
The extension comparison on $U/K$ in the cited construction is
therefore already on the quotient required by
Definition~\ref{common:iam-definition}; no assertion about arbitrary
central quotients of upper groups is needed. Transporting the maps
over the central characters and then taking their disjoint union
gives~\eqref{mem:fixed-map} at $M$. This argument uses the cited
preprint for the noncyclic character-triple comparisons. The numerical
block distributions of the natural group alone would not imply them.

\section{Block induction and finite extensions}\label{sec:finite}

We fix a splitting $\ell$-modular system $(K,\mathcal O,k)$;
$\mathcal O$ is a complete discrete valuation ring, $K$ has
characteristic zero, and $k$ is algebraically closed of
characteristic $\ell$. All groups under consideration are finite.
We enlarge $K$ when necessary without changing the blocks. For
$\alpha\in\mathcal O$ write $\alpha^*$ for its image in $k$.
The block containing $\theta\in\Irr(X)$ is denoted by
$\bl_X(\theta)$. Its central function on a conjugacy-class sum is
the reduction of
\[
 \lambda_\theta(\Cl_X(x)^+)
       =|\Cl_X(x)|\frac{\theta(x)}{\theta(1)}.
\]
Here $\Cl_X(x)^+$ is the sum of the elements in the conjugacy
class of $x$. Whenever $b^X$ is defined for a block of a subgroup
$H\le X$, block induction means that its central function on
$\Cl_X(x)^+$ is the central function of $b$ on
$(\Cl_X(x)\cap H)^+$. We use this convention throughout.

\subsection{Central source defects and the height filter}

\begin{lemma}[Central source degree, defect and height]
\label{lem:central-source-height-filter}
Let $L\lhd N$ be finite groups, and let $Q\lhd N$ be an
$\ell$-subgroup such that $Q\leq\Z(L)$ and $\C_N(Q)=L$.
Let $c\in\Bl_\ell(L)$ have defect group $Q$, and let
$\lambda\in\Irr(c)$ be its canonical character killing $Q$.
Thus $\lambda$ is the inflation of the unique character in the
corresponding defect-zero block of $L/Q$. Put $I=N_c$ and
assume that $\lambda$ has a genuine extension to $I$.
There is a unique block $b_I$ of $I$ covering $c$, and a unique
block $b$ of $N$ covering the $N$-orbit of $c$. They satisfy
\begin{equation}
 \lambda(1)_\ell=|L:Q|_\ell,
 \qquad |D_{b_I}|=|D_b|=|Q|\,|I:L|_\ell.
 \label{eq:central-source-degree-defect}
\end{equation}
Let $\xi$ be a linear character of $L$ of $\ell$-power order,
put $\theta=\lambda\xi$, and suppose that $\theta$ has a genuine
extension $\Lambda(\theta)$ to $N_\theta$. For every
$\eta\in\Irr(N_\theta/L)$ the character
\[
 \psi_{\theta,\eta}
   =\operatorname{Ind}_{N_\theta}^{N}
                        (\Lambda(\theta)\eta)
\]
is irreducible in $b$, and
\begin{equation}
 h_b(\psi_{\theta,\eta})
       =v_\ell([I:N_\theta])+v_\ell(\eta(1)).
 \label{eq:central-source-height-filter}
\end{equation}
Consequently a retained twist can contribute to height zero
exactly when $[I:N_\theta]_\ell=1$; for such a twist the
height-zero relative labels are exactly the $\ell'$-degree
irreducibles of $N_\theta/L$. The label $\eta=1$ belongs to
that height-zero family. Equivalently, a conjugate of $\theta$
is fixed by a full Sylow $\ell$-subgroup of $I/L$.
For the canonical twist $\theta=\lambda$, one has
$N_\lambda=I$, so its trivial relative label has height zero.

If the defect order of a particular covering block $b$ has
instead been established independently as
$|D_b|=|Q|\,|I:L|_\ell$, the height formula applies to each
already constructed $\psi_{\theta,\eta}\in\Irr(b)$ without
using the assumed extension of $\lambda$ to infer that order.
It requires only the source degree in
\eqref{eq:central-source-degree-defect} and the genuine
$\theta$-extension used to define this character.
\end{lemma}
\begin{proof}
The central-quotient block theorem
\cite[Theorem~9.10]{Nav98} identifies the block of $L/Q$ with
$c$ and sends its defect group to $Q/Q=1$. Its unique
irreducible character has $\ell$-part of degree $|L/Q|_\ell$.
This proves the source-degree identity and the uniqueness of
$\lambda$ among the characters of $c$ killing $Q$.
In particular $\lambda$ is $I$-invariant.
An $\ell$-power-order linear character reduces to the trivial
character in characteristic $\ell$; tensoring by $\xi$ therefore
preserves $c$ and the degree valuation. Hence
$\theta\in\Irr(c)$ and $N_\theta\leq I$.

Normality of $Q$ in $I$ implies that every block of $I$ has
nonzero Brauer image at $Q$. Since $c$ is $I$-invariant, a
block covering $c$ is supported on its idempotent. Its Brauer
image lies in the primitive block $c$ of
$\C_I(Q)=L$. Two distinct covering blocks would give nonzero
orthogonal idempotents supported on the same primitive
centralizer block, which is impossible. Thus $b_I$ is unique.
Choose its defect group $D_I$ so that $D_I\cap L=Q$, using
the normal-subgroup defect-intersection theorem
\cite[Theorem~9.26]{Nav98}. Its image in $I/L$ is an
$\ell$-subgroup, so
\[
                       |D_I|\leq |Q|\,|I:L|_\ell.
\]
The genuine extension $\widehat\lambda$ belongs to this unique
covering block and has degree $\lambda(1)$. Its character
defect is therefore
$|I|_\ell/\widehat\lambda(1)_\ell=|Q|\,|I:L|_\ell$.
Nonnegative character height bounds this quantity by
$|D_I|$. Equality follows. Fong--Reynolds induction
\cite[Theorem~9.14]{Nav98} gives the unique block $b$ over the
orbit of $c$ and preserves the defect group up to conjugacy.
This proves \eqref{eq:central-source-degree-defect}.

Clifford theory proves that $\Lambda(\theta)\eta$ is
irreducible over $\theta$ and that its induction to $N$ is
irreducible. Uniqueness of the covering block puts it in $b$.
Its degree has $\ell$-part
\[
 \psi_{\theta,\eta}(1)_\ell
       =[N:N_\theta]_\ell\,|L:Q|_\ell\,\eta(1)_\ell.
\]
Subtracting the character defect from the block defect gives
\eqref{eq:central-source-height-filter}. Its two summands are
nonnegative. The index criterion is equivalent to $N_\theta/L$
containing a Sylow $\ell$-subgroup of $I/L$, or, after conjugating
$\theta$ within $I$, to fixation by any prescribed such Sylow
subgroup. The canonical character is fixed by $I$, proving its
asserted height. The final assertion is the same degree
calculation with an independently known block defect; its
proof does not use the extension $\widehat\lambda$.
\end{proof}

\subsection{Covering blocks of an abelian quotient}

The following lemma treats the whole quotient, including its
$\ell$-part. It will allow us to use a single extendible character
as a certificate for every intermediate covering block.

\begin{lemma}\label{lem:abelian-covers}
Let $N\lhd A$, suppose that $A/N$ is abelian, and let
$B\in\Bl(N)$ be $A$-invariant. The $\ell'$-order linear
characters of $A/N$ act transitively on $\Bl(A\mid B)$.
Every block in $\Bl(A\mid B)$ contains an irreducible ordinary
character above each specified $\chi\in\Irr(B)$.
\end{lemma}
\begin{proof}
Let $H/N=(A/N)_\ell$. The block theorem for normal subgroups
of $\ell$-power index \cite[Proposition 2.6]{Koz} gives a unique block $C$ of $H$ covering
$B$. Since $B$ is invariant, its block idempotent $e_B\in kN$
is central in $kH$. The sum of the covering block idempotents
is $e_B$; uniqueness gives $e_C=e_B$.

For each $\eta\in\Irr(A/H)$ the map
\[
 t_\eta:kA\longrightarrow kA,
       \qquad a\longmapsto\eta(aH)a
\]
is an algebra automorphism. We identify the $\ell'$-roots of
unity in $K$ with their reductions in $k$. These automorphisms
fix $e_C$ and permute the primitive central idempotents of $kA$
under $e_C$. The characters of the abelian $\ell'$-group $A/H$
separate cosets, so their common fixed subalgebra is $kH$:
the coefficient of an element outside $H$ vanishes in every
fixed element.

Sum the block idempotents in any one orbit under the $t_\eta$.
The result is a nonzero central idempotent of $kA$ under $e_C$
and lies in $kH$. It is therefore a central idempotent of $kH$.
The primitivity of $e_C$ in $kH$ forces this sum to equal $e_C$.
There is only one orbit, proving transitivity.

Choose an irreducible constituent $\alpha$ of $\Ind_N^A\chi$.
Its block $C_0$ covers $B$. For any prescribed covering block
$C$, transitivity supplies an inflated $\ell'$-order linear
character $\eta$ with $C=C_0\eta$. Then $\alpha\eta\in\Irr(C)$
and $(\alpha\eta)|_N=\alpha|_N$. This proves the incidence
assertion.
\end{proof}

\begin{proposition}\label{prop:cover-certificate}
Let $G\lhd X$ with $X/G$ abelian. Suppose that a character
$\chi_*\in\Irr(B)$, $B\in\Bl(G)$, extends to
$\widehat\chi_*\in\Irr(X)$. For each $G\le U\le X$ and
$C\in\Bl(U\mid B)$ there is an $\ell'$-order linear character
$\eta$ of $U/G$ such that
\[
 \bl_U((\widehat\chi_*|_U)\eta)=C,
 \qquad ((\widehat\chi_*|_U)\eta)|_G=\chi_*.
\]
Every such $C$ is $X$-invariant. No height assumption on
$\chi_*$ is required.
\end{proposition}
\begin{proof}
An extension fixes $\chi_*$, hence fixes $B$. Each $U$ is
normal in $X$. The restriction $\theta_U=\widehat\chi_*|_U$
is irreducible, because its restriction to $G$ is irreducible;
it is $X$-invariant. Its block $C_0$ covers $B$.
Lemma~\ref{lem:abelian-covers}, applied to $G\lhd U$, gives
$C=C_0\eta$ and the asserted incidence. Conjugation by $X$
acts trivially on $U/G$, so it fixes both $\theta_U$ and $\eta$.
Their product and its block are therefore $X$-invariant.
\end{proof}

\begin{corollary}\label{cor:unique-lower-cover}
Let $G\lhd Y$ with $Y/G$ abelian, let $B\in\Bl(G)$, and
put $X=Y_B$. Assume that a character of $B$ extends to $X$.
For $G\le U\le X$, a fixed block $\widetilde B$ of $Y$
covers at most one block in $\Bl(U\mid B)$.
\end{corollary}
\begin{proof}
The subgroup $U$ is normal in $Y$. The blocks of $U$ covered
by $\widetilde B$ form one $Y$-conjugacy orbit. To see this
directly, sum the primitive central idempotents of $kU$ in
each $Y$-orbit. These sums are mutually orthogonal central
idempotents of $kY$ with total sum $1$. A primitive central
idempotent of $kY$ has nonzero product with exactly one sum.

Suppose that $C_1,C_2\in\Bl(U\mid B)$ are covered by
$\widetilde B$, and write $C_2=C_1^y$. Since $B$ is
$U$-invariant, it is the only $G$-block covered by $C_1$ or
$C_2$. Thus $B^y=B$ and $y\in X$. Proposition~\ref{prop:cover-certificate}
makes $C_1$ invariant under $X$, whence $C_1=C_2$.
\end{proof}

\begin{remark}
The uniqueness in Corollary~\ref{cor:unique-lower-cover} is
below a fixed larger block and above a fixed base block. It
does not assert uniqueness of the blocks above a smaller
block. This direction is the one used at character inertia.
\end{remark}

\begin{lemma}\label{lem:certificate-every-inner-corner}
Let $G\lhd Y$ with $Y/G$ abelian, let $B\in\operatorname{Bl}(G)$
have defect group $D$, and let $Q$ be characteristic in $D$.
Put $M=\N_G(Q)$ and $\widetilde M=\N_Y(Q)$.
Let $b\in\operatorname{Bl}(M)$ have defect $D$ and $b^G=B$.
Choose $\widetilde b\in\operatorname{Bl}(\widetilde M\mid b)$
and put $\widetilde B=\widetilde b^Y$.
Assume that a character of $B$ extends to $Y_B$.

Let $\widetilde\chi\in\Irr(\widetilde B)$ and
$\widetilde\psi\in\Irr(\widetilde b)$ have constituents
$\chi\in\Irr(B)$ and $\psi\in\Irr(b)$, respectively.
Suppose their Clifford correspondents $\chi_T,\psi_{T_0}$
are genuine extensions of $\chi,\psi$, and that
\[
 T=Y_\chi=GT_0,\qquad
 T_0=\widetilde M_\psi=\N_T(Q).
\]
Then, for every $G\le U\le T$,
\[
 \bl_U(\chi_T|_U)=
       \bl_{\N_U(Q)}(\psi_{T_0}|_{\N_U(Q)})^U.
\]
No restriction is imposed on relative labels or their degrees.
\end{lemma}
\begin{proof}
Characteristicity gives
$M\ge\N_G(D)$ and $\widetilde M\ge M\N_Y(D)$.
These are the full-group normalizer hypotheses of
\cite[Lemma~2.3]{A19}; the full local overgroup is
$\widetilde M$, not a character inertia subgroup.
Consequently $\widetilde B$ is defined. Its equality with
$\widetilde b^Y$ is an equality of specified blocks,
not merely their orbits.

Fix $G\le U\le T$ and put $\widehat M=\N_U(Q)=U\cap T_0$.
For $u=gt_0\in U$ with $g\in G$, one has $t_0=g^{-1}u\in U$,
so $U=G\widehat M$. Furthermore
$M\le\widehat M\le T_0\le\widetilde M_b$:
$T_0$ fixes $\psi$ and hence $b$.
This agrees with the block-Frattini verification:
$U\le T\le Y_B$, and a $Q$-normalizing block stabilizer
can be corrected inside $M$ to fix the maximal Brauer pair.
It need not normalize $D$ before that correction.

The character $\psi_{T_0}|_{\widehat M}$ is irreducible
since its restriction to $M$ is $\psi$.
Its block $\widehat b$ covers $b$ and is covered by
$\widetilde b$, since $\psi_{T_0}$ is the Clifford
correspondent of $\widetilde\psi$.
Apply \cite[Lemma~2.3(a)]{A19} with $X=G$,
$\widetilde X=Y$, full local overgroup
$\widetilde M=\N_Y(Q)$, and intermediate
$\widehat M=\N_U(Q)$. It gives a block $\widehat b^U$
above $B$ and below $\widetilde B$.

The restriction $\chi_T|_U$ is also irreducible and its
block has those same covering properties. Since
$U\le T\le Y_B$, Corollary~\ref{cor:unique-lower-cover}
makes the two blocks equal. This proves the equation
separately at every $U$, including $U=T$.
\end{proof}

\subsection{Cyclic extensions and common matrices}

\begin{lemma}\label{lem:cyclic-extension}
Let $N\lhd A$, let $A/N$ be cyclic, and let
$\chi\in\Irr(N)$ be $A$-invariant. Then $\chi$ extends to $A$.
The extension can retain the actual finite power word of any
chosen lift of a quotient generator.
\end{lemma}
\begin{proof}
Let $D:N\to\GL(V)$ afford $\chi$, and choose $a\in A$
whose image generates $A/N$, of order $r$. Invariance gives
an invertible operator $T$ with
$T D(n)T^{-1}=D(ana^{-1})$ for every $n\in N$.
The operator $T^rD(a^r)^{-1}$ commutes with $D(N)$ and
is a scalar $c$. Moreover $T$ commutes with $D(a^r)$.
Choose $u\in K^\times$ with $u^r=c^{-1}$ after enlarging $K$.
Then $(uT)^r=D(a^r)$. Sending $a$ to $uT$ and $n$ to
$D(n)$ respects the conjugation relations and the actual
relation $a^r\in N$, so defines a representation of $A$.
Its restriction to $N$ is irreducible, hence it is irreducible.
\end{proof}

\begin{lemma}\label{lem:common-extension-unique}
Let $L\lhd H$, let $H=H_1H_2$ with $H_1\cap H_2=L$,
and let $\lambda\in\Irr(L)$. Two extensions of $\lambda$
to $H$ which have the same restrictions to $H_1$ and $H_2$
are equal.
\end{lemma}
\begin{proof}
Choose representations on the same $L$-module. For each
$h\in H$, the two matrices implement the same automorphism
of this irreducible $L$-module. Their ratio is scalar by
Schur's lemma, and these scalars form a linear character of
$H/L$. The character is trivial on $H_1/L$ and $H_2/L$,
which generate $H/L$, so it is trivial.
\end{proof}

\subsection{A common factor set on the actual upper group}

\begin{lemma}\label{lem:common-factor-set}
Let $R\lhd A$, let $H\le A$, and put $M=R\cap H$.
Suppose $A=RH$. Let $R\le T\lhd A$ and $A_0\le A$ satisfy
\[
 A=TA_0,\qquad T\cap A_0=R,
 \qquad A_0=R H_0,\qquad H_0=H\cap A_0.
\]
Put $T_0=T\cap H$, so $H=T_0H_0$ and $T_0\cap H_0=M$.
Suppose that $\chi\in\Irr(R)$ and $\psi\in\Irr(M)$ have
genuine extensions $\chi_T,\chi_E$ to $T,A_0$ and
$\psi_T,\psi_E$ to $T_0,H_0$, respectively.
For every $h\in H_0$, require that the linear character comparing
$\chi_T^h$ with $\chi_T$ restricts to the character comparing
$\psi_T^h$ with $\psi_T$ under $T_0/M\simeq T/R$.
Then the triples $(A,R,\chi)$ and $(H,M,\psi)$ have associated
projective representations with literally equal factor sets on $H$.
The restriction to $T$ is the prescribed representation of $\chi_T$,
and the local restriction to $T_0$ is that of $\psi_T$.
No commutativity assumption on $A_0/R$ is needed.
\end{lemma}
\begin{proof}
Choose global models $D_T,D_E$ which agree on $R$, and local models
$D'_T,D'_E$ which agree on $M$. Choose a transversal $h_e\in H_0$
for $H_0/M\simeq A/T$, with $h_1=1$. Each element of $A$ has a
unique expression $th_e$, and each element of $H$ has a unique
expression $t_0h_e$. Set
\[
 \mathcal P(th_e)=D_T(t)D_E(h_e),\qquad
 \mathcal P'(t_0h_e)=D'_T(t_0)D'_E(h_e).
\]
The quotient transversal is allowed to have a nontrivial multiplication
word $h_eh_f=m_{e,f}h_{ef}$, where $m_{e,f}\in M$.
For $y\in T$ define the scalar $\mu_e(y)$ by
\[
 D_E(h_e)D_T(y)D_E(h_e)^{-1}
       =\mu_e(y)D_T(h_eyh_e^{-1}).
\]
The scalar exists by Schur's lemma, and multiplication in $T$ shows
that $\mu_e$ is a homomorphism. It is trivial on $R$, because both
models agree there. It is the character comparison in the hypothesis,
or its inverse according to the fixed conjugation convention; the
same convention gives the identical local scalar.

Multiplication now gives
\begin{align*}
 \mathcal P(th_e)\mathcal P(yh_f)
 &=\mu_e(y)D_T\bigl(t(h_eyh_e^{-1})\bigr)
                         D_E(h_eh_f)\\
 &=\mu_e(y)D_T\bigl(t(h_eyh_e^{-1})m_{e,f}\bigr)D_E(h_{ef})\\
 &=\mu_e(y)\mathcal P(th_eyh_f).
\end{align*}
The middle equality uses the genuine representation $D_E$ on the
actual word $m_{e,f}$ and $D_E(m_{e,f})=D_T(m_{e,f})$.
Thus
\begin{equation}\label{eq:literal-common-factor}
 \alpha(th_e,yh_f)=\mu_e(y),\qquad
 \alpha'=\alpha|_{H\times H}.
\end{equation}
In particular $\alpha(a,r)=\alpha(r,a)=1$ for $r\in R$.
The representations are associated to their base characters, and their
restrictions to $T$ and $T_0$ are the specified genuine models.
The values of $\alpha$ lie in a finite cyclic group of roots of unity,
since each $\mu_e$ is a character of the finite group $T/R$.
\end{proof}

\subsection{Central quotients and scalar kernels}

\begin{lemma}[Inflation through a normal prime-to-$\ell$ kernel]
\label{lem:normal-prime-to-ell-block-inflation}
Let $N\lhd A$, let $H\le A$ with $A=NH$ and $M=N\cap H$,
and let $K\lhd A$ be an $\ell'$-group contained in $M$.
Suppose $\chi\in\Irr(N)$ and $\psi\in\Irr(M)$ kill $K$.
If their quotient characters satisfy
\[
 (A/K,N/K,\bar\chi)\ge_b(H/K,M/K,\bar\psi),
\]
then the same associated projective models, inflated from the
quotient, give $(A,N,\chi)\ge_b(H,M,\psi)$.
The correspondence at every intermediate group is the inflation
of the quotient correspondence. In particular it retains every
prescribed quotient-linear tensor and its centralizer scalar.
No centrality of $K$ in $A$ and no perfectness of $N$ is assumed.
\end{lemma}
\begin{proof}
For every $N\le U\le A$, normality and $\ell'$-order make
\[
 e_K=|K|^{-1}\sum_{k\in K}k\in\mathcal O U,
 \qquad \mathcal O Ue_K\simeq\mathcal O[U/K]
\]
a central idempotent and its kernel-trivial quotient algebra.
Every character of $U$ above $\chi$ kills $K$, because its
restriction to $N$ is a multiple of $\chi$; the identical
argument applies locally. Thus all intermediate characters
under consideration are exactly the inflated quotient characters.
The associated projective models inflate with their common
factor set. The image of $\C_A(N)$ lies in
$\C_{A/K}(N/K)$, so its matrices are the same scalar on both
sides and it lies in $H$.

The quotient algebra identifies its primitive block idempotents.
It also preserves defect order. Indeed, for an $\ell$-subgroup
$T\le U$, coprime complement conjugacy in $KT$ gives
\[
 \C_{U/K}(TK/K)=\C_U(T)K/K.
\]
The Brauer image of $e_K$ is $e_{\C_K(T)}$, since
$|\C_K(T)|\equiv|K|\pmod\ell$. The quotient maps of
these centralizer corners commute with their Brauer maps.
Every quotient $\ell$-subgroup lifts to a complement in its
preimage, so nonzero maximal Brauer pairs correspond up to conjugacy and
quotient defect groups are the images of actual defect groups.
Let $D\le M$ be a defect group of $\bl_M(\psi)$ with image
$\bar D$. Since the quotient relation has
$\C_{A/K}(\bar D)\le H/K$, one obtains $\C_A(D)\le H$.
This ensures the required block induction is defined at each
intermediate group.

Here is its literal central-function equality. Let $X$ be an
$U$-class, let $\bar X$ be its quotient class, and let $m$ be
the common cardinality of the fibres of $X\to\bar X$.
Conjugacy makes this cardinality constant. As $U\cap H$
is the full preimage of its quotient, the quotient algebra map
$\pi$ satisfies
\[
 \pi(X^+)=m\bar X^+,
 \qquad
 \pi((X\cap H)^+)=m(\bar X\cap(H/K))^+.
\]
For each quotient matched pair, inflation therefore multiplies
both sides of its induced central-function equation by the
same integer $m$. This proves the intermediate block equation;
no division by $m$ and no assumption that $\ell\nmid m$
is used. Tensoring by the same inverse-factor quotient module
commutes with inflation. These are all the scalar and
intermediate requirements of $\ge_b$.
\end{proof}

\begin{lemma}\label{lem:linear-covariance-ratios}
Suppose $R\lhd X$, $X/R$ is abelian, $Y\le X$, $X=RY$,
and $M=R\cap Y$. Let $\chi\in\Irr(R)$ and $\psi\in\Irr(M)$
have matched Clifford inductions $\widetilde\chi\in\Irr(X)$ and
$\widetilde\psi\in\Irr(Y)$ of extensions to $T=X_\chi$ and
$T_0=Y_\psi$, where $T=RT_0$.
Let $h$ normalize these groups and fix $\chi,\psi$. Suppose the
matching of induced characters commutes with $h$ and with every
linear character of $X/R$. Then the two extension comparisons
under $h$ agree under $T/R\simeq T_0/M$.
\end{lemma}
\begin{proof}
Let $\mu\in\Lin(T/R)$ be the comparison on the global extension.
Extend $\mu$ to $\nu\in\Lin(X/R)$; every character of a subgroup
of a finite abelian group extends. Induction gives
$\widetilde\chi^h=\widetilde\chi\nu$.
The two covariance assumptions give
$\widetilde\psi^h=\widetilde\psi(\nu|_Y)$.
Clifford correspondence above the fixed base character $\psi$
is one-to-one. Consequently its extension comparison is
$\nu|_{T_0}=\mu|_{T_0}$. The restriction of an extension comparison
is unique: two extensions of an irreducible base character differ
by a unique quotient-linear character. Thus the result is independent
of the chosen extension of $\mu$ to $X/R$.
\end{proof}

\begin{lemma}\label{lem:perfect-central-quotient}
Let $G\lhd A$ be perfect and let $K\le Z(G)$ be $A$-invariant.
Then
\[
 C_{A/K}(G/K)=C_A(G)/K,
 \qquad Z(G/K)=Z(G)/K.
\]
An automorphism of $G$ which is trivial on $G/K$ is trivial
on $G$.
\end{lemma}
\begin{proof}
If $aK$ centralizes $G/K$, the function $g\mapsto[a,g]$
takes its values in $K$ and is a homomorphism, since $K$ is
central in $G$. A homomorphism from a perfect group to an
abelian group is trivial. Thus $a\in C_A(G)$. Taking $A=G$
gives the center formula. The same argument, with
$g\mapsto\varphi(g)g^{-1}$, proves the automorphism assertion.
\end{proof}

\begin{lemma}\label{lem:partial-scalar-kernel}
Let $N\lhd T$, let $Q\le N$, and put
$H_T=N_T(Q)$ and $M=N_N(Q)$. Suppose $T=NH_T$.
Let $\theta\in\Irr(T)$ and $\theta'\in\Irr(H_T)$ extend
irreducible characters of $N$ and $M$, respectively, and suppose
\[
 \bl_U(\theta|_U)
     =\bl_{H_T\cap U}(\theta'|_{H_T\cap U})^U
                         \quad(N\le U\le T).
\]
For a finite central group $C$ and a linear character $\nu$ of
$C$, embed $N$ as $N\times1$ in $T\times C$.
For every $N\le V\le T\times C$, the restrictions of
$\theta\otimes\nu$ and $\theta'\otimes\nu$ satisfy the
same equation at $V$ and $H_V=N_V(Q)$. This includes subgroups
which do not contain $C$ and allows $\ell\mid|C|$.
\end{lemma}
\begin{proof}
Let $U$ be the projection of $V$ on $T$, and set
$W=VC=U\times C$. Since $C$ is central,
\begin{equation}\label{eq:scalar-normalizers}
 H_W=N_U(Q)\times C=H_VC,\qquad
 H_W\cap V=H_V,\qquad V=NH_V.
\end{equation}
For the last identity write an element of $V$ as $n(h,c)$
using $T=NH_T$. Then $(h,c)=n^{-1}v\in V$ and it normalizes
$Q$. The first identity follows because $vc$ normalizes $Q$
if and only if $v$ does.

At $W$, the assumed block equation at $U$ tensors with the
same character $\nu$. On a product class $(u,c)$, both
central functions acquire the same scalar $\nu(c)^*$.
This argument treats $C_\ell$ as well as $C_{\ell'}$.

For $v\in V$, conjugation by $W=VC$ is the same as
conjugation by $V$. Thus
\[
 \Cl_W(v)=\Cl_V(v),\qquad
 \Cl_W(v)\cap H_W=\Cl_V(v)\cap H_V.
\]
Each $H_V$-class in this intersection is an $H_W$-class by
\eqref{eq:scalar-normalizers}. The restrictions of the two
representations to $V$ and $H_V$ are irreducible, because
they restrict irreducibly to $N$ and $M$. Their degrees and
values are unchanged. Restriction therefore carries the
central-function identity at $W$ to the same identity at $V$.
Since class sums span the center, this is exactly the
required block-induction equation.
\end{proof}

\begin{lemma}\label{lem:central-cyclic-sylow}
Let $1\to C\to\widehat E\to E\to1$ be a finite central
extension. If a Sylow $\ell$-subgroup $P$ of $E$ is central
and cyclic, then the Sylow $\ell$-subgroup of $\widehat E$
is central and unique. Every normal subgroup of $\widehat E$
has a unique characteristic Hall $\ell'$-subgroup.
\end{lemma}
\begin{proof}
The inverse image of $P$ is generated by $C$ and one lift
of a generator of $P$, so it is abelian. Its unique Sylow
$\ell$-subgroup $\widehat P$ is Sylow in $\widehat E$.
For $x\in\widehat P$ and $y\in\widehat E$, the commutator
$[x,y]$ is in $C$, hence central. Write
$y=y_\ell y_{\ell'}$ as commuting powers of $y$.
The image of $y_\ell$ lies in $P$, so $y_\ell$ lies in
the abelian inverse image and commutes with $x$.
The order of $[x,y_{\ell'}]$ divides both $|x|$ and
$|y_{\ell'}|$, so this commutator is trivial as well.
Thus $\widehat P$ is central.

A finite group with central Sylow $\ell$-subgroup is a
direct product of that subgroup with a Hall $\ell'$-subgroup,
by Schur--Zassenhaus. The complement is unique: another
complement would be the graph of a homomorphism from an
$\ell'$-group to an $\ell$-group. Applying this argument
inside each normal subgroup proves the last assertion.
\end{proof}

\subsection{The outer block correction}\label{subsec:outer-correction}

For an invariant block $B$ of $N\lhd A$ we write $A[B]$
for its Dade ramification group. We use three standard results
with the following precise consequences. Ramification commutes
with intersection with an intermediate subgroup. At a fully
ramified quotient of order prime to $\ell$ over the normal base,
a covering block containing an ordinary extension contains a
unique extension of that character. Finally, if $D$ is a defect group
and $r_D$ its Brauer correspondent, then
\[
 A[B]=N\,N_A(D)[r_D].
\]
The first two consequences are the block Clifford theorems in
\cite[Lemmas 3.2(b) and 3.4, Theorem C]{KS13}; the last is
\cite[Corollary 3.15]{Murai13}. Below we apply the last formula on
both the global and local sides.

\begin{lemma}\label{lem:hall-ratio}
Let $N\lhd A$, $N\le J\lhd A$, and assume that $A/N$
is solvable. Put $R=A[B]$ for an invariant block $B$ of $N$.
Let $\chi,\phi\in\Irr(B)$ have extensions
$\chi_0\in\Irr(A)$ and $\phi_R\in\Irr(R)$. Suppose
\[
 \bl_K(\chi_0|_K)=\bl_K(\phi_R|_K)
                       \quad(N\le K\le J\cap R).
\]
Let $I/N$ be a Hall $\ell'$-subgroup of $R/N$. There is a
linear character $\rho_I$ of $I/N$ such that
$\chi_0|_I\rho_I$ is the unique extension of $\chi$ in
$\bl_I(\phi_R|_I)$, and $\rho_I|_{I\cap J}=1$.
If $\rho_I$ extends to a linear character $\nu$ of $A/J$,
then
\[
 \bl_K((\chi_0\nu)|_K)=\bl_K(\phi_R|_K)
                              \quad(N\le K\le R).
\]
Such an extension exists whenever $(A/J)'$ is an
$\ell$-group, including the case where $A/J$ is abelian.
\end{lemma}
\begin{proof}
Ramification commutes with intersection, so $R[B]=R$
and $I[B]=I$. Apply \cite[Theorem C(b)(1)]{KS13} with
both its ambient group and its local subgroup equal to $R$,
with normal subgroup $N$ and both base blocks equal to $B$.
Its local extension is the given $\phi_R$. The specified
ordinary character $\chi$ extends to every Sylow
$\ell$-lift in $R$, by restriction of $\chi_0$.
The theorem therefore supplies an extension
$\kappa_R\in\Irr(R)$ of this same $\chi$ such that
\begin{equation}\label{eq:ramified-specified-extension}
 \bl_K(\kappa_R|_K)=\bl_K(\phi_R|_K)
                         \qquad(N\le K\le R).
\end{equation}
Gallagher's theorem writes
$\kappa_R=(\chi_0|_R)\rho_R$, with
$\rho_R\in\Lin(R/N)$. Put $\rho_I=\rho_R|_I$.
The uniqueness theorem \cite[Lemma 3.4]{KS13}
at the fully ramified $\ell'$-extension $I/N$ identifies
$\kappa_R|_I$ with the unique extension of $\chi$ in
$\bl_I(\phi_R|_I)$.

Set $K_0=I\cap J$. This is normal in $I$, and $K_0/N$
is an $\ell'$-group with $K_0[B]=K_0$.
Equation~\eqref{eq:ramified-specified-extension} and the
assumed block equation put $\kappa_R|_{K_0}$ and
$\chi_0|_{K_0}$ in the same block. Both are extensions
of $\chi$. The same uniqueness theorem at $K_0$ gives
$\kappa_R|_{K_0}=\chi_0|_{K_0}$, hence
$\rho_I|_{K_0}=1$.

The character descends to $T=IJ/J\le A/J$, which is an
$\ell'$-group. If $(A/J)'$ is an $\ell$-group, then
$T\cap(A/J)'=1$, so $T$ embeds in the abelianization of
$A/J$. Every linear character of a subgroup of a finite
abelian group extends to that group. Inflation gives $\nu$.

Whenever such a $\nu$ exists, put
\[
 \delta=\rho_R(\nu|_R)^{-1}\in\Lin(R/N).
\]
Its restriction to $I$ is trivial. Therefore the order of
its image divides $|R:I|$, an $\ell$-power. All its values
reduce to $1$ in characteristic $\ell$. Tensoring an
ordinary representation by $\delta|_K$ consequently fixes
its block for every subgroup $K\le R$. Since
$\kappa_R=((\chi_0\nu)|_R)\delta$, equation
\eqref{eq:ramified-specified-extension} proves the required
block equation simultaneously for all $N\le K\le R$.
\end{proof}

\begin{lemma}\label{lem:normal-hall-ratio}
In Lemma~\ref{lem:hall-ratio}, suppose that $I\lhd A$ and
$\bl_I(\phi_R|_I)$ is $A$-invariant. If
$A/J=E\le S_3\times C_m$ for some $m\ge1$ and $\ell\ge5$, then
$\rho_I$ extends to a linear character of $A/J$.
\end{lemma}
\begin{proof}
The uniqueness of the extension in the fixed block makes
$\chi_0|_I\rho_I$ invariant under $A$. Hence $\rho_I$ is
$A$-invariant. It descends to a character of the normal
subgroup $T=IJ/J$ of $E$. If the projection of $E$ to $S_3$
is proper, $E$ is abelian. Otherwise $E'=C_3\times1$.
An element whose projection is a transposition inverts $E'$,
so an invariant linear character is trivial on $T\cap E'$.
It therefore descends to the image of $T$ in $E/E'$ and
extends to that finite abelian group. Inflation proves the
assertion.
\end{proof}

\begin{proposition}\label{prop:full-outer-block-lift}
Let $N\lhd A$, let $H\le A$, and set $M=N\cap H$.
Suppose $A=NH$. Let $\chi\in\Irr(N)$ and
$\psi\in\Irr(M)$ have genuine extensions
$\chi_0\in\Irr(A)$ and $\psi_0\in\Irr(H)$ whose
representations have identical scalar matrices on $C_A(N)$.
Let $D$ be a common defect group of
$B=\bl_N(\chi)=\bl_M(\psi)^N$, and require
\begin{equation}\label{eq:actual-defect-normalizers}
 C_A(D)\le H,\qquad N_N(D)\le M,
                \qquad H=M N_A(D).
\end{equation}
Let $N\le J\lhd A$, with $C_A(N)\le J$, and suppose
\[
 \bl_K(\chi_0|_K)
       =\bl_{K\cap H}(\psi_0|_{K\cap H})^K
                            \quad(N\le K\le J).
\]
Assume $A/N$ is solvable. Require that $A/J$ is abelian,
or is isomorphic to a subgroup of $S_3\times C_m$ for
some $m\ge1$.
When $\ell\ge5$ and $A/J$ is nonabelian, also assume that
a Sylow $\ell$-subgroup of $A/N$ is central. Then a linear
twist $\chi_1$ of $\chi_0$, unchanged on $J$, satisfies
\begin{equation}\label{eq:all-outer-intermediates}
 \bl_K(\chi_1|_K)
       =\bl_{K\cap H}(\psi_0|_{K\cap H})^K
                             \quad(N\le K\le A).
\end{equation}
The associated triple isomorphism preserves blocks for every
character above $\chi$ at every intermediate group.
\end{proposition}
\begin{proof}
Put $R=A[B]$. The equations in
\eqref{eq:actual-defect-normalizers} give
$N_M(D)=N_N(D)$ and $N_H(D)=N_A(D)$. Let $r_D$ be
the common Brauer correspondent in this common normalizer,
and put $L_D=N_A(D)[r_D]$. Apply Murai's formula separately
to $N\lhd A$ and $M\lhd H$. It gives
\begin{equation}\label{eq:both-ramification-corners}
 R=N L_D,
 \qquad H[\bl_M(\psi)]=M L_D=H\cap R.
\end{equation}
At $N\le K\le A$, intersection consequently gives the
local ramification corner $K\cap H\cap R$.

At the fully ramified group $R=R[B]$, the extension theorem
\cite[Theorem C(a)(1)]{KS13} applies with local subgroup
$H\cap R$. It supplies an extension $\phi_R$ of a
character of $B$ whose restricted blocks match those of
$\psi_0$ at every subgroup between $N$ and $R$.
On the subgroups contained in $J\cap R$ these blocks also
match $\chi_0$. We can thus apply
Lemma~\ref{lem:hall-ratio}.

If $A/J$ is abelian, its ratio extends. At $\ell=3$ every
subgroup of $S_3\times C_m$ has derived subgroup contained
in $C_3\times1$, so the ratio again extends. This step
does not require the Hall subgroup to be normal.
In the remaining case $\ell\ge5$ and $A/J$ nonabelian,
the assumed central Sylow subgroup makes
the Hall $\ell'$-subgroup of $R/N$ unique and characteristic.
Its inverse image $I$ is normal in $A$. The block
$\bl_I(\psi_0|_{H\cap I})^I$ is $A$-invariant:
the local restricted character and block are $H$-invariant,
and $A=NH$. Lemma~\ref{lem:normal-hall-ratio} applies.
The resulting twist gives \eqref{eq:all-outer-intermediates}
for every $K\le R$ and agrees with $\chi_0$ on $J$.

For arbitrary $K$, put $K_0=K\cap R$. Murai's induction
theorem \cite[Theorem 3.5]{Murai13} identifies the restricted
blocks at $K$ and $K\cap H$ with the induced blocks from
$K_0$ and $K_0\cap H$, respectively. The local use is
justified by \eqref{eq:both-ramification-corners}.
Transitivity of block induction transports the proved
equation at $K_0$ to the equation at $K$.

The twist is trivial on $J$, so retains the scalar matrices
on $C_A(N)$. Lemma~\ref{lem:all-quotient-block-matrix} now promotes the extension
equations to the full triple relation. Explicitly, at $K$
the global characters are
$\chi_1|_K\,\eta$, $\eta\in\Irr(K/N)$, and the local
ones are $\psi_0|_{K\cap H}\,\eta|_{K\cap H}$.
The equality $K=N(K\cap H)$ identifies their quotient
groups. The scalar-central-function calculation in that
criterion gives block induction for each such pair.
There is no restriction on $\eta(1)$; in particular the
degree-three quotient characters at $\ell=3$ are included.
\end{proof}

\begin{lemma}[All quotient characters without a degree restriction]
\label{lem:all-quotient-block-matrix}
Let $N\lhd A$, $H\leq A$, $A=NH$, and $M=N\cap H$.
Let genuine representations $P,P'$ of $A,H$ afford
extensions of $\chi\in\Irr(N)$ and $\psi\in\Irr(M)$,
respectively. Suppose their scalar actions on $C_A(N)$
agree, and $C_A(D)\leq H$ for a defect group $D$ of
$\bl_M(\psi)$. Suppose that at every $N\leq U\leq A$
the restricted extension blocks satisfy
\[
 \bl_U(\operatorname{tr}P|_U)
   =\bl_{U\cap H}(\operatorname{tr}P'|_{U\cap H})^U.
\]
Then the character-triple correspondence defined by $P,P'$
preserves blocks at every $N\leq K\leq A$ for every
$\eta\in\Irr(K/N)$, with no restriction on $\eta(1)$.
\end{lemma}
\begin{proof}
This is the sufficient direction of
\cite[Proposition~4.4]{Sp18}; the following matrix
calculation spells out why an $\ell$-divisible quotient
degree causes no difficulty. Work in a sufficiently large
splitting $\ell$-modular system $(E,\mathcal O,k)$, and
choose stable $\mathcal O$-lattices for the finite-group
representations in question. Write $a^*$ for reduction
modulo the maximal ideal.

Fix $x\in A$, put $U_x=\langle N,x\rangle$, and set
$X_x=\Cl_N(x)$. Since conjugation by $x$ preserves its
own $N$-class, $X_x=\Cl_{U_x}(x)$. The class sum
$X_x^+$ commutes with $N$, so irreducibility of $P|_N$
gives
\[
 P(X_x^+)=a_x I_{\chi(1)}.
\]
Likewise $(X_x\cap H)^+$ commutes with $M$, and
\[
 P'((X_x\cap H)^+)=b_x I_{\psi(1)}.
\]
Both scalars belong to $\mathcal O$; take $b_x=0$
if the intersection is empty. The assumed block equation
at $U_x$, evaluated on its class sum $X_x^+$, is exactly
$a_x^*=b_x^*$, because block induction evaluates a class
sum by its intersection with $U_x\cap H$. Here
$X_x\cap(U_x\cap H)=X_x\cap H$.

Now fix $N\leq K\leq A$, let $H_K=K\cap H$, and
write any $K$-class $X$ as a disjoint union of $N$-classes
$X=\coprod_i X_{x_i}$. The quotient isomorphism
$H_K/M\simeq K/N$ allows the same integral representation
$R_\eta$ to be used on both sides. Every member of
$X_{x_i}$ has quotient image $x_iN$. Hence
\begin{align*}
 (P|_K\otimes R_\eta)(X^+)
   &=I_{\chi(1)}\otimes
          \sum_i a_{x_i}R_\eta(x_iN),\\
 (P'|_{H_K}\otimes R_\eta)((X\cap H_K)^+)
   &=I_{\psi(1)}\otimes
          \sum_i b_{x_i}R_\eta(x_iN).
\end{align*}
The two right tensor-factor matrices are congruent modulo
the maximal ideal, term by term. The global matrix is a
scalar matrix by Gallagher irreducibility. The local
matrix is also scalar: $(X\cap H_K)^+$ is central in
$\mathcal O H_K$, and the corresponding local tensor
representation is irreducible by the same theorem.
Their scalars therefore have equal reductions, as seen
from any one diagonal entry. These are exactly the
central functions defining the two blocks and their
induction relation. No division by $\eta(1)$ occurs.

The local tensor block covers $\bl_M(\psi)$, so a defect
group of it contains an $M$-conjugate of $D$. Thus its
centralizer is contained in $H_K$, and its block induction
is defined; this is also
\cite[Remark~4.3(a)]{Sp18}. Finally the genuine
representations have factor set one, and their common
scalar action supplies the relation $\geq_c$ by
\cite[Definition~2.7 and Lemma~2.15]{Sp18}.
The preceding equations therefore prove $\geq_b$ for
the specified triple correspondence, not merely for
some unspecified relabeling of its quotient characters.
\end{proof}

\begin{lemma}\label{lem:intrinsic-normalizer-ending}
In the notation of Proposition~\ref{prop:full-outer-block-lift},
suppose $Q\mathrel{\mathrm{char}}D$, $M=N_N(Q)$, $A=NH$, and $H\cap N=M$,
and suppose $H$ normalizes $Q$ and fixes the local block.
Then $H=N_A(Q)$ and the last two equations of
\eqref{eq:actual-defect-normalizers} hold.
\end{lemma}
\begin{proof}
If $a\in N_A(Q)$, write $a=nh$ with $h\in H$. Then
$n=ah^{-1}\in N_N(Q)=M$, so $a\in H$. Thus $H=N_A(Q)$.
For $h\in H$, the groups $D$ and $D^h$ are defect groups
of the same block of $M$. Defect conjugacy inside $M$ gives
$H=M N_H(D)$. Since $Q$ is characteristic in $D$,
$N_A(D)\le H$ and $N_N(D)\le M$. These are the asserted
literal normalizer equations.
\end{proof}

\subsection{A finite criterion for nonperfect bases}

\begin{theorem}\label{thm:actual-finite-criterion}
Retain the groups and extensions of Lemma~\ref{lem:common-factor-set}.
Let $B=\bl_R(\chi)$ and $b=\bl_M(\psi)$ have the same defect group
$D$, with $b^R=B$. Suppose $Q$ is characteristic in $D$ and
$M=N_R(Q)$, $H=N_A(Q)$. Require the following additional hypotheses:
\begin{enumerate}
\item $T/R$ is abelian and $A/R$ is solvable.
      The quotient $A/T$ is abelian, or is isomorphic to a
      subgroup of $S_3\times C_m$ for some $m\ge1$.
\item $C_A(R)\le T$, and the representations of $\chi_T$ and
      $\psi_T$ have identical scalar matrices on $C_A(R)$.
\item At every $R\le U\le T$ the prescribed extensions satisfy
\begin{equation}\label{eq:finite-criterion-inner}
 \bl_U(\chi_T|_U)=
       \bl_{N_U(Q)}(\psi_T|_{N_U(Q)})^U.
\end{equation}
\end{enumerate}
Let $C$ be a finite cyclic group containing the values of the common
factor set in \eqref{eq:literal-common-factor}, and let
$\pi:\widehat A\to A$ be its cocycle extension. If $\ell\ge5$
and $A/T$ is nonabelian, assume additionally that a Sylow
$\ell$-subgroup of $\widehat A/R$ is central.
Then the two triples admit a full block character-triple
correspondence. It agrees with the prescribed correspondence on
every group between $R$ and $T$. No perfectness assumption on $R$
is used. When $A/T$ is abelian or $\ell=3$, the additional Sylow
assumption is unnecessary.
\end{theorem}
\begin{proof}
Let $\mathcal P,\mathcal P'$ be the projective representations of
Lemma~\ref{lem:common-factor-set}. Write the cocycle extension as
\[
 \widehat A=\{(a,c):a\in A, c\in C\},\qquad
 (a,c)(a',c')=(aa',cc'\alpha(a,a')).
\]
The maps $(a,c)\mapsto c\mathcal P(a)$ and
$(h,c)\mapsto c\mathcal P'(h)$ are genuine representations.
The normalization of $\alpha$ on $R$ embeds $R$ as $R\times1$
normally in $\widehat A$; it also gives
\begin{equation}\label{eq:cocycle-cover-centralizers}
 C_{\widehat A}(R)=\pi^{-1}(C_A(R)),\qquad
 C_{\widehat A}(D)=\pi^{-1}(C_A(D)).
\end{equation}
For example, the commutator of $(a,c)$ with $(r,1)$ has no
cocycle scalar because $\alpha(a,r)=\alpha(r,a)=1$.
Put $\widehat H=\pi^{-1}(H)$ and
$J=\pi^{-1}(T)$. The factor set is trivial on $T\times T$, so
$J=T\times C$. The genuine global and local characters have the
same scalar character on $C$, and their scalar actions agree on
the whole first centralizer in \eqref{eq:cocycle-cover-centralizers}.

The equation $T=R(T\cap H)$ follows from $A=RH$. Apply
Lemma~\ref{lem:partial-scalar-kernel} to
\eqref{eq:finite-criterion-inner}. It supplies the block equation
at every $R\le V\le J$, including a subgroup $V$ containing only
part of $C$. This applies whether or not $\ell$ divides $|C|$.
The restriction of either genuine lifted character is irreducible
at these groups because it restricts irreducibly to its base.

Since $\psi$ is $H$-invariant, $b$ is $H$-invariant.
Characteristicity of $Q$ gives $C_A(D)\le H$.
Lemma~\ref{lem:intrinsic-normalizer-ending} supplies
$H=M N_A(D)$ and $N_R(D)\le M$.
The same equations hold in the cocycle extension, by the second
centralizer identity in \eqref{eq:cocycle-cover-centralizers} and
the fact that normalization on $R$ also preserves its conjugation
action. Thus Proposition~\ref{prop:full-outer-block-lift} applies
to $R\lhd\widehat A$, $\widehat H$, and $J$.
Here $\widehat A/R$ is solvable, being a central extension of
the solvable group $A/R$, and
$\widehat A/J\simeq A/T$. Its additional Sylow hypothesis, when
needed, is exactly the one stated in the theorem.

The proposition corrects the global genuine extension by a
quotient-linear character trivial on $J$. Hence it changes none
of the prescribed inner correspondences or central scalar values.
It proves block induction for every character above $\chi$ in
every intermediate subgroup of $\widehat A$.
The full block Butterfly theorem \cite[Theorem 4.6]{Sp18}
transports this correspondence to $A$: the conjugation actions on
$R$ are identical, and the local group is the inverse image of
$H$. This transfer retains the common scalar kernel; it is not a
claim that representations with nontrivial scalar action descend
as linear representations. Equivalently, tensoring the two
associated projective representations with the same inverse-cocycle
quotient module gives the same intermediate correspondence.
All corrections are trivial on $J$, which proves the asserted
agreement on the groups inside $T$.
\end{proof}

\section{Ordinary root data, defect bases, and source retention}
\label{sec:geometry}

Throughout this section $\mathbf G$ is simply connected of ordinary
rational type $D_n$ or ${}^2D_n$, $G=\mathbf G^F$, $q=p^f$, and
$\ell\ne p$ is odd. Rational ${}^3D_4$ is treated separately.
We use the natural algebraic realization; the exceptional finite
universal cover of $D_4(2)$ is a separate boundary.
A regular embedding is denoted by
$\mathbf G\le\mathbf X$, with $X=\mathbf X^F$ and connected
$\Z(\mathbf X)$. The semisimple $\ell'$-parameter of a block is
$s\in\mathbf G^{*F}$; a lift to the regular dual is written
$\widetilde s\in\mathbf X^{*F}$.

For a semisimple element $u$, write
\[
 A_{\mathbf H}(u)=\C_{\mathbf H}(u)/\C_{\mathbf H}^{\circ}(u).
\]
Subscripts on this component group mean stabilizers of the stated
unipotent character. An element is quasi-isolated if its full
centralizer is contained in no proper Levi subgroup.
For $d=\ord_\ell(q)$, a canonical source means the $d$-cuspidal
pair obtained from the unipotent Jordan datum by
\cite[Propositions 2.1.4 and 2.1.7]{Eng13}. Thus both its character
and its associated block are prescribed by the same datum.
The ordinary classical groups, their Levis, and their connected
semisimple centralizers satisfy the prime and Mackey hypotheses
\cite[Assumptions 2.1.2 and 2.2.3]{Eng13} for every odd $\ell\ne p$.
In particular these hypotheses allow $\ell=3$. The restriction
at three for rational triality does not concern the two ordinary
Frobenius types in this section.

\subsection{The rational quasi-isolated domain}

Write $D_a^\eta(Q)$ for an orthogonal factor of sign
$\eta\in\{1,-1\}$ over $\mathbb F_Q$, and put
$D_1^\eta(Q)=C_{Q-\eta}$. Write $A_k^\eta(Q)$ for the full
$\GL_k$ or $\GU_k$ factor, including its determinant torus.
The products in Table~\ref{tab:rational-rows} describe connected
centralizers up to their actual central two-isogenies.
When $q$ is odd set $\epsilon=1$ or $-1$ according as
$q\equiv1$ or $-1\pmod4$. The superscript $[2]$ denotes two
rational classes of the whole displayed centralizer.

\begin{proposition}\label{prop:rational-rows}
For $q$ odd the central row $s=1$ and the nineteen templates in
Table~\ref{tab:rational-rows} exhaust the quasi-isolated semisimple
classes in the adjoint ordinary type-$D$ dual. In an unequal row,
$1\le m<n/2$; in an order-four row $k=n-2m>0$.
Every indicated choice of $\eta$ is included.
For $q$ even only the central row is quasi-isolated in the natural
algebraic realization.
\end{proposition}

\small
\begin{longtable}{@{}p{.055\textwidth}p{.10\textwidth}p{.25\textwidth}p{.49\textwidth}@{}}
\caption{Noncentral rational quasi-isolated templates}
\label{tab:rational-rows}\\
\toprule Order&Ambient&Constraint&Connected rational centralizer\\\midrule
\endfirsthead
\toprule Order&Ambient&Constraint&Connected rational centralizer\\\midrule
\endhead
$2$&$D_n$&unequal&$D_m^\eta(q)D_{n-m}^\eta(q)$\\
$2$&$D_n$&$n$ even&$D_{n/2}^\eta(q)^2$\\
$2$&$D_n$&$n$ even&$D_{n/2}^+(q^2)^{[2]}$\\
$2$&$D_n$&$n$ even&$A_n^\eta(q)^{[2]}$\\
$2$&${}^2D_n$&unequal&$D_m^\eta(q)D_{n-m}^{-\eta}(q)$\\
$2$&${}^2D_n$&$n$ even&$D_{n/2}^+(q)D_{n/2}^-(q)$\\
$2$&${}^2D_n$&$n$ even&$D_{n/2}^-(q^2)$\\\midrule
$4$&$D_n$&$n$ even&$D_m^\eta(q)^2 A_k^\epsilon(q)$\\
$4$&$D_n$&$n$ even&$D_m^+(q^2)A_k^{-\epsilon}(q)^{[2]}$\\
$4$&$D_n$&$n$ odd, $\epsilon=+$&$D_m^\eta(q)^2A_k^+(q)$\\
$4$&$D_n$&$n$ odd, $\epsilon=+$&$D_m^-(q^2)A_k^-(q)^{[2]}$\\
$4$&$D_n$&$n$ odd, $\epsilon=-$&$D_m^+(q)D_m^-(q)A_k^-(q)$\\
$4$&$D_n$&$n$ odd, $\epsilon=-$&$D_m^+(q^2)A_k^+(q)$\\
$4$&${}^2D_n$&$n$ even&$D_m^+(q)D_m^-(q)A_k^\epsilon(q)$\\
$4$&${}^2D_n$&$n$ even&$D_m^-(q^2)A_k^{-\epsilon}(q)$\\
$4$&${}^2D_n$&$n$ odd, $\epsilon=+$&$D_m^+(q)D_m^-(q)A_k^+(q)$\\
$4$&${}^2D_n$&$n$ odd, $\epsilon=+$&$D_m^+(q^2)A_k^-(q)$\\
$4$&${}^2D_n$&$n$ odd, $\epsilon=-$&$D_m^\eta(q)^2A_k^-(q)$\\
$4$&${}^2D_n$&$n$ odd, $\epsilon=-$&$D_m^-(q^2)A_k^+(q)^{[2]}$\\
\bottomrule
\end{longtable}
\normalsize

\begin{proof}[Proof of Proposition~\ref{prop:rational-rows}]
The orthogonal eigenvalue calculation
\cite[Section 3.2.4]{Eng13} gives the geometric spectra
$\{1,-1\}$, $\{i,-i\}$, and $\{1,-1,i,-i\}$.
Their connected types are respectively
$D_mD_{n-m}$, $A_{n-1}T_1$ with $n$ even, and
$D_mA_{k-1}D_m$. Frobenius either preserves or exchanges
orthogonal eigenspaces; exchange gives restriction of scalars
from $q^2$. Its action on the quarter-eigenvalue pair fixes
or exchanges the two eigenvalues and gives the displayed
linear or unitary sign. The rational forms and multiplicities
are \cite[Table 2]{Mal17}. The multiplicity $[2]$ applies to
the whole rational class, so does not introduce an independent
second choice of a type-$A$ label. The table includes no odd-rank
equal-half involution and no twisted pure-quarter involution.
At $k=0$ an order-four spectrum would lose its quarter packet
and is already an order-two row. In the order-four rows, the boundary $m=1$ is included:
its orthogonal factors are tori and its derived type is
$A_{n-3}$ with three scalar directions. Restrictions concerning
the existence of an ordinary cuspidal character do not remove
unipotent block-source rows.

In characteristic two every semisimple element has odd order.
Its nonidentity reciprocal eigenpackets give full type-$A$
Levi factors, and its sole orthogonal packet is the
$1$-eigenspace. Thus its full centralizer is a connected proper
Levi unless the element is central. The natural adjoint dual
has trivial rational center in characteristic two. Hence only
$1$ is quasi-isolated there.
\end{proof}

Put $\delta=d/\gcd(d,2)$, and write $r$ for residual rank
and $w$ for moving weight in a classical Jordan factor.
A paired moving root means that two source weights agree up to
sign, so a root $e_i-\nu e_j$ vanishes on the source torus.
The complete moving-root test is
\begin{equation}\label{eq:source-root-tests}
\begin{array}{c|c|c|c}
\text{factor}&\text{condition}&\text{rank equation}&\text{moving roots}\\\hline
D_a^\eta(q)&\text{all }d&a=r+\delta w&\varnothing\\
D_m^\zeta(q^2)&\delta\text{ odd}&m=r+\delta w_O&A_1^{\delta w_O}\\
D_m^\zeta(q^2)&4\mid d&m=r+(d/4)w_O&\varnothing\\
A_k^{\eta_A}(q)&e_A=\ord_\ell(\eta_Aq)\text{ odd}&k=k_0+e_Aw_A&\varnothing\\
A_k^{\eta_A}(q)&e_A=2\delta_A&k=k_0+2\delta_Aw_A&A_1^{\delta_Aw_A}.
\end{array}
\end{equation}
Here $k_0$ is the actual $e_A$-core size, and $k_0=0$ for
$e_A=1$. An empty root system means that the moving source
centralizer is toral.

\begin{lemma}\label{lem:source-root-tests}
Equation~\eqref{eq:source-root-tests} covers every source in
Proposition~\ref{prop:rational-rows}. The effective orders are
\[
\begin{array}{c|ccc}
 &d\text{ odd}&d\equiv2\pmod4&4\mid d\\\hline
\eta_A=+&d&d&d\\
\eta_A=-&2d&d/2&d.
\end{array}
\]
Whenever $e_A$ is even, $\delta_A=\delta$; this number can
be even. At $\ell=3$ the same tests use $d=1,2$, $\delta=1$
and $e_A=1,2$.
\end{lemma}
\begin{proof}
On an unfolded orthogonal moving packet the signed cycle is
positive of length $d$ for odd $d$, and negative of length
$d/2$ for even $d$. Its primitive weights are distinct and
no two are opposite within that cycle. Independent cycles
have independent variables. Thus no moving root vanishes.
In a positive folded packet the two copies satisfy
$e_{j+\delta}|_{\mathbf S}=\nu e_j|_{\mathbf S}$, with
$\nu=1$ for odd $d$ and $\nu=-1$ for $d\equiv2\pmod4$.
The vanishing roots are $e_j-\nu e_{j+\delta}$.
Frobenius cycles them, giving the rational core
$\SL_2(q^\delta)$. For $4\mid d$ the interleaved negative
cycles have no equal or opposite pair of primitive weights,
so their moving roots are toral. A quarter packet has opposite
weights at distance $\delta_A$ precisely for even $e_A$.
This gives its paired roots and the rank equations.

The order of $-q$ modulo $\ell$ is $2d$ for odd $d$,
$d/2$ for $d\equiv2\pmod4$, and $d$ for $4\mid d$.
These are the displayed effective orders. The residual signs
in an unfolded factor are $\eta$ for odd $d$ and
$\eta(-1)^w$ for even $d$. A folded positive source retains
$D_r^\zeta(q^2)$, with $r>0$ when $\zeta=-$; a folded
negative source has residual sign $\zeta(-1)^{w_O}$.
For these rank equations use the full source torus,
including the $\Phi_d$-parts of rootless Jordan factors.
Apply Lemma~\ref{lem:rootless-source-activity} before calling
a coordinate residual. The primal zero-weight rank is then
$r_1+r_2+k_0$ in an unfolded row, $2r+k_0$ in a folded
row, and $k_0$ in a pure quarter row, with these normalized
residual ranks. A negative folded $D_1^-(q^2)$ occupies
primal rank two. It remains zero-weight only when $d\ne4$;
at $d=4$ its full $\Phi_4$-torus is one toral moving packet.

Each row is now determined by whether its orthogonal and
quarter moving weights are zero and whether their roots are
toral or paired. An unfolded row has only toral orthogonal
moving roots. A folded positive row has paired orthogonal
moving roots, and either paired or toral quarter moving roots
according to the effective order above. A folded negative
row has toral orthogonal roots. These alternatives exhaust
both activity variables, including the one-active boundaries.
Finally $\ord_3(q)$ is one or two, giving the specialization
without a prime-bounded reduction.
\end{proof}

\begin{lemma}[Activity of rootless Jordan source factors]
\label{lem:rootless-source-activity}
Let $(\mathbf L_s,\alpha)$ be the actual unipotent Jordan
source of a canonical ordinary source $(\mathbf L,\lambda)$,
and let $\mathbf S$ be its full $\Phi_d$ source torus. An
orthogonal rootless factor recorded in an initial residual
$D_1$ must be assigned to the moving scope in precisely the
following cases:
\[
\begin{array}{c|c|c|c}
\text{Jordan torus}&d&\text{primal rank}&\text{moving roots}\\\hline
D_1^+(q)&1&1&\varnothing\\
D_1^-(q)&2&1&\varnothing\\
D_1^+(q^2)&1\text{ or }2&2&A_1\\
D_1^-(q^2)&4&2&\varnothing.
\end{array}
\]
In the first two cases replace $(r,w)=(1,w)$ by
$(0,w+1)$. In the third case replace $(r,w_O)=(1,w_O)$
by $(0,w_O+1)$ in the folded paired equation, where
$\delta=1$. In the fourth make this replacement in the
folded toral equation, where $d/4=1$. Outside the indicated
indices these rootless orthogonal tori have no $\Phi_d$
source part and may remain in the zero-weight scope.
A $\GL_1$ or $\GU_1$ quarter factor is moving when
$e_A=1$; the existing core convention already makes
$k_0=0$ and assigns it to $w_A$. If $e_A>1$, its rational
center is prime to $\ell$.

These assignments leave the actual $(\mathbf L,\lambda)$,
$Q=\Z(\mathbf L)^F_\ell$, every central tag, every rational
regular quotient-linear character and every actual upper
word unchanged. The remaining zero-weight residual
canonical block is defect zero. A torus whose central odd
defect has just been assigned to the moving scope is not
used as a defect-zero residual identity input.
\end{lemma}
\begin{proof}
An unfolded rootless torus has signed Frobenius $q$ or
$-q$ on its rank-one lattice. Its rational order is
$q-1$ or $q+1$, and its full source part is nonzero exactly
at $d=1$ or $d=2$, respectively. Its primal weights $x,-x$
are nonzero on that source, so it is a toral moving packet.
Here $\delta=1$, proving the first two rank assignments.

For a folded positive rootless torus choose primal
coordinates $x,y$. The normalized Frobenius $F/q$ swaps
them. Its $\Phi_1$ source is diagonal, $x|_S=y|_S$, and
its $\Phi_2$ source is antidiagonal, $x|_S=-y|_S$.
Thus the vanishing root is respectively $x-y$ or $x+y$.
The source centralizer contains the corresponding actual
$A_1(q)$ root group and its perpendicular torus; this
is one folded paired packet. Its full odd defect is
$C_{(q-\nu)_\ell}$, with $\nu=1$ or $-1$ for $d=1$
or $2$. The complementary rational torus factor of
order $q+\nu$ has trivial odd $\ell$-part. This computes
both the moving root and the full central defect, rather
than treating the whole rank-two scope as zero-weight.

For a folded negative rootless torus, $F/q$ has signed
cycle $x\mapsto y\mapsto-x$. Its rational order is
$q^2+1=\Phi_4(q)$. At $d=4$ its entire rank-two torus
is the source part. The four natural weights
$x,y,-x,-y$ are distinct there, so neither $x+y$ nor
$x-y$ vanishes. The corresponding ordinary source
factor is therefore a torus, with full odd defect
$C_{(q^2+1)_\ell}$. Its two primal ranks count one
folded toral packet. Increasing $w_O$ by one changes
the formal residual sign by $-1$, leaving the trivial
rank-zero residual with positive sign. When $d\ne4$
this torus has no $\Phi_d$ part and no odd $\ell$-defect.

A quarter rank-one torus has order $q-\eta_A$. Its odd
$\ell$-part is nonzero exactly when
$e_A=\operatorname{ord}_\ell(\eta_Aq)=1$. A partition
has empty one-core, so $k_0=0$ already places that
coordinate in the toral moving scope. At larger $e_A$
its center has trivial odd $\ell$-part.

In all four orthogonal assignments the source torus
was already defined as the full $\Phi_d$-part of the
actual Jordan source center. We have only assigned its
existing coordinates to the correct weight scope.
Consequently $\mathbf L=\C_{\mathbf G}(\mathbf S)$,
its Jordan source character and $\lambda$ are the same
actual objects before and after the assignment. No
cuspidal character or core label is replaced. The odd
finite subgroup $Q$ is unchanged, including its full
coordinate depth. The twist quotient and the regular
quotients are the same actual groups. All companion
actions, Tits representatives, central kernels, Lang
fibres and their finite words are retained, since the
underlying coordinates and group elements are retained.

Finally the residual Jordan source has central defect.
After removing the listed rootless source coordinates,
its rootless tori have trivial odd defect. Every
non-toral orthogonal residual has two-primary center;
a quarter core with $e_A>1$ also has trivial central
odd defect. The central-defect assertion therefore
makes its canonical residual block defect zero.
This justifies identity on that remaining residual
block, without applying a defect-zero assertion to
an active central torus.
\end{proof}

\subsection{The full toral base}

\begin{lemma}\label{lem:full-permutation-base}
Let $Q=\prod_j(C_{\ell^{a_j}})^{w_j}$ with $a_j>0$ and
let $P\le\prod_j\mathfrak S_{w_j}$ be an $\ell$-subgroup
acting by coordinate permutations. Every abelian normal
subgroup of $Q\rtimes P$ is contained in $Q$. Thus $Q$ is
its unique maximal normal abelian subgroup. Additional central
abelian factors do not change the assertion.
\end{lemma}
\begin{proof}
For a normal abelian subgroup $A$ and a permutation $v$ induced by
an element of $A$, the commutator calculation in Lemma~\ref{c3:fullbase}
gives $(v-1)^2Q=0$. On every factor $(C_{\ell^{a_j}})^{w_j}$ the same
calculation forces $v$ to act trivially. The permutation action is faithful,
so $A\le Q$. An additional central abelian direct factor is included
in the base and does not change the calculation.
\end{proof}

\begin{lemma}\label{lem:central-cyclotomic-support}
Let $s$ be quasi-isolated in the ordinary adjoint dual,
$\mathbf H=\C_{\mathbf G^*}^{\circ}(s)$, and let
$(\mathbf L_s,\alpha)$ be its unipotent $d$-cuspidal datum.
Put $\mathbf S=\Z^{\circ}(\mathbf L_s)_{\Phi_d}$ and
$\mathbf L^*=\C_{\mathbf G^*}(\mathbf S)$. Then
\begin{equation}\label{eq:equal-source-centers}
 \Z(\mathbf L_s)^F_\ell=\Z(\mathbf L^*)^F_\ell.
\end{equation}
The same equality holds after adding the common central torus
of a connected-center regular embedding.
\end{lemma}
\begin{proof}
The connected quasi-isolated centralizers have orthogonal
factors, at most one full general linear factor, and initial
central tori with cyclotomic support in $\{1,2,4\}$.
The index four occurs for a rootless negative folded factor
$D_1^-(q^2)$, whose rational torus has order $q^2+1$.
The other rootless orthogonal factors and full general linear
centers have support in $\{1,2\}$.
Their rational forms are Table~\ref{tab:rational-rows}.
In the natural special orthogonal cover their center components
are two-groups: orthogonal centers are two-primary and full
general linear centers are connected. A central two-isogeny
to the adjoint group preserves this assertion for its Levis.

Extend $\mathbf S$ to a Sylow $\Phi_d$-torus of $\mathbf H$.
The moving-packet center factors of its centralizer have
orders $q^u-1$ or $q^u+1$, with
$u\in\{d,d/2,2d\}$ as applicable; exchanged factors use
the corresponding effective order over $q^2$.
Their cyclotomic indices divide $4d$. The initial central
tori contribute only the indices $1,2,4$, which also divide
$4d$. In particular the negative folded $D_1^-(q^2)$
factor is retained even when it has no $\Phi_d$ moving
part. For $d=1,2$, its order $q^2+1$ is prime to the odd
prime $\ell$, since $q\equiv1$ or $-1\pmod\ell$.
Thus the same support bound applies in both boundary orders.
The center of $\mathbf L_s$ is a subtorus of this center. The indices with $\ell\mid\Phi_i(q)$ are
$\{d\ell^j:j\ge0\}$. Since $d\mid\ell-1$ and $\ell\nmid4$,
only $d$ from this set divides $4d$.
It follows that its $\Phi_{\{d\ell^j\}}$-part equals its
$\Phi_d$-part. The defining cuspidal-center equality
\cite[Section 2.1.1]{Eng13} identifies the latter with the
$\Phi_d$-part of $\Z^{\circ}(\mathbf L^*)$.

Both centers must be controlled. Since
$\mathbf L_s=\C_{\mathbf H}(\mathbf S)$ and
$\mathbf L_s\le\mathbf L^*$, while $s\in\mathbf L^*$,
the connected center of $\mathbf L^*$ centralizes $s$ and
lies in $\mathbf H$. It is central on $\mathbf L_s$.
Therefore $\Z^{\circ}(\mathbf L^*)\le
\Z^{\circ}(\mathbf L_s)$ and has the same support bound.
Their $\Phi_d$-parts agree, neither has a higher
$\Phi_{d\ell^j}$-part, and their center components have no
$\ell$-torsion. Rational $\ell$-points of a torus lie in
its $\Phi_{\{d\ell^j\}}$-part. This proves
\eqref{eq:equal-source-centers}.

In the regular dual an added central torus occurs on both
sides. Factor it off through the central two-isogeny to the
ordinary root datum and torus product. The finite kernel and
rational cokernel are two-primary, so the factorization preserves
all odd-primary rational points. The added torus need not have
the support bound; its full odd part contributes equally on
both sides of the equality.
\end{proof}

\begin{proposition}\label{prop:intrinsic-quasi-base}
For a quasi-isolated ordinary block with canonical source
$(\mathbf L,\lambda)$ a defect group $D$ has unique maximal
normal abelian subgroup
\[
 Q_D=\Z(\mathbf L)^F_\ell,
 \qquad \C_{\mathbf G}(Q_D)=\mathbf L.
\]
In particular $Q_D$ is characteristic in $D$.
\end{proposition}
\begin{proof}
The semisimple type-$D$ group is the $G_b$ part of the notation
in \cite[Section 1.1.5.2]{Eng13}. Proposition 4.1.1 of that
reference constructs a unique maximal normal abelian subgroup
$Z$ with connected centralizer $\mathbf M$, where
\[
 \mathbf M^*=\C_{\mathbf G^*}^{\circ}
                       (\Z(\mathbf L_s)^F_\ell),
 \qquad Z=\Z(\mathbf M)^F_\ell.
\]
Lemma~\ref{lem:central-cyclotomic-support} and
\cite[Proposition 1.2.5(b)]{Eng13} give
$\mathbf M^*=\mathbf L^*$ and hence $\mathbf M=\mathbf L$.
The same centralizer proposition gives the full centralizer,
including $\C_G(Q_D)=L$.

The finite permutation model also has full cyclic coordinates.
A hyperbolic general linear factor acts on paired
reciprocal spaces with determinant one, so imposes no odd
special-linear determinant relation. The Spin-to-special-orthogonal
kernel is a two-group and preserves these odd coordinates.
An exchanged packet gives one full norm coordinate per rational
cycle. Cyclic and sign parts of the relative Weyl group have
orders dividing $4d$, prime to $\ell$, so the defect has form
$Q_D\rtimes P$ with $P$ in the permutation groups on equal
coordinates. Lemma~\ref{lem:full-permutation-base} proves uniqueness
in this model also at three. Uniqueness gives characteristicity.
\end{proof}

If a nontrivial defect has this intrinsic base, then
$\mathrm N_G(Q_D)$ contains $\mathrm N_G(D)$ and is
$\Aut(G)_D$-stable. It is proper in a natural quasisimple
ordinary realization: a normal abelian subgroup of $G$ is
central, whereas the ordinary Spin center is two-primary and
$Q_D$ is a nontrivial odd group. This observation supplies the
local subgroup once the intrinsic-base calculation has been
extended to a proper Levi defect.

\subsection{Central characters and rational tags}

\begin{lemma}\label{lem:discriminant-vector-tag}
In the $D_n$ root lattice
$R=\{x\in\mathbb Z^n:\sum_i x_i\text{ even}\}$, put
$v=e_1$ and $c=(e_1+\cdots+e_n)/2$ in its weight lattice.
Then $(v,v)=1$ and $(v,c)=1/2$. For even $n$, the
discriminant group is $C_2^2$ generated by $v,c$, and
$\langle v\rangle$ is its own annihilator for
$\exp(2\pi i(\ ,\ ))$. For odd $n$ it is $C_4$ generated
by $c$, with $v=2c$; $v$ pairs trivially with even multiples
of $c$ and nontrivially with odd multiples.
\end{lemma}
\begin{proof}
For even $n$, $2c\in R$; for odd $n$, $2c-v\in R$.
The displayed inner products give all pairings and annihilators.
The element represented by $v$ is trivial on vector weights
and is $-1$ on spin weights, identifying the vector kernel.
\end{proof}

\begin{proposition}\label{prop:SO-rational-tag}
Suppose $q$ is odd. Let $s_0$ lift $s$ to the simply connected
dual and let $\widehat s$ be its image in $SO_{2n}$.
For the vector-kernel involution $z_v$ of the primal group,
every $\chi\in\mathcal E(G,s)$ satisfies
\[
 \chi(z_v)/\chi(1)=
 \begin{cases}1,&F(\widehat s)=\widehat s,\\
 -1,&F(\widehat s)=-\widehat s.
 \end{cases}
\]
Multiplication by a retained commuting odd-order tag does not
change this value.
\end{proposition}
\begin{proof}
The Lang tag $s_0^{-1}F(s_0)$ is central. Its cohomology class
pairs with $\Z(G)^F$ by central-character duality for rational
Lusztig series. This is the discriminant pairing of
Lemma~\ref{lem:discriminant-vector-tag} restricted to the rational
cohomology class. If $\widehat s$ is rational, the tag is in
$\langle v\rangle$ and has value $1$ on $z_v$. If its
Frobenius image is $-\widehat s$, the tag is in the other
coset and has value $-1$. The unipotent Jordan label does not
enter this central character, as follows from torus duality
in Deligne--Lusztig induction. An odd tag has a unique same-order
lift through the central two-cover; rationality forces Frobenius
to fix that lift. It changes no sign tag. Induction preserves
central characters, so the same calculation applies to the source.
\end{proof}

\begin{corollary}\label{cor:faithful-vector-companions}
Assume the full rational center is present and the second sign
of Proposition~\ref{prop:SO-rational-tag} occurs. For even $n$
with effective diagonal group $V_4$, a graph--field operator
containing the ordinary nontrivial graph cannot stabilize the
diagonal character orbit. For odd $n$ with effective diagonal
group $C_4$, a graph--field operator stabilizing that orbit acts
trivially on $C_4$.
\end{corollary}
\begin{proof}
Diagonal conjugation preserves the central character. For even
$n$, graph sends $c$ to $c+v$ and fixes $v$; the two values
are opposite because the central character has value $-1$ on
$v$. Fields act by an odd scalar $p$ on $C_2^2$, hence
trivially, so cannot correct this change. For odd $n$, the
central character is faithful on $C_4$ since its value on
$2c=v$ is $-1$. A unit $\pm1$ stabilizing a faithful
character must be $1$. Perfect duality gives trivial action
on the diagonal group too. If only the vector line is rational,
as can happen in even-rank twisted type, the comparison on
$c$ is unavailable; the effective diagonal group then has
order at most two.
\end{proof}

\subsection{Pointwise component stabilizers and block certificates}

Let $\mathbf H_0=\C_{\mathbf G^*}^{\circ}(s)$,
$\mathbf S=\Z^{\circ}(\mathbf L_s)_{\Phi_d}$, and put
\[
 K_s=A_{\mathbf L^*}(s)^F_\alpha,
 \qquad \mathbf L^*=\C_{\mathbf G^*}(\mathbf S).
\]
Thus $K_s$ is the actual pointwise source-component stabilizer.
It differs in general from the stabilizer of a character in the
full regular diagonal group. It is viewed inside
$A_{\mathbf G^*}(s)^F$: the kernel of the component map is
$\C_{\mathbf H_0}(\mathbf S)$, a connected Levi of $\mathbf H_0$,
so the map is injective. Equality of this pointwise component
stabilizer with a character component stabilizer will give an
ordinary character whose diagonal inertia equals its block inertia.

\begin{lemma}\label{lem:retained-connected-source}
For $t\in\mathbf S^F$ of odd order, the group
$\mathbf H_t=\C_{\mathbf H_0}(t)$ is connected, and
\[
 \mathbf L_s\le\mathbf H_t,
 \qquad \C_{\mathbf H_t}(\mathbf S)=\mathbf L_s.
\]
The pair $(\mathbf L_s,\alpha)$ is the unchanged unipotent
$d$-cuspidal source in $\mathbf H_t$. Components of
$\C_{\mathbf G^*}(st)$ inject into $A_{\mathbf G^*}(s)$.
\end{lemma}
\begin{proof}
Since $t\in\mathbf S\le\Z(\mathbf L_s)$ and
$\mathbf L_s=\C_{\mathbf H_0}(\mathbf S)$, intersecting
centralizers gives the two identities. They identify actual
algebraic subgroups and retain the same cuspidal character.
The unipotent generalized $d$-Harish--Chandra theory in these
classical groups gives the nonempty series and its unique
source up to connected rational conjugacy
\cite[Propositions 2.2.4 and 2.3.5]{Eng13}.

To prove connectedness, lift $t$ through the central two-cover
of the orthogonal and full general linear root data. It has a
unique lift of the same odd order: remove the two-part of any
lift. A centralizer element upstairs must commute with this
lift, because conjugating it to its product with a nonidentity
central two-element changes its order. Its orthogonal
centralizer is a product of a special orthogonal group on the
$1$-eigenspace and general linear groups on nonidentity
reciprocal eigenspaces; a $-1$-eigenspace is absent. These
groups are connected. Hence their image is the full connected
centralizer downstairs. Since $s$ and $t$ have coprime orders,
each is a power of $st$, and a centralizer of $st$ centralizes
$s$. The kernel of the component map is precisely the connected
group $\C_{\mathbf H_0}(t)$, proving injectivity.
\end{proof}

\begin{lemma}\label{lem:degree-fixed-source-constituent}
For every $t\in\mathbf S^F_\ell$, the retained connected
series in $\mathbf H_t^F$ has a constituent $\beta_t$ with
\[
 K_s\le A_{\mathbf G^*}(st)^F_{\beta_t}
\]
under the injection in Lemma~\ref{lem:retained-connected-source}.
\end{lemma}
\begin{proof}
A class in $K_s$ has a rational representative fixing
$\mathbf S$ pointwise and stabilizing $\alpha$. It centralizes
$t$ and preserves the unchanged series. For $d>1$,
\cite[Proposition 5.2(a)]{Eng13} provides degree-distinguished
constituents of minimum $p$-valuation. Choose the one of
minimum ordinary degree among them; the degree-separation
assertion makes this choice unique. For $d=1$, use the unique
maximum-$p$-valuation sign-Hecke constituent described in
\cite[Section 5.2]{Eng13}. An automorphism preserving the series
and character degrees fixes these choices.

For rationally reducible groups make the choice factorwise.
The minimum $p$-valuation is the sum of factor minima, and
minimum ordinary degree there is attained by the product of
the factor choices. In the $d=1$ case take the corresponding
factorwise sign constituents. A permutation of isomorphic
factors preserves the rule. Unipotent central-isogeny
identifications preserve these series. Hence the tensor
constituent is fixed by all of $K_s$.
\end{proof}

\begin{lemma}\label{lem:moving-determinant-certificate}
On an individually rational orthogonal moving packet, assigning
nonidentity order-$\ell$ labels to every moving coordinate
leaves a residual orthogonal space $U$ and reciprocal
eigenspaces with centralizer
\[
 \mathrm O(U)\times\prod_\zeta\GL(E_\zeta).
\]
Every general linear factor has orthogonal determinant one.
An odd-orthogonal centralizer element therefore acts by graph
on $U$. It is absent if $U=0$ and cannot fix a retained
constituent if the actual residual source label is not
graph-invariant.
\end{lemma}
\begin{proof}
A positive odd $d$-cycle has eigenvalues in the $q$-orbit
and reciprocal orbit of a nonidentity odd-order label; these
orbits are disjoint and have total size $2d$. A negative
$d/2$-cycle has their common orbit of size $d$.
Neither has eigenvalue $1$ or $-1$. On
$E_\zeta\oplus E_{\zeta^{-1}}$ a centralizer element has
matrices $M,(M^{-1})^T$, so determinant one. All odd
orthogonal determinant must consequently occur on $U$.
The original residual source is a direct root factor of the
connected centralizer. Lemma~\ref{lem:retained-connected-source}
retains its label in every constituent. Graph changes a
noninvariant label, including the two distinct degenerate
labels, and moving determinant-one factors cannot compensate
that change.

A toral $D_1$ is counted by its actual weight: its
$\Phi_d$ weight is nonzero only at $d=1$ in the split case
or $d=2$ in the nonsplit case. It is then a moving coordinate;
otherwise it belongs to $U$. This accounts for all rootless
orthogonal boundaries.
\end{proof}

\begin{proposition}\label{prop:component-certificates}
In every ordinary quasi-isolated source there exist
$t\in\mathbf S^F_\ell$ and a retained unipotent constituent
$\beta$ in $\mathbf H_t^F$ such that
\begin{equation}\label{eq:exact-component-certificate}
 A_{\mathbf G^*}(st)^F_\beta=K_s.
\end{equation}
The possible rational component groups are $1,C_2,V_4,C_4$;
the full-four cases below retain their actual Frobenius action.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:degree-fixed-source-constituent} retains $K_s$.
The following torus choices exclude every component outside it.
The component realizations are the orthogonal descriptions in
\cite[Section 3.2.4]{Eng13} and Table~\ref{tab:rational-rows}.

\emph{Rational order two.}
In an orthogonal-packet case its nonidentity component is the
simultaneous odd graph $a=\delta_1\delta_2$. To see its
rationality, lift $s$ to the simply connected dual. The
commutator of a centralizer lift with this lift of $s$ defines
an injective, $F$-equivariant map from the component group
into the center: its kernel lifts to the connected centralizer
in the simply connected group. The lift of simultaneous odd
isometries anticommutes once with the volume of the negative
orthogonal packet, giving the vector kernel $-1$; a commuting
quarter packet adds no sign. Ordinary split or order-two-twisted
Frobenius fixes that vector kernel. Thus $a$ is rational,
and generates the rational component group when its order is two.

If $K_s=C_2$, take $t=1$ and the fixed constituent of
Lemma~\ref{lem:degree-fixed-source-constituent}. If $K_s=1$,
at least one residual orthogonal packet is absent or has a
non-graph-fixed label: otherwise simultaneous residual odd
isometries would centralize $\mathbf S$ and fix $\alpha$.
Choose all its moving coordinates nonidentity.
Lemma~\ref{lem:moving-determinant-certificate} excludes $a$.
For exchanged Frobenius packets choose labels on the actual
$F^2$-cycles and impose their $F$-partners; the same residual
argument applies.

In a pure general linear root case the component is inverse
transpose. Put $e=\ord_\ell(\eta_Aq)$. The core unipotent
partition is graph-fixed. If the moving torus is absent,
the component fixes the source pointwise. If $e$ is even,
the half rotation $\rho^{e/2}$ is $-1$ on the entire
primitive $e$-cycle lattice and compensates the graph, also
fixing the core partition. Either would put the component
in $K_s$. Thus $K_s=1$ requires a moving packet and odd $e$.
A common nonidentity label $z$ has
$\langle\eta_Aq\rangle z$ disjoint from its inverse:
$-1$ is not in this odd-order cyclic scalar group. No graph
representative centralizes that $t$. This finishes order two.

\emph{Full $V_4$ with separately rational orthogonal packets.}
Here $A(s)^F=A(s)=\langle a,b\rangle$, where $a$ is the
simultaneous graph and $b$ exchanges the two equal-dimensional
orthogonal packets and applies graph to the quarter packet.
On moving signed-cycle primitive lattices the scalar rotations
and inversions act faithfully; separate cycles have independent
variables, even after the central two-quotient. Consequently
\[
 a\in K_s\quad\Longleftrightarrow\quad
 U_1,U_2\ne0\text{ and both residual labels are graph-fixed}.
\]
When $a\notin K_s$, make an offending packet entirely
nonidentity to exclude it by
Lemma~\ref{lem:moving-determinant-certificate}.

An exchange fixing the connected constituent must preserve
its source class by Lemma~\ref{lem:retained-connected-source}.
If it fails this test it is excluded. Otherwise the core
ranks, labels and orthogonal moving weights match. If their
common weight $w$ is positive, put all coordinates nonidentity
in one packet and exactly one identity in the other. Their
$1$-eigenspaces differ by dimension $2\delta$, excluding
both exchanges. If $a\notin K_s$, choose the entirely
nonidentity packet to be offending; source exchange-stability
transports that property to the corresponding packet.
No exchange belongs to $K_s$ in this positive-weight case,
because the two source-torus coordinate sets are independent.

If both orthogonal moving weights vanish, the whole
orthogonal factors are residual. With an odd-$e$ quarter
moving packet the common nonidentity label excludes both
exchanges as above. If that packet is absent or $e$ is even,
its graph is pointwise compensable by $\rho^{e/2}$.
An exchange then lies in $K_s$ exactly when it preserves
the actual residual tensor labels. Both residual factors
are unchanged in $\mathbf H_t$, so an exchange failing
this label test cannot fix $\beta_t$.
This covers $K_s=1,\langle a\rangle$, either exchange
subgroup, and $V_4$. In particular, if an exchange subgroup
is retained and $a$ is excluded, group closure excludes
the other exchange. For $K_s=V_4$ take $t=1$.

\emph{Full $V_4$ with exchanged orthogonal packets.}
Let $b_0$ be the actual exchange diagram used by $F$;
it is $b$ or $ab$. The moving $F^2$-cycles have positive
odd length $r=d$ for odd $d$, positive odd length
$r=d/2$ for $d\equiv2\pmod4$, and negative length
$r=d/4$ for $4\mid d$.
In the positive cases the interleaved matrix is
\[
 \sigma x_i=y_i,\quad \sigma y_i=x_{i+1},
 \quad \sigma=F/q,\quad i\in\mathbb Z/r\mathbb Z.
\]
Its $\Phi_d$ restriction gives $\sigma^r=1$ for odd $d$
and $\sigma^r=-1$ for $d=2r$. In the latter case
simultaneous moving inversion $J$ has component $a^w$,
since it inverts $rw$ coordinates in each packet and $r$
is odd. Thus $J\sigma^r$ fixes the entire orthogonal
$\Phi_d$ lattice, with component $b_0a^w$; for odd $d$
the component is $b_0$. The residual operation is pinned
packet exchange, without a residual graph. Its field-related
identification fixes the rational residual unipotent label.
When the quarter graph is compensable this yields an element
of $K_s$. Lang's theorem in the connected source centralizer
supplies a rational representative, preserving its source action.

For $4\mid d$ and positive orthogonal moving weight, the
spectra of a nonidentity order-$\ell$ label on the two packets
are $Ez$ and $qEz$, where
\[
 E=\langle q^2,-1\rangle=\langle q^2\rangle
       <\langle q\rangle,\qquad[\langle q\rangle:E]=2.
\]
They are disjoint, so all-nonidentity labels exclude both
exchanges. Otherwise the pointwise exchange compensator just
constructed would lie in $K_s$ if the quarter graph were
compensable. If no exchange is in $K_s$, an odd-$e$ quarter
moving packet must therefore occur; its nonidentity label
excludes both exchanges. If a compensable exchange $c$ belongs
to $K_s$, retain it by the degree-fixed choice. When
$a\notin K_s$, its exclusion by the residual determinant
argument excludes also the other exchange, which is $ac$.
When $a\in K_s$, both components generate $V_4$ and there
is no extra component. The orthogonal zero-moving-weight case
has compensator $b_0$ for every $d$ and follows the same argument.
A folded $D_1$ has $F=q\cdot\mathrm{swap}$ and only
$\Phi_1,\Phi_2$ support, so its two length-one cases were
included.

\emph{Full $C_4$.}
For odd $n$ the actual component operation is
\[
 A(s)^F=A(s)=\langle b\rangle=C_4,
 \qquad b=\tau\delta_1\gamma,\quad
 a=b^2=\delta_1\delta_2,
\]
with packet exchange $\tau$, orthogonal graphs $\delta_j$,
and general linear graph $\gamma$.
The possibilities are $K_s=1,\langle a\rangle,C_4$.
For $K_s=1$, make all moving orthogonal coordinates
nonidentity. If $a$ could fix a retained constituent, its
residual source labels would be graph-fixed; simultaneous
residual odd isometries would then place $a$ in $K_s$.
If the residual space is empty the odd graph is impossible.
Thus $a$ is excluded, and a subgroup of $C_4$ omitting
$a$ is trivial. For $K_s=C_4$, take $t=1$.

Let $K_s=\langle a\rangle$. Retain $a$ by the degree
choice. With separately rational packets, an exchange failing
source-class stability is excluded. Otherwise its matched
residual labels are graph-fixed because $a\in K_s$.
A positive moving weight is handled by one identity coordinate
in one packet and none in the other. At zero orthogonal
moving weight, absence of a quarter moving packet or even $e$
would give a pointwise compensable odd power of $b$, contrary
to $K_s=\langle a\rangle$. Thus an odd-$e$ packet occurs
and its nonidentity label excludes $b,b^3$.

In the full-$C_4$ exchanged case the rational orthogonal
factor is $\,{}^2D_m(q^2)$, for split ambient type with
$q\equiv1\pmod4$ and twisted ambient type with
$q\equiv-1\pmod4$. This is the negative folded factor in
Table~\ref{tab:rational-rows}; a split folded factor has
rational component order two. Its negative $F^2$ diagram
is retained. Put $d_2=\ord_\ell(q^2)$.
For odd $d$ or $d\equiv2\pmod4$, its moving $F^2$-cycles
are positive of odd length $d$ or $d/2$, so the interleaved
matrices and $J$ above apply. The global negative diagram
is carried on residual zero-$\mathbf S$ weights. The
hypothesis $a\in K_s$ permits its residual graph and fixes
its label. Hence the compensated exchange still has component
an odd power of $b$ and fixes the actual residual source,
in its pinned Frobenius packet positions. For $4\mid d$
the moving cycles are negative of length $d/4$, and their
interleaving has negative length $d/2$. The same disjoint
spectra $Ez,qEz$ exclude the exchanges when moving weight
is positive.

In the remaining positive or zero-moving-weight alternatives,
if the quarter graph were absent or compensable, its half
rotation together with this residual-compatible orthogonal
exchange would fix $\mathbf S$ pointwise and $\alpha$.
Lang correction takes place in the connected identity
component of $\C_{\mathbf L^*}(s)$, which centralizes
$\mathbf S$, and preserves the unipotent source label.
The resulting rational odd power of $b$ would belong to
$K_s$, a contradiction. Thus an odd-$e$ quarter moving
packet is present. Its common nonidentity label excludes
$b,b^3$. The retained $a$ gives the desired equality.

All labels used here are rational points of
$\mathbf S^F_\ell$, and Lemma~\ref{lem:retained-connected-source}
keeps the source even when an identity coordinate enlarges a
fixed orthogonal space. The component injection and the
retained inclusion show that the listed exclusions establish
\eqref{eq:exact-component-certificate}. The trivial component
case follows by $t=1$.
\end{proof}

\begin{corollary}\label{cor:ordinary-block-extension-certificate}
Every ordinary quasi-isolated block $B$ has an irreducible
character extending to its regular block stabilizer
$\widetilde G_B$. This certificate has no prescribed height.
\end{corollary}
\begin{proof}
Take $t,\beta$ from Proposition~\ref{prop:component-certificates}.
The unchanged connected source of
Lemma~\ref{lem:retained-connected-source} satisfies the identical
pair condition in \cite[Proposition 2.3.5]{Eng13}.
Its regular odd torus lift is central in the lifted source.
The corresponding linear $\ell$-power twist reduces to one
modulo $\ell$, preserving its source block; the actual
induction-membership statement in that proposition places
the Jordan character in the prescribed regular covering block.

The component pairing for $st$ is the restriction of that for
$s$. Indeed, lift $t$ uniquely with the same odd order to
the simply connected derived group of the regular dual,
whose map onto the adjoint type-$D$ group has a two-primary
kernel. If a lift of a centralizer element conjugates this
odd lift to its product with a central kernel element, that
element is one by preservation of odd order. Therefore the
commutator tag defining the pairing is contributed entirely
by the lift of $s$. This is the pairing of
\cite[Section 1.3.5 and equation (1.3.6.2)]{Eng13}; a lift
through the full central torus is not required for this
commutator calculation.

Under this identical pairing,
\cite[Proposition 2.4.4(b)]{Eng13} identifies the inertia of
an ordinary constituent with that of the prescribed block
when \eqref{eq:exact-component-certificate} holds. Global
restriction under a regular embedding is multiplicity free
\cite[Section 3.3]{Sp25}. Thus precisely one constituent lies
in each block of the covered diagonal orbit. The one in $B$
is fixed by $\widetilde G_B$ and extends to its full inertia
by global maximal extendibility. This inertia is
$\widetilde G_B$. Proposition~\ref{prop:cover-certificate}
therefore applies to every intermediate cover of $B$.
\end{proof}

\subsection{Height-zero characters and the original source}

For the regular group $\mathbf X$, write
$\widetilde B=b_X(\widetilde{\mathbf L},\widetilde\lambda)$,
and let $\widetilde s\in\mathbf X^{*F}_{\ell'}$ be its label.
Since $\mathbf X$ has connected center, its dual has simply
connected derived subgroup, and
$\mathbf C=\C_{\mathbf X^*}(\widetilde s)$ is connected.
Let $(\mathbf L_s,\alpha)$ be the canonical unipotent source
inside $\mathbf C$. Thus
\begin{equation}\label{eq:regular-jordan-source}
 \widetilde{\mathbf L}^{*}
    =\C_{\mathbf X^*}\bigl(\Z^{\circ}(\mathbf L_s)_{\Phi_d}\bigr),
 \qquad \widetilde\lambda
    =\Psi_{\widetilde L,\widetilde s}(\alpha).
\end{equation}
The connected group dual to $\mathbf C$ is denoted by
$\mathbf Y=\mathbf X(\widetilde s)$, and $Y=\mathbf Y^F$.
Its unipotent block corresponding to $\widetilde B$ has a
source $(\mathbf L_Y,\alpha_Y)$ dual to $(\mathbf L_s,\alpha)$.
These are the groups, Frobenius structures, and block
correspondences of \cite[Theorem 1.4]{Eng13}.

\begin{lemma}\label{lem:central-two-jordan-root-datum}
The groups $\mathbf Y$ and $\mathbf Y^*=\mathbf C$ are
centrally two-isogenous to products of even special orthogonal
groups, full general linear groups, and tori. Their derived
fundamental groups and their center component groups are
two-primary. There is an $F$-equivariant central isogeny
\[
 \pi:\widehat{\mathbf Y}\longrightarrow\mathbf Y
\]
with two-primary kernel, simply connected derived subgroup,
and two-primary center component group. Odd-order semisimple
centralizers in these root data are connected Levi subgroups.
\end{lemma}
\begin{proof}
The regular dual is a central two-quotient of a Spin group
and a torus. In its natural orthogonal representation the
identity component of a semisimple centralizer has orthogonal
factors on the two possible $1$- and $-1$-eigenspaces, full
general linear factors on nonidentity reciprocal packets,
and the ambient central torus. The inverse image of its
identity component in the Spin group centralizes a chosen
semisimple lift: the commutator defines a morphism from a
connected group into the finite vector kernel and is trivial.
Consequently the resulting central identifications have
two-primary kernels. In particular a type-$A$ packet is
full general linear, with its scalar torus retained.

Even special orthogonal and general linear root data are
self-dual. Dualizing the preceding central isogenies proves
the assertion for $\mathbf Y$. Taking simply connected
orthogonal derived covers, and retaining the full general
linear packets and the torus, gives $\pi$. The covering
lattice is $F$-stable, so both $\pi$ and Frobenius are defined
on the same root datum. Its kernel and center components are
two-primary. The low-rank factors cause no exception:
$SO_2$ is a torus; the covers of $SO_4$ and $SO_6$ are
$SL_2\times SL_2$ and $SL_4$, respectively, with two-kernels.
The full general linear factors have connected center and
simply connected derived group.

An odd-order element $t$ has a unique lift of the same order
through a central two-cover: for any lift, remove its
two-primary part. If a lift of a centralizer element
conjugated this lift to $z\widehat t$ for a nonidentity
central two-element $z$, the latter would have even order,
a contradiction. Thus the full centralizer downstairs is
the image of the centralizer upstairs, which is connected
by the connected-centralizer theorem for groups with simply
connected derived subgroup. Equivalently this is
\cite[Proposition 1.2.4(a)]{Eng13}. In the orthogonal model
an odd-order element has no $-1$-eigenspace: its centralizer
has an identity orthogonal packet and reciprocal general
linear packets, the roots of a Levi. The usual eigenspace
decomposition gives the same statement on general linear
factors. These descriptions also apply to all nested
centralizers. Exchanged rational packets retain their actual
Frobenius permutation; no triality Frobenius occurs.
\end{proof}

\begin{lemma}\label{lem:central-two-unipotent-transport}
Pullback through $\pi$ gives a bijection
\begin{equation}\label{eq:central-two-series-bijection}
 \mathcal E_\ell(Y,1)\longleftrightarrow
                \mathcal E_\ell(\widehat Y,1),
 \qquad \widehat Y=\widehat{\mathbf Y}^{F}.
\end{equation}
All characters on the right kill $\ker(\pi)^F$.
The bijection preserves the corresponding odd semisimple
labels under the dual isogeny, canonical unipotent sources,
unipotent blocks, odd defect groups, and character heights.
\end{lemma}
\begin{proof}
The finite image $Y_0=\pi(\widehat Y)$ is normal in $Y$,
and $\widehat Y\to Y_0$ and $Y/Y_0$ have two-power orders
in their kernel and quotient. This follows from the rational
central-isogeny exact sequence. The dual central isogeny
identifies odd-order semisimple elements by their unique
same-order lifts. Their centralizers are connected by
Lemma~\ref{lem:central-two-jordan-root-datum}. It identifies
rational conjugacy classes as well: the obstruction to
conjugating rational lifts is removed by Lang's theorem in
their connected centralizer.

Apply the isotypic restriction formula
\cite[Proposition 1.3.7(b.2)]{Eng13}. The number of distinct
constituents of pullback of a character with label $t$ and
unipotent datum $\beta$ is
\[
 \left|A_{\widehat{\mathbf Y}^{*}}(\pi^*(t))^F_\beta\big/
       \pi^*\bigl(A_{\mathbf Y^*}(t)^F_\beta\bigr)\right|.
\]
Both component groups are trivial, so this number is one,
with multiplicity one. The same proposition makes the
number of equal restrictions within this rational series
one. Ordinary unipotent isotypy on the connected
centralizers therefore proves the bijection on each odd
semisimple row, and hence \eqref{eq:central-two-series-bijection}.
Characters in the series on the right kill the two-kernel
by central-character duality. The other quotient-linear
extensions from $Y_0$ have a nontrivial central two-label;
they are outside $\mathcal E_\ell(Y,1)$.

Canonical unipotent $d$-cuspidal pairs correspond under
isotypic morphisms by \cite[Proposition 2.1.5(a)]{Eng13},
and their unipotent blocks correspond by Proposition 2.1.7
there. The equivalence of Jordan source data and the
block-row membership test in Propositions 2.3.2 and 2.3.5
are preserved by the same root-datum morphism. This proves
membership in the corresponding block on every row in
\eqref{eq:central-two-series-bijection}.

The defect assertion also follows from the finite maps.
Selecting the trivial idempotent of the central $\ell'$-kernel
selects the same odd Brauer pairs. Since $Y/Y_0$ is an
$\ell'$-group, a defect group of a covering block is inside
$Y_0$, and its covered block has the same defect order by
the normal-subgroup Brauer-pair correspondence. Here the
full odd toral bases and their relative Sylow permutation
groups are identified by the central two-isogeny, so the
actual odd defect groups correspond. Pullback is irreducible
and preserves degree. The finite group orders have the same
$\ell$-parts. The character-height formula consequently
preserves heights. These statements concern ordinary
characters and blocks; no automorphism operator is inferred
from them.
\end{proof}

\begin{lemma}\label{lem:unipotent-height-zero-retention}
Let $b_Y$ have canonical unipotent source
$(\mathbf L_Y,\alpha_Y)$. Every height-zero character in
$b_Y\cap\mathcal E(Y,t)$, for $t$ of $\ell$-power order,
has, after the corresponding rational source conjugacy,
\begin{equation}\label{eq:unipotent-central-tag-retention}
 t\in\Z(\mathbf L_s)^F_\ell.
\end{equation}
The retained unipotent source is the original one.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:central-two-unipotent-transport} to pass
to $\widehat{\mathbf Y}$. Its derived subgroup is simply
connected, its center component group is two-primary, all
odd primes are good for its ordinary classical factors,
and it has no rational triality component. Thus the exact
hypotheses in \cite[Definition 7.7 and Theorem 7.16]{RSF}
hold, with disconnected quotient one. The defect-height
comparison underlying Lemma 7.17 identifies the retained
source as follows.

Suppress hats temporarily and write $\chi\in\Irr_0(b_Y)
\cap\mathcal E(Y,t)$. The odd-order centralizer is a Levi,
so let $\mathbf H=\mathbf Y(t)$ be its dual Levi and
$H=\mathbf H^F$. Jordan decomposition gives
\[
 \chi=\pm R_{\mathbf H}^{\mathbf Y}(\xi_t\widehat t),
 \qquad \xi_t\in\mathcal E(H,1),\qquad
 \chi(1)_\ell=|Y:H|_\ell\xi_t(1)_\ell,
\]
where $\widehat t$ is the linear character of $H$ dual
to $t$. The unipotent source
$(\mathbf L_H,\alpha_H)$ of $b_H=b_H(\xi_t)$ is equivalent
to $(\mathbf L_Y,\alpha_Y)$ in the unipotent sense:
after rational conjugacy their derived groups and their
unipotent restrictions agree
\cite[Theorems 21.7, 21.13 and 23.2]{CE04}.

The source Brauer subpairs give actual defects
\begin{align*}
 D_H&\in\operatorname{Syl}_\ell\!\left(
    \C_{\mathbf H}^{\circ}([\mathbf L_H,\mathbf L_H])^F\right),\\
 D&\in\operatorname{Syl}_\ell\!\left(
    \C_{\mathbf Y}^{\circ}([\mathbf L_Y,\mathbf L_Y])^F\right),
 \qquad D_H\le D,
\end{align*}
by \cite[Lemma 22.18 and Theorem 22.9]{CE04}. The inclusion
uses the displayed equality of derived unipotent source
groups and $\mathbf H\le\mathbf Y$. The defining height
equations now give the exact identity
\begin{equation}\label{eq:nested-defect-height-identity}
 h_{b_Y}(\chi)
    =h_{b_H}(\xi_t)+v_\ell(|D:D_H|).
\end{equation}
Both terms on the right are nonnegative. Hence height zero
forces $D_H=D$ and $h_{b_H}(\xi_t)=0$.

The full source toral bases
$Q_H=\Z(\mathbf L_H)^F_\ell$ and
$Q=\Z(\mathbf L_Y)^F_\ell$ are the unique maximal normal
abelian subgroups of these defects; this is the classical
defect assertion used in \cite[Lemma 7.17]{RSF}. It may
also be checked directly: full general linear packets have
full cyclic coordinates, ordinary orthogonal packets retain
them through their central two-covers, and their relative
$\ell$-groups are coordinate permutations. The proof of
Lemma~\ref{lem:full-permutation-base} proves uniqueness,
including at $\ell=3$. Consequently $Q_H=Q$.
The corresponding source centralizer equalities imply
\[
 \mathbf L_H=\C_{\mathbf H}(Q)
     =\mathbf H\cap\C_{\mathbf Y}(Q)
     =\mathbf H\cap\mathbf L_Y\le\mathbf L_Y.
\]
Both Levis have the full algebraic rank of $\mathbf Y$,
and their derived groups agree. Their dimensions are
therefore equal, so this inclusion is equality, as also
expressed by \cite[Proposition 22.8]{CE04}. The unipotent
characters $\alpha_H$ and $\alpha_Y$ have the same derived
restriction and hence coincide. Dualizing the source
inclusion into $\mathbf H$ gives centrality of $t$ in the
original dual source $\mathbf L_s$.

Finally restore hats. The source root sets correspond under
the dual two-isogeny. If a source root value of $t$ becomes
one under this morphism, that value is two-primary. Its
order also divides the odd order of $t$, so it is one.
Centrality and the retained source character therefore
descend, proving \eqref{eq:unipotent-central-tag-retention}.
The comparison of derived groups above takes place on
unipotent sources; it is not asserted for a nonunipotent
source in the original group $\mathbf X$.
\end{proof}

\begin{lemma}\label{lem:regular-source-restriction-incidence}
Let $\mathbf G\le\mathbf X$ be the ordinary regular embedding,
$\widetilde{\mathbf L}=\mathbf L\Z(\mathbf X)$ an $F$-stable
$d$-split Levi, and let
$\nu=\widetilde\lambda\xi_t$ be one of the retained
$d$-cuspidal source characters of $\widetilde L$.
Write
\[
 \operatorname{Res}^{\widetilde L}_L\widetilde\lambda
       =\sum_{i=1}^{a}\lambda_i.
\]
If $\widetilde\chi\in\Irr(X)$ has nonzero coefficient in
$R_{\widetilde{\mathbf L}}^{\mathbf X}\nu$, then every
$\chi\in\Irr(G)$ under $\widetilde\chi$ satisfies
\[
 \left\langle R_{\mathbf L}^{\mathbf G}
       (\lambda_i\,\xi_t|_L),\chi\right\rangle_G\ne0
 \quad\text{for at least one }i.
\]
More precisely, all nonzero coefficients of the regular
characters above this $\chi$ in
$R_{\widetilde{\mathbf L}}^{\mathbf X}\nu$ are the same
integer, including their sign.
\end{lemma}
\begin{proof}
Put $V=R_{\widetilde{\mathbf L}}^{\mathbf X}\nu$ and
$c_\eta=\langle V,\eta\rangle_X$ for $\eta\in\Irr(X)$.
Thus $c_{\widetilde\chi}\ne0$.
We first recall the precise Clifford fact being used.
The quotient $X/G$ is abelian, and $\chi$ extends to its
inertia $I=X_\chi$ by global maximal extendibility for
the ordinary regular embedding \cite[Section 3.3]{Sp25}.
For a fixed extension $\widehat\chi$, all characters
of $X$ above $\chi$ are
\[
 \operatorname{Ind}_I^X(\widehat\chi\tau),
       \qquad \tau\in\Irr(I/G).
\]
Every $\tau$ is linear, and every character of the
subgroup $I/G$ extends to the finite abelian group $X/G$.
Consequently any two regular characters above $\chi$
differ by tensoring with a $\rho\in\Irr(X/G)$.
Their restrictions to $G$ are multiplicity free.

Take $\eta\in\Irr(X\mid\chi)$ with $c_\eta\ne0$ and
write $\eta=\widetilde\chi\rho$ with such a $\rho$.
Tensor compatibility of Lusztig induction gives the
literal identity
\begin{equation}\label{eq:regular-source-twist}
 V\rho^{-1}
   =R_{\widetilde{\mathbf L}}^{\mathbf X}
               \bigl(\nu\,\rho^{-1}|_{\widetilde L}\bigr).
\end{equation}
The twist $\nu\rho^{-1}|_{\widetilde L}$ is again
$d$-cuspidal, since it is the restriction of an ambient
linear character. The character $\widetilde\chi$ has
nonzero coefficient in both sides of the two inductions
$V$ and $V\rho^{-1}$: its coefficient in the latter is
$c_\eta$. Let $u=u_{\ell'}u_\ell$ be its semisimple
dual label. Both source data therefore occur in the same
rational series $\mathcal E(X,u)$. Apply
\cite[Proposition 2.3.6(a)]{Eng13} with $s=u_{\ell'}$ and
$s_0=u_\ell$. Generalized $d$-Harish--Chandra source
uniqueness in the connected-center group $\mathbf X$
therefore gives
\[
 (\widetilde{\mathbf L},
       \nu\rho^{-1}|_{\widetilde L})
    =(\widetilde{\mathbf L},\nu)^x
       \quad\text{for some }x\in\mathrm N_X(\widetilde{\mathbf L}).
\]
This uniqueness holds on all semisimple rows here by
\cite[Proposition 2.3.6]{Eng13}; it is not asserted by
the $\ell'$-only block-source classification alone.
Conjugacy invariance and parabolic independence of this
$d$-cuspidal induction, as in \cite[Section 2.2.1 and
Proposition 2.3.6]{Eng13}, make
\eqref{eq:regular-source-twist} equal to $V$.
Hence, using the ordinary character inner product,
\begin{equation}\label{eq:regular-source-signed-coefficients}
 c_\eta
   =\langle V,\widetilde\chi\rho\rangle_X
   =\langle V\rho^{-1},\widetilde\chi\rangle_X
   =c_{\widetilde\chi}.
\end{equation}
In particular \eqref{eq:regular-source-signed-coefficients} proves equality of the signed integers,
and not merely equality of their absolute values.

Let $m$ be the number of $\eta\in\Irr(X\mid\chi)$
with $c_\eta\ne0$. It is positive because it includes
$\widetilde\chi$. Multiplicity-free restriction gives
\begin{equation}\label{eq:regular-source-restriction-coefficient}
 \left\langle\operatorname{Res}^X_G V,\chi\right\rangle_G
      =\sum_{\eta\in\Irr(X\mid\chi)}c_\eta
      =m\,c_{\widetilde\chi}\ne0.
\end{equation}
Thus signed terms from different regular lifts do not cancel.
On the source side regular isotypy is also multiplicity
free, and the central linear twist distributes over
the displayed restriction. The isotypic induction
identity is therefore
\[
 \operatorname{Res}^X_G V
    =R_{\mathbf L}^{\mathbf G}
           (\operatorname{Res}^{\widetilde L}_L\nu)
    =\sum_{i=1}^{a}R_{\mathbf L}^{\mathbf G}
                         (\lambda_i\xi_t|_L).
\]
Taking its inner product with $\chi$ and using \eqref{eq:regular-source-restriction-coefficient}
proves that at least one summand has nonzero coefficient.
The $\lambda_i$ are actual $d$-cuspidal constituents by
\cite[Proposition 2.1.5(a)]{Eng13}; their central linear
twists preserve this property. This is the required
retained-source incidence for every constituent under
the regular character.
\end{proof}

\begin{proposition}\label{prop:regular-height-zero-source-union}
Every height-zero character in the regular quasi-isolated
block $\widetilde B$ belongs to the generalized
$d$-Harish--Chandra series of a retained source
$\widetilde\lambda\xi_t$, with
$t\in\Z(\widetilde{\mathbf L}^{*})^F_\ell$ and $\xi_t$
the corresponding linear character of $\widetilde L$.
Precisely, taking source labels modulo their actual rational
source normalizer gives the disjoint union
\begin{equation}\label{eq:exact-regular-height-zero-source-union}
 \Irr_0(\widetilde B)=
 \coprod_t\left\{\chi\in
   \mathcal E\bigl(X,(\widetilde{\mathbf L},
                    \widetilde\lambda\xi_t)\bigr):
                 h_{\widetilde B}(\chi)=0\right\}.
\end{equation}
Regular restriction to $G$ preserves character height and
the prescribed source incidence.
\end{proposition}
\begin{proof}
The connected-center Jordan block bijection is
\begin{equation}\label{eq:same-tag-jordan-block-bijection}
 \Irr(b_Y)\cap\mathcal E(Y,t)
   \longleftrightarrow
       \Irr(\widetilde B)\cap\mathcal E(X,\widetilde s t),
\end{equation}
and it preserves heights by \cite[Theorem 1.4(B.1),
(B.3)--(B.4), and equation (3.4.2.1)]{Eng13}.
Since $\mathbf Y^*=\mathbf C$, the $t$ on both sides is
the same element of the original dual centralizer.
For a height-zero preimage,
Lemma~\ref{lem:unipotent-height-zero-retention} puts it in
$\Z(\mathbf L_s)^F_\ell$. The regular version of
Lemma~\ref{lem:central-cyclotomic-support} then gives
\[
 t\in\Z(\mathbf L_s)^F_\ell
         =\Z(\widetilde{\mathbf L}^{*})^F_\ell.
\]
The unchanged source character and
\cite[Proposition 2.3.6, equations (2.3.6.2)--(2.3.6.3)]{Eng13}
identify the corresponding retained series in $X$. Indeed,
the two centralizer identities are literal:
\[
 \C_{\C_{\mathbf C}(t)}\bigl(\Z^{\circ}(\mathbf L_s)_{\Phi_d}\bigr)
       =\mathbf L_s,
 \qquad
 \C_{\widetilde{\mathbf L}^{*}}(\widetilde s t)
       =\C_{\widetilde{\mathbf L}^{*}}(\widetilde s)=\mathbf L_s.
\]
Thus reconstructing the source gives the original
$\widetilde{\mathbf L}$ and the central dual twist
$\widetilde\lambda\xi_t$. No tag-order assumption beyond
$\ell$-power order enters this argument.
That same block-membership statement puts every retained
series in $\widetilde B$. The uniqueness of canonical
sources modulo rational source conjugacy makes the union
disjoint, proving
\eqref{eq:exact-regular-height-zero-source-union}.

For the restriction assertion set $\widetilde Z=\Z(\mathbf X)^F$.
The quotient $X/G\widetilde Z$ and $G\cap\widetilde Z$
are two-primary, by the rational regular-embedding exact
sequence and the ordinary Spin center. A block of the
central product $G\widetilde Z$ has odd defect
$D\widetilde Z_\ell$; passage to its two-power-index
covering group preserves the odd defect order. Thus
\[
 |X:G|_\ell=|\widetilde Z_\ell|,
 \qquad |\widetilde D|=|D|\,|\widetilde Z_\ell|.
\]
Multiplicity-free restriction has two-power Clifford
indices, so every constituent has the same degree
$\ell$-valuation as the regular character. The group and
defect factors displayed above cancel in the defining height
formula. Hence restriction preserves height. Lemma~
\ref{lem:regular-source-restriction-incidence} gives the
prescribed incidence in the whole retained source family,
with the actual regular source constituents and their
restricted central twists.
\end{proof}

\chapter{Unipotent sources, rational packets and normalizers}\label{mem:sources}

\section{Unipotent sources and their complete block maps}\label{sec:chapter-4}

\subsection{The canonical lift in the dual regular group}\label{construction-ordinary_unipotent_assembly}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi

\paragraph{Hypotheses.}
Throughout, $G=\mathbf G^F$ is the ordinary universal algebraic
cover of a simple group of rational type $D_n$ or ${}^2D_n$,
$\ell\ne p$ is odd, and $B$ is a unipotent block. Exceptional
Schur-cover realizations are not asserted to be covered by this
note. The even-characteristic assembly is recorded separately;
here we explain the additional regular-embedding choices when
$q$ is odd. This construction does not claim the nonunipotent branch.

Let $(\mathbf L,\lambda)$ be the unipotent $d$-cuspidal block
source, $Q=\Z(\mathbf L)^F_\ell$, and
$M=\mathrm N_G(Q)=\mathrm N_G(\mathbf L)$.
The actual odd-prime defect calculation and its independent
permutation-model argument are in
Section~\ref{sec:geometry}.
Let $b$ be the prescribed correspondent in $M$.

\begin{lemma}[The canonical lift in the dual regular group]\label{result-ordinary_unipotent_assembly-bb1554693b}
Let $\mathbf G\hookrightarrow\widetilde{\mathbf G}$ be a
regular embedding, with dual surjection
$\widetilde{\mathbf G}^{*}\to\mathbf G^*$.
For $t\in\Z(\mathbf L^*)^F$ of odd order, there is a canonical
odd-order lift $t_0$ in the simply connected derived subgroup
of $\widetilde{\mathbf G}^{*}$. It is rational, central in
$\widetilde{\mathbf L}^{*}$, and compatible with field and
graph automorphisms and normalizer actions.
\end{lemma}
\begin{proof}
Connected center of $\widetilde{\mathbf G}$ makes its dual
derived group simply connected, of type $D$. Its map to the
adjoint $\mathbf G^*$ has central two-primary kernel. The
inverse image of the cyclic odd group $\langle t\rangle$
has a unique odd-order subgroup mapping isomorphically onto
it. Its unique element mapping to $t$ is $t_0$.
This uniqueness proves rationality and all equivariance claims.

For $x\in\widetilde{\mathbf L}^{*}$, the commutator
$[x,t_0]$ lies in the central kernel and in the derived group,
hence in their two-primary intersection. Since $x t_0x^{-1}$
and $t_0$ have the same odd order and differ by this central
element, the commutator is trivial. Thus $t_0$ is central
in the full dual regular Levi.
\end{proof}

Let $\widetilde\lambda$ be the unique unipotent character
of $\widetilde L$ restricting to $\lambda$, and let
$\widetilde\xi_t$ be the central linear character dual to
$t_0$. Set
\[
 \theta_t=\lambda\xi_t,\qquad
 \widetilde\theta_t=\widetilde\lambda\widetilde\xi_t.
\]
The restriction of $\widetilde\theta_t$ to $L$ is
irreducible and equal to $\theta_t$.

\begin{lemma}[There is no relative-label splitting]\label{result-ordinary_unipotent_assembly-feff1ec41f}
For these canonical lifts,
\[
 W_{\widetilde\theta_t}=W_{\theta_t}.
\]
Every character in $\Irr(B)$ is invariant under diagonal
automorphisms. The same is true of the local characters
constructed from these sources.
\end{lemma}
\begin{proof}
A normalizer element fixing $\theta_t$ fixes its central
dual label $t$ and its unique canonical unipotent character
$\lambda$. It therefore fixes $t_0$ and
$\widetilde\lambda$, and hence $\widetilde\theta_t$.
The reverse inclusion follows by restriction, proving the
relative-group equality. The relative normalizer quotient
is unchanged by the regular embedding: Lang's theorem in
the connected Levi identifies both with the fixed points
of the same algebraic quotient.

Apply \cite[Proposition~2.3.6]{Eng13} to the unipotent
covering block in the connected-center regular group.
Every character of $B$ has a lift in that covering block:
start with any lift and use quotient-linear transitivity
on the covering blocks to move it to the prescribed one.
The transitivity argument is recorded independently in
Section~\ref{sec:finite} and does not assume
diagonal invariance of the character being lifted.
Thus every character of $B$ has a semisimple row whose
image is an odd $\ell$-power label in $\mathbf G^*$.
Their dual centralizers are connected: in the natural
orthogonal model an odd-order element has no negative-one
eigenspace, so its root centralizer is an actual Levi, and
the central two-cover cannot add a component.
The regular-embedding Clifford orbit is therefore trivial.

Choose the unipotent normalizer extension by the actual
adjoint unipotent extension theorem, and multiply it by
the odd-linear Tits extension. This gives an extension
$\widetilde\Lambda(\widetilde\theta_t)$ whose restriction
is $\Lambda(\theta_t)$. Since the relative groups above
are equal, inducing its product with any relative character
$\eta$ restricts irreducibly to
\[
 \operatorname{Ind}_{M_{\theta_t}}^M
                  \bigl(\Lambda(\theta_t)\eta\bigr).
\]
Thus these local characters also have trivial diagonal orbit.
The normalizer extensions used here are the actual constructions
proved in Section~\ref{construction-odd_linear_tits_extensions} and
Section~\ref{construction-unipotent_twist_centralizer_audit}.
\end{proof}

\begin{lemma}[One chosen source map for both parametrizations]\label{result-ordinary_unipotent_assembly-9d26891011}
On the retained unipotent source family, the local extension map
and the regular Rossi parametrization can be chosen compatibly
with the actual normalizer--graph--field action and every
character in $\Lin(\widetilde G/G)$.
\end{lemma}
\begin{proof}
For each orbit of retained sources $\theta=\lambda\xi_t$, choose
the genuine extension $\widehat\theta$ in
\eqref{u-unipotent_twist_centralizer_audit-eq-1}, and define
$\Lambda(\theta)=\widehat\theta|_{N_\theta}$.
Transport these choices under the actual group $\widehat N$.
The transported map is well defined: an element of
$\widehat N_\theta$ fixes the restriction of the genuine
extension to $N_\theta$. Thus it is $\widehat N$-equivariant,
and the local relative label has its ordinary conjugation
action, with no additional linear ratio. Include the union of
the actual normalizer conjugates of these sources.

All these sources are invariant under $\widetilde L$ by their
canonical odd lifts and unipotent central-isogeny invariance.
The retained family is consequently its own $\widetilde L$-orbit
transversal. Apply Cabanes--Sp\"ath, arXiv:2410.20392,
Proposition 2.3 on this stable family, with
\[
 X=\widetilde L,\quad X_0=L,\quad A=\widetilde N,
 \quad A_0=N,\quad \widehat A_0=\widehat N.
\]
The group equations are $\widetilde N=N\widetilde L$ and
$\widetilde L/L\simeq\widetilde N/N$; the quotient is abelian.
Maximal extendibility for $L\lhd\widetilde L$ follows from CE
Theorem 15.11 and \cite[Proposition~2.2(b)]{CS26}, retaining the simply
connected derived Levi. Restrict the construction to all regular
covers of this family, and include all their quotient-linear
translates. The proof of Proposition 2.3 takes a common extension
of the chosen regular source and the already chosen
$\Lambda(\theta)$; it therefore supplies an extension map
$\widetilde\Lambda$ satisfying
\begin{equation}
 \widetilde\Lambda(\widetilde\theta_t)|_{N_{\theta_t}}
     =\Lambda(\theta_t),\qquad
 \widetilde\Lambda(\sigma\mu|_{\widetilde L})
     =\widetilde\Lambda(\sigma)\mu|_{\widetilde N_\sigma}.
 \label{u-ordinary_unipotent_assembly-eq-tag-684888c0}
\end{equation}
Here the first equality uses
$N_{\widetilde\theta_t}=N_{\theta_t}$, proved above, and
$\mu$ ranges over the full $\Lin(\widetilde N/N)$, including
its even part.

Choose the global labels $I_{(\widetilde L,\sigma)}(\eta)$
from Rossi's Jordan/BMM construction, and \emph{define} the
local map by
\[
 I_{(\widetilde L,\sigma)}(\eta)\longmapsto
 \operatorname{Ind}_{\widetilde N_\sigma}^{\widetilde N}
                  (\widetilde\Lambda(\sigma)\eta).
\]
Rossi Lemmas 3.5 and 3.7 give the covariance of the global
labels. For the local map use the explicit proof of Lemma 3.14,
equations (3.7)--(3.8), restricted to this actual
upper- and quotient-linear-stable retained family. Its two
calculations require only the extension map on that family:
they do not require extending our map to all
$d$-cuspidal characters of $\widetilde L$.
This gives the combined actual automorphism and
quotient-linear covariance without a hypothesis
$\ell\geq5$. A central source twist is
$d$-cuspidal by Lemma 3.7 applied inside $\widetilde L$.
The equality of the relative groups and \eqref{u-ordinary_unipotent_assembly-eq-tag-684888c0} identify the
canonical restrictions with the same $\Lambda(\theta_t)$
and the same $\eta$. Hence the local genuine extensions in the
preceding argument are precisely those used by this map.
No compatibility with an independently prescribed extension map
or a separately prescribed preferred Weyl-label convention is
assumed.

This choice also proves local diagonal extendibility on the
retained family, independently of any selftwist count. For a
canonical covering source $\sigma$ one has
$\sigma|_L=\theta$, $N_\sigma=N_\theta$, and
$W_\sigma=W_\theta$, by the actual odd-lift centralizer
calculation. The common matrices in \eqref{u-ordinary_unipotent_assembly-eq-tag-684888c0} extend
$\Lambda(\theta)$ on $\widetilde L N_\theta$.
Since $\widetilde N=N\widetilde L$ and
$\widetilde L\leq\widetilde N_\sigma$, there is one
Mackey double coset. Consequently for every relative
$\eta$, and every regular linear translate,
\[
 \operatorname{Res}_N^{\widetilde N}
 \operatorname{Ind}_{\widetilde N_\sigma}^{\widetilde N}
               (\widetilde\Lambda(\sigma)\eta)
 =\operatorname{Ind}_{N_\theta}^{N}
               (\Lambda(\theta)\eta),
\]
which is irreducible by ordinary Clifford theory.
Its covering representation is therefore a genuine
extension of this local character. This proves the
required multiplicity one for every label in the
retained source family, without claiming maximal
extendibility on characters of $N$ with other sources.
The full actual-upper and common-matrix check is
Section~\ref{construction-unipotent_bridge_source_restriction_adversarial_audit}.
\end{proof}

\paragraph{Complete character content and heights.}
The source-retention argument from Enguehard 2.3.2 and 2.3.6
applied to the connected-center regular Levi $\widetilde L$
and then restricted to $L$ gives
\[
 \Irr(\operatorname{bl}_L(\lambda))
       =\{\lambda\xi_t:t\in\Z(\mathbf L^*)^F_\ell\}.
\]
Indeed every character of the source block has a lift in its
unipotent covering block, by the same quotient-linear covering
transitivity. A contributing centralizer there must contain
the full derived source of $\widetilde L$; being an actual
Levi, it cannot be proper. Its semisimple label is therefore
central and its row a singleton. Restriction gives exactly
$\lambda\xi_t$; all such twists remain in the source block
because their modular reduction is trivial.
Navarro 9.19--9.20 gives the unique $M$-block covering this
source block, since $L=\C_G(Q)$, as used explicitly before
Brough--Ruhstorfer Proposition 4.6. It is the prescribed $b$.
Clifford theory then gives every local character, rather than
only the row with $t=1$.

Apply Rossi Lemmas 3.5--3.6 in the connected-center regular
group, to all $\widetilde\theta_t$. Their hypotheses allow
ordinary classical type $D$ also at $\ell=3$.
The canonical global label $\chi_{t,\eta}$ and the local
label $\psi_{t,\eta}$ satisfy
\[
 \chi_{t,\eta}(1)_\ell
       =|G:M|_\ell\,\psi_{t,\eta}(1)_\ell.
\]
Here both canonical regular lifts restrict irreducibly,
so their degrees are unchanged. Since $B$ and $b$ have
the same defect order, the displayed formula gives equal
heights. The equivariant canonical labels and the invariant
extension map give an actual equivariant bijection
$\Omega:\Irr_0(B)\to\Irr_0(b)$.

\begin{lemma}[The actual regular block corner before the outer lift]\label{result-ordinary_unipotent_assembly-16e7ffcf2f}
Use the same source map chosen above, its canonical unipotent
regular cover, and every regular quotient-linear translate.
Their matched regular characters belong to the prescribed
regular blocks $\widetilde B,\widetilde b$, with
\begin{equation}
                    \widetilde b^{\widetilde G}
                                  =\widetilde B.          \label{u-ordinary_unipotent_assembly-eq-tag-98398703}
\end{equation}
For every matched ordinary pair $\chi,\psi$ the full
regular inertia is $T=\widetilde G$ and
$\mathrm N_T(Q)=\widetilde M$, and its matched extensions
satisfy block induction at every $G\le V\le T$.
\end{lemma}
\begin{proof}
The unipotent covering source
$(\widetilde{\mathbf L},\widetilde\lambda)$ is the canonical
pair, rather than an arbitrary cuspidal source. Enguehard
Propositions 2.1.6 and 2.1.7 give its actual Brauer subpair
$(\widetilde Q,\widetilde c)$ under $\widetilde B$,
where $\widetilde Q=Z(\widetilde{\mathbf L})^F_\ell$ and
$\widetilde c=\operatorname{bl}_{\widetilde L}
(\widetilde\lambda)$ has central defect $\widetilde Q$.
The odd-prime centralizer calculation gives
$C_{\widetilde G}(\widetilde Q)=\widetilde L$.
Moreover $\widetilde Q=QZ(\widetilde G)_\ell$, so its
normalizer is $\widetilde M=N_{\widetilde G}(Q)$.
Navarro's central-defect covering result in the source
inertia and Fong--Reynolds give the unique regular local
block above the source orbit. Transitivity of block
induction through the same canonical Brauer subpair gives
\eqref{u-ordinary_unipotent_assembly-eq-tag-98398703}. This argument does not require that the source
subpair already be maximal.

For the retained odd tags $t_0$, the centralizer is an
actual ordinary Levi, as proved above. Enguehard
Proposition 2.3.6 applied to this canonical pair puts the
Rossi characters in $\widetilde B$. The central source
twists exhaust $\Irr(\widetilde c)$, so all the matching
local Clifford labels belong to $\widetilde b$. A full
regular linear translate carries the canonical pair and
both blocks by its $\ell'$ part; its $\ell$ part is
trivial on $\ell$-regular elements and keeps the block.
Thus \eqref{u-ordinary_unipotent_assembly-eq-tag-98398703} holds for the same-map full linear family.
These are the precise hypotheses and proof of
Section~\ref{construction-canonical_source_regular_block_induction},
with $s=1$ and the canonical odd lift $t_0$.

The global diagonal orbit is trivial, and the common-source
Mackey calculation above proves the same locally, with
restriction multiplicity one for every relative label.
Hence $T=\widetilde G_\chi=\widetilde G$ and
$\widetilde M_\psi=\widetilde M$; their regular covers
are actual extensions. At this full $T$, \eqref{u-ordinary_unipotent_assembly-eq-tag-98398703} is the
required block equation. Equivalently apply
\cite[Lemma~2.3]{A19} with full overgroup $\widetilde G$,
full local group $\widetilde M$, and intermediate groups
$\widehat G=T$, $\widehat M=N_T(Q)$; characteristicity
of $Q$ in the full defect supplies its normalizer hypothesis.
Only after this equation is established does Ruhstorfer's
\cite[Lemma~2.2]{Ruh20} give the matched block equation
at every $G\le V\le\widetilde G$. No outer ramification
lemma is used to obtain the regular corner.
\end{proof}

\begin{theorem}[Assembly for the unipotent branch]\label{result-ordinary_unipotent_assembly-24691f4a56}
With the ordinary universal-cover scope stated above and
the independently established local extension inputs, the prescribed
correspondence on $B$ is a strong blockwise correspondence in
Definition~\ref{def:strong-blockwise-correspondence}, with local group
$M=\N_G(Q)$. Its completion is the finite part of the simultaneous
rank argument. Propositions~\ref{prop:ordinary-fixed-defect-map} and
\ref{prop:ordinary-original-lift} give its extension to the whole
fixed-defect union and its original projective trace clauses.
\end{theorem}
\begin{proof}
Sp\"ath II Theorem A supplies the global extension to
$GE_\chi$. All diagonal orbits here are trivial, so every
$\chi$ has the required global property.
The actual odd-centralizer pullback to its adjoint type-$A$
and type-$D$ factors, \cite[Lemma~8.7]{RSST}, and the tensor-wreath
extension give the local extension to the corresponding
normalizer inertia group for every $\psi=\Omega(\chi)$.
This is the construction in
Section~\ref{construction-unipotent_twist_centralizer_audit}; it
preserves the actual finite field-power relations.

On the regular group, all other lifts are obtained by
quotient-linear twisting. The canonical odd lift above and
Rossi's central-twist equivariance make the resulting
$\widetilde\Omega$ quotient-linear and graph-field
equivariant, with identical global and local twisting
characters. The explicit matched-projective-representation
construction in Section~\ref{sec:finite} therefore
gives equal factor sets, including the nonabelian $D_4$
graph group.

The block-stabilizer requirement also holds: the block
contains its unipotent character, which extends to the
entire regular group. The covering-block Gallagher
argument in Section~\ref{sec:finite}
shows that every intermediate covering block is invariant.
The preceding lemma first proves the actual regular
block equation at $T=\widetilde G$ and every inner
intermediate equation. These equations, the two genuine companion
extensions, and the full-linear covariance just proved are the
five finite premises used by Lemma~\ref{lem:ordinary-source-data};
that source construction does not use the present completed
blockwise conclusion. In the finite part of the simultaneous
rank argument, use the seed-family map of
Proposition~\ref{prop:ordinary-fixed-defect-map}, form the actual
automorphism Schur group of Proposition~\ref{schur-prop:schur},
and transport the diagonal equations by
Lemma~\ref{schur-lem:diagonal}. When the nonabelian outer correction
at $\ell\ge5$ requires a central Sylow subgroup,
Lemma~\ref{schur-lem:sylow} proves that hypothesis in the quotient
of this Schur group. Proposition~\ref{schur-prop:ending} then proves
the block equations at every outer intermediate, including partial
scalar-kernel subgroups. No central-Sylow assertion about the raw
regular companion group is used. The full block Butterfly theorem
\cite[Theorem~4.6]{Sp18} gives the strong relation of
Definition~\ref{def:strong-blockwise-correspondence}, with the common
quotient by $\ker\chi\cap\Z(G)$. Finally
Proposition~\ref{prop:ordinary-original-lift} supplies the common
section, literal factor-set equality and the original trace equation.
The current-rank source proof ends at the five finite premises;
the strong quotient and original trace conclusions are its subsequent
finite completion.
\end{proof}

\paragraph{Boundary.}
This assembly uses connected odd-order dual centralizers.
The nonunipotent quasi-isolated source and its even-order
component groups remain a separate branch. No conclusion
about the full requested type-$D$ target follows from this
note alone.

\endgroup

\subsection{Lang surjectivity on primary torus torsion}\label{construction-odd_linear_tits_extensions}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi

\paragraph{Setup.}
The construction separates two inputs: extension of a unipotent
canonical character and extension of its odd-order central linear
twists. It addresses the latter using actual root representatives,
including nonsplit Levi subgroups. It does not presume maximal
extendibility for all irreducible characters of a type-$D$ Levi.

\begin{lemma}[Lang surjectivity on primary torus torsion]\label{result-odd_linear_tits_extensions-a32238190c}
Let $\mathbf T$ be an $F$-stable torus with $F/q$ of finite order
on its character lattice. For a prime $r\ne p$, let $T_{r^\infty}$
be its subgroup of geometric points of $r$-power order. The map
$t\mapsto t^{-1}F(t)$ is surjective on $T_{r^\infty}$.
\end{lemma}
\begin{proof}
After choosing a torus basis, this group is
$(\mathbb Q_r/\mathbb Z_r)^h$. Lang's map is given by an integral
matrix $q\sigma-1$ with nonzero determinant: all eigenvalues of
$\sigma$ have complex absolute value one, while $q>1$.
An integral matrix of nonzero determinant is surjective on a
divisible primary group, by its Smith normal form. This proves the
claim.
\end{proof}

\begin{lemma}[A rational relative coset has a two-primary lift]\label{result-odd_linear_tits_extensions-ab075335ea}
\label{u-odd_linear_tits_extensions-lift}
Let $\mathbf L$ be an $F$-stable Levi of a connected reductive
group. Choose an $F$-stable Borel $\mathbf B_L$ and a maximally
split $F$-stable maximal torus $\mathbf T$ in it. In an adapted
Chevalley model write $F=v\gamma F_q$, with $v$ in the Tits
normalizer and $F$ preserving the simple roots of $\mathbf L$.
Let $V$ be the Tits group and
\[
 K=T_{2^\infty}V,\qquad
 K_L=K\cap\N(\mathbf L,\mathbf B_L).
\]
For odd $p$ one has
\[
 \N_{\mathbf G^F}(\mathbf L)=\mathbf L^F K_L^F,
 \qquad K_L^F\cap\mathbf L^F\le T_{2^\infty}^F.
\]
The same conclusion holds in characteristic two, with the trivial
two-primary torus subgroup.
\end{lemma}
\begin{proof}
The stabilizer of the simple-root basis of $\mathbf L$ is a
complement to its Weyl group in its algebraic normalizer. An
$F$-fixed relative quotient class has a unique representative in
this complement, hence that representative is $F$-fixed in the
whole Weyl group. Lift it to $n\in V$.
The Tits relations show that $F(n)n^{-1}$ belongs to the
two-primary torus: Frobenius fixes the Chevalley generators,
graph automorphisms preserve their Tits group, and the kernel of
the Tits projection is generated by the $h_\alpha(-1)$.
The preceding Lang lemma corrects $n$ by an element of
$T_{2^\infty}$ to an $F$-fixed element of $K_L$.
Lang's theorem on the connected Levi identifies rational relative
quotients with the fixed algebraic quotient, proving the product
decomposition. An element of $K_L\cap\mathbf L$ has Weyl image
in the Levi Weyl group preserving its simple-root basis; that
image is trivial. Thus it belongs to $T_{2^\infty}$.
In characteristic two all Tits torus defects are trivial and the
same proof uses the uncorrected representatives.
\end{proof}

\begin{proposition}[An equivariant extension of every odd linear twist]\label{result-odd_linear_tits_extensions-30d7825b17}
\label{u-odd_linear_tits_extensions-linear}
Put $L=\mathbf L^F$, $N=\N_{\mathbf G^F}(\mathbf L)$ and
$Q=K_L^F$ as in Lemma~\ref{u-odd_linear_tits_extensions-lift}. Every linear character
$\xi\in\Irr(L)$ of odd order has the canonical extension
\[
 \xi^\circ(lq)=\xi(l),\qquad
 l\in L,\ q\in Q_\xi,
\]
to $N_\xi=LQ_\xi$. These extensions form a $Q$-equivariant
extension map.
\end{proposition}
\begin{proof}
The odd-order character is trivial on $Q\cap L$, a two-group.
The product decomposition in Lemma~\ref{u-odd_linear_tits_extensions-lift} gives
$N_\xi=LQ_\xi$. The formula is well defined because two
factorizations differ by $Q\cap L$, and multiplicative because
$Q_\xi$ fixes $\xi$. Conjugating by $Q$ preserves the
factorization and the formula. Inner conjugation by $L$ fixes
linear characters and their linear extensions, so the extension
map is also $N$-equivariant.
\end{proof}

\begin{lemma}[Finite graph-field companions with two-primary intersection]\label{result-odd_linear_tits_extensions-d4b4fef42a}
\label{u-odd_linear_tits_extensions-companions}
In the preceding adapted model let $\widehat N=\N_{GE}(\mathbf L)$,
where $E$ is the usual group of field and graph automorphisms.
The pinned graph group here centralizes the original defining
graph operator $\gamma_0$. We use the ordinary simply connected
type-$D$ realization, in which the field-graph map to
$\operatorname{Out}(G)$ has kernel precisely the defining
field-graph relation. Exceptional-cover realizations, if present,
are not included in this model assertion.
There is a subgroup $\widehat Q$ of its image on $G$ satisfying
\[
 \widehat N=L\widehat Q,\qquad
 \widehat Q\cap L\le T_{2^\infty}^F.
\]
If the inner action has a central kernel, these equations mean the
corresponding equations after factoring that kernel; pulling back
adds only the central two-group in simply connected type $D$.
\end{lemma}
\begin{proof}
Use the free pinned operator group generated by the infinite cyclic
field operator $F_{p_0}$ and the permitted pinned graph group
$\Gamma$. Its defining field-graph relation on the original finite
group is generated by $\gamma_0F_q$, where
$F=\gamma_0F_q$ before the torus twist. In the adapted group the
same relation is represented by
$F'=v\gamma_0F_q$.
Consider the centralizer of $F'$ in
\[
 (T_{2^\infty}V)\rtimes
       (\langle F_{p_0}\rangle\times\Gamma)
\]
that stabilizes $(\mathbf L,\mathbf B_L,\mathbf T)$, and take its
image on $\mathbf G^{F'}$. This image is $\widehat Q$.

Every element of $\widehat N$ can first be multiplied by an
element of $L$ to preserve the pair $(\mathbf T,\mathbf B_L)$:
the pair is $F'$-stable and maximally split inside the Levi, and
such pairs form one $L$-orbit. Its relative root-field-graph coset
has a pinned representative $n e$, with $n\in V$. Since the
coset commutes with $F'$, the commutator of $n e$ with $F'$ has
trivial root and external-operator image. Its torus entry is
two-primary by the Tits relations. Lang surjectivity on
$T_{2^\infty}$ corrects $n e$ to an element commuting exactly
with $F'$. The difference from the original companion is in
$\mathbf T^{F'}\le L$. This proves the product decomposition.

The correction belongs to the actual ordinary field-graph
overgroup. Indeed, choose $g$ with $g^{-1}F(g)=v$. If $k e$
commutes with $F'$, transport it to $h e$, where
$h=gk e(g^{-1})$. The commutation equation gives
$F(k)=v^{-1}k e(v)$, and hence
\[
 F(h)=g v F(k)e(v^{-1}g^{-1})=gk e(g^{-1})=h.
\]
Thus $h\in\mathbf G^F$. No diagonal automorphism was introduced.

Finally, if an element of $\widehat Q$ acts as an element of
$L$, its external field-graph operator is trivial modulo the
defining relation. Remove the corresponding power of $F'$,
which acts trivially on $\mathbf G^{F'}$ and itself belongs to
the displayed pinned operator group. What remains is an element
of $T_{2^\infty}V$ preserving the Levi simple-root basis and
lying in $L$. Its root image is trivial, as in Lemma~\ref{u-odd_linear_tits_extensions-lift},
so it belongs to $T_{2^\infty}^{F'}$. A central inner kernel in
type $D$ is also a two-group. This proves the intersection claim.
\end{proof}

\begin{proposition}[All central twists of a unipotent canonical character]\label{result-odd_linear_tits_extensions-0637005117}
\label{u-odd_linear_tits_extensions-central-twists}
Let $\lambda$ be the unipotent canonical character of a
central-defect Levi block, and suppose it has an extension
$\widehat\lambda$ to $\widehat N_\lambda$. Then every
$\theta=\lambda\xi$ in this block, with $\xi$ of odd
$\ell$-power order, extends to $\widehat N_\theta$. These
extensions define a $\widehat N_\lambda$-equivariant extension
map from $L$ to $N$ on the entire block.
\end{proposition}
\begin{proof}
Lemma~\ref{u-odd_linear_tits_extensions-companions} gives the canonical extension
$\xi^\circ(lq)=\xi(l)$ to $\widehat N_\xi=L\widehat Q_\xi$.
It kills the two-primary intersection and the defining finite
field-graph relations. Since fixing $\theta$ fixes its block and
its unique canonical character, one has
$\widehat N_\theta\le\widehat N_\lambda$; injectivity of
central twists then also gives $\widehat N_\theta\le\widehat
N_\xi$. Thus
\[
 \widehat\lambda|_{\widehat N_\theta}\,
       \xi^\circ|_{\widehat N_\theta}
\]
is an extension of $\theta$. Equivariance follows from the fixed
character $\widehat\lambda$ of the full inertia group and the
canonical $\widehat Q$-equivariance of the linear extensions.
Restricting these extensions to $N_\theta$ proves the extension
map assertion.
\end{proof}

If the unipotent
canonical character $\lambda$ extends to
$\widehat N_\lambda$ (as in the RSST adjoint construction), then
every central-defect block character
$\theta=\lambda\xi$ has the extension
\[
 \widehat\lambda|_{\widehat N_\theta}\,
       \xi^\circ|_{\widehat N_\theta}.
\]
Here $\widehat N_\theta\le\widehat N_\lambda$, because fixing
$\theta$ fixes its block and the unique canonical character.
The same canonical-character argument shows that fixing
$\theta$ fixes $\xi$ separately. Thus the displayed product
gives the required extension map on \emph{all} characters
of this central-defect Levi block, not only its canonical character.

\endgroup

\subsection{An odd-order Levi centralizer}\label{construction-unipotent_twist_centralizer_audit}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi

\paragraph{Hypotheses and inputs.}
Let $\mathbf G$ be simply connected of type $D_n$, with ordinary
split or order-two twisted Frobenius $F$, let $G=\mathbf G^F$,
and let $\ell\ne p$ be odd. Let $\mathbf L=\C_{\mathbf G}(\mathbf S)$
be an $F$-stable $d$-split Levi, $d=\operatorname{ord}_\ell(q)$.
Let $\lambda$ be its unipotent $d$-cuspidal canonical block character,
and write $\theta=\lambda\xi_t$, where the central linear character
$\xi_t$ has $\ell$-power order and is dual to
$t\in\Z(\mathbf L^*)^F$. Put
\[
 N=\N_G(\mathbf L),\qquad
 \widehat N=\N_{GE}(\mathbf L),\qquad
 H=\widehat N_\theta.
\]
The ordinary field--graph companion group $E$ is used, including
its actual defining finite field--graph relation. Exceptional-cover
realizations are not included without their separate model argument.

Two previously established inputs are made explicit. First,
$\lambda$ has an extension $\widehat\lambda$ to
$\widehat N_\lambda$: lift it from the ambient adjoint model,
using \cite[Theorem~3.3]{Sp25} on the closed connected
reductive Levi image in the adjoint ambient group, followed by
unipotent central-isogeny transport and pullback along the actual
source-normalizer homomorphism. The central kernel acts trivially
on this unipotent module; the pullback retains the original
companion relations.
Second, the actual two-primary companion construction in
Lemma~\ref{u-odd_linear_tits_extensions-companions},
gives $\widehat N=L\widehat Q$ with
$\widehat Q\cap L$ two-primary. It provides the canonical linear
extension $\xi_t^\circ(lu)=\xi_t(l)$ on
$\widehat N_{\xi_t}$. Consequently
\begin{equation}
 \widehat\theta=
   \widehat\lambda|_H\,\xi_t^\circ|_H
 \label{u-unipotent_twist_centralizer_audit-eq-1}
\end{equation}
is an extension of $\theta$ to $H$. These inputs concern actual
groups and representations, not just relative quotient actions.

\begin{lemma}[An odd-order Levi centralizer]\label{result-unipotent_twist_centralizer_audit-89b1ecd4a7}\label{u-unipotent_twist_centralizer_audit-odd-K}
Use the pinned self-duality of the type-$D$ root datum to identify
the dual adjoint group $\mathbf G^*$ with
$\mathbf G_{\mathrm{ad}}$. Under
$\pi:\mathbf G\to\mathbf G_{\mathrm{ad}}$, the element $t$ has a
unique lift $t_0$ of the same odd order. This lift is $F$-fixed
and belongs to $\Z(\mathbf L)$. The group
\[
 \mathbf K=\C_{\mathbf G}(t_0)
\]
is a connected $F$-stable Levi, contains $\mathbf L$, and satisfies
$\C_{\mathbf K}(\mathbf S)=\mathbf L$. Moreover
\begin{equation}
 N_\theta=\N_{\mathbf K^F}(\mathbf L)_\lambda.
 \label{u-unipotent_twist_centralizer_audit-eq-2}
\end{equation}
\end{lemma}
\begin{proof}
The kernel of $\pi$ is a central two-group. The inverse image of
the cyclic odd group $\langle t\rangle$ has a unique odd-primary
subgroup mapping isomorphically to it. This proves existence and
uniqueness of $t_0$; uniqueness gives $F(t_0)=t_0$.
Every commutator $[t_0,l]$, $l\in\mathbf L$, lies in the central
two-kernel. An odd-order element cannot be conjugate to its product
with a nontrivial central two-element, so this commutator is one.
Thus $t_0\in\Z(\mathbf L)$.

In the natural orthogonal root model, an odd-order semisimple
element has no $-1$ eigenspace. Its connected root centralizer is
one $D$-root system on the $1$ eigenspace and $A$-root systems on
reciprocal nonidentity eigenvalue pairs. This is the root system of
an actual Levi of $D_n$. The simply connected centralizer is
connected, and the same Levi description holds in characteristic
two. It gives the asserted $\mathbf K$ and
$\C_{\mathbf K}(\mathbf S)=\mathbf L$ directly from
$\mathbf L\leq\mathbf K$ and
$\C_{\mathbf G}(\mathbf S)=\mathbf L$.

For a pure normalizer element, pinned self-duality identifies its
root action on $t$ with the root action on $t_0$ (using the inverse
action does not change a fixed-point condition). The central
Lusztig label of $\theta$ is $t$, so fixing $\theta$ forces fixing
$t$, and hence $t_0$. Conversely fixing $t_0$ fixes $\xi_t$.
The canonical character argument fixes $\lambda$ separately.
This proves \eqref{u-unipotent_twist_centralizer_audit-eq-2}.
\end{proof}

\paragraph{The mixed field action.}
Equation \eqref{u-unipotent_twist_centralizer_audit-eq-2} is a pure-group equality. It is not asserted with
$GE$ replacing $G$. With the convention
$\chi^\sigma(g)=\chi(\sigma^{-1}g)$, the dual field power on a
torus parameter is $p^{-j}$ whereas the primal field map is
$p^j$. Thus $wF_p^j$ fixing $\theta$ need not centralize $t_0$.
What it does preserve is its root centralizer: multiplying an
odd-order semisimple parameter by $p^j$ does not change the roots
that take value one. In the self-dual pinned coordinates, the
stabilizer equation has the form $w(t)=t^{p^j}$, with a possible
inverse convention on $w$ giving the same root-subsystem
invariance. Therefore
\begin{equation}
 H\leq\N_{GE}(\mathbf K).
 \label{u-unipotent_twist_centralizer_audit-eq-3}
\end{equation}
This normalizer assertion, rather than a mixed centralizer
assertion, is used below.

\begin{lemma}[Central-quotient relative groups]\label{result-unipotent_twist_centralizer_audit-0d59503a3c}\label{u-unipotent_twist_centralizer_audit-central-quotient}
Let $\mathbf K_{\mathrm{ad}}=\mathbf K/\Z(\mathbf K)$ and let
$\mathbf L_{\mathrm{ad}}$ be the image of $\mathbf L$.
Then
\begin{equation}
 \N_{\mathbf K^F}(\mathbf L)/\mathbf L^F
 \simeq
 \N_{\mathbf K_{\mathrm{ad}}^F}(\mathbf L_{\mathrm{ad}})
        /\mathbf L_{\mathrm{ad}}^F.
 \label{u-unipotent_twist_centralizer_audit-eq-4}
\end{equation}
The unipotent character $\lambda$ is the irreducible pullback of
the corresponding unipotent character $\lambda_{\mathrm{ad}}$
of $\mathbf L_{\mathrm{ad}}^F$. The isomorphism \eqref{u-unipotent_twist_centralizer_audit-eq-4} identifies
their inertia quotients.
\end{lemma}
\begin{proof}
For a central quotient with kernel contained in $\mathbf L$,
the algebraic normalizer quotients are isomorphic. For any
connected $F$-stable Levi $\mathbf M$, Lang's theorem gives
\[
 \N_{\mathbf X^F}(\mathbf M)/\mathbf M^F
   =(\N_{\mathbf X}(\mathbf M)/\mathbf M)^F.
\]
Taking fixed points of the algebraic quotient isomorphism proves
\eqref{u-unipotent_twist_centralizer_audit-eq-4}. This argument does not require surjectivity on finite
groups, and applies equally to a positive-dimensional central
quotient. Unipotent central-isogeny invariance and triviality
on central tori give the stated unipotent correspondence and
irreducible restriction. In particular the possible two-primary
cokernel on finite points does not split $\lambda$. Equivariance
of this correspondence identifies the inertia quotients.
\end{proof}

\begin{lemma}[The actual pullback group]\label{result-unipotent_twist_centralizer_audit-ab62b8715d}\label{u-unipotent_twist_centralizer_audit-pullback}
Let $U$ be the full group of inner-diagonal, pinned graph,
field, and allowed factor-permutation companions of
$\mathbf K_{\mathrm{ad}}^F$. There is a homomorphism
\begin{equation}
 f:H/L\longrightarrow
    \N_U(\mathbf L_{\mathrm{ad}})_{\lambda_{\mathrm{ad}}}
        /\mathbf L_{\mathrm{ad}}^F
 \label{u-unipotent_twist_centralizer_audit-eq-5}
\end{equation}
whose restriction to
$W_\theta=N_\theta/L$ is an isomorphism onto
$W_{\mathbf K_{\mathrm{ad}}^F}
 (\mathbf L_{\mathrm{ad}},\lambda_{\mathrm{ad}})$.
No injectivity of $f$ on the whole of $H/L$ is required.
\end{lemma}
\begin{proof}
By \eqref{u-unipotent_twist_centralizer_audit-eq-3}, every element of $H$ acts on $\mathbf K$ and hence on
its adjoint quotient. Choose $F$-standard pinnings on the simple
factors of $\mathbf K_{\mathrm{ad}}$. The action is an inner
algebraic automorphism followed by a pinned diagram/field/factor
permutation companion $e$. Its outer action commutes with $F$.
The pinned representative $e$ then commutes with the standard
Frobenius. Write the action as $\operatorname{Int}(k)e$.
Commutation with $F$ gives
$\operatorname{Int}(F(k))=\operatorname{Int}(k)$, so
$k\in\mathbf K_{\mathrm{ad}}^F$ since the adjoint center is
trivial. This identifies the induced finite-group action with
an element of $U$. It is a group homomorphism on actual finite
actions; all defining field-power relations are therefore
preserved, rather than replaced by free generators.

The image normalizes $\mathbf L_{\mathrm{ad}}$ and fixes
$\lambda_{\mathrm{ad}}$. The image of $L$ is contained in
$\mathbf L_{\mathrm{ad}}^F$, so quotienting gives \eqref{u-unipotent_twist_centralizer_audit-eq-5}.
Equations \eqref{u-unipotent_twist_centralizer_audit-eq-2} and \eqref{u-unipotent_twist_centralizer_audit-eq-4} show that its restriction to $W_\theta$
is exactly the isomorphism asserted. Any further kernel of \eqref{u-unipotent_twist_centralizer_audit-eq-5}
therefore has trivial intersection with this base relative group.
\end{proof}

\begin{lemma}[Products and factor permutations]\label{result-unipotent_twist_centralizer_audit-a715ee014b}\label{u-unipotent_twist_centralizer_audit-products}
Suppose $W_i\lhd A_i$ are finite groups such that every
$\eta_i\in\Irr(W_i)$ extends to $(A_i)_{\eta_i}$.
Then every irreducible character of a product of copies of the
$W_i$ extends to its inertia group in the corresponding product
of the full wreath companion groups. This remains true on any
subgroup containing the base product.
\end{lemma}
\begin{proof}
Separate nonisomorphic companion types. For one repeated type,
write $W^a\lhd A\wr\mathfrak S_a$ and
$\eta=\eta_1\otimes\cdots\otimes\eta_a$. Conjugate by
$A^a$ so that the $\eta_i$ in each $A$-orbit are all the same
chosen representative $\rho$. Its inertia group is then a
product, over these orbits, of
$(A_\rho)^{a_\rho}\rtimes\mathfrak S_{a_\rho}$.
Choose a representation extending $\rho$ to $A_\rho$.
Its tensor power, with the symmetric group acting by tensor-place
permutations, is a genuine representation of this wreath group
and restricts to the irreducible tensor product of copies of
$\rho$. Tensoring over the orbits and reversing the conjugation
proves the assertion. Restriction to an intermediate inertia
subgroup remains irreducible, since its restriction to the base
product is irreducible. Distinct finite field forms are placed in
distinct companion types; only actual isomorphisms and their
consistent cycle automorphisms are allowed as permutations.
\end{proof}

\begin{proposition}[Relative characters for every unipotent central twist]\label{result-unipotent_twist_centralizer_audit-f3b695820f}
Every $\eta\in\Irr(W_\theta)$ has an extension to
$(H/L)_\eta$.
\end{proposition}
\begin{proof}
The pair $(\mathbf L,\lambda)$ is a unipotent $d$-cuspidal
pair in $\mathbf K$ as well: it is $d$-split by Lemma
\ref{u-unipotent_twist_centralizer_audit-odd-K}, and $d$-cuspidality is intrinsic to $\lambda$.
Pass to the adjoint quotient. Its rational simple factors are of
types $A$ and $D$, possibly over fields $q^k$ arising from
Frobenius cycles. On a length-$k$ cycle, the primitive $d$
root eigenvalues of $F/q$ become primitive
$d_k=d/\gcd(d,k)$ eigenvalues of $F^k/q^k$.
The projection of the $\Phi_d$-torus onto a representative
factor is consequently its $\Phi_{d_k}$-torus up to isogeny.
Conversely, the $\Phi_d$-part of restriction of scalars of a
$\Phi_{d_k}$-torus projects onto that torus. Thus the factor
Levis and their unipotent sources are $d_k$-split and
$d_k$-cuspidal. Here $d_k=\operatorname{ord}_\ell(q^k)$.
The product decomposition of Deligne--Lusztig restriction
identifies the cuspidality conditions under this restriction
of scalars.

Apply RSST Lemma 8.7 to each simple adjoint factor, with its
actual field, graph and inner-diagonal companion group. There
is no degree restriction in that lemma. The connected relative
group is the product of the resulting factor relative groups.
Lemma \ref{u-unipotent_twist_centralizer_audit-products} handles every allowed factor permutation,
and hence gives extensions to the full $U$-relative inertia.
Restrict such an extension to the image of \eqref{u-unipotent_twist_centralizer_audit-eq-5} and inflate along
$f$. Because $f$ is an isomorphism on $W_\theta$, the resulting
representation restricts to the original irreducible $\eta$.
It is therefore an irreducible extension to $(H/L)_\eta$.
The additional kernel of $f$ acts trivially on this representation;
its action on the source is supplied separately by \eqref{u-unipotent_twist_centralizer_audit-eq-1}.
\end{proof}

\begin{proposition}[Actual local character extensions]\label{result-unipotent_twist_centralizer_audit-2cd60baa48}
Choose the extension map
$\Lambda(\theta)=\widehat\theta|_{N_\theta}$ supplied by \eqref{u-unipotent_twist_centralizer_audit-eq-1}.
For every $\eta\in\Irr(W_\theta)$, the character
\[
 \psi=\operatorname{Ind}_{N_\theta}^{N}
          (\Lambda(\theta)\eta)
\]
extends to its inertia group in $\widehat N$.
\end{proposition}
\begin{proof}
Since $\widehat\theta$ is a character of $H$, its restriction
$\Lambda(\theta)$ is $H$-invariant. Clifford theory gives
$\widehat N_\psi=N H_\eta$. By the preceding proposition,
the product of $\widehat\theta|_{H_\eta}$ and the inflated
extension of $\eta$ extends
$\Lambda(\theta)\eta$ to $H_\eta$.
Induce this representation to $NH_\eta$. Its restriction to $N$
is $\psi$ by Mackey's formula, since
$H_\eta\cap N=N_\theta$. That restriction is irreducible,
so the induced character is an irreducible extension of $\psi$.
\end{proof}

\paragraph{What has and has not been supplied.}
This construction supplies the local extension ingredient for
every central $\ell$-twist of a unipotent canonical source,
provided the actual two-primary companion model and the chosen
adjoint lift of $\widehat\lambda$ are retained. It does not prove
block induction, the global--local source incidence, or the
compatibility of an independently fixed extension map with a
different Weyl-label bijection. The last compatibility is a
choice issue that must be settled in the complete iAM construction,
not assumed from the existence of the extensions alone.

\endgroup

\subsection{Odd lifts and regular source inertia}\label{construction-unipotent_bridge_source_restriction_adversarial_audit}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname Ind\endcsname
\renewcommand{\Ind}{\operatorname{Ind}}
\else
\newcommand{\Ind}{\operatorname{Ind}}
\fi
\ifcsname Res\endcsname
\renewcommand{\Res}{\operatorname{Res}}
\else
\newcommand{\Res}{\operatorname{Res}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi

\paragraph{Hypotheses.}
On the retained unipotent-source family, the argument below proves
irreducibility of the regular local restriction by a
representation and Mackey calculation, not by a count of self-twists.
It supplies extension to the entire regular normalizer for every
local character over this source family. It does \emph{not} establish
maximal extendibility for every member of $\Irr(N)$ outside that
family. Rossi's published Lemma 3.14 can be used through its proof
on a stable family; its statement must not be cited as an extension
map theorem on an arbitrary proper subset.

The objects established are
Section~\ref{construction-ordinary_unipotent_assembly},
Section~\ref{construction-unipotent_twist_centralizer_audit},
Section~\ref{construction-odd_linear_tits_extensions}, and the factor-source step in
Section~\ref{construction-qeven_general_levi_source_and_block_audit}.
Here $\mathbf G$ is simply connected ordinary type $D$, $F$ is split
or order-two twisted, $\ell\ne p$ is odd, and
$(\mathbf L,\lambda)$ is the actual unipotent $d$-cuspidal source.
The physical finite universal-cover exceptions require their separate
model clauses. Put
\begin{equation}
 L=\mathbf L^F,\quad N=\N_{\mathbf G^F}(\mathbf L),\quad
 \widehat N=\N_{GE}(\mathbf L),\quad
 Q=\Z(\mathbf L)^F_\ell.                                      \label{u-unipotent_bridge_source_restriction_adversarial_audit-eq-1}
\end{equation}
The independent intrinsic-defect and source-retention results supply
$\C_G(Q)=L$, $\N_G(Q)=N$, and the height-zero incidence with this
source. Those assertions are not consequences of equivariance alone.

\paragraph{Primary interfaces.}
The primary references used here are Enguehard's Jordan-decomposition
paper, Propositions 1.3.6, 2.1.5 and 2.3.6; CE Theorem 15.11;
Cabanes--Sp\"ath
\href{https://arxiv.org/html/2410.20392v2#S2}{Propositions 2.2(e), 2.3};
Rossi, \emph{Inductive local-global conditions and generalised
Harish-Chandra theory}, published
\href{https://doi.org/10.1017/fms.2025.10115}{Theorem 3.2 and
Lemmas 3.5--3.7, 3.14};
and RSST
\href{https://arxiv.org/html/2506.17123v1#S7}{Section 7.C} and
\href{https://arxiv.org/html/2506.17123v1#S8}{Lemma 8.7}.
Only the complex extension assertion of the last result is needed.
No use is made of Rossi's prime-at-least-five regular-series
restriction results or his Theorem 3.19.

\begin{lemma}[Odd lifts and regular source inertia]\label{result-unipotent_bridge_source_restriction_adversarial_audit-abbac3d2e8}\label{u-unipotent_bridge_source_restriction_adversarial_audit-odd}
Let $\mathbf G\hookrightarrow\widetilde{\mathbf G}$ be a regular
embedding. For an odd-order $t\in\Z(\mathbf L^*)^F$, its unique
same-order lift $t_0$ in
$[\widetilde{\mathbf G}^*,\widetilde{\mathbf G}^*]$ is rational,
central in $\widetilde{\mathbf L}^*$ and equivariant for the actual
companions. If
\[
 \theta=\lambda\xi_t,\qquad
 \sigma=\widetilde\lambda\widetilde\xi_{t_0},
\]
then $\Res_L\sigma=\theta$ is irreducible and
\begin{equation}
 \widetilde N=N\widetilde L,\quad N\cap\widetilde L=L,\quad
 N_\sigma=N_\theta,
 \quad \widetilde N_\sigma=\widetilde L N_\theta.       \label{u-unipotent_bridge_source_restriction_adversarial_audit-eq-2}
\end{equation}
In particular $\widetilde N_\sigma/\widetilde L=N_\theta/L$.
\end{lemma}
\begin{proof}
The simply connected derived dual group maps onto the adjoint dual
type-$D$ group with central two-primary kernel. The inverse image
of $\langle t\rangle$ is an abelian group with a unique odd-order
subgroup mapping isomorphically onto it. This proves uniqueness of
$t_0$ and, by uniqueness, its rationality and equivariance.
For $x\in\widetilde{\mathbf L}^*$ the elements $xt_0x^{-1}$ and
$t_0$ have the same odd order and differ by a central two-element.
That element is one, so $t_0$ is central in the full regular Levi.
Unipotent central-isogeny invariance supplies the irreducible
restriction of $\widetilde\lambda$, and twisting gives that of
$\sigma$.

Algebraically the two Levi normalizer quotients are the same.
Lang in the connected Levi identifies their rational quotients,
giving the first two equations of \eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-2}. A normalizer fixing
$\theta$ fixes its central dual label $t$ and its unipotent label
$\lambda$ separately. It fixes $t_0$ and
$\widetilde\lambda$, hence $\sigma$. Restriction proves the
converse. Finally $\widetilde L$ fixes $\sigma$, proving \eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-2}.
This argument is about the canonical odd lift, not an arbitrary
lift through the full dual central torus.
\end{proof}

\begin{lemma}[A common source representation]\label{result-unipotent_bridge_source_restriction_adversarial_audit-1d51c01448}\label{u-unipotent_bridge_source_restriction_adversarial_audit-common}
Let $\mathcal F\subseteq\Irr(L)$ be the retained source family,
closed under actual $\widehat N$-conjugates. Suppose a genuine
extension to $\widehat N_\theta$ has been chosen for each orbit
representative $\theta\in\mathcal F$. Restriction and transport
give a $\widehat N$-equivariant map $\Lambda$ on $\mathcal F$.
For every canonical $\sigma$ in Lemma~\ref{u-unipotent_bridge_source_restriction_adversarial_audit-odd}, there is a common
extension $\widetilde\Lambda(\sigma)$ to $\widetilde N_\sigma$
with
\begin{equation}
 \Res_{N_\theta}\widetilde\Lambda(\sigma)=\Lambda(\theta).
                                                               \label{u-unipotent_bridge_source_restriction_adversarial_audit-eq-3}
\end{equation}
This choice extends to all covers of $\mathcal F$ with covariance
under the full $\Lin(\widetilde N/N)$ and the actual companions.
\end{lemma}
\begin{proof}
Transport is well defined: a genuine character of
$\widehat N_\theta$ fixes its own restriction to $N_\theta$.
For \eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-3}, put the representations of $\sigma$ on $\widetilde L$
and of $\Lambda(\theta)$ on $N_\theta$ on the same space, with
the same irreducible representation on $L$. If $n\in N_\theta$,
invariance of $\sigma$ gives an intertwiner for its action on
$\widetilde L$. That intertwiner also implements the action on
$L$; irreducibility on $L$ makes it a scalar multiple of the
matrix of $n$ in $\Lambda(\theta)$. Thus that matrix implements
the correct conjugation on all of $\widetilde L$. The formula
\begin{equation}
 \rho(ln)=\sigma(l)\Lambda(\theta)(n)
 \quad(l\in\widetilde L,\ n\in N_\theta)                       \label{u-unipotent_bridge_source_restriction_adversarial_audit-eq-4}
\end{equation}
is well defined on the intersection $L$ and multiplicative. It
gives the required representation. It is irreducible because its
restriction to $L$ is irreducible.

Every other regular source cover is $\sigma\mu|_{\widetilde L}$
for a quotient-linear $\mu$. Its $N$-inertia is unchanged, and
\eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-4} gives precisely
\begin{equation}
 \widetilde\Lambda(\sigma\mu|_{\widetilde L})
  =\widetilde\Lambda(\sigma)\mu|_{\widetilde N_\sigma}.        \label{u-unipotent_bridge_source_restriction_adversarial_audit-eq-5}
\end{equation}
Uniqueness of the common representation with the two prescribed
restrictions gives companion covariance. Canonical odd covers
transport to canonical odd covers, and $\Lambda$ was transported
using the same genuine source extensions. Formula \eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-5} then treats
all their linear translates, including the even part of the
quotient-linear group.

This is also the familywise construction in the proof of CS
Proposition 2.3, with $X=\widetilde L$, $X_0=L$, $A=\widetilde N$
and $A_0=N$. Its input is source extendibility $X_0\lhd X$;
it has no input asserting $N\lhd\widetilde N$ maximal
extendibility. Here \eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-4} proves the needed common extension directly.
\end{proof}

\begin{proposition}[Irreducible regular local restriction]\label{result-unipotent_bridge_source_restriction_adversarial_audit-624b1bbdd8}\label{u-unipotent_bridge_source_restriction_adversarial_audit-mackey}
For every $\theta\in\mathcal F$ and
$\eta\in\Irr(W_\theta)$, $W_\theta=N_\theta/L$, put
\begin{equation}
 \psi_{\theta,\eta}
   =\Ind_{N_\theta}^{N}(\Lambda(\theta)\eta),\qquad
 \widetilde\psi_{\sigma,\eta}
   =\Ind_{\widetilde N_\sigma}^{\widetilde N}
                       (\widetilde\Lambda(\sigma)\eta).
                                                               \label{u-unipotent_bridge_source_restriction_adversarial_audit-eq-6}
\end{equation}
Then $\widetilde\psi_{\sigma,\eta}$ is an irreducible extension
of $\psi_{\theta,\eta}$ to all of $\widetilde N$.
Every irreducible regular character over this $\psi$ is a linear
translate of that extension and also restricts irreducibly.
\end{proposition}
\begin{proof}
Both inductions are irreducible by Clifford theory. Equations \eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-2}
give
\[
 \widetilde N=N\widetilde N_\sigma,
 \qquad N\cap\widetilde N_\sigma=N_\theta.
\]
There is one double coset in the restriction formula. Using \eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-3}
and the same inflated $\eta$, Mackey gives
\begin{equation}
 \Res_N\widetilde\psi_{\sigma,\eta}
  =\Ind_{N_\theta}^{N}(\Lambda(\theta)\eta)
  =\psi_{\theta,\eta}.                                      \label{u-unipotent_bridge_source_restriction_adversarial_audit-eq-7}
\end{equation}
This is the multiplicity calculation. Gallagher's theorem applies
after \eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-7}, since $\widetilde N/N$ is abelian. It yields the last
assertion, diagonal invariance and extendibility on this family.
No calculation of self-twist stabilizer sizes is used to infer \eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-7}.
\end{proof}

\paragraph{Exhaustion and its limit.}
For the central-defect unipotent source block $c$, the established
source-block calculation gives
\begin{equation}
 \Irr(c)=\{\lambda\xi_t:t\in\Z(\mathbf L^*)^F_\ell\}.        \label{u-unipotent_bridge_source_restriction_adversarial_audit-eq-8}
\end{equation}
The source incidence and uniqueness of the $N$-block over $c$ then
put every character of its prescribed block $b$ in \eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-6}, after taking
one representative of each $N$-source orbit. Thus \eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-7} proves maximal
extendibility \emph{on $\Irr(b)$}. If a finite criterion asks for
maximal extendibility on \emph{all} $\Irr(N)$, neither canonical
source covariance nor \eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-8} supplies it for the other source blocks.
That is an additional hypothesis until separately proved. This is
the exact unmatched inference in a proposed generic use of this
unipotent bridge; it is not a counterexample to \eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-7}.

\begin{lemma}[The relative action uses a normalizer]\label{result-unipotent_bridge_source_restriction_adversarial_audit-68d350881a}\label{u-unipotent_bridge_source_restriction_adversarial_audit-relative}
Use pinned type-$D$ self-duality and the same-order odd primal lift
$t_0\in\Z(\mathbf L)$. Let $\mathbf K=\C_{\mathbf G}(t_0)$ and
$H=\widehat N_\theta$. Then $\mathbf K$ is a connected ordinary
Levi, $\mathbf L=\C_{\mathbf K}(\mathbf S)$, and
\begin{equation}
 N_\theta=\N_{\mathbf K^F}(\mathbf L)_\lambda,
 \qquad H\leq\N_{GE}(\mathbf K).                              \label{u-unipotent_bridge_source_restriction_adversarial_audit-eq-9}
\end{equation}
For $\mathbf K_{\rm ad}=\mathbf K/\Z(\mathbf K)$, the actual
companion action induces a homomorphism
\begin{equation}
 f:H/L\longrightarrow
 \N_U(\mathbf L_{\rm ad})_{\lambda_{\rm ad}}/
                              \mathbf L_{\rm ad}^F,          \label{u-unipotent_bridge_source_restriction_adversarial_audit-eq-10}
\end{equation}
whose restriction to $W_\theta$ is an isomorphism onto the
connected finite relative base. It preserves ordinary conjugation
of relative labels and every actual finite companion word.
\end{lemma}
\begin{proof}
The natural orthogonal odd-order eigenvalue decomposition has one
$D$ subsystem on the $1$ eigenspace and $A$ subsystems on reciprocal
nonidentity pairs, and no negative-one eigenspace. Its simply
connected centralizer is connected and an actual Levi. A pure
normalizer fixing $\theta$ fixes $t$ and $\lambda$, proving the
first equality of \eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-9}. A mixed $wF_p^j$ can instead satisfy
$w(t)=t^{p^j}$ with the chosen character convention. Its action
preserves the roots taking value one; it normalizes $\mathbf K$,
but need not centralize $t_0$. This gives the second assertion of
\eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-9}, which is all that \eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-10} uses.

The central kernel of $\mathbf K\to\mathbf K_{\rm ad}$ lies in
$\mathbf L$. Algebraic Levi normalizer quotients are isomorphic.
Lang in each connected Levi identifies their rational quotients;
surjectivity of the map on finite groups is not required. The
unipotent central-isogeny correspondence is equivariant, so it
identifies the source inertia quotients as well.

Choose standard factor pinnings compatible with the actual $F$
cycles. An induced companion is $\operatorname{Int}(k)e$, with
the pinned outer part $e$ commuting with the standard Frobenius.
Commutation of the whole action with $F$ gives
$\operatorname{Int}(F(k))=\operatorname{Int}(k)$; the adjoint
center is trivial, so $F(k)=k$. The resulting homomorphism uses
actual rational inner-diagonal and pinned companions. It therefore
preserves their finite defining relations. On $W_\theta$ it is
exactly the preceding relative quotient isomorphism.

If $h\in H$ and $w\in W_\theta$, then
$f(hwh^{-1})=f(h)f(w)f(h)^{-1}$. Moreover the genuine extension
$\widehat\theta$ of the source makes
$\Lambda(\theta)=\Res_{N_\theta}\widehat\theta$ $H$-invariant.
There is consequently no additional source-extension ratio in
the action on $\eta$: it is ordinary conjugation through \eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-10}.
An extra kernel of \eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-10} has trivial intersection with the relative
base. It can act as one on the relative representation; its actual
source action remains that of $\widehat\theta$.
\end{proof}

\paragraph{Lower global labels and restriction.}
For the canonical regular unipotent covering block, the
semisimple images in $\mathbf G^*$ are odd $\ell$-elements.
Their full adjoint dual centralizers are connected: an element
centralizing their image lifts to an element commuting with the
unique odd lift, since a central two-shift would change its order;
the centralizer in the simply connected derived dual group is
connected. The global regular restriction is multiplicity-free
by CE 15.11, and its Clifford orbit is trivial by Enguehard
1.3.6.2 with trivial component group. Hence canonical regular
global labels restrict irreducibly. This is a global argument;
the local multiplicity-one assertion is the independent \eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-7}.

Define $\chi_{t,\eta}$ to be this irreducible restriction of
$I_{(\widetilde L,\sigma)}(\eta)$. No assertion identifying an
independently preferred lower Weyl-label convention is required.
Central two-primary differences of canonical odd dual lifts are
impossible. Unipotent central-isogeny invariance therefore gives
uniqueness of a canonical regular lift in its row. Distinct
canonical labels have distinct restrictions, up to the usual
normalizer equivalence already divided out in the source labels.
The independent height-zero source-retention result supplies
exhaustion; regular covariance alone does not supply it.
Rossi's degree formula and \eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-7} give
\begin{equation}
 \chi_{t,\eta}(1)_\ell
   =|G:N|_\ell\,\psi_{\theta_t,\eta}(1)_\ell,                 \label{u-unipotent_bridge_source_restriction_adversarial_audit-eq-14}
\end{equation}
so heights agree when the prescribed blocks have equal defect
orders. This supplies the bridge without invoking the stronger
regular-series restriction statements with their additional
prime hypotheses. Intermediate block induction and character
triple equalities still use their separately established finite
block lemmas; \eqref{u-unipotent_bridge_source_restriction_adversarial_audit-eq-14} alone proves neither.

\begin{lemma}[Factor-cycle $d$-cuspidality, with its hypotheses]\label{result-unipotent_bridge_source_restriction_adversarial_audit-8da1c4063b}
\label{u-unipotent_bridge_source_restriction_adversarial_audit-cycle}
Suppose $\mathbf C$ is connected reductive with ordinary $F$,
$\mathbf L=\C_{\mathbf C}(\mathbf S)$ for an $F$-stable
$\Phi_d$-torus, and $\lambda$ is intrinsically unipotent
$d$-cuspidal. Pass through an equivariant central quotient to
the adjoint factors. On an actual $F$-cycle of length $a$, write
$F_i=F^a$ on one factor and
$d_a=d/\gcd(d,a)$. The projected source Levi is $d_a$-split for
$F_i$, and its unipotent source character is $d_a$-cuspidal.
The Frobenius $F_i$ includes its actual diagram wrap.
\end{lemma}
\begin{proof}
On the rational torus lattice normalize Frobenius by its field
size. The primitive eigenvalues $\zeta$ of $F/q$ on
$\mathbf S$ project to eigenvalues $\zeta^a$ of
$F^a/q^a$ on the representative factor. These all have order
$d_a$, so the image is a $\Phi_{d_a}$-torus. The centralizer
of its image is exactly the projected source Levi.

Conversely let $\mathbf T_i$ be any $\Phi_{d_a}$-torus in a
representative factor. In its $a$-cycle restriction of scalars,
take the $\Phi_d$-part. It projects onto $\mathbf T_i$ up to
isogeny. Indeed, after diagonalizing the normalized factor
Frobenius, every primitive $d_a$ eigenvalue is the $a$th power
of a primitive $d$ eigenvalue: reduction of units modulo $d$
to units modulo $d_a$ is surjective. On each such lifted
eigenmode, the cyclic companion eigenvector has nonzero
projection to the representative factor. Thus these projections
span every primitive $d_a$ eigenspace. Algebraic isogenies of
tori do not change their root centralizers.

If the projected source character had nonzero
Deligne--Lusztig restriction to a proper $d_a$-split Levi in
its source factor, apply the preceding construction to that
Levi's defining torus. Its cyclewise centralizer is a proper
$d$-split sub-Levi of the original source. Under the fixed-point
identification for the cycle, the restriction variety and its
virtual character identify with the factor restriction for
$F_i$; on other cycles they are tensor products with identities.
The resulting nonzero restriction contradicts intrinsic
$d$-cuspidality of $\lambda$. Central-isogeny transport preserves
this restriction calculation, as in Enguehard 2.1.5.
\end{proof}

\paragraph{Application and exclusions of Lemma~\ref{u-unipotent_bridge_source_restriction_adversarial_audit-cycle}.}
The characteristic-two proper source uses
$\mathbf C=\C_{\mathbf G}(s_0t_0)$ and
$\mathbf L=\C_{\mathbf C}(\mathbf S)$, exactly as required.
It does not require $\mathbf L=\C_{\mathbf G}(\mathbf S)$.
Here $d=\operatorname{ord}_\ell(q)$, so
$d_a=\operatorname{ord}_\ell(q^a)$. A unitary or other diagram
factor is handled with the actual normalized $F_i$; its signed
type-$A$ block order must be computed separately. The argument
does not require $\ell\nmid a$ and remains valid when the cycle
length has an $\ell$-part.

The projected torus need not be the full Sylow cyclotomic torus
of its factor, nor does the lemma identify its finite
$\ell$-points with the full block defect base. The latter remains
$Q=\Z(\mathbf L)^F_\ell$, retaining every relevant
$\Phi_{d\ell^j}$ depth. Deleting that depth or replacing $Q$ by
$\mathbf S^F_\ell$ is not justified by the projection argument.
RSST's factor-source/relative assertions are in the adjoint finite
reductive realization. Consequently this step needs only the
unipotent source and every relative label of physical small
$A_3(2)$ factors, not whole-group iAM for their exceptional finite
universal covers.

\paragraph{Final scoped conclusion.}
The canonical unipotent bridge, genuine mixed relative action,
irreducible local regular restriction, and cyclewise source
cuspidality are proved with the hypotheses above. The claim of
maximal extendibility for every $\Irr(N)$ from retained-source
covariance alone is the remaining invalid generic inference.
No conclusion about the full ordinary type-$D$ target follows
from this construction or from this unipotent branch alone.

\endgroup

\subsection{Honest section and the chamber complement}\label{construction-qeven_source_tits_wreath_extension}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi

\paragraph{Exact source class.}
Let $\mathbf G$ be simply connected of type $D_n$ over
$\overline{\mathbb F}_2$, with an ordinary defining Frobenius
$F$.  Let $\mathbf S$ be any $F$-stable torus, not necessarily
a Sylow $d$-torus of $\mathbf G$, and put
$\mathbf L=\C_{\mathbf G}(\mathbf S)$.
Assume its derived root factors are one possible $D_r$
core and factors $A_1$, with the remaining connected torus.
This includes the unipotent ordinary-D source class (with
no $A_1$ factors) and the physical paired-root source class.
It does not assert that arbitrary type-A derived factors
of higher rank have this same product presentation.
For an actual odd-prime base $Q$ one may use the conclusion
when the separately established equalities
$\C_G(Q)=L$ and $\N_G(Q)=\N_G(\mathbf S)$ hold.

\begin{lemma}[Honest section and the chamber complement]\label{result-qeven_source_tits_wreath_extension-690e224167}
Choose a maximal torus $\mathbf T\leq\mathbf L$ containing
$\mathbf S$ and a pinning of $\mathbf G$.
In characteristic two, its Tits representatives give a
homomorphism
\[
 n:W(D_n)\longrightarrow \N_{\mathbf G}(\mathbf T)
\]
splitting the Weyl quotient, fixed by pinned fields and
equivariant for pinned diagram automorphisms.
Choose positive roots $\Phi_L^+$ in $\Phi_L$ and put
\[
 P=\{w\in N_W(\mathbf S):w\Phi_L^+=\Phi_L^+\}.
\]
Then
\begin{equation}
 N_W(\mathbf S)=W_L\rtimes P,
 \qquad \N_{\mathbf G}(\mathbf S)=\mathbf L\rtimes n(P).
                                                        \label{u-qeven_source_tits_wreath_extension-eq-1}
\end{equation}
There is a rationally transported model, by conjugation
inside $\mathbf L$, in which $F$ preserves $\Phi_L^+$,
and in that model
\begin{equation}
 \N_{\mathbf G}(\mathbf S)^F=L\rtimes n(P)^F.
                                                        \label{u-qeven_source_tits_wreath_extension-eq-2}
\end{equation}
\end{lemma}
\begin{proof}
The Chevalley representatives $n_\alpha(1)$ satisfy the
Tits braid relations and
$n_\alpha(1)^2=h_\alpha(-1)=1$ in characteristic two.
They therefore satisfy the Coxeter presentation exactly.
Their Weyl images are the simple reflections, proving the
section assertion.  The entries $1$ and $-1=1$ make the
section field-fixed, and pinning makes it diagram-equivariant.

Every element normalizing $\mathbf S$ normalizes
$\mathbf L$.  An element of the connected Levi restores
its image of $\mathbf T$ to $\mathbf T$.
The Weyl image then lies in $N_W(\mathbf S)$.
Its action sends $\Phi_L^+$ to a chamber of $\Phi_L$;
there is exactly one correction in $W_L$ restoring that
chamber.  The resulting positive-system stabilizer is a
subgroup, intersects $W_L$ trivially, and gives the first
decomposition in \eqref{u-qeven_source_tits_wreath_extension-eq-1}.  The honest section gives the second.

Initially the torus model has the form $F=t n(w)\tau F_q$,
with $t\in\mathbf T$.  Lang's theorem on $\mathbf T$ for
the endomorphism $n(w)\tau F_q$ removes $t$ by a toral
conjugation.  This conjugation centralizes $\mathbf S$.
Thus take $F=n(w)\tau F_q$.
The $F$-action on $\Phi_L$ can be corrected by some
$u\in W_L$ so that $F'=n(u)F$ preserves $\Phi_L^+$.
Lang in connected $\mathbf L$ transports $F$ to $F'$;
the transporting element centralizes $\mathbf S$.
The corrected root action normalizes $P$, and the honest
section is $F'$-stable.  The uniqueness of the two factors
in $\mathbf L\rtimes n(P)$ says that a fixed element has
both factors fixed.  This proves \eqref{u-qeven_source_tits_wreath_extension-eq-2}.
No ambient Sylow-torus assertion was used.
\end{proof}

\begin{lemma}[An actual upper complement and its finite period]\label{result-qeven_source_tits_wreath_extension-a3c1e657eb}
In the chamber-corrected model, let $\Gamma$ be the pinned
ordinary-D diagram group (including $S_3$ in rank four),
and form the abstract free semilinear group
\[
 \mathfrak A=\mathbf G(\overline{\mathbb F}_2)
       \rtimes(\Gamma\times\langle F_2\rangle),
 \qquad \langle F_2\rangle\cong\mathbb Z.
\]
Here inverse powers are inverse automorphisms on
algebraically closed points.  Define
\[
 \mathfrak P=\{n(v)\gamma F_2^j:
       v\gamma\text{ preserves }\mathbf S\text{ and }\Phi_L^+\},
 \qquad R=\C_{\mathfrak P}(F).
\]
Then $\mathfrak P$ is a subgroup, $F\in R$, and
\begin{equation}
 \N_{\C_{\mathfrak A}(F)}(\mathbf S)=L\rtimes R,
 \quad R\cap L=1,
 \quad\widehat N=L\rtimes\overline R,
 \quad\overline R=R/\langle F\rangle.                 \label{u-qeven_source_tits_wreath_extension-eq-3}
\end{equation}
The last group is the actual finite source upper normalizer,
after the same Lang transport to the standard defining
Frobenius.  Every word in this complement killed in the
finite upper group is a power of the defining $F$, with
no additional toral factor.
\end{lemma}
\begin{proof}
The honest extended Weyl section is a homomorphism, so the
root-system stabilizer defining $\mathfrak P$ is a subgroup.
The defining $F=n(w)\tau F_2^f$ is in it by the corrected
chamber condition.  Its intersection with $\mathbf L$ is
trivial: an element in that intersection has trivial
external diagram and field tags, and Weyl image in both
$W_L$ and its positive-system stabilizer.

Let $x$ normalize $\mathbf S$ and commute with $F$.
Its image of the rational pair $(B_L,\mathbf T)$ is another
rational Borel--torus pair of the connected $\mathbf L$.
Rational pair conjugacy supplies $l\in L$ restoring it.
The resulting element has form $t r$, with
$t\in\mathbf T$ and $r\in\mathfrak P$.
Its root action commutes with the root action of $F$.
The honest extended Weyl section implies $rF=Fr$
literally in $\mathfrak A$.  Comparing $trF=Ftr$ now gives
$F(t)=t$.  Thus $t\in\mathbf T^F\leq L$ and $r\in R$.
This proves the first two assertions in \eqref{u-qeven_source_tits_wreath_extension-eq-3}.

Lang transport identifies the centralizer of $F$ with
the centralizer of $F_{\rm std}=\tau_0F_2^f$.
The latter is exactly
\[
 G^{F_{\rm std}}\rtimes
       (\C_\Gamma(\tau_0)\times\langle F_2\rangle).
\]
Quotient by the central element $F_{\rm std}$ is the
actual finite graph--field group: in the split case its
external group is $\Gamma\times C_f$, and in the ordinary
twisted case it is $C_{2f}$, with the graph equal to
$F_2^f$.  Transport back gives the last two assertions
in \eqref{u-qeven_source_tits_wreath_extension-eq-3}.  Since $F$ acts trivially on $L$, is central in
$R$, and $R\cap L=1$, the quotient remains a semidirect
product with trivial intersection.  This also proves
the asserted description of every defining-period kernel
word, rather than assuming a scalar-free period relation.
\end{proof}

\begin{lemma}[The finite source product and its actual companions]\label{result-qeven_source_tits_wreath_extension-207bb48290}
In the transported model the source has a canonical finite
product, up to the fixed ordering of root factors,
\begin{equation}
L=K_0\times\prod_{i=1}^a SL_2(2^{f_i})\times T_0.
                                                        \label{u-qeven_source_tits_wreath_extension-eq-4}
\end{equation}
Here $K_0$ is the finite orthogonal core (its ranks two and
three mean the corresponding $A_1^2$ and $A_3$ groups),
and $T_0$ is an abelian group of odd order.  A $D_2$
root core is absorbed into the full rank-one tuple;
this permits companions to permute its two $A_1$ factors
with any other isomorphic rank-one factors.
An actual normalizer companion can be corrected by an
element of $L$ to preserve $B_L,\mathbf T$, and on \eqref{u-qeven_source_tits_wreath_extension-eq-3}
its action is a pinned graph--field action on $K_0$,
factor-place and field actions on the rank-one factors,
and the actual action on $T_0$.
The defining word $n(w)\tau F_q$ acts as the identity on
the finite source.  It is retained in this companion
description, rather than replaced by independent fields.
\end{lemma}
\begin{proof}
The multiplication map from the simply connected root
factors and the connected central torus to $\mathbf L$
is a central isogeny whose kernel in this source class is
a product of infinitesimal two-primary groups.
Such an isogeny is bijective on algebraically closed points.
Its inverse commutes with $F$, so it is an isomorphism on
finite fixed points.  Frobenius root orbits give exactly
the factors in \eqref{u-qeven_source_tits_wreath_extension-eq-3}.  A torus over a finite field of even
order has odd-order finite points.
In particular there is no rational common Spin Lang coset.
For a $GL_2$ or $GU_2$ realization the same assertion is
the canonical decomposition by the unique square root of
the determinant in its odd-order scalar torus.  That root
commutes with fields and factor permutations.

The $F$-stable pair $B_L,\mathbf T$ can be restored by
$L$: its image is another rational Borel--torus pair and
Lang in the connected pair stabilizer supplies a rational
correction.  A resulting normalizer element has a toral
factor and a root-permutation/field representative.
The honest Tits section makes the latter literally pinned
on the derived simple roots.  Since its root action commutes
with the corrected defining root action, its representative
commutes with $F$ exactly, not only modulo toral scalars.
The remaining toral factor is then rational and belongs to
$L$.  This identifies the actual upper normalizer with
the indicated product companion action, including its
existing Frobenius period word.

For a paired root, the positive half-cycle's rank-one
correction $\operatorname{diag}(-1,1)$ is one in this
characteristic, and its Pin square and central commutator
are one.  The parity restricting $W(D_n)$ remains in
$N_W(\mathbf S)$ throughout: determinant signs disappearing
does not discard the orthogonal Dickson component condition.
\end{proof}

\begin{proposition}[Genuine full source-inertia extensions]\label{result-qeven_source_tits_wreath_extension-607bf2df95}
Every $\lambda\in\Irr(L)$ extends to its inertia group
in the actual graph--field source upper normalizer
$\widehat N=\N_{GE}(\mathbf S)$.
Consequently there is a $\widehat N$-equivariant extension
map for $L\lhd N=\N_G(\mathbf S)$ on all source characters.
For a connected-center regular embedding, this gives a
full $\Lin(\widetilde N/N)\rtimes\widehat N$-equivariant
extension map on $\Irr(\widetilde L)$.
\end{proposition}
\begin{proof}
Write, using \eqref{u-qeven_source_tits_wreath_extension-eq-3},
\begin{equation}
 \lambda=\chi_0\otimes\chi_1\otimes\cdots\otimes\chi_a
                         \otimes\xi.
                                                        \label{u-qeven_source_tits_wreath_extension-eq-5}
\end{equation}
For the characteristic-two orthogonal core the diagonal
group is trivial.  Sp\"ath II Theorem 3.21 (including the
full order-three diagram group in rank four), or Theorem A,
therefore says
that every $\chi_0$ itself extends to its actual pinned
graph--field inertia: there is no diagonal change of origin.
The small $D_2$ core is handled by the two rank-one wreath
construction, and $D_3=A_3$ by the type-A global theorem.
For the ordinary $D_4(2)$ core, the actual graph group is
$S_3$ and all its inertia subgroups have trivial complex
Schur multiplier; cyclic or $S_3$ Clifford extension gives
the same assertion for the ordinary finite core.
This does not assert an algebraic universal-cover theorem
for its exceptional Schur cover.

Each rank-one character extends to its cyclic actual field
inertia.  Choose its genuine representation once on each
field orbit and transport the choices coherently.
Tensor the factor representations and use the usual
factor-place operators.  On a tuple stabilizer this is
the genuine wreath-product extension: cross-factor
automorphisms are implemented by the transported operators,
and their products are the existing operators on the
returned factors.  The core factor is acted on by its
genuine core-inertia extension.  Different finite field
forms can only be permuted when their actual factors and
actions are identified; the root-permutation action above
supplies those identifications.

The invariant toral character $\xi$ extends across its
actual companion stabilizer by assigning one to the
companion factor in $T_0\rtimes\overline R_\xi$.
Multiplying this linear character by the core and rank-one
representations gives a genuine extension of \eqref{u-qeven_source_tits_wreath_extension-eq-4}.
The operators factor through the actual finite automorphism
actions on the core and rank-one factors.  Hence the
defining Frobenius word has operator one on all of them,
and also on the toral character.  It factors through the
actual quotient $R/\langle F\rangle$ in \eqref{u-qeven_source_tits_wreath_extension-eq-3}.
In particular there is no source-central odd scalar hidden
in that defining word.  Every other finite relation is
already a relation in the honest section or in those actual
automorphism groups; no two-primary toral scalar remains.

For the equivariant finite extension map, choose one
$\widehat N$-orbit representative, choose the full inertia
extension just constructed, and restrict it to $N_\lambda$.
This restriction is fixed by $\widehat N_\lambda$, because
it is restricted from a genuine character of that group.
Transport by $\widehat N$ gives a well-defined equivariant
map on the entire orbit and then on $\Irr(L)$.

The ordinary-D regular embedding in characteristic two has
finite $\widetilde G=G\times Z_0$, because its central
two-isogeny kernel is infinitesimal and gives a finite-point
isomorphism.  Thus $\widetilde L=L\times Z_0$ and
$\widetilde N=N\times Z_0$ with the same pinned companion
action.  Define
\begin{equation}
 \widetilde\Lambda(\lambda\otimes\zeta)
                    =\Lambda(\lambda)\otimes\zeta.
                                                        \label{u-qeven_source_tits_wreath_extension-eq-6}
\end{equation}
This is equivariant for every quotient-linear twist, and
for companions by the preceding finite-map equivariance.
\end{proof}

\begin{proposition}[All unipotent sources and central odd twists]\label{result-qeven_source_tits_wreath_extension-8faea19282}
Drop the restriction on the derived root factors of $\mathbf L$.
Let $\mathcal C$ be the set of its characters $\theta=\lambda\xi$
where $\lambda$ is unipotent and $\xi$ is the linear character
corresponding to an odd-order central dual semisimple element.
Every $\theta\in\mathcal C$ extends to $\widehat N_\theta$.
There is a $\widehat N$-equivariant extension map on $\mathcal C$
and, after regular embedding, a full quotient-linear and
companion-equivariant map on the characters above this set.
\end{proposition}
\begin{proof}
The honest-section and actual-upper-complement lemmas did not
use the product restriction: they hold for this Levi as well.
Apply Sp\"ath II Theorem 3.3 with the adjoint ambient algebraic
group and its closed connected reductive subgroup equal to
the image of $\mathbf L$.  In characteristic two its central
two-isogeny from the present ambient group is a finite-point
isomorphism, commuting with the actual companions.  Unipotent
invariance under this isogeny therefore gives an extension
$\widehat\lambda$ to $\widehat N_\lambda$.
This also covers higher-rank type-A derived factors of the source;
it does not replace their finite general linear groups by a
false direct product of special linear groups and tori.

Distinct central semisimple labels give disjoint Lusztig series.
Thus $\theta$-inertia fixes $\xi$ and $\lambda$ separately.
In the actual semidirect product $\widehat N=L\rtimes\overline R$,
the invariant linear character has the genuine extension
\[
 \xi^\circ(lr)=\xi(l),\qquad
 l\in L,\quad r\in\overline R_\xi.
\]
The product $\widehat\lambda\xi^\circ$, restricted to
$\widehat N_\theta$, is the required extension.  Orbitwise
restriction and transport give the finite equivariant map;
formula \eqref{u-qeven_source_tits_wreath_extension-eq-6} gives full regular quotient-linear covariance.
The defining period is already a relation in $\overline R$,
so this formula has no unspecified source-central loop.
\end{proof}

\paragraph{What this proves, and the separate relative-label issue.}
This is a full source extension and regular extension-map
construction for \eqref{u-qeven_source_tits_wreath_extension-eq-4}, independent of Sylow minimality of
$\mathbf S$, and for all central odd twists of unipotent
sources without the restriction on derived root factors.
It is not the assertion that every relative
$\eta\in\Irr(N_\lambda/L)$ automatically extends to its
upper relative inertia.  For the unipotent source and its
central odd-order twists, that latter statement must be
supplied by the actual odd-lift centralizer construction
and RSST Lemma 8.7 and Theorem 8.8, with their hypotheses checked.
Only after that extra input can Clifford induction turn
the source extensions above into full local good origins.
For arbitrary characters of higher-rank type-A derived source
factors, the all-character assertion remains separately scoped;
the preceding unipotent-twist proposition already includes the
characters needed for the proper semisimple-Levi branch.

\endgroup

\subsection{The odd lift and the exact pure inertia}\label{construction-qeven_relative_eta_extensions}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi

\paragraph{Hypotheses.}
Let $\mathbf G$ be simply connected ordinary type $D_n$ over
$\overline{\mathbb F}_2$, with split or order-two twisted defining
Frobenius $F$, and put $G=\mathbf G^F$.
Let $d=\operatorname{ord}_\ell(q)$ for an odd prime $\ell$,
let $\mathbf L=\C_{\mathbf G}(\mathbf S)$ be an $F$-stable
$d$-split Levi, and let $\lambda$ be unipotent $d$-cuspidal.
Let $u\in\Z(\mathbf L^*)^F$ have odd order and let
$\theta=\lambda\xi_u$, where $\xi_u$ is its central linear
character.  Both central $\ell$-twists and an additional central
$\ell'$-twist are allowed.  The actual finite field--graph
group is used, including the defining Frobenius relation and
the full diagram group in ordinary rank four.
Write
\begin{equation}
 N=\N_G(\mathbf S),\quad \widehat N=\N_{GE}(\mathbf S),
 \quad H=\widehat N_\theta,\quad W_\theta=N_\theta/L.
                                                        \label{u-qeven_relative_eta_extensions-eq-1}
\end{equation}
One may instead take an ambient proper Levi $\mathbf X$ and
$N=\N_{X}(\mathbf S)$, with its actual ambient companions,
provided the pure inertia below lies in $X$; this applies when
the $\ell'$-part of $u$ defines that proper Levi.
All source extension maps in this construction are those constructed
in Section~\ref{construction-qeven_source_tits_wreath_extension}.
The all-unipotent-twist proposition there applies without a
restriction to rank-one type-A derived source factors.

\begin{lemma}[The odd lift and the exact pure inertia]\label{result-qeven_relative_eta_extensions-328aea28d2}
Fix the pinned simply-laced self-duality identifying
$\mathbf G^*$ with the adjoint group and let
$\pi:\mathbf G\to\mathbf G^*$ be the corresponding central
two-isogeny.  It gives a finite-point isomorphism in
characteristic two.  The unique lift $u_0$ of $u$ is rational,
has the same odd order, and lies in $\Z(\mathbf L)$.
The group
\[
 \mathbf K=\C_{\mathbf G}(u_0)
\]
is a connected $F$-stable ordinary Levi, contains $\mathbf L$,
and satisfies
\begin{equation}
 \C_{\mathbf K}(\mathbf S)=\mathbf L,
 \qquad N_\theta=\N_{K}(\mathbf L)_\lambda.             \label{u-qeven_relative_eta_extensions-eq-2}
\end{equation}
Moreover $H$ normalizes $\mathbf K$.
\end{lemma}
\begin{proof}
The central two-kernel is infinitesimal and has trivial geometric
points.  Thus $\pi$ is bijective on algebraically closed points,
its inverse commutes with $F$, and its restriction to each finite
group is an isomorphism.  The inverse image of $u$ centralizes
$\mathbf L$ on points, proving the centrality assertion.
Steinberg's semisimple centralizer theorem gives connectedness.
In the orthogonal model the reciprocal nonidentity eigenvalue
packets give type-A roots and the sole identity packet gives
type-D roots.  Characteristic two has no separate minus-one
packet.  These are precisely the roots of an ordinary Levi.
This proves the assertion about $\mathbf K$; its source centralizer
is $\mathbf L$ because $\mathbf L\leq\mathbf K$.

For a pure inner normalizer, the pinned self-dual root actions
have the same fixed-point condition on $u$ and $u_0$.
Distinct central dual labels give disjoint Lusztig series, so
fixing $\theta$ forces fixing $u$ and then fixes $\lambda$
separately.  Conversely fixing $u_0$ fixes $\xi_u$.
This proves \eqref{u-qeven_relative_eta_extensions-eq-2}.  No mixed-field centralizer equality is used:
with $\chi^\sigma(x)=\chi(\sigma^{-1}x)$, dual and primal
field powers are inverse.  A mixed stabilizer equation has the
form $w(u)=u^{2^j}$, up to the matching inverse Weyl convention.
Powering by $2^j$ does not change which roots take value one.
Hence the actual mixed companion preserves the root centralizer
$\mathbf K$, which proves the last assertion.
\end{proof}

\begin{lemma}[The full relative group embeds on its connected base]\label{result-qeven_relative_eta_extensions-3f2ff9cca1}
Put $\mathbf K_{\rm ad}=\mathbf K/\Z(\mathbf K)$ and let
$\mathbf L_{\rm ad}$ be the image of $\mathbf L$.
Let $U$ consist of the actual rational inner-diagonal,
pinned graph--field, and allowed factor-permutation companions
of $\mathbf K_{\rm ad}^F$.
There is a homomorphism of actual finite relative groups
\begin{equation}
 f:H/L\longrightarrow
  \N_U(\mathbf L_{\rm ad})_{\lambda_{\rm ad}}
                    /\mathbf L_{\rm ad}^F               \label{u-qeven_relative_eta_extensions-eq-3}
\end{equation}
which is an isomorphism from $W_\theta$ onto the connected
base relative group
$W_{\mathbf K_{\rm ad}^F}(\mathbf L_{\rm ad},\lambda_{\rm ad})$.
An extra kernel of $f$ outside this base is permitted.
\end{lemma}
\begin{proof}
Unipotent central-isogeny invariance identifies $\lambda$ with
the unipotent $\lambda_{\rm ad}$, naturally under companions;
see Sp\"ath II (2.10), using the standard unipotent invariance
theorem.  This is irreducible restriction/pullback, not an
assertion that an arbitrary finite central quotient is onto.
Deligne--Lusztig restriction commutes with this unipotent
correspondence under central quotients, using their common
derived flag varieties and the trivial toral local system.
Thus intrinsic unipotent $d$-cuspidality is preserved on passing
to the adjoint factors.  Here $\mathbf K\to\mathbf K_{\rm ad}$
can have a positive-dimensional central kernel; it is not
identified with the purely inseparable ambient two-isogeny.
The algebraic normalizer quotients by the two Levis are
isomorphic, since the central kernel lies in $\mathbf L$.
For a connected Levi, Lang gives
\[
 \N_{\mathbf K^F}(\mathbf L)/\mathbf L^F
       =(\N_{\mathbf K}(\mathbf L)/\mathbf L)^F.
\]
Taking fixed points of the algebraic quotient isomorphism
and the unipotent-character stabilizers proves the isomorphism
on the connected base in \eqref{u-qeven_relative_eta_extensions-eq-3}, by \eqref{u-qeven_relative_eta_extensions-eq-2}.

Every $h\in H$ acts on $\mathbf K$ and on its adjoint quotient.
Choose standard pinnings on the Frobenius cycles of its simple
factors.  The induced action is $\operatorname{Int}(k)e$, with
$e$ the pinned diagram--field/factor-permutation companion.
The actual action commutes with $F$, and its outer root action
does so; the pinned representative $e$ therefore commutes with
the standard $F$.  It follows that $F(k)=k$, since the adjoint
algebraic center is trivial.  Thus its inner part belongs to
$\mathbf K_{\rm ad}^F$.  Restriction to these actual actions,
not their action on $W_\theta$ alone, is a group homomorphism.
The source image is normalized and its unipotent character is
fixed.  The image of $L$ lies in $\mathbf L_{\rm ad}^F$,
proving \eqref{u-qeven_relative_eta_extensions-eq-3}.  In particular no central element of the base
$W_\theta$ has been discarded.  Every finite field-period
word is preserved by this homomorphism; it is not replaced
by a free field generator.
\end{proof}

\begin{lemma}[Factor fields and genuine wreath extensions]\label{result-qeven_relative_eta_extensions-13a5cf208d}
On an $F$-cycle of simple adjoint factors of length $a$, the
projected pair is unipotent $d_a$-cuspidal for
\begin{equation}
             d_a=d/\gcd(d,a)=\operatorname{ord}_\ell(q^a).
                                                        \label{u-qeven_relative_eta_extensions-eq-4}
\end{equation}
Every character of the connected base in \eqref{u-qeven_relative_eta_extensions-eq-3} extends to its
inertia in the whole allowed product companion group.
\end{lemma}
\begin{proof}
On a representative factor, raising the normalized Frobenius
action to the $a$th power takes primitive $d$ eigenvalues to
primitive $d_a$ eigenvalues.  Projection of the source torus
is therefore a $\Phi_{d_a}$-torus.  Conversely the
$\Phi_d$-part of restriction of scalars of any
$\Phi_{d_a}$-torus projects onto it: the primitive-root power
map $\zeta_d\mapsto\zeta_d^a$ is onto the primitive
$d_a$ roots.  Proper split source sub-Levis correspond under
this construction.  The product formula for Deligne--Lusztig
restriction gives the same nonzero restrictions on the
representative factor.  Thus intrinsic $d$-cuspidality gives
the asserted $d_a$-cuspidality and \eqref{u-qeven_relative_eta_extensions-eq-4}.

Apply RSST Lemma 8.7 to each simple adjoint factor, of type
A or D, over its actual factor field.  It gives a genuine
upper-inertia extension for every relative irreducible
character, with no degree restriction.  For a repeated factor
type $W\lhd A$, choose a representation extending each chosen
$A$-orbit representative $\rho$ to $A_\rho$.
After conjugating a tensor tuple to these representatives,
its wreath inertia is a product of
$(A_\rho)^{m_\rho}\rtimes\mathfrak S_{m_\rho}$.
The tensor powers with tensor-place permutation operators
are genuine representations of these groups.  Conjugate back
and restrict to the actual companion subgroup containing
the base.  The restriction is still an irreducible extension
because its restriction to the base is the original irreducible
tensor product.  Different field forms are permuted only by
the isomorphisms and cycle automorphisms supplied by the
actual ambient algebraic action.
\end{proof}

\paragraph{Actual periods and rank-four diagrams.}
The named relative extension theorem is used for its full
finite upper group.  Its proof explicitly works in the adapted
torus model and retains a relation
$F_0^{r_0\delta}=w_0^{-1}$, with
$w_0^{d_0/\delta}=1$ and $d_0=\operatorname{lcm}(d,\delta)$.
If $w_0$ acts by scalar $\zeta$, the field operator has scalar
$\zeta_0$ satisfying $\zeta_0^{r_0\delta}=\zeta^{-1}$
with this choice of $w_0$ convention.
This explains why a free cyclic extension is insufficient.
Pullback through \eqref{u-qeven_relative_eta_extensions-eq-3} retains that relation and the source
complement's defining $F=1$ relation.
RSST Lemma 8.7 includes the full ordinary $D_4$ diagram group;
its proof treats order-three diagram subgroups explicitly.
Thus rank four here is not restricted by the separate
$(r,k)=(2,2)$ source root-class argument.  A torus factor has
trivial connected relative group and needs no such input.

\begin{proposition}[Every relative label has a genuine actual extension]\label{result-qeven_relative_eta_extensions-5d26b9d055}
Every $\eta\in\Irr(W_\theta)$ extends to $(H/L)_\eta$.
For the source extension map $\Lambda$ constructed above,
every
\begin{equation}
\psi_{\theta,\eta}=\operatorname{Ind}_{N_\theta}^{N}
                         (\Lambda(\theta)\eta)           \label{u-qeven_relative_eta_extensions-eq-5}
\end{equation}
extends to its actual inertia in $\widehat N$.
\end{proposition}
\begin{proof}
The pair is unipotent $d$-cuspidal in $\mathbf K$: its split
condition follows from \eqref{u-qeven_relative_eta_extensions-eq-2}, and its cuspidality is intrinsic
to $\lambda$.  Choose the full-upper extension given by the
preceding lemma on the image of \eqref{u-qeven_relative_eta_extensions-eq-3}, and inflate it along $f$.
On the connected base $f$ is an isomorphism, so the restriction
is exactly $\eta$.  The additional kernel outside the base acts
trivially on this relative representation.

Let $\widehat\theta$ be the genuine source extension to $H$
of Proposition~\ref{result-qeven_source_tits_wreath_extension-8faea19282},
chosen when defining $\Lambda$.
The finite extension map is $\widehat N$-equivariant, so the
relative label action is ordinary conjugation without an
additional extension-ratio twist.  Clifford theory gives
\[
           \widehat N_\psi=N H_\eta,
           H_\eta\cap N=N_\theta.
\]
Multiply $\widehat\theta|_{H_\eta}$ by the inflated relative
extension and induce to $NH_\eta$.  Mackey restriction to $N$
is exactly \eqref{u-qeven_relative_eta_extensions-eq-5}, an irreducible character.  The induced
representation is therefore an irreducible extension of
$\psi$.  Source-kernel values are supplied by
$\widehat\theta$, not incorrectly removed along with the
additional kernel of the relative map.
\end{proof}

\paragraph{Full regular linear covariance.}
In characteristic two a regular embedding has the canonical
finite product $\widetilde G=G\times Z_0$ and hence
$\widetilde L=L\times Z_0$, $\widetilde N=N\times Z_0$.
For $\widetilde\theta=\theta\otimes\zeta$,
\[
 W_{\widetilde\theta}=W_\theta,\qquad
 \widetilde\Lambda(\widetilde\theta)
                    =\Lambda(\theta)\otimes\zeta.
\]
All characters of $\widetilde N/N$ alter only $\zeta$.
They do not alter the relative group or its label $\eta$.
The displayed map is therefore equivariant for the full
quotient-linear group and the actual source companions.
An orbitwise choice of genuine upper source extension gives
this same finite map; relative extensions need not be selected
canonically to obtain equivariance of the finite map \eqref{u-qeven_relative_eta_extensions-eq-5}.

\begin{lemma}[Whole toral $A(d),B(d)$ in characteristic two]
\label{lem:qeven-whole-toral-AB}
For the ordinary algebraic finite group of type $D_n$ or
${}^2D_n$, $n\ge4$, in characteristic two, fix an odd prime
$\ell$ not dividing $q$ and put $d=\ord_\ell(q)\in\{1,2\}$.
Let $\mathbf S$ be a regular Sylow $d$-torus with centralizer
$\mathbf T$.  The actual whole torus normalizer has $A(d),B(d)$
for all its irreducible characters, including the native
ordinary rank-four diagram action.
\end{lemma}
\begin{proof}
Set $\mathbf L=\mathbf T$ and $\lambda=1$ in the preceding
source and relative constructions.  A rational torus has odd
order in characteristic two.  Thus every torus character is
the central odd dual twist allowed in their hypotheses, which
explicitly include an additional $\ell'$-part.  The honest
Tits section first gives the genuine full source extension.
The actual odd-centralizer pullback and relative extension
then give a genuine inertia extension for every local relative
label, with the original finite field and diagram words.
This uses only these source and relative modules, not a later
ambient block map.

The actual regular finite groups are
$\widetilde G=G\times Z_0$ and
$\widetilde N=N\times Z_0$.
Every regular diagonal orbit on $\Irr(N)$ is a singleton, so
$\Irr(N)$ itself is the stable transversal required in $A(d)$.
The all-label inertia extensions just proved supply its
extension condition.  Maximal extendibility for $N\lhd\widetilde N$ follows by
tensoring with characters of $Z_0$.  The ordinary source map
extends each $\theta$ to $N_\theta$, so
$\widetilde\Lambda(\theta\otimes\zeta)
=\Lambda(\theta)\otimes\zeta$
extends every regular toral source to
$\widetilde N_{\theta\otimes\zeta}=N_\theta\times Z_0$.
This proves maximal extendibility for
$\widetilde T\lhd\widetilde N$ and gives the full
quotient-linear and companion covariance required in $B(d)$.  These are conclusions for the ordinary
algebraic finite realization; they do not replace the separate
exceptional universal Schur-cover construction.
\end{proof}

\paragraph{Precise conclusion.}
This supplies genuine local inertia extensions for every
retained central odd twist and every relative label, together
with the full regular quotient-linear covariance.  It covers
higher-rank type-A sources after proper semisimple-Levi transfer
and the actual ordinary rank-four diagram action.
Block exhaustion, height preservation, global source incidence,
and all block-character-triple induction equations are separate
inputs of the iAM assembly.  None is inferred here from the
existence of these extensions.

\endgroup

\subsection{The regular finite embedding is central}\label{construction-even_characteristic_unipotent_assembly}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Bl\endcsname
\renewcommand{\Bl}{\operatorname{Bl}}
\else
\newcommand{\Bl}{\operatorname{Bl}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname val\endcsname
\renewcommand{\val}{v_\ell}
\else
\newcommand{\val}{v_\ell}
\fi

\paragraph{Hypotheses.}
Let $G=\mathbf G^F$ be of ordinary rational type $D_n$ or
$\,{}^2D_n$, $q$ even, $\ell\ne2$ odd, and assume that $G$ is
the universal covering group of its simple quotient in the ordinary
algebraic realization. Exceptional multiplier cases require their
separate cover treatment. Let $B$ be a unipotent block with canonical
$d$-cuspidal source $(\mathbf L,\lambda)$,
$d=\operatorname{ord}_\ell(q)$. The characteristic subgroup supplied
by the actual classical defect theorem is
\begin{equation}
 Q=\Z(\mathbf L)^F_\ell,\qquad
 \C_{\mathbf G}(Q)=\mathbf L,\qquad
 M=\N_G(Q)=\N_G(\mathbf L).
 \label{u-even_characteristic_unipotent_assembly-eq-1}
\end{equation}
Let $b$ be its actual Brauer correspondent in $M$.
The exact odd-prime defect statement is documented in
Section~\ref{sec:geometry}.

\begin{lemma}[The regular finite embedding is central]\label{result-even_characteristic_unipotent_assembly-9e37c3036c}\label{u-even_characteristic_unipotent_assembly-central}
For a regular embedding $\mathbf G\leq\widetilde{\mathbf G}$,
put $Z=\Z(\widetilde{\mathbf G})^F$. In characteristic two,
\begin{equation}
 \widetilde G=G\times Z,\qquad
 \widetilde L=L\times Z,\qquad
 \widetilde M=M\times Z.
 \label{u-even_characteristic_unipotent_assembly-eq-2}
\end{equation}
There is no finite diagonal action on $G$.
\end{lemma}
\begin{proof}
The center of simply connected type $D$ is two-primary and has
trivial geometric points in characteristic two. The central
isogeny to the adjoint group is a universal homeomorphism, giving
$G\simeq\mathbf G_{\mathrm{ad}}^F$ and a trivial finite
diagonal quotient. Algebraically
$\widetilde{\mathbf G}=\mathbf G\Z(\widetilde{\mathbf G})$.
The intersection has trivial geometric points, so every finite
$F$-fixed element has unique factors in $G$ and $Z$. This proves
the first equality, and its Levi and normalizer restrictions prove
the other two.
\end{proof}

\begin{proposition}[The cohomology and every intermediate block equation]\label{result-even_characteristic_unipotent_assembly-e4f1c31d26}
\label{u-even_characteristic_unipotent_assembly-assembly}
Assume that the character parametrization supplies an
$\N_{GE}(Q,B)$-equivariant bijection
\begin{equation}
 \Omega:\Irr_0(B)\longrightarrow\Irr_0(b).
 \label{u-even_characteristic_unipotent_assembly-eq-3}
\end{equation}
Then the characteristic-two source and relative-label constructions
in Section~\ref{construction-qeven_source_tits_wreath_extension} and
Section~\ref{construction-qeven_relative_eta_extensions}, together with
Sp\"ath II Theorem A, supply the five finite premises checked below.
The prescribed correspondence becomes a strong blockwise
correspondence in Definition~\ref{def:strong-blockwise-correspondence}
in the finite part of the simultaneous rank argument, with local
group $M=\N_G(Q)$. Propositions~\ref{prop:ordinary-fixed-defect-map}
and \ref{prop:ordinary-original-lift} supply the whole fixed-defect
map and the original common-section and trace clauses.
In particular, no global reduction assumption about all type-$A$
simple groups at $3$ is required for this unipotent block.
\end{proposition}
\begin{proof}
Every $\chi\in\Irr(G)$ extends to its inertia group in $GE$:
Sp\"ath II Theorem A provides a diagonal-transversal choice, and
the diagonal action is trivial by \eqref{u-even_characteristic_unipotent_assembly-eq-2}, so the choice is $\chi$
itself. Every character $\psi$ in the local parametrization above
some $\theta=\lambda\xi_t$ extends to its full inertia group in
$\N_{GE}(\mathbf L)=\N_{GE}(Q)$ by the actual odd-centralizer
extension construction. In particular this applies to every
$\psi=\Omega(\chi)$ in \eqref{u-even_characteristic_unipotent_assembly-eq-3}.

Apply \cite[Theorem~2.1]{Ruh20}.
There is no $\ell\geq5$ hypothesis in this theorem. Its proof
explicitly treats the ordinary $D_4$ graph group, using Remark
1.15 for the $S_3$ quotient and the prime $3$; this avoids the
finite-abelian graph-field hypothesis printed in Rossi's
Assumption 4.4(i.a).

We check all five requirements, with $\psi=\Omega(\chi)$.
The stabilizer factorizations (i) and (ii) follow from \eqref{u-even_characteristic_unipotent_assembly-eq-2}, and
the corresponding extensions are the two extensions just stated.
Equivariance in \eqref{u-even_characteristic_unipotent_assembly-eq-3}, together with the Frattini argument for the
source Brauer pair and \eqref{u-even_characteristic_unipotent_assembly-eq-1}, gives
\[
 (\widetilde G E)_\chi
   =G(\widetilde M\N_{GE}(Q))_\psi,
\]
which is (iii). Choose
\begin{equation}
 \widetilde\chi=\chi\otimes1_Z,\qquad
 \widetilde\psi=\psi\otimes1_Z.
 \label{u-even_characteristic_unipotent_assembly-eq-4}
\end{equation}
These cover the same central character, and every companion in
the common stabilizer fixes them; thus the matching linear twist
in (iv) is $1$.

Every intermediate subgroup $G\leq J\leq\widetilde G$ has
the form $J=G\times Z_J$, and
$\N_J(Q)=M\times Z_J$. Tensor products with the trivial central
character give
\[
 \Bl(\widetilde\chi|_J)
     =B\otimes\Bl(1_{Z_J}),\qquad
 \Bl(\widetilde\psi|_{\N_J(Q)})
     =b\otimes\Bl(1_{Z_J}).
\]
Brauer block induction respects this central direct product,
so $b^G=B$ proves exactly requirement (v) for every $J$.
Ruhstorfer's theorem now supplies the full block-isomorphic
character triple relation, including the outer intermediate
groups, after the common central-kernel quotient. Thus, in the
finite part of the simultaneous rank proof, the prescribed
correspondence has the strong blockwise conclusion of
Definition~\ref{def:strong-blockwise-correspondence}.
Equivalently one uses the actual Schur realization,
Lemmas~\ref{schur-lem:diagonal} and \ref{schur-lem:sylow}, and
Proposition~\ref{schur-prop:ending}; the full original fixed-defect
and projective trace completion is
Propositions~\ref{prop:ordinary-fixed-defect-map} and
\ref{prop:ordinary-original-lift}. Only the five source premises
above are used before this finite stage.
\end{proof}

\paragraph{The precise parametrization required by \eqref{u-even_characteristic_unipotent_assembly-eq-3}.}
Write $\Xi$ for the central $\ell$-power linear twists of $L$
and $\theta_t=\lambda\xi_t$. The required domain is the exact
height-zero union, up to $M$-conjugacy,
\begin{equation}
 \Irr_0(B)=\coprod_{\theta_t/M}
       \{\chi\in\mathcal E(G,(\mathbf L,\theta_t)):
                                      h_B(\chi)=0\}.
 \label{u-even_characteristic_unipotent_assembly-eq-5}
\end{equation}
For exhaustion use \cite[Lemma~7.17]{RSF}, with disconnected
quotient equal to one.
The hypotheses of its Theorem 7.16 hold: the derived group is
simply connected, every odd prime is good in ordinary type $D$,
the center component has two-primary order, and there is no
triality defining Frobenius. This includes $\ell=3$ and ordinary
rank four. Its source-retention argument is explicit. If
$\chi\in\mathcal E(G,t)\cap\Irr_0(B)$ and $K=G(t)$ is the
actual centralizer Levi, the Jordan degree formula gives
\[
 |G:D|_\ell=\chi(1)_\ell
       =|G:K|_\ell\chi_t(1)_\ell
       \geq |G:K|_\ell|K:D_K|_\ell,
 \qquad D_K\leq D.
\]
Hence $D_K=D$. The unique maximal normal abelian subgroup
of each defect group is the already proved $Q$, so the
centralizer-Levi source is the original $\mathbf L$ and its
unipotent source is $\lambda$. In particular, $t$ is central
in $\mathbf L^*$, giving precisely \eqref{u-even_characteristic_unipotent_assembly-eq-5}.

Conversely, for such a retained central twist,
$\C_{\C_G(t_0)}(\mathbf S)=\mathbf L$.
Enguehard's Proposition 2.3.6 and its display 2.3.6.3 give
membership of the entire retained series in $B$; the
$\ell'$-only Proposition 2.4.2 is not used for $\theta_t$.
For an arbitrary semisimple $\ell$-element that proposition
can change the source Levi. No claim about all positive-height
characters of $B$ having the fixed original source is made.

For each $t$, let
$W_t=\N_G(\mathbf L)_{\theta_t}/L$ and
$W_\lambda=\N_G(\mathbf L)_\lambda/L$. The connected-center
Jordan/BMM parametrization labels a global character by
$(\theta_t,\eta)$, $\eta\in\Irr(W_t)$. Use the actual
graph-field-invariant extension
$\Lambda(\theta_t)=\widehat\lambda|_{N_{\theta_t}}
 \xi_t^\circ$ and map this character to
\begin{equation}
 \psi_{t,\eta}=
    \operatorname{Ind}_{N_{\theta_t}}^M
                    (\Lambda(\theta_t)\eta).
 \label{u-even_characteristic_unipotent_assembly-eq-6}
\end{equation}
The height identity is
\begin{equation}
 h_B(\chi_{t,\eta})=
    \val([W_\lambda:W_t]\eta(1))=h_b(\psi_{t,\eta}),
 \label{u-even_characteristic_unipotent_assembly-eq-7}
\end{equation}
and \eqref{u-even_characteristic_unipotent_assembly-eq-6} lies in the actual prescribed $b$ for every label
occurring in \eqref{u-even_characteristic_unipotent_assembly-eq-5}. Both assertions are proved below for all $t$.
On the regular embedding, \eqref{u-even_characteristic_unipotent_assembly-eq-2} makes all remaining choices direct:
\[
 \widetilde\Omega(\chi\otimes\nu)=\Omega(\chi)\otimes\nu,
 \quad \widetilde\Lambda(\theta\otimes\nu)
      =\Lambda(\theta)\otimes\nu,
 \quad W_{\widetilde\theta}=W_\theta.
\]
Maximal extendibility, quotient-linear equivariance, Clifford
incidence, and the invariant multiplicity-one lift are then
automatic. In particular the lift is $\eta=\eta_0$.

\begin{lemma}[All twists, exact degrees, and equivariance]\label{result-even_characteristic_unipotent_assembly-07aa878f67}\label{u-even_characteristic_unipotent_assembly-degrees}
The global label map in \eqref{u-even_characteristic_unipotent_assembly-eq-5} can be chosen equivariantly for every
automorphism normalizing the source, and for all
$\eta\in\Irr(W_t)$ it satisfies
\begin{equation}
 \chi_{t,\eta}(1)_\ell
   =|G:N_{\theta_t}|_\ell\,\theta_t(1)_\ell\,\eta(1)_\ell
   =|G:M|_\ell\,\psi_{t,\eta}(1)_\ell.                 \label{u-even_characteristic_unipotent_assembly-eq-8}
\end{equation}
Consequently corresponding global and local characters have equal
heights, including when $t\ne1$.
\end{lemma}
\begin{proof}
Choose the adjoint primal algebraic realization of $G$, identified
with the simply connected finite realization by Lemma \ref{u-even_characteristic_unipotent_assembly-central}.
Its algebraic center is connected. Rossi, \emph{Inductive local-global
conditions and generalised Harish--Chandra theory},
\emph{Forum of Mathematics, Sigma}, DOI
\href{https://doi.org/10.1017/fms.2025.10115}
{10.1017/fms.2025.10115}, Lemmas 3.5 and 3.6, give respectively the
equivariant Jordan/BMM label map and the first equality of \eqref{u-even_characteristic_unipotent_assembly-eq-8}.
The hypotheses printed on both lemmas are Hypothesis 3.1 and
connected center: the derived group is simple and is not of type
$E_6,E_7,E_8$, and $\ell\ne p$. Neither lemma assumes
Hypothesis 2.4 or $\ell\ge5$. Thus they apply to ordinary $D$ at
$\ell=3$, to every semisimple label of the $d$-cuspidal pair
$ (\mathbf L,\theta_t)$.

The local induced character in \eqref{u-even_characteristic_unipotent_assembly-eq-6} has degree
$|M:N_{\theta_t}|\theta_t(1)\eta(1)$, giving the second equality.
If the common defect group has order $\ell^u$, then
\[
 h_B(\chi)=v_\ell(\chi(1))-v_\ell(|G|)+u,
 \quad
 h_b(\psi)=v_\ell(\psi(1))-v_\ell(|M|)+u.
\]
Equation \eqref{u-even_characteristic_unipotent_assembly-eq-8} proves equality. In terms of the central-defect source
and $W_\lambda$, this is precisely \eqref{u-even_characteristic_unipotent_assembly-eq-7}.
The field, graph and root-normalizer actions on \eqref{u-even_characteristic_unipotent_assembly-eq-6} use the
invariant extension $\Lambda$ of
Section~\ref{construction-qeven_source_tits_wreath_extension}.
Its actual upper complement is
$L\rtimes R/\langle F\rangle$, with no source-central scalar
in a defining-period kernel word.  The full relative-label inertia
extensions and ordinary rank-four diagram action are proved in
Proposition~\ref{result-qeven_relative_eta_extensions-5d26b9d055}.
Rossi's Lemma~3.5 uses
the same action on $\eta$ through its relative Weyl group.
Hence the two label maps are equivariant, not merely degree preserving.
For a companion fixing the block and $Q$, canonical block-source
uniqueness sends $\lambda$ into its $M$-orbit. Correct by an
element of $M$ to fix the pair and apply this equivariance.
Different corrections differ by pair inertia, giving the same
induced local character. This extends the map from the pair
stabilizer to the full block-source stabilizer in \eqref{u-even_characteristic_unipotent_assembly-eq-3}.
\end{proof}

\begin{lemma}[The whole local block and its height-zero part]\label{result-even_characteristic_unipotent_assembly-1f15c3d9e2}\label{u-even_characteristic_unipotent_assembly-localblock}
With $c=\Bl_L(\lambda)$, all the characters in \eqref{u-even_characteristic_unipotent_assembly-eq-6}, for all
central source twists and all relative labels, form exactly
$\Irr(b)$. Its height-zero part corresponds exactly to \eqref{u-even_characteristic_unipotent_assembly-eq-5}.
\end{lemma}
\begin{proof}
First $\Irr(c)$ consists exactly of the central $\ell$-power
linear twists $\lambda\xi_t$. The canonical source block has
central defect $Q$, by Cabanes--Enguehard, Proposition 22.16.
Central dual $\ell$-elements give distinct Lusztig series and
their twists have the same block because their reduction is
trivial. They number $|\Z(\mathbf L^*)^F_\ell|=|Q|$.
A central-defect block has exactly $|Q|$ ordinary characters,
so they exhaust $\Irr(c)$. This is also the final source-block
argument in the primary proof of RSF Lemma 7.17.

Now $L=\C_G(Q)$ and $\C_M(Q)=L$. Navarro's
\emph{Characters and Blocks of Finite Groups}, Theorems 9.19
and 9.20, give a unique block of $M=\N_G(L)$ covering $c$.
This is exactly the use of these theorems printed in
Brough--Ruhstorfer, arXiv:2307.14730, immediately before
Proposition 4.6. The group-theoretic input there is
$L=\C_G(\Z(\mathbf L)^F_\ell)$; our odd-prime centralizer
and defect proof supplies it also at $3$. No extra
$\ell\ge5$ hypothesis is used in this local uniqueness step.
The source Brauer pair $(Q,c)$ is contained in the maximal pair
of $B$, so this unique covering block is its prescribed
correspondent $b$ in $M$.

Clifford theory and the extension $\Lambda(\theta_t)$ identify
all of $\Irr(M\mid\Irr(c))$ with the labels in \eqref{u-even_characteristic_unipotent_assembly-eq-6}, up to
$M$-conjugacy of $\theta_t$. Every block covering $c$ is the
unique block $b$, and all characters of $b$ lie over a constituent
in the $M$-orbit of $c$. Thus this is exactly $\Irr(b)$.
The degree identity \eqref{u-even_characteristic_unipotent_assembly-eq-8} identifies its height-zero labels
with precisely the global height-zero labels in \eqref{u-even_characteristic_unipotent_assembly-eq-5}.
\end{proof}

\begin{theorem}[Even-characteristic unipotent branch]\label{result-even_characteristic_unipotent_assembly-b9c37fb974}\label{u-even_characteristic_unipotent_assembly-unip}
Under the ordinary universal-cover scope above, every unipotent
odd-prime block of $D_n(q)$ and $\,{}^2D_n(q)$ with $q$ even
has the prescribed strong blockwise correspondence of
Definition~\ref{def:strong-blockwise-correspondence}, with local
group $M=\N_G(Q)$, using the independently proved source
centralizer, global extension and odd-centralizer local extension
results referenced above. This is the finite completion of the
source construction at that rank. Its whole fixed-defect map and
original projective trace clauses are those of
Propositions~\ref{prop:ordinary-fixed-defect-map} and
\ref{prop:ordinary-original-lift}.
\end{theorem}
\begin{proof}
Equation \eqref{u-even_characteristic_unipotent_assembly-eq-5}, Rossi's canonical label bijections, and
Lemma \ref{u-even_characteristic_unipotent_assembly-localblock}, with the degree identity \eqref{u-even_characteristic_unipotent_assembly-eq-8}, make \eqref{u-even_characteristic_unipotent_assembly-eq-6}
an equivariant bijection of exactly $\Irr_0(B)$ and $\Irr_0(b)$
as required in \eqref{u-even_characteristic_unipotent_assembly-eq-3}. Proposition
\ref{u-even_characteristic_unipotent_assembly-assembly} checks all extension, stabilizer and block induction
equations and proves the claim.
\end{proof}

\paragraph{Boundary of this branch.}
This construction uses the named connected-center degree theorem
for all central twists, rather than extending a $t=1$ calculation
by assertion. It does not invoke the all-simple-subgraph hypothesis
in Ruhstorfer's Theorem 3.14. Nonunipotent blocks still require
their centralizer-Levi construction and a direct check of
Ruhstorfer's Theorem 2.12(i)--(iii), and exceptional multiplier
cases require their separate cover treatment.

\endgroup

\section{Original Frobenius packets and determinant-cover maps}\label{sec:chapter-5}

\subsection{Uniform signed cycle: exact Norm fibre}\label{construction-spin_norm_packet_fibres}

\begingroup

\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi
\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi

This construction computes the finite Spin preimage before using a type-$A$
character result. The packet length is the actual Frobenius orbit
length of the relevant natural weights. It need not equal the
original semisimple eigenvalue degree. The last proposition treats
one semilinear packet, not a permutation wreath of repeated packets.

\paragraph{Algebraic preimage.}
Fix the standard positive-coordinate embedding
$GL_N\hookrightarrow SO_{2N}$, $A\mapsto\operatorname{diag}(A,A^{-T})$.
Its connected Spin preimage is
\begin{equation}
 \mathbf R_N=\{(A,z):z^2=\det A\}.                              \label{u-spin_norm_packet_fibres-eq-1}
\end{equation}
This follows directly from the cocharacter lattice: on the diagonal
torus the covering lattice consists of exponent vectors with even
total sum. Restricting \eqref{u-spin_norm_packet_fibres-eq-1} to a block Levi with $a$ blocks of size
$m$ gives
\begin{equation}
 \mathbf R_{m,a}=
 \{(A_0,\ldots,A_{a-1},z):z^2=\prod_j\det A_j\}.              \label{u-spin_norm_packet_fibres-eq-2}
\end{equation}
Thus this is one shared determinant square root, rather than
independent square roots on the blocks. Its kernel is
$k=(I,\ldots,I,-1)$.

An inverse-transpose on one block has the unique standard lift
\begin{equation}
 (A_j,z)\longmapsto(A_j^{-T},z/\det A_j).                       \label{u-spin_norm_packet_fibres-eq-3}
\end{equation}
Formula \eqref{u-spin_norm_packet_fibres-eq-3} is essential for a signed Frobenius cycle. Inverting all
blocks sends $z$ to $z^{-1}$.

\begin{lemma}[Uniform signed cycle: exact Norm fibre]\label{result-spin_norm_packet_fibres-0779dc4852}
Let $Q=p^h$ be odd, $\epsilon=\pm1$, $x=\epsilon Q$, and let
$F$ cycle the $a$ blocks, applying $F_Q$ and inverse-transpose on
every block when $\epsilon=-1$. On the square-root coordinate
$F(z)=z^x$. Put $\epsilon_a=\epsilon^a$, $M=Q^a-\epsilon_a$,
$M_0=Q-\epsilon$, and
\[
             S_a(x)=1+x+\cdots+x^{a-1}.
\]
Then
\begin{equation}
 \mathbf R_{m,a}^F\cong
 \{(A,z_0):A\in GL_m^{\epsilon_a}(Q^a),\ z_0\in C_{M_0},
                 z_0^2=(\det A)^{S_a(x)}\}.                   \label{u-spin_norm_packet_fibres-eq-4}
\end{equation}
Here exponent $S_a(x)$ is the signed determinant norm. If $a$ is
odd, \eqref{u-spin_norm_packet_fibres-eq-4} is isomorphic to
\begin{equation}
 R_{\rm big}=\{(A,u):u\in C_M,\ u^2=\det A\}                  \label{u-spin_norm_packet_fibres-eq-5}
\end{equation}
by $(A,u)\mapsto(A,u^{S_a(x)})$. If $a$ is even, \eqref{u-spin_norm_packet_fibres-eq-4} is
isomorphic to
\begin{equation}
 H\times\langle k\rangle,\qquad
 H=\{A\in GL_m^{\epsilon_a}(Q^a):\det A\text{ is a square}
                                      \text{ in }C_M\},       \label{u-spin_norm_packet_fibres-eq-6}
\end{equation}
via $(A,z_0)\mapsto(A,z_0(\det A)^{-S_a(x)/2})$.
All maps commute with simultaneous scalar field and
inverse-transpose operations, including their true finite periods.
\end{lemma}
\begin{proof}
Fixed points of the block cycle are determined by $A=A_0$, and
the determinants of successive blocks are $d^{x^j}$ with
$d=\det A$. Their product is $d^{S_a(x)}$, which gives \eqref{u-spin_norm_packet_fibres-eq-4}.
Since $M/M_0=\pm S_a(x)$, signed norm is surjective and preserves
square parity. Thus the projection of \eqref{u-spin_norm_packet_fibres-eq-4} is exactly $H$, with
two square roots per element.

The map from \eqref{u-spin_norm_packet_fibres-eq-5} satisfies \eqref{u-spin_norm_packet_fibres-eq-4}. Its possible kernel is $u=-1$,
whose image is $(-1)^{S_a(x)}=(-1)^a$. If $a$ is odd the kernel
is trivial, and equal group orders give an isomorphism. If $a$ is
even, $S_a(x)$ is even. For $d$ square,
$d^{S_a(x)/2}\in C_{M_0}$: writing $d=g^{2j}$ gives
$d^{S_a(x)/2}=g^{jS_a(x)}$. This is a multiplicative section of
the square-root norm. The ratio in \eqref{u-spin_norm_packet_fibres-eq-6} is $\pm1$, proving the
product decomposition. Every displayed map is an integer power
on scalar coordinates and hence commutes with field and inversion.
\end{proof}

\begin{lemma}[One negative wrap, including even orbit length]\label{result-spin_norm_packet_fibres-db2ef4c856}
Instead let $F$ have positive transitions and just one negative
wrap. On \eqref{u-spin_norm_packet_fibres-eq-2}, in a fixed orientation, it has
\[
 A_0\leftarrow A_{a-1}^{-TQ},\quad
 A_j\leftarrow A_{j-1}^{Q}\ (j>0),\quad
 z\leftarrow z^Q(\det A_{a-1})^{-Q}.
\]
Then its finite points are precisely pairs $A\in GU_m(Q^a)$ and
\begin{equation}
 z^2=d^{S_a(Q)},\qquad z^{Q-1}=d^{-1},\qquad d=\det A.        \label{u-spin_norm_packet_fibres-eq-7}
\end{equation}
Their matrix projection is again the determinant-square subgroup
$H$ of $GU_m(Q^a)$. For odd $a$ they are isomorphic to \eqref{u-spin_norm_packet_fibres-eq-5}, now
with $u\in\mu_{Q^a+1}$, by $z=u^{S_a(Q)}$. For even $a$ they
are $H\times C_2$ by $z=d^{S_a(Q)/2}$ times the sign.
The scalar field period satisfies
\begin{equation}
 F_p^{ah}(A,z)=(A^{-T},z^{-1}),\qquad F_p^{2ah}=1.             \label{u-spin_norm_packet_fibres-eq-8}
\end{equation}
\end{lemma}
\begin{proof}
The fixed equations give $d^{Q^a}=d^{-1}$ and \eqref{u-spin_norm_packet_fibres-eq-7}.
Write $d=u^2$ where $u$ belongs to the cyclic group of order
$2(Q^a+1)$. The first equation permits $z=\pm u^{S_a(Q)}$;
the second becomes $u^{Q^a+1}=1$. Therefore $d$ must be square
in $\mu_{Q^a+1}$, and this condition is sufficient.
The kernel and even-section calculations are the same as before.
Finally, \eqref{u-spin_norm_packet_fibres-eq-7} gives $z^Q=zd^{-1}$ and iterating yields
$z^{Q^a}=zd^{-S_a(Q)}=z^{-1}$, proving \eqref{u-spin_norm_packet_fibres-eq-8}.
\end{proof}

These two lemmas cover a signed cycle after changing packet
polarizations. Such a change must also be applied to the graph
and field companions. The lemmas assert covariance for the
explicit operators they give; they do not identify an arbitrary
Lang-transformed field companion with raw $F_p$.

\paragraph{Actual moving multiplicity at an odd prime.}
Let $x=\epsilon Q$, $e=\operatorname{ord}_\ell(x)$, and let an
original eigenpacket have length $a$. Its type-$A$ moving cycle
length is $e_i=e/\gcd(e,a)$. Put
$\alpha=v_\ell(x^e-1)$ and $A=\alpha+v_\ell(a)$.

\begin{lemma}[Minimal eigenvalue field, not the original packet field]\label{result-spin_norm_packet_fibres-cf8e992de2}
The scalar subgroup of order $\ell^A$ has minimal signed field
degree
\begin{equation}
 b=\operatorname{ord}_{\ell^A}(x)
                       =e\ell^{v_\ell(a)},                    \label{u-spin_norm_packet_fibres-eq-9}
\end{equation}
and its natural eigenspace multiplicity in a moving block is
\begin{equation}
 c=\frac{a e_i}{b}
   =\frac{a}{\gcd(e,a)\ell^{v_\ell(a)}}.                      \label{u-spin_norm_packet_fibres-eq-10}
\end{equation}
In particular $\ell\nmid c$. At $\ell=3$, $b$ is odd exactly
when $e=1$, and is even exactly when $e=2$.
\end{lemma}
\begin{proof}
For odd $\ell$, LTE gives
$v_\ell(x^{e\ell^j}-1)=\alpha+j$. The order at depth $A$
is therefore \eqref{u-spin_norm_packet_fibres-eq-9}; any exponent prime to $e$ is excluded already
modulo $\ell$. Since $\ell\nmid e$, \eqref{u-spin_norm_packet_fibres-eq-10} is integral and prime
to $\ell$. The last assertion uses $e\mid\ell-1=2$.
\end{proof}

\paragraph{One odd semilinear packet.}
Here is a complete finite inertia statement beyond the toral
$c=1$ case. It supplies arbitrary $GL_c$ multiplicity for one
packet; it does not assert its permutation-wreath extension.

\begin{proposition}[Odd inner field cycle]\label{result-spin_norm_packet_fibres-6867c11ef2}
Let $b$ be odd and use the uniform signed cycle of $b$ blocks of
size $c$. Let $Y=GL_c^{\epsilon}(Q^b)$ and let $R$ be its actual
Spin preimage, identified with $R_{\rm big}$ by the first lemma.
The rational packet normalizer has an order-$b$, determinant-one
cycle lift $\sigma$, acting on $Y,R$ as the signed $Q$-field
operation. Thus its Spin preimage is
\begin{equation}
                            N=R\rtimes\langle\sigma\rangle.
                                                                  \label{u-spin_norm_packet_fibres-eq-11}
\end{equation}
Let $\Gamma_0$ be the actual pinned graph--field group on $R$,
with $\langle\sigma\rangle\le\Gamma_0$, and put
$\mathcal A=R\rtimes\Gamma_0$. Every character of $N$ extends
genuinely to its inertia group in $\mathcal A$. Moreover, for the
effective diagonal group of order two, stabilizers split between
diagonal and $\mathcal A$ actions.

In split form $\Gamma_0=C_{bh}\times C_2$ and
$\sigma=F_p^h$; in unitary form $\Gamma_0=C_{2bh}$ and
$\sigma=\gamma F_p^h=F_p^{(b+1)h}$. The true relation is retained
by these inclusions, rather than imposing an independent raw
field period on $N$. More precisely, after the actual Lang
transport with defining word $\sigma^{-1}F_Q$, the adapted
field companion satisfies $F_p^h=\sigma$ on the packet.
Thus its upper group is the displayed $R\rtimes\Gamma_0$,
rather than $N$ with an independent order-$h$ field generator.
\end{proposition}
\begin{proof}
An $\mathbb F_Q$-linear signed cycle of length $b$ has determinant
$(-1)^{c(b-1)}=1$ and has order $b$. Its determinant-square lift
with scalar coordinate one has the same order. In the signed
unitary model the standard determinant-one cycle has the same
conclusion; its induced operation on the fixed $GL_c$ factor is
signed $Q$-field. The odd Norm isomorphism identifies its conjugation
with the displayed power of $F_p$. This proves \eqref{u-spin_norm_packet_fibres-eq-11}.

The determinant-cover note proves that every $\chi\in\Irr(R)$
extends to $R\rtimes(\Gamma_0)_\chi$ and has the good stabilizer
splitting. Put $C=\langle\sigma\rangle$, $C_\chi=C\cap
(\Gamma_0)_\chi$. A character of $N$ above $\chi$ is
\begin{equation}
 \psi=\operatorname{Ind}_{R C_\chi}^{N}
                                  (\widehat\chi|_{R C_\chi}\tau),
 \qquad \tau\in\Lin(C_\chi).                                  \label{u-spin_norm_packet_fibres-eq-12}
\end{equation}
The group $(\Gamma_0)_\chi$ is abelian, so $\tau$ extends to it.
Inducing the resulting genuine representation to
$R C(\Gamma_0)_\chi=\mathcal A_\psi$ extends \eqref{u-spin_norm_packet_fibres-eq-12}. Every
period in $\Gamma_0$, including the actual relation between inner
$\sigma$ and ambient field, is already a representation relation.

For splitting, suppose a diagonal representative $\delta$ and
$u\in\Gamma_0$ stabilize $\psi$. For some $j\in C$,
$\chi^{\delta u}=\chi^j$. The good splitting for $\chi$ applied
to $\delta u j^{-1}$ implies $\chi^\delta=\chi$ and
$\chi^{u j^{-1}}=\chi$. The two extensions of $\chi$ to
$R C_\chi$ compared by $\delta$ differ by a linear character
of the odd group $C_\chi$. Squaring this linear character is
trivial, because $\delta^2$ acts by an inner element of $R$.
Consequently it is trivial, so $\psi^\delta=\psi$, and then
$\psi^u=\psi$.

For clarity, the diagonal lift must retain its central correction.
In split form, if $\det\delta=t$ is nonsquare, the standard
field correction is
\[
 r_\sigma=(\delta\sigma(\delta^{-1}),t^{(1-Q)/2})\in R,
               (r_\sigma\sigma)^b=k.
\]
The actual conjugate of the order-$b$ lift is
$k r_\sigma\sigma$, whose $b$th power is one because $b$ is
odd. The analogous signed formula replaces $Q$ by $-Q$.
This also verifies directly that $\delta^2$ is inner in \eqref{u-spin_norm_packet_fibres-eq-11}.
It prevents a false deletion of the central period word.
The diagonal calculation is a calculation of the actual
normalizer automorphism on $N$, not a claim that $\delta$
normalizes the chosen finite group $R\rtimes\Gamma_0$ as a
subgroup of a regular embedding. Indeed the full-field correction
has central period $k$ before its scalar normalization. No
honest conjugation of that finite upper group by $\delta$ is
needed in the odd extension-ratio argument.
\end{proof}

\paragraph{Exact boundary.}
The proposition handles a semilinear packet with arbitrary repeated
$GL_c$ eigenspace, including the minimal degree $b$ divisible by
three. A permutation group interchanging several equal packets
adds an even-order relative quotient; the oddness argument for the
linear extension ratio then does not apply. Likewise an even
minimal $b$ has a possible quadratic ratio on $C_\chi$. Neither
case is claimed resolved here. A product or Spin central product
must retain its full shared determinant and central Lang fibre;
independent auxiliary square roots cannot simply replace \eqref{u-spin_norm_packet_fibres-eq-2}.

\endgroup

\subsection{Extension from the physical Whittaker line}\label{construction-physical_whittaker_extension}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi

\paragraph{Hypotheses.}
The lemma below concerns actual finite groups and actual induction.
It retains the central relations of the normalizer; it does not replace
that normalizer by its group of automorphisms. Its application to the
paired type-$A_1$ sources requires an explicit linear character extension
on the physical Whittaker stabilizer. That calculation is separate.

\begin{lemma}\label{result-physical_whittaker_extension-9a3a854cd9}\label{u-physical_whittaker_extension-physical}
Let $L\lhd N$ be finite groups, let $U\le L$, and let
$\psi\in\Lin(U)$. Let $\lambda\in\Irr(L)$ be $N$-invariant
and suppose
\[
 \langle\lambda|_U,\psi\rangle=1.
\]
Put $H=N_N(U,\psi)$ and $J=H\cap L$ and assume $N=LH$.
The unique $\psi$-eigenspace in a representation of $\lambda$
affords a linear character $\theta\in\Lin(J)$ extending $\psi$.
Then $\lambda$ extends to $N$ if and only if $\theta$ extends to $H$.
Given any $\widehat\theta\in\Lin(H)$ extending $\theta$, the
$\lambda$-isotypic component of $\operatorname{Ind}_H^N\widehat\theta$
is an actual extension of $\lambda$ to $N$.
\end{lemma}
\begin{proof}
The one-dimensional $\psi$-eigenspace is preserved by $J$, so its
character is $\theta$. If a representation of $\lambda$ extends to
$N$, its same eigenspace is preserved by $H$, furnishing the required
linear extension of $\theta$.

Conversely, since $N=LH$, Mackey's restriction formula gives
\[
 (\operatorname{Ind}_H^N\widehat\theta)|_L
     =\operatorname{Ind}_J^L\theta.
\]
The $\theta$-multiplicity in $\lambda|_J$ is one: any such vector is
in its unique $\psi$-eigenspace, and that eigenspace affords $\theta$.
Frobenius reciprocity therefore gives $\lambda$ multiplicity one in
the displayed restriction. Since $L\lhd N$ and $\lambda$ is
$N$-invariant, its isotypic component is $N$-invariant. Its restriction
to $L$ is exactly $\lambda$, so it is irreducible and extends $\lambda$.
\end{proof}

\paragraph{Actual central relations.}
In a connected-centre rank-one moving factor, a regular character
has the required multiplicity-one Whittaker space. The rational
Levi is transitive on regular Whittaker characters, allowing the
Frattini equality $N=LH$ once each normalizer operation has been
corrected into the chosen positive-root pinning. The character
$\theta$ includes the source's central scalar character.
For example, a physical halfway operator $w$ can send $U(t)$
to $U(-t)$, while its Whittaker correction $t_h w$ satisfies
$(t_h w)^2=-I$. The required value of
$\widehat\theta(t_h w)^2$ is then $\theta(-I)$.
Likewise every field commutator and every defining field loop in
$H$ must be evaluated by $\theta$ before asserting an extension.
The lemma proves equivalence with this concrete linear extension
calculation, without asserting that those equations have already
been solved for all paired sources.

\endgroup

\subsection{Split finite modules}\label{construction-pinned_raw_type_a_finite_module_transport}

\begingroup

\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname SO\endcsname
\renewcommand{\SO}{\operatorname{SO}}
\else
\newcommand{\SO}{\operatorname{SO}}
\fi
\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname Int\endcsname
\renewcommand{\Int}{\operatorname{Int}}
\else
\newcommand{\Int}{\operatorname{Int}}
\fi

\paragraph{Exact interface.}
Let $p$ be odd and let $Q=p^k$. On algebraic $\GL_c$ put
$\gamma_0(A)=A^{-T}$. The primary CS
\href{https://arxiv.org/html/1305.6407v1}{arXiv:1305.6407},
\S3.2 and Theorem~4.6, uses the pinned graph
$\gamma=\Int(w)\gamma_0$, where
\begin{equation}
 w_{i,c+1-i}=(-1)^{i+1},\quad
 w\in\SO_c(\mathbb F_p)\cap\SL_c,\quad
 \gamma_0(w)=w,\quad w^2=z=(-1)^{c+1}I.                  \label{u-pinned_raw_type_a_finite_module_transport-eq-1}
\end{equation}
In primary \S3.2, $D\le\operatorname{Aut}(\GL_c^F)$ is the actual
finite field--graph group. For every $c\ge2$, Theorem~4.6 extends
the whole GGGR to $\SL_c^F\rtimes D$. Thus in split form its
operators satisfy $U^k=T^2=1$, $UT=TU$; in unitary form they
satisfy $T=U^k$ and $U^{2k}=1$. This statement has no simplicity,
universal-cover, or degree hypothesis. For $c=1$ the derived group
is trivial and the operators can be taken to be one. The physical
Norm frame instead uses $\gamma_0$, including the fixed group for
$\gamma_0F_Q$. This construction proves that conversion, keeping all finite
periods. The underlying representation may be reducible; central
isotypic selection is performed on the whole module.

\begin{lemma}[Split finite modules]\label{result-pinned_raw_type_a_finite_module_transport-15b7eb6a27}
Let $(\rho,U,T)$ be a genuine pinned module on
$\SL_c(Q)\rtimes\langle F_p,\gamma\rangle$, inflated if necessary
from the actual finite automorphism group, so
$U^k=T^2=1$ and $UT=TU$. There is a genuine raw module on the same
base representation, with operators $P,R$ satisfying
\[
 P^k=1,\quad R^2=1,\quad [P,R]=1,
\]
and implementing respectively $F_p$ and $\gamma_0$.
\end{lemma}
\begin{proof}
Put $P=U$ and $R_1=\rho(w)^{-1}T$. Since
$\gamma(w)=w$, one obtains $R_1^2=\rho(z)^{-1}$.
The field fixes $w,z$ and commutes with $T$, hence with $R_1$.
On every $z$-eigenspace of value $\zeta=\pm1$, choose a fixed
$\beta_\zeta$ with $\beta_\zeta^2=\zeta$, and define
$R=\beta_\zeta R_1$ on that space. These spaces are invariant under
all operators; therefore $R^2=1$ and $[P,R]=1$. For odd $c$,
$z=1$ and one may take $\beta_1=1$. For $c=2$, the primary pinned
graph can act trivially on the derived group; the same formula still
gives the actual raw inner-graph operator and its required square.
For $c=1$ use the identity on the trivial derived group.
\end{proof}

\begin{lemma}[Actual unitary form and crossed field coefficients]\label{result-pinned_raw_type_a_finite_module_transport-3fdbaff74d}
Put $F_0=\gamma_0F_Q$ and $F_1=\Int(w)F_0$.
For every $c\ge2$ there is $l\in\SO_c(\overline{\mathbb F}_p)$
with $F_Q(l)=lw$, and $\phi=\Int(l)$ is an isomorphism
\[
 \SL_c^{F_1}\longrightarrow\SL_c^{F_0},\qquad
 \GL_c^{F_1}\longrightarrow\GL_c^{F_0}.
\]
With $w'=\phi(w)$ and $c_j=lF_p^j(l)^{-1}$ one has
\begin{equation}
 \begin{gathered}
 c_j\in\SO_c\cap\SL_c^{F_0},\qquad
 c_{i+j}=c_iF_p^i(c_j),\\
 c_k=(w')^{-1},\qquad c_{2k}=z^{-1},\qquad
 \phi F_p\phi^{-1}=\Int(c_1)F_p.                         \label{u-pinned_raw_type_a_finite_module_transport-eq-2}
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
The matrix identities \eqref{u-pinned_raw_type_a_finite_module_transport-eq-1} are literal. For odd $p$ the algebraic
$\SO_c$ is connected for every $c\ge2$, including the torus $\SO_2$.
Lang's theorem for $F_Q$ on that group gives $l$ with
$l^{-1}F_Q(l)=w$. Since $\gamma_0(l)=l$,
$F_0(l)=lw$. For $x\in\SL_c^{F_1}$ one has
$F_0(x)=w^{-1}xw$, whence
$F_0(lxl^{-1})=lxl^{-1}$. The reverse calculation proves the
isomorphism; the same calculation applies on $\GL_c$.
No assumption that $l$ commutes with $w$ is made.

Frobenius fixes $w$, so
\[
 F_Q(c_j)=lw(F_p^j(l)w)^{-1}=c_j.
\]
Also $\gamma_0(c_j)=c_j$, as both factors lie in $\SO_c$.
Thus $F_0(c_j)=c_j$, $\det c_j=1$, and \eqref{u-pinned_raw_type_a_finite_module_transport-eq-2}'s first statement
follows. The crossed multiplication telescopes. The equations
$F_p^k(l)=lw$ and $F_p^{2k}(l)=lz$ give the two central powers.
The last formula is direct conjugation of $F_p$.
For $c=1$, $w=l=1$ and all the same equations hold trivially.
In a determinant-root preimage, $l$ has the literal lift $(l,1)$;
its determinant one creates no extra common-root correction.
\end{proof}

\begin{proposition}[Genuine raw unitary finite period]\label{result-pinned_raw_type_a_finite_module_transport-b71547acce}
Transport a primary genuine module on the $F_1$-fixed derived group
through $\phi$, and write $\rho$ for its transported base action and
$U$ for its transported primary field operator. Thus $U$ implements
$\Int(c_1)F_p$ and $U^{2k}=1$; it is permissible that its actual
order divides $2k$. There are operators $P,R$ on this same module
implementing raw $F_p,\gamma_0$ and satisfying
\begin{equation}
                       P^{2k}=1,\qquad R=P^k.          \label{u-pinned_raw_type_a_finite_module_transport-eq-3}
\end{equation}
In particular $R^2=1$, $[P,R]=1$, and the actual unitary defining
word $R P^k$ is the identity matrix.
\end{proposition}
\begin{proof}
Put $V=\rho(c_1)^{-1}U$. It implements raw $F_p$.
Induction using \eqref{u-pinned_raw_type_a_finite_module_transport-eq-2} gives
\begin{equation}
              V^j=\rho(c_j)^{-1}U^j,
                 \qquad V^{2k}=\rho(z).                 \label{u-pinned_raw_type_a_finite_module_transport-eq-4}
\end{equation}
This is the central power which is lost if one silently identifies
the two unitary forms. On each $z$-eigenspace of value $\zeta$, choose
$a_\zeta^{2k}=\zeta^{-1}$ and set $P=a_\zeta V$.
Fields fix $z$, so these spaces are invariant under $V$.
It follows that $P^{2k}=1$. On the $F_0$-fixed base group,
$F_p^k=\gamma_0$; hence $R=P^k$ implements raw graph and satisfies
all equations \eqref{u-pinned_raw_type_a_finite_module_transport-eq-3}. There is no second independent graph generator
in this actual unitary automorphism group. This proves a genuine
module on its finite cyclic field--graph group.

The argument also covers $c=2$, where the primary pinned graph
may be the identity on the derived group and $U^k=1$ already.
One still has $U^{2k}=1$ and the corrected raw field has the
required period \eqref{u-pinned_raw_type_a_finite_module_transport-eq-3}. For $c=1$ the derived module is trivial and
use $P=R=1$; determinant torus actions are supplied later by actual
induction and the source phase, not by an invented rank-one graph.
\end{proof}

\paragraph{Source families, central values and strict grading.}
For a given physical raw $\GL_c$ character, first pull it back through
$\phi$ and apply the primary multiplicity-one GGGR input to that
character. Form transport identifies its full matrix character and
its derived restriction. It preserves the unipotent class and the
pairing with the corresponding GGGR module. The companion rephasing
changes none of the base constituents or multiplicities.

The phase choices are functions of $(c,k,\zeta)$, fixed once on
the whole $z$-isotypic module, and are identical on identical factors.
Tensor-place permutations therefore commute with them. Every
regular quotient-linear twist used in the source lift kills the
derived group, hence has unchanged value on $z$. The induced
coset-grading operators consequently commute with these central
isotypic phases and preserve the same full-linear map. Diagonal
conjugacy fixes $z$; its actual companion correction is the existing
dagger crossed homomorphism. Thus the phase selections are unchanged
under diagonal transport, and the dagger proof needs only its own
single physical defining-word normalization. This does not assert
that an uncorrected diagonal automorphism commutes with raw graph
on each base vector.

\paragraph{The actual Norm cycles and one finite kernel word.}
On a moving packet put $k=bh$ and
$\tau=R^{(1-\epsilon)/2}P^h$. In the split row,
$\tau^b=P^{bh}=1$. In the even unitary row the fixed factor is
split, and $R^bP^{bh}=1$. In the odd unitary row the fixed factor
is unitary, and $R=P^{bh}$ gives
\begin{equation}
                          \tau^b=R P^{bh}=1.            \label{u-pinned_raw_type_a_finite_module_transport-eq-5}
\end{equation}
On a unitary residual factor use $k=h$, giving the same literal
defining-word identity. The unphased physical moving cycle is
therefore $\tau^{-1}$ with its true order $b$.

Select the central $H\cap S$-isotypic summand, extend its value to
$H$, and multiply by the literal linear phase extension for
$H\lhd V$. Then $v_i^b$ has its prescribed central source value,
including when it belongs to $S$. In the single word
$k_0=v\widehat F_1$, the unphased moving operators cancel and
the residual defining Frobenius is identity. Its value on the whole
selected module is the one scalar $\Lambda_H(\kappa)(v)$.
The negative-wrap Pin polarization transports exactly these operators
and its common-root and permutation signs.

Choose the order $L$ of the free field tag explicitly divisible by
every actual factor field period and by $2h\operatorname{ord}(v)$.
Then the projection of
$\langle v\widehat F_1\rangle$ to the external group has order
divisible by $\operatorname{ord}(v)$, and is injective. An inverse
scalar character on this cyclic image extends to the finite abelian
external inertia and normalizes the one word to one. Merely
$\operatorname{ord}(v)\mid L$ would not justify this injection
when $\widehat F_1$ contains $F_p^h$; the $h$ factor is explicit here.
This larger finite inflation leaves the base representation and the
actual defining-word quotient unchanged. The genuine source induction,
relative-colour modules and full-linear extraction can now use \eqref{u-pinned_raw_type_a_finite_module_transport-eq-1}--\eqref{u-pinned_raw_type_a_finite_module_transport-eq-5}
on their physical frame; none relies on conflating the pinned and raw
unitary models.

\endgroup

\subsection{Exact rational dagger correction}\label{construction-common_norm_root_diagonal_transport}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi

This construction keeps several type-$A$ packets in one determinant
square-root fibre. It concerns only that type-$A$ fibre. A
residual Spin group has additional central directions and is
outside the assertion. A character-triple correspondence is not
inferred from the existence of the extensions proved here.

\paragraph{The algebraic fibre.}
Let $\mathbf Y=\prod_i GL_{n_i}$, with an actual Frobenius $F$
permuting equal factors and possibly using inverse transpose on
individual transitions. Put
\[
 \mathbf R=\{((A_i),u):u^2=\prod_i\det A_i\},\qquad
 k=((I_i),-1).
\]
The lift of inverse transpose on just the $i$th factor is
\begin{equation}
     ((A_j),u)\longmapsto
        ((A_j)_{j\ne i},A_i^{-T},u/\det A_i).                 \label{u-common_norm_root_diagonal_transport-eq-1}
\end{equation}
This is why several independent graph operations cannot be
modelled by merely inverting the common scalar. The finite
fixed group is the shared signed-Norm fibre computed packetwise
in Section~\ref{construction-spin_norm_packet_fibres}. Write $R=\mathbf R^F$.

\begin{lemma}[Exact rational dagger correction]\label{result-common_norm_root_diagonal_transport-dc2fda2210}
Let $\delta\in\mathbf Y^F$ and choose any algebraic lift
$\widetilde\delta\in\mathbf R$ of $\delta$. Then
$F(\widetilde\delta)=k^d\widetilde\delta$ for $d\in\{0,1\}$.
For every pinned field, graph, or factor-permutation operator
$e$ commuting with $F$, define
\begin{equation}
             r_e=\widetilde\delta\,e(\widetilde\delta)^{-1}.
                                                                  \label{u-common_norm_root_diagonal_transport-eq-2}
\end{equation}
These elements belong to $R$, and satisfy the exact equation
\begin{equation}
               r_e\,e(r_h)=r_{eh}.                         \label{u-common_norm_root_diagonal_transport-eq-3}
\end{equation}
Thus $e\mapsto r_e e$ is an actual homomorphism on the free
operator group. At the defining Frobenius word it has the
central value
\begin{equation}
                              r_F=k^d.                      \label{u-common_norm_root_diagonal_transport-eq-4}
\end{equation}
If $\delta$ and $e$ normalize an actual finite subgroup $Q$,
then $r_e\in N_R(Q)$ as well.
\end{lemma}
\begin{proof}
Both $F(\widetilde\delta)$ and $\widetilde\delta$ lie over the
same rational matrix tuple, so their quotient belongs to the
covering kernel $\langle k\rangle$. Every displayed operator
fixes $k$. Since it commutes with $F$,
\[
 F(r_e)=k^d\widetilde\delta\,
              e(k^d\widetilde\delta)^{-1}=r_e.
\]
Multiplication telescopes to give \eqref{u-common_norm_root_diagonal_transport-eq-3}. Equation \eqref{u-common_norm_root_diagonal_transport-eq-4} is the
definition of $d$. The last assertion follows from the matrix
projection: its kernel is central and normalization of $Q$
is preserved by the unique odd-order lift of $Q$.
\end{proof}

For split factors with $t_i=\det\delta_i$, this gives the
explicit coordinates
\begin{equation}
 r_{F_p}=\bigl((\delta_iF_p(\delta_i)^{-1}),
                       (\prod_i t_i)^{(1-p)/2}\bigr),
 \qquad
 r_{\gamma_i}=\bigl((\delta_j\gamma_i(\delta_j)^{-1}),t_i\bigr).
                                                                  \label{u-common_norm_root_diagonal_transport-eq-5}
\end{equation}
Here $\gamma_i$ acts by \eqref{u-common_norm_root_diagonal_transport-eq-1}. Consequently the formulas in \eqref{u-common_norm_root_diagonal_transport-eq-5}
have the correct mixed graph--field commutators automatically;
no scalar-only independent-bit assertion is used.

\begin{proposition}[Retaining and normalizing the defining word]\label{result-common_norm_root_diagonal_transport-7b610f2eab}
Use the actual free companion presentation of a finite type-$A$
group or of the Norm-source normalizer. Its single defining
Frobenius word is respectively $F$ or $k_0=v\widehat F_1$;
the latter is precisely the presentation in
Section~\ref{construction-norm_packet_whittaker_normalizers}. Suppose a
character has a genuine extension to its companion inertia.
Transport this extension by the homomorphism \eqref{u-common_norm_root_diagonal_transport-eq-2}--\eqref{u-common_norm_root_diagonal_transport-eq-3} and by
conjugation with $\widetilde\delta$. The transported extension
has defining-word value $\chi(k)^d$, and can be normalized to
one by a linear character of its actual free external inertia.
It therefore descends to a genuine extension of the diagonal
translate, preserving all remaining finite relations.
\end{proposition}
\begin{proof}
Conjugation by $\widetilde\delta$ gives the required diagonal
action on $R$ and, in the normalizer case, on $N_R(Q)$.
Equations \eqref{u-common_norm_root_diagonal_transport-eq-2}--\eqref{u-common_norm_root_diagonal_transport-eq-3} give an exact homomorphism of the free
upper groups, not separate choices of graph and field
intertwiners. The only changed defining relation is \eqref{u-common_norm_root_diagonal_transport-eq-4}: it
acts in the transported representation as the specified
central scalar. In the actual free presentation, the cyclic
defining-word subgroup projects injectively to the external
field group, after the free tag order is chosen divisible by all
actual factor periods and $2h\operatorname{ord}(v)$, where
$\widehat F_1=\widehat\gamma^{(1-\epsilon)/2}\widehat F_p^h$.
Then the external image of $\widehat F_1$ has order divisible
by $\operatorname{ord}(v)$, giving the required injection.
This is the explicit choice proved in the Norm-source
module construction. A linear character on this cyclic image,
with inverse value on the defining word, extends to its finite
abelian external inertia. Twisting by that character kills the
word while leaving all graph squares and commutators unchanged.
The proof does not set $v$ and $\widehat F_1$ separately equal
to one, or suppose either separately belongs to character inertia.
\end{proof}

\paragraph{Several-packet global good origins.}
In the explicit uniform signed-Norm model of the cited
normalizer note, $X=\mathbf Y^F\times C$ contains this
shared-Norm fibre. In that finite model,
$X/R$ is cyclic and $|X:RZ(X)|\le2$. On the derived group use
the tensor product of the genuine factor GGGR modules from
Cabanes--Sp\"ath Theorem 4.6. When the physical frame uses raw
inverse transpose, first apply the actual finite split/unitary
transport of
Section~\ref{construction-pinned_raw_type_a_finite_module_transport}:
the unitary Lang conjugator has determinant one, the crossed field
operator has central power $\rho(w^2)$, and its central-isotypic
normalization supplies raw $P^{2k}=1$, $\gamma_0=P^k$.
The uniform central phases commute with all derived-killing
linear gradings and equal-factor tensor-place permutations.
Thus no identification of pinned and raw unitary forms enters
the dagger argument. Use those permutations on equal factors.
Inducing to $R$ and then $X$ gives
\[
   \operatorname{Ind}_R^X\Gamma_R
        =\bigotimes_i\Gamma_{Y_i}\otimes\operatorname{Reg}(C).
\]
Theorem 4.4 gives multiplicity one for each desired matrix
character; the tensor product retains it. Proposition 4.5
therefore selects a good $R$ origin with a genuine companion
extension in every $X$ orbit. The cyclic quotient makes
restriction multiplicity-free. Effective diagonal order at most
two makes its companion action trivial. The dagger construction
transports the good-origin extension to every diagonal translate
in the explicitly stated companion model, retaining its defining
word. The local version uses the already proved Norm-source
GGGR and relative-color modules, rather than transporting local
goodness through an ordinary BR character map.

This last local assertion is restricted to the actual regular
moving-source normalizers in the cited note. It does not assert
an extension for arbitrary characters of an unrelated local
normalizer or for a common fibre with a residual Spin factor.

The rational cocycle lemma itself also holds for several
one-negative-wrap packets. For those packets the auxiliary
Frobenius is determinant-skew, however, and an identification
of a finite regular cover with the product $\mathbf Y^F\times C$
has not been supplied here. Thus the final multiplicity-one
paragraph does not silently impose a product finite regular
cover in that more general model. The single-packet even/odd
Norm corollary remains valid independently of this issue.

\endgroup

\subsection{Honest module before source induction}\label{construction-norm_packet_whittaker_normalizers}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi

This is the direct local route for repeated semisimple packets.
It does not transport local goodness through an ordinary
Bonnaf\'e--Rouquier character bijection. Its named inputs are
Cabanes--Sp\"ath arXiv:1305.6407, Theorems 4.4 and 4.6,
Proposition 4.5, the moving monomial calculation of Proposition
5.5, and the full-base colored construction of Proposition 5.12.
The relevant groups and period are supplied explicitly. The source
extension construction below is submitted for independent argument;
an all-block character-triple correspondence is a separate step.

\paragraph{Finite groups in the actual root model.}
Let $Q=p^h$ be odd, $\epsilon=\pm1$, $b,w,c\ge1$, $r\ge0$,
and $n=bcw+r$. On $w$ blocks of size $b$, with each entry itself
a $c$-dimensional block, put $\gamma=\gamma_0$, where
$\gamma_0(A)=A^{-T}$ is the physical raw inverse transpose.
The pinned graph in the primary GGGR input will be denoted
$\gamma_{\mathrm p}=\operatorname{Int}(w_0)\gamma_0$.
Use the standard determinant-one signed
cycle $v_i$ of $SL_b$, tensor $I_c$. Then
\begin{equation}
 v_i^b=(-1)^{b-1}I_{bc},\quad \det v_i=1,\quad
                        F_p(v_i)=v_i=\gamma(v_i).             \label{u-norm_packet_whittaker_normalizers-eq-1}
\end{equation}
Put $v=\prod_i v_i$, $F_1=\gamma^{(1-\epsilon)/2}F_Q$ and
$F=vF_1$. Thus conjugation by $v_i$ on the fixed moving factor
is the \emph{inverse} signed $Q$-field operation. This fixes the
orientation of the period word $v\widehat F_1$.

The algebraic source in $GL_n$ is the block Levi
$GL_c^{bw}\times GL_r$. Its finite points and the actual Spin
source preimage are
\begin{equation}
 C_{\rm lin}=GL_c^{\epsilon^b}(Q^b)^w\times GL_r^\epsilon(Q),
 \qquad
 C=\{(A,z)\in X:C_{\rm lin}\ni A,\ z^2=D(A)\},              \label{u-norm_packet_whittaker_normalizers-eq-2}
\end{equation}
where $X=C_{\rm lin}\times C_{Q-\epsilon}$ and $D$ is the
\emph{ambient} determinant: signed field norm on each moving
factor and ordinary determinant on the residual factor.
The norm computation in Section~\ref{construction-spin_norm_packet_fibres}
is the identification of \eqref{u-norm_packet_whittaker_normalizers-eq-2}, not a replacement by independent
square roots over $Q^b$. We have
\begin{equation}
                  X/C\cong C_{Q-\epsilon}.                   \label{u-norm_packet_whittaker_normalizers-eq-3}
\end{equation}
The norm map is onto, and the derived subgroup
\begin{equation}
 S=SL_c^{\epsilon^b}(Q^b)^w\times SL_r^\epsilon(Q)              \label{u-norm_packet_whittaker_normalizers-eq-4}
\end{equation}
embeds with square-root coordinate one.

All normalizer elements preserve the moving/residual decomposition.
The relative group is $C_b\wr\mathfrak S_w$. Choose the
determinant-one moving monomial group $V$, embedded in Spin with
square-root coordinate one. It has
\begin{equation}
 N=C V,\quad C\cap V=H,\quad V/H=C_b\wr\mathfrak S_w.        \label{u-norm_packet_whittaker_normalizers-eq-5}
\end{equation}
For even $b$, $V=C_{2b}\wr\mathfrak S_w$ and $H=C_2^w$.
For odd $b$ and odd $c$, use
\begin{equation}
 V=\ker(\beta\operatorname{sgn})
       \le (C_2\times C_b)\wr\mathfrak S_w,
 \quad H=C_2^w\cap\ker\beta.                                 \label{u-norm_packet_whittaker_normalizers-eq-6}
\end{equation}
For odd $b$ and even $c$, $V=C_b\wr\mathfrak S_w$ and $H=1$.
The reason for the last distinction is that exchanging blocks
has determinant $(-1)^{bc}$, not $(-1)^b$. In every case the
usual coordinate extension proves maximal extendibility
$H\lhd V$. The group $H$ is central in $C$. In the even-$b$
case its generator maps to $-I_c$ on the fixed $GL_c$ factor,
and belongs to $S$ if and only if $c$ is even. In particular
one must not assume $H\le S$.

For precision, the odd-$b$, odd-$c$ case also includes
color-changing inertia on $H=\ker\beta$. A character of
$H$ is represented by a subset $M$ of coordinates, with
$M$ and its complement representing the same character.
If its permutation inertia preserves $M$, the full coordinate
character $(-1)^{\sum_{i\in M}a_i}$ extends it, with all
$C_b$ rotations assigned value one. If a permutation exchanges
$M$ and its complement, their sizes are equal, say $m$.
Choose the pairwise exchange $x$ and write
$\pi=(\pi_1,\pi_2)x^s$ on those two color sets. On the
actual determinant-one group $\beta(a)=\operatorname{sgn}\pi$,
the explicit extension is
\begin{equation}
 (-1)^{\sum_{i\in M}a_i}\operatorname{sgn}(\pi_1)i^{ms}.
                                                        \label{u-norm_packet_whittaker_normalizers-eq-6a}
\end{equation}
When $s=1$, exchange of the two coordinate colors changes the
first factor in a product by $\beta(a')=\operatorname{sgn}\pi'$;
the ratio of the other two factors is that same sign, since
$i^{2m}=(-1)^m$ is the sign of $x$. When $s=0$ both ratios
are one. Thus \eqref{u-norm_packet_whittaker_normalizers-eq-6a} is a genuine linear extension to the full
$V_\kappa$, including its color-changing coset. For even $b$,
extend each $C_2$ coordinate to $C_{2b}$ identically on equal
colors and let color-preserving permutations act trivially;
for odd $b$, even $c$, $H=1$. This supplies all the linear
phase extensions used below on their actual full inertias.

Let $E_0$ be the finite free field--graph group of the primary
proof, with free field tag order chosen divisible by all actual
factor field periods and $2h\operatorname{ord}(v)$.
It fixes $V$ pointwise. Its action on $S$ is by the actual
commuting raw field and graph operations in each fixed factor,
obtained from the primary pinned modules by the finite transport
proved below.
The central word $k_0=v\widehat F_1$ is the kernel word for
transport to the original finite group.

\paragraph{The source character domain.}
An irreducible $\sigma\in\Irr(X)$ has form
\begin{equation}
 \sigma=\phi_1\otimes\cdots\otimes\phi_w\otimes\phi_r\otimes\omega.
                                                                  \label{u-norm_packet_whittaker_normalizers-eq-7}
\end{equation}
Here each moving $\phi_i$ is regular, while $\phi_r$ is arbitrary.
For the canonical local block produced by a repeated semisimple
packet this is the exact moving domain: its dual source centralizer
is a torus, so its character is regular; central odd-order twists
preserve regularity. A canonical residual unipotent source need
not be regular, and is not treated as one.

\begin{lemma}[Honest module before source induction]\label{result-norm_packet_whittaker_normalizers-0df5b1a71e}
Put $\kappa=\sigma|_H/\sigma(1)$. There is a nonnegative
$S H$ character $\Gamma_{S,\kappa}$, having central value
$\kappa$ on $H$, such that
\begin{equation}
           \langle\sigma|_{S H},\Gamma_{S,\kappa}\rangle=1.    \label{u-norm_packet_whittaker_normalizers-eq-8}
\end{equation}
It extends genuinely to $S V_\kappa E_0$, with $k_0$ acting
by a \emph{single scalar} after the $H$ selection. That scalar
can be normalized to one on the actual external inertia.
\end{lemma}
\begin{proof}
On each moving $SL_c$ factor use the ordinary Gelfand--Graev
module. The regular $GL_c$ character occurs with multiplicity
one in its induction to $GL_c$. On the residual $SL_r$ factor
choose the generalized Gelfand--Graev module supplied by the
primary Theorem 4.4 for $\phi_r$. The primary Theorem 4.6 gives
genuine commuting \emph{pinned} graph--field operators on these modules.
Its graph is $\gamma_{\mathrm p}=\operatorname{Int}(w)\gamma_0$, where
$\gamma_0(A)=A^{-T}$ and $w^2=z=(-1)^{c+1}I$.
Use the finite transport proved in
Section~\ref{construction-pinned_raw_type_a_finite_module_transport}
before identifying those operators with the physical raw graph.
In split form replace the pinned operator $T$ by
$\beta_\zeta\rho(w)^{-1}T$ on each $z$-isotypic space,
where $\beta_\zeta^2=\zeta$; its square is one and it commutes
with the unchanged field. In unitary form, with $k=bh$,
choose $l\in SO_c$ with $F_{p^k}(l)=lw$ and transport the
primary fixed group by $\phi=\operatorname{Int}(l)$ to
$\gamma_0F_{p^k}$ fixed points. The crossed coefficients are
\[
 c_j=lF_p^j(l)^{-1},\quad
 c_k=\phi(w^{-1}),\quad c_{2k}=z^{-1}.
\]
For the transported field $U$, set
$P=a_\zeta\rho(c_1)^{-1}U$, with $a_\zeta^{2k}=\zeta^{-1}$.
Then $P^{2k}=1$ and the raw graph is the genuine operator
$R=P^k$. These corrections preserve the base GGGR multiplicities,
all equal-factor tensor permutations and the full derived-killing
linear grading. They include $c=1,2$ and arbitrary residual modules.
Thus the operators below are inflated from the \emph{same actual finite}
raw field--graph group of the fixed factor. In split form the field
has order $bh$, and in unitary form it has order $2bh$ with
$\gamma=F_p^{bh}$. In all three possible signed rows the
operator $\tau=\gamma^{(1-\epsilon)/2}F_p^h$ satisfies
\begin{equation}
 \tau^b=1:
 \quad\begin{cases}
 F_p^{bh}=1,&\epsilon=1,\\
 \gamma^bF_p^{bh}=1,&\epsilon=-1,\ b\text{ even},\\
 F_p^{b(b+1)h}=1,&\epsilon=-1,\ b\text{ odd}.
 \end{cases}                                                   \label{u-norm_packet_whittaker_normalizers-eq-8a}
\end{equation}
Thus the unphased $v_i$ operator is exactly $\tau^{-1}$,
with its actual order-$b$ relation. This conclusion uses the
finite relations in Theorem 4.6, not just existence of a
graph-invariant character.
Tensor the modules and restrict to the central $(H\cap S)$-isotypic
summand of value $\kappa$ and extend to $S H$ using $\kappa$
on $H$. The two central values agree on $H\cap S$, so this
is a representation of the actual central product. Frobenius
reciprocity and the factor multiplicity-one statements give \eqref{u-norm_packet_whittaker_normalizers-eq-8}.

On the tensor module the unphased action of $V$ is its signed
field powers and tensor-place permutations. These are actual
operators: the signed $Q$-field on a moving $SL_c$ factor has
order $b$, so the unphased operators kill $H$.
Choose the primary linear extension
$\Lambda_H(\kappa)\in\Lin(V_\kappa)$ and multiply those
operators by its values. Thus $v_i^b=-I_{bc}$ acts by exactly
$\kappa(v_i^b)$; if this element also lies in $S$, the action
is already its prescribed central action on the selected summand.
All other intersections in $S V_\kappa$ are generated by
$H\cap S$. This verifies descent to the actual group, rather
than just to a free field--permutation group.

The external $E_0$ operators commute with the field powers and
place permutations; $E_0$ fixes $V,H$ pointwise. Assign value
one on $E_0$ to the linear phase $\Lambda_H(\kappa)$.
This extends the preceding representation genuinely. In the
word $v\widehat F_1$, the unphased moving field operators
cancel, and the residual defining Frobenius is identity in its
faithful primary representation. Consequently the word acts
on the \emph{whole selected module} by the constant
$\Lambda_H(\kappa)(v)$. No scalar assertion is made on the
unselected Gelfand--Graev module.

As in the primary finite free-operator proof, choose the free field
tag order explicitly divisible by all actual factor field periods
and by $2h\operatorname{ord}(v)$. The projection
$\langle k_0\rangle\to E_0$ is then injective: its external
$\widehat F_1$ image has order divisible by $\operatorname{ord}(v)$.
The $h$ factor is retained because $\widehat F_1$ contains
$\widehat F_p^h$. A linear character
of the abelian external inertia, taking $\widehat F_1$ to the
inverse of this scalar, normalizes $k_0$ to one. This is the
actual central period word and requires no assertion that a raw
field generator has the ambient period independently of $v$.
\end{proof}

\begin{proposition}[Multiplicity-one source and regular source map]\label{result-norm_packet_whittaker_normalizers-d5f0dff7ad}
Define
\begin{equation}
 \Gamma_C=\operatorname{Ind}_{S H}^{C}\Gamma_{S,\kappa},
 \qquad
 \Gamma_X=\operatorname{Ind}_{S H}^{X}\Gamma_{S,\kappa}.        \label{u-norm_packet_whittaker_normalizers-eq-9}
\end{equation}
Both extend genuinely to their actual $V_\kappa E_0$ upper
groups with $k_0$ in the kernel, and
\begin{equation}
                       \langle\Gamma_X,\sigma\rangle=1.       \label{u-norm_packet_whittaker_normalizers-eq-10}
\end{equation}
Consequently the $X$ orbit of constituents of $\sigma|_C$
has a good point $\lambda$ with genuine extension to its actual
source-normalizer graph--field inertia. The regular source
extension obtained from the $\sigma$-isotypic summand of
$\Gamma_X$ is equivariant under normalizer and $E_0$, and
under all $\Lin(X/C)$ twists.
\end{proposition}
\begin{proof}
Induce the previous genuine module to $C V_\kappa E_0$ and
$X V_\kappa E_0$. One-double-coset Mackey gives \eqref{u-norm_packet_whittaker_normalizers-eq-9}, because
the intersections with $C,X$ are respectively $S H$; this
retains all group relations and the kernel word.
Equation \eqref{u-norm_packet_whittaker_normalizers-eq-10} is \eqref{u-norm_packet_whittaker_normalizers-eq-8} by Frobenius reciprocity. Cyclic quotient
\eqref{u-norm_packet_whittaker_normalizers-eq-3} implies multiplicity-free restriction. Hence the common
constituent selected by $\Gamma_C$ and $\sigma|_C$ occurs once.
The primary Proposition 4.5 gives its stabilizer decomposition
and genuine inertia extension. It can be applied in the free
semidirect group $X\rtimes(V_\kappa E_0)$ and then quotiented
by the relations identifying $H\subset V$ with $H\subset C$:
these relations hold on the inducing module and hence on the
multiplicity-one extracted representation. Thus the conclusion
is about the actual upper group.

For the regular source map, extract the multiplicity-one
$\sigma$-isotypic summand of the genuine $\Gamma_X$ module.
Its normalizer operators extend $\sigma$ to its source inertia.
Let $\rho\in\Lin(X/C)$. It kills $S H$ and $V$, so the induced
module has the strict coset-grading operator $M_\rho$, with
\begin{equation}
 M_\rho M_\tau=M_{\rho\tau},\qquad
 T_eM_\rho T_e^{-1}=M_{\rho^e},\qquad
                       [T_v,M_\rho]=1.                       \label{u-norm_packet_whittaker_normalizers-eq-11}
\end{equation}
It identifies the extracted $\sigma$ and $\sigma\rho$ modules
and proves full linear covariance. The same Gelfand--Graev
class works on this orbit: central linear twists do not change
the root-unipotent restriction, and field--graph preserves the
class. The scalar normalization of $k_0$ is unchanged because
$\rho$ kills $V,H$. Thus \eqref{u-norm_packet_whittaker_normalizers-eq-11} retains finite mixed words rather
than merely character invariance.
\end{proof}

\paragraph{Relative characters.}
For an actual regular source $\sigma$ the lower relative group
is obtained by its signed-field color orbits,
\begin{equation}
W_\sigma=\prod_j(C_{b_j}\wr\mathfrak S_{w_j}),\quad b_j\mid b.
                                                                  \label{u-norm_packet_whittaker_normalizers-eq-12}
\end{equation}
For a uniform canonical original $\ell'$ eigenpacket of
signed degree $a$, before splitting its central-twist colors,
the rotation inertia has the exact order
\begin{equation}
        b_j=\frac{b}{\gcd(a,b)}
            =\frac{e}{\gcd(e,a)}=e_i.                       \label{u-norm_packet_whittaker_normalizers-eq-12a}
\end{equation}
Indeed the signed $Q$ rotation sends the original label
$\alpha$ to $\alpha^x$. Over the defect field the connected
$GL_c(Q^b)$ character identifies precisely the labels
$\alpha^{x^{b r}}$. Thus its rotation stabilizer consists of
$j$ modulo $b$ with $j\equiv b r\pmod a$, which has size
$b/\gcd(a,b)$. Formula $b=e\ell^{v_\ell(a)}$ gives \eqref{u-norm_packet_whittaker_normalizers-eq-12a}.
Adding a central $\ell$ twist can only reduce this inertia,
so every resulting $b_j$ divides $e_i$, an $\ell'$ integer.
In particular a packet length divisible by $3$ does not add
an inner field-$3$ subgroup to the canonical source inertia.
The ambient signed-field group still has its full actual
order $b$; it is only this character inertia that has order
$e_i$. This distinction is retained in the physical model.
The upper group $W_\lambda$ differs by the cyclic selftwist
quotient from \eqref{u-norm_packet_whittaker_normalizers-eq-3}. The moving dimension $c$ changes which
$GL_c$ regular characters are the colors but changes neither
the cyclic rotation group nor the place-permutation calculation.
The full-base finite construction in CS Proposition 5.12 therefore
applies verbatim to \eqref{u-norm_packet_whittaker_normalizers-eq-12}: it supplies the invariant lift of
$\eta_0\in\Irr(W_\sigma)$ and its genuine normalizer extension.
The external $E_0$ fixes the physical monomial $V$ and hence acts
trivially on its abstract relative group; its action on the source
colors is already included in the preceding source module.
Tensoring the actual source extension and this relative extension,
then Clifford-inducing as in primary Proposition 5.13, supplies
local good origins over the source family \eqref{u-norm_packet_whittaker_normalizers-eq-7}. The source and
relative central $k_0$ scalars are normalized on their actual
abelian external inertia before taking the quotient.

This last application requires the ordinary relative-group color
certificate \eqref{u-norm_packet_whittaker_normalizers-eq-12}, not a claimed generic Harish--Chandra theorem
for a larger ambient group. In the canonical block situation,
the moving sources are exactly the regular central-defect
characters described above; their central odd twists remain in
the same domain. Multiple distinct packet sizes use the product
of the groups \eqref{u-norm_packet_whittaker_normalizers-eq-5}--\eqref{u-norm_packet_whittaker_normalizers-eq-6} and the same argument on independent
root blocks. Precisely, for packet classes $(b_j,c_j,w_j)$ the
source has one square-root coordinate $z\in C_{Q-\epsilon}$ and
\begin{equation}
 z^2=\det(A_r)\prod_{j,i}
          \det(A_{j,i})^{S_{b_j}(\epsilon Q)}.                 \label{u-norm_packet_whittaker_normalizers-eq-13}
\end{equation}
The monomial subgroup is $\prod_jV_j$; each factor has ambient
determinant one, so its intersection with this actual source is
exactly $\prod_jH_j$. Source elements provide any missing
coupled determinant signs, and the relative quotient remains the
product of the field-rotation wreaths. The global central word
is $(\prod_{j,i}v_{j,i})\widehat F_1$; the unphased operators
cancel packetwise by \eqref{u-norm_packet_whittaker_normalizers-eq-8a}, leaving the single product phase
$\prod_j\Lambda_{H_j}(\kappa_j)(v_j)$. Its normalization uses
this one actual word. Additional shared Spin-central fibres with a
residual type-$D$ factor are outside this construction.

\endgroup

\subsection{Odd-rank exact finite isomorphism}\label{construction-determinant_square_type_a_factors}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi

The finite statements below apply to the actual determinant-square
cover of a $GL/GU$ factor, rather than to an arbitrary special-linear
group. They do not constitute a block correspondence for an arbitrary
Spin Levi. The named input is Cabanes--Sp\"ath,
\emph{Equivariant character correspondences and inductive McKay
condition for type $A$}, arXiv:1305.6407, Theorem 4.4,
Proposition 4.5, and Theorem 4.6. Those results have been checked in
the primary text, \url{https://arxiv.org/html/1305.6407}.

Put $Q=p^h$, $p$ odd, $\epsilon\in\{1,-1\}$, and
\[
 Y=\GL_n^\epsilon(Q),\qquad
 C=\begin{cases}\mathbb F_Q^\times&\epsilon=1,\\
                  \mu_{Q+1}&\epsilon=-1.
    \end{cases}
\]
For the physical determinant-root model, the unitary $Y$ is
the fixed group of $\gamma_0F_Q$, $\gamma_0(A)=A^{-T}$.
The primary theorem instead uses the pinned
$\gamma=\operatorname{Int}(w)\gamma_0$.
Their genuine finite module conversion, including the raw unitary
period $2h$ and $\gamma_0=F_p^h$, is proved in
Section~\ref{construction-pinned_raw_type_a_finite_module_transport}.
The formulas below are valid separately for the raw and pinned
conventions; no identification of those two fixed-point models is used.
In the unitary case determinants lie in $C$. Let
\begin{equation}
 X=Y\times C,\qquad
 R=\{(A,z)\in X:\det A=z^2\},\qquad k=(I,-1).
                                                        \label{u-determinant_square_type_a_factors-eq-1}
\end{equation}
The matrix projection maps $R$ onto the determinant-square subgroup
$H\lhd Y$, with kernel $\langle k\rangle$. The map
$(A,z)\mapsto\det A/z^2$ identifies $X/R$ with $C$.
Let $S=SL_n^\epsilon(Q)$, embedded as $(A,1)$ in $R$.
Then $R/S\cong C$ by the $z$ coordinate. The same chosen raw
(or, in the primary model, pinned) graph and field operations act simultaneously on matrices and on
$z$, where graph acts on $z$ by inversion and field by its $p$th
power. Denote this graph--field group by $E$.

\begin{lemma}[Odd-rank exact finite isomorphism]\label{result-determinant_square_type_a_factors-f4fb7684d1}
If $n$ is odd, choose $a\in\mathbb Z$ with
\[
                    \gcd(2+na,Q-\epsilon)=1.
\]
Then
\begin{equation}
       R\longrightarrow Y,\qquad (A,z)\longmapsto z^a A
                                                        \label{u-determinant_square_type_a_factors-eq-2}
\end{equation}
is an isomorphism commuting with the field and graph operations.
\end{lemma}
\begin{proof}
Write $M=Q-\epsilon$. For each prime $r\mid M$ with $r\mid n$,
the integer $2+na$ is $2$ modulo $r$, which is nonzero because
$n$ is odd. For each prime $r\mid M$ with $r\nmid n$, avoid the
single residue $a=-2/n$ modulo $r$. At $r=2$ choose $a$ odd.
The Chinese remainder theorem supplies such $a$.
Put $b=(2+na)^{-1}$ modulo $M$. The inverse to \eqref{u-determinant_square_type_a_factors-eq-2} is
\[
 z=(\det B)^b,\qquad A=z^{-a}B.
\]
Indeed, $z^{2+na}=\det B$ gives $\det A=z^2$. In the
unitary case $z$ is a norm-one scalar, so both directions remain
unitary. Scalar powers commute with field and inverse-transpose,
and also with the inner matrix in the pinned graph operation.
No field period has been changed.
\end{proof}

\begin{lemma}[Genuine GGGR module for the determinant cover]\label{result-determinant_square_type_a_factors-c28e2bf7b5}
For every unipotent class $\mathcal C$ in the type-$A$ root system
there is a nonnegative character $\Gamma_R$ of $R$ that extends
genuinely to $R\rtimes E$ and satisfies
\begin{equation}
       \operatorname{Ind}_R^X\Gamma_R
                  =\Gamma_Y\otimes\operatorname{Reg}(C),          \label{u-determinant_square_type_a_factors-eq-3}
\end{equation}
where $\Gamma_Y$ is the corresponding generalized Gelfand--Graev
character of $Y$. Its module has a grading by $R/S=C$, with strict
linear-twist multiplication and graph--field covariance.
\end{lemma}
\begin{proof}
Choose $u$ and the root-unipotent character $\psi'_u$ as in the
named Theorem 4.6. All relevant root groups lie in $S$. That theorem
constructs a pinned actual extension of
\[
 \Gamma_S=\operatorname{Ind}_{U_1}^S\psi'_u
\]
to its pinned $S\rtimes E$. For the physical raw model apply
Section~\ref{construction-pinned_raw_type_a_finite_module_transport}
first. Its unitary $\phi=\operatorname{Int}(l)$ with $\det l=1$
identifies both full $GL$ and derived groups and extends to the
determinant-root cover by leaving $z$ unchanged. Transport the chosen
unipotent source and its multiplicity-one GGGR character through that
isomorphism. On the transported module, the raw field is
$P=a_\zeta\rho(c_1)^{-1}U$ with $P^{2h}=1$, and raw graph
is $P^h$; the central power $\rho(w^2)$ has been corrected explicitly.
In split form the normalized $\rho(w)^{-1}T_{\rm pinned}$ has square
one and commutes with the unchanged field. These genuine operators
preserve all base multiplicities and central values.
Induce this corrected genuine module to the actual $R\rtimes E$.
Mackey's formula has one double coset because
$R\rtimes E=R(S\rtimes E)$, so its restriction is
\begin{equation}
 \Gamma_R=\operatorname{Ind}_S^R\Gamma_S
          =\operatorname{Ind}_{U_1}^R\psi'_u.                      \label{u-determinant_square_type_a_factors-eq-4}
\end{equation}
Thus this is an extension, not merely an equality of invariant
characters. The construction uses the actual finite $E$, retaining
its defining graph--field relation. One can also perform the primary
proof directly: the split-case conjugator $y\in P_1^{F_p}$ embeds
as $(y,1)$ and commutes with $F_p$; the nonzero field trace argument
for $\psi'_u$ is unchanged. In the unitary case the graph in either
chosen model is a power of its correctly transported finite field
generator, so $E$ is cyclic.

Transitivity of induction gives \eqref{u-determinant_square_type_a_factors-eq-3}, since $U_1$ embeds in
$Y\times\{1\}$ and induction in the second factor is its regular
representation. A model of \eqref{u-determinant_square_type_a_factors-eq-4} consists of functions on $R$ with
values in the $\Gamma_S$ module and the usual $S$ covariance.
Its summands indexed by $R/S$ give the stated grading. If $T_e$
is the genuine $E$ operator and $M_\tau$ multiplies a function
at $r$ by $\tau(rS)$, then, with consistent right-action conventions,
\begin{equation}
 M_\tau M_\nu=M_{\tau\nu},\qquad
 T_eM_\tau T_e^{-1}=M_{\tau^e}.                                  \label{u-determinant_square_type_a_factors-eq-5}
\end{equation}
These are module equations, so all finite combined words are retained.
If a chosen field--graph presentation has a kernel on $S$, one may
inflate the primary extension from its action image. For an actual
kernel on $R$, a scalar character of the abelian $E$ inertia can
subsequently be chosen to kill that kernel.
\end{proof}

\begin{proposition}[Global good origins, all central signs]\label{result-determinant_square_type_a_factors-a1e63b35a3}
Every $X$ orbit on $\Irr(R)$ contains $\chi_0$ such that
\begin{equation}
 (X\rtimes E)_{\chi_0}=X_{\chi_0}\rtimes E_{\chi_0},\qquad
 \chi_0\text{ extends to }R\rtimes E_{\chi_0}.                    \label{u-determinant_square_type_a_factors-eq-6}
\end{equation}
This holds without a restriction on $n$, $p$-regularity, or an odd
nondefining prime $\ell$. In particular it includes $\ell=3$.
\end{proposition}
\begin{proof}
Every $X$ irreducible has form $\Phi\otimes\omega$, with
$\Phi\in\Irr(Y)$ and $\omega\in\Irr(C)$. The named Theorem 4.4
provides a unipotent class such that
$\langle\Gamma_Y,\Phi\rangle=1$. By \eqref{u-determinant_square_type_a_factors-eq-3},
\[
 \left\langle\operatorname{Ind}_R^X\Gamma_R,
                         \Phi\otimes\omega\right\rangle=1.
\]
Proposition 4.5(a,b), applied directly to $R\lhd X$, supplies \eqref{u-determinant_square_type_a_factors-eq-6}
for the unique common constituent of $\Gamma_R$ and
$\operatorname{Res}_R^X(\Phi\otimes\omega)$. Every $\Irr(R)$
orbit occurs below some $X$ irreducible. This application incorporates
the $z$ character $\omega$; it does not replace the inertia of a
faithful central twist by the ordinary inertia of an $H$ character.
\end{proof}

\begin{lemma}[Exact diagonal transfer of pure field--graph extensions]\label{result-determinant_square_type_a_factors-9cd255ba6d}
In the split case, every diagonal translate of a character satisfying
\eqref{u-determinant_square_type_a_factors-eq-6} extends to its own pure chosen field--graph inertia. It also
has the stabilizer decomposition in \eqref{u-determinant_square_type_a_factors-eq-6}. Consequently these two
properties hold for every character of $R$. The same conclusions
hold in the unitary case, where pure $E$ inertia is cyclic.
\end{lemma}
\begin{proof}
The effective $X$ conjugation quotient on $R$ is $Y/H\cong C_2$:
central elements of $X$ act trivially and elements whose matrix
determinant is square are represented by an element of $R$.
Both field and graph act trivially on this quotient. It suffices
to treat conjugation by $\delta\in Y$ with determinant a nonsquare
$t\in\mathbb F_Q^\times$.

Use the free presentation $\Gamma=C_2\times\mathbb Z$ with
generators $\gamma,f$, mapped onto the finite split $E$ by
$f\mapsto F_p$. For $e=\gamma^a f^b$ put
\begin{equation}
 r_e=\left(\delta e(\delta^{-1}),
                    t^{(1-(-1)^ap^b)/2}\right)\in R.             \label{u-determinant_square_type_a_factors-eq-7}
\end{equation}
For every integer $b$, interpret $p^b$ in
$(\mathbb Z/2(Q-1)\mathbb Z)^\times$ and use an odd integer
representative. Then the half-exponent in \eqref{u-determinant_square_type_a_factors-eq-7} is defined modulo
$Q-1$, including for negative $b$. Determinants show that \eqref{u-determinant_square_type_a_factors-eq-7}
lies in $R$. Matrix multiplication
and the $z$ action give the exact crossed-homomorphism equation
\begin{equation}
                    r_e e(r_{e'})=r_{ee'}.                      \label{u-determinant_square_type_a_factors-eq-8}
\end{equation}
For the generators the scalar products in the commutation relation
are both $t^{(p+1)/2}$. Moreover
\begin{equation}
 (r_\gamma\gamma)^2=1,\qquad
             (r_f f)^h=k,\qquad k=(I,-1).                       \label{u-determinant_square_type_a_factors-eq-9}
\end{equation}
The last equality follows from $t^{(Q-1)/2}=-1$. In particular
the central field-period word has not disappeared.

Let $K=E_{\chi_0}$. Because $r_e$ acts inner on characters,
$E_{\chi_0^\delta}=K$. Pull an actual representation extending
$\chi_0$ back along $e\mapsto r_e e$ on the full preimage of
$K$ in $\Gamma$. This gives the intertwining operators for
$\chi_0^\delta$ without requiring either generator separately to
stabilize $\chi_0$. Write $\kappa=\chi_0(k)/\chi_0(1)$ and choose
$\mu\in\mathbb C^\times$ with $\mu^h=\kappa^{-1}$. Multiplying
the operator at $\gamma^a f^b$ by $\mu^b$ kills the defining
field-period scalar, while preserving \eqref{u-determinant_square_type_a_factors-eq-8}, the commutation equation,
and graph-square one. It therefore descends to a genuine representation
of $R\rtimes K$. This argument is also valid for a mixed subgroup
$K\le C_2\times C_h$.

Finally, conjugating a mixed $X\rtimes E$ stabilizer element by
$\delta$ changes its $E$ part by the inner element $r_e$. Thus
the decomposition for $\chi_0$ transfers to $\chi_0^\delta$.
In the unitary case the same inner correction exists because
the determinant quotient is still $C_2$ and is fixed by $E$;
decomposition transfers and extension follows from cyclic inertia.
\end{proof}

\begin{lemma}[Transfer of a good normalizer origin through the fibre]\label{result-determinant_square_type_a_factors-60cd5d9552}
Let $S_0\lhd Y_0$ have cyclic quotient, let $E_0$ act on $Y_0$
stabilizing $S_0$, and suppose that $\Phi\in\Irr(Y_0)$ has a
constituent $\psi_0\in\Irr(S_0)$ with
\begin{equation}
 (Y_0\rtimes E_0)_{\psi_0}
       =(Y_0)_{\psi_0}\rtimes(E_0)_{\psi_0},\qquad
 \psi_0\text{ extends to }S_0\rtimes(E_0)_{\psi_0}.                \label{u-determinant_square_type_a_factors-eq-10}
\end{equation}
Let $C_0$ be cyclic with an $E_0$ action, put $X_0=Y_0\times C_0$,
and let $S_0\times\{1\}\le R_0\lhd X_0$ be $E_0$-stable.
Then every constituent orbit of
$\operatorname{Res}_{R_0}^{X_0}(\Phi\otimes\omega)$, for
$\omega\in\Irr(C_0)$, has a good $R_0$ origin in the sense of
\eqref{u-determinant_square_type_a_factors-eq-6}, with $E_0$ in place of $E$.
\end{lemma}
\begin{proof}
Let $\rho$ be the sum of the distinct characters in the $E_0$ orbit
of $\psi_0$. Inducing a genuine extension in \eqref{u-determinant_square_type_a_factors-eq-10} from
$S_0\rtimes(E_0)_{\psi_0}$ to $S_0\rtimes E_0$ extends $\rho$.
The stabilizer decomposition in \eqref{u-determinant_square_type_a_factors-eq-10} implies
\begin{equation}
           \psi_0^{E_0}\cap\psi_0^{Y_0}=\{\psi_0\}.              \label{u-determinant_square_type_a_factors-eq-11}
\end{equation}
Since $Y_0/S_0$ is cyclic, restriction of an irreducible is
multiplicity-free: extend a constituent to its inertia using cyclic
Clifford theory and then induce. Thus \eqref{u-determinant_square_type_a_factors-eq-11} gives
\[
                 \langle\operatorname{Ind}_{S_0}^{Y_0}\rho,
                                                   \Phi\rangle=1.
\]
Induce the $S_0\rtimes E_0$ extension to $R_0\rtimes E_0$.
It extends $\rho_{R_0}=\operatorname{Ind}_{S_0}^{R_0}\rho$, and
\[
 \operatorname{Ind}_{R_0}^{X_0}\rho_{R_0}
           =\operatorname{Ind}_{S_0}^{Y_0}\rho
                                  \otimes\operatorname{Reg}(C_0).
\]
Applying the named Proposition 4.5 to this multiplicity-one pair
proves the assertion. All representations here are genuine induced
representations. In particular, if an adapted finite presentation
has a central defining word $v\widehat F$ lying in
$S_0\rtimes E_0$ and killing the input extension, the same word
kills the induced modules: it is central and has the same scalar
on every induced coset. There is no replacement of its actual value
by a raw field order.
\end{proof}

For $Y_0=N_Y(S_d)$, $S_0=N_{SL_n^\epsilon(Q)}(S_d)$,
and $S_d$ a Sylow cyclotomic torus of the type-$A$ factor,
the hypotheses \eqref{u-determinant_square_type_a_factors-eq-10} are precisely the full-character normalizer
input of CS Theorem 5.1, with its actual adapted transport in
Proposition 5.3. Determinant is surjective on $Y_0$ because its
connected toral/Levi centralizer has surjective finite norm maps.
Thus its determinant-fibre $R_0$ has the same explicit form used
in the lemma. This supplies a local good-origin input in that
literal Sylow-factor scope. It does not by itself enlarge the
primary theorem to a nonsylow torus with arbitrary residual
cuspidal rank.

\paragraph{Exact remaining interfaces.}
The lemma concerns pure graph--field inertia, not every mixed
diagonal--field stabilizer in $X\rtimes E$. The latter requires a
matched projective character-triple correspondence. A local analogue
needs an actual good-origin theorem for the relevant determinant-square
normalizer, plus the same normalizer-contained corrections \eqref{u-determinant_square_type_a_factors-eq-7}.
For $\delta\in N_Y(S_0)$ these corrections normalize $S_0$, but
that fact alone does not supply the local good-origin theorem.
Likewise no all-block bijection for $R$ has been asserted here.

For several determinant-cover factors in a Spin Levi, the central
elements $k_i$ are identified with a residual Spin central element.
An auxiliary faithful linear twist on one factor does not descend
alone to that central product. A factor correspondence must first
be untwisted back on both global and local sides, preserving the
common central character. The actual finite field word may then
contain $\prod_i k_i^{a_i}$; its scalar must be evaluated and
matched, rather than set equal to one by a group identification.

\endgroup

\subsection{\texorpdfstring{Actual normalizer structure, arbitrary $r$}{Actual normalizer structure, arbitrary r}}\label{construction-type_a_proper_d_levi_normalizers}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi

This construction proves the finite normalizer input with arbitrary residual
rank, using the actual residual $GL_r$ and moving toral wreath.
It does not cite a Sylow-torus theorem outside its statement.
The proof extracts the finite ingredients of Cabanes--Sp\"ath,
arXiv:1305.6407, Sections 5.2--5.5, and verifies each ingredient
when the number of moving cycles is arbitrary. The primary named
inputs are the global Theorem 4.1, the elementary monomial calculation
in Proposition 5.5, and the finite colored-wreath argument in the
proof of Proposition 5.12. Their dependence on residual rank is
made explicit below. The construction requires a calculation of the colored wreath product
and transport of its source; it is
separate from an all-block correspondence.

\paragraph{Actual moving root model.}
Let $Q=p^h$, $p$ odd, $\epsilon\in\{1,-1\}$, $e>1$, $w\ge1$,
and $r\ge0$. Put $n=we+r$. Use $w$ disjoint blocks of $e$ natural
coordinates and a residual block of $r$ coordinates. Let $v$ be
the product of the standard $SL_e$ cycle lifts on the moving blocks.
On a block, the lift sends the first $e-1$ basis vectors to minus
the next vector and sends the last vector to the first. Thus
\begin{equation}
                    v_i^e=(-1)^{e-1}I_e.                        \label{u-type_a_proper_d_levi_normalizers-eq-1}
\end{equation}
Its determinant is one, and it is fixed by the scalar field operation
and inverse-transpose graph. Set
$F_1=\gamma_0^{(1-\epsilon)/2}F_Q$, where
$\gamma_0(A)=A^{-T}$, and use the twisted Frobenius $vF_1$.
Choose on each moving block its primitive cyclotomic torus and
let $S_d$ be their product, with zero weight on the residual block.
Here $e$ is the type-$A$ cycle length corresponding to $d$; equivalently
the group of a moving torus has order $Q^e-\epsilon^e$.
For the canonical unipotent block source $e=\operatorname{ord}_\ell
(\epsilon Q)$. The case $e=1$ has empty unipotent core and hence
$r=0$; it is the full split/unitary toral source already covered by
the primary argument. No arbitrary $e=1,r>0$ conclusion is used.

For $e>1$ the moving cyclotomic torus is contained in $SL_n$:
the determinant target has only the central scalar cyclotomic type
($d=1$ in split type, $d=2$ in unitary type), whereas the moving
primitive type is different. The natural weights within one moving
block are distinct on its primitive torus, different moving blocks
use independent variables, and residual weights are zero. Therefore
\begin{equation}
 \widetilde{\mathbf C}=C_{GL_n}(S_d)
                 =\mathbb G_m^{we}\times GL_r,
 \qquad
 \mathbf C=C_{SL_n}(S_d)=\widetilde{\mathbf C}\cap SL_n.           \label{u-type_a_proper_d_levi_normalizers-eq-2}
\end{equation}
In particular no residual coordinate can be exchanged with a moving
coordinate by a normalizer element.

\begin{lemma}[Actual normalizer structure, arbitrary $r$]\label{result-type_a_proper_d_levi_normalizers-96058abdf0}
Write $\widetilde C=\widetilde{\mathbf C}^{vF_1}$,
$C=\mathbf C^{vF_1}$, and similarly $\widetilde N,N$ for the
normalizers in $GL_n,SL_n$. Then
\begin{equation}
 \widetilde C=(C_{Q^e-\epsilon^e})^w\times GL_r^\epsilon(Q),
 \quad G_2=[\mathbf C,\mathbf C]^{vF_1}=SL_r^\epsilon(Q),
 \quad N/C=\widetilde N/\widetilde C=C_e\wr S_w.                 \label{u-type_a_proper_d_levi_normalizers-eq-3}
\end{equation}
Determinant on $\widetilde C$ is surjective. The centre of
$\mathbf C$ is connected, and
\begin{equation}
 \widetilde C=C\,C_{\widetilde C}(C),\quad
 \widetilde N=N\widetilde C=N\widetilde T,\quad
                       \widetilde N/N\cong C_{Q-\epsilon}.      \label{u-type_a_proper_d_levi_normalizers-eq-4}
\end{equation}
Here $\widetilde T$ may be chosen as the full diagonal torus fixed
by $vF_1$. Every assertion holds with no inequality $r<e$.
\end{lemma}
\begin{proof}
The root calculation preceding \eqref{u-type_a_proper_d_levi_normalizers-eq-2} gives the algebraic centralizer
and forbids moving/residual fusion. Frobenius cycles the $e$ moving
coordinates, giving the cyclic factors in \eqref{u-type_a_proper_d_levi_normalizers-eq-3}, and fixes the residual
factor with its ordinary split/unitary form. The normalizer quotient
is the centralizer of $w$ disjoint $e$ cycles in $S_{we}$, namely
$C_e\wr S_w$.

On a moving cyclic torus determinant is the finite norm to
$C_{Q-\epsilon}$, which is surjective. Thus determinant can be
corrected entirely in the moving central torus, proving both
normalizer factorizations in \eqref{u-type_a_proper_d_levi_normalizers-eq-4}. Algebraically the centre of
$\mathbf C$ is given by
\[
       t_1\cdots t_{we}a^r=1
\]
in $\mathbb G_m^{we+1}$ if $r>0$; one exponent is one, so this
kernel is connected. The same statement for $r=0$ is the product-one
torus. The quotient
$\widetilde{\mathbf C}/(\mathbf C Z(\widetilde{\mathbf C}))$ has
no rational obstruction by Lang on that connected centre. This
proves the first equality in \eqref{u-type_a_proper_d_levi_normalizers-eq-4}; it can also be checked directly
using the moving norm to correct a chosen determinant.
\end{proof}

\paragraph{Monomial part and actual periods.}
Let $V_e$ be the determinant-one moving monomial centralizer of $v$
and $H_e=V_e\cap T$. The explicit calculation has
\begin{equation}
 V_eC=N,\quad V_e\cap C=H_e,\quad [V_e,G_2]=1,\qquad
                    V_e/H_e=C_e\wr S_w.                        \label{u-type_a_proper_d_levi_normalizers-eq-5}
\end{equation}
For even $e$, $V_e=C_{2e}\wr S_w$ and $H_e=(C_2)^w$.
For odd $e$, use
$\widetilde V_e=(C_2\times C_e)\wr S_w$ and
\begin{equation}
 V_e=\ker\{(x,\pi)\mapsto\beta(x)\operatorname{sgn}(\pi)\},
 \qquad H_e=(C_2)^w\cap\ker\beta,                              \label{u-type_a_proper_d_levi_normalizers-eq-6}
\end{equation}
where $\beta$ is faithful on each $C_2$ coordinate and trivial
on each $C_e$ coordinate. These formulas involve only $we$,
not $r$. The canonical extensions of the two $C_2$ characters to
$C_{2e}$, and the two-color extensions in \eqref{u-type_a_proper_d_levi_normalizers-eq-6}, prove maximal
extendibility for $H_e\lhd V_e$. In \eqref{u-type_a_proper_d_levi_normalizers-eq-6}, multiplying by $\beta$
interchanges the two colors and the two extensions; hence its
restriction is invariant on the index-two stabilizer, where cyclic
Clifford theory finishes the extension. This is the full mechanism,
not a claim that every restriction is invariant automatically.

Use the primary finite free-operator overgroup with field order a
multiple of $2^{n+1}n!h$, and a separate inverse-transpose involution.
Call it $E_0$, and write $\widehat F_1$ for its defining Frobenius
operator. The operators fix $v,V_e,H_e$ pointwise. The central word
\begin{equation}
                         v\widehat F_1                         \label{u-type_a_proper_d_levi_normalizers-eq-7}
\end{equation}
acts trivially on the connected fixed-point group. Throughout the
construction the chosen extension has \eqref{u-type_a_proper_d_levi_normalizers-eq-7} in its kernel; this is
the actual quotient relation, not a raw field order declaration.

\begin{lemma}[Source extensions with arbitrary residual character]\label{result-type_a_proper_d_levi_normalizers-e5ff03c851}
There is an $N\rtimes E_0$-equivariant extension map
$\Lambda$ for $C\lhd N$. For every $\xi\in\Irr(C)$ its value
extends to $(N\rtimes E_0)_\xi$, with \eqref{u-type_a_proper_d_levi_normalizers-eq-7} in the kernel.
\end{lemma}
\begin{proof}
Put $T_1=T_{moving}\cap SL_{we}$, embedded with residual identity.
Then $C/(T_1\times G_2)$ is cyclic, its coordinate being residual
determinant. The moving norm in \eqref{u-type_a_proper_d_levi_normalizers-eq-4} shows that $C$ induces on
$G_2$ the same diagonal automorphisms as $GL_r^\epsilon(Q)$.
For the primary pinned convention, global Theorem 4.1 supplies a
representative $\theta$ of each such orbit. The present physical
$F_1$ uses raw inverse transpose, so its actual representative and
genuine graph--field inertia extension use
Section~\ref{construction-pinned_raw_type_a_finite_module_transport}.
Pull the desired residual $GL_r$ character to the primary form,
choose its multiplicity-one GGGR module by Theorem 4.4, and transport
that module with the explicit crossed field correction and
central-isotypic normalization. It has raw $P^{2h}=1$,
$\gamma_0=P^h$ in unitary form, or commuting raw graph of square
one and $P^h=1$ in split form. Proposition 4.5 now supplies the
same good residual origin and split stabilizer on the actual raw
upper group. This finite argument is valid for every residual
rank $r$, including $r\ge e$; for $r\le1$ the derived factor is trivial.

Choose a constituent $\xi_0=\lambda\otimes\theta$ of
$\xi|_{T_1\times G_2}$ with this $\theta$. Since the quotient is
cyclic, there is an extension $\widetilde\xi_0$ on $C_{\xi_0}$
such that
\begin{equation}
             \xi=\operatorname{Ind}_{C_{\xi_0}}^C
                                     \widetilde\xi_0.           \label{u-type_a_proper_d_levi_normalizers-eq-8}
\end{equation}
The good residual stabilizer and \eqref{u-type_a_proper_d_levi_normalizers-eq-5} give
\begin{equation}
 (NE_0)_{\widetilde\xi_0}
        =C_{\widetilde\xi_0}(V_eE_0)_{\widetilde\xi_0},
 \qquad (NE_0)_\xi=C(NE_0)_{\widetilde\xi_0}.                  \label{u-type_a_proper_d_levi_normalizers-eq-9}
\end{equation}
These equalities follow by first projecting to the residual
$GL_r/SL_r$ orbit and using its good origin, then to moving
coordinates; they impose no residual rank bound.

Let $\lambda_0=\lambda|_{H_e}$. Extend it to $(V_e)_{\lambda_0}$
using \eqref{u-type_a_proper_d_levi_normalizers-eq-5}--\eqref{u-type_a_proper_d_levi_normalizers-eq-6}, and tensor with a genuine extension of $\theta$.
Because $E_0$ commutes with $V_e$ and $G_2$ is disjoint from the
moving coordinates, this gives a genuine representation of the
relevant $(V_e\times G_2)E_0$ stabilizer $I_0$ before normalizing
its central word $k_0=v\widehat F_1$. The word, rather than $v$
or $\widehat F_1$ separately, necessarily belongs to $I_0$.
It is central and acts on the irreducible source module as a
scalar $\kappa_0$. Since $v$ commutes with $\widehat F_1$ and
$\operatorname{ord}(v)\mid\operatorname{ord}(\widehat F_1)$,
the projection $\langle k_0\rangle\longrightarrow E_0$ is
injective and maps $k_0$ to $\widehat F_1$. Consequently the
character taking $\widehat F_1$ to $\kappa_0^{-1}$ on this cyclic
subgroup extends to the abelian image of $I_0$ in $E_0$.
Twisting the genuine representation by that linear character makes
$k_0$ act as one. This uses no operator outside the source inertia
and works also when $\widehat F_1$ is a mixed graph--field word.

The intersection with $C_{\widetilde\xi_0}$ is precisely
$H_e\times G_2$, where restriction of $\widetilde\xi_0$ is the
irreducible $\lambda_0\otimes\theta$. The elementary gluing
lemma for $Y U=X$ with irreducible restriction (CS Lemma 5.8(a))
therefore glues the two genuine representations. Inducing along
\eqref{u-type_a_proper_d_levi_normalizers-eq-9} extends \eqref{u-type_a_proper_d_levi_normalizers-eq-8} to $(NE_0)_\xi$. Restrict to $N_\xi$ and choose
orbit representatives to obtain $\Lambda$. Since \eqref{u-type_a_proper_d_levi_normalizers-eq-7} is central,
it remains in the kernel through induction. Every finite step uses
the actual groups in \eqref{u-type_a_proper_d_levi_normalizers-eq-2}--\eqref{u-type_a_proper_d_levi_normalizers-eq-6}, not the inequality $r<e$.
\end{proof}

\paragraph{The precise finite colored-wreath input.}
For $\widetilde\xi\in\Irr(\widetilde C)$ above $\xi$, put
$W=N/C$, $W_\xi=N_\xi/C$, $W_{\widetilde\xi}=N_{\widetilde\xi}/C$.
The lower group has form
\begin{equation}
                   W_{\widetilde\xi}
                        =\prod_j(C_{e_j}\wr S_{w_j}),
                   \qquad e_j\mid e.                           \label{u-type_a_proper_d_levi_normalizers-eq-10}
\end{equation}
This follows by grouping the moving torus characters into their
cyclic-rotation orbits. The residual $GL_r$ character is acted on
trivially by $W$, so it introduces no extra factor in \eqref{u-type_a_proper_d_levi_normalizers-eq-10}.
The quotient $W_\xi/W_{\widetilde\xi}$ is cyclic, obtained from
the determinant-linear selftwists of $\widetilde\xi$.

Here is the actual finite conclusion used from the proof of
CS Proposition 5.12. For $\eta_0\in\Irr(W_{\widetilde\xi})$ and
$K=N_W(W_\xi)\cap N_W(W_{\widetilde\xi})$, one can choose
$\eta\in\Irr(W_\xi\mid\eta_0)$ such that
\begin{equation}
 \eta^K\cap\Irr(W_\xi\mid\eta_0)=\{\eta\},\qquad
 \eta\text{ extends to }K_\eta\times E_0,
                  \quad v\widehat F_1\in\ker\widehat\eta.      \label{u-type_a_proper_d_levi_normalizers-eq-11}
\end{equation}
Here is the full finite construction, including its normalizer
invariance. Write $\widehat Z=(C_e)^w$, $Z=\widehat Z\cap
W_{\widetilde\xi}$ and choose
$\nu=\nu_1\otimes\cdots\otimes\nu_w\in\Irr(Z\mid\eta_0)$.
For each divisor $a\mid e$ choose one extension map
$\Pi_a:\Irr(C_a)\to\Irr(C_e)$ and use the same map at every
coordinate with subgroup $C_a$. This defines
$\widehat\nu\in\Irr(\widehat Z)$ with
\begin{equation}
                         K_\nu=K_{\widehat\nu}.                 \label{u-type_a_proper_d_levi_normalizers-eq-15}
\end{equation}
Indeed, conjugation inside $C_e\wr S_w$ acts on its base characters
only by place permutation; a member of $K$ can exchange two base
coordinates only if their subgroups $C_a$ agree. Thus no outer
color-unit automorphism has been added in \eqref{u-type_a_proper_d_levi_normalizers-eq-15}.

Let $S_\nu$ be the place-permutation subgroup of
$(W_{\widetilde\xi})_\nu=Z\rtimes S_\nu$. The tensor
extension $\widetilde\nu$ acts as one on place permutations.
There is $\kappa\in\Irr(S_\nu)$ such that
\[
 \eta_0=\operatorname{Ind}_{Z S_\nu}^{W_{\widetilde\xi}}
                                     (\widetilde\nu\kappa).
\]
Put $A=\widehat ZW_{\widetilde\xi}$ and extend $\widehat\nu$
to $\widehat ZS_\nu$ by the same tensor rule, while inflating
$\kappa$ trivially on $\widehat Z$. Define
\begin{equation}
 \alpha_0=\operatorname{Ind}_{\widehat ZS_\nu}^{A}
                                  (\widehat\nu\kappa),\qquad
                  \widehat K=N_W(A).                            \label{u-type_a_proper_d_levi_normalizers-eq-16}
\end{equation}
By \eqref{u-type_a_proper_d_levi_normalizers-eq-15}, the inertia of $\widehat\nu$ in $A$ is precisely
$\widehat ZS_\nu$; hence $\alpha_0$ is irreducible. Mackey's
formula, using $A=\widehat ZW_{\widetilde\xi}$, gives
$\alpha_0|_{W_{\widetilde\xi}}=\eta_0$. Moreover
\begin{equation}
                        K_{\eta_0}\le\widehat K_{\alpha_0}.    \label{u-type_a_proper_d_levi_normalizers-eq-17}
\end{equation}
To check \eqref{u-type_a_proper_d_levi_normalizers-eq-17}, adjust an element stabilizing $\eta_0$ by an
element of $W_{\widetilde\xi}$ until it stabilizes $\nu$.
It then stabilizes $\widehat\nu$ by \eqref{u-type_a_proper_d_levi_normalizers-eq-15}, and it stabilizes the
corresponding $S_\nu$ character $\kappa$ by the unique Clifford
correspondence. This fixes \eqref{u-type_a_proper_d_levi_normalizers-eq-16}.

Both $A$ and $\widehat K$ are full cyclic-base groups with Young
place-permutation groups, where the latter may exchange equal-sized
Young factors. An irreducible extends to its inertia in this
normalizer by tensor-place permutation on equal character factors;
the elementary wreath-product construction supplies
$\phi\in\Irr(\widehat K_{\alpha_0})$ extending $\alpha_0$.
This is the ordinary wreath step used in the primary proof
\cite[Section~4.3]{JK}. Set
\begin{equation}
 I=(W_\xi)_{\eta_0},\qquad
             \eta=\operatorname{Ind}_{I}^{W_\xi}(\phi|_I).       \label{u-type_a_proper_d_levi_normalizers-eq-18}
\end{equation}
Since $W_{\widetilde\xi}\lhd W_\xi$ and $\phi|_{W_{\widetilde\xi}}
=\eta_0$, this is irreducible. If $x\in K$ carries $\eta$ to
another constituent above $\eta_0$, Clifford theory permits
multiplying $x$ by $W_\xi$ to arrange $x\in K_{\eta_0}$.
By \eqref{u-type_a_proper_d_levi_normalizers-eq-17}, conjugation by such $x$ fixes $\phi|_I$, so it fixes
\eqref{u-type_a_proper_d_levi_normalizers-eq-18}. This proves the first assertion in \eqref{u-type_a_proper_d_levi_normalizers-eq-11}.
It also proves $K_\eta=W_\xi K_{\eta_0}$. Therefore
\begin{equation}
       \operatorname{Ind}_{K_{\eta_0}}^{K_\eta}
                                      (\phi|_{K_{\eta_0}})      \label{u-type_a_proper_d_levi_normalizers-eq-19}
\end{equation}
is a genuine extension of $\eta$: restriction to $W_\xi$ is \eqref{u-type_a_proper_d_levi_normalizers-eq-18}
by one-double-coset Mackey. The $E_0$ operators act trivially on
$W$ in this monomial model. Tensor \eqref{u-type_a_proper_d_levi_normalizers-eq-19} with a linear character
of their abelian group to kill the scalar of $v\widehat F_1$,
using the injective projection of its cyclic group, as in the
source step. Every group and character in \eqref{u-type_a_proper_d_levi_normalizers-eq-15}--\eqref{u-type_a_proper_d_levi_normalizers-eq-19} is in
\eqref{u-type_a_proper_d_levi_normalizers-eq-10} and the moving $C_e\wr S_w$; $r$ is absent.

\begin{theorem}[Good normalizer origin, arbitrary residual rank]\label{result-type_a_proper_d_levi_normalizers-57c057fe07}
Every $\widetilde\psi\in\Irr(\widetilde N)$ has a constituent
$\psi\in\Irr(N\mid\widetilde\psi)$ such that
\begin{equation}
  (\widetilde N\rtimes E_0)_\psi
             =\widetilde N_\psi\rtimes(E_0)_\psi,
 \qquad \psi\text{ extends to }N\rtimes(E_0)_\psi,
                   \quad v\widehat F_1\in\ker\widehat\psi.      \label{u-type_a_proper_d_levi_normalizers-eq-12}
\end{equation}
This applies to the canonical unipotent $d$-Levi normalizer with
any $e$-core residual rank $r$, including $r\ge e$.
\end{theorem}
\begin{proof}
The extension map parametrizes normalizer irreducibles by
\begin{equation}
               \psi_{\xi,\eta}
                  =\operatorname{Ind}_{N_\xi}^N
                                      (\Lambda(\xi)\eta).      \label{u-type_a_proper_d_levi_normalizers-eq-13}
\end{equation}
For $t\in\widetilde T$, source restriction is unchanged by \eqref{u-type_a_proper_d_levi_normalizers-eq-4},
and $\Lambda(\xi)^t=\Lambda(\xi)\nu_t$, where $\nu_t$ is a
linear character whose kernel is $W_{\widetilde\xi}$. Thus
diagonal constituents of $\widetilde\psi$ correspond exactly
to the characters above $\eta_0$ in \eqref{u-type_a_proper_d_levi_normalizers-eq-11}. Choose its $\eta$.

If $nte$ stabilizes \eqref{u-type_a_proper_d_levi_normalizers-eq-13}, first conjugate in $N$ to arrange that
it fixes $\xi$. Its Weyl element $w=nC$ then normalizes both
$W_\xi$ and $W_{\widetilde\xi}$: twists extending from determinant
are $\widetilde N$-invariant, and $t,e$ act trivially on the
abstract quotient $W$ in the monomial model. The character
equation is
\begin{equation}
                         \eta=\eta^w\nu_t.                    \label{u-type_a_proper_d_levi_normalizers-eq-14}
\end{equation}
The first property in \eqref{u-type_a_proper_d_levi_normalizers-eq-11} implies $\eta^w=\eta=\eta\nu_t$.
Hence $t$ fixes \eqref{u-type_a_proper_d_levi_normalizers-eq-13}, and the remaining field--graph part fixes
it separately, proving the stabilizer decomposition.

For extension, let $I$ be the inertia of $\Lambda(\xi)\eta$
inside $(N E_0)_\xi$. It satisfies $(N E_0)_\psi=N I$.
The source lemma gives a genuine extension of $\Lambda(\xi)$
on this inertia. Since $I/C\le K_\eta\times E_0$, \eqref{u-type_a_proper_d_levi_normalizers-eq-11} gives
a genuine extension of $\eta$ there. Tensor and induce from
$I$ to $(NE_0)_\psi$; by Clifford theory the result restricts
to \eqref{u-type_a_proper_d_levi_normalizers-eq-13} irreducibly. Both factors kill \eqref{u-type_a_proper_d_levi_normalizers-eq-7}, so the induced
representation kills the actual defining word. This proves \eqref{u-type_a_proper_d_levi_normalizers-eq-12}.
\end{proof}

\begin{proposition}[Regular extension map, arbitrary residual rank]\label{result-type_a_proper_d_levi_normalizers-5ce5956b4f}
The actual $\widetilde C\lhd\widetilde N$ in \eqref{u-type_a_proper_d_levi_normalizers-eq-3}--\eqref{u-type_a_proper_d_levi_normalizers-eq-4} has an
$\widetilde N E_0$-equivariant extension map $\widetilde\Lambda$
on all $\Irr(\widetilde C)$ such that
\begin{equation}
 \widetilde\Lambda(\widetilde\xi\rho)
      =\widetilde\Lambda(\widetilde\xi)\rho
 \quad\text{for every }\rho\in\Lin(\widetilde N/N),             \label{u-type_a_proper_d_levi_normalizers-eq-20}
\end{equation}
with the indicated restrictions on its source and inertia.
Its equivariance transports through the same actual quotient by \eqref{u-type_a_proper_d_levi_normalizers-eq-7}.
\end{proposition}
\begin{proof}
Equation \eqref{u-type_a_proper_d_levi_normalizers-eq-4} says that $\widetilde C$ is the product of $C$ and
its centralizer. Since $\widetilde C/C$ is cyclic, every
$\widetilde\xi\in\Irr(\widetilde C)$ restricts irreducibly to
$C$: the centralizer acts by scalars on that irreducible module,
and cyclic Clifford extension gives the full representation.
Write $\xi=\widetilde\xi|_C$. The irreducible gluing lemma for
$\widetilde N_{\widetilde\xi}=\widetilde C N_{\widetilde\xi}$
glues the restriction of $\Lambda(\xi)$ with the actual source
representation $\widetilde\xi$. Its uniqueness gives covariance
under $N E_0$; covariance under $\widetilde C$ follows because
the value is a character on a group containing $\widetilde C$.
For $\rho$ in \eqref{u-type_a_proper_d_levi_normalizers-eq-20}, source restriction to $C$ is unchanged,
so uniqueness of the same glued representation gives \eqref{u-type_a_proper_d_levi_normalizers-eq-20}
exactly. This is a finite extension map and an equivariance
assertion, not a claim that every value extends to the full
$\widetilde N E_0$ source inertia. The word \eqref{u-type_a_proper_d_levi_normalizers-eq-7} acts identically
on the finite $\widetilde N$ and $\widetilde C$; hence the
equivariance descends through its actual quotient and Lang
transport. This is the actual finite proof mechanism of
\cite[Corollary~5.14]{CS13A}; each of its hypotheses is \eqref{u-type_a_proper_d_levi_normalizers-eq-4} or the source
lemma, both already established for arbitrary $r$.
\end{proof}

\paragraph{Determinant-square normalizer and transport.}
Apply the fibre-transfer lemma in
Section~\ref{construction-determinant_square_type_a_factors} with
$S_0=N$, $Y_0=\widetilde N$ and the group in \eqref{u-type_a_proper_d_levi_normalizers-eq-12}.
It yields good origins for the determinant-square normalizer
\[
 R_0=\{(x,z)\in\widetilde N\times C_{Q-\epsilon}:\det x=z^2\}.
\]
Its induced representations kill the same central word \eqref{u-type_a_proper_d_levi_normalizers-eq-7}.
The primary Lang transport uses a point in $SL_n$ because
$v\in SL_n$. Thus it transports the determinant-cover coordinate
without an added nonsquare diagonal bit. The transported field
operator is the actual inner-$SL_n$ corrected field companion;
one does not identify it with a raw field operator on the
$S_d$-adapted coordinates. Quotienting by \eqref{u-type_a_proper_d_levi_normalizers-eq-7} gives the genuine
original finite normalizer upper group.

This provides the local good-origin input. A blockwise regular
correspondence, compatibility with the global and local Brauer
covering blocks, and any common residual Spin central fibre remain
separate steps; no theorem-strength compatibility is included
in \eqref{u-type_a_proper_d_levi_normalizers-eq-12}.

\endgroup

\subsection{Unipotent height-zero source labels}\label{construction-type_a_regular_block_map_prime_three}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi

The purpose is the regular $GL/GU$ input to a determinant-square
factor criterion. The regular character map is separated from its
descent to a Spin Levi and from a mixed diagonal--field character
triple. In particular no complete $SL_n$ result at $\ell=3$ is
invoked. The ordinary background inputs are connected-centre Jordan
decomposition, Cabanes--Enguehard unipotent block classification,
Fong--Srinivasan type-$A$ core/quotient labels, and the global/local
Bonnaf\'e--Rouquier equivalences for a full dual-centralizer Levi.
For the equivariant degree formula one can use the published
Rossi Lemmas 3.5--3.6 in
\cite[Lemmas~3.5--3.6]{Rossi25}. Their only
relevant hypothesis is connected centre and simple derived type
different from $E_6,E_7,E_8$; there is no $\ell\ge5$ restriction.

\begin{lemma}[Unipotent height-zero source labels]\label{result-type_a_regular_block_map_prime_three-b4c2723a85}
Let $Y=GL_n^\epsilon(Q)$ and $\ell\ne p$ be odd, in particular
$\ell=3$. Let $B$ be its unipotent block with unipotent cyclotomic
cuspidal source $(L,\lambda)$, and put $N=N_Y(L)$ and
$c=b_L(\lambda)$. For every $\chi\in\Irr_0(B)$ there are
\begin{equation}
 t\in Z(L^*)^F_\ell,\qquad \theta_t=\lambda\xi_t\in\Irr(c),
 \qquad \eta\in\Irr(W_Y(L,\theta_t)),                          \label{u-type_a_regular_block_map_prime_three-eq-1}
\end{equation}
such that $\chi=I^Y_{(L,\theta_t)}(\eta)$. The labels are unique
up to $N$ conjugation when the source inside the connected
centralizer of $t$ is included.
\end{lemma}
\begin{proof}
All odd nondefining primes are good for $GL/GU$, the component group
of its algebraic centre is trivial, and its derived group is simply
connected. Thus the supplied RSF2602 \cite[Lemma~7.17]{RSF}, with
disconnected quotient equal to one, applies. It identifies every
height-zero character using an ordinary character of the actual
central-defect source block $c$. Its proof forces the defect group
of the $t$ centralizer block to equal that of $B$, then identifies
their characteristic maximal normal abelian subgroup and hence
their cyclotomic Levi. Consequently the original source is retained
and $t\in Z(L^*)_\ell$, giving \eqref{u-type_a_regular_block_map_prime_three-eq-1}. The characters of $c$ are
exactly $\lambda\xi_t$.

For uniqueness, use the type-$A$ core/quotient construction inside
the connected dual centralizer of $t$. The retained core is the
original core of $\lambda$, and the partitions on each rational
nonzero eigenpacket and the zero packet are the relative label
$\eta$. A conjugation matching two such centralizer characters
matches their unique retained cyclotomic source. It can therefore
be adjusted inside that centralizer to normalize the source Levi;
the resulting conjugator lies in $N$. This is also the usual
Fong--Srinivasan core/quotient uniqueness certificate, not a
character-count argument.
\end{proof}

\begin{proposition}[Regular unipotent-block map]\label{result-type_a_regular_block_map_prime_three-792083f3ee}
Let $\widetilde\Lambda$ be the actual regular extension map for
$L\lhd N$ obtained in
Section~\ref{construction-type_a_proper_d_levi_normalizers}. Then
\begin{equation}
 \Omega^u_Y\!\left(I^Y_{(L,\theta_t)}(\eta)\right)
       =\operatorname{Ind}_{N_{\theta_t}}^N
                             (\widetilde\Lambda(\theta_t)\eta)
                                                                  \label{u-type_a_regular_block_map_prime_three-eq-2}
\end{equation}
is a height-preserving bijection from $\Irr_0(B)$ to the
height-zero characters of the unique block $b=c^N$ covering $c$.
It is equivariant under the actual source normalizer automorphisms,
preserves central characters, and commutes with determinant-linear
twists whenever source/block orbits are transported with those twists.
\end{proposition}
\begin{proof}
The source-label lemma and Rossi Lemma 3.5 give the global side of
\eqref{u-type_a_regular_block_map_prime_three-eq-2}; ordinary Clifford theory with the genuine extension map gives
the local side, with exactly the same source orbits. The uniqueness
of the block covering $c$ is Navarro Corollary 9.21, using
$C_Y(Z(L)_\ell)=L$. This is precisely the source-block application
spelled out in RSF2602 \cite[Lemma~7.8]{RSF}; it includes
$\ell=3$ for type $A$. Thus every right-hand-side character is
in $b$, and every character of $b$ lies over an ordinary character
of $c$ and has that Clifford form.

Rossi Lemma 3.6 gives
\begin{equation}
 \chi(1)_\ell
   =|Y:N_{\theta_t}|_\ell\,\theta_t(1)_\ell\,\eta(1)_\ell,
 \qquad
 \Omega_Y^u(\chi)(1)_\ell
   =|N:N_{\theta_t}|_\ell\,\theta_t(1)_\ell\,\eta(1)_\ell.
                                                                  \label{u-type_a_regular_block_map_prime_three-eq-3}
\end{equation}
The two blocks have the same defect group $D$, so \eqref{u-type_a_regular_block_map_prime_three-eq-3} gives equal
heights. Source equivariance of the actual extension map and Rossi
Lemma 3.5 prove automorphism covariance. Deligne--Lusztig induction
and ordinary induction carry the same source value on $Z(Y)$,
proving the central-character assertion. Central dual multiplication
corresponds to determinant twisting on both sides; the strict
linear covariance of the regular extension map and connected-centre
Jordan decomposition prove the last assertion.
\end{proof}

\paragraph{The characteristic subgroup at three.}
In a unipotent factor the defect group is the full toral wreath
\begin{equation}
                       D=Q\rtimes P,
                 Q=(C_{\ell^a})^w,
                 P\in\operatorname{Syl}_\ell(S_w).              \label{u-type_a_regular_block_map_prime_three-eq-4}
\end{equation}
If an abelian normal subgroup $A\lhd D$ has a nontrivial
permutation image $u$, then normality gives
$(u-1)Q\le A\cap Q$ and commutativity gives $(u-1)^2Q=0$.
For a moved coordinate $e_i$ in a permutation cycle of odd length
at least three, its second difference has nonzero coordinate
coefficients $1,-2,1$, including at $\ell=3$. This contradiction
proves that every abelian normal subgroup lies in $Q$. Hence $Q$
is characteristic and is the unique maximal normal abelian
subgroup. The product version is identical by projecting to each
factor. Central $ell$ factors are already part of the full toral
base. This proves the exact structural input needed by the local
BR theorem; an $\ell\ge5$ Cabanes-group theorem is not substituted.

\paragraph{Arbitrary regular blocks and the changed field parameter.}
For an arbitrary block of $GL_n^\epsilon(Q)$ let $s$ be its
canonical dual $\ell'$ semisimple element. Its full algebraic
centralizer is connected and is an actual rational Levi
$K^*=C_{Y^*}(s)$, whose finite factors have form
\begin{equation}
                       GL_{m_i}^{\epsilon_i}(Q_i),
                   Q_i=Q^{a_i}\text{ (with the actual reciprocal
                   packet convention)},                         \label{u-type_a_regular_block_map_prime_three-eq-5}
\end{equation}
and the factor parameter is
\begin{equation}
                         e_i=\operatorname{ord}_\ell
                                             (\epsilon_iQ_i).    \label{u-type_a_regular_block_map_prime_three-eq-6}
\end{equation}
Each corresponding factor block is a central linear twist of a
unipotent block. Apply \eqref{u-type_a_regular_block_map_prime_three-eq-2} to those actual factors and tensor the
maps, including place permutation of identical rational factors.
The toral base of \eqref{u-type_a_regular_block_map_prime_three-eq-4}, with the parameters \eqref{u-type_a_regular_block_map_prime_three-eq-5}--\eqref{u-type_a_regular_block_map_prime_three-eq-6}, is the
characteristic $Q$ in their common defect group.

The global BR character correspondence and its local counterpart
at $Q$ give the composition
\begin{equation}
 \Irr_0(B_Y)\ \xrightarrow{{}^*R}\ \Irr_0(B_K)
 \ \xrightarrow{\Omega^u_K}\ \Irr_0(b_{N_K(Q)})
 \ \xrightarrow{R_{\rm loc}}\ \Irr_0(b_{N_Y(Q)}).               \label{u-type_a_regular_block_map_prime_three-eq-7}
\end{equation}
The input of the local theorem is exactly the characteristic
subgroup $Q$ just proved in \eqref{u-type_a_regular_block_map_prime_three-eq-4}. The geometric BR theorem has no
$\ell\ge5$ hypothesis for these full-centralizer Levi data.
The local normalizer equivalence of \cite[Theorem~5.11]{RuhDerived}
allows a characteristic subgroup $Q\le D$; its underlying local
equivalence is constructed in Sections~5.1--5.2 of that reference.
The global and local maps carry corresponding Brauer subpairs,
so the final block in
\eqref{u-type_a_regular_block_map_prime_three-eq-7}
is the Brauer-correspondent block in $N_Y(Q)$. The degree formula,
equivalently the defect-preserving local equivalence, preserves
height zero.

Ordinary covariance of \eqref{u-type_a_regular_block_map_prime_three-eq-7} needs only the single-automorphism
naturality of the global and local BR character correspondences.
Here the full dual centralizer is contained in $K^*$, so the
BDR parabolic-independence hypotheses apply for every actual
field/graph companion. Central dual translation $s\mapsto sz$
has exactly the same centralizer, so linear twists do not change
the Levi. Determinant quotient grading on the Deligne--Lusztig
variety intertwines left/right determinant twists with strict
multiplication. Thus ordinary graph--field and determinant-linear
covariance extends over the block family in \eqref{u-type_a_regular_block_map_prime_three-eq-7}. A noncyclic
extended-Morita module is not needed merely to establish this
ordinary regular-map covariance.

One must not replace \eqref{u-type_a_regular_block_map_prime_three-eq-5}--\eqref{u-type_a_regular_block_map_prime_three-eq-6} by a central-defect $d$-pair in the
original ambient group. If $\ell\mid a_i$, LTE increases the
toral valuation by $v_\ell(a_i)$; the ambient cyclotomic source
can then have larger-than-central defect and its primitive
$\Phi_d$ lattice can fail to recover $C_Y(Q)$. The actual
factor field and the local BR map in \eqref{u-type_a_regular_block_map_prime_three-eq-7} retain this information.

\paragraph{Descent through the determinant fibre.}
For $X=Y\times C$, $R=\{(A,z):\det A=z^2\}$, set
$X_0=N_Y(Q)\times C$ and $R_0=X_0\cap R$. Tensor \eqref{u-type_a_regular_block_map_prime_three-eq-7} with
the identity on $\Irr(C)$ to obtain the regular input
$\Omega_X$. It commutes with every $\Lin(X/R)$ twist, since such
a twist is the simultaneous determinant twist on $Y$ and inverse
square twist on $C$. The determinant-cover note supplies actual
global good origins and the proper-normalizer note supplies local
ones on unipotent factor data. The effective diagonal quotient
is $C_2$ and field/graph acts trivially on it. The exact diagonal
correction therefore preserves genuine pure-inertia extensions at
any chosen diagonal point.

For the determinant fibre $R$, the inner block equations follow
from Lemma~\ref{result-determinant_cover_block_assembly-f57a577af1}.
Together with the common linear selftwists and semiratios supplied
by $\Omega_X$, they give the full relation through
Theorem~\ref{u-determinant_factor_finite_criterion_adversarial_audit-finite}.
Lemma~\ref{result-determinant_vector_original_strength_interface_audit-b3561e1fb1}
records that this relation includes every character above a matched
base character at every actual intermediate group. Its use in a
proper Spin Levi further requires the common central word and
normal-cover descent of
Theorem~\ref{result-proper_spin_levi_block_lift-26f6fe0f2e};
the determinant-factor correspondence alone does not perform that
central-product descent.

\endgroup

\subsection{Actual odd-order lift, heights, and normalizers}\label{construction-determinant_cover_block_assembly}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi

This construction assembles the finite determinant-cover input required by
the type-$D$ Levi reduction. The groups are actual type-$A$ factors
with a square-root determinant, not arbitrary $SL_n$ factors. It
uses the established source construction in
Section~\ref{construction-norm_packet_whittaker_normalizers}, the global
construction in Section~\ref{construction-determinant_square_type_a_factors},
and the regular height-zero map in
Section~\ref{construction-type_a_regular_block_map_prime_three}.
The three regular premises required by Ruhstorfer
arXiv:2010.04499, the proper-Levi theorem (Theorem 2.12),
are stated separately below. The factor itself need not be perfect
or a finite universal cover. Its ordinary full finite block-triple
criterion is therefore the standalone theorem in
Section~\ref{construction-determinant_factor_finite_criterion_adversarial_audit},
using associated cocycles on the actual upper group and the finite
KS/CS block correction. No Schur embedding over its automorphism
group or universal-cover standing hypothesis is imported.
This is not an assertion about a mixed residual type-$D$ fibre.

Let $Y=GL_n^\epsilon(Q)$, $Q=p^h$ odd, $\ell\ne p$ odd, and
\begin{equation}
 X=Y\times C_{Q-\epsilon},\qquad
 R=\{(A,z):\det A=z^2\},\qquad k=(I,-1).                      \label{u-determinant_cover_block_assembly-eq-1}
\end{equation}
Let $B$ be an $\ell$-block of $R$. Choose a covering block
$\widetilde B$ of $X$. Its $Y$ block has characteristic toral
subgroup $Q_Y$ in its defect group, as in the regular block note.
Use $Q_R$ for its unique odd-order lift to $R$.

\begin{lemma}[Actual odd-order lift, heights, and normalizers]\label{result-determinant_cover_block_assembly-7eca0730c2}
Matrix projection gives a canonical isomorphism from every
$\ell$-subgroup of $R$ to its image in $Y$. Conversely every
$\ell$-subgroup of $Y$ has a unique lift to $R$: its square-root
coordinate is the unique odd-order square root of its determinant.
In particular $D_R\cong D_Y$ and $Q_R\cong Q_Y$,
$Q_R$ is characteristic, and
\begin{equation}
\begin{aligned}
 X_0&=N_X(Q_R)=N_Y(Q_Y)\times C_{Q-\epsilon},\\
 R_0&=N_R(Q_R)=R\cap X_0,\qquad X_0/R_0\cong X/R.
\end{aligned}                                                   \label{u-determinant_cover_block_assembly-eq-2}
\end{equation}
Restriction of irreducible $X$ characters to $R$ preserves heights
in covering blocks, and the corresponding assertion holds in \eqref{u-determinant_cover_block_assembly-eq-2}.
\end{lemma}
\begin{proof}
The kernel $\langle k\rangle$ has order two. The image of every
odd-order element has determinant in the odd part of the cyclic
scalar group, on which squaring is bijective. Determinant is a
homomorphism, so these unique square roots give a homomorphic
lift on every $\ell$-subgroup, compatible with conjugation.
The characteristic assertion follows from the unique maximal
normal abelian toral subgroup in the regular defect group.
The same uniqueness proves the normalizer equalities. The signed
norm from a moving determinant cyclic group onto the base
determinant cyclic group is onto, including even packet lengths.
Thus the last quotient in \eqref{u-determinant_cover_block_assembly-eq-2} is the full cyclic scalar quotient.
Defect-zero rows may use
the identity normalizer instead.

Effective conjugation satisfies
\begin{equation}
                  |X:RZ(X)|\le2.                             \label{u-determinant_cover_block_assembly-eq-3}
\end{equation}
The cyclic quotient $X/R$ makes an irreducible restriction
multiplicity-free; \eqref{u-determinant_cover_block_assembly-eq-3} makes its
orbit degree ratio is prime to $\ell$. The $\ell$ part of
$X/R$ is represented by the central auxiliary scalar factor,
because the exponent two is invertible there. Hence covering
defect orders satisfy
$|D_X|_\ell=|D_R|_\ell|X:R|_\ell$. The degree ratio and
group-order ratio in the definition of height then cancel.
The local proof is identical, using \eqref{u-determinant_cover_block_assembly-eq-2}.
\end{proof}

\paragraph{Why the repeated moving source is regular.}
Let an original dual semisimple $\ell'$ eigenpacket have signed
degree $a$, put $x=\epsilon Q$,
$e=\operatorname{ord}_\ell(x)$ and $e_i=e/\gcd(e,a)$.
The corresponding moving natural space has dimension $a e_i$.
Its cyclic defect coordinate has depth
$A=v_\ell(x^e-1)+v_\ell(a)$. By the minimal-field lemma,
\begin{equation}
 b=e\ell^{v_\ell(a)},\qquad
 c=\frac{a e_i}{b}
    =\frac{a}{\gcd(e,a)\ell^{v_\ell(a)}},\qquad \ell\nmid c.   \label{u-determinant_cover_block_assembly-eq-4}
\end{equation}
The centralizer of this coordinate has factor
$GL_c^{\epsilon^b}(Q^b)$.

\begin{lemma}[Torus centralizer of the actual source label]\label{result-determinant_cover_block_assembly-01acd8e4ad}
On this $GL_c$ factor the original $\ell'$ label has full
degree $c$, and its connected dual centralizer is a torus.
Thus the source character is regular; all its central
$\ell$ twists are also regular. The zero-weight factor has
an arbitrary ordinary defect-zero source character.
\end{lemma}
\begin{proof}
The original label has minimal signed degree $a$. The defect
eigenvalue has minimal degree $b$. Their compositum has degree
\begin{equation}
 \operatorname{lcm}(a,b)
                  =\frac{ae}{\gcd(e,a)}=a e_i=bc.             \label{u-determinant_cover_block_assembly-eq-5}
\end{equation}
Thus over the defect-eigenvalue field its $\ell'$ label has
degree $c$. Its centralizer in the $c$-dimensional factor is
the one-dimensional extension-field torus. The corresponding
regular semisimple character is regular, since its Jordan
unipotent label is the Steinberg character of a torus. Multiplying
by a central semisimple $\ell$ label does not alter its root
centralizer. On the zero-weight space the actual block defect
has no noncentral part, so its source is defect zero. No claim
that this source is unipotent or regular is needed.
\end{proof}

Consequently the actual $C_Y(Q_Y)$ source is a product of
the repeated $GL_c(Q^b)$ regular sources and a residual ordinary
source. Its $R$ preimage has the one shared signed Norm root,
displayed in the multiple-packet paragraph of the
Whittaker-normalizer note. That note applies exactly
to every ordinary character of these central-defect source blocks.
It supplies local good origins and actual source/relative
extensions, including packet permutations and the period word.
This is a direct local proof; a regular BR character bijection
is not being used to infer local goodness.

\paragraph{Regular block map.}
Tensor the all-block regular map for $Y$ with the identity on the
auxiliary scalar factor:
\begin{equation}
 \widetilde\Omega:\Irr(X\mid\Irr_0(B))
             \longrightarrow\Irr(X_0\mid\Irr_0(b)),            \label{u-determinant_cover_block_assembly-eq-6}
\end{equation}
where $b$ is the Brauer-correspondent block of $R_0$.
The ordinary regular-map construction is source/relative-label
matching in each actual connected dual-centralizer $GL$ factor,
followed by global and local BR character maps. Its local theorem
uses the characteristic $Q_Y$, not a substituted ambient Sylow
torus. Corresponding Brauer subpairs show that each regular
covering block is sent to its actual $X_0$ correspondent. On
restriction to $R$, these regular covering blocks determine the
matching diagonal orbit of $B$ and $b$ by Harris--Kn\"orr
correspondence. The height assertion follows from the first lemma.

The map \eqref{u-determinant_cover_block_assembly-eq-6} is equivariant under all $\Lin(X/R)$ twists and
the actual normalizer graph--field operators, and preserves
central characters on $Z(X)$. Strict linear covariance is
retained on the source modules and on global/local BR
determinant-graded varieties. No extended BR module is used
merely for this ordinary character covariance.

\paragraph{Selecting the base-block map.}
The global determinant-cover GGGR argument uses the actual raw
finite source modules of
Section~\ref{construction-pinned_raw_type_a_finite_module_transport},
as now specified in Section~\ref{construction-determinant_square_type_a_factors}.
Its unitary $\phi=\operatorname{Int}(l)$ has determinant one and
extends to the common-root cover with its root coordinate unchanged;
the corrected raw field retains period $2h$ and raw graph $P^h$.
Odd/even original-packet isomorphisms carry that entire corrected
module and its field companions, rather than identifying the pinned
unitary form with the physical inverse-transpose form.
This GGGR argument gives good origins
in every diagonal orbit, and its explicit diagonal correction
gives globally good translates. The direct Whittaker-normalizer
argument does the same locally in the exact source family just
identified, at its selected origins. We do not assume that every
local diagonal translate independently has a genuine pure-inertia
extension.

The local good-source module is unchanged by central odd-order
twists, because these kill $S H$. Hence its selected canonical
$\ell'$ source $\lambda_0$ determines one source block $c_0$,
and all ordinary source labels above it are selected over that
same block. Here $Q_R$ is central in the source, $c_0$ has defect
$Q_R$, and $\lambda_0$ is its unique ordinary character killing
$Q_R$. The Brauer pair $(Q_R,c_0)$ determines a unique global
block $B_0$; Navarro's centralizer-block induction determines
its unique normalizer block $b_0$. Thus every local regular
orbit has its constructed good representative in $b_0$.

For completeness, the linear-twist assertion uses the actual
multiplicity $\ell\nmid c$ from \eqref{u-determinant_cover_block_assembly-eq-4}. The moving $SL_c$ centres
have $\ell'$ order, while the residual centre has $\ell'$ order
when $e\ne1$; when $e=1$ the unipotent residual core is empty.
Thus $Q_R\cap S=1$. Every central character of $Q_R$ extends
to an $\ell$-order linear character $\xi$ of the abelian group
$C/S$. Here the source regular group is
$\mathcal X=C_Y(Q_Y)\times C_{Q-\epsilon}$, rather than the
whole global $X$. Conjugation by $\mathcal X$ on $C/S$ is
trivial, and $\mathcal X/C$ is cyclic, so $\xi$ extends to
$\mathcal X$. Its $\ell'$ part can
be removed by a quotient-linear twist. Any ordinary character
of $c_0$ can now be twisted to kill $Q_R$, where it must equal
the unique defect-zero quotient character $\lambda_0$.
Hence it has form $\lambda_0\xi$. The character $\xi$ kills
$S H$, so the induced source module is unchanged and its
multiplicity-one selected constituent is exactly
$\lambda_0\xi$. Since an $\ell$-order linear character reduces
to the trivial modular character, these twists preserve $c_0$.

Let $D=X/RZ(X)$ and $J_B=D_{B_0}$. If $J_B<D$, then $D=C_2$
and every regular constituent orbit has exactly one constituent
in $B_0$. Select its globally good translate and match it to
the selected local good representative in $b_0$. If $J_B=D$,
both blocks are diagonal-stable, so the independently selected
global and local good representatives already belong to the
prescribed blocks. This selects matched good origins without
asserting goodness of arbitrary local diagonal translates.

Because the effective diagonal quotient in \eqref{u-determinant_cover_block_assembly-eq-3} is at most
$C_2$, its graph--field action is trivial. Good origins have
the full projection stabilizer of their regular/linear orbit.
Equality of regular linear selftwists under \eqref{u-determinant_cover_block_assembly-eq-6} identifies
their diagonal stabilizers; equality of regular semiratios
identifies their graph--field projection stabilizers. Thus the
matched good points have the same full stabilizers. The
semiratio requirement of the finite character-triple criterion
follows directly. Choose a regular character
$\widetilde\chi$ above the selected $\chi$, and set
$\widetilde\psi=\widetilde\Omega(\widetilde\chi)$. Their
Clifford correspondents $\chi_0,\psi_0$ on
$X_\chi,X_{0,\psi}$ are uniquely determined by the selected
constituents. If $m$ fixes both selected constituents, then
$\widetilde\chi^m$ and $\widetilde\chi$ share $\chi$.
The cyclic-quotient Clifford theorem therefore supplies
$\rho_m\in\Lin(X/R)$ with
\begin{equation}
 \widetilde\chi^m=\widetilde\chi\rho_m,
 \qquad
 \widetilde\psi^m=\widetilde\psi\rho_m|_{X_0}.             \label{u-determinant_cover_block_assembly-eq-7a}
\end{equation}
The second equality is precisely the linear and operator
equivariance of \eqref{u-determinant_cover_block_assembly-eq-6}, rather than an independently chosen local
extension normalization. Taking Clifford correspondents in \eqref{u-determinant_cover_block_assembly-eq-7a}
gives the identical semiratio on $\chi_0$ and $\psi_0$.
Their central values are equal by \eqref{u-determinant_cover_block_assembly-eq-6}. Thus the matched-semiratio
hypothesis of the standalone finite theorem is verified even though
the two good origins were selected independently.

Establish
the full block character-triple relation at those points by
the regular semiratios and the central certificate below.
Then transport that relation under diagonal pairs and
graph--field operators. This gives
\begin{equation}
 \Omega:\Irr_0(B)\longrightarrow\Irr_0(b),\qquad
 \widetilde\Omega(\Irr(X\mid\chi))
                       =\Irr(X_0\mid\Omega(\chi)).             \label{u-determinant_cover_block_assembly-eq-7}
\end{equation}
It is equivariant under the actual block and $Q$ normalizers.
The transported character-triple relation gives the conditional
extension assertion for every $\chi$ and every actual $H$:
the matched projective factor sets become coboundaries
simultaneously on $H$ and $N_H(Q_R)$. This conclusion uses the
common factor set, without an independent choice of a pure
extension at a diagonally translated local point.

\begin{lemma}[Central idempotent certificate for Clifford blocks]\label{result-determinant_cover_block_assembly-f57a577af1}
Let $\chi\in\Irr_0(B)$ and $\widetilde\chi\in\Irr(X\mid\chi)$.
Put $J=X_\chi$, and let $\chi_0$ be its Clifford correspondent.
For the local Clifford correspondent $\psi_0$ of
$\widetilde\Omega(\widetilde\chi)$, we have
\begin{equation}
                         \operatorname{bl}(\psi_0)^J
                                      =\operatorname{bl}(\chi_0).
                                                                  \label{u-determinant_cover_block_assembly-eq-8}
\end{equation}
This also holds on every intermediate subgroup between $R$ and $J$.
\end{lemma}
\begin{proof}
If $\chi$ is diagonally invariant, $J=X$ and \eqref{u-determinant_cover_block_assembly-eq-8} at $X$ is the
regular block correspondence proved in \eqref{u-determinant_cover_block_assembly-eq-6}.
The cyclic quotient makes $\widetilde\chi$ an extension of
$\chi$; the matched regular character is likewise an extension
of $\psi$. On every intermediate $R\le J'\le X$, these
restrictions are irreducible. Their blocks are therefore the
unique blocks covered by their respective regular blocks. The
Harris--Kn\"orr correspondence commutes with this restriction
along the normal abelian quotient. Equivalently, this is exactly
Ruhstorfer's \cite[Lemma~2.2]{Ruh20}, whose proof applies
to these finite groups: regular block matching at $X$ and
irreducible restriction give matching blocks at $J'$.
This proves the asserted intermediate condition in this case.
If its diagonal orbit has size two, \eqref{u-determinant_cover_block_assembly-eq-3} gives
\begin{equation}
                              J=R Z(X).                       \label{u-determinant_cover_block_assembly-eq-9}
\end{equation}
Since $X/R$ is cyclic, $\chi_0$ extends $\chi$ and is determined
over the central product \eqref{u-determinant_cover_block_assembly-eq-9} by a central character $\nu$ of
$Z(X)$. The map \eqref{u-determinant_cover_block_assembly-eq-6} preserves this same central character.
Equality of linear selftwists gives the same free diagonal
orbit locally, so its actual local inertia is
$X_{0,\Omega(\chi)}=R_0Z(X)$ and
$N_J(Q_R)=R_0Z(X)$, not an assumed subgroup of that central
extension. Thus the two comparisons use precisely corresponding
inertia groups.

Write $Z'=Z(X)_{\ell'}$ and
\begin{equation}
 e_\nu=\frac1{|Z'|}\sum_{z\in Z'}\nu(z)^{-1}z.              \label{u-determinant_cover_block_assembly-eq-10}
\end{equation}
In a central product $RZ(X)$ the covering block is uniquely
specified by its base block and the compatible central $\ell'$
character: it is the image of the tensor-product block
$e_B\otimes e_\nu$ under the central-product quotient. The
central $\ell$ part has just one block, so adds no choice.
The local block is specified in exactly the same way by
$(b,\nu)$. Because $Q_R$ centralizes $Z'$, its Brauer map
satisfies
\begin{equation}
                         \operatorname{Br}_{Q_R}(e_\nu)=e_\nu.
                                                                  \label{u-determinant_cover_block_assembly-eq-11}
\end{equation}
The correspondence between $B$ and $b$ therefore lifts to the
same primitive central idempotent \eqref{u-determinant_cover_block_assembly-eq-10}, proving \eqref{u-determinant_cover_block_assembly-eq-8}.
Every intermediate subgroup in \eqref{u-determinant_cover_block_assembly-eq-9} is again a central product
with a subgroup of $Z(X)$, so the same argument proves the
intermediate assertion. There is no assumption that diagonal
invariance of a block makes its relative Weyl groups equal.
\end{proof}

Equations \eqref{u-determinant_cover_block_assembly-eq-6}, \eqref{u-determinant_cover_block_assembly-eq-7}, and \eqref{u-determinant_cover_block_assembly-eq-8}, with the conditional extension from
the full relation below, give conditions (i), (ii), and (iii)
required by the proper-Levi reduction criterion, including the
Clifford-cover block condition rather than just $\ge_c$.
The standalone finite theorem just cited uses the matched regular
semiratios in \eqref{u-determinant_cover_block_assembly-eq-6}, the genuine pure-inertia extensions at the
selected points, and \eqref{u-determinant_cover_block_assembly-eq-8}. Its actual centralizer condition is a
separate matrix/root-coordinate calculation. On the efficient
upper $A=(XE)_\chi$, with regular inertia $T=X_\chi$, every
noncentral-defect row has
\[
                  C_A(R)\le Z(X)\le T.
\]
The regular central values therefore give all scalar comparisons;
this is input 4 of the finite criterion, not a consequence of the
genuine source extensions. The torus and small $GL_2(3)$/$GU_2(3)$
odd-nondefining rows use the full identity local group; no rank-one
graph-faithfulness assumption is made. The finite cocycle cover
embeds $R$ as $R\times1$, because its factor set is one whenever
either argument lies in $R$. Its KS/CS correction fixes the whole
regular inertia, supplies every outer intermediate block equation,
and hence leaves the prescribed regular map unchanged.
The construction transfers through any specified upper group
with the same action by the usual butterfly theorem.
This is an ordinary unquotiented factor relation. Descent through
the particular paired-vector kernel is proved separately in the
proper-Spin lift; arbitrary descent through
$\ker\chi\cap Z(R)$ is neither needed nor asserted.

This last conclusion is restricted to the actual determinant-cover
type-$A$ factor and its field--graph--diagonal upper action.
Tensoring and central-product gluing to residual Spin factors
must retain their independent central directions and is not
claimed by this construction.

\begin{proposition}[A single original Frobenius packet]\label{result-determinant_cover_block_assembly-5a0b4cc413}
Let an actual positive-coordinate Spin Levi packet have original
Frobenius length $a$ and matrix factor
$Y_a=GL_m^{\epsilon^a}(Q^a)$. Its finite square-root norm fibre is
\[
 R_a=\{(A,z):z^2=(\det A)^{S_a(\epsilon Q)},\quad
                         z\in C_{Q-\epsilon}\}.
\]
For odd $a$ the determinant-cover block map and all its
character-triple and Clifford-block conditions transport through
the exact isomorphism $R_{\rm big}\to R_a$ in the signed-Norm
lemma. For even $a$ the same block criterion is proved directly
for $H(Y_a)$ inside its cover $Y_a$, and then tensored with
the identity on the central $C_2$ factor in
$R_a\cong H(Y_a)\times C_2$. These statements retain the
specified actual field and graph operations and their periods.
\end{proposition}
\begin{proof}
For odd $a$, the map is $(A,u)\mapsto(A,u^{S_a(\epsilon Q)})$;
its kernel is trivial because $(-1)^{S_a}=(-1)^a=-1$.
For even $a$, the exact finite section is
\[
 (A,z)\longmapsto
     \bigl(A,z(\det A)^{-S_a(\epsilon Q)/2}\bigr).
\]
It is multiplicative on the determinant-square subgroup and
commutes with the displayed scalar-field and inverse-transpose
operators. Here is the full direct criterion for $H=H(Y_a)$,
rather than an appeal to descent of an arbitrary weak
character-triple relation through a central quotient.

Use the cover $Y_a/H=C_2$, whose field--graph action is trivial.
Inducing the genuine $SL$ GGGR module to $H$ gives the global
good origins by the same multiplicity-one argument. For the
local good-source construction take the value-$1$ isotypic
summand for the actual central kernel $k$ in the established
determinant-cover source module. Since every upper operator
fixes $k$, this summand and its actual finite relations descend
to the genuine $C_H(Q)$-source normalizer module. Source
induction and the relative-color proof then give the local
good origins. This quotient of a genuine module does not
assert a quotient theorem for a merely weak triple relation.

Moreover $H E$ is normal in $Y_a E$ because $E$ acts trivially
on $Y_a/H$. Thus conjugation by any $\delta\in Y_a$ transports
a genuine extension on $H E$ to a genuine extension for its
diagonal translate, with every actual finite relation retained.
Locally, $N_{H E}(Q)$ is normal in $N_{Y_a E}(Q)$; the same
statement applies to $\delta\in N_{Y_a}(Q)$. No root-coordinate
rescaling or independent raw field period is needed in this
direct $H$ argument.

Now use the regular map $\Omega_{Y_a}$. It is equivariant for
$\Lin(Y_a/H)$ and the actual companions, and preserves
$Z(Y_a)$ values. Heights are unchanged by the index-two
restriction. The effective diagonal quotient
$Y_a/H Z(Y_a)$ is at most $C_2$. The good-origin and semiratio
argument \eqref{u-determinant_cover_block_assembly-eq-7a} applies literally, while the inertia of a free
diagonal constituent is exactly $H Z(Y_a)$. The central-idempotent
argument \eqref{u-determinant_cover_block_assembly-eq-10}--\eqref{u-determinant_cover_block_assembly-eq-11} proves the Clifford-cover block condition
there, and the invariant-constituent case follows from
\cite[Lemma~2.2]{Ruh20}. These verify all five hypotheses of the
standalone finite criterion, including its explicit
$H$-centralizer calculation and the identity small-rank rows,
so it gives the full $\ge_b$ relation
and conditions (i)--(iii) of the reduction criterion for $H$.
Finally tensor the same character of the independent central
$C_2$ factor on both sides. The tensor factor is fixed by the
specified integer-power field and inversion operators, and it
has trivial defect at odd $\ell$; it preserves all three
conditions. This proves the actual even-packet assertion.

For a packet with one negative wrap, use instead the exact
equations $z^2=d^{S_a(Q)}$ and $z^{Q-1}=d^{-1}$ from the
negative-wrap lemma. Its even section is the same integer-power
section, and its odd isomorphism has the same formula. In
particular the true period is
$F_p^{ah}(A,z)=(A^{-T},z^{-1})$, not a discarded field identity.
After changing packet polarizations, transport the actual
companions by the same group isomorphism. The multiple-packet
source model retains the common root and common Lang word of
Proposition~\ref{result-common_norm_root_diagonal_transport-7b610f2eab}
and Proposition~\ref{result-negative_wrap_internal_norm_frame-eb1700a92b}.
No packet receives an independently chosen square root.
\end{proof}

\endgroup

\subsection{Actual Pin conjugation and companion transport}\label{construction-negative_wrap_internal_norm_frame}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi

The domain here is the source normalizer $N_Y(Q)$ inside
one actual $Y=GL_n^\epsilon(q)$ determinant-cover factor.
It is not the full signed Weyl normalizer in an ambient
orthogonal group. The rational rotation group is $C_b$,
including a unitary moving factor with odd $b$; no extra
$C_{2b}$ graph rotation is inserted into that inner group.
Original Frobenius packets are first retained by the exact
odd-packet Norm isomorphism or even-packet $H\times C_2$
section. The field parameter $q$ in this construction is that of the
actual factor, possibly the original field raised to its
original packet length. Thus a one-negative-wrap original
packet retains $F_p^{ah}=\gamma$, as in the exact Norm lemma.

The input physical frame is the determinant-one moving
frame of Section~\ref{construction-norm_packet_whittaker_normalizers}:
classes $(b_i,c_i,w_i)$, $w_i$ blocks of size $b_i c_i$,
one residual factor $GL_r$, and one shared determinant root.
Write its algebraic source as
\begin{equation}
 \mathbf C=\{((A_{i,t,j}),A_r,z):
   z^2=\det A_r\prod_{i,t,j}\det A_{i,t,j}\},
 \qquad 0\leq j<b_i.
                                                        \label{u-negative_wrap_internal_norm_frame-eq-1}
\end{equation}
Let $v_{i,t}$ be the standard determinant-one cycle,
$v_{i,t}^{b_i}=(-1)^{b_i-1}I_{b_i c_i}$, lifted to Spin
with root coordinate one. Put $v=\prod_{i,t}v_{i,t}$,
$\Gamma((A_j),z)=((A_j^{-T}),z^{-1})$, and
$F=v\Gamma^{(1-\epsilon)/2}F_q$.

\paragraph{A physical polarization with one root.}
For the unitary row put $\delta_j=j\pmod2$ on every moving
cycle and leave the residual factor unchanged. For the split
row put all $\delta_j=0$. Define
\begin{equation}
 \mathcal P((A_j),A_r,z)=
 \left((A_j^{(-T)^{\delta_j}}),A_r,
            z\prod_{i,t,j:\delta_j=1}(\det A_{i,t,j})^{-1}
                                                     \right).
                                                        \label{u-negative_wrap_internal_norm_frame-eq-2}
\end{equation}
The notation means ordinary matrix on an unflipped block and
inverse transpose on a flipped block. In particular \eqref{u-negative_wrap_internal_norm_frame-eq-2}
does not introduce a root coordinate per cycle.

\begin{lemma}[Actual Pin conjugation and companion transport]\label{result-negative_wrap_internal_norm_frame-e0f720fc5f}
The map \eqref{u-negative_wrap_internal_norm_frame-eq-2} is conjugation by an actual polarization element
$p$ in the algebraic Pin group. It restricts to an automorphism
of Spin, possibly the orthogonal graph automorphism. It
commutes with scalar $F_p$ and with global inverse transpose
as an automorphism. Consequently
\begin{equation}
 V'=pVp^{-1},\quad H'=pHp^{-1},\quad v'=pvp^{-1},\quad
 F'=\mathcal P F\mathcal P^{-1}
          =v'\Gamma^{(1-\epsilon)/2}F_q.                 \label{u-negative_wrap_internal_norm_frame-eq-3}
\end{equation}
The actual field and graph operators fix $V'$ pointwise.
\end{lemma}
\begin{proof}
On one hyperbolic coordinate, conjugation by the Pin lift
of the swap $e\leftrightarrow f$ induces inverse transpose
on its positive-coordinate block. The connected Spin
preimage forces its lift on the shared root to be
$z\mapsto z/\det A_j$: both sides lift the same orthogonal
action, and their possible difference is a morphism from
the connected preimage to $\mu_2$, hence trivial.
The product over the flipped blocks gives \eqref{u-negative_wrap_internal_norm_frame-eq-2}.

The swap vectors can be chosen over $\mathbb F_p$, with
normalizing square roots of $-1$ if necessary. Thus
$F_p(p)=\pm p$, and the central sign disappears in
conjugation. The global swap and a partial product of swap
vectors commute up to a central sign in Pin, so their
conjugations commute. In particular the same companions
fix $pwp^{-1}$ for every original physical $w\in V$.
No odd Pin generator is added as an element of the inner
normalizer: only the conjugates of the original Spin
elements are used.
\end{proof}

\paragraph{Explicit generators and root-coordinate updates.}
Suppress the packet indices on one cycle. The conjugation
action of $v'=pvp^{-1}$ on its source blocks is
\begin{equation}
 A_j\longleftarrow
       A_{j-1}^{(-T)^{\delta_j+\delta_{j-1}}},\qquad
 z\longleftarrow z\prod_{j:\delta_j\ne\delta_{j+1}}
                                           (\det A_j)^{-1},
                                                        \label{u-negative_wrap_internal_norm_frame-eq-4}
\end{equation}
where indices are modulo $b$ and the transpose exponent is
taken modulo two. Central scalar signs in the standard
determinant-one cycle do not change its conjugation on these
blocks. For unitary $b$ odd, the inverse-transpose edges of
$v'$ are all the nonwrap edges; for unitary $b$ even, they
are all edges. Combining \eqref{u-negative_wrap_internal_norm_frame-eq-4} with $\Gamma F_q$ gives
\begin{equation}
 A_j\longleftarrow A_{j-1}^{q}\quad(j>0),\qquad
 A_0\longleftarrow
 \begin{cases}
 A_{b-1}^{-Tq},&b\text{ odd},\\
 A_{b-1}^{q},&b\text{ even}.
 \end{cases}                                            \label{u-negative_wrap_internal_norm_frame-eq-5}
\end{equation}
Thus every negative wrap in this inner factor has odd moving
length. The even unitary lengths give positive cycles.

\begin{lemma}[Central powers and permutation phases]\label{result-negative_wrap_internal_norm_frame-8e43dc27be}
For unitary even $b$, the actual physical central power is
\begin{equation}
 (v')^b=\bigl((-I_c)_{j=0}^{b-1},
                         (-1)^{cb/2}\bigr).             \label{u-negative_wrap_internal_norm_frame-eq-6}
\end{equation}
For odd $b$, $(v')^b=1$. The groups $V',H'$ have precisely
the presentations of $V,H$ in the uniform frame, transported
by $p$; in particular $H'\leq Z(C')$ and
$C'\cap V'=H'$. The generator \eqref{u-negative_wrap_internal_norm_frame-eq-6} belongs to the derived
source $S'$ if and only if $c$ is even.

For a place permutation $\pi$ among equal cycles with $bc$
even, its actual transported lift differs from its original
positive-coordinate lift by
\begin{equation}
                         k^{m\operatorname{sgnbit}(\pi)},
             \qquad m=c\lfloor b/2\rfloor.              \label{u-negative_wrap_internal_norm_frame-eq-7}
\end{equation}
Here $k$ is the one common Spin kernel element. When $b,c$
are odd, use the original determinant-one signed-permutation
group $\ker(\beta\operatorname{sgn})$. Its transported
root phase is one, and its intersection $H'$ is the
even-sign subgroup, as before.
\end{lemma}
\begin{proof}
Equation \eqref{u-negative_wrap_internal_norm_frame-eq-6} is \eqref{u-negative_wrap_internal_norm_frame-eq-2} applied to the original $v^b$, not a
new choice of a lift. There are $b/2$ flipped $c$-blocks,
each of determinant $(-1)^c$. On the derived source every
block has determinant one and root coordinate one; hence
the intersection criterion is exactly $c$ even.
Odd $b$ gives identity before and after polarization.
All group intersections and relations transport by an
actual Pin conjugation.

For \eqref{u-negative_wrap_internal_norm_frame-eq-7}, the polarization product contains $m$ swap vectors
in each cycle. Interchanging two cycles interchanges two
such products and contributes $(-1)^{m^2}=(-1)^m$ in the
Clifford algebra. The sign of a general place permutation
gives \eqref{u-negative_wrap_internal_norm_frame-eq-7}. These phases are one common sign character,
so all symmetric-group relations remain exact. In the
$bc$ odd signed-permutation group the sign on the selected
swap vectors is $(-1)^{m(s+\operatorname{sgnbit}\pi)}$,
where $s$ is the number of negative packet signs. The
determinant-one condition makes the exponent even.
This also gives root value one on its even-sign intersection.
\end{proof}

\paragraph{The fixed common-root fibre.}
In the unitary row let $d_i$ be the determinant of the first
matrix in a moving cycle after polarization. It belongs
to $\mathbb F_{q^{b_i}}^\times$ for even $b_i$ and to
$\mu_{q^{b_i}+1}$ for odd $b_i$. The residual determinant
$d_r$ belongs to $\mu_{q+1}$. Put
\[
 D=d_r\prod_{i,t}d_{i,t}^{S_{b_i}(q)},\qquad
 N_-=d_r\prod_{i,t:\ b_i\text{ odd}}d_{i,t},\qquad
 S_b(q)=1+q+\cdots+q^{b-1}.
\]
The actual finite source is
\begin{equation}
                   C'=\{((A_i),A_r,u):
                      u^2=D,\quad u^{q-1}=N_-^{-1}\}.  \label{u-negative_wrap_internal_norm_frame-eq-8}
\end{equation}
The source first parameter $A_i$ is unchanged by \eqref{u-negative_wrap_internal_norm_frame-eq-2}, and
the root update from the old uniform fibre is explicitly
\begin{equation}
 u=z\prod_{i,t}d_{i,t}^{\sum_{j\text{ odd},\,j<b_i}q^j}.
                                                        \label{u-negative_wrap_internal_norm_frame-eq-9}
\end{equation}
This proves \eqref{u-negative_wrap_internal_norm_frame-eq-8} on the actual shared fibre. In split type
the corresponding formula is simply $u\in C_{q-1}$,
$u^2=D$, with all cycle factors split.

\paragraph{Both finite regular covers, kept distinct.}
On the algebraic regular cover $\mathbf X=\mathbf Y\times
\mathbb G_m$, put $t=D_{\mathrm{alg}}/u^2$. Lift partial
graph by $u\mapsto u/\det A_j$ as in \eqref{u-negative_wrap_internal_norm_frame-eq-2}.
The skew cover after \eqref{u-negative_wrap_internal_norm_frame-eq-5} has
\begin{equation}
 F^{\mathrm{sk}}(u)=u^q
  \left(\det A_r\prod_{i,t:\ b_i\text{ odd}}
                          \det A_{i,t,b_i-1}\right)^{-q},
 \qquad F^{\mathrm{sk}}(t)=t^q.                         \label{u-negative_wrap_internal_norm_frame-eq-10}
\end{equation}
Thus $X^{\mathrm{sk}}/C'=C_{q-1}$ and matrix projection
has central kernel $T^{\mathrm{sk}}=C_{q-1}$, as proved
in Section~\ref{construction-determinant_cover_block_assembly}.

The transported regular cover actually inherited from
$Y\times C_{q+1}$ uses global graph $u\mapsto u^{-1}$,
not the extension by a product of partial graphs. Its
Frobenius on the same algebraic source has
\begin{equation}
 F^{\mathrm{tr}}(u)=F^{\mathrm{sk}}(u)t^q,
                  \qquad F^{\mathrm{tr}}(t)=t^{-q}.     \label{u-negative_wrap_internal_norm_frame-eq-11}
\end{equation}
Consequently $X^{\mathrm{tr}}/C'=C_{q+1}$ and its central
matrix kernel has order $q+1$. Equations \eqref{u-negative_wrap_internal_norm_frame-eq-10} and \eqref{u-negative_wrap_internal_norm_frame-eq-11}
agree on $C'$, and both have the same physical $V'$.
They must not be identified as finite covers. To match the
regular map inherited from the original $Y$, use \eqref{u-negative_wrap_internal_norm_frame-eq-11}.
The skew cover \eqref{u-negative_wrap_internal_norm_frame-eq-10} supplies an alternative cyclic regular
cover with the same source inertia and physical operators.

More explicitly the two extensions of the physical graph to
these covers are, with $D_{\mathrm{alg}}$ the product of all
displayed matrix determinants,
\begin{equation}
 \Gamma_{\mathrm{sk}}(A,u)=(A^{-T},u/D_{\mathrm{alg}}),\qquad
 \Gamma_{\mathrm{tr}}(A,u)=(A^{-T},u^{-1}).             \label{u-negative_wrap_internal_norm_frame-eq-11a}
\end{equation}
The first is the product of the partial-graph lifts: it fixes
$t=D_{\mathrm{alg}}/u^2$, whereas the second inverts $t$.
Both are involutions, commute with $F_p$, and agree with
$\Gamma$ on $C'$, where $D_{\mathrm{alg}}=u^2$.
The root update \eqref{u-negative_wrap_internal_norm_frame-eq-4} then gives exactly
$F^{\mathrm{sk}}=v'\Gamma_{\mathrm{sk}}F_q$ and
$F^{\mathrm{tr}}=v'\Gamma_{\mathrm{tr}}F_q$.
Their free companion groups are used with these respective
actions, including their different actions on the full cyclic
regular quotient.

\paragraph{One simultaneous source module.}
Let $\sigma$ be a regular covering source character: its
moving matrix factors are regular and its residual factor
is arbitrary. This is the exact canonical central-defect
source family, including its odd central twists. For the
skew cover every auxiliary central $T$ value is allowed:
as $X^{\mathrm{sk}}/S'$ is abelian and $T\cap S'=1$,
twist $\sigma$ by a linear character killing its $T$ value
and read its actual matrix factors. This twist kills $S'$.
The transported cover has the same property by its exact
identification with the original product cover.
Put $\kappa=\sigma|_{H'}/\sigma(1)$.

\begin{proposition}[Genuine mixed-wrap module and the single word]\label{result-negative_wrap_internal_norm_frame-eb1700a92b}
There is a nonnegative $S'H'$ module $\Gamma_{S',\kappa}$
with central value $\kappa$ on $H'$ such that
\begin{equation}
        \langle\sigma|_{S'H'},\Gamma_{S',\kappa}\rangle=1.
                                                        \label{u-negative_wrap_internal_norm_frame-eq-12}
\end{equation}
It has genuine operators for $S'V'_{\kappa}E_0$, where
$E_0$ is the same finite free field--graph group as in
the uniform frame. These operators retain \eqref{u-negative_wrap_internal_norm_frame-eq-6}, \eqref{u-negative_wrap_internal_norm_frame-eq-7}, and
every finite $V'$ relation. After one scalar normalization
they kill the single defining word
\begin{equation}
              k'_0=v'\widehat\Gamma^{(1-\epsilon)/2}
                                     \widehat F_p^h.    \label{u-negative_wrap_internal_norm_frame-eq-13}
\end{equation}
Induction gives genuine modules on the actual upper groups
of $C'$, $X^{\mathrm{sk}}$, and $X^{\mathrm{tr}}$.
\end{proposition}
\begin{proof}
Use the tensor of the ordinary Gelfand--Graev modules on
the moving $SL_c$ factors and the primary generalized
Gelfand--Graev module on the residual factor. They are
the same actual factor modules as in the established uniform
construction; the first matrix parameters in \eqref{u-negative_wrap_internal_norm_frame-eq-9} have
not changed. Select their central $(H'\cap S')$ value
$\kappa$ and extend to the actual central product $S'H'$
using $\kappa$ on $H'$. In \eqref{u-negative_wrap_internal_norm_frame-eq-6}, when $c$ is even the
central element has root value one and is the prescribed
$-I_c$ in $S'$; when $c$ is odd it is outside $S'$ and
its phase is supplied by $\kappa$. This checks the
intersection, including its possible shared $k$ correction.
Factor multiplicity one and Frobenius reciprocity give \eqref{u-negative_wrap_internal_norm_frame-eq-12}.

The primary GGGR graph is pinned, so the physical raw graph and
its field powers first use the literal transport in
Section~\ref{construction-pinned_raw_type_a_finite_module_transport}.
For a raw unitary fixed factor with $k=b_i h$, its Lang element
$l\in SO_c$ satisfies $F_{p^k}(l)=lw$. With
$c_j=lF_p^j(l)^{-1}$, the transported primary field $U$
implements $\operatorname{Int}(c_1)F_p$, and
\[
 (\rho(c_1)^{-1}U)^{2k}=\rho(w^2).
\]
Central-isotypic normalization gives the genuine raw field $P$
with $P^{2k}=1$ and raw graph $R=P^k$. For a split fixed
factor the raw graph is the normalized
$\rho(w)^{-1}T_{\rm pinned}$ and commutes with the unchanged field.
The base multiplicities, central values, equal-factor permutations
and full linear grading are unchanged. These are actual finite
module identities; no identification of the two unitary forms is used.
Write $\tau_i=\gamma_iF_p^h$ for these corrected raw operators
in the unitary row. On an
even-$b_i$ fixed factor the true field order is $b_i h$,
graph is an independent involution and $\tau_i^{b_i}=1$.
On an odd-$b_i$ fixed factor the true field order is
$2b_i h$, with $\gamma_i=F_p^{b_i h}$, and again
$\tau_i^{b_i}=1$. Thus \eqref{u-negative_wrap_internal_norm_frame-eq-4} acts on the factor module as
the honest operator $\tau_i^{-1}$: for a negative wrap
it is $F_p^{(b_i-1)h}$, and for a positive even unitary
cycle it is $\gamma_iF_p^{(b_i-1)h}$.
In split type it is $F_p^{-h}$. These relations come
from the genuine finite factor modules, not just character
invariance. Place permutations are genuine tensor-place
operators.

Transport the original linear phase extension for
$H\lhd V$ to $H'\lhd V'$ by the actual conjugation $p$.
Multiplying the unphased operators by this extension
gives all physical central powers \eqref{u-negative_wrap_internal_norm_frame-eq-6} and all permutation
relations \eqref{u-negative_wrap_internal_norm_frame-eq-7}. It agrees with the already selected central
action on $H'\cap S'$. The transported $E_0$ fixes
$V',H'$ pointwise and commutes with the unphased field
and place operators. This constructs a genuine module
for the stated actual upper group.

In \eqref{u-negative_wrap_internal_norm_frame-eq-13} every moving $\tau_i^{-1}$ cancels its defining
$\tau_i$ simultaneously. On the residual module the
defining Frobenius is identity. Hence the word acts on
the whole selected module by the one constant phase
$\Lambda_{H'}(\kappa)(v')$. Since the physical order of
$v'$ is unchanged, choose the same free field order divisible
by all actual factor periods and by $2h\operatorname{ord}(v')$.
Its defining-word image has order divisible by
$\operatorname{ord}(v')$, so the projection
$\langle k'_0\rangle\to E_0$ is injective.
Extend the inverse scalar character on its
cyclic image to the actual abelian external inertia.
This one twist kills \eqref{u-negative_wrap_internal_norm_frame-eq-13}, preserving every other finite
word. It does not kill separate raw field periods or
separate packet words.

The scalar is the same on the two covers because their
graph operations \eqref{u-negative_wrap_internal_norm_frame-eq-11a} agree on $S'H'$. For each cover
interpret $\widehat\Gamma$ in \eqref{u-negative_wrap_internal_norm_frame-eq-13} as its own
$\widehat\Gamma_{\mathrm{sk}}$ or
$\widehat\Gamma_{\mathrm{tr}}$. Its word implements that
cover's defining Frobenius, so centralizes its fixed base.
Genuine induction from
this group to the actual $C'V'E_0$ and regular-cover upper
groups preserves all intersections and relations. The
word \eqref{u-negative_wrap_internal_norm_frame-eq-13} is central and kills the inducing module, so
it kills every induced summand.
\end{proof}

\begin{lemma}[Full quotient-linear grading, including order two]\label{result-negative_wrap_internal_norm_frame-ce4cbcc343}
For either correct finite regular cover $X_*$ above,
$\Gamma_{X_*}=\operatorname{Ind}_{S'H'}^{X_*}
\Gamma_{S',\kappa}$ has multiplicity one at $\sigma$.
For every $\rho,\nu\in\Lin(X_*/C')$ its inducing-coset
operators satisfy
\begin{equation}
 M_\rho M_\nu=M_{\rho\nu},\qquad
 T_eM_\rho T_e^{-1}=M_{\rho^e},\qquad
                        [T_{v'},M_\rho]=1.             \label{u-negative_wrap_internal_norm_frame-eq-14}
\end{equation}
The same genuine module and defining-word normalization
therefore provide full linear covariance, including the
quadratic component and arbitrary auxiliary central values.
\end{lemma}
\begin{proof}
Every quotient-linear character kills $S'H'$ and extends
trivially across the physical $V'$ because it kills the
intersection $H'$ and $V'$ acts trivially on $X_*/C'$.
Multiply a summand indexed by $x(S'H')$ by $\rho(x)$.
These actual induced-function operators give \eqref{u-negative_wrap_internal_norm_frame-eq-14}.
They preserve the phase normalization because $\rho$
kills $V'$ and $H'$. Multiplicity one is \eqref{u-negative_wrap_internal_norm_frame-eq-12} by
Frobenius reciprocity. No restriction to odd-order
quotient characters has been imposed.
\end{proof}

The source extraction and finite relative-color argument
can now use this exact mixed-wrap frame. Their relative
group is the same product $C_{b_i}\wr S_{w_i}$ as before
polarization, not a product of full signed $C_{2b_i}$
wreaths. The actual negative-wrap factor periods are
retained on every fixed factor module, while the adapted
upper group retains the single word \eqref{u-negative_wrap_internal_norm_frame-eq-13}. This resolves
the internal determinant-root local module. It does not
assert a simultaneous genuine module for every element
of a larger ambient Spin signed-Weyl normalizer; those
upper actions require the full factor character triples
and the separate finite central-product lift.

\endgroup

\subsection{Finite criterion with the actual centralizer retained}\label{construction-determinant_factor_finite_criterion_adversarial_audit}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi
\ifcsname Br\endcsname
\renewcommand{\Br}{\operatorname{Br}}
\else
\newcommand{\Br}{\operatorname{Br}}
\fi

\paragraph{The finite criterion.}
Ruhstorfer's Theorem 2.1 does not directly apply to the determinant
factors in Section~\ref{construction-determinant_cover_block_assembly},
which are treated by the finite theorem below. The standing
assumptions of \cite[Theorem~2.1]{Ruh20} are a simple simply connected
algebraic group whose finite points are the finite universal cover.
A determinant-root factor, a determinant-square subgroup, and a
torus times either group need not be perfect and do not satisfy
those assumptions. In particular one must not identify their
actual upper quotient with an automorphism group by deleting only
their centre, or import the universal-cover Schur embedding.

The finite construction below proves the ordinary, unquotiented
full $\ge_b$ needed by Section~\ref{construction-proper_spin_levi_block_lift}.
It uses the actual upper group and its associated cocycle, and then
an ordinary finite block correction. It does not assert a strong
relation after every $\ker\chi\cap\Z(R)$ quotient. The later Spin
assembly uses its particular two-primary vector kernel, for which
the quotient centralizers and all intermediate block equations
have separate proofs.

\paragraph{Primary finite statements and where perfection occurs.}
The standing hypotheses of \cite[Section~2]{Ruh20} require a
finite universal covering group and identify
$C_{\widetilde G\mathcal B}(G)$ with $Z(\widetilde G)$.
The proof of \cite[Theorem~2.1]{Ruh20} first invokes the
projective criterion and a Schur construction over
$\operatorname{Aut}(G)_\chi$, and then applies finite block theory.
For the nonperfect determinant fibre the first step is replaced
by the explicitly finite construction below; no universal-cover
hypothesis is imposed on that fibre.

The finite correction uses \cite[Lemma~3.2 and the proof of
Theorem~4.1]{CS15}. Lemma~3.2 assumes arbitrary finite groups
$N\lhd A$ and $N\le J\lhd A$, with both $J/N$ and $A/J$
abelian, and genuine extensions whose restricted blocks match
through $J[b]$; it has no perfectness or simple-group assumption.
The finite lifting theorem \cite[Theorem~C(a)(1)]{KS13} assumes
$N\lhd G$, $M=N\cap H$, a block $b'$ of $M$ with defect $D$,
$C_G(D)\le H$, $b=(b')^N$, and $G=G[b]$. It lifts an
extending local character to a height-zero global character with
matching extension blocks at every intermediate group. The
condition $G=G[b]$ is obtained by passing to the actual
ramification group.

Sp\"ath's
\href{https://darstellungstheorie.uni-wuppertal.de/fileadmin/mathe/darstellungstheorie/LausanneBS_final.pdf}{original LocalRep manuscript}
provides the finite cocycle extension in Lemma 1.10 and
Proposition 1.11/Theorem 1.12, the full-extension characterization
in Proposition 4.4, and the full block Butterfly, product and wreath
operations in Theorem 4.6. These statements are for finite character
triples, not just perfect bases. Theorem 4.6 does not by itself
give a quotient theorem for an arbitrary central kernel.

\begin{theorem}[Finite criterion with the actual centralizer retained]\label{result-determinant_factor_finite_criterion_adversarial_audit-de98b3a1f3}
\label{u-determinant_factor_finite_criterion_adversarial_audit-finite}
Let $R\lhd A$ be finite groups, let $B\in\operatorname{Bl}(R)$
have defect group $D$, and let $Q$ be characteristic in $D$.
Put $M=N_R(Q)$, and let $b$ be its block of defect $D$ with
$b^R=B$. Take $A$ to be the inertia of
$\chi\in\Irr_0(B)$, and put $H=N_A(Q)$. Suppose a matched
$\psi\in\Irr_0(b)$ and subgroups $T\lhd A$, $A_0\le A$,
$T_0=H\cap T$, $H_0=H\cap A_0$ have all the following properties:
\begin{enumerate}
\item $R\le T$, $A=TA_0=RH$, $T\cap A_0=R$,
      $A_0=RH_0$, $H=T_0H_0$, $T_0\cap H_0=M$.
      The quotients $T/R$ and $A_0/R$ are abelian.
      The base characters are invariant: $\chi$ under $A$ and
      $\psi$ under $H$.
\item There are genuine extensions $\chi_E\in\Irr(A_0)$ of
      $\chi$ and $\psi_E\in\Irr(H_0)$ of $\psi$, and genuine
      extensions $\chi_T\in\Irr(T)$ and $\psi_T\in\Irr(T_0)$.
\item For each $h\in H_0$ there is a linear character
      $\mu_h\in\Lin(T/R)$ with
      $\chi_T^h=\mu_h\chi_T$ and
      $\psi_T^h=\mu_h|_{T_0}\psi_T$, using one consistent
      conjugation convention.
\item $C_A(R)\le T$, and the representations of $\chi_T$ and
      $\psi_T$ have equal scalar matrices on all of $C_A(R)$.
      This includes the entire actual centralizer, not only $Z(R)$.
\item For every $R\le U\le T$,
\begin{equation}
 \bl(\chi_T|_U)=\bl(\psi_T|_{N_U(Q)})^U.             \label{u-determinant_factor_finite_criterion_adversarial_audit-eq-1}
\end{equation}
\end{enumerate}
Then there is a full block-triple relation
\begin{equation}
                   (A,R,\chi)\ge_b(H,M,\psi).        \label{u-determinant_factor_finite_criterion_adversarial_audit-eq-2}
\end{equation}
It uses the prescribed correspondence on all groups inside $T$.
It satisfies the block equation for every character above $\chi$
in every intermediate group between $R$ and $A$.
\end{theorem}
\begin{proof}
Choose models on which the two global extensions agree on $R$,
and the two local extensions agree on $M$. Choose an actual
transversal $h_e\in H_0$ for
$H_0/M\simeq A_0/R\simeq A/T$, with $h_1=1$. It is not
assumed to be a complement. Its multiplication has the actual word
$h_eh_f=m_{e,f}h_{ef}$, where $m_{e,f}\in M$.
Let $\rho_T,\rho_E$ afford the global extensions. Define
\begin{equation}
       \mathcal P(th_e)=\rho_T(t)\rho_E(h_e).         \label{u-determinant_factor_finite_criterion_adversarial_audit-eq-3}
\end{equation}
Define $\mathcal P'$ by the identical formula on $T_0H_0$,
using the local extensions. Comparing the two linear representations
of $T$ obtained by conjugation gives a scalar homomorphism
$\mu_e:T/R\to\mathbb C^\times$. Its local version is the same
homomorphism by assumption 3. For the factor-set calculation define
the matrix semiratio literally by
\[
 \rho_E(h_e)\rho_T(y)\rho_E(h_e)^{-1}
       =\mu_e(y)\rho_T(h_eyh_e^{-1}).
\]
Depending on the convention for $\chi_T^h$, this is the inverse
of the character semiratio in assumption 3. The same conversion
on the local side gives the identical $\mu_e$ in either convention.
These homomorphisms are uniquely
determined: multiplication of an extension of an irreducible base
character by $\Lin(T/R)$ is free. With consistent conventions,
the two factor sets are
\begin{equation}
 \alpha(th_e,yh_f)=\mu_e(y),\qquad
 \alpha'=
       \alpha|_{H\times H}.                         \label{u-determinant_factor_finite_criterion_adversarial_audit-eq-4}
\end{equation}
The word $m_{e,f}$ produces no extra multiplier because both pure
extensions are genuine on the actual $H_0$ word. In particular
$\mu_e(r)=1$ for $r\in R$. Formula \eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-3} therefore satisfies
\begin{equation}
 \mathcal P(ar)=\mathcal P(a)\mathcal P(r),\quad
 \mathcal P(ra)=\mathcal P(r)\mathcal P(a),\quad
 \alpha(a,r)=\alpha(r,a)=1.                         \label{u-determinant_factor_finite_criterion_adversarial_audit-eq-5}
\end{equation}
The analogous identities hold locally with $M$. Thus the two
projective representations are associated to the actual triples.
On $T$ they are the prescribed linear representations. Assumption 4
gives the full centralizer scalar clause. Since $Q$ is characteristic
in $D$, $C_A(D)\le N_A(Q)=H$ supplies the defect-centralizer clause.
The local block is $H$-stable because $\psi$ is $H$-invariant.
Conjugacy of its defect groups in $M$ therefore gives the exact
normalizer equality
\[
                         H=M N_A(D).
\]
Indeed $D^h$ is a defect group of $b$ for $h\in H$; correcting
by $M$ gives an element of $N_A(D)$, and $N_A(D)\le H$ follows
from the characteristic property of $Q$.

All values in \eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-4} are roots of unity in a finite cyclic group $C$.
Form the finite cocycle extension $\pi:\widehat A\to A$ by $C$.
The normalization \eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-5} embeds $R$ as $R\times1$ \emph{normally}.
The preimages
\[
 \widehat T=\pi^{-1}(T)=T\times C,
 \qquad\widehat H=\pi^{-1}(H)
\]
satisfy
$\widehat T/R\simeq(T/R)\times C$ and
$\widehat A/\widehat T\simeq A/T$, both abelian.
No embedding in a Schur cover of $\operatorname{Aut}(R)$ has occurred.
The lifted projective representations are genuine extensions
$\widehat\chi$ and $\widehat\psi$ to $\widehat A$ and
$\widehat H$. Their scalar character on $C$ is the same.
Furthermore \eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-5} gives exactly
\begin{equation}
 C_{\widehat A}(R)=\pi^{-1}(C_A(R))\le\widehat T,
 \qquad C_{\widehat A}(D)\le\widehat H.              \label{u-determinant_factor_finite_criterion_adversarial_audit-eq-6}
\end{equation}
Indeed a commutator with $(r,1)$ has no cocycle scalar in either
order; it is just the commutator with $r$ in $A$.

The inner equations \eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-1} also hold for every
$R\le V\le\widehat T$. To check a subgroup which does not
contain $C$, enlarge it to $VC=\pi(V)\times C$. At this group,
the equation is \eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-1} tensored with the same character of $C$.
Restriction of each extension to $V$ is irreducible since it
contains the irreducible base. Explicitly, $T=R T_0$ follows
from $A=RH$, so $U=\pi(V)=R N_U(Q)$ and
$VC=R N_{VC}(Q)$. Also
$N_{VC}(Q)=N_U(Q)\times C$ and
$N_{VC}(Q)\cap V=N_V(Q)$. These are the actual Frattini and
intersection equations for the restriction argument.
The abelian-quotient proof of
Ruhstorfer's \cite[Lemma~2.2]{Ruh20}, lines 798--825,
now restricts the matched covering blocks to $V$. This proof is
finite Harris--Kn\"orr correspondence and irreducible restriction;
it makes no perfectness assumption. A central $\ell$-part of $C$
has a unique block, so no $\ell'$-averaging of the whole $C$ is used.

Put $F_B=\widehat A[B]$, the actual ramification group of $B$.
The local ramification corner can be computed exactly. Let $r_D$
be the common Brauer correspondent of $B$ and $b$ in $N_R(D)$.
The common choice follows from $b^R=B$ and their same defect $D$.
Since $Q$ is characteristic in $D$,
\[
        N_M(D)=N_R(D),\qquad
        N_{\widehat H}(D)=N_{\widehat A}(D).
\]
Murai, \href{https://ir.library.osaka-u.ac.jp/repo/ouka/all/26820/ojm50_04_1007.pdf}{\emph{On blocks of normal subgroups of finite groups}},
Corollary 3.15, applied first to $R\lhd\widehat A$ and then to
$M\lhd\widehat H$, gives, for
$L_D=N_{\widehat A}(D)[r_D]$,
\[
       F_B=R L_D,\qquad
       \widehat H[b]=M L_D=\widehat H\cap F_B.
\]
Here $M\lhd\widehat H$ because it is the intersection with $R$.
For any $R\le V\le\widehat A$, the ramification subgroup of
$b$ in $V\cap\widehat H$ is therefore exactly
$V\cap\widehat H\cap F_B$; use the subgroup-intersection
property of the ramification group. This calculation supplies
both covering-block corners for the final induction step.

Apply KS Theorem C(a)(1) to $F_B$, normal base $R$, and local group
$\widehat H\cap F_B$. Its local extension is
$\widehat\psi|_{\widehat H\cap F_B}$, its base local block is $b$,
and its defect-centralizer condition follows from \eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-6}.
The defining hypothesis $F_B=F_B[B]$ holds by the ramification-group
property (KS Lemma 3.2(b)). We obtain a height-zero
$\phi\in\Irr(B)$ and its genuine extension $\widehat\phi$ to
$F_B$, whose restricted blocks equal the induced local ones at
every $R\le V\le F_B$.

Consequently $\widehat\phi$ and $\widehat\chi$ have the same
restricted blocks for every
$R\le V\le\widehat T[B]=\widehat T\cap F_B$.
CS Lemma 3.2 applies to the arbitrary finite chain
$R\lhd\widehat T\lhd\widehat A$. It corrects
$\widehat\chi$ to a genuine extension
$\widehat\chi_1$ which is unchanged on $\widehat T$ and has
the same restricted blocks as $\widehat\phi$ throughout $F_B$.
The final finite argument of CS Theorem 4.1 then gives
\begin{equation}
 \bl(\widehat\chi_1|_V)
       =\bl(\widehat\psi|_{V\cap\widehat H})^V
                    \quad(R\le V\le\widehat A).    \label{u-determinant_factor_finite_criterion_adversarial_audit-eq-7}
\end{equation}
Precisely, intersect $V$ with $F_B$ and use the equations just
obtained there. Murai's Theorem 3.5(i) induces the global covering
block from $V\cap F_B$, and the local covering block from
$V\cap\widehat H\cap F_B$, by the corner equality just proved.
Transitivity of block induction gives \eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-7}.
This is the finite argument of CS with the local ramification
corner specified above. Equations
\eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-3}--\eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-6}
provide the associated projective models and centralizer conditions
without a perfect-base Schur construction.

The correction agrees on $\widehat T$, hence on the entire
centralizer in \eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-6} and on $C$. It therefore preserves the matched
scalar condition. LocalRep Proposition 4.4 now promotes \eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-7} to
the block equation for \emph{all} characters above the bases,
not just these extensions. Its full Butterfly theorem transports
this relation from $\widehat A$ to $A$: their induced actions
on $R$ are identical, and the local inverse image is
$\widehat H$. This is an upper-group transfer, not a descent of
kernel-trivial linear characters through $C$. The correspondence
inside $T$ is unchanged by the correction and is the one from \eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-3}.
This proves \eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-2} with its full intermediate clause.
\end{proof}

\begin{lemma}[Centralizers of the efficient determinant-factor upper]\label{result-determinant_factor_finite_criterion_adversarial_audit-1834274b01}
\label{u-determinant_factor_finite_criterion_adversarial_audit-centralizer}
Let $Y=GL_n^\epsilon(q)$, $q=p^h$ odd, and put
\[
 X=Y\times C_{q-\epsilon},\quad
 R=\{(a,z):\det a=z^2\},\quad
 H_Y=\{a\in Y:\det a\text{ is square}\}.
\]
Let $E$ be the actual field--graph group, with its defining unitary
period retained. In every noncentral-defect row used here,
\begin{equation}
 C_{XE}(R)=Z(X),\qquad C_{YE}(H_Y)=Z(Y).              \label{u-determinant_factor_finite_criterion_adversarial_audit-eq-8}
\end{equation}
In the excluded toral or small rows the local subgroup can be the
whole base and the identity triple supplies all scalar conditions.
\end{lemma}
\begin{proof}
For $n\ge2$, both projections contain $SL_n^\epsilon(q)$;
its natural representation has scalar commuting algebra. Thus
the inner centralizers in $X$ and $Y$ are precisely the displayed
centres. An external tag must therefore act as an inner
automorphism on the derived matrix group and trivially on the
remaining determinant/root coordinates.

For $R$, the coordinate $z$ takes every value in $C_{q-\epsilon}$.
In split type a field--graph tag acts there as
$z\mapsto z^{\pm p^j}$, $0\le j<h$. For $q>3$, neither
$p^j=1$ nor $p^j=-1$ modulo $q-1$ is possible except the
identity tag: use $p^j+1<q-1$ for the minus case and the
corresponding strict bound in the plus case. For $q=3$ only
the graph tag remains undetected by this coordinate.
If $n\ge3$ it is not inner on $SL_n(3)$: a simultaneous
conjugator taking $x_{ji}(-a)$ to $x_{ij}(a)$ would have to
send the line of $e_j$ to that of $e_i$ for every $i\ne j$,
which is impossible. If $n=2$, the factor has order dividing
$2^a3^b$, so every odd nondefining defect is zero.

In unitary type the efficient field--graph group is cyclic of
order $2h$, with $F_p^h$ the graph and the actual action on $z$
equal to $z\mapsto z^p$. The order of $p$ modulo $p^h+1$
is exactly $2h$. For $j=h+r<2h$, reduce $p^j$ to $-p^r$
and use $p^r+1<p^h+1$; for $j<h$ use the direct bound.
Thus no nonidentity external tag can centralize $R$.

For $H_Y$, use the derived root action as well as the square
determinants. In split type a pure field tag acting inner on
$SL_n(q)$ must be trivial: conjugating its transvections forces
a diagonal conjugator, and their parameters force the field
power to fix $\mathbb F_q$. For $n\ge3$ the same root-line
argument excludes graph tags. For $n=2$, inverse transpose is
inner on $SL_2(q)$, but after its inner correction its action
on $GL_2(q)$ is exactly $a\mapsto(\det a)^{-1}a$.
It is not one on $H_Y$ whenever the square determinant group
is nontrivial. Its sole split exception is $q=3$; as above,
that row has only zero odd nondefining defect.

For unitary $n\ge3$, use the faithful finite outer action in
\cite[\S3.2, equation (3.1)]{CS13A}. In its primary pinned model put
$F_1=\operatorname{Int}(w)\gamma_0F_q$ and
$D=\langle F_p,\gamma_{\mathrm p}\rangle$
$\le\operatorname{Aut}(\GL_n^{F_1})$, where
$\gamma_{\mathrm p}=\operatorname{Int}(w)\gamma_0$.
For every odd $q\ge3$ and $n\ge3$, the projective special-unitary
quotient is nonabelian simple; the small exceptions to this
simplicity statement are absent at these parameters. In particular
the actual matrix groups $\SU_3(3)$ and $\SU_4(3)$ satisfy this
hypothesis, irrespective of their Schur multipliers. The primary
isomorphism
\[
  (\GL_n^{F_1}\rtimes D)/\Z(\GL_n^{F_1})
                       \simeq\operatorname{Aut}(\SL_n^{F_1})
\]
implies that no nonidentity tag in $D$ induces on
$\SL_n^{F_1}$ an automorphism induced by a matrix in
$\GL_n^{F_1}$. Indeed, such a tag, multiplied by the inverse of
that inner matrix, would belong to the kernel of this isomorphism,
which is exactly $\Z(\GL_n^{F_1})$ and has identity tag.

Our raw form is $F_0=\gamma_0F_q$. The actual transport already
proved in \eqref{u-pinned_raw_type_a_finite_module_transport-eq-2}
and its following matrix identities is
$\phi=\operatorname{Int}(l):\GL_n^{F_1}\to\GL_n^{F_0}$,
where $l\in\SO_n$, $F_q(l)=lw$. Its equations give
\[
  \phi F_p^j\phi^{-1}
       =\operatorname{Int}(c_j)F_p^j,\qquad
  c_j=lF_p^j(l)^{-1}\in\SL_n^{F_0}.
\]
Moreover raw graph differs from pinned graph by the inner matrix
$w$; after form transport the corresponding matrix is $\phi(w)$.
Thus every transported primary tag has exactly the same outer
class as the corresponding raw tag. The actual unitary tag group
is $C_{2h}$, with raw $F_p^h=\gamma_0$ for $q=p^h$.
If a nonidentity raw tag were inner on $\SU_n(q)$, transporting
it back through $\phi$ and multiplying by the displayed inner
correction would make the corresponding nonidentity primary tag
inner, contradicting the faithful primary action. Therefore no
nonidentity external tag can centralize the determinant-square
subgroup. This proves the unitary $n\ge3$ part of the centralizer
equality without assuming a universal-cover property.

For unitary
$n=2$, the derived root action first reduces to the identity
or the graph tag. The graph's same determinant correction
$a\mapsto(\det a)^{-1}a$ is nontrivial on $H_Y$, since its
square determinant group has order $(q+1)/2\ge2$.
In particular $GU_2(3)$ causes no hidden graph-centralizer
assumption; moreover its order has only the primes $2,3$,
so its odd nondefining blocks can all use the identity.

For $n=1$, $Q$ is central and $M=R$ or $H_Y$; use the
identity triple for every character and every actual upper.
The same applies to any central-defect row for which the chosen
local group is the whole base. Equality of centralizer scalars
is then literal, regardless of an inefficient external kernel.
This proves the scoped assertion \eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-8}.
\end{proof}

\paragraph{Applying the criterion to the determinant assembly.}
At a matched good origin in Section~\ref{construction-determinant_cover_block_assembly},
take $T=X_\chi$, $A=(XE)_\chi$, $A_0=RE_\chi$, and
$H=N_A(Q_R)$, $T_0=N_T(Q_R)$, $H_0=N_{A_0}(Q_R)_\psi$.
The matched stabilizer equalities in that note give
$T=RT_0$, $A_0=RH_0$ and $H=T_0H_0$. They do not require
the uncorrected pure field generator itself to normalize $Q_R$.
The global GGGR and the actual Whittaker/relative normalizer module
give the two genuine pure extensions. Equation~\eqref{u-determinant_cover_block_assembly-eq-7a}, after taking
Clifford correspondents, gives the common $\mu_h$ of Theorem
\ref{u-determinant_factor_finite_criterion_adversarial_audit-finite}; its uniqueness is Gallagher's freeness on the
cyclic inertia quotient. This application is made first on the
efficient field--graph--diagonal upper. In every noncentral-defect
row Lemma \ref{u-determinant_factor_finite_criterion_adversarial_audit-centralizer} gives explicitly
\[
            C_A(R)\le Z(X)\le X_\chi=T.
\]
Thus the full regular centre-character equality verifies input 4
of Theorem \ref{u-determinant_factor_finite_criterion_adversarial_audit-finite}. For toral and zero-defect identity rows,
the local triple is the base triple itself and all centralizer
scalars agree literally; the efficient-centralizer assertion is
unnecessary there. Extra companion kernels in a later upper are
retained by the full Butterfly transfer, rather than assumed to
satisfy this efficient centralizer equality. Equation \eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-8} of
the determinant note, including its central-idempotent case and
its \cite[Lemma~2.2]{Ruh20} case, is exactly \eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-1}.

The global and local quotients $X/R$ and $X_0/R_0$ are cyclic.
Their inertia quotients are therefore cyclic, so their irreducible
constituents extend and restrictions are multiplicity-free on
\emph{both} sides, independently of linear selftwist counts.
Full linear covariance then matches diagonal inertia, rather than
being used to assume local multiplicity one. The finite correction
above leaves the regular correspondents fixed, so the original
regular BR/source-label map and every quotient-linear twist remain
the ones already specified.

For the determinant-square subgroup use $Y/H_Y=C_2$ and the
same criterion directly. Its actual value-$1$ vector-kernel
source summand supplies the local genuine extension, rather than
a quotient theorem for an arbitrary weak triple. For an even
original packet tensor its independent central $C_2$ character
on both sides. For an odd original packet use its actual signed
Norm isomorphism. These are group/module transports, and retain
the negative-wrap word $F_p^{ah}=(\text{inverse transpose},
\text{inversion})$. They do not replace several original packets
by independent roots inside a common local source.

Conjugating the full relation at good origins supplies it for
every constituent, including diagonal translates for which no
separate genuine pure-inertia module was claimed. For an arbitrary
actual subgroup $U$ to which $\chi$ extends, its associated
multiplier is a coboundary. The identical local multiplier is the
same coboundary on $N_U(Q_R)$ and gives the local extension.
This proves the required \emph{conditional} assertion for every
$U$, not only a cyclic or pure-field subgroup.

An upper group with the same actual induced action is obtained by
the full Butterfly theorem. Its entire centralizer kernel is part
of the transfer; it is not equated with $Z(X)$ after transfer.
Its local subgroup is the inverse image of the intrinsic
normalizer, hence exactly its $Q_R$ normalizer. The group equality
$A=RH$ and the full block clause are transferred together.

\paragraph{What the proper Spin quotient actually needs.}
Write $P=\prod_iP_i$ for the original-packet cover,
$G_0=P/K$ for its image, and
$K=\{(k_i^{u_i}):\sum u_i=0\}$ for the paired-vector kernel.
The factors retain \eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-2} on their actual upper groups. Product and
wreath compatibility, followed by full Butterfly, gives the full
relation for $P\lhd P\rtimes X$. This step has no perfectness
assumption on a determinant or toral factor.

The specific kernel is normal and of $\ell'$-order, and
$K\cap P_i=1$. After removing a finite factor consisting only of
its redundant vector involution, an upper element centralizing
$P/K$ cannot permute distinct factor images: their intersection
is just the vector involution. It preserves each factor and has
$[g,P_i]\subseteq K\cap P_i=1$. Hence
\begin{equation}
 C_{(P\rtimes X)/K}(P/K)
          =C_{P\rtimes X}(P)K/K.                    \label{u-determinant_factor_finite_criterion_adversarial_audit-eq-9}
\end{equation}
This is the needed scalar-descent statement. For every intermediate
group $P\le V\le(P\rtimes X)_\theta$ the kernel-trivial corner is
\begin{equation}
 e_K=|K|^{-1}\sum_{k\in K}k,\qquad
                 \mathcal OV e_K\simeq\mathcal O(V/K).\label{u-determinant_factor_finite_criterion_adversarial_audit-eq-10}
\end{equation}
The tensor central characters kill $K$ exactly when their vector
values agree; factor central preservation gives the same condition
locally. All associated matrices on $K$ are then one. For each
$\ell$-subgroup $T'\le V$, complement conjugacy in $KT'$ gives
\begin{equation}
 C_{V/K}(T'K/K)=C_V(T')K/K,
 \qquad \Br_{T'}(e_K)=e_{C_K(T')}.                  \label{u-determinant_factor_finite_criterion_adversarial_audit-eq-11}
\end{equation}
The latter identity is in the residue algebra: the orbit count
$|C_K(T')|\equiv|K|\pmod\ell$ supplies its coefficient.
Thus \eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-10}--\eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-11} transfer primitive block idempotents, Brauer pairs,
and all intermediate block equations. This is not an assertion
about an arbitrary weak central-quotient relation.

At the actual covered block inertia, Ruhstorfer's finite normal-cover
proposition \cite[Proposition~1.12]{Ruh20} has the following hypotheses:
\begin{equation}
 X=(\text{actual upper})_e,
 \quad H=N_X(Q),\quad M=N_{G_0}(Q),\quad
 X=G_0H,\quad H=M N_X(D_0).                         \label{u-determinant_factor_finite_criterion_adversarial_audit-eq-12}
\end{equation}
Here $e\in\operatorname{Bl}(G_0)$ is $X$-stable, $D_0$ is its
defect, and $Q$ is its unique characteristic toral base. Block
Frattini proves the first equality; correcting a $Q$-normalizing
element to fix $D_0$ uses an element of $M$, proving the second.
The unique local block $E$ has defect $D_0$ and $E^{G_0}=e$,
and is $H$-stable. For every normal intermediate $J\lhd X$
covering $e$, choose its block $c_J$ and defect with
$D(c_J)\cap G_0=D_0$ and the corresponding block of $J\cap H$.
These are all the literal hypotheses of that proposition; the
Lang quotient of the Spin Levi is retained as this actual
intermediate quotient. Fong--Reynolds and full character-triple
induction then give the actual Levi map.

Using one pair of associated projective modules throughout gives
the character correspondence
$\mathcal P|_U\otimes\mathcal Q\mapsto
\mathcal P'|_{U\cap H}\otimes\mathcal Q|_{U\cap H}$.
It commutes with restriction, induction and every linear twist
trivial on $G_0$, and preserves centralizer characters.
It therefore supplies all three proper-Levi premises: full regular
linear covariance and fibre equality; conditional local extension
for any actual subgroup; and the exact block equation for the
regular Clifford correspondents. The full relation preserves
Clifford multiplicities by restriction compatibility. In a mixed
effective $V_4$ quotient this fact must be used, or actual local
maximal extendibility proved independently; ordinary linear
selftwist covariance alone does not force multiplicity one.

\paragraph{Excluded descent and retained dependencies.}
For nonperfect $R$, a quotient by $\ker\chi\cap Z(R)$ can create
new centralizing upper elements through nontrivial central
automorphisms. The perfect-base argument forbidding those elements
does not apply. No such arbitrary quotient assertion is needed for
\eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-12} or Ruhstorfer's proper-Levi premises, and none is proved here.
The vector quotient is \eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-9}--\eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-11}; the single-factor $k=1$ quotient
uses the direct determinant-square criterion.

The finite criterion assumes the determinant-cover construction's
concrete source modules, matched good-origin stabilizers, ordinary
full-linear BR map and regular Clifford block certificate. It does not replace their source or Brauer-pair proofs,
nor the independent lower Spin factor input. A source extension
alone, or a regular character bijection without \eqref{u-determinant_factor_finite_criterion_adversarial_audit-eq-1}, cannot replace
the finite block correction above. The resulting assertion is the
ordinary full factor relation actually required by the Spin assembly,
with its particular coprime kernel and all actual intermediates.

\endgroup

\subsection{The finite determinant output has the necessary extent}\label{construction-determinant_vector_original_strength_interface_audit}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi
\ifcsname Br\endcsname
\renewcommand{\Br}{\operatorname{Br}}
\else
\newcommand{\Br}{\operatorname{Br}}
\fi
\ifcsname Aut\endcsname
\renewcommand{\Aut}{\operatorname{Aut}}
\else
\newcommand{\Aut}{\operatorname{Aut}}
\fi
\ifcsname Inn\endcsname
\renewcommand{\Inn}{\operatorname{Inn}}
\else
\newcommand{\Inn}{\operatorname{Inn}}
\fi

\paragraph{Decisive scope.}
The finite determinant criterion, its specified shared-vector
quotient, and the final perfect-target central quotient have
different hypotheses. On their stated hypotheses each interface
passes the argument below. In particular no strong assertion after
an arbitrary central quotient of a nonperfect determinant factor
is needed or inferred. The argument retains all actual upper
centralizers and all intermediate block equations, including
intermediates which omit an artificial cocycle kernel.
This is an argument of the strength interface; the determinant
criterion's five source/regular-map premises and the actual
upper actions remain required inputs. It is not a proof of
those premises from mere maximal extendibility or self-twists.

\paragraph{The exact primary bridge.}
Cabanes--Sp\"ath,
\href{https://arxiv.org/abs/1403.4708v1}{arXiv:1403.4708v1},
Definition~2.1(c), requires a finite group $A$ containing
$\bar G=G/(\ker\chi\cap Z(G))$, with
$C_A(\bar G)=Z(A)$ and $A/Z(A)\cong\Aut(G)_\chi$,
genuine extending characters with matching $Z(A)$ values,
and the block equation at \emph{every} $\bar G\le J\le A$.
Its Lemma~2.3 derives the factor-set equality and the
reduced trace congruence for every permitted outer
$\ell'$ element. Proposition~2.2 then gives Sp\"ath's
original Definition~7.2 once the condition is supplied
uniformly for every radical defect group. Thus this
bridge is stronger than a statement about equal block
counts or a blockwise central-triple correspondence.
The uniform local subgroup and the block-orbit assembly
are separate hypotheses, retained in the manuscript;
they are not supplied by this descent argument.

Ruhstorfer,
\href{https://arxiv.org/abs/2010.04499v2}{arXiv:2010.04499v2},
\cite[Theorem~2.1]{Ruh20}, has
the standing hypothesis that the ambient finite group
is the universal cover of a nonabelian simple group.
Its five premises explicitly include full global/local
inertia, the actual genuine upper extensions, all
regular semiratios and central values, and the block
equation for every regular intermediate. Its conclusion
is the full relation \emph{after} quotient by
$\ker\chi\cap Z(G)$. The proof invokes CS Proposition~4.2
and the final finite correction of CS Theorem~4.1;
it also treats the nonabelian $D_4$ outer quotient with
its own Lemma and Remark. It is not applied to a
nonperfect determinant fibre.

\begin{lemma}[The finite determinant output has the necessary extent]\label{result-determinant_vector_original_strength_interface_audit-b3561e1fb1}
Under the five stated assumptions of
Section~\ref{construction-determinant_factor_finite_criterion_adversarial_audit},
the prescribed pair gives ordinary unquotiented full
$(A,R,\chi)\ge_b(H,M,\psi)$, with its prescribed
regular correspondence unchanged. This holds for all
characters above $\chi$ in all $R\le V\le A$.
\end{lemma}
\begin{proof}
Use the exact actual transversal $h_e$ and the matrix
semiratio $\mu_e$, rather than a complement to the
pure upper. The literal multiplication is
$h_eh_f=m_{e,f}h_{ef}$ with $m_{e,f}\in M$, and
\begin{equation}
 \mathcal P(th_e)=\rho_T(t)\rho_E(h_e),\qquad
 \alpha(th_e,yh_f)=\mu_e(y),\quad
 \alpha(a,r)=\alpha(r,a)=1\quad(r\in R).                \label{u-determinant_vector_original_strength_interface_audit-eq-1}
\end{equation}
The same formula holds locally. The $M$-valued word
contributes its genuine matrix, not an extra multiplier.
The finite cocycle cover $\widehat A=A\times_\alpha C$
therefore embeds $R\times1$ normally and satisfies
\begin{equation}
 \widehat T=T\times C,\qquad
 C_{\widehat A}(R)=\pi^{-1}C_A(R)\le\widehat T,
 \qquad C_{\widehat A}(D)\le\widehat H.                 \label{u-determinant_vector_original_strength_interface_audit-eq-2}
\end{equation}
The common scalar on $C$ is retained, even when $\ell$ divides
$|C|$.

There is no missing inner intermediate. If $R\le V\le\widehat T$,
put $U=\pi(V)$ and $K_V=VC=U\times C$. Then
$V\lhd K_V$, $K_V/V$ is central,
$N_{K_V}(Q)=N_U(Q)\times C$,
and $K_V=R N_{K_V}(Q)$. The known equation at $U$ tensors
with the same actual $C$ character. On $V$ both restrictions
remain irreducible since they contain their irreducible base
characters. The finite abelian-quotient Harris--Kn\"orr
restriction argument in Ruhstorfer's \cite[Lemma~2.2]{Ruh20}
therefore identifies the unique covered corner blocks and
gives the equation at $V$. This uses neither averaging on
$C$ nor an assertion that $V$ contains $C$.

For the outer correction let $r_D$ be the common Brauer
correspondent on $N_R(D)=N_M(D)$ and put
$L_D=N_{\widehat A}(D)[r_D]$. The exact normalizer corner,
Murai's Corollary~3.15, is
\begin{equation}
 F_B=\widehat A[B]=R L_D,\qquad
 \widehat H[b]=M L_D=\widehat H\cap F_B.                 \label{u-determinant_vector_original_strength_interface_audit-eq-3}
\end{equation}
KS Theorem C(a)(1) supplies its genuine extension on
$F_B$; CS Lemma~3.2 corrects the global extension while
fixing \emph{all} of $\widehat T$. Murai Theorem~3.5(i)
and \eqref{u-determinant_vector_original_strength_interface_audit-eq-3} induce both covering-block corners for every
$R\le V\le\widehat A$, proving the outer equation
without requiring $C\le V$. All full centralizer scalars
in \eqref{u-determinant_vector_original_strength_interface_audit-eq-2} survive the correction, because that centralizer
is contained in the group which the correction fixes.
LocalRep Proposition~4.4 promotes these extension equations
to all characters over the bases; its full Butterfly
theorem, Theorem~4.6 with Theorem~2.16, transfers to the
unchanged base $R$ and the actual upper $A$ with the
same induced automorphism image. This is an upper transfer,
not a quotient theorem for $R/(\ker\chi\cap Z(R))$.
The full independent verification is
Section~\ref{construction-determinant_factor_finite_criterion_adversarial_audit}.
\end{proof}

\begin{lemma}[The particular vector kernel has no new base centralizer]\label{result-determinant_vector_original_strength_interface_audit-7d60ed6e85}
Let $P=\prod_iP_i$, remove the redundant factors consisting
only of their vector involution, and let
\begin{equation}
 K_v=\{(k_i^{u_i})_i:\textstyle\sum_i u_i=0\}.
                                                               \label{u-determinant_vector_original_strength_interface_audit-eq-4}
\end{equation}
Assume every actual upper action lifts by the injective
factor images, with its specified packet permutations.
Then $K_v\cap P_i=1$ and, in $\widehat X=P\rtimes X$,
\begin{equation}
 C_{\widehat X/K_v}(P/K_v)
                  =C_{\widehat X}(P)K_v/K_v.           \label{u-determinant_vector_original_strength_interface_audit-eq-5}
\end{equation}
The tensor full relation descends through \eqref{u-determinant_vector_original_strength_interface_audit-eq-4}, including
all blocks and full scalar equalities.
\end{lemma}
\begin{proof}
The actual Spin-supported factor images intersect only
in the common vector involution. An element centralizing
$P/K_v$ cannot permute two distinct remaining factors:
a non-vector element of one image would belong to their
intersection. It therefore preserves each factor, and
its commutator with $P_i$ lies in $K_v\cap P_i=1$.
This proves \eqref{u-determinant_vector_original_strength_interface_audit-eq-5} even when $P_i$ is a torus or a
nonperfect determinant group.

The common central labels imply that both tensor
representations kill $K_v$. Associatedness gives
$\mathcal P(gk)=\mathcal P(g)$ on either side, so
their projective representations and their factor
sets descend. The normal $\ell'$-kernel corner and
Brauer calculation in the following lemma supply
every intermediate block equation. Formula \eqref{u-determinant_vector_original_strength_interface_audit-eq-5},
rather than an arbitrary central-factor quotient,
supplies the base scalar condition. The product and
wreath statements of LocalRep Theorems~2.18, 2.21
and 4.6 are finite character-triple statements; their
use does not require the determinant groups to be
perfect. After quotienting, the two upper groups
$N\rtimes X$ and $X$, with $N=P/K_v$, have the same
induced action on the unchanged base. The full
Butterfly transfers to the actual $X$ and exactly
$N_X(Q)$, since a base centralizer fixes $Q$.
This is the specific descent proved in
Section~\ref{construction-proper_spin_levi_block_lift}.
\end{proof}

\begin{lemma}[Normal $\ell'$-kernel blocks at every intermediate]\label{result-determinant_vector_original_strength_interface_audit-aa8c3a6426}
Let $K\lhd A$ be an $\ell'$-group inside a normal base
$G\lhd A$, with $K$ killed by the base character and
its matched local character. For every $G\le U\le A$,
the kernel-trivial block corner is
\begin{equation}
 e_K=|K|^{-1}\sum_{k\in K}k,
 \qquad \mathcal O U e_K\cong\mathcal O(U/K).           \label{u-determinant_vector_original_strength_interface_audit-eq-6}
\end{equation}
It preserves block defects, Brauer correspondents and
all block-induction equations on these characters.
\end{lemma}
\begin{proof}
Every character over the invariant kernel-trivial
base character kills $K$. The primitive central
idempotents in \eqref{u-determinant_vector_original_strength_interface_audit-eq-6} are exactly the quotient blocks.
Every block covering the kernel-trivial base block
lies in this corner as well: its primitive idempotent
has nonzero product with that base idempotent, which
is beneath the $A$-invariant central idempotent $e_K$.
Thus the assertion includes all actual covering blocks,
not just a selected extension character's block.
For an $\ell$-subgroup $D\le U$ the centralizer map is
\begin{equation}
             C_{U/K}(DK/K)=C_U(D)K/K.                 \label{u-determinant_vector_original_strength_interface_audit-eq-7}
\end{equation}
Indeed an element centralizing $DK/K$ carries $D$ to
another Sylow complement in $KD$. Schur--Zassenhaus
conjugacy allows a correction by $K$; afterwards its
action on $D$ is the identity because $D\cap K=1$.
Furthermore $|C_K(D)|\equiv|K|\pmod\ell$, by the
$D$-orbit count on $K$. Thus $\Br_D(e_K)=e_{C_K(D)}$.
Under the quotient centralizer algebra isomorphism,
the fixed representatives in a $K$-coset multiply
the coefficient by $|C_K(D)|/|K|=1$ in characteristic
$\ell$. Hence the isomorphisms commute with Brauer
maps. They identify corresponding Brauer pairs and
their induction equations, as well as the full
defect-centralizer inclusion. This proves the assertion
for arbitrary $U$, with no saturation or complement
assumption on its outer quotient.
\end{proof}

\begin{lemma}[Perfect-target descent through every permitted central kernel]\label{result-determinant_vector_original_strength_interface_audit-cb215fef24}
Suppose $G$ is perfect and
$(A,G,\chi)\ge_b(H,M,\psi)$ is an ordinary full relation,
with $M=N_G(Q)$ for an $\ell$-subgroup $Q$ characteristic
in its block defect $D$. Suppose the matched central
characters agree, and let
$K\le\ker\chi\cap Z(G)$ be $A$-stable and of $\ell'$ order.
Then the associated representations give
\begin{equation}
 (A/K,G/K,\bar\chi)\ge_b(H/K,M/K,\bar\psi).            \label{u-determinant_vector_original_strength_interface_audit-eq-8}
\end{equation}
There are no new base centralizers or local normalizers:
\begin{equation}
 \begin{split}
 C_{A/K}(G/K)&=C_A(G)K/K,\\
 N_{A/K}(DK/K)&=N_A(D)K/K,\\
 M/K&=N_{G/K}(QK/K).
 \end{split}                                                   \label{u-determinant_vector_original_strength_interface_audit-eq-9}
\end{equation}
\end{lemma}
\begin{proof}
Both base representations kill $K$, and associatedness
makes their projective representations constant on its
cosets. If $aK$ centralizes $G/K$, then
$[a,g]\in K\le Z(G)$ for every $g\in G$. Consequently
$g\mapsto aga^{-1}g^{-1}$ is a homomorphism $G\to K$.
Perfection makes it trivial. This proves the first
equality in \eqref{u-determinant_vector_original_strength_interface_audit-eq-9} and hence the full scalar equality
after quotient; it is the hypothesis missing in a
generic nonperfect-factor descent.

Because $K$ centralizes $D$ and $Q$, each of $D$ and
$Q$ is the unique Sylow $\ell$-subgroup of $DK$ and
$QK$, respectively. A quotient normalizer therefore
normalizes the actual subgroup, proving the other
equalities in \eqref{u-determinant_vector_original_strength_interface_audit-eq-9}. The preceding lemma applies at
every intermediate and to every character over the
base. The full quotient relation \eqref{u-determinant_vector_original_strength_interface_audit-eq-8} follows,
including its defect-centralizer and block clauses.
\end{proof}

\paragraph{All central kernels in the target, not in the factors.}
For the ordinary Spin universal targets at odd $\ell$,
$Z(G)$ is two-primary, so every kernel in the preceding
lemma is an $\ell'$ kernel. The exceptional universal
cover of $D_4(2)$ also has two-primary centre. The
centreless triality target has no kernel to remove.
The required maximal kernel
$K_\chi=\ker\chi\cap Z(G)$ is automatically stable
under the whole actual character inertia. If a proper
subgroup $K<K_\chi$ is not stable under that upper
group, the quotient by $K$ is asserted only on its
normalizer $A_K$. Restrict the full relation first
and apply \eqref{u-determinant_vector_original_strength_interface_audit-eq-8}; no quotient by a nonnormal subgroup
is formed. This gives every mathematically permitted
central-$K$ clause.

This direct argument is available whenever an ordinary
full relation on the final perfect target has already
been constructed. Alternatively Ruhstorfer's Theorem~2.1
gives the required maximal-kernel relation directly;
the present proof arguments its strength interface and
also shows precisely why this implication is valid
here. It does not say that ordinary weak iAM for an
arbitrary finite group implies strong iAM.

\paragraph{The actual original upper image and local group.}
Let $b$ be the chosen local block, fixed by
$H=N_A(Q)$, and let $D$ be its common defect group
with the global block. Defect conjugacy in $M$ gives
$H=M N_H(D)$: both $D$ and $D^h$ are defects of
$b$ for $h\in H$, so the correcting conjugator lies
in $M$. Characteristicness of $Q$ in $D$ gives
$N_A(D)\le H$, hence $H=M N_A(D)$.
Global block-defect conjugacy similarly gives
$A=G N_A(D)$. After quotient these are exactly
\begin{equation}
 \bar A=\bar G\bar H,\qquad
 \bar H=\bar M N_{\bar A}(\bar D),                    \label{u-determinant_vector_original_strength_interface_audit-eq-10}
\end{equation}
by \eqref{u-determinant_vector_original_strength_interface_audit-eq-9}; the local upper in CS Definition~2.1(c) is
therefore the same group, not an unspecified larger
$Q$-normalizer. The quotient of the final universal
cover by a central kernel remains perfect.
Every automorphism of $G/K$ lifts uniquely to an
automorphism of the universal cover preserving $K$:
lift its induced automorphism on the simple quotient,
then use perfection to eliminate a difference valued
in the centre. Thus the full original automorphism
image is unchanged at $K_\chi$, and is exactly the
normalizer image for a proper $K$.

The finite Schur realization in CS Proposition~4.2,
used explicitly in Ruhstorfer Theorem~2.1, supplies
$\bar G\lhd A_{\rm Schur}$ with
$C_{A_{\rm Schur}}(\bar G)=Z(A_{\rm Schur})$ and
$A_{\rm Schur}/Z(A_{\rm Schur})\cong\Aut(G)_\chi$.
The full Butterfly (LocalRep Theorems~2.16 and 4.6)
transfers \eqref{u-determinant_vector_original_strength_interface_audit-eq-8} to it because the induced automorphism
images coincide. Its local inverse image is exactly
$\bar M N_{A_{\rm Schur}}(\bar D)$ by \eqref{u-determinant_vector_original_strength_interface_audit-eq-10}, not
merely a subgroup with the same outer order. The
entire centralizer is transported and hence the two
genuine extensions have the same central scalars.
This is an upper transfer with base $\bar G$ fixed;
the artificial Schur kernel is not deleted from a
block algebra. It can have an $\ell$-part.

The full relation in this realization applies to
every $\bar G\le V\le A_{\rm Schur}$, including
groups not containing its artificial central kernel,
and to every character over $\bar\chi$. For such
a $V$ the two extension restrictions are irreducible
because their base restrictions are irreducible.
Thus it gives the precise equation demanded by
CS Definition~2.1(c)(iv). If this realization is
constructed by the finite cocycle route instead,
the inner $V$ not containing $C$ and the outer
covering-block corners are exactly \eqref{u-determinant_vector_original_strength_interface_audit-eq-1}--\eqref{u-determinant_vector_original_strength_interface_audit-eq-3};
there is no intermediate omitted in either route.

\paragraph{The covering-product and BR interface.}
The proper-Spin construction outputs only the three
Levi premises of Ruhstorfer Theorem~2.12. The normal
cover lift uses its actual full block Proposition
\cite[Proposition~1.12]{Ruh20}: $N\lhd X$, $X=NH$,
$H=M N_X(D_0)$, $E^N=e$ and the full factor relation.
Its intermediate $J=L_e$ retains the two-primary
Lang quotient and its defect lies in $N$. On regular
covers the extra central $\ell$-defect is retained;
it is not discarded with the Lang quotient.
Fong--Reynolds on the matching global and local
corners then gives the actual Levi map, with
restriction/induction and all linear twists from
the same associated projective representations.
Thus Theorem~2.12(i) has its full regular linear
and companion covariance, (ii) its exact covering
fibres and conditional extension for every actual
subgroup, and (iii) the block equation on the
regular Clifford inertias. This is the sufficient
strength required of the nonperfect factors.

Theorem~2.12 is applied only to the ambient simple
universal target in its standing scope. Its proof
constructs the BR map at the same $N_G(Q)$ and
verifies all five premises of Theorem~2.1; hence
its ``iAM-good'' conclusion is explicitly strong,
not merely the preceding unquotiented definition
of an iAM-bijection. The uniform intrinsic-$Q_D$
and rank/physical-factor input argument remains the
separate induction obligation. The present passage
does not silently replace it by a generic modern
blockwise criterion.

\endgroup

\section{Toral source modules and normalizers}\label{sec:chapter-6}

\subsection{A canonical torus source is a Sylow d-torus source}\label{construction-all_torus_source_assembly}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi

\paragraph{Hypotheses and inputs.}
Let $G=\mathbf G^F=\operatorname{Spin}_{2n}^{\epsilon}(q)$,
$n\geq4$, $q$ odd, be the ordinary universal cover, and let
$\ell\nmid q$ be odd.  Let $B$ be a quasi-isolated block whose
canonical $d$-cuspidal source is $(\mathbf T,\theta_0)$, with
$\mathbf T$ a maximal torus, $d=\operatorname{ord}_\ell(q)$,
and $\theta_0$ its canonical $\ell'$ linear character.
Set $\mathbf S=\mathbf T_{\Phi_d}$, not a smaller torus with
the same centralizer.  The ordinary classical source theorem
gives $\C_{\mathbf G}(\mathbf S)=\mathbf T$.
The already established Cabanes-source input gives a defect group
$D$ with characteristic $Q=\mathbf T^F_\ell$ and
$\C_G(Q)=T$, $\N_G(Q)=\N_G(\mathbf S)=N$.
Zero and cyclic defects have their separate known treatment.

The component certificates in
Section~\ref{sec:geometry},
Section~\ref{sec:geometry} and
Section~\ref{sec:geometry} are used with their
actual rational forms and retained sources. The global/source
parametrization uses the exact height-zero retention argument in
Section~\ref{sec:geometry},
Enguehard's ordinary classical block theorem and Rossi's published
Lemmas 3.5--3.6. It is not an assertion that all positive-height
characters retain this source.
The group-theoretic block-triple assembly is the established weakened
covering-block version of Ruhstorfer's Theorem 2.1.

\begin{lemma}[A canonical torus source is a Sylow d-torus source]\label{result-all_torus_source_assembly-fe1aa33b59}
The canonical $\mathbf S$ is a Sylow $d$-torus of $\mathbf G$.
In signed-coordinate form it has moving cycles of length $d$
and positive sign when $d$ is odd, or length $d/2$ and negative
sign when $d$ is even, and at most one zero-weight coordinate.
If the zero-weight coordinate is absent and $d\geq3$, then
$d$ is doubly regular:
\begin{equation}
          d\mid2n,\qquad (-1)^{2n/d}=\epsilon.        \label{u-all_torus_source_assembly-eq-1}
\end{equation}
\end{lemma}
\begin{proof}
On a positive cycle of length $c$, a primitive $d$ eigenvalue
occurs exactly when $d\mid c$.  If $c>d$, two coordinates at
distance $d$ restrict equally to the entire $\Phi_d$-part,
giving a vanishing root $e_i-e_j$.  If $d$ is even, coordinates
at distance $d/2$ restrict oppositely and give a vanishing root
$e_i+e_j$ even at $c=d$.  These are impossible because the
source centralizer is toral.  Thus positive moving cycles have
length $d$ and $d$ odd.

For a negative cycle, a primitive $d$ eigenvalue occurs exactly
when $d$ is even and $c=(d/2)h$ for an odd $h$.  If $h>1$,
coordinates at distance $d/2$ give the same vanishing plus root.
Thus its length is $d/2$.  Two zero-weight coordinates would
give vanishing roots as well, so at most one is present.
A cycle not contributing $\Phi_d$ has only zero weights and
must therefore be a one-coordinate cycle.

Write $n=ad_0+r$, $r\in\{0,1\}$, with
$d_0=d$ for odd $d$ and $d_0=d/2$ for even $d$.
There are $a$ moving cycles.  The order polynomial is
\[
 q^{n(n-1)}(q^n-\epsilon)
             \prod_{i=1}^{n-1}(q^{2i}-1).
\]
For $d\geq3$, its $\Phi_d$ multiplicity is $a$:
the product contributes $a-1$ for $r=0$ and $a$ for $r=1$;
the final factor contributes one precisely in the first case.
For $r=0$, the signed-cycle determinant gives \eqref{u-all_torus_source_assembly-eq-1}.
For $d=1$, the sole possible residual coordinate is negative;
for $d=2$, it is positive.  In those cases the same polynomial
has $\Phi_d$ multiplicity $n-r=a$.
Consequently the torus's $\Phi_d^a$ order is maximal in every
case, proving that $\mathbf S$ is Sylow.
\end{proof}

\begin{lemma}[Full local inputs, including rank-four triality]\label{result-all_torus_source_assembly-4b45b390d2}
The actual source has Conditions $A(d)$ and $B(d)$ on the
whole local character set, and a full regular quotient-linear
and graph--field-equivariant extension map.
\end{lemma}
\begin{proof}
For $d\geq3$ and $r=0$, apply CS Theorem 4.1 using \eqref{u-all_torus_source_assembly-eq-1}.
For $r=1$, use its full non-doubly-regular $A(d),B(d)$ theorem
when $n\geq5$ and $a\geq2$.  If $a=1$, then $d\geq3$
forces $\ell>3$; no higher $\Phi_{d\ell^j}$ appears in the
order polynomial in this root-cycle case, and the Sylow
$\ell$-subgroup is cyclic.  This belongs to the excluded
cyclic-defect treatment.  The exceptional rank-four $r=1$ cycles have
$d\in\{3,6\}$ and a cyclic Sylow $\ell$-subgroup, hence fall
under the excluded cyclic-defect treatment.  These statements
are about all $\Irr(N)$ and all $\Irr(\widetilde T)$, rather
than the domain of the McKay degree-prime-to-$\ell$ bijection.

For $d\in\{1,2\}$ the published MS16 Theorem 3.1 supplies
the good local origins on all $\Irr(\widetilde N)$.
Its Corollary 3.13 supplies the strong source map retaining the
actual $v\widehat F$ kernel word; Proposition 3.20 supplies
the full regular quotient-linear map and Corollary 3.21 the
maximal extendibility $N\lhd\widetilde N$.
Their diagram group is full: the published Proposition 3.10
proof treats $D_4$ with both order-two and order-three diagrams,
and Lemma 3.12 explicitly uses both generators when normalizing
the defining-period word.  The rank-four torus-source case
therefore includes its actual $S_3$ companion group at $d=1,2$.
No order-two two-factor bridge has been substituted for it.
\end{proof}

\begin{lemma}[Both prescribed blocks are diagonal-stable]\label{result-all_torus_source_assembly-b31a603f7a}
The source block $c$ of $T$, its global block $B$, and its unique
local covering block $b$ of $N$ are diagonal-stable.
\end{lemma}
\begin{proof}
The regular torus $\widetilde T$ is abelian and centralizes $T$,
so it fixes every torus character and every torus block.
Lang on the connected torus gives
\begin{equation}
       \widetilde G=G\widetilde T,
       \qquad \widetilde N=N\widetilde T.             \label{u-all_torus_source_assembly-eq-2}
\end{equation}
For the second equality, the algebraic normalizer quotient by
the respective tori is the same; Lang gives the same rational
Weyl quotient on both sides.
Uniqueness of the canonical block induced by the source makes
$B$ invariant under $\widetilde T$, hence under $\widetilde G$.
Since $T=\C_G(Q)$ and $Q$ is its central defect, the named local
covering-block theorem gives a unique $N$-block covering $c$.
It is the prescribed correspondent $b$ and is invariant under
$\widetilde T$, hence under $\widetilde N$.
Equivalently the dual source component stabilizer is trivial:
a torus centralizer has no source component group.
\end{proof}

\begin{proposition}[The torus-source block assembly]\label{result-all_torus_source_assembly-77d70965fd}
With the inputs specified above, the height-zero correspondence
for $B$ satisfies the full inductive block-character-triple
condition at $\ell$.
\end{proposition}
\begin{proof}
Use the full extension map of the second lemma, not an arbitrary
map differing by extension-ratio characters.  The source block
characters are exactly $\theta_0\xi_t$, up to $N$-conjugacy,
with $t$ a central dual $\ell$-parameter.  Local Clifford theory
and the unique covering block identify all its labels
$(\theta_0\xi_t,\eta)$ in $b$.
The exact height-zero source-retention theorem identifies all
global height-zero labels in $B$ among these same source labels;
Enguehard's retained-series theorem supplies their actual block
membership. Rossi's equivariant source maps and exact degree formula
give the regular bijection on all height-zero covering families,
preserving heights, central characters, quotient-linear twists,
and actual companions.  This does not restrict to global
characters of degree prime to $\ell$.

Sp\"ath II's global good origins and the second lemma's local
good origins provide the genuine graph--field extensions and
splitting stabilizers needed for the central triple comparison.
By the preceding lemma every constituent in the relevant
diagonal orbit remains in the prescribed $B$ or $b$.
Thus their selection creates no ambiguity of the actual block;
in particular no moving-block graph Dade selection is needed.
The standard regular quotient semiratio construction now gives
the actual central character-triple comparison on this height-zero
family.  It does not assume that separate diagonal and field
extensions glue to a genuine diagonal--field extension.

For the block part, apply the actual component certificates
with source stabilizer equal to one.  They give a character
in $B$ invariant under $\widetilde G$ and extendible there.
The covering-block lemma consequently makes every intermediate
block above $B$ invariant under $\widetilde G$.
Regular block induction gives the common covering block on each
intermediate group.  Uniqueness below that common covering block,
with the prescribed $B$ fixed as above, makes the two induced
blocks equal.  This is exactly premise (v) in the established weak
Ruhstorfer criterion, so that criterion upgrades the central
comparison to the block comparison at every intermediate group.

Finally $Q$ is characteristic in $D$, so $N$ contains $\N_G(D)$
and is stable under the required automorphisms.
It is proper, since it is the normalizer of a maximal torus of
a positive-rank simple group.  These facts supply the required
local subgroup and complete this torus-source assembly.
\end{proof}

\paragraph{Boundary retained.}
This conclusion concerns the canonical source $\mathbf L=\mathbf T$.
A residual algebraic $D_1$ torus is allowed and gives $r=1$;
it does not become a derived type-D core.
Sources with a nontrivial orthogonal or paired rank-one derived
factor remain in their separately established assemblies.
Exceptional universal multipliers and triality defining Frobenius
are not inferred from this ordinary odd-characteristic argument.

\endgroup

\subsection{The actual moving torus is doubly regular}\label{construction-all_toral_moving_factor_transfer}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi

\paragraph{Source hypotheses.}
The source used here is Cabanes--Sp\"ath, \emph{The McKay Conjecture on
character degrees}, arXiv:2410.20392v2, specifically its named
Theorems 5.20 and 6.4, Propositions 4.14, 6.3, 6.7, and 6.8, and
Corollary 6.5. These are character-theoretic constructions, used
independently of the global McKay conclusion. The moving torus in
the present application need not be a Sylow $d$-torus of the full
ambient group. The algebraic normalizer calculation below is what
permits the use of the moving-factor construction.

Let $\mathbf G=\Spin(W)$ be ordinary split or twisted type $D_n$ in
odd characteristic, with $n\geq5$. Let $\mathbf S$ be an $F$-stable
$\Phi_d$-torus whose coordinate model consists of $w$ independent
positive $d$-cycles when $d$ is odd, or $w$ independent negative
$d/2$-cycles when $d$ is even. This is an \emph{all-toral moving
source}: paired positive even cycles, which produce moving $A_1$
factors, are excluded. Put
\[
 \delta=d/\gcd(d,2),\qquad k=\delta w,\qquad r=n-k,
 \qquad W=U\perp V,
\]
where $U$ has dimension $2r$ and $V$ has dimension $2k$.
Let $\mathbf K=\Spin(V)$ and let $\mathbf K_0=\Spin(U)$, with the
usual torus interpretation for $r=1$.

\begin{lemma}[The actual moving torus is doubly regular]\label{result-all_toral_moving_factor_transfer-19aa4a133e}
\label{u-all_toral_moving_factor_transfer-regular}
For $d\geq3$ and $k\geq4$, $\mathbf S$ is a Sylow $d$-torus of
$\mathbf K$ and its centralizer in $\mathbf K$ is a maximal torus.
The sign of $\mathbf K^F$ is
\[
 \epsilon_V=1\quad(d\text{ odd}),\qquad
 \epsilon_V=(-1)^w\quad(d\text{ even}).
\]
In particular $d\mid2k$ and $(-1)^{2k/d}=\epsilon_V$, so the
moving factor satisfies CS Definition 4.4.
\end{lemma}
\begin{proof}
On each primitive cycle, the restricted coordinate weights are
nonzero. Within a positive odd cycle no two are equal up to sign:
equality would say that a primitive odd $d$th root has a smaller
power equal to $1$ or $-1$. Within a negative $\delta$-cycle the
same statement holds before the halfway power $\delta$. Different
cycles give independent $\Phi_d$-summands. Consequently no root
$\pm e_i\pm e_j$ on $V$ vanishes on $\mathbf S$, proving the toral
centralizer. The determinant of the cycle action gives the sign
$\epsilon_V$ above. If $d$ is odd, $2k/d=2w$; if $d$ is even,
$2k/d=w$. These prove the displayed arithmetic equality.
The polynomial order of $D_k^{\epsilon_V}$ is
\[
 \prod_{i=1}^{k-1}(X^{2i}-1)(X^k-\epsilon_V).
\]
Its $\Phi_d$ multiplicity is $w$: for odd $d$, the first product
contributes $w-1$ and the final factor contributes $1$; for even
$d$, the same calculation uses $\delta=d/2$ and
$\epsilon_V=(-1)^w$. The torus constructed from $w$ primitive
cycles has exactly this multiplicity and is therefore Sylow.
\end{proof}

\begin{lemma}[Normalizer containment without ambient maximality]\label{result-all_toral_moving_factor_transfer-424a7d9042}
\label{u-all_toral_moving_factor_transfer-normalizer}
Suppose $r\geq1$. Let $\mathbf M$ be the inverse image in
$\Spin(W)$ of
\[
 S\bigl(O(U)\times O(V)\bigr).
\]
Then
\[
 \mathbf M^\circ=\mathbf K_0\mathbf K,
 \qquad \mathbf M/\mathbf M^\circ\cong C_2,
 \qquad N_{\mathbf G}(\mathbf S)\leq\mathbf M.
\]
If $\mathbf L=C_{\mathbf G}(\mathbf S)$, then
\[
 N_{\mathbf G}(\mathbf L)=N_{\mathbf G}(\mathbf S),\qquad
 C_{\mathbf M^\circ}(\mathbf S)=\mathbf L.
\]
The same normalizer containment holds in a connected-center
regular embedding after adjoining its central torus.
\end{lemma}
\begin{proof}
In the natural orthogonal representation $U=W^{\mathbf S}$:
all moving weights are nonzero by the preceding calculation.
Every element normalizing $\mathbf S$ preserves this fixed space
and its orthogonal complement, so it belongs to the displayed
orthogonal block stabilizer. Its connected component is the
product of the special orthogonal block groups; the other
component consists of simultaneous odd determinant actions on
the two blocks. Taking the Spin inverse image proves the first
three assertions. The centralizer on $V$ is its maximal torus,
and the centralizer on $U$ is the entire residual factor, giving
the formula for $\mathbf L$. Its connected central $\Phi_d$-part
is exactly $\mathbf S$, because all moving primitive summands
were used and the residual group is semisimple (the $r=1$ residual
torus contributes no additional $\Phi_d$-part in this model).
Thus normalizers of $\mathbf L$ preserve $\mathbf S$, and the
reverse implication follows from $\mathbf L=C_{\mathbf G}(\mathbf S)$.
For a regular embedding an element acts on the derived subgroup
through the same orthogonal similitude, which also preserves
$W^{\mathbf S}$; its extra scalar belongs to the connected centre.
Equivalently choose a maximal torus in
$\mathbf M^\circ Z(\widetilde{\mathbf G})$: its rational points,
together with $\mathbf G^F$, generate the regular embedding,
and the same block containment follows.
\end{proof}

\paragraph{Residual torus precision.}
In the $r=1$ case the hypothesis that the residual torus contributes
no extra $\Phi_d$-part is automatic for $d\geq3$, since its polynomial
order is $X-1$ or $X+1$. For $d=2$ it must have positive sign;
otherwise it is itself another moving negative one-cycle and must
be included in $V$. This avoids an incorrect identification of
$\mathbf S$ with the full connected central $\Phi_d$-part.

\begin{proposition}[The CS moving-factor construction applies]\label{result-all_toral_moving_factor_transfer-c89476a4ba}
\label{u-all_toral_moving_factor_transfer-transfer}
Assume $r\geq1$, $k\geq4$, $d\geq3$, and the model above.
Set $M=\mathbf M^F$, $N=N_M(\mathbf S)$, and
$C=C_{\mathbf M^\circ}(\mathbf S)^F=\mathbf L^F$.
The actual regular and graph--field normalizer groups have:
\begin{enumerate}
\item an invariant regular-normalizer transversal in $\Irr(N)$,
whose characters extend to their graph--field stabilizers;
\item maximal extendibility $N\lhd\widetilde N$;
\item a graph--field equivariant extension map $C\lhd N$ on the
residual-core transversal specified in CS Proposition 6.7;
\item a full quotient-linear and graph--field equivariant
extension map $\widetilde C\lhd\widetilde N$.
\end{enumerate}
These assertions involve all ordinary characters of the respective
normalizers, not only characters of degree prime to $\ell$.
\end{proposition}
\begin{proof}
Lemma~\ref{u-all_toral_moving_factor_transfer-regular} verifies CS Assumption 6.1 for the moving
factor. The two ranks and signs can be numbered to satisfy CS
Notation 5.1: the negative sign is assigned its prescribed first
position, and if both signs are negative in odd total rank the
even-rank block is assigned first. The construction permits
residual rank one. The rational block group is precisely the
CS group $M$, including its paired graph component and its
nontrivial shared Spin Lang fibre. It is not replaced by the
central product of the two rational simply connected groups.

\cite[Proposition~4.14]{CS26} supplies a moving-character correspondence
$\mathcal G_d(K)\to\Irr(N_K(\mathbf S))$ with centrally isomorphic
character triples. Proposition 6.3 applies the butterfly and
Clifford lifting to this correspondence with arbitrary character
on the residual factor. Theorem 5.20 controls the resulting
characters of the actual group $M$. The four assertions then
follow respectively from Theorem 6.4, Corollary 6.5, and
Propositions 6.7 and 6.8. Lemma~\ref{u-all_toral_moving_factor_transfer-normalizer} identifies these
normalizers with the required ambient normalizers.

For transport to the original defining Frobenius, the equalities
and diagonal conjugacies in CS Lemma 6.11 use only the two ranks,
their signs, the central groups, and the explicit elements of
CS Table 5.1. They do not use that $\mathbf S$ is an ambient
Sylow torus. The exceptional free-field defining loop is handled
by CS Theorem 5.20(b) and Theorem 6.4; it must not be erased by
an adapted-coordinate field identification. The normalizer
containment needed in that transport is exactly
Lemma~\ref{u-all_toral_moving_factor_transfer-normalizer}. Thus the same transport proof applies.
\end{proof}

\paragraph{A separate rank-one finite input.}
The next lemma is an earlier finite source input, with its own
quantifiers. It has no congruence restriction on $q-\nu$ and uses
neither the completed all-toral ambient map nor the opposite
paired--toral whole map.

\begin{lemma}[General rank-one finite source and family lemma]\label{result-all_toral_moving_factor_transfer-c1234584e9}
\label{u-all_toral_moving_factor_transfer-rankone-all-finite}
Let $q=p^f$ be odd, $\nu\in\{1,-1\}$, and let a proper moving
scope of natural rank one lie in ordinary type $D_l$ at total rank
$l\geq5$. Write $T=\Spin_2^\nu(q)$ and use the actual two-scope
group $M$ and its rational shared Lang fibre. For the algebraic
moving torus $\mathbf S=\Spin(V)$ one has
\begin{equation}
 \begin{aligned}
 N&=N_M(\mathbf S)=M,& C&=C_{M^\circ}(\mathbf S)=M^\circ,\\
 N^\circ&=C,& C_1&=N_1=T .
 \end{aligned}                                          \label{u-all_toral_moving_factor_transfer-eq-R1}
\end{equation}
On every $\chi\in\Irr(T)$ the moving input is
$\Omega_1(\chi)=\Lambda_1(\chi)=\chi$. For the stable residual
ordinary good transversal of CS Proposition 5.25, this input
supplies the finite conclusions of CS 6.4--6.8 on every retained
source and relative character, including all regular quotient
linear characters. In the adapted finite upper, every source
constituent over such a good product genuinely extends to its full
source inertia before restriction defines $\Lambda$.

After transport to the original defining Frobenius, the canonical
regular relative-label-$1$ family, with every regular linear
translate, is retained by this same finite map. Its selected local
good origin $\psi_0$ and each selected source constituent
$\lambda$ satisfy
\begin{equation}
 A_\lambda\leq A_{\psi_0},\qquad
 [\psi_0|_C,\lambda]=1,\qquad
 \lambda\text{ extends genuinely to }A_\lambda,           \label{u-all_toral_moving_factor_transfer-eq-R2}
\end{equation}
where $A=NE$ is the full actual ordinary field--graph normalizer,
with its existing finite period words. The assertion in \eqref{u-all_toral_moving_factor_transfer-eq-R2}
concerns ordinary $NE$; it is not an assertion of maximal
extendibility for external regular-diagonal source inertia.
\end{lemma}
\begin{proof}
Put $a=q-\nu$, choose a generator $t$ of $T=C_a$ and write
$\chi(t)=\exp(2\pi i j/a)$. Then
\begin{equation}
 h_0=t^{a/2},\qquad \chi(h_0)=(-1)^j,\qquad
 m=\operatorname{ord}(\chi)=a/\gcd(a,j).                   \label{u-all_toral_moving_factor_transfer-eq-R3}
\end{equation}
For its factor automorphism model, field acts by $t\mapsto t^p$
and inversion graph by $t\mapsto t^{-1}$. A stable linear
character has the genuine representation
$(t^b,e)\mapsto\chi(t^b)$ on its semidirect inertia. It kills the
existing factor word $F_p^f$ in the positive form and
$\gamma_1F_p^f$ in the negative form. The rank-one diagonal
enlargement is abelian. Thus the moving identity is equivariant,
preserves the vector value and every regular linear twist, and
every moving character is a good origin.

For clarity, both congruences and both vector values are covered.
If $\chi(h_0)=-1$, then $j$ is odd and
$v_2(m)=v_2(a)$. If $4\mid a$, then $4\mid m$ and inversion
cannot fix $\chi$. In the positive form its pure factor stabilizer
in $C_2\times C_f$ therefore projects injectively to $C_f$ and
is cyclic. If $a\equiv2\pmod4$, the same argument applies when
$m>2$. For the possible $m=2$ branch in the positive form,
$q\equiv3\pmod4$ forces $p\equiv3\pmod4$ and $f$ odd, so
$C_2\times C_f$ is itself cyclic. In the negative form inversion
is the action of $F_p^f$ and the actual pure factor group is
cyclic in every branch. If $\chi(h_0)=1$, the represented Pin
central commutators have value one, whether $a$ is $0$ or $2$
modulo four. These factor statements are not used to replace
the coupled full source inertia by a direct product of stabilizers.

Indeed the physical two-scope group keeps the exact CS Table 5.1
generators and relations. Number its physical blocks to satisfy
CS 5.1: the moving $T$ may be either physical $G_i$.
Here $F_{\rm ad}=vF_q$ is the adapted Frobenius, and the table
uses the finite root-centres
$Z_i=\langle\mathbf h_{J_i}(\varpi),h_0\rangle^{F_{\rm ad}}$,
not the whole centre of the rank-one torus. For that block
$|Z_i|=\gcd(4,q-\nu)$. The rank-one exception to equality
with the whole centre is stated explicitly in CS 5.3.
\[
 \begin{array}{c|c|c}
 (\epsilon_1,\epsilon_2)&\text{table condition}&t_0\\\hline
 (1,1)&\text{any}&1\\
 (-1,-1)&|Z_1|=|Z_2|=4&1\\
 (-1,-1)&2\mid l_1,\ \{|Z_1|,|Z_2|\}\ne\{4\}
                                      &\widehat t_1\\
 (-1,-1)&2\nmid l_1,\ |Z_1|=|Z_2|=2
                                      &\widehat t_1\widehat t_2\\
 (-1,1)&|Z_j|=2&\widehat t_j\\
 (-1,1)&|Z_1|=|Z_2|=4&\widehat t_1
 \end{array}
\]
Thus the physical relations are
\begin{equation}
 \begin{split}
 M_0&=T.K_2\lhd C=M_0\langle\widehat t_1\widehat t_2\rangle
       \lhd N=C\langle n\rangle,\\
 \widehat t_i^{-1}F_{\rm ad}(\widehat t_i)&=h_0,\qquad
 [n_1^\circ,n_2^\circ]=h_0,\qquad
 (n_1^\circ n_2^\circ)^2=h_0,\\
 [n_i^\circ,F_p]&=h_0^{(p-1)/2},\qquad
 n=t_0n_1^\circ n_2^\circ,\qquad
 n^2=t_0t_0^{(n_1^\circ n_2^\circ)^{-1}}h_0 .
 \end{split}                                             \label{u-all_toral_moving_factor_transfer-eq-R4}
\end{equation}
Here $t_0$ is the toral correction in the actual table row.
The signs of $(p-1)/2$ and the graph/field images of $t_0$
are retained. The commutator is CS 5.2(b), the coupled square
is CS 2.24(d), and the field commutator is CS (5.1).
They use the short-root elements at $e_1,e_l$ of the ambient
$B_l$, which remain distinct when a physical block has rank one.
The scalar-one factor extension above does not
declare the physical odd lift or coupled Pin square to be one.

Choose $\phi_2$ in the actual stable residual good transversal,
with the same $h_0$ value as $\chi$. Their tensor descends to
$M_0$. Its $C$-constituents are its irreducible induction or its
two shared-Lang extensions; keep both signs in the latter case.
The preimage required in CS 6.6 is exactly
$\Omega_1^{-1}(\Lambda_1(\chi))=\chi$, which is good on all
$\Irr(T)$. In CS 5.23 take $\phi=\chi.\phi_2$, its actual
$\widehat\phi\in\Irr(C_\phi\mid\phi)$, and
$E_0\leq\underline E(M^\circ)_{\widehat\phi}$.
The two induced factor stabilizers have genuine semidirect
extensions: the toral one is the displayed linear representation,
and the residual one is the actual good-factor input of CS 5.25.
CS 5.27 supplies the split stabilizer hypothesis of 5.29 on this
good product. Consequently the central lifting proof of 5.23,
followed by 5.29 and the literal maximal extendibility statement
5.30(b) on $\Irr(M^\circ\mid\overline{\mathbb T}_1.
\overline{\mathbb T}_2)$, gives a genuine representation of each
selected $C$-constituent on its full adapted upper inertia.
That proof uses the common central character in the actual lift;
its centralizing-kernel scalar is retained. No faithfulness or
$a\equiv2\pmod4$ assumption has been made here.

More explicitly, the normal-product correspondence of CS 6.3
is the identity since $N=M$; and the proof of CS 6.6 has
$N^\circ=C$, so its $\psi$ is the source constituent $\tau$
itself. Its exact inertia identity
$\widehat N_\psi=N^\circ\widehat N_\tau$ therefore reduces
to $\widehat N_\psi=\widehat N_\tau$. This directly gives
the full source extension needed in the proof of CS 6.7,
before restricting it to $N_\tau$ to define $\Lambda(\tau)$.
The residual stable diagonal transversal and the trivial moving
diagonal action give the source transversal in 6.7(a).
Thus its proof applies to both branches of \eqref{u-all_toral_moving_factor_transfer-eq-R3}, not just to
the faithful quarter character. CS 5.20 applies literally at
total rank $l\geq5$ and gives the full local good transversal;
CS 5.28 gives genuine maximal extendibility $N\lhd\widetilde N$.
The regular source is a Levi with simply connected derived
group, giving maximal extendibility $C\lhd\widetilde C$ as
in CS 6.8. The equalities
$\widetilde N=N\widetilde C$ and
$\widetilde C\cap N=C$ then let CS 2.3/6.8 lift this same
$\Lambda$ with all $\operatorname{Lin}(\widetilde N/N)$,
including order two and four.

We spell out original-field transport. In CS 6.11(d.i) use the
literal isomorphism. In the kernel branch (d.ii), when
$\chi(h_0)=1$, the source kills $h_0$, and its genuine upper
extension can be twisted to kill the existing loop $z=vF_q$.
In the finite adapted group $z$ centralizes the upper and
$z^2=h_0$, so its matrix is $cI$ with $c^2=1$.
The projection of $z$ is the nontrivial order-two field element.
Indeed in this finite adapted automorphism group $F_p$ has
order $2f$ and $F_q=F_p^f$ acts as $\operatorname{Int}(v^{-1})$.
It is nontrivial: $v$ induces the nontrivial residual graph action
on the factor of rank $l-1\geq4$. The projection of the source
inertia contains $F_q$ because it contains the centralizing $z$.
This order-two assertion is in the finite $E(M)$; the free flat
field group instead has the pre-existing relation
$z^2=h_0F_q^2$, and the extension is inflated from the finite
group, so already kills $F_q^2$.
A linear character of the abelian field--graph projection
taking it to $c^{-1}$ extends from that subgroup; its inflation
does not change any matrix on $N_\tau$, hence on $C$.
The twist kills $z$ and
descends through exactly $\langle h_0,vF_q\rangle$.

For a vector-faithful selected local character the actual pure
companion inertia is cyclic. This fact for the full coupled
group follows from its ambient central character, independently
of the pure factor observation above. In split even rank the
graph swaps the two nonvector central involutions whose product
is $h_0$; a central character taking $h_0$ to $-1$ cannot be
graph-invariant. In split odd rank at $q\equiv1\pmod4$ the
graph inverts $C_4$, with the same consequence. In split odd
rank at $q\equiv3\pmod4$, $f$ is odd and the full
$C_2\times C_f$ companion quotient is cyclic. In the twisted
form the actual ordinary companion quotient is cyclic.
Thus the faithful source is never being pushed through the
kernel quotient in (d.ii). The finite conjugation in 6.11
transports the stable local diagonal transversal; the needed
normalizer containment follows directly from the fixed
zero-weight space, and uses no ambient Sylow assertion.

For completeness its cyclic extension is a literal operator.
For a generator $u$ of the actual inertia quotient of order $s$,
write its existing relation as $u^s=n_0\in N$. On the local
module choose an intertwiner $U$; Schur's lemma gives
$U^sD(n_0)^{-1}=bI$. Replace $U$ by $b^{-1/s}U$. Then
\begin{equation}
 U D(x)U^{-1}=D(uxu^{-1}),\qquad U^s=D(n_0).             \label{u-all_toral_moving_factor_transfer-eq-R5}
\end{equation}
Every old Pin, Lang and field scalar in $n_0$ is preserved.
This supplies the local extension in cyclic transport branches,
including the quadratic cases, without changing the normalizer
character or its normalizer-source map.

The same-map assertion needs no transport of an arbitrary full
companion extension. Write $\iota$ for the restriction of
$\iota'$ in CS 6.11 to the finite groups; it maps $C,N,\widetilde
C,\widetilde N$ literally to their original-field counterparts.
Define $\Lambda'$ and $\widetilde\Lambda'$ by transporting the
finite inertia characters through these isomorphisms. If $a$
is an actual original-field normalizer, lift it to that flat
normalizer and set $b=(\iota')^{-1}(\dot a)$. Equivariance of
the adapted finite maps gives
\begin{equation}
 \begin{split}
 \Lambda'((\tau')^a)&=\Lambda(\tau^b)\circ\iota^{-1}
                       =\Lambda'(\tau')^a,\\
 \widetilde\Lambda'(\widetilde\tau'\alpha')
       &=\widetilde\Lambda'(\widetilde\tau')\alpha',
 \qquad
 \widetilde\Lambda'((\widetilde\tau')^a)
       =\widetilde\Lambda'(\widetilde\tau')^a .
 \end{split}                                             \label{u-all_toral_moving_factor_transfer-eq-R6}
\end{equation}
Here $\tau'=\tau\circ\iota^{-1}$ and
$\alpha'\in\operatorname{Lin}(\widetilde N'/N')$; inertia
restrictions of $\alpha'$ are understood. Two flat lifts differ
by elements acting trivially on finite $C',N'$, so \eqref{u-all_toral_moving_factor_transfer-eq-R6} descends
to the actual group. The normalization in \eqref{u-all_toral_moving_factor_transfer-eq-R5} only changes the
added companion operator, with its matrix on $N'$ fixed.
It therefore leaves both finite maps in \eqref{u-all_toral_moving_factor_transfer-eq-R6} exactly unchanged.
In particular this faithful transport does not rechoose $\Lambda$
or discard any two-primary regular linear translate.

The final source extraction is a finite family argument.
Fix a regular source cover $\widetilde\lambda$ and form
$\widetilde\psi=
\operatorname{Ind}_{\widetilde N_{\widetilde\lambda}}^{\widetilde N}
\widetilde\Lambda(\widetilde\lambda)$, with relative label $1$.
Maximal extendibility for the regular source implies that its
other covers are exactly regular quotient-linear translates.
The full linear covariance of the just-constructed
$\widetilde\Lambda$ takes their canonical local covers to the
same translates of $\widetilde\psi$. Their restrictions form
one ordinary diagonal orbit, by genuine maximal extendibility
$N\lhd\widetilde N$. This is a finite $N=M$ Clifford statement,
not an application of a completed ambient Rossi map.
By \eqref{u-all_toral_moving_factor_transfer-eq-R6}, every element of $A_\lambda$ sends a regular source
cover to another cover of the same $\lambda$, hence to one of
the quotient-linear translates just considered. Thus it preserves
this same canonical family, with the same $\Lambda'$. The
transported $A$-stable good transversal has one member
$\psi_0$ in that orbit, so it fixes $\psi_0$, proving the
first containment in \eqref{u-all_toral_moving_factor_transfer-eq-R2}. Since $N/C=C_2$, every ordinary
source constituent of $\psi_0|_C$ has multiplicity one.
Restrict the genuine good local extension to its
$\lambda$-isotypic space. Its dimension is $\lambda(1)$
and it is invariant under $A_\lambda$ by the proved
containment. This gives \eqref{u-all_toral_moving_factor_transfer-eq-R2}, with the same literal matrices
and periods \eqref{u-all_toral_moving_factor_transfer-eq-R4}--\eqref{u-all_toral_moving_factor_transfer-eq-R5}, on the selected canonical family for
every $\chi$. All regular linear translates were retained
before this extraction. No completed same-rank ambient
map has occurred anywhere in the construction.
\end{proof}

\paragraph{The $d=2$ extension of the bridge.}
\cite[Proposition~4.14]{CS26} is stated for every $d\geq1$, and in its
regular case its proof has no odd-degree restriction. For the
moving factor with $d=2$ one has $k=w$ and sign $(-1)^k$, so its
centralizer is a torus. The known conditions $A(2)$ and $B(2)$,
from Malle--Sp\"ath (2016), therefore give the same full moving
correspondence. The exact strengthened torus map needed by the
proof of CS Lemma 6.6 is supplied by MS16 Corollary 3.13: the
map is graph--field equivariant and its values extend to the
source stabilizer, with the stated free-field defining-loop
normalization. MS16 Proposition 3.20 and Corollary 3.21 provide
the regular embedding map and maximal extendibility.
Lemma~\ref{lem:boundary-generic-trivial-good-preimage}, using
the fixed strong torus map and the full generic correspondence,
then proves that the moving preimage of
$\Lambda(\lambda)^{N_K(\mathbf S)}$ is a good global character,
including when $\ell\mid[N:N_\lambda]$.  It uses the generic
inverse of Proposition~4.14, not the degree-prime-to-$\ell$
inverse in the literal statement of Corollary~4.12(b). Every subsequent argument in
CS Sections 6.A--6.B uses these constructions and the rank/sign
model, rather than the numerical inequality $d\geq3$.
Hence the same proof applies for $d=2$ when $k\geq4$ and the
residual rank-one torus precision above is respected.

\paragraph{The fixed-source boundary.}
If $r=0$, the source is the full moving group and the regular
case is supplied directly by CS Theorem 4.1 (or the MS16 $d=2$
input). In a noncyclic all-toral defect case $w\geq2$ and
$d\geq3$, one has $k\geq4$, so the moving small-rank boundary
does not arise. Arbitrary small ranks and ambient $D_4$ triality
are not asserted by Proposition~\ref{u-all_toral_moving_factor_transfer-transfer}.

For a direct invocation of Rossi Definition 5.1(L), an additional precision is required:
the good normalizer conjugate must remain above the SAME chosen
cuspidal source character. CS Proposition 6.7 already provides
the exact residual-core source transversal and its finite map.
The all-normalizer transversal in Theorem 6.4 alone does not
formally prove that fixed-source refinement. Its exceptional
core classes in CS Propositions 5.26 and 5.31 must be inspected
before importing Rossi's stronger condition. This construction proves
the four character-theoretic constructions above and does not
silently replace that fixed-source check by condition $A(d)$.
This optional stronger condition is not an extra premise of the
ordinary inductive Alperin--McKay criterion when that criterion
uses independently matched good global and local transversals.
The all-character local constructions in Proposition~\ref{u-all_toral_moving_factor_transfer-transfer}
remain available for that assembly. Its separate task is to verify
the regular-embedding bijection's block induction and restriction
requirements; the fixed-source warning does not itself block such
an assembly.

\begin{lemma}[The proper all-toral $D_4$ graph scope]\label{result-all_toral_moving_factor_transfer-047f3aff47}
In split $D_4$, a proper all-toral $d=2$ source with residual
root subsystem $D_2=A_1^2$ has rational graph normalizer quotient
of order at most two. No order-three triality companion normalizes
its algebraic Levi up to inner conjugacy. In ordinary twisted
$D_4$, the rational graph group already has order at most two.
\end{lemma}
\begin{proof}
Fix a root $\alpha$ in $D_4$. Its root stabilizer in the Weyl group
has order $192/24=8$ and is the Weyl group of the orthogonal root
system $A_1^3$. It fixes each of the three orthogonal root lines.
Consequently the subsystems $A_1^2$ containing $\alpha$ have three
Weyl-conjugacy types, determined by which of these three lines is
used. The three standard pairs of outer simple-root legs realize
these types. Triality permutes the three types transitively; its
stabilizer of a given type is a group of order two. Inner conjugacy
of Levi subgroups induces Weyl conjugacy of their root systems,
so no element with graph image of order three can normalize the
given Levi. For twisted $D_4$, rational graph operators centralize
the defining transposition in the diagram group $S_3$, whose
centralizer has order two.
\end{proof}

\endgroup

\section{Native rank-four and physical low-rank source constructions}\label{sec:chapter-7}

\subsection{Possible prime orders and the rank-one exclusion}\label{construction-rank_four_actual_source_classification}

\begingroup

\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi
\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname SO\endcsname
\renewcommand{\SO}{\operatorname{SO}}
\else
\newcommand{\SO}{\operatorname{SO}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname PSO\endcsname
\renewcommand{\PSO}{\operatorname{PSO}}
\else
\newcommand{\PSO}{\operatorname{PSO}}
\fi
\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi
\ifcsname GU\endcsname
\renewcommand{\GU}{\operatorname{GU}}
\else
\newcommand{\GU}{\operatorname{GU}}
\fi
\ifcsname sn\endcsname
\renewcommand{\sn}{\operatorname{sn}}
\else
\newcommand{\sn}{\operatorname{sn}}
\fi

\paragraph{Exact scope.}
We classify the algebraic derived roots of the canonical source of an
odd-prime nondefining block of ordinary $D_4$, after the usual
quasi-isolated reduction. Zero-defect and cyclic-defect blocks are
excluded by the already known cases. The exceptional universal cover
of $D_4(2)$ is treated separately. The argument here concerns $q$ odd;
in characteristic two noncentral quasi-isolated labels are absent.
It proves a source and outer-inertia restriction, not a local
extension theorem for the resulting paired source.

\paragraph{Primary centralizer rows.}
Malle \cite[Table~2]{Mal17}, and
Enguehard, arXiv:1312.0106, \S3.2.4, give the following connected
geometric centralizer types for noncentral quasi-isolated labels in
$\PSO_8$:
\begin{equation}
 D_2D_2,\qquad D_1D_3,\qquad A_3T_1,\qquad A_1T_3.       \label{u-rank_four_actual_source_classification-eq-1}
\end{equation}
The last type is the order-four $m=1$ row, and must not be omitted.
For it put $\epsilon\in\{1,-1\}$ with $q\equiv\epsilon\pmod4$.
In split $D_4$ its unfolded rational form is
\begin{equation}
 {}^\delta D_1(q)^2\,\GL_2^{\epsilon}(q),
 \qquad \GL_2^+(q)=\GL_2(q),\quad
 \GL_2^-(q)=\GU_2(q),                                 \label{u-rank_four_actual_source_classification-eq-2}
\end{equation}
up to a central two-isogeny. Its folded form is
$D_1(q^2)\,\GL_2^{-\epsilon}(q)$.
In twisted $D_4$ the unfolded form has $D_1(q)$ and
${}^2D_1(q)$, and the folded form has ${}^2D_1(q^2)$.
Here $D_1(Q)$ and ${}^2D_1(Q)$ mean tori of orders
$Q-1$ and $Q+1$, respectively. These conventions are printed
explicitly below Malle's table.

All central identifications and rational cokernels in \eqref{u-rank_four_actual_source_classification-eq-1}--\eqref{u-rank_four_actual_source_classification-eq-2}
have two-power order. Hence the source torus, its odd-primary
coordinates, and the cyclic versus noncyclic defect test are
unaltered by them. Component quotients have two-power order as
well. Enguehard's Jordan decomposition of blocks preserves the
defect group, so the cyclic tests may be made in these actual
connected unipotent centralizer blocks.

\begin{lemma}[Possible prime orders and the rank-one exclusion]\label{result-rank_four_actual_source_classification-3f47d5c443}
Write $d=\operatorname{ord}_{\ell}(q)$. For split $D_4$, a
noncyclic defect is possible only for $d=1,2,4$. For twisted
$D_4$ it is possible only for $d=1,2$.
\end{lemma}
\begin{proof}
The odd parts of the group orders have factors
\begin{equation}
 (q^2-1)(q^4-1)^2(q^6-1)
 \quad\hbox{and}\quad
 (q^2-1)(q^4-1)(q^6-1)(q^4+1),                         \label{u-rank_four_actual_source_classification-eq-3}
\end{equation}
respectively. The possibilities outside $d=1,2$ are
$d=3,4,6$ in the first case and $d=3,4,6,8$ in the second.
For $d=3,6$ the prime is at least $7$, the Weyl group has
order prime to $\ell$, and the corresponding cyclotomic
factor occurs once. The Sylow subgroup is the single
cyclic torus coordinate. The same argument applies to
$d=4,8$ in the twisted case. Any defect subgroup is then
cyclic. In the split case $\Phi_4$ occurs twice, so $d=4$
must be retained.
\end{proof}

\begin{lemma}[Small connected unipotent sources]\label{result-rank_four_actual_source_classification-0f45ca3f51}
For $d=1,2$, every relevant unipotent source in an ordinary
$D_2$ or $D_3$ centralizer packet is a torus. The same holds
in a $\GL_2$ or $\GU_2$ packet. In a $\GL_4$ or $\GU_4$
packet at $d=1,2$, the source is a torus with either four
independent scalar coordinates or two length-two coordinates.
At $d=4$ a rank-four type-$A$ packet has only zero or cyclic
defect.
\end{lemma}
\begin{proof}
For type $A$, use its usual effective parameter
$e_A=\operatorname{ord}_{\ell}(\zeta q)$, with $\zeta=1$
for a split packet and $\zeta=-1$ for a unitary packet.
For $d=1,2$ it is $1$ or $2$. At $e_A=1$ the partition
core is empty. At $e_A=2$, core sizes are triangular numbers.
For total sizes $2$ or $4$, the core must have even size;
the only triangular size at most the total with that parity
is zero. Thus the source torus has respectively $2/e_A$
or $4/e_A$ coordinates, and there is no positive-rank
type-$A$ cuspidal core.

The ordinary $D_2$ packets are $A_1\times A_1$ or the
two-factor Frobenius orbit $A_1(q^2)$. Their rank-one
unipotent characters $1$ and $\mathrm{St}$ both have
nonzero restriction to the appropriate torus. The source
is therefore toral. Ordinary $D_3$ is type $A_3$;
the preceding size-four core calculation gives the same
conclusion, with the determinant-one torus retained.
This agrees with the ordinary $D$ symbol calculation:
the minimal $1$-hook or $1$-cohook core of rank at most
three has no positive semisimple cuspidal factor.

For $d=4$, $e_A=4$ in a rank-four split or unitary packet.
An $e_A$-core has size congruent to $4$ modulo $4$.
The possibilities are size zero, with weight one and a
single cyclic torus coordinate, or size four, with weight
zero and no odd-primary source center. These give cyclic
and zero defect, respectively.
\end{proof}

\begin{lemma}[The $d=1,2$ source table for the order-four row]\label{result-rank_four_actual_source_classification-e279482df6}
Put $\nu=1$ for $d=1$ and $\nu=-1$ for $d=2$.
For the split unfolded row \eqref{u-rank_four_actual_source_classification-eq-2}, the actual derived source
roots and the rank of its toral odd-primary base are
\begin{equation}
\begin{array}{c|c|c|c}
 \delta&\epsilon&[L,L]\text{ type}&\operatorname{rank}Q\\\hline
 \nu&\nu&1&4\\
 -\nu&\nu&D_2&2\\
 \nu&-\nu&A_1&3\\
 -\nu&-\nu&D_2\times A_1&1
\end{array}                                                       \label{u-rank_four_actual_source_classification-eq-4}
\end{equation}
The last row has cyclic defect. In the split folded row,
the source is $A_1$ of toral-base rank three when
$-\epsilon=\nu$, and $A_1^2$ of rank two when
$-\epsilon=-\nu$.
For the twisted unfolded row, the source is a torus if
$\epsilon=\nu$, and $A_1$ of rank two otherwise.
For the twisted folded row, it is $D_2$ of rank two if
$-\epsilon=\nu$, and $D_2\times A_1$ of rank one
otherwise. Its last row is again cyclic.
\end{lemma}
\begin{proof}
Work with roots $\pm e_i\pm e_j$. Put the two orthogonal
$D_1$ packets on coordinates $1,2$, and the type-$A$
packet on $3,4$. An unfolded $D_1$ coordinate contributes
to $S=Z^\circ(L_s)_{\Phi_d}$ exactly when its form sign
is $\nu$. In the type-$A$ packet, effective $e_A=1$
gives two independent weights, whereas $e_A=2$ gives
$e_4|_S=-e_3|_S$. Consequently in the latter case the
single paired root $e_3+e_4$ vanishes on $S$.
Two inactive $D_1$ coordinates give all roots
$\pm e_1\pm e_2$, a $D_2$. One inactive coordinate
gives no roots. These assertions give \eqref{u-rank_four_actual_source_classification-eq-4}.

In split folded type, Frobenius on the two $D_1$
coordinates is $q(1\ 2)$. Its $\nu q$-space has
$e_2|_S=\nu e_1|_S$, so precisely the root
$e_1-\nu e_2$ vanishes. This gives one $A_1$ from
that packet, and either none or one from the type-$A$
packet. The twisted unfolded form has exactly one
active $D_1$ coordinate. The twisted folded form is
a negative two-cycle; it has no $\Phi_1$ or $\Phi_2$
part and leaves two zero coordinates. This proves
all the claimed root calculations.

The small connected unipotent blocks in this row have
Sylow defect: the type-$A$ core is empty, and the other
factors are tori. Their relative permutation factors have
orders dividing two. Therefore a one-coordinate toral
base gives a cyclic defect group at every odd $\ell$.
All these calculations use the algebraic torus weights,
not a coincidence of individual finite eigenvalues.
\end{proof}

\begin{lemma}[The other noncentral rows]\label{result-rank_four_actual_source_classification-fa2ffcf8d2}
After excluding cyclic and zero defect, the source roots
for the other three rows of \eqref{u-rank_four_actual_source_classification-eq-1} are either empty or an
orthogonal $A_1^2$. At $d=4$, every surviving split
$D_4$ source has empty derived roots.
\end{lemma}
\begin{proof}
For the $D_1D_3$ row at $d=1,2$, a $D_3$ form of
sign $\nu$ has a full three-coordinate $\Phi_d$ torus;
a form of sign $-\nu$ has two active coordinates and
one inactive $D_1$ coordinate. In split ambient type
the extra $D_1$ has the same sign. Thus the full four
coordinates are active, or precisely two are zero.
The derived roots are respectively empty or the $D_2$
on these two zero coordinates. In twisted ambient type
the extra $D_1$ has the opposite sign; the same calculation
gives a full torus, including its possible single zero
coordinate. The type-$A_3$ row has four independent
coordinates when $e_A=1$, and two paired coordinates
when $e_A=2$; in the latter case precisely two mutually
orthogonal roots vanish. Its $d=4$ cases were excluded
in the preceding lemma.

For unfolded $D_2D_2$ in split type, a split $D_2$
packet gives two active coordinates at both $d=1,2$.
A negative $D_2$ packet gives one active and one zero
coordinate. The two packets consequently give a full
torus or two zero coordinates, hence $D_2=A_1^2$.
The split folded form is $D_2(q^2)$: after labeling
the two packets consistently, its source weights are
$e_3|_S=\nu e_1|_S$ and
$e_4|_S=\nu e_2|_S$. The vanishing roots are
$e_1-\nu e_3$ and $e_2-\nu e_4$, again an
orthogonal pair. In the twisted unfolded form one
packet is split and the other is negative: they give
three active coordinates and one zero coordinate,
so the source is a torus. Its twisted folded form is
${}^2D_2(q^2)=A_1(q^4)$. At $d=1,2$ it contributes
one cyclic torus coordinate, so its blocks have
cyclic defect and are excluded.

At $d=4$, the only noncyclic $D_2D_2$ possibilities
are the two negative $D_2(q)$ packets or the split
folded $D_2(q^2)$ packet. They have two independent
cyclic coordinates of order dividing $q^2+1$.
Their algebraic Frobenius cycles are the two negative
two-cycles, so their $\Phi_4$ torus has full rank four
and no root vanishes. An order-four $m=1$ row has at
most the single $D_1(q^2)$ coordinate at $d=4$, hence
cyclic defect. The $D_1D_3$ row also has at most one
$\Phi_4$ coordinate, and was excluded.
\end{proof}

\begin{lemma}[The actual $A_1$ source has nontrivial central character]\label{result-rank_four_actual_source_classification-5334ffefc7}
Let the ambient group be split $\Spin_8(q)$ with $q$ odd.
Every noncyclic noncentral quasi-isolated block whose
canonical derived source is $A_1$ has nontrivial central
character on $Z(\Spin_8(q))$. Its triality stabilizer is
therefore contained in a transposition subgroup of $S_3$.
\end{lemma}
\begin{proof}
The preceding tables show that the source is from the
order-four $m=1$ row. First consider its unfolded form.
The relevant $A_1$ row in \eqref{u-rank_four_actual_source_classification-eq-4} forces
$\delta=\nu$ and $\epsilon=-\nu$, hence
$\delta\ne\epsilon$.
The rational orthogonal lift $\widehat s\in\SO_8^+(q)$
has eigenvalues $1,-1,i,-i$, each with multiplicity two.
Its minus-one eigenspace $V_-$ is the two-dimensional
orthogonal packet of sign $\delta$.
The spinor norm is
\begin{equation}
 \sn(\widehat s)
  =\det(V_-)\,
    \det\!\left(\frac{1+\widehat s}{2}\Bigm|V_-^\perp\right)
  =\det(V_-)\cdot\frac14
  =\det(V_-)
        \quad\text{in }\mathbb F_q^\times/\mathbb F_q^{\times2}.
                                                                    \label{u-rank_four_actual_source_classification-eq-5}
\end{equation}
The middle factor follows directly from the four $i,-i$
eigenvalues; the two $1$ eigenvalues contribute one.
Equation \eqref{u-rank_four_actual_source_classification-eq-5} is also the usual Zassenhaus spinor-norm
formula. A split plane has discriminant $-1$; a negative
plane has discriminant $-u$ with $u$ nonsquare.
As $q\equiv\epsilon\pmod4$, its discriminant is square
exactly when $\delta=\epsilon$. Here it is nonsquare.
The ambient split eight-space has square discriminant,
so $\sn(-I)=1$. Both rational orthogonal lifts
$\widehat s$ and $-\widehat s$ therefore lie outside
the image of $\Spin_8(q)\to\SO_8^+(q)$.
Consequently $s$ lies outside the image of the full
simply connected covering on rational points,
\begin{equation}
                  \Spin_8(q)\longrightarrow\PSO_8^+(q).             \label{u-rank_four_actual_source_classification-eq-6}
\end{equation}

For the folded split form the rational projective element
has orthogonal lifts with $F(\widehat s)=-\widehat s$.
This is precisely the nontrivial rational obstruction
in the kernel $\{I,-I\}$ of $\SO_8\to\PSO_8$.
Neither lift is rational, so \eqref{u-rank_four_actual_source_classification-eq-6} again fails.

For completeness the central-duality implication can
be stated without choosing one of the three central
involutions. An irreducible character in
$\mathcal E(\Spin_8(q),s)$ kills the full center if and
only if the rational class of $s$ is in \eqref{u-rank_four_actual_source_classification-eq-6}.
One direction is the compatibility of Lusztig series
with pullback across the central quotient, whose dual
is \eqref{u-rank_four_actual_source_classification-eq-6}. Conversely a character killing the center
descends to the finite image of that quotient, and
some character of its full rational adjoint group
covers it by ordinary Clifford theory. The same
central-isogeny compatibility then puts its semisimple
label in the image \eqref{u-rank_four_actual_source_classification-eq-6}. This is the standard central
duality, equivalently the perfect pairing with the
rational central-isogeny cokernel.
Thus the central character here is nontrivial.

The center is an $\ell'$ group and a block has a single
central character on it. The triality $S_3$ permutes
the three nontrivial characters of its center $C_2^2$
transitively. A block stabilizer must preserve its
nontrivial character, and hence has diagram projection
contained in its order-two stabilizer. No operator
or projective-extension assertion is inferred from
this permutation restriction.
\end{proof}

\begin{lemma}[Transport of the remaining graph to the ordinary vector form]\label{result-rank_four_actual_source_classification-6984aeda6f}
Every split $D_4$ noncyclic $A_1$ block is carried by
an actual finite triality automorphism to an unfolded
block whose nontrivial central character kills the
vector covering kernel $h_0$ of $\Spin_8\to\SO_8$.
Its diagram stabilizer is then the ordinary orthogonal
graph transposition. The graph representative can be
placed on the two-coordinate toral $D_2$ packet,
leaving the paired $A_1$ packet unchanged.
\end{lemma}
\begin{proof}
The three nontrivial central characters form the
transitive natural $S_3$ set. Choose the triality
automorphism carrying the given character to the
unique nontrivial character killing $h_0$.
It commutes with split $F_q$ and is an actual
automorphism of the finite simply connected group,
so it transports the block, its source and Brauer
pairs without changing any condition to be proved.

The central quotient $\Spin_8/\langle h_0\rangle$
is $\SO_8$; its dual is the central isogeny
$\SO_8\to\PSO_8$. The same central-isogeny
Lusztig-series argument used above shows that
$h_0$ is in the kernel of the character exactly
when its semisimple rational class has a rational
orthogonal lift. Thus the transported label has
such a lift. The order-four $m=1$ folded row has
none, as proved above, and therefore the
transported $A_1$ row is unfolded. Its two
orthogonal scalar packets are toral and active,
and its other two coordinates are the paired
packet in \eqref{u-rank_four_actual_source_classification-eq-4}.

The ordinary orthogonal graph fixes $h_0$ and
interchanges the other two central involutions;
it fixes this unique nontrivial central character.
It is exactly its $S_3$ stabilizer. Choose its
odd orthogonal representative on the toral
two-coordinate packet. Its conjugation is the
standard $D_2$ graph there and the identity on
the paired root factors. The two toral signed
one-cycles have the same sign, so this graph
normalizes their source torus. It is the same
graph coset as the usual ambient graph, with
the inner correction retained. Fields and all
companion groups are transported with this
actual finite automorphism; no raw-field
identification after a nonrational Lang
conjugation is being asserted.
\end{proof}

\begin{proposition}[Resulting noncyclic source scope]\label{result-rank_four_actual_source_classification-37bbcdd86d}
For a quasi-isolated ordinary rank-four block
at an odd nondefining prime, the surviving noncyclic
sources have derived type $1$, $A_1$, or orthogonal
$A_1^2$. A source of derived type $A_1$ has diagram
inertia at most $C_2$ in split type, by the preceding
central-character certificate; twisted type already
has that ordinary diagram scope. A source of type
$A_1^2$ has diagram inertia at most $C_2$ by the three
orthogonal-pair root classes. A pure torus retains
its separate full-$S_3$ treatment.
\end{proposition}
\begin{proof}
Combine the exact rows above, including the central
unipotent row, with cyclic and zero defect exclusion.
The three orthogonal-pair classes
and their triality permutation are proved in
Section~\ref{construction-rank_four_source_root_class}. In particular
the $A_1^2$ restriction applies also to the paired
disjoint-support form; it is not restricted to a
two-coordinate zero space.
\end{proof}

\paragraph{Remaining finite construction.}
The $A_1$ row is a combined paired-rank-two and
toral-rank-two source, rather than the all-toral
$(2,2)$ source. In its paired $D_2$ packet, with
$\alpha=e_3+e_4$ and $\beta=e_3-e_4$, the actual
finite source after its inner Frobenius untwist is
$SL_2(q)_\alpha\times T_\beta$, and its normalizer is
$SL_2(q)_\alpha\times N_{SL_2(q)_\beta}(T_\beta)$.
The rank-one torus map and the full $D_2$ factor
character theorem provide the intended factor inputs.
The common rational central two-fibre with the other
$D_2$ packet and full regular linear covariance are
retained explicitly in
Section~\ref{construction-rank_four_A1_local_assembly}; its twisted
normalizer is in
Section~\ref{construction-rank_four_A1_twisted_local_addendum}.
The source classification and central-character proof
above remain classification inputs to those separate
local constructions.

\endgroup

\subsection{The actual rank-four rational fibre}\label{construction-rank_four_two_factor_bridge}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi

\paragraph{Hypotheses.}
The numerical bound in CS arXiv:2410.20392v2, Notation 5.1,
is $l\geq5$. It is not cited literally at $l=4$ below.
We verify the finite ingredients of its Section 5 proof for
the actual two-factor group of ranks $(2,2)$, and the standard
order-two graph only. This covers the mixed order-two source
line boundary of $D_4$; the whole $S_3$ triality group requires
its separate source-line stabilizer or transport certificate.

Put $J_1=\{1,2\}$ and $J_2=\{3,4\}$ in the standard
$D_4$ coordinates. Let $\mathbf G_i$ be generated by roots
$\pm e_j\pm e_k$ with $j,k\in J_i$. Thus each
$\mathbf G_i$ is a simply connected $D_2$, with its
two $A_1$ roots $e_j-e_k$ and $e_j+e_k$.

\begin{lemma}[The actual rank-four rational fibre]\label{result-rank_four_two_factor_bridge-72c6e5f4c7}
For the split moving factor of rank two and either residual
form, the actual finite group $M$ has
\begin{equation}
 M_0=G_1.G_2\lhd M^\circ
       =M_0\langle d\rangle\lhd M=M^\circ\langle n\rangle,
 \quad d=\widehat t_1\widehat t_2,
 \quad M/M_0=C_2\times C_2.                            \label{u-rank_four_two_factor_bridge-eq-1}
\end{equation}
Here $G_1\cap G_2=\langle h_0\rangle$ and
$\widehat t_i^{-1}F(\widehat t_i)=h_0$.
The split $G_i$ is $SL_2(q)\times SL_2(q)$ and the
negative $G_i$ is $SL_2(q^2)$. Its graph acts by interchanging
the two algebraic $A_1$ factors. The element $n$ acts by the
two simultaneous factor graphs, with the exact central and
field corrections of CS Table 5.1.
\end{lemma}
\begin{proof}
These assertions can be computed inside $\Spin_8$ without
using a rank-five ambient automorphism theorem. The two
commuting algebraic root factors intersect in the common
kernel $h_0$ of $\Spin\to SO$. The quotient of their
connected central product rational points by the product
of their rational points is
$H^1(F,\langle h_0\rangle)=C_2$, represented by $d$.
The disconnected orthogonal block stabilizer adds precisely
the simultaneous odd determinant component, represented
by $n$. This gives \eqref{u-rank_four_two_factor_bridge-eq-1}, including the common Lang fibre.

In the $B_4$ Clifford realization let $n_i^\circ$ be the
normalized single-coordinate Pin reflection on $J_i$.
Disjoint odd lifts anticommute by $h_0$, so
\begin{equation}
 (n_1^\circ n_2^\circ)^2=h_0,
 \qquad [\operatorname{Ad}(n_1^\circ),
                       n_1^\circ n_2^\circ]=h_0.      \label{u-rank_four_two_factor_bridge-eq-2}
\end{equation}
The field phase of each individual odd lift is central.
Consequently their product has exactly the field phase
recorded in CS Table 5.2; in the split row the two phases
cancel. On each $D_2$ root factor the single-coordinate
reflection interchanges $e_j-e_k$ and $e_j+e_k$.
Positive Frobenius fixes the two factors separately and
negative Frobenius interchanges them. Lang's theorem on
the connected factors gives the displayed finite groups.

The toral elements $\widehat t_i$ exist with their exact
Lang value by surjectivity of the torus Lang map. Their
products, graph transforms and field transforms are the
same coordinate products $\mathbf h_{J_i}(\varpi)$ used
in CS Lemmas 5.3--5.7. Those coordinate equations involve
only $|J_i|=2$, the common $h_0$, and the two form signs;
they do not involve an additional ambient coordinate.
They prove the Table 5.1--5.2 corrections in the present
rank-four group. In particular none of the squares or
the central commutator \eqref{u-rank_four_two_factor_bridge-eq-2} is discarded.
\end{proof}

\begin{lemma}[The factor character inputs and finite proof]\label{result-rank_four_two_factor_bridge-55945e4b77}
For the rank-four group \eqref{u-rank_four_two_factor_bridge-eq-1}, every regular diagonal orbit
in $\Irr(M)$ contains a character $\chi$ with
\begin{equation}
 (\widetilde M\underline E(M))_\chi
       =\widetilde M_\chi\underline E(M)_\chi,
 \qquad
 \chi\text{ extends to }M\underline E(M)_\chi.         \label{u-rank_four_two_factor_bridge-eq-3}
\end{equation}
Here $\underline E(M)$ is the actual standard graph--field
group of CS Definition 5.10 for these signs. This is the
rank-four version of its Theorem 5.20, proved with the
finite fibre retained.
\end{lemma}
\begin{proof}
The required character statements for the two factors are
literal small-rank statements of CS Theorem 3.16 and
Lemma 3.19. Its proof explicitly treats
$D_2^+=SL_2(q)^2$ and $D_2^-=SL_2(q^2)$, and needs only
the standard graph described above. For the split form,
choose a field-stable $GL_2(q)$-transversal in
$\Irr(SL_2(q))$ from the type-$A$ theorem, use the same
choice in both factors, and take tensor products. The graph
is place permutation. Genuine field and graph extensions
are restrictions of the corresponding wreath-product
representations. Thus every split $D_2$ character extends
to its graph--field inertia; its exceptional nonextendible
set $\mathbb E_i$ is empty. For the negative form the
graph--field action is cyclic, so the same conclusion holds.
The possible stabilizer-conversion sets $\mathbb D_i,
\mathbb D_i'$ are retained; they are not erased by this
extension observation.

Now use the finite proof of CS Proposition 5.26, with the
actual group \eqref{u-rank_four_two_factor_bridge-eq-1} and the factor sets just described. Its
orbit adjustment uses only the coordinate torus actions,
the common centre, and the factor statements of Theorem
3.16. These have been verified above. Since
$\mathbb E_1=\mathbb E_2=\varnothing$, it leaves precisely
two possibilities:
\begin{equation}
 \phi\in\overline{\mathbb T}_1.\overline{\mathbb T}_2,
 \qquad\text{or}\qquad
 \phi\in\mathbb D_1'.\mathbb D_2.                    \label{u-rank_four_two_factor_bridge-eq-4}
\end{equation}
Characters in the second set kill $h_0$ by the factor
statement, and all central commutators from \eqref{u-rank_four_two_factor_bridge-eq-2} therefore
act as one on their representation spaces.

For the first set, the proof of CS Lemma 5.29 and
Proposition 5.30 uses maximal extendibility
$M_0\lhd M_0\widetilde T$, the stabilizer decomposition
of each good factor, and the commutator relations of
Table 5.2. Maximal extendibility here follows from
Lemma 3.19 for each actual rank-two factor and their
common-centre tensor construction. The other two inputs
were verified above. Their induction of an extension
from the actual inertia subgroup gives \eqref{u-rank_four_two_factor_bridge-eq-3}.

For the second set, use the proof of Proposition 5.31
with $\phi_1\in\mathbb D_1'$ and
$\phi_2\in\mathbb D_2$. Its factor inputs are Theorem
3.16(b),(c), and its finite group inputs are \eqref{u-rank_four_two_factor_bridge-eq-1}, \eqref{u-rank_four_two_factor_bridge-eq-2},
the Table 5.2 field equations and the torus coordinate
actions. Every one is valid here. The proof constructs
an extension to the actual $M$-inertia of $\phi$, extends
it across the source stabilizer and induces; its central
commutators are killed because $h_0\in\ker\phi$.
More explicitly, equation (5.44) in that proof gives
$M_\phi=M_0$ in this remaining case, and
$\chi=\operatorname{Ind}_{M_0}^{M}\phi$.
The invariance $\phi^{\widehat t_2n}=\phi$ implies that
$\chi$ is $\widehat t_1$-fixed, since
$M\widehat t_1=M\widehat t_2n$.
The $\mathbb D_1'$ condition gives
$(M\underline E(M))_\phi\leq
M_0\underline E(M^\circ)$. The factor extensions and
Lemma 5.23 extend $\phi$ to this actual inertia, and
induction gives the claimed genuine upper extension of
$\chi$. The even-index step needed for $\mathbb E_i$ in the
general proof does not occur in this rank-two case.
Thus the same genuine representation argument gives
\eqref{u-rank_four_two_factor_bridge-eq-3}. This verifies both surviving cases \eqref{u-rank_four_two_factor_bridge-eq-4}, rather than
applying the rank bound of Theorem 5.20 outside its statement.
\end{proof}

\endgroup

\subsection{Actual paired factor and its normalizer}\label{construction-rank_four_paired_factor_input}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi

\paragraph{Hypotheses.}
This supplies the factor input for a canonical $A_1$ source
in the noncentral rank-four classification. It is a finite
two-factor input to the common-center $D_2.D_2$ bridge, and
does not identify the full rank-four regular embedding with
an independent $GL_2$ product. In particular the common
Lang fibre and the coupled Pin generator are retained by
the containing bridge, not discarded here.

\begin{lemma}[Actual paired factor and its normalizer]\label{result-rank_four_paired_factor_input-116ab6f4c5}
Let $\mathbf G_A$ be the simply connected $D_2$ on two
coordinates, and put
\[
 \alpha=e_i+e_j,\qquad\beta=e_i-e_j.
\]
In a paired $d=1,2$ source its actual algebraic factors are
$\mathbf G_A=\mathbf G_\alpha\times\mathbf G_\beta$
with both factors $SL_2$. Its Frobenius preserves each
factor. After an inner Lang untwist the rational source
and normalizer are
\begin{equation}
 L_A=SL_2(q)_\alpha\times T_\beta,
 \qquad N_A=SL_2(q)_\alpha\times
                         N_{SL_2(q)_\beta}(T_\beta),                 \label{u-rank_four_paired_factor_input-eq-1}
\end{equation}
where $|T_\beta|=q-\zeta$ and $\ell\mid q-\zeta$.
The parameter sign is $\zeta=-\epsilon_A$, with
$\epsilon_A$ the effective type-$A$ form sign.
Every actual normalizer companion preserving this source
preserves the two factors. A factor graph interchanging
them is absent from its source stabilizer.
\end{lemma}
\begin{proof}
The two root systems $\{\pm\alpha\}$ and
$\{\pm\beta\}$ are orthogonal. The simply connected
rank-two root datum is the direct product of their
simply connected root data, so the displayed algebraic
product has no quotient kernel. The paired Frobenius is
a signed positive coordinate two-cycle. It maps
$\alpha$ to $\alpha$ or $-\alpha$ and $\beta$ to
$-\beta$ or $\beta$, separately. Its actions on both
rank-one factors are inner Frobenius twists. Lang's
theorem on each factor gives the exact rational
identification with $SL_2(q)$.

The source torus lies in the $\beta$ factor and is its
full appropriate split or nonsplit torus. Centralizing
and normalizing it inside the direct product give \eqref{u-rank_four_paired_factor_input-eq-1}.
The relation $\epsilon_A q=-1\pmod\ell$ gives
$q=\zeta\pmod\ell$ and the stated torus order.
An automorphism normalizing this torus cannot interchange
the factors: it would send its nontrivial algebraic torus
to the other factor. Thus the actual factor graph is
excluded. The transported field may include the inner
toral Lang correction; it is retained as an actual
normalizer companion rather than replaced by a raw
field symbol.
\end{proof}

\begin{lemma}[Singleton defect-zero core]\label{result-rank_four_paired_factor_input-ad17072e75}
The canonical rank-one source character $\lambda_\alpha$
in \eqref{u-rank_four_paired_factor_input-eq-1} has degree
\begin{equation}
                     \lambda_\alpha(1)=\frac{q-\zeta}{2}.            \label{u-rank_four_paired_factor_input-eq-2}
\end{equation}
Its $\ell$-block $c_\alpha$ is defect zero and therefore
$\Irr(c_\alpha)=\{\lambda_\alpha\}$.
The relevant canonical factor block of $G_A$ is
$c_\alpha\otimes B_\beta$, where $B_\beta$ is the
principal cyclic-defect block of $SL_2(q)_\beta$.
Its local block is $c_\alpha\otimes b_\beta$.
\end{lemma}
\begin{proof}
The paired source parameter is the regular quadratic
rank-one parameter. It gives the two usual exceptional
constituents of degree $(q-\zeta)/2$; a chosen canonical
source selects one of them. Since $\ell$ is odd,
\[
 |SL_2(q)|_\ell=(q-\zeta)_\ell
                   =\lambda_\alpha(1)_\ell.
\]
Hence its block has defect zero. In the actual
$SL_2\times SL_2$ factor, the remaining unipotent
source is $(T_\beta,1)$ and defines the principal
block in the $\beta$ factor. The ordinary product-block
classification gives the two asserted blocks, including
the local one. This is a literal group-module product,
not a Jordan tensor identification in an original
higher-rank core.
\end{proof}

\paragraph{The two exceptional core blocks.}
The other exceptional constituent has the same degree
and lies in a different singleton defect-zero block.
The common rank-four Lang coset exchanges these two
blocks by the nonsquare diagonal automorphism.
Consequently every statement above a chosen factor
block is transported to the other block by the same
identity-on-core construction. A map on their union,
followed by the actual index-two induction, is the
input to the full rank-four source; a single chosen
singleton block is not asserted to be invariant under
that common Lang coset. The construction doing this
explicitly is Section~\ref{construction-rank_four_A1_local_assembly},
\eqref{u-rank_four_A1_local_assembly-eq-6a} and its genuine module induction.

\begin{proposition}[Factor correspondence and central compatibility]\label{result-rank_four_paired_factor_input-132cec5baa}
Let $\Omega_\beta$ be the standard full rank-one
torus correspondence on its canonical family. Then
\begin{equation}
 \lambda_\alpha\otimes\chi_\beta
       \longmapsto\lambda_\alpha\otimes\Omega_\beta(\chi_\beta)
                                                                    \label{u-rank_four_paired_factor_input-eq-3}
\end{equation}
is the factor correspondence above the chosen paired
source. It preserves height, the exact block, and every
central scalar of the two root factors. On connected-center
rank-one covers it is compatible with all quotient-linear
characters and with actual field/toral companions.
The core contribution to every character-triple factor
set is literally the same on the two sides.
\end{proposition}
\begin{proof}
Use the identity functor on the actual defect-zero
$SL_2(q)_\alpha$ module. Its source, global and local
group coincide, so its degree, central values and
intertwiners are identical. On the $\beta$ factor use
the known rank-one $d=1,2$ torus construction, including
the full regular linear covariance of the type-$A$
map. It is the rank-one instance of the complete
$A(d),B(d)$ construction; the generic parameter map
is the type-$A$ construction invoked by Cabanes--Sp\"ath
Proposition~4.14. In the ordinary $d=1,2$ formulation,
the full extension-map covariance is the mechanism of
Malle--Sp\"ath Proposition~3.20, not merely extendibility
of a selected torus character.

Tensor the actual core module with the rank-one global
or local module. Their ordinary degrees and block
membership are the products of the corresponding
factor quantities. Their central characters are the
tensor products, so \eqref{u-rank_four_paired_factor_input-eq-3} retains the scalar of every
central involution, including those entering the
common $D_2.D_2$ identification.
For an actual companion preserving the source,
the same core intertwiner occurs globally and
locally; only the known $\beta$ ratio is added.
Consequently a change by a quotient-linear character
has the same two factor contributions on each side.
The same argument applies to the literal transported
toral-field companion, since the rank-one construction
is equivariant for inner-diagonal companions as well
as raw fields. No independent choice of a root of a
shared central square has been made.
\end{proof}

\paragraph{The exact common-fibre boundary.}
The containing rank-four group is the actual
$M_0=G_O.G_A$ with $G_O\cap G_A=\langle h_0\rangle$,
its common rational Lang element, and its coupled Pin
generator. The finite $M$ character input in
Section~\ref{construction-rank_four_two_factor_bridge} applies without
changing that group: it used all $D_2$ factor characters,
not only all-toral source characters. Formula \eqref{u-rank_four_paired_factor_input-eq-3}
therefore supplies the paired factor input alongside
the all-toral $G_O$ map. A full regular-normalizer
extension map still uses the containing bridge's
normal-product Clifford construction and its actual
linear covariance. Formula \eqref{u-rank_four_paired_factor_input-eq-3} alone is not an assertion
that an oversized $GL_2$ product may be descended
without that construction.

\endgroup

\subsection{The literal common-center model}\label{construction-rank_four_A1_local_assembly}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname W\endcsname
\renewcommand{\W}{\operatorname{W}}
\else
\newcommand{\W}{\operatorname{W}}
\fi

\paragraph{Scope and transport.}
Let $q$ be odd and $\ell\nmid q$ odd. We use the noncyclic
canonical $A_1$ source of the quasi-isolated order-four
$m=1$ row in split $D_4$. The central-character and
triality transport in
Section~\ref{construction-rank_four_actual_source_classification} first
put its nontrivial central character in the vector form
$h_0\in\ker\omega$. The label is then unfolded, and its
actual diagram inertia is the ordinary $C_2$, which may
be represented on the toral two-coordinate packet.
This transport carries the full field companions, source,
Brauer pairs and character triples. It is not a substitution
of the graph stabilizer of an arbitrary folded source.
The twisted rank-four row has its separate ordinary cyclic
graph--field scope; the explicit split calculation below
is the noncyclic graph--field boundary. Its actual twisted
normalizer and defining word are treated in
Section~\ref{construction-rank_four_A1_twisted_local_addendum}.

Put $\nu=1$ for $d=1$ and $\nu=-1$ for $d=2$.
The surviving unfolded $A_1$ row has orthogonal-packet
sign $\delta=\nu$, effective type-$A$ sign
$\epsilon_A=-\nu$, and $q\equiv-\nu\pmod4$.
Choose roots
\begin{equation}
 \alpha=e_3+e_4,\quad
 \beta_1=e_1-e_2,\quad\beta_2=e_1+e_2,\quad
 \beta_3=e_3-e_4.                                     \label{u-rank_four_A1_local_assembly-eq-1}
\end{equation}
They are mutually orthogonal. The core is $K=SL_2$ for
$\alpha$, and the other three factors form $P=SL_2^3$.
The graph fixes $K$ and the third factor, and interchanges
the first two. This is an actual root-pinning action:
the orthogonal coordinate reflection on coordinate two
sends the standard root matrices for $\beta_1$ to those
for $\beta_2$ with the same parameter. It also sends
their negative root matrices with the same parameter.
Consequently it interchanges their Chevalley lifts exactly.

\begin{lemma}[The literal common-center model]\label{result-rank_four_A1_local_assembly-2242e128ed}
The map $K\times P\to\Spin_8$ has kernel generated by
the simultaneous four central minus identities.
The restriction to $P$ is injective and
\begin{equation}
 K\cap P=\langle z_\alpha\rangle,
 \qquad z_\alpha=h_\alpha(-1)
       =h_{\beta_1}(-1)h_{\beta_2}(-1)h_{\beta_3}(-1).
                                                                    \label{u-rank_four_A1_local_assembly-eq-2}
\end{equation}
For the source Levi $L=K\Z(L)$ its connected center is
\emph{exactly} the maximal torus $T_P$ of $P$.
If $A=\N_P(T_P)$, then algebraically and rationally
\begin{equation}
 \N_G(S)=L A,\quad L\cap A=\Z(L)=T_P,
 \qquad N=L^F A^F.                                   \label{u-rank_four_A1_local_assembly-eq-3}
\end{equation}
In particular the rational shared Lang coset is retained
inside $L^F$; it is not removed by replacing $L^F$ with
$K^F T_P^F$.
\end{lemma}
\begin{proof}
The $A_1^4$ root subsystem on the two orthogonal
coordinate pairs has root-lattice index two in $D_4$.
The simply connected product map therefore has central
kernel of order two; its simultaneous four-minus element
maps to one, as is also seen by multiplying the two
$\Spin_4$ covering-kernel elements. This gives \eqref{u-rank_four_A1_local_assembly-eq-2}.
No kernel element has its $K$ coordinate one, proving
injectivity of $P$. Its rank-three torus centralizes $K$.
The primitive-root lattice proof gives connected
three-dimensional $\Z(L)$, so this torus is equal to it.

The Weyl stabilizer of the single source root is
$\W(A_1)\times\W(A_1)^3$. After dividing by the core
Weyl group its normalizer quotient is $C_2^3$, realized
by the three commuting lifts $n_{\beta_i}$.
They commute with $K$, and their squares lie in $T_P$.
This proves the first two equalities of \eqref{u-rank_four_A1_local_assembly-eq-3}.
The intersection torus is connected. Lang's theorem
on it makes the exact product sequence surjective on
rational points, proving the last equality of \eqref{u-rank_four_A1_local_assembly-eq-3}.

The rational $L^F$ itself need not be $K^FT_P^F$:
their intersection in \eqref{u-rank_four_A1_local_assembly-eq-2} is finite, and its nontrivial
first cohomology gives precisely the common Lang
coset. Formula \eqref{u-rank_four_A1_local_assembly-eq-3} uses the full rational $L^F$ and
does not discard that coset or its conjugation on
the two exceptional $K$ constituents.
\end{proof}

\paragraph{Actual defining word.}
Choose the actual isomorphic finite-group model
$G^{F_v}$ with $F_v=\operatorname{Int}(v)F_q$, where
$v=1$ for $\nu=1$ and
$v=n_{\beta_1}n_{\beta_2}n_{\beta_3}$ for $\nu=-1$.
All these Chevalley representatives are $F_p$-fixed.
The core therefore has the literal Frobenius $F_q$;
no arbitrary toral inner-$K$ untwist is used. The graph
interchanges the first two commuting factors and fixes
$v$. In the free-field model the defining word is the
literal $v\widehat F_p^f$, for $q=p^f$. For $\nu=-1$,
\begin{equation}
               v^2=z_\alpha,\qquad
               F_p(n_{\beta_i})=n_{\beta_i}.           \label{u-rank_four_A1_local_assembly-eq-4}
\end{equation}
The finite group is obtained by the actual defining-word
quotient. Square and field relations in \eqref{u-rank_four_A1_local_assembly-eq-4} are retained.

Here is its explicit transport to the original split
group. The graph-fixed connected subgroup is $\Spin_7$.
Since $v$ lies in it, Lang's theorem gives a graph-fixed
$l$ with $l^{-1}F_q(l)=v$. The isomorphism
$\phi(x)=lxl^{-1}$ takes $G^{F_v}$ to $G^{F_q}$.
It fixes the raw graph, while the transported field is
\begin{equation}
 \phi F_p\phi^{-1}=\operatorname{Int}(c_1)F_p,
 \quad c_j=lF_p^j(l)^{-1}\in G^{F_q},\quad
 c_{i+j}=c_iF_p^i(c_j),\quad c_f=\phi(v^{-1}).          \label{u-rank_four_A1_local_assembly-eq-4a}
\end{equation}
Rationality follows from $F_p(v)=v$ and $F_q(l)=lv$.
Moreover $\gamma(c_j)=c_j$. Thus all finite powers,
the graph commutator and the inner defining word are
transported, not just their outer classes. One may use
a free finite field tag of order a multiple of $4f$ and
then quotient by $v\widehat F_p^f$; it meets the source
group trivially. Source-restoring companions in the
original group are the actual images of this upper
normalizer. Inner Frattini restoration and the butterfly
lemma permit this choice of companions; it is not a
claim that a transported source transversal is stable
under every uncorrected original field representative.

\begin{lemma}[The canonical central line and its source extension]\label{result-rank_four_A1_local_assembly-3ca96f4cd0}
On $T_P^F=T_1\times T_2\times T_3$, with
$|T_i|=q-\nu$, the canonical central character is
\begin{equation}
                 \theta_0=(\varepsilon_2,\varepsilon_2,1),           \label{u-rank_four_A1_local_assembly-eq-5}
\end{equation}
where $\varepsilon_2$ is the quadratic character of
$T_i$. Every character of the central-defect source
block has central character $\theta_0\xi$, where
$\xi$ has odd $\ell$-power order.
For each such source character $\lambda$ there is a
normalizer-equivariant extension to $N_\lambda$.
On a stable source transversal it genuinely extends
to the full graph--field source inertia and can be
normalized to kill the literal word $v\widehat F_q$.
\end{lemma}
\begin{proof}
The orthogonal lift has scalar labels $1,-1$ on the
first two coordinates and $i,i$ on the last two.
Thus its evaluations on the three perpendicular
roots are $-1,-1,1$. Torus duality on each actual
rank-one factor gives \eqref{u-rank_four_A1_local_assembly-eq-5}. The paired rank-one
core is the quadratic exceptional parameter of
degree $(q-\nu)/2$. Its scalar on $-I$ is
\begin{equation}
                    (-1)^{(q+\nu)/2}=1,              \label{u-rank_four_A1_local_assembly-eq-6}
\end{equation}
because $q\equiv-\nu\pmod4$. The product of the
three values in \eqref{u-rank_four_A1_local_assembly-eq-5} on the elements in \eqref{u-rank_four_A1_local_assembly-eq-2} is also
one. An odd central twist preserves this scalar.
These facts check the actual central grading;
they do not infer it from an uncorrected $i,-i$
determinant in a different regular embedding.

Fix the positive root group $U$ of the literal
$K^{F_q}=SL_2(q)$ and its trace Whittaker character
$\psi$. Exactly one of the two quadratic exceptional
core constituents, denoted $\chi_\alpha$, has
$\langle\operatorname{Res}_U\chi_\alpha,\psi\rangle=1$;
the other has multiplicity zero. This is the rank-one
Gelfand--Graev multiplicity formula (equivalently its
quadratic Gauss-sum calculation). The action
$f\mapsto f\circ F_p^{-1}$ on the genuine module
$\operatorname{Ind}_U^{K^{F_q}}\psi$ has order $f$ and
preserves its multiplicity-one $\chi_\alpha$-isotypic
component. It therefore gives a genuine core field
extension with $\widehat F_p^f=1$. The graph is the
identity on this component. No projective field
intertwiner has been chosen. The genuine
Gelfand--Graev extension is also the rank-one
case of CS1305, Theorem~4.6.

Write $L_0=K^{F_q}T_P^{F_v}$. The common Lang fibre
has $L^{F_v}/L_0\cong C_2$ and acts by the nonsquare
diagonal automorphism on $K^{F_q}$. It exchanges the
two exceptional constituents. Consequently the actual
source is
\begin{equation}
 \lambda=\operatorname{Ind}_{L_0}^{L^{F_v}}
              (\chi_\alpha\cdot\theta),\qquad
             \theta=\theta_0\xi,                     \label{u-rank_four_A1_local_assembly-eq-6a}
\end{equation}
where the central product is well defined by \eqref{u-rank_four_A1_local_assembly-eq-2} and
\eqref{u-rank_four_A1_local_assembly-eq-6}. Clifford theory proves irreducibility and its
Whittaker multiplicity one. This construction retains
the full common Lang coset rather than replacing it
by a product of independent rational factors.
For the actual group \eqref{u-rank_four_A1_local_assembly-eq-3},
\begin{equation}
 \N_{N_\lambda}(U,\psi)=U A^F_\theta,
 \qquad L^F\cap\N_{N_\lambda}(U,\psi)=U T_P^F.        \label{u-rank_four_A1_local_assembly-eq-7}
\end{equation}
Indeed $A$ centralizes $K$, while in the rank-one
connected-center Levi the Whittaker-preserving
torus is precisely its center. A common Lang
representative of $L^F$ which switches the two
exceptional $K$ constituents is already accounted
for by Whittaker transitivity inside the full $L^F$;
it is not declared to commute with $A$.

The torus extension can be written without an ambient
rank restriction. Write $n_i=n_{\beta_i}$ and
$T_i=\{h_{\beta_i}(t):t^{q-\nu}=1\}$. The exact
relations are inversion by $n_i$, $n_i^2=h_{\beta_i}(-1)$,
$[n_i,n_j]=1$, $F_p(n_i)=n_i$, and graph interchange
of $n_1,n_2$. Since $q-\nu\equiv2\pmod4$, assign
\begin{equation}
 \widehat\theta_0(n_1)=\widehat\theta_0(n_2)=i,
 \quad\widehat\theta_0(n_3)=1,\quad
 \widehat\theta_0(\gamma)=1,
 \quad\widehat\theta_0(\widehat F_p)=\mu,
 \quad\mu^f=\begin{cases}1&\nu=1,\\-1&\nu=-1.\end{cases} \label{u-rank_four_A1_local_assembly-eq-6b}
\end{equation}
Choose a field-tag order divisible by $4f$ and a
corresponding root $\mu$. These assignments respect
every displayed relation and kill $v\widehat F_p^f$.
They use a single field tag. If the chosen physical
graph lift has square $h_0$, its value is also one,
because the vector central character kills $h_0$.

For the odd-order $\xi$, quotient the torus by its
2-primary subgroup. The images of the actual $n_i$
now form an honest $C_2^3$ complement, fixed by fields
and permuted by the graph. Extend $\xi$ to its actual
stabilizer by value one on this complement and on
the combined field--graph stabilizer. This is the
usual linear extension in a semidirect product,
even when only a combined reflection and field fixes
$\xi$. It kills every Tits 2-kernel and the defining
word. Multiplying it by \eqref{u-rank_four_A1_local_assembly-eq-6b} gives $\widehat\theta$.
Its construction is equivariant on the entire retained
family. These are also the literal rank-one maps of
CS arXiv:1305.6407, Proposition~5.9, Proposition~5.12
and Corollary~5.14.

Put $H_0=K^{F_q}A^{F_v}_\theta$. The genuine module
$\chi_\alpha\cdot\widehat\theta$ descends from its
product factors by \eqref{u-rank_four_A1_local_assembly-eq-2}, since both scalar values on
$z_\alpha$ are one. It extends to the actual upper
$H_0$-inertia by the genuine core field action and
the torus action \eqref{u-rank_four_A1_local_assembly-eq-6b}. Their single defining word
acts as $1\cdot\widehat\theta(v\widehat F_p^f)=1$.
The full source inertia is $L^{F_v}$ times this
upper subgroup: $L^{F_v}$ fixes $\lambda$, and its
remaining action is exactly the torus-character
stabilizer. Induce this genuine module to that full
group. Mackey's restriction formula and \eqref{u-rank_four_A1_local_assembly-eq-6a} show
that its restriction to $L^{F_v}$ is the irreducible
$\lambda$; hence this induced module is a genuine
extension, not merely a projective representation.
Every common-Lang-coset conjugation is retained in
the induction. Formula \eqref{u-rank_four_A1_local_assembly-eq-4a} then transports its
actual defining word and finite periods to the
original source companions. This also proves the
physical Whittaker-line assertion in \eqref{u-rank_four_A1_local_assembly-eq-7}, without
an unspecified inner-$K$ loop.
\end{proof}

\begin{lemma}[Relative labels and the diagonal quotient]\label{result-rank_four_A1_local_assembly-570adb474b}
For the canonical source,
\begin{equation}
 W_\lambda=C_2^3,\qquad W_{\widetilde\lambda}=\langle s_3\rangle,
                                                                    \label{u-rank_four_A1_local_assembly-eq-8}
\end{equation}
where $s_i$ is the reflection of the $\beta_i$ factor.
For an odd central parameter $t=(t_1,t_2,t_3)$,
\begin{equation}
 W_{\lambda\xi_t}=\langle s_i:t_i=1\rangle,
 \qquad
 W_{\widetilde\lambda\xi_t}
                =W_{\lambda\xi_t}\cap\langle s_3\rangle.            \label{u-rank_four_A1_local_assembly-eq-9}
\end{equation}
The graph interchanges $s_1,s_2$ and fixes $s_3$;
fields fix these reflections. Each covering relative
label has a multiplicity-one lift with values one
on $s_1,s_2$, wherever these generators occur.
These lifts form a graph--field stable transversal
of the diagonal constituent orbits.
\end{lemma}
\begin{proof}
The three quadratic or trivial entries in \eqref{u-rank_four_A1_local_assembly-eq-5} are
inversion invariant, giving the first group in \eqref{u-rank_four_A1_local_assembly-eq-8}.
The connected regular dual centralizer is the
$GL_2$ packet; its torus Weyl group is exactly the
third perpendicular reflection. This gives the
second group, including its actual position, not
an arbitrary order-two subspace of $C_2^3$.
For odd $t_i$, inversion fixes it exactly when
$t_i=1$. This proves \eqref{u-rank_four_A1_local_assembly-eq-9}.
All characters of these relative groups are linear.
Their restrictions are multiplicity one. Set their
first and second bits to zero and retain the
prescribed third bit. This choice is fixed by the
actual graph and fields and gives exactly one
origin in each quotient-linear constituent orbit.

First extend the chosen relative character to the
ambient $C_2^3$ by giving every missing generator
value one. Thus its evaluation on $v$ is defined
even when $v$ is not in the odd-tag stabilizer.
To retain the free-field relation, extend this
ambient character over the free field tag by
choosing its scalar $\mu$ with
$\mu^f=\eta(v)^{-1}$; choose graph scalar one.
The graph fixes the third reflection and the
first two chosen bits are zero, so these assignments
commute. They kill $v\widehat F_q$ and retain its
square. This is the elementary rank-one product
instance of the defining-word normalization in
CS1305 Proposition~5.12. Together with the preceding
source extension it gives genuine upper extensions
for the selected local good characters.
\end{proof}

\begin{proposition}[The actual full regular source map]\label{result-rank_four_A1_local_assembly-7bd5a8c350}
Let $\widetilde L=\C_{\widetilde G}(S)^F$ and
$\widetilde N=\N_{\widetilde G}(S)^F$ in the actual
connected-center regular embedding. On the entire
retained source family there is a
$\Lin(\widetilde N/N)\rtimes\widehat N$-equivariant
extension map $\widetilde\Lambda$ for
$\widetilde L\unlhd\widetilde N$.
It retains the relative-group changes \eqref{u-rank_four_A1_local_assembly-eq-8}--\eqref{u-rank_four_A1_local_assembly-eq-9}.
\end{proposition}
\begin{proof}
Here is the explicit applicability check for CS2410
Proposition~2.3. Set
\[
 X=\widetilde L,\quad A=\widetilde N,\quad
 \widehat A=\widetilde L\widehat N,\quad
 X_0=L^F,\quad A_0=N,\quad\widehat A_0=\widehat N.
\]
Regular Lang decomposition gives
$\widetilde N=N\widetilde L$ and
$\widetilde N/N\simeq\widetilde L/L^F$, an abelian
quotient. The remaining intersection and normality
conditions are those of these actual normalizers.
Because $Z(L)$ is connected,
$\widetilde L=L^F Z(\widetilde L)$ on rational points.
Every source character is invariant under
$\widetilde L$ and extends to it: extend its scalar
on $Z(L)^F$ to the abelian rational enlarged center
and take its central product with its $L^F$ module.
Thus maximal extendibility holds for $X_0\unlhd X$.
The source family is itself the $X$-transversal;
the Whittaker construction above gives its
$\widehat N$-equivariant finite extension map.
The group conditions are $X\unlhd A\unlhd\widehat A$,
$\widehat A=A\widehat A_0$, $A=A_0X$, and
$\widehat A_0\cap X=X_0$, $\widehat A_0\cap A=A_0$;
they follow from the actual regular normalizers and
the defining-word quotient \eqref{u-rank_four_A1_local_assembly-eq-4a}. Proposition~2.3 is
stated for a transversal of all $\Irr(X_0)$. Its proof
restricts verbatim to any stable source family and
all its covering characters: the common extension
and induction use only the unique member of that
transversal below the chosen $X$-character. Apply
this restricted form here. It gives the displayed
full linear covariance on the claimed family.

Concretely, for a covering source $\sigma$ above
$\lambda$ take the common extension of its
$\widetilde L$ module and the restriction of
$\Lambda(\lambda)$ to $N_\sigma$, then induce to
$\widetilde N_\sigma$. This is exactly the
common-extension construction in Proposition~2.3,
and multiplication by a quotient-linear character
multiplies this actual module by the same character.
In particular $N_\sigma$ is retained; it is not
replaced by $N_\lambda$. Connectedness of $Z(L)$
does not remove the index-four relative quotient
in \eqref{u-rank_four_A1_local_assembly-eq-8}. Its linear ratios are precisely the first
two relative bits in \eqref{u-rank_four_A1_local_assembly-eq-9}.

Maximal extendibility for $N\unlhd\widetilde N$ on
the retained local family has the following direct
Mackey proof. Since $\widetilde L=L^FZ(\widetilde L)$,
the covering source restricts irreducibly,
$\sigma|_{L^F}=\lambda$. Put
$W_\sigma=N_\sigma/L^F\leq W_\lambda=N_\lambda/L^F$.
The common-source matrices satisfy
$\widetilde\Lambda(\sigma)|_{N_\sigma}
=\Lambda(\lambda)|_{N_\sigma}$. Also
$\widetilde L\leq\widetilde N_\sigma$ and
$\widetilde N=N\widetilde N_\sigma$, giving one
Mackey double coset. For every covering relative
label $\eta\in\Irr(W_\sigma)$ it follows that
\[
 \begin{split}
 \operatorname{Res}_N\operatorname{Ind}_{\widetilde N_\sigma}
 ^{\widetilde N}(\widetilde\Lambda(\sigma)\eta)
 &=\operatorname{Ind}_{N_\sigma}^{N}
                 (\Lambda(\lambda)|_{N_\sigma}\eta)\\
 &=\sum_{\substack{\zeta\in\Irr(W_\lambda)\\
                         \zeta|_{W_\sigma}=\eta}}
       \operatorname{Ind}_{N_\lambda}^{N}
                          (\Lambda(\lambda)\zeta).
 \end{split}
\]
The actual groups \eqref{u-rank_four_A1_local_assembly-eq-8}--\eqref{u-rank_four_A1_local_assembly-eq-9} are elementary abelian;
every $\eta$ is linear and has the displayed distinct
linear extensions, each once. Ordinary Clifford
theory at $L^F$ makes the induced terms irreducible
and distinct. Hence this is multiplicity-one
\emph{induction} of the relative label from
$W_\sigma$ to $W_\lambda$, valid on every retained
odd-tag family. Clifford theory for the abelian
regular quotient then gives a genuine extension of
each constituent to its full regular inertia.
The twisted addendum has the same calculation with
$C_2^2$ and its indicated subgroup in place of \eqref{u-rank_four_A1_local_assembly-eq-8}.
\end{proof}

\paragraph{Block and height-zero assembly.}
The canonical source block has central defect
$Q=Z(L)^F_\ell$. The source centralizer theorem gives
$C_G(Q)=L$, and the characteristic full toral-base
lemma gives $N_G(D)\le N_G(Q)=N$. It is a proper
subgroup. Its unique covering block is the required
local block $b$. Both $B$ and $b$ are invariant
under the full regular diagonal group because
$A_{L^*}(s)=1$; this is the precise $J=D$ case.

Use the exact height-zero retention in
Section~\ref{sec:geometry},
the Rossi regular $d$-Harish--Chandra parameter map,
and the full $\widetilde\Lambda$ above. The root
groups in \eqref{u-rank_four_A1_local_assembly-eq-8}--\eqref{u-rank_four_A1_local_assembly-eq-9}, the height equation, and the
canonical block-source membership give the exact
height-zero regular bijection. Its central scalars
and full quotient-linear ratios agree, because
the physical source map and its regular upgrade
were constructed on the same actual groups.
Global Sp\"ath-II $A(\infty)$ origins and the local
origins in the preceding lemma remain inside the
prescribed $B,b$: both blocks are diagonally stable.
The regular character-triple criterion consequently
gives the full $\ge_c$ relation. The named criterion
is Ruhstorfer, arXiv:2010.04499, Theorem~2.1(i)--(iv).
At $\ell=3$ the Rossi inputs used here are his
Theorem~3.4 and Lemmas~3.5--3.7, 3.11--3.12 and
3.14, which have no $\ell\ge5$ hypothesis.
His Lemma~3.13 and Theorem~3.19 cannot be invoked
at $3$. Block membership instead comes from the
canonical-source retention in
Proposition~\ref{prop:regular-height-zero-source-union} and the
unique local block over the central-defect source.
This assertion uses
the projective ratios of the regular maps; it does
not infer a genuine diagonal--field extension from
separate diagonal and field extensions.

For the $\ge_b$ upgrade, choose $t_1,t_2\ne1$ in
the two full cyclic odd torus coordinates and take
the trivial third relative label. Then \eqref{u-rank_four_A1_local_assembly-eq-9} has
$W_\theta=W_{\widetilde\theta}$, so the paired
regular local character restricts irreducibly to $N$.
Full quotient-linear covariance transfers its trivial
linear self-twist group to the regular global
character. For a normal subgroup with abelian
quotient, the inner product of such a restriction
with itself is exactly the number of linear
self-twists. Hence this global character restricts
irreducibly to $G$ as well.
It is a height-zero character of $B$, invariant
under the whole regular group and genuinely
extendible to it. The covering-block certificate
in Section~\ref{sec:finite} therefore
makes every intermediate block covering $B$
stable under the regular block stabilizer.
This is exactly the weak blockwise clause of
Ruhstorfer's character-triple criterion. With
the matched maximal Brauer pairs and central
scalars it supplies the following intermediate-block
argument required by Theorem~2.1(v).
For a regular covering source $\sigma$, let
$\widetilde c$ be its canonical source block.
Every global retained label is in
$\widetilde B=b_{\widetilde G}(\widetilde L,\sigma)$;
every paired local label lies in the unique regular
local block over $\widetilde c$. Its induction is
$\widetilde B$ by the canonical source-block
construction and transitivity of block induction.
Thus the paired regular characters have the same
induced block already in $\widetilde G$, including
at $3$; this is a separate input from covering-block
invariance.

Choose the common inertia extensions
$\widetilde\chi,\widetilde\chi'$ furnished by the
regular map. For $G\le J_0\le\widetilde G_\chi$
put $C_0=\operatorname{bl}(\widetilde\chi|_{J_0})$
and $C_1=\operatorname{bl}
(\widetilde\chi'|_{N_{J_0}(Q)})^{J_0}$.
These restrictions are irreducible by maximal
extendibility. The local block induction is defined
using the matched Brauer pair at $Q$.
Both $C_0,C_1$ cover $B$, and transitivity makes
the same regular block $\widetilde B$ cover them.
The preceding covering-block certificate makes all
such blocks of $J_0$ invariant under
$\widetilde G_B=\widetilde G$; block Clifford theory
therefore forces $C_0=C_1$, first for
$J_0=\widetilde G_\chi$. Apply Ruhstorfer's
Lemma~2.2 (\cite[Lemma~2.2]{Ruh20}) to these
inertia extensions and the already matched
stabilizers. It gives the equality at every
intermediate group, namely Theorem~2.1(v).
No $H=J$ hypothesis on an individual
character is used; the actual block has $J=D$.

For clarity the two $\beta$ coordinates are not the
natural orthogonal eigenpacket coordinates. Their
change is
\[
           (u_1,u_2)\longmapsto(u_1u_2,u_1^{-1}u_2).
\]
At $\ell=3$, taking both $u_i\ne1$ can therefore make
one natural packet zero and the other nonzero. An
exchange of the natural packets would force
$u_1^2=1$ or $u_2^2=1$, impossible for nontrivial
odd-order parameters. Thus the cover certificate is
consistent with the actual component action; it does
not tacitly assume four independent natural packets.

\paragraph{Domain of the construction.}
The source/line construction, exact position of
$W_{\widetilde\lambda}$, actual upper defining word,
and the two final assembly steps are established in
Section~\ref{construction-rank_four_A1_final_audit}.
The literal common-center equations \eqref{u-rank_four_A1_local_assembly-eq-2}--\eqref{u-rank_four_A1_local_assembly-eq-3}
replace any claim that a larger independent
$GL_2$ product automatically descends.

\endgroup

\subsection{The twisted rational normalizer}\label{construction-rank_four_A1_twisted_local_addendum}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi

\paragraph{Hypotheses.}
This is the explicit ordinary ${}^2D_4$ addendum to
Section~\ref{construction-rank_four_A1_local_assembly}. It concerns the
noncyclic unfolded order-four $m=1$ row with a derived
$A_1$ source, at an odd nondefining prime, including $3$.
The folded twisted row has derived $D_2$ or cyclic defect
and is outside this calculation. No triality defining
Frobenius or completion of all ordinary rank-four branches
is claimed here.

Put $\nu=1$ for $d=1$ and $\nu=-1$ for $d=2$.
The effective paired type-$A$ sign is $-\nu$, so
$q\equiv-\nu\pmod4$. Use
\[
 \alpha=e_3+e_4,\quad \beta_1=e_1-e_2,\quad
 \beta_2=e_1+e_2,\quad\beta_3=e_3-e_4.
\]
Write $K=\SL_{2,\alpha}$, $P=\SL_{2,\beta_1}
\times\SL_{2,\beta_2}\times\SL_{2,\beta_3}$ and
$n_i=n_{\beta_i}$. The map $K\times P\to\Spin_8$
has the simultaneous four-minus kernel; $P$ is injective,
$K\cap P=\langle z_\alpha\rangle$ and
$z_\alpha=\prod_i h_{\beta_i}(-1)$.
The source Levi is $L=KT_P$ and $Z(L)=T_P$ is connected.
All these are algebraic assertions from the split note.

\begin{lemma}[The twisted rational normalizer]\label{result-rank_four_A1_twisted_local_addendum-49d469ead5}
Choose the graph $\gamma$ as reflection of coordinate two;
it swaps the two pinned $\beta_1,\beta_2$ root groups
with their parameters unchanged and fixes $K,\beta_3$.
Set
\begin{equation}
 F=\gamma\operatorname{Int}(v)F_q,
 \qquad v=\begin{cases}1&\nu=1,\\ n_3&\nu=-1.\end{cases}
                                                               \label{u-rank_four_A1_twisted_local_addendum-eq-1}
\end{equation}
Then $K^F=\SL_2(q)$ literally and
\begin{equation}
 T_P^F=T_{12}\times T_3,
 \quad T_{12}\simeq C_{q^2-1},\quad T_3\simeq C_{q-\nu}.
                                                               \label{u-rank_four_A1_twisted_local_addendum-eq-2}
\end{equation}
For $S=Z(L)_{\Phi_d}$ put
$A_S=T_P\langle n_{12},n_3\rangle$, with $n_{12}=n_1n_2$.
The exact algebraic and rational formulas are
\begin{equation}
 N_G(S)=L A_S,\quad L\cap A_S=T_P,
 \qquad N=N_G(S)^F=L^F A_S^F.                       \label{u-rank_four_A1_twisted_local_addendum-eq-3}
\end{equation}
Its relative rational Weyl group is $C_2^2$.
\end{lemma}
\begin{proof}
Frobenius swaps the first two rank-one factors, while
the last factor has its split or nonsplit torus according
to $\nu$. Explicitly, the first torus consists of
$h_{\beta_1}(a)h_{\beta_2}(a^q)$ with $a^{q^2-1}=1$;
the last consists of $h_{\beta_3}(b)$ with $b^{q-\nu}=1$.
Its normalizer lifts are the actual commuting $n_{12},n_3$.

The $\nu q$-eigenline of Frobenius on the first two
toral root coordinates is preserved by their simultaneous
reflection. An individual $\beta_1$ or $\beta_2$
reflection sends it to the other eigenline, and does not
normalize $S$. In natural orthogonal coordinates this
is the one active coordinate of $D_1^+\times D_1^-$.
The other active coordinate is the paired $\beta_3$ torus.
The only roots vanishing on both active coordinates are
$\pm\alpha$, so $C_G(S)=L$.
The Weyl normalizer of its root line is $W(A_1)C_2^3$;
the preceding eigenline condition cuts its quotient to
$\langle s_1s_2,s_3\rangle$. This proves the algebraic
form in \eqref{u-rank_four_A1_twisted_local_addendum-eq-3}. In particular it is not $L N_P(T_P)$.
Since its intersection torus is connected, Lang's theorem
gives the rational product in \eqref{u-rank_four_A1_twisted_local_addendum-eq-3}.
The nontrivial common rational Lang fibre is still
$L^F/(K^F T_P^F)\cong C_2$ and is retained.
\end{proof}

\paragraph{Matching the actual quasi-isolated row.}
On natural coordinates $1,2$ the graph reflection makes
Frobenius $q\operatorname{diag}(1,-1)$, exactly the
unfolded $D_1^+(q)D_1^-(q)$ row. Exactly one of those
coordinates is active, and the paired active coordinate
has $e_4|_S=-e_3|_S$ and sign $\nu$. Thus its centralizer
has exactly the root $\alpha$ in the actual source table.
The quadratic dual core parameter is realized in a
core torus of sign $-\nu$; its quarter eigenpacket is
split when $q\equiv1\pmod4$ and unitary when
$q\equiv-1\pmod4$. This is the type-$A$ form $-\nu$
of the classified row. The choice of the dual core
torus does not replace the literal primal Frobenius
on $K$ by a different defining word.
The graph swaps the perpendicular roots, not the two
natural scalar packets.

\begin{lemma}[Actual upper word and the source module]\label{result-rank_four_A1_twisted_local_addendum-07f8f3e7a5}
The canonical character on \eqref{u-rank_four_A1_twisted_local_addendum-eq-2} is
\begin{equation}
 \theta_0=(\varepsilon_{12},1),                     \label{u-rank_four_A1_twisted_local_addendum-eq-4}
\end{equation}
where $\varepsilon_{12}$ is the quadratic character of
$C_{q^2-1}$. For every odd $\ell$-power character $\xi$
the source character with center $\theta_0\xi$ has a
normalizer-equivariant extension. Its selected realization
extends genuinely to its actual graph--field upper inertia
and kills the literal word
\begin{equation}
                      \gamma v\widehat F_p^f.       \label{u-rank_four_A1_twisted_local_addendum-eq-5}
\end{equation}
\end{lemma}
\begin{proof}
The dual scalar labels $1,-1,i,i$ give $-1,-1,1$ on
the perpendicular roots. Frobenius makes the first two
entries a single quadratic parameter over $q^2$, giving
\eqref{u-rank_four_A1_twisted_local_addendum-eq-4}. Moreover
\[
 n_{12}^2=h_{\beta_1}(-1)h_{\beta_2}(-1),\quad
 n_3^2=h_{\beta_3}(-1),\quad [n_{12},n_3]=1.
\]
Since $q^2-1$ is divisible by eight,
$\theta_0(n_{12}^2)=\theta_0(n_3^2)=1$ and
$\theta_0(z_\alpha)=1$.
Assign value one on $n_{12},n_3,\gamma,\widehat F_p$
to extend $\theta_0$. The field and graph fix these
normalizer lifts; on $T_{12}$ they are respectively
the $p$-power and $q$-power actions. On $T_3$ the
graph is the identity. Their actions in \eqref{u-rank_four_A1_twisted_local_addendum-eq-5} cancel
exactly, and the assigned scalar of \eqref{u-rank_four_A1_twisted_local_addendum-eq-5} is one.
Use a free field tag of order $4f$. When $\nu=-1$,
$v^2=h_{\beta_3}(-1)$, not $z_\alpha$; this actual
square is retained and has scalar one.
Quotienting by the cyclic group generated by \eqref{u-rank_four_A1_twisted_local_addendum-eq-5}
meets the finite source group trivially and gives
the actual finite companion group.

For an odd $\xi$, quotient the torus by its two-primary
subgroup. The images of $n_{12},n_3$ give an honest
$C_2^2$ complement. Extend $\xi$ by value one on
its stabilizer in the complement and field--graph
group, also when only a combined element fixes it.
This kills all physical Tits squares and \eqref{u-rank_four_A1_twisted_local_addendum-eq-5}.
As in the split proof, a physical graph lift whose
square is $h_0$ is harmless on the vector central
line. Indeed the present unfolded row has a rational
orthogonal lift and its source character kills $h_0$.

Take the trace Whittaker character on the positive
root group of $K^F=\SL_2(q)$. Exactly one exceptional
constituent $\chi_\alpha$ of degree $(q-\nu)/2$
occurs with multiplicity one. Its scalar on $-I$ is
$(-1)^{(q+\nu)/2}=1$. The permutation action of $F_p$
on its genuine Gelfand--Graev module has $f$th power
one, and the graph is the identity on this core.
Set $L_0=K^F T_P^F$. The common Lang coset is the
nonsquare diagonal action on $K^F$, exchanging the
two exceptional constituents, and
\begin{equation}
 \lambda=\operatorname{Ind}_{L_0}^{L^F}
              (\chi_\alpha\cdot\theta_0\xi).        \label{u-rank_four_A1_twisted_local_addendum-eq-6}
\end{equation}
The central product is well defined and this induction
is irreducible. Construct the genuine module on
$K^F(A_S^F)_{\theta_0\xi}$ and its upper inertia
using the core module and the preceding torus module.
Their single upper word \eqref{u-rank_four_A1_twisted_local_addendum-eq-5} acts as one. Inducing
across the same common Lang fibre extends \eqref{u-rank_four_A1_twisted_local_addendum-eq-6} to
the full upper source inertia. The restriction to
$L^F$ is \eqref{u-rank_four_A1_twisted_local_addendum-eq-6}, so this is a genuine extension.
No assertion that the Lang representative commutes
with $A_S$ is used.
\end{proof}

\paragraph{Transport and finite periods.}
Let $F_0=\gamma F_q$ be the ordinary twisted Frobenius.
The graph fixed group is the connected $\Spin_7$, and
$v$ lies in it. Choose graph-fixed $l$ with
$l^{-1}F_q(l)=v$. Then $\phi(x)=lxl^{-1}$ maps
$G^F$ to $G^{F_0}$ and preserves the actual graph.
Its field companions are
\begin{equation}
 c_j=lF_p^j(l)^{-1}\in G^{F_0},\quad
 c_{i+j}=c_iF_p^i(c_j),\quad c_f=\phi(v^{-1}),\quad
 \gamma(c_j)=c_j.                                   \label{u-rank_four_A1_twisted_local_addendum-eq-7}
\end{equation}
Here $F_0(c_j)=c_j$ follows directly from $F_0(l)=lv$
and $F_p(v)=v$. Under transport \eqref{u-rank_four_A1_twisted_local_addendum-eq-5} becomes
$\gamma F_p^f$, the defining identity on $G^{F_0}$.
In particular the usual field period is $2f$ in the
ordinary twisted group. The adapted raw field has
$F_p^{2f}=\operatorname{Int}(v^{-2})$ and
$F_p^{4f}=1$, which explains the free tag above.
Every mixed field--graph relation is transported
by the crossed cocycle \eqref{u-rank_four_A1_twisted_local_addendum-eq-7}.

\endgroup

\subsection{Independent component certificate}\label{construction-rank_four_A1_final_audit}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi

\paragraph{Hypotheses.}
The three candidates
Section~\ref{construction-rank_four_actual_source_classification},
Section~\ref{construction-rank_four_A1_local_assembly}, and
Section~\ref{construction-rank_four_paired_factor_input} contain a
consistent actual $A_1$ source construction after the
repairs recorded below. The ordinary twisted $A_1$
case is supplied in
Section~\ref{construction-rank_four_A1_twisted_local_addendum}.
This argument is a check of that branch and its finite
word relations. It does not certify the remaining
torus, orthogonal $A_1^2$, exceptional-cover or proper
Levi branches, or a theorem for all ordinary $D_4$.

\paragraph{Source classification and center.}
The classified $A_1$ rows come from the order-four
$m=1$ centralizer. The split unfolded row requires
$\delta=\nu$, effective type-$A$ sign $-\nu$, and
$q\equiv-\nu\pmod4$. The twisted unfolded row
has one active $D_1$ coordinate and the paired active
coordinate. Its toral odd rank is two, not three.
The twisted folded noncyclic row has $D_2$ derived
source and does not belong to this calculation.

For the split unfolded label, the Zassenhaus calculation
on the $1,-1,i,-i$ eigenpackets gives the spinor norm
$\det V_-$ modulo squares; its quarter-packet factor
is $1/4$. A plane of sign $\delta$ has square
discriminant precisely when
$\delta=q\pmod4$. Here the signs are opposite.
The split eight-space has square discriminant, so
both orthogonal lifts lie outside the rational Spin
image. A folded projective label has no rational
orthogonal lift at all. Central-isogeny duality
therefore gives a nontrivial central character in
both cases. The three nontrivial characters of
$C_2^2$ are the natural triality $S_3$ set.
Transport to the vector-kernel character is by an
actual finite split triality automorphism, commuting
with $F_q$ and transporting sources, Brauer pairs
and all companion groups. Its rational orthogonal
lift forces the transported row to be unfolded.
Fields act trivially on this two-primary center,
so combined field--triality inertia also has diagram
projection at most $C_2$.

Connectedness of the $A_1$ source center is independent
of that argument. The source root has primitive
weight-lattice coordinates $(-1,2,-1,-1)$, hence
$P(D_4)/\mathbb Z\alpha$ is torsion free. Therefore
$Z(L)$ is connected and the derived dual Levi is
simply connected. Every semisimple centralizer in
that Levi is connected. The canonical block-source
restriction formula gives
$A_{L^*}(s)=1$, hence full regular diagonal invariance
of the source and global blocks; uniqueness of the
local block over the central-defect source gives
the same for the local block. This is the actual
$J=D$ assertion. It does not make every individual
global or local character diagonally invariant.

\paragraph{Common-center model.}
The four orthogonal coroots have index two in
$Q(D_4)$. Their sum is $2(e_1+e_3)$, with
$e_1+e_3\in Q(D_4)$, so their four central minus
elements multiply to one. The resulting kernel is
exactly their simultaneous product. Its intersection
with the three-factor subgroup is trivial, proving
the claimed injectivity of $P$.
The rank-three torus of $P$ is consequently the
entire connected $Z(L)$, and
$K\cap P=\langle z_\alpha\rangle$ is a central
two-group. Lang's theorem at the connected
intersection $L\cap A=T_P$ proves the rational
normalizer product. Lang at the finite intersection
$K\cap T_P$ does not prove $L^F=K^F T_P^F$:
the quotient has order two, and exchanges the two
exceptional core constituents. Its explicit induction
is given explicitly in \eqref{u-rank_four_A1_local_assembly-eq-6a}
and \eqref{u-rank_four_A1_twisted_local_addendum-eq-6}.

\paragraph{Finite graph--field words.}
In split type the adapted Frobenius is
$\operatorname{Int}(v)F_q$, with
$v=1$ or $n_1n_2n_3$, and its literal upper word
is $v\widehat F_p^f$. The nontrivial case has
$v^2=z_\alpha$, $F_p(n_i)=n_i$, graph interchange
$n_1\leftrightarrow n_2$ and no graph commutator.
The canonical torus character has values
$(\varepsilon_2,\varepsilon_2,1)$; since
$q-\nu\equiv2\pmod4$, its first two normalizer
phases must square to $-1$. The equal choice
$i,i,1$, with field scalar $\mu^f=-1$, kills
the nontrivial defining word.

In twisted type the first two factors are one
Frobenius orbit. The algebraic normalizer must use
$A_S=T_P\langle n_1n_2,n_3\rangle$; an individual
first or second reflection fails to preserve the
active Frobenius eigenline. Its fixed torus is
$C_{q^2-1}\times C_{q-\nu}$, the canonical character
is $(\varepsilon_{12},1)$, and both normalizer
squares have value one. Its literal word is
$\gamma v\widehat F_p^f$, with $v=1$ or $n_3$;
$v^2=h_{\beta_3}(-1)$ must not be replaced by
$z_\alpha$ in the latter case. A tag of order
$4f$ retains every square before the word quotient.

In both cases choose Lang conjugation in the
connected graph-fixed $\Spin_7$. The transported
fields have the actual crossed cocycle
$c_j=lF_p^j(l)^{-1}$, with
$c_{i+j}=c_iF_p^i(c_j)$ and
$c_f=\phi(v^{-1})$. These equations prove
rationality and retain finite powers as well as
the graph commutator. The split word becomes
$F_q$, the twisted word becomes $\gamma F_q$,
on the respective ordinary finite groups. No
identification of transported fields with raw
original fields is made before this computation.

The trace Whittaker construction gives an actual
permutation action on the Gelfand--Graev module;
its multiplicity-one exceptional core has
$\widehat F_p^f=1$ and $z_\alpha$-scalar one.
The graph fixes this core. Tensor with the
actual torus normalizer module and induce across
the common Lang fibre. Its restriction to $L^F$
is the irreducible source character, so the module
is a genuine extension. This argument does not
commute the common Lang representative past $A$.
The same phases work on odd twists after quotienting
the torus by its two-primary subgroup and extending
the odd character by one on its combined stabilizer.

\begin{lemma}[Independent component certificate]\label{result-rank_four_A1_final_audit-0a5a29b322}
On the split $A_1$ row, choosing both odd perpendicular
coordinates $u_1,u_2\ne1$ kills the entire rational
component stabilizer of the resulting semisimple
label. On the twisted row, a nontrivial odd
$u\in T_{12}$ kills its rational component stabilizer.
These assertions include $\ell=3$.
\end{lemma}
\begin{proof}
The identity component of the orthogonal centralizer
of the order-four label has two scalar tori and the
paired $GL_2$ packet. Its only nontrivial connected
Weyl reflection in this source normalizer is $s_3$.
The two perpendicular bits account for the component
quotient. Concretely the nonidentity orthogonal
component simultaneously inverts the natural scalar
packets; projective components exchange the $1,-1$
packets, possibly with inversion. The natural odd
parameters are
\[
                       (x,y)=(u_1u_2,u_1^{-1}u_2).
\]
Simultaneous inversion fixes them only when
$x=y=1$, hence $u_1=u_2=1$. An exchange with or
without inversion requires $u_1^2=1$ or $u_2^2=1$.
These are impossible when both odd parameters are
nontrivial. Connected Weyl compensation occurs
only on the paired packet and cannot change either
scalar torus. New centralizers cannot create an
extra component: the prime-to-$\ell$ part recovers
the original label, and the odd semisimple
centralizer inside the connected torus--$GL_2$
group is connected. Thus its component group
injects into the original component group.

In the twisted fixed subgroup the two bits are
interchanged by Frobenius, leaving only their
simultaneous bit. For $(u,u^q)$ the natural odd
parameters are $(u^{q+1},u^{q-1})$. The full
odd-primary torus has $q$ acting by $\nu$, so
one parameter is one and the other is
$u^{\pm2}\ne1$. Simultaneous inversion cannot
fix the latter. No assertion that the two natural
packets are freely and independently selectable
at $3$ is needed.
\end{proof}

\paragraph{Regular extension map and the two assembly repairs.}
There is also a direct finite centralizer check in
this branch. Under the odd-primary orthogonal
covering, $Q=Z(L)^F_\ell$ spans the three split
coordinates $e_1,e_2,e_3-e_4$, or the two twisted
coordinates $e_a,e_3-e_4$ with $a=1$ or $2$.
The changes of coordinates have only powers of
two as their determinant and are invertible at
every odd prime. Outside $\pm\alpha$, every root
has a nonzero coefficient $\pm1$ or $\pm2$ on
one of these full cyclic coordinates, hence does
not centralize $Q$, also at $3$.
A signed permutation fixing this finite torus
pointwise fixes these coordinate vectors exactly:
its coefficients are $0,1,-1$, distinct modulo
every odd prime. Its only remaining possibility
is the core reflection $s_\alpha$.
Thus the connected root centralizer is $L$ and
there is no further centralizer component, proving
$C_G(Q)=L$ directly. The classified connected
unipotent centralizer block has toral Sylow defect
on these coordinates; its relative permutation
groups have order dividing two. Jordan block
transport and the central two-isogenies therefore
give $D=Q$ in this branch. In particular $Q$ is
characteristic without an additional full-base
argument, and $N_G(D)=N_G(Q)$ is the actual
proper normalizer used above.

The regular normalizer is the actual one:
$\widetilde N=N\widetilde L$ and
$\widetilde N/N\simeq\widetilde L/L^F$.
Connectedness of $Z(L)$ gives
$\widetilde L=L^F Z(\widetilde L)$, so every source
character is invariant and extends by its central
scalar. With the equivariant source map above,
the common-extension proof of Cabanes--Sp\"ath,
\url{https://arxiv.org/html/2410.20392v2#S2.SS1},
Proposition~2.3, applies on the retained stable
family and all its regular covers. The published
statement is for a transversal of all characters;
its proof only uses the member below the chosen
covering character, so restricting it to this
stable family is legitimate.
It supplies full quotient-linear covariance,
including the smaller covering-source stabilizers,
not only selected character extendibility.

The relative groups are $C_2^3$ and
$\langle s_3\rangle$ in split type, and $C_2^2$
and $\langle s_3\rangle$ in twisted type. Odd
parameters delete exactly the corresponding
inversion generators. The zero first bits give
stable multiplicity-one origins. Missing bits must
first be extended by zero in the ambient relative
group before evaluating the defining word on $v$;
otherwise that evaluation would be undefined.
Multiplicities are one, proving local maximal
extendibility under the regular embedding.

At $3$, Rossi Lemma~3.13 and Theorem~3.19 do not
apply. Their $\ell\ge5$ block hypotheses are
replaced here by the independently proved exact
source retention and central-defect local block
membership. The character parameter, degree,
center and covariance parts use the prime-free
Theorem~3.4 and Lemmas~3.5--3.7, 3.11--3.12, 3.14.
Full quotient-linear covariance transfers Clifford
self-twist groups, so equality of the two relative
groups at the parameters in the preceding lemma
gives a regular global character restricting
irreducibly. It is the required character of $B$
extending to all $\widetilde G$, and certifies
invariance of every intermediate covering block.

That certificate alone does not establish
Ruhstorfer's blockwise condition. One first checks
that the paired regular local block over the same
canonical source block induces to the regular
global block. At $\widetilde G_\chi$, the global
inertia-extension block and the induced local
inertia-extension block both cover $B$ and are
covered by that same regular block. The certificate
and block Clifford theory force them equal.
Only then does Ruhstorfer,
\url{https://arxiv.org/abs/2010.04499},
Lemma~2.2 (\cite[Lemma~2.2]{Ruh20}) give all
intermediate equalities, and Theorem~2.1 yields
$\ge_b$ from the matched global and local origins.

\paragraph{Inputs used by this argument.}
The branch uses the ordinary source/height-zero retention theorem
in Section~\ref{sec:geometry}, the canonical source-block induction
theorem, and the global Sp\"ath-II $A(\infty)$ origins.
These inputs are applied with their stated hypotheses in the
assembly. The construction above supplies the rank-four $A_1$
local module and checks its use of those inputs; it does not
reprove every input. The paired rank-one construction is used
on the union of its two exceptional defect-zero blocks before
common-Lang induction. That union is part of its stated domain.

\endgroup

\subsection{\texorpdfstring{The folded order-four $A_1$ row}{The folded order-four A1 row}}\label{construction-folded_positive_two_cycle_coverage_audit}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi

\paragraph{Hypotheses.}
This arguments the folded positive orthogonal two-cycles in
ordinary rank-four source classification. They are not
assumed to be the unfolded quarter-eigenpacket source.
The three noncyclic cases are the folded order-four
$m=1$ row with derived $A_1$, and the folded
$D_2(q^2)$ row with derived $A_1^2$ on disjoint
supports, and the other folded $m=1$ row with two
disjoint-support core roots. All three are checked
below with their different canonical torus labels.
Put $\nu=1$ for $d=1$ and $\nu=-1$ for $d=2$.

\begin{lemma}[The folded order-four $A_1$ row]\label{result-folded_positive_two_cycle_coverage_audit-0e7c8fdcb3}
On the positive two-cycle $(1\ 2)$ the source weights
satisfy $e_2|_S=\nu e_1|_S$. Its core is
$\alpha=e_1-\nu e_2$ and its perpendicular root is
$\beta_1=e_1+\nu e_2$. The quarter-packet on $3,4$
has two independent active weights in this row.
With $\beta_2=e_3-e_4$, $\beta_3=e_3+e_4$, the actual
canonical perpendicular character is
\begin{equation}
                    \theta=(\varepsilon_2,1,\varepsilon_2).
                                                               \label{u-folded_positive_two_cycle_coverage_audit-eq-1}
\end{equation}
The core exceptional degree and scalar are
\begin{equation}
 \chi_\alpha(1)=\frac{q-\nu}{2},\qquad
 \chi_\alpha(-I)=(-1)^{(q+\nu)/2}=1.                \label{u-folded_positive_two_cycle_coverage_audit-eq-2}
\end{equation}
Its source center is connected, and its full source
character is invariant under the regular diagonal
group. Its scalar on the old vector kernel is $-1$.
\end{lemma}
\begin{proof}
The folded source table has a single core when the
effective quarter-packet type-$A$ sign $-\epsilon$
equals $\nu$, so $q\equiv\epsilon=-\nu\pmod4$.
The vanishing root is exactly $\alpha$.
The orthogonal lift has scalar labels $1,-1,i,i$,
with $F(\widehat s)=-\widehat s$.
Its evaluations on $\alpha,\beta_1,\beta_2,\beta_3$
are $-1,-1,1,-1$, giving the quadratic core and
\eqref{u-folded_positive_two_cycle_coverage_audit-eq-1}. This is the actual folded root datum, not an
identification of \eqref{u-folded_positive_two_cycle_coverage_audit-eq-1} with the split note's different
placement $(\varepsilon_2,\varepsilon_2,1)$.
The canonical central-defect rank-one degree gives
\eqref{u-folded_positive_two_cycle_coverage_audit-eq-2}. The $A_1$ root is primitive in $P(D_4)$, so
its center is connected. The simultaneous four-minus
kernel and common index-two Lang induction give the
full source as in the established $A_1$ construction.

The vector kernel in the first $\Spin_4$ pair is
$h_0=z_\alpha z_{\beta_1}$. The quadratic torus
value on $z_{\beta_1}$ is
$(-1)^{(q-\nu)/2}=-1$, hence its source scalar on
$h_0$ is $-1$. This also follows because the
folded projective label has no rational orthogonal
lift. Its nontrivial central character must first
be transported by actual finite triality to the
one killing the vector kernel. The central-isogeny
certificate then forces an unfolded row. Thus the
folded $A_1$ row is covered by
Section~\ref{construction-rank_four_A1_local_assembly} after the
actual finite transport proved in
Section~\ref{construction-rank_four_actual_source_classification}.
It is not covered by importing an untransported
quarter-source scalar convention.
\end{proof}

\begin{lemma}[The folded $D_2(q^2)$ source]\label{result-folded_positive_two_cycle_coverage_audit-85a2651b83}
Use the positive two-cycles $(1\ 3),(2\ 4)$.
The core and perpendicular roots are
\begin{equation}
 \alpha_1=e_1-\nu e_3,\quad\alpha_2=e_2-\nu e_4,
 \qquad\beta_1=e_1+\nu e_3,\quad\beta_2=e_2+\nu e_4.
                                                               \label{u-folded_positive_two_cycle_coverage_audit-eq-3}
\end{equation}
The actual simply connected core is
$K=\SL_{2,\alpha_1}\times\SL_{2,\alpha_2}$;
after retaining its inner Frobenius untwist its
finite factors are $\SL_2(q)^2$, not $\SL_2(q^2)$.
The perpendicular torus has two full cyclic
coordinates of order $q-\nu$, both with canonical
quadratic characters. Put
\begin{equation}
 d_0=\frac{q-\nu}{2},\qquad
 \kappa=(-1)^{(q+\nu)/2},\qquad
 a=(-1)^{(q-\nu)/2}=-\kappa.                       \label{u-folded_positive_two_cycle_coverage_audit-eq-4}
\end{equation}
The core constituents have degrees $d_0$ and
central $-I$ scalar $\kappa$; the perpendicular
torus minus elements have scalar $a$.
\end{lemma}
\begin{proof}
The source relations are $e_3|_S=\nu e_1|_S$
and $e_4|_S=\nu e_2|_S$, so precisely the two
roots in \eqref{u-folded_positive_two_cycle_coverage_audit-eq-3} vanish. They are disjoint-support
orthogonal roots. Frobenius maps each core root
to $-\nu$ times itself and each perpendicular
root to $\nu$ times itself. Its action on each
rank-one core is an inner Frobenius twist, with
no interchange of the two core factors. Lang's
theorem identifies each rational core with
$\SL_2(q)$, while the companion fields retain
the actual inner correction.

The folded orthogonal lift has scalar labels
$(1,1,-1,-1)$ and is antirational. Its evaluation
on each core and perpendicular root is $-1$.
Thus each core is the quadratic exceptional pair
of degree $d_0$, with \eqref{u-folded_positive_two_cycle_coverage_audit-eq-4}, and each perpendicular
torus is quadratic. The odd prime divides
$q-\nu$; both core factors have defect-zero
blocks. No condition $q\equiv-\nu\pmod4$ is
imposed in this order-two row, so $\kappa=-1$
really can occur. An odd central twist preserves
these two-primary scalars.
\end{proof}

\begin{lemma}[The other folded order-four row]\label{result-folded_positive_two_cycle_coverage_audit-f59ec307bc}
The folded $m=1$ row with $-\epsilon=-\nu$ has
$q\equiv\nu\pmod4$ and effective quarter-packet
type-$A$ sign $-\nu$. Its source equations are
\[
 e_2|_S=\nu e_1|_S,\quad e_4|_S=-e_3|_S,
\]
so its core and perpendicular roots are
\begin{equation}
 \alpha_1=e_1-\nu e_2,\quad\alpha_2=e_3+e_4,
 \quad\beta_1=e_1+\nu e_2,\quad\beta_2=e_3-e_4.
                                                               \label{u-folded_positive_two_cycle_coverage_audit-eq-4a}
\end{equation}
Each core is quadratic exceptional of degree
$(q-\nu)/2$ and central scalar $\kappa=-1$.
The perpendicular canonical character is
$(\varepsilon_2,1)$, with both minus scalars one.
\end{lemma}
\begin{proof}
The first active coordinate is the folded
positive two-cycle's $\nu q$ eigenline. The
second is the quarter-packet's effective
$e_A=2$ line, with paired vanishing root
$e_3+e_4$. Thus there are exactly the two
disjoint core roots \eqref{u-folded_positive_two_cycle_coverage_audit-eq-4a}; neither a zero-space
$D_2$ nor a single quarter root is substituted.
The same folded lift $1,-1,i,i$ evaluates to
$-1$ on each core and to $-1,1$ on the
perpendicular roots. This proves the labels.
Since $q\equiv\nu\pmod4$, equations \eqref{u-folded_positive_two_cycle_coverage_audit-eq-4} give
$\kappa=-1$ and $a=1$; the trivial second
torus also has minus scalar one.
The first core Frobenius acts on its root
by $-\nu$ and the second is an inner twist
of $F_q$ fixing that rank-one family. Their
rational core is $\SL_2(q)^2$; both active
torus coordinates have order $q-\nu$.
\end{proof}

\paragraph{Center and diagonal orbit of \eqref{u-folded_positive_two_cycle_coverage_audit-eq-3}.}
The four-root map has simultaneous four-minus
kernel. Both two-factor core and perpendicular
subgroups are injective, and their intersection is
\[
 c=z_{\alpha_1}z_{\alpha_2}
     =z_{\beta_1}z_{\beta_2}.
\]
Here $c$ is an ambient central involution. The
source center is $T_\beta\times\langle z_{\alpha_1}\rangle$
and has component group $C_2$.
For example at $\nu=1$, the core roots have
fundamental-weight coordinates $(1,1,-1,-1)$ and
$(-1,1,1,-1)$; their $2\times2$ minors have
greatest common divisor two. Thus the quotient
weight lattice has one torsion factor $C_2$.
The same holds at $\nu=-1$.

Let $\chi_j^+,\chi_j^-$ be the two exceptional
core constituents. Set $L_0=K^F T_\beta^F$.
The common rational Lang coset flips both
exceptional signs simultaneously, and the two
canonical source characters are
\begin{equation}
 \lambda_+=\operatorname{Ind}_{L_0}^{L^F}
          (\chi_1^+\chi_2^+\theta),\qquad
 \lambda_-=\operatorname{Ind}_{L_0}^{L^F}
          (\chi_1^+\chi_2^-\theta).                 \label{u-folded_positive_two_cycle_coverage_audit-eq-5}
\end{equation}
Both are irreducible, of degree $(q-\nu)^2/2$,
and have central defect $T_\beta^F{}_\ell$.
The regular diagonal extension supplies the
missing single nonsquare core flip and exchanges
the two signs in \eqref{u-folded_positive_two_cycle_coverage_audit-eq-5}. Hence the actual source
diagonal orbit has size two; its block stabilizer
is an order-two line $J<D=C_2^2$. It must not be
treated as the connected-center $J=D$ case.
The old vector kernel is
$h_0=z_{\alpha_j}z_{\beta_j}$, with scalar
$\kappa a=-1$, while the core-product involution
$c$ has scalar $\kappa^2=1$.
These equations and the size-two diagonal orbit
also hold for \eqref{u-folded_positive_two_cycle_coverage_audit-eq-4a}, using its character
$(\varepsilon_2,1)$ and $\kappa=-1$.

\begin{lemma}[Exact finite triality transport of \eqref{u-folded_positive_two_cycle_coverage_audit-eq-3}]\label{result-folded_positive_two_cycle_coverage_audit-4736a797c6}
Let $\tau$ be the actual split triality automorphism
cycling the outer simple nodes
$\alpha_1\mapsto\alpha_3\mapsto\alpha_4\mapsto\alpha_1$
and fixing $\alpha_2$. It maps \eqref{u-folded_positive_two_cycle_coverage_audit-eq-3} to two
same-support $D_2$ packets. Explicitly,
\begin{equation}
\begin{array}{c|c|c}
\nu&\tau(\{\alpha_1,\alpha_2\}_{\rm core})
          &\tau(\{\beta_1,\beta_2\})\\\hline
1&\{e_2-e_4,e_2+e_4\}&\{e_1+e_3,e_1-e_3\}\\
-1&\{e_1+e_3,e_1-e_3\}&\{e_2-e_4,e_2+e_4\}
\end{array}                                                     \label{u-folded_positive_two_cycle_coverage_audit-eq-6}
\end{equation}
After a coordinate permutation this is the actual
residual-rank-two, moving-rank-two source of the
ordinary two-factor bridge. Its residual finite
$D_2$ is split; its moving factor has two tori
of order $q-\nu$. Its new vector kernel is
$\tau(c)$ and is killed by both characters in \eqref{u-folded_positive_two_cycle_coverage_audit-eq-5}.
\end{lemma}
\begin{proof}
To distinguish the source-root labels in \eqref{u-folded_positive_two_cycle_coverage_audit-eq-3}
from the simple-node notation, expand them first
in the standard simple roots. At $\nu=1$ the
core roots are $\alpha_1+\alpha_2$ and
$\alpha_2+\alpha_3$; applying the displayed
node cycle gives $e_2-e_4,e_2+e_4$.
At $\nu=-1$ they are
$\alpha_1+\alpha_2+\alpha_3+\alpha_4$
and $\alpha_2+\alpha_4$, giving
$e_1+e_3,e_1-e_3$. The complementary equations
are the same calculation, proving \eqref{u-folded_positive_two_cycle_coverage_audit-eq-6}.

This $\tau$ commutes with $F_q,F_p$ on the
ordinary split group, so it transports the
actual finite block, source, diagonal orbit and
Brauer pairs. It also transports all upper
operators, not merely their root actions.
The product of the two same-support derived
center involutions is the vector covering kernel
of that $\Spin_4$ packet. Thus $\tau(c)$ is
the new $h_0$, with scalar one. The new root
Frobenius fixes the two core families separately,
so the residual finite group is $\SL_2(q)^2$.
The source-class inertia is the ordinary graph
exchanging these two residual root factors.
The canonical sources, including both diagonal
signs and the common Lang fibre in \eqref{u-folded_positive_two_cycle_coverage_audit-eq-5}, lie
within the all-$D_2$ character input of
Section~\ref{construction-rank_four_two_factor_bridge}.
\end{proof}

For the two cores \eqref{u-folded_positive_two_cycle_coverage_audit-eq-4a}, use $\tau^2$ when
$\nu=1$ and $\tau$ when $\nu=-1$.
The corresponding exact images are
\begin{equation}
\begin{array}{c|c|c}
\nu&\text{core image}&\text{perpendicular image}\\\hline
1&\{e_3+e_4,e_3-e_4\}&\{e_1+e_2,e_1-e_2\}\\
-1&\{e_1+e_2,e_1-e_2\}&\{e_3-e_4,e_3+e_4\}.
\end{array}                                                     \label{u-folded_positive_two_cycle_coverage_audit-eq-6a}
\end{equation}
Indeed $e_1+e_2$ is the highest root and is
fixed by the outer node cycle, while the other
roots here are simple outer roots. The same
core-product element $c$ maps to the vector
kernel and has scalar one. The resulting
moving torus label is one quadratic and one
trivial entry. The rank-one torus maps in the
two-factor bridge apply to arbitrary retained
torus characters, so they retain this label;
two quadratic entries must not be assumed.

\paragraph{Actual field and Pin words retained in that use.}
Before triality, write the literal positive swap
on a pair with roots $a=e_i+e_j$, $b=e_i-e_j$ as
\[
 V_{ij}=h_a(i)\,h_b(-i)n_b.
\]
It has $V_{ij}^2=h_0$ and
$F_p(V_{ij})V_{ij}^{-1}=h_0^{(p-1)/2}$.
The two commuting pair lifts give
$V=V_{13}V_{24}$, with $V^2=1$ and $F_p(V)=V$.
Its defining word is literally $V\widehat F_p^f$.
After \eqref{u-folded_positive_two_cycle_coverage_audit-eq-6} the word is $\tau(V)\widehat F_p^f$,
still with square one and fixed by $F_p$.
It must not be replaced by a Chevalley product
with the same Weyl action: the convenient product
flipping both residual roots or both moving roots
can have square $\tau(c)$ instead of one.

Any Lang change of finite model transports fields
as $c_j=lF_p^j(l)^{-1}$ with the crossed cocycle
$c_{j+k}=c_jF_p^j(c_k)$ and
$c_f=\phi(\tau(V)^{-1})$ for the literal model.
The actual source-restoring graph is transported
with it. In the two-factor physical model the
coupled odd Pin generator has square $h_0$ and
its graph commutator is $h_0$. The finite Table~5.2
corrections retained by that bridge decide its
field word. Here $h_0=\tau(c)$ has scalar one,
so the common-center modules descend as required;
the rank-one value $\kappa$ is not substituted
for this global scalar.

\paragraph{Rational source coverage.}
The folded order-four single-$A_1$ row is covered
by the actual central-character triality transport
and the established single-$A_1$ module. The folded
$D_2(q^2)$ row is covered by the explicit transport
\eqref{u-folded_positive_two_cycle_coverage_audit-eq-6} and the actual two-factor bridge, with $J$
an order-two line and the moving/central fibres
retained. These statements use finite transport,
not a claim that the untransported normalizer
already equals the unfolded source normalizer.
The folded order-four double-$A_1$ row has the
same two-factor coverage via \eqref{u-folded_positive_two_cycle_coverage_audit-eq-6a}, retaining
its different quadratic/trivial torus pair.

The NormGG line construction alone does not
justify this conclusion. At $d=1$ the folded
positive swap sends the core root to its negative,
so its chosen positive Borel must first undergo
the actual core Lang untwist. At $d=2$ the plus
core root is preserved but its root parameter
changes sign. Moreover the source-class graph
and the coupled Pin generator remain outside
the limited unsigned moving spin--field line
model. A direct proof would still have to
construct those operators and their common
regular-linear covariance. The two-factor bridge
already supplies precisely that input after
\eqref{u-folded_positive_two_cycle_coverage_audit-eq-6}; no such operators are inferred from an
abstract quadratic SL2 label.

\endgroup

\subsection{The actual central product and its volumes}\label{construction-native_rank_four_D2_toral_regular_extendibility_audit}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname SO\endcsname
\renewcommand{\SO}{\operatorname{SO}}
\else
\newcommand{\SO}{\operatorname{SO}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi

\paragraph{Exact scope.}
Let $G=\mathbf G^F=\Spin_8^+(q)$, with $q$ odd, and let
$\ell\ne p$ be odd. Consider a noncyclic canonical block source
after the quasi-isolated reduction, with derived roots the
\emph{equal-support} $D_2$ and a two-dimensional moving torus.
The canonical-source classification used here is
Section~\ref{construction-rank_four_actual_source_classification}, whose primary
inputs are Malle's \emph{Cuspidal characters and automorphisms},
Table~2, and Enguehard, arXiv:1312.0106, Section~3.2.4.
The present proof supplies maximal extendibility on the actual
local block for \emph{every} relative label. It does not infer
this assertion from the good-origin conclusion of the rank-four
two-factor bridge, or from a self-twist count.

Write $\nu=1$ for $d=\operatorname{ord}_\ell(q)=1$ and
$\nu=-1$ for $d=2$. Let $G\lhd\widetilde G$ be the actual
finite regular embedding and put
\begin{equation}
 Z_0=\Z(\widetilde{\mathbf G})^F,\qquad
 \Delta=\widetilde G/(GZ_0)\cong C_2^2.                 \label{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-1}
\end{equation}
For the actual intrinsic toral base $Q$ use
$N=\N_G(Q)$ and $\widetilde N=\N_{\widetilde G}(Q)$.
Let $b$ be the selected local block with $b^G=B$.
This block induction, its equivariance, and the same canonical
regular source map are the interfaces retained by the containing
native assembly. They are not replaced by a new bijection here.

\paragraph{Primary block-orbit hypothesis.}
Enguehard's Proposition~2.4.4 is applied in the connected-centre
regular embedding. Its Assumption~2.2.3 holds for these ordinary
classical root data at every odd $\ell$: Assumption~2.1.2 imposes
its $\ell\ge5$ restriction on exceptional algebraic types and
rational ${}^3D_4$, and the paragraph immediately before
Assumption~2.2.3 states the classical Mackey formula for every
$q$. No rational ${}^3D_4$ is present here. In particular the
group used in the block formula is the pointwise source group
\begin{equation}
 K_s=A_{\mathbf L^*}(s)^F_\alpha,\qquad
 \mathbf L^*=\C_{\mathbf G^*}(\mathbf S),\quad
 \mathbf S=\Z^\circ(\mathbf L_s)_{\Phi_d}.              \label{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-2}
\end{equation}
It is not the larger component group which merely normalizes
the source datum up to connected conjugacy.

\begin{lemma}[The actual central product and its volumes]\label{result-native_rank_four_D2_toral_regular_extendibility_audit-dd7de43006}
Choose coordinates so that the zero-weight space is on $1,2$,
and put
\[
 a=e_1-e_2,\quad b_0=e_1+e_2,\quad
 c=e_3-e_4,\quad d_0=e_3+e_4.
\]
Let $z_r=h_r(-1)$ for these four roots. Their $SL_2^4$ map
to $\mathbf G$ has kernel the simultaneous four minus identities.
Both two-factor subproducts are injective, and
\begin{equation}
 z_a z_{b_0}z_c z_{d_0}=1,\qquad
 h_0=z_a z_{b_0}=z_c z_{d_0},\qquad
 v_0=z_a z_c,\quad \Z(\mathbf G)=\langle h_0,v_0\rangle.
                                                               \label{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-3}
\end{equation}
Here $h_0$ is the actual vector covering kernel. If
$\mathbf K=\mathbf G_a\mathbf G_{b_0}$ and $\mathbf T$
is the product of the chosen tori in the $c,d_0$ factors, then
\begin{equation}
 \mathbf L=\mathbf K\mathbf T,\quad
 \mathbf K\cap\mathbf T=\langle h_0\rangle,\quad
 \Z^\circ(\mathbf L)=\mathbf T,\quad
 \Z(\mathbf L)/\mathbf T\cong C_2.                    \label{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-4}
\end{equation}
Moreover $\mathbf L^F/(\mathbf K^F\mathbf T^F)\cong C_2$.
Its common Lang coset acts as a nonsquare diagonal on both
core $SL_2$ factors simultaneously.
\end{lemma}
\begin{proof}
The four orthogonal coroots span an index-two sublattice of
the $D_4$ coroot lattice. Their simultaneous minus element
maps to one because their sum is $2(e_1+e_3)$.
This proves the kernel assertion and \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-3}; it also proves
injectivity when either two-factor subproduct is restricted.
Each $z_a,z_{b_0}$ maps to minus identity on the zero
four-space, whereas their product maps to identity. The
analogous statement holds on the moving four-space.
Thus $v_0$ is the actual full-volume involution and the
intersections in \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-4} follow. The connected centre is the
two-dimensional torus $\mathbf T$; $z_a$ represents its
remaining component.

The finite-product cokernel is
$H^1(F,\langle h_0\rangle)=C_2$. A representative is
$x_Kx_T$ with $x_K^{-1}F(x_K)=x_T^{-1}F(x_T)=h_0$.
In the actual $SL_2\times SL_2$ core this means Lang
value $-I$ in each factor. Its conjugation is therefore
the nonsquare diagonal in both factors. This coset is
retained in $\mathbf L^F$; no product of independent
rational core and torus groups is substituted for it.
\end{proof}

\begin{lemma}[Exactly the residual canonical rows]\label{result-native_rank_four_D2_toral_regular_extendibility_audit-867ea85f4f}
Every surviving split quasi-isolated equal-support $D_2T_2$
row has opposite semisimple plane labels $1,-1$ on its zero
coordinates. After a coordinate permutation, its orthogonal
label and its canonical moving torus character are as follows:
\begin{equation}
\begin{array}{c|c|c}
\text{connected centralizer row}&s_{SO}&(\theta_c,\theta_{d_0})\\\hline
D_1D_3\text{, both forms }-\nu &(1,-1,-1,-1)&(1,1)\\
D_2D_2\text{, both packets negative}&(1,-1,1,-1)
                                      &(\varepsilon_2,\varepsilon_2)\\
\text{unfolded order-four }m=1,
\ \delta=-\nu,\ q\equiv\nu\pmod4 &(1,-1,i,i)
                                      &(1,\varepsilon_2)
\end{array}                                                     \label{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-5}
\end{equation}
Here $i^2=-1$ and $\varepsilon_2$ is quadratic on a torus
of order $q-\nu$. The residual rational $D_2$ is positive
and is $SL_2(q)^2$. Its canonical tensor factors are the
quadratic exceptional characters of degree $(q-\nu)/2$.
In particular, if
\begin{equation}
 \kappa=(-1)^{(q+\nu)/2},\qquad
 \varepsilon_2(-I)=(-1)^{(q-\nu)/2}=-\kappa,            \label{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-6}
\end{equation}
the values of the actual source on $(h_0,v_0)$ are respectively
\begin{equation}
       (1,\kappa),\qquad (1,-1),\qquad (1,-1).         \label{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-7}
\end{equation}
Odd $\ell$-power toral twists preserve all these central values.
\end{lemma}
\begin{proof}
In the $D_1D_3$ row the inactive coordinate in the three-space
and the separate inactive $D_1$ lie in opposite orthogonal
eigenspaces. In the negative $D_2D_2$ row each packet has
one inactive and one active coordinate, and the inactive
coordinates again lie in opposite eigenspaces. For the
order-four row the two orthogonal $D_1$ coordinates are
inactive precisely in the indicated row of the canonical
table, whereas its type-$A$ effective order is one and
supplies the two moving coordinates. These are all the
equal-support noncyclic rows in the cited classification.
Both inactive coordinates have signed Frobenius $-\nu$,
so their residual orthogonal sign is positive. Frobenius
preserves the two core roots separately; its rank-one
inner twists give the stated rational core.

Evaluation on the perpendicular roots $c,d_0$ gives \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-5}.
The opposite zero-plane label is the regular quadratic
rank-one parameter in both core factors. Its two exceptional
constituents have central value $\kappa$ and degree
$(q-\nu)/2$. Their $\ell$-parts equal $|SL_2(q)|_\ell$,
so their core blocks are singleton defect-zero blocks.
The common Lang element exchanges both exceptional choices.
Consequently the two pairs of tensor choices are induced
through the actual common Lang fibre to the two canonical
sources of $\mathbf L^F$; an irreducible restriction of a
regular covering source is not asserted.
Equations \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-3} and \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-6} compute \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-7}. In the last row
$q\equiv\nu\pmod4$ gives $\kappa=-1$ and
$\varepsilon_2(-I)=1$. Thus all shared-vector and volume
identifications are literal, including when the source
centre is disconnected.
\end{proof}

\begin{lemma}[The exact pointwise component and its nontrivial pairing]\label{result-native_rank_four_D2_toral_regular_extendibility_audit-e47d2d3ded}
For every row of \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-5}, $K_s=\langle u\rangle\cong C_2$
for a nonidentity rational component $u$. Its commutator in the simply connected
dual cover is the dual vector central involution $h_0^*$.
Consequently
\begin{equation}
 J_B=\widetilde G_B/(GZ_0)
   =\ker\bigl(\sigma_{\widetilde G,s}(u)|_\Delta\bigr),
 \qquad |J_B|=2.                                     \label{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-8}
\end{equation}
\end{lemma}
\begin{proof}
The derived group on the two zero coordinates in the dual
Levi $\mathbf L^*$ is $SO_4$, not an independent product
of two adjoint rank-one groups. Indeed the projection of
the adjoint $D_4$ character lattice
$\{(m_1,m_2,m_3,m_4)\in\mathbb Z^4:\sum m_i\text{ even}\}$
to these two coordinates is $\mathbb Z^2$, the character
lattice for this intermediate $D_2$ isogeny.
The centralizer of the opposite labels in this $SO_4$ is
$S(O_2\times O_2)$. Its simultaneous two-plane reflection
represents its nonidentity component. It is supported on
the zero space and hence fixes the moving algebraic torus
$\mathbf S$ pointwise. The connected source centralizer
is a torus and its unipotent label is $\alpha=1$.
Thus this component fixes $\alpha$ and lies in the
\emph{exact} group \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-2}.

There is no additional pointwise source component. The
two moving coordinates have nonzero independent weights
on the algebraic source torus. A representative in
$\mathbf L^*=C_{\mathbf G^*}(\mathbf S)$ therefore
preserves each moving weight line. In the natural
orthogonal cover it cannot send $s_{SO}$ to $-s_{SO}$:
each nonzero moving entry is fixed individually. Its
centralizer is consequently the image of
$S(O_2\times O_2)\times(\mathbf G_m)^2$.
The global central minus identity lies in the connected
subgroup $SO_2\times SO_2\times(\mathbf G_m)^2$, so
the central quotient does not add a component.
Its component group is exactly the displayed $C_2$.
Since $\alpha=1$ and Frobenius fixes this unique
nonidentity component, the rational label stabilizer
$K_s$ also has exactly this order.

Here is the central commutator explicitly. In the dual
$Spin_4=SL_2\times SL_2$ torus use parameters $t,u_0$.
Their orthogonal plane parameters are $tu_0,u_0/t$.
For $(1,-1)$ choose $(t,u_0)=(i,-i)$. The two-plane
reflection inverts both parameters and therefore changes
the lift by $(-I,-I)$, namely $h_0^*$. This element is
nonidentity in the full dual $Spin_8$ cover. In particular
the component remains nonidentity when mapped into
$A_{\mathbf G^*}(s)$; central multiplication of the chosen
lift of $s$ does not change its commutator.

The component has order two and Frobenius fixes its
component class. Lang's theorem in the connected source
centralizer gives an $F$-fixed representative. Multiplying
the representative by an element of that connected
centralizer does not change the displayed commutator:
the commutator map to the finite central kernel is trivial
on a connected group. Nor does this correction change
the trivial unipotent label. This establishes rational
membership, rather than just a geometric normalizer class.

Enguehard Section~1.3.5 gives the injective component
pairing $\sigma_{\widetilde G,s}$, its compatibility with
the source Levi, and the annihilator $\tau$.
Proposition~2.4.4(b) identifies the regular block inertia
as $\tau_{\widetilde G,s}(K_s)$. Since $u\ne1$,
$\sigma_{\widetilde G,s}(u)$ is nontrivial. It is trivial
on $GZ_0$: on $G$ by construction, and on $Z_0$ because
the fixed source label makes the covering source equal
to its twist by this linear character (formula (1.3.5.4)).
It therefore gives a nontrivial linear character of \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-1},
and its kernel has order two. This proves \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-8}. We use
the block formula 2.4.4(b), not the character-inertia
formula 1.3.6.2, to infer \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-8}.

In particular any actual orbit-stabilizing diagram
projection preserves this nonzero line $J_B$ of the
split $V_4$. Its triality projection lies in the line's
order-two stabilizer. The actual source transports
below identify that stabilizer with the supported
two-scope graph. A bound $J_B\le2$ without the exact
component calculation would not exclude $J_B=1$ and
would not justify this native graph scope.
\end{proof}

\begin{lemma}[An actual cyclic-inertia extension, with its word]\label{result-native_rank_four_D2_toral_regular_extendibility_audit-5d3afe2027}
Let $N\lhd A$ be finite, let $Z\le\Z(A)$, and let
$\psi\in\Irr(N)$ be $A$-invariant. If $A/(NZ)$ is cyclic,
then $\psi$ extends to $A$. The extension retains the
literal power of a lift of the quotient generator.
\end{lemma}
\begin{proof}
Extend the central character of $\psi$ on $N\cap Z$ to
some $\zeta\in\Lin(Z)$. Such an extension exists for a
subgroup of a finite abelian group. A representation
$\rho_\psi$ then gives the irreducible, $A$-invariant
representation $\rho(nz)=\rho_\psi(n)\zeta(z)$ of $NZ$.
Let $a\in A$ represent the generator of $A/(NZ)$, of
order $r$, and choose an intertwiner $U$ for its action
on $\rho$. Schur's lemma gives
\begin{equation}
                  U^r\rho(a^r)^{-1}=sI.               \label{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-9}
\end{equation}
Rescale $U$ by an $r$th root of $s^{-1}$. Then
$U^r=\rho(a^r)$ and $\rho,a\mapsto U$ is a genuine
representation of the actual group $A$. Its restriction
to $N$ is $\psi$. The element $a^r$ is retained in \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-9};
it is not replaced by one or by a formal field period.
This applies equally to a lift containing a Lang correction
or a coupled Pin factor.
\end{proof}

\begin{proposition}[Every local relative label is extendible]\label{result-native_rank_four_D2_toral_regular_extendibility_audit-5bed7e2c47}
For every $\psi\in\Irr(b)$ in the scope above,
\begin{equation}
                  \psi\text{ extends to }\widetilde N_\psi.
                                                               \label{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-10}
\end{equation}
In particular every matched regular local character has
multiplicity-free restriction to $N$. This includes every
relative label $\eta$ of the canonical normalizer map,
not just the trivial label or a certificate character.
\end{proposition}
\begin{proof}
Put $A=\widetilde N_\psi$. Then $NZ_0\le A$.
An element fixing $\psi$ fixes its block $b$, and by
equivariance of $b^G=B$ also fixes $B$. Moreover
\begin{equation}
 A/(NZ_0)\ \lhook\joinrel\longrightarrow\
 \widetilde G_B/(GZ_0)=J_B,                           \label{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-11}
\end{equation}
because $G\cap\widetilde N=N$ and
$GZ_0\cap\widetilde N=NZ_0$. By \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-8}, this quotient
is cyclic of order at most two. Apply the preceding
lemma with the actual $A,N,Z_0$. This proves \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-10}.

For a chosen relative label the character is the actual
Clifford-induced character
$\psi=\operatorname{Ind}_{N_\lambda}^{N}(\Lambda(\lambda)\eta)$.
The preceding argument uses only membership in $b$, so
it keeps this $\eta$, its degree, the common-centre
values \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-7}, and every source semiratio unchanged.
If $\widetilde\psi\in\Irr(\widetilde N\mid\psi)$,
choose $\zeta$ in the preceding construction to be its
actual central character on $Z_0$. Then its inertia
character covers precisely the constructed representation
of $NZ_0$. Clifford correspondence and Gallagher's
theorem identify it with the extension just constructed
times a character of the cyclic quotient in \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-11}.
That quotient has only linear
irreducible characters, so
$\langle\widetilde\psi|_N,\psi\rangle=1$.
No selection of a replacement regular character is used:
this conclusion holds for the already fixed canonical
regular map. Thus its full quotient-linear covariance
and its actual source restriction convention are preserved.

Conjugating by any actual source-restoring diagram--field
companion transports $A$, the central extension and \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-9}.
No pure-field representative is presumed to fix the
source. The source good-origin and mixed-upper extension
premises remain those of the finite rank-four bridge;
the new assertion proved here is precisely the missing
local regular maximal extendibility on all of $\Irr(b)$.
\end{proof}

\paragraph{Rational forms and the source matrix.}
The negative rational $D_2$ in a twisted native folded
order-four row is $SL_2(q^2)$, not $SL_2(q)^2$.
For ordinary twisted $D_4$, however,
$\widetilde G/(GZ_0)$ is already cyclic of order two.
Equations \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-9}--\eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-11} therefore prove the same local
regular maximal extendibility for every actual local
block without importing the split core table \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-5}.
No assertion about the image of $h_0^*$ in a Frobenius
coinvariant group is needed for this twisted argument.

For split $D_4$ the equal-support $D_2$ source class has
diagram projection at most $C_2$: the three Weyl classes
of orthogonal root pairs are cycled by triality and
fields preserve their root classes. This is the explicit
root calculation in Section~\ref{construction-rank_four_source_root_class}.
Actual mixed companions and their inner corrections
are retained; it is not necessary to regard a raw
order-two graph as a source-fixing automorphism.

An all-toral source with full $J_B=C_2^2$ is
not treated by \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-8}. The connected-centre $A_1T_3$ case
uses its separate same-map Mackey argument for all
relative labels. The present proposition closes the
disconnected-centre residual $D_2T_2$ entry, rather
than claiming the whole matrix from a good-origin
module alone.

\begin{proposition}[The paired native entries by actual triality]\label{result-native_rank_four_D2_toral_regular_extendibility_audit-4bcc52e50e}
The conclusion \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-10} also holds for every native split
paired $A_1^2T_2$ source in the noncyclic classification.
It is transported with its actual central volumes and
finite upper word, not by identifying two distinct
Weyl classes of Levi subgroups.
\end{proposition}
\begin{proof}
The exact triality matrices in
Section~\ref{construction-folded_positive_two_cycle_coverage_audit},
equations \eqref{u-folded_positive_two_cycle_coverage_audit-eq-6}
and \eqref{u-folded_positive_two_cycle_coverage_audit-eq-6a}, send respectively the folded
$D_2(q^2)$ and folded order-four paired sources to
equal-support residual $D_2T_2$. The core-product
involution is the new vector kernel, with scalar
$\kappa^2=1$. Their actual perpendicular characters
are, respectively, two quadratic entries and one
quadratic with one trivial entry. They therefore
give the second and third rows of \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-5}, not a source
with arbitrarily altered toral labels. That note
retains both common-Lang induced source branches,
the literal transported $v\widehat F_p^f$, and
the cocycle $c_j=lF_p^j(l)^{-1}$ of the rational
untwist. Actual triality commutes with the pinned
$F_q$ and $F_p$, so it carries the finite block,
its Brauer pairs, its inertia and all these words.

The remaining unfolded type-$A_3$ paired source
has core $e_1+e_2,e_3+e_4$ and perpendicular
roots $e_1-e_2,e_3-e_4$, with toral label $(1,1)$:
the orthogonal lift is $(i,i,i,i)$, whose evaluation
on each core root is $-1$ and on each perpendicular
root is one. For the node cycle
$\tau:\alpha_1\mapsto\alpha_3\mapsto\alpha_4
\mapsto\alpha_1$, the highest root $e_1+e_2$
is fixed and
\begin{equation}
 \tau(\{e_1+e_2,e_3+e_4\})=\{e_1+e_2,e_1-e_2\},\qquad
 \tau(\{e_1-e_2,e_3-e_4\})=\{e_3-e_4,e_3+e_4\}.
                                                               \label{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-12}
\end{equation}
Thus its actual toral label is the first row of \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-5}.
Again the core-product centre maps to the new $h_0$
and is killed, while the other volume has scalar
$\kappa$. The exact signed Frobenius word is
$v=-\nu(12)(34)$, not the bare coordinate swaps.
The triality supplement of
Section~\ref{construction-folded_one_quarter_paired_residual_upgrade}
computes, for both signs,
\begin{equation}
       \tau v\tau^{-1}=-\nu\operatorname{diag}(1,1,-1,-1).
                                                               \label{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-13}
\end{equation}
Thus the residual coordinates have form $-\nu$ and
the moving coordinates form $\nu$, as required in
the first row of \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-5}. The two core Frobenius actions are inner
rank-one twists, not a permutation of the cores;
their common Lang fibre and all source-restoring
operators are transported by the same actual $\tau$.
No new character or independent relative normalization
is selected. Applying \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-8}--\eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-11} in the transported
finite group and transporting back proves \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-10} for
every relative label in these paired rows.
\end{proof}

\paragraph{Impossible residual unipotent substitutes.}
At $d=1,2$ there is no positive-rank unipotent defect-zero
$D_2$ core of either rational form. For $SL_2(q)^2$
the unipotent degrees are products of $1,q$; for
$SL_2(q^2)$ they are $1,q^2$. All have $\ell$-part one,
whereas the factor orders have nontrivial $\ell$-part
because $\ell\mid q-\nu$. Thus none is defect zero.
The core in \eqref{u-native_rank_four_D2_toral_regular_extendibility_audit-eq-5} is the actual quadratic exceptional
core, and must not be replaced by a hypothetical
unipotent defect-zero core. At $d=4$ all surviving
noncyclic native sources are toral; a single remaining
moving coordinate gives cyclic defect. These exclusions
are statements about the classified canonical sources,
not about an arbitrary $D_2T_2$ Levi supplied with an
arbitrary semisimple character.

\endgroup

\subsection{The principal rank-one input is the canonical full map}\label{construction-paired_rank_four_effective_four_decorated_source}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi
\ifcsname Ind\endcsname
\renewcommand{\Ind}{\operatorname{Ind}}
\else
\newcommand{\Ind}{\operatorname{Ind}}
\fi

\paragraph{Hypotheses and inputs.}
Let $q=p^f$ be odd, $\ell\ne p$ odd, and
$\operatorname{ord}_\ell(\epsilon_Aq)=4$, with
$\epsilon_A\in\{1,-1\}$. Then $\ell\ge5$ and
$\operatorname{ord}_\ell(q)=4$. Put $Q_0=q^2$ and let
$D=C_{(Q_0+1)_\ell}$. We consider the pure paired moving
scope of orthogonal rank four, not a new proof of the known
cyclic-defect iAM target. The required extra assertion is a
map on its literal canonical source family, with its zero
relative label, all odd tags, all regular linear translates,
and the actual inherited upper from a vector-preserving proper
quadratic decomposition in ambient rank at least five. Both central isotypic sectors
are retained. No bound $n\ge5$ is applied at $n=4$.

The independent primitive inputs are the full rank-one
nonsplit-torus correspondence for $\SL_2(Q_0)$ (the type-$A$
generic correspondence, including its central character-triple
and regular linear covariance), its strong torus extension
map, and the genuine rank-one Gelfand--Graev module of
Cabanes--Sp\"ath, arXiv:1305.6407, Theorems~4.4 and 4.6.
Their finite pinned/raw transports are in
Section~\ref{construction-pinned_raw_type_a_finite_module_transport}.
Products and pullbacks of the full triples use LocalRep
Theorem~4.6; the normalizer/source finite induction is written
below. The ambient character parametrization uses Rossi's
prime-free Theorem~3.2 and Corollary~3.3, Lemmas~3.5--3.7,
and the restricted-family proof of Lemma~3.14. Block
membership and source pairs use Enguehard, arXiv:1312.0106,
Propositions~2.1.6, 2.1.7, 2.3.5--2.3.6 and 2.4.4(b).
The ordinary classical hypotheses hold here; in particular
$\ell\ge5$ and no rational ${}^3D_4$ occurs.

\begin{lemma}[The principal rank-one input is the canonical full map]\label{result-paired_rank_four_effective_four_decorated_source-6f35b6b96f}\label{u-paired_rank_four_effective_four_decorated_source-rankone}
For $H=\SL_2(Q_0)$ and $\ell\mid Q_0+1$, the generic
nonsplit-torus correspondence at the literal source
$(T_-,1)$ gives full $\ge_b$ on its principal block, with
its two zero labels, every nonzero odd tag, the strong
finite field word, and all regular linear translates.
This is not an arbitrary cyclic-defect bijection.
\end{lemma}
\begin{proof}
The generic source map and central triples are the rank-one
specialization of \cite[Proposition~5.9]{CS13A}, Corollary~5.14 and
Theorem~6.1. At zero the actual two global modules are
$1_H$ and Steinberg, and at nonzero odd tag $u$ the global
semisimple character has degree $Q_0-1$. Their local images
are the two extensions of $1_{T_-}$ and the degree-two
inductions of the inverse tag pairs. The relative group is
$C_2$ at zero and trivial elsewhere. The literal source
representative has $n^2=-I$, and the strong source map has
$n\widehat F_p^{2f}=1$ in the adapted model. In particular
this is the same specified trivial-label extension used
below; the two zero modules may be interchanged only by
transporting the shared relative normalization.

All these degrees are prime to $\ell$. The rank-one block
classification, or the canonical retained-source theorem,
puts exactly these labels in the principal cyclic block.
Locally $T_{-,\ell'}$ is normal and its trivial-source
summand is the algebra of
$D\rtimes C_2$, with $C(D)=D$; nonzero orthogonal Brauer
images at $D$ show that this summand has a single block.
Thus the local family is its principal block and its
maximal Brauer pair induces to the global principal block.

In $\widetilde H=GL_2(Q_0)$ use the SAME rank-one extension
map and its full linear formula. The regular source pair,
including $Z(\widetilde H)_\ell$, gives both its actual
regular global block and its unique normal-defect local
block; Enguehard 2.1.6--2.1.7 and retained membership give
the regular block equality for every tag. ALL quotient
linear translates carry that equality to every regular
covering block. Both ordinary/regular quotients are cyclic,
so restriction is multiplicity free and the matching full
linear selftwists give the same character inertia and
semiratios. The central-character equality is part of the
literal type-$A$ correspondence.

The principal global block contains $1_H$, extending to
the entire regular group; its local image is the actual
trivial-label extension and also has the regular extension
supplied by the source map. Its quotient-linear translates
supply a certificate in every covering block. Gallagher
therefore makes every intermediate covering block invariant
under the full regular group. At the full character inertia
$T=\widetilde H_\chi=H\widetilde N_{\psi}$,
$\N_T(D)=\widetilde N_\psi$, the regular equation and
\cite[Lemma~2.3]{A19} give equality of the two Clifford
blocks; \cite[Lemma~2.2]{Ruh20} gives every lower inner
intermediate. This proves the actual regular corner,
which does not follow from invariance alone.

Global and local good points are the rank-one type-$A$
construction. The effective diagonal is $C_2$ and fields
act trivially on it, so good diagonal translates can be
selected in the prescribed principal fibres. The returning
field quotient is cyclic and the type-$A_1$ graph is inner.
The preceding actual equations provide the full five finite
premises. Use the amended finite criterion in
Section~\ref{sec:finite} with actual
$A=H\N_A(D)$ and local group $\N_A(D)$; its common
normalizer corner is literal. This gives all outer
intermediates and full $\ge_b$. It also handles physical
$SL_2(9)$ without substituting its exceptional universal
cover: the finite argument uses the displayed source
operators and blocks, not a universal-cover hypothesis.
\end{proof}

\begin{lemma}[Triality, including the actual central word]\label{result-paired_rank_four_effective_four_decorated_source-37cdf74480}\label{u-paired_rank_four_effective_four_decorated_source-geometry}
In the original frame take
\[
 a_1=e_1+e_3,\quad a_2=e_2+e_4,\qquad
 b_1=e_1-e_3,\quad b_2=e_2-e_4.
\]
The actual positive cycle has determinant-one $A_3$ lift
$v:E_1\mapsto E_2\mapsto E_3\mapsto E_4\mapsto-E_1$.
For pinned triality $\tau$ cycling the outer simple roots
$\alpha_1\mapsto\alpha_3\mapsto\alpha_4\mapsto\alpha_1$,
its orthogonal coordinate matrix and the transported cycle are
\begin{equation}
 T=\tfrac12\begin{pmatrix}1&1&1&1\\1&1&-1&-1\\
 1&-1&1&-1\\-1&1&1&-1\end{pmatrix},\qquad
 T(1234)T^{-1}=\begin{pmatrix}1&0&0&0\\0&0&0&-1\\
 0&0&-1&0\\0&1&0&0\end{pmatrix}.                 \label{u-paired_rank_four_effective_four_decorated_source-eq-1}
\end{equation}
The new core roots are $e_1+e_3,e_1-e_3$ and the
perpendicular roots are $e_2-e_4,e_2+e_4$. Both rational
four-dimensional factors are negative; both finite Spin
factors are $\SL_2(Q_0)$. If $r=\tau(v)$ and $h_0$ is
the vector involution in the new frame, then
\begin{equation}
 v^2=n_{b_1}n_{b_2},\quad
 v^4=h_{\alpha_1}(-1)h_{\alpha_3}(-1),\quad
 r^2=n_H,\quad r^4=h_0.                              \label{u-paired_rank_four_effective_four_decorated_source-eq-2}
\end{equation}
The rational common-Lang central element $\Omega$ below
is a different involution from $h_0$.
\end{lemma}
\begin{proof}
Matrix multiplication gives \eqref{u-paired_rank_four_effective_four_decorated_source-eq-1}. The two original plus roots
map to $e_1+e_3,e_1-e_3$; the minus roots map to
$e_2-e_4,e_2+e_4$. The residual coordinates have signed
Frobenius $(1,-1)$ and the moving coordinates have one
negative two-cycle. The two algebraic $A_1$ factors are
therefore exchanged in each four-space, giving $\SL_2(q^2)$.

There is also a coefficient check, which is essential here.
In the actual $\SL_4$ subgroup the plus root spaces are
$\bigwedge^2$ of its natural module. Thus $v$ sends
$E_1\wedge E_3$ to $E_2\wedge E_4$ and back with
coefficient $+1$. Its core action is the pinned factor
interchange, not a nonsquare diagonal times that interchange.
On the two perpendicular root groups its actions are
$b_1\mapsto b_2$ and $b_2\mapsto-b_1$, with coefficient
$-1$ on the latter. The signed matrices of $v^2$ and
$n_{b_1}n_{b_2}$ are identical. This proves the first equality
of \eqref{u-paired_rank_four_effective_four_decorated_source-eq-2} inside the injective $\SL_4$ root subgroup, not only
in its Weyl group. Their common square is its minus identity,
$h_{\alpha_1}(-1)h_{\alpha_3}(-1)$.
Triality sends this to
$h_{\alpha_3}(-1)h_{\alpha_4}(-1)=h_0$ in the new frame.
Hence the original nonvector fourth word becomes the new
vector word. It must not be identified with $\Omega$.
\end{proof}

\begin{lemma}[The rational central fibre and canonical source]\label{result-paired_rank_four_effective_four_decorated_source-31ccd14339}\label{u-paired_rank_four_effective_four_decorated_source-fibre}
Let $K,H$ be the two actual $\SL_2(Q_0)$ factors in \eqref{u-paired_rank_four_effective_four_decorated_source-eq-1}.
Then
\begin{equation}
 J_0=KH=(K\times H)/\langle(-I,-I)\rangle,
 \quad J=(\mathbf K\mathbf H)^F=J_0\langle\Omega\rangle,
 \quad J/J_0=C_2.                                    \label{u-paired_rank_four_effective_four_decorated_source-eq-3}
\end{equation}
Here $\Omega$ is rational and central, has order two, and
$\Omega\notin J_0$. The block stabilizer of the two
four-spaces is $M=J\langle r\rangle$, with $M/J=C_2$;
$r^2=n_H\in H$ and $r$ commutes with $\Omega$.
Let $T_-\le H$ be its nonsplit torus of order $Q_0+1$.
The actual source and its normalizer are
\begin{equation}
 L=(KT_-)\langle\Omega\rangle,
 \quad N=\N_G(D)=\N_M(D)=L\langle r\rangle,
 \quad N/L=C_4.                                     \label{u-paired_rank_four_effective_four_decorated_source-eq-4}
\end{equation}
The canonical source characters are
\begin{equation}
 \lambda_{\pm,\sigma,\xi}
     =\rho_\pm\otimes\xi\otimes\sigma,
 \quad\sigma(\Omega)=\pm1,
 \quad\xi\in\Lin(D),                                \label{u-paired_rank_four_effective_four_decorated_source-eq-5}
\end{equation}
with the central-product descent understood. The $\rho_\pm$
are the split-quadratic exceptional characters of $K$, of
degree $(Q_0+1)/2$, and $\rho_\pm(-I)=1$.
Their blocks are distinct singleton defect-zero blocks.
\end{lemma}
\begin{proof}
In the algebraic four-factors write $c_i$ for their half
volumes and $k_i$ for the vector involutions. The negative
Frobenius has $F(c_i)=k_i c_i$, and $c_i^2=1$ in rank two.
The kernel in their product is $(k_1,k_2)$, so $c_1c_2$
is rational, central in the full ambient Spin group, and represents the nontrivial
$H^1(F,\langle h_0\rangle)$ class. This is $\Omega$.
Its projection is minus identity on both four-spaces.
An individual rational factor cannot supply its half volume,
since $F(c_i)=k_i c_i\ne c_i$. Thus $\Omega\notin J_0$.
This proves \eqref{u-paired_rank_four_effective_four_decorated_source-eq-3}. In particular the common Lang class
centralizes the core. It does not exchange exceptional
core choices as in the split-core boundary.

The signed action \eqref{u-paired_rank_four_effective_four_decorated_source-eq-1} is odd determinant on each four-space,
so $r$ gives the missing simultaneous odd component. Equations
\eqref{u-paired_rank_four_effective_four_decorated_source-eq-2} give its literal power relations. A normalizer of $D$
preserves its zero four-space and its four nonzero reciprocal
weights. The latter have order-four rotation and determine
the negative two-cycle. Consequently it lies in $M$ and
has exactly \eqref{u-paired_rank_four_effective_four_decorated_source-eq-4}. Equivalently, its moving finite rank-one
normalizer has $n_H^2=h_0$, while the extra simultaneous
component gives the square root $r$ of $n_H$.

The opposite core plane labels give the split-quadratic
rank-one parameter over $Q_0$. Since $Q_0\equiv1\pmod4$,
its exceptional central value is
$(-1)^{(Q_0-1)/2}=1$ and its degree is $(Q_0+1)/2$.
Its $\ell$-part is $|K|_\ell$, proving defect zero.
The moving torus source is literally trivial on its
$\ell'$ part, so its full family is $\xi\in\Lin(D)$.
Both factors kill the shared vector $h_0$. Therefore \eqref{u-paired_rank_four_effective_four_decorated_source-eq-5}
descends, and either independent central sign on $\Omega$
is allowed. In particular every source in \eqref{u-paired_rank_four_effective_four_decorated_source-eq-5} represents
the fourth word $r^4=h_0$ by $+1$, even when
$\sigma(\Omega)=-1$.
\end{proof}

\begin{lemma}[The literal field words and a full source map]\label{result-paired_rank_four_effective_four_decorated_source-5d56567e71}\label{u-paired_rank_four_effective_four_decorated_source-source}
The family \eqref{u-paired_rank_four_effective_four_decorated_source-eq-5} has a genuine source extension map on its
actual normalizer inertia, and a source transversal with
genuine extensions to its actual returning field inertia.
Diagram translates on the saturated family are transported by
the actual diagram operators; they are not extra stabilizers
of an individual selected paired block.
The reference zero relative label can be chosen on this
same map. All transported words, including
\begin{equation}
                 r\widehat F_p^{,f}=1,\quad
                 r^2=n_H,\quad r^4=h_0,               \label{u-paired_rank_four_effective_four_decorated_source-eq-6}
\end{equation}
are matrix relations. All regular quotient-linear characters
act on the same graded map.
\end{lemma}
\begin{proof}
Use first the exact positive-cycle frame. Its core Frobenius
is the pinned interchange times $F_q$. Projection to one
algebraic $A_1$ identifies $K$ with $\SL_2(Q_0)$, and
$r$ acts as $F_q^{-1}$. Let $C$ be the genuine
prime-field trace Gelfand--Graev operator on a selected
$\rho_\pm$ isotypic space. Thus $C^{2f}=1$.
For the other exceptional branch use the actual nonsquare
diagonal transport and its scalar normalization; its product
word is retained, as in the finite pinned/raw lemma.

On the moving factor the square Frobenius is
$\operatorname{Int}(n)F_{Q_0}$ on one $A_1$; here
$n^2=-I$. Use the strong nonsplit rank-one torus map in
this actual free-field model. Its operator $B$ implements
the raw $F_p$, with $n B^{2f}=1$ on every source inertia.
It includes every torus character and the two normalizer
signs at the trivial character. In the tensor product the
physical operators for \eqref{u-paired_rank_four_effective_four_decorated_source-eq-6} are
\begin{equation}
             P=C\otimes B,\qquad
             V=C^{-f}\otimes B^{-f}.                 \label{u-paired_rank_four_effective_four_decorated_source-eq-7}
\end{equation}
These are formulas on the inertia spaces; at a moving tag
not fixed by an individual symbol use its actual orbit
space and then the tag-isotypic subspace. They give
$VP^f=1$, $V^2=1\otimes n$, and
$V^4=1\otimes(-I)=\lambda(h_0)=1$. The line of $\Omega$
has its independent prescribed sign and commutes with
these operators. It does not enter this fourth-power word.

The standard group is obtained by Lang conjugation $a$ from
the actual adapted word $rF_q$. Its field correction is
$c_j=aF_p^j(a)^{-1}$, with
$c_{j+k}=c_jF_p^j(c_k)$ and $c_f=\phi(r^{-1})$.
Multiply each operator in \eqref{u-paired_rank_four_effective_four_decorated_source-eq-7} by the representation of
this actual inner correction. The crossed-cocycle equation
proves every product relation after transport. This is
conjugation of the same matrices, not an assertion that
the Lang element commutes with the upper group.

Here is the returning-upper check, including mixed words.
The inherited upper preserves the \emph{old} vector centre
line, whereas the component line of a pure paired block is
the old nonvector line of the quarter packet. The latter
line is independent of the source's central character: it
is the commutator/component line, not a faithful-vector
claim. Its calculation is the actual quarter-packet lift
in Section~\ref{construction-paired_moving_bridge_domain}. All odd fields
fix the split $V_4$ centre. In the triality $S_3$, the
stabilizers of the two distinct lines are distinct
transposition subgroups with trivial intersection.
Consequently no inherited nonidentity diagram, or diagram
times a field, can return this paired block. Conjugating
by $\tau$ transports both lines and preserves this
intersection statement. Thus its returning companion
projection is cyclic, consisting of fields, also in the
sector which kills the old vector kernel. A full native
triality-transposition decoration is not asserted here.

For a source-restoring field times $r^j$, the core and
moving intertwiners are exactly the two rank-one intertwiners
used in \eqref{u-paired_rank_four_effective_four_decorated_source-eq-7}. Their actual torus/Tits intersection is generated
by $n^2=-I$ and the existing defining field word.
There is no extra odd toral relation: the presentation is
$n^2=-I$, $[n,\widehat F_p]=1$, and
$n\widehat F_p^{2f}=1$, on the appropriate inertia,
together with conjugation by powers $p$ on $T_-$.
An inertia subgroup is the preimage of the subgroup of
this presented semilinear group fixing $\xi$.
The strong rank-one map extends at precisely that
preimage. Pull back its genuine matrices; the core factor
is the same on both sides. Thus even a returning field
which needs an $r$ correction retains its actual power
word. The independent line of $\Omega$ is unchanged by
odd fields. Diagram elements taking the block to a
different fibre transport these same matrices, so the
saturated map remains diagram-equivariant without an
unavailable diagram extension at a fixed fibre.

The reference is not an unspecified fourth root. On the
zero source choose the rank-one trivial-label module and its
actual field operator $B$; normalize $B$ by that module's
literal $nB^{2f}=1$ word. The core operator is the fixed
Gelfand--Graev $C$ above. The reference value of $r$ is
exactly $V_0=C^{-f}\otimes B^{-f}$, the phase $1$ relative
to these two specified operators. Define $\Lambda$ from
this value, and instantiate Rossi's $I_{(L,\lambda)}$
with this SAME extension map. Its label $\eta=1$ therefore
uses $V_0$, by construction of the parameter bijection.
For the zero reference extraction take the literal moving
trivial module, and transport the generic relative naming
so that its matching local character is the reference.
This module has its literal genuine extension to every
moving automorphism. The core module is identical globally and
locally. On the actual $J$ product, add the line of
$\Omega$, extend on its actual $r$-inertia using \eqref{u-paired_rank_four_effective_four_decorated_source-eq-2},
and induce if necessary. Restriction of the resulting
genuine upper matrices to its multiplicity-one
$\rho_\pm\otimes1_{T_-}\otimes\sigma$ space gives the
reference source extension. This is precisely \eqref{u-paired_rank_four_effective_four_decorated_source-eq-7} for the
chosen normalization. Other ordinary zero labels multiply
$V$ by the four characters of $N/L=C_4$; the companion
phase is changed concurrently so that $VP^f=1$ remains
true. A long free field of order divisible by $8f$ suffices
before quotienting this one actual defining word.

The stable-transversal hypothesis is explicit here.
$\Omega=c_1c_2$ is the actual global volume, so every
actual diagonal conjugation fixes its sign. A source torus
centralizes the connected source; diagonal source action
fixes $\xi$ and only exchanges the two exceptional core
branches. Fields via the fixed Gelfand--Graev $C$ preserve
a selected branch and fix $\Omega$, while $r$ preserves
that branch and permutes the tags. One selected branch,
both $\Omega$ signs, and all odd $\xi$ therefore form an
$NE$-stable $\widetilde L$ transversal of the retained
family. This is the actual CS2.3 hypothesis, not a claim
about an arbitrarily chosen source transversal.

Finally, the actual regular inertia of a chosen source,
modulo the common regular centre, is cyclic: the two
exceptional core choices form its diagonal orbit of size
two. Extend its central character first, then its remaining
cyclic inertia, retaining the actual power relation.
\cite[Proposition~2.3]{CS26} applied to this same stable source
family supplies the full regular map. Its induced-coset
grading implements every $\Lin(\widetilde N/N)$ character.
All upper matrices preserve that grading. Explicitly, with
$\mu\in\Lin(\widetilde N/N)$, the diagonal multiplication
on the induced coset space gives
\begin{equation}
 \widetilde\Lambda(\widetilde\lambda\mu)
       =\widetilde\Lambda(\widetilde\lambda)\mu,
 \qquad \widetilde\psi_{\widetilde\lambda\mu,1}
       =\widetilde\psi_{\widetilde\lambda,1}\mu.       \label{u-paired_rank_four_effective_four_decorated_source-eq-7a}
\end{equation}
There is no extra relative character in \eqref{u-paired_rank_four_effective_four_decorated_source-eq-7a}. If one starts
with a previously fixed preferred Morita/Hecke convention,
its source operator on a selected multiplicity-one ordinary
isotypic space is $\zeta V_0$ with $\zeta\in\mu_4$.
The scalar is uniquely determined by comparing these actual
operators (Schur's lemma), not assumed to equal one. Use
that comparison to transport its relative labels to the
present $I$ convention, or use $\zeta V_0$ on BOTH maps
and rephase the actual companion by $c^f=\zeta^{-1}$.
Since the comparison is on the same coset-graded module,
\eqref{u-paired_rank_four_effective_four_decorated_source-eq-7a} is unchanged for every linear translate. Thus the
actual Morita/Rossi zero label in the convention used here
is the $V_0$ isotypic label; a named external preferred
label is first transported by this specified comparison.
No arbitrary preferred extension is silently equated with
$V_0$.
\end{proof}

\begin{proposition}[All relative labels on the finite normal product]\label{result-paired_rank_four_effective_four_decorated_source-40e24b7b2f}\label{u-paired_rank_four_effective_four_decorated_source-finite}
The canonical $M$ block family has a full central-triple
map to its actual $N=\N_M(D)$ family. It includes every
relative label and all central signs and is compatible with
the source map of Lemma~\ref{u-paired_rank_four_effective_four_decorated_source-source}. On every returning
inherited upper it gives the same full projective pairs and
all intermediate block equations.
\end{proposition}
\begin{proof}
The factor map is literally
\begin{equation}
       \rho_\pm\otimes\chi_H
           \longmapsto\rho_\pm\otimes\Omega_H(\chi_H),
                                                               \label{u-paired_rank_four_effective_four_decorated_source-eq-8}
\end{equation}
where $\Omega_H$ is the canonical rank-one nonsplit-torus
full map on the principal $\ell$-block of $H$ proved in
Lemma~\ref{u-paired_rank_four_effective_four_decorated_source-rankone}.
This block consists of $1$, Steinberg, and the inverse
pairs of nonidentity odd torus parameters, and its local
block has exactly the matching two zero signs and inverse
pairs. All its characters kill $-I$. The identity on the
defect-zero core uses the same matrices on both sides;
therefore it contributes the identical factor set and every
centralizer scalar. Tensor the pairs, descend the shared
vector kernel, and add the \emph{same} central $\Omega$
line on both sides. This proves the full relation on $J$,
including all central translates, by LocalRep Theorem~4.6.

The actual coupled coset $r$ acts on \eqref{u-paired_rank_four_effective_four_decorated_source-eq-8} by the same
semilinear rank-one action on each side. Its square is
the existing local element $n_H$, not an abstract graph
of order two. On the actual inertia, multiply the factor
intertwiners and impose $R^2=\pi(n_H)$; a scalar adjustment
does this because the quotient by $J$ is cyclic. The fourth
power is then $\pi(h_0)$ automatically. The same factor
intertwiners and scalar adjustment on both sides preserve
their common cocycle and centralizer matrices. For completeness, this also constructs local good points
on the entire family, rather than merely genuine source
operators. At zero, the two moving labels are the trivial
and Steinberg generic modules; the two $r$-inertia signs
on each give the four labels of \eqref{u-paired_rank_four_effective_four_decorated_source-eq-4}. Their common actual
field operators commute with $r$, and their scalar
normalization is the one in \eqref{u-paired_rank_four_effective_four_decorated_source-eq-6}, so returning fields fix
each selected extension. At nonzero, the moving label is
an inverse pair of odd torus tags. Conjugation by $r$
merges precisely the two inverse pairs in its order-four
orbit. A returning field is restored by the SAME $r^j$
on the global parameter and on its local torus source,
because the rank-one map is parameter-equivariant. Pull
back the genuine rank-one field operators and induce;
the quotient on the returning inertia is cyclic. The
core field module and $\Omega$ line are the same on
both sides. This gives diagonal--field splitting and a
genuine actual field extension on every such induced
pair, for all tags and all four zero labels.

Induce from
the actual inertia to $M$ and to $N$, respectively. This
is the normal-product Clifford construction underlying
CS Lemma~5.23 and Proposition~6.3, here written for the
two negative rank-two factors. No literal application of
their total-rank hypothesis is being made.

There is one local block above each source orbit: $D$ is
normal in $N$, $\C_N(D)=L$, and the source has central
defect $D$. Here is a direct uniqueness check. Let $e$ be
the sum of the $N$-orbit of its block idempotent in $kL$.
For a covering block idempotent $B_N$, normality of $D$
puts $D$ in every defect group and gives
$0\ne\operatorname{Br}_D(B_N)=\operatorname{Br}_D(B_N)e$.
This is an $N$-invariant idempotent of $eZ(kL)$; the only
such idempotents are zero and $e$, since $e$ is one orbit
of primitive central idempotents. Thus
$\operatorname{Br}_D(B_N)=e$. Orthogonality of two block
idempotents forbids two covering blocks. Since $N/L$ is
$\ell'$ and the source defect is $D$, its defect is exactly
$D$. Ordinary Clifford theory gives its complete domain.
This proves exhaustiveness after
induction, including all four zero labels of $N/L$ and
every nonzero tag orbit under $r$. For a nonzero tag,
$-q$ has order four modulo its order, so its relative
group is trivial; no relative label is discarded.

For every outer intermediate use the actual upper $A$ of
this source block, local subgroup $H_A=\N_A(D)$, and
normal base $M$. Then $A=M H_A$, its local base is $N$,
and $H_A=N\N_A(D)$. In particular
$\N_M(D)=\N_N(D)=N$. The common factor pairs in \eqref{u-paired_rank_four_effective_four_decorated_source-eq-8}
have the same matrices on $\C_A(M)$; central $\Omega$
and every original Pin/field word have already been
included. The inner regular equations follow from the
same tensor blocks and induced source idempotents.
The finite outer proposition of
Section~\ref{sec:finite} consequently applies with
these exact normalizer corners. The returning graph projection is
trivial, and $\ell\ge5$; its field part has central
Sylow $\ell$-subgroup in every central cocycle cover.
Its proof retains that cover rather than deleting any
artificial kernel. This proves the full $\ge_b$ relation
for all intermediates, not only $\ge_c$ or cyclic block
counts. Equivariance and all regular linear translates
come from the same pairs \eqref{u-paired_rank_four_effective_four_decorated_source-eq-8} and their source grading.
\end{proof}

\begin{lemma}[The effective minus sign has the same literal endpoint]\label{result-paired_rank_four_effective_four_decorated_source-b2c072d6a7}\label{u-paired_rank_four_effective_four_decorated_source-minus}
The preceding finite/source statements hold also for
$\epsilon_A=-1$, with its actual signed cycle and all
transported inner corrections retained.
\end{lemma}
\begin{proof}
Use the actual longest-word lift $n_0$ for simultaneous
coordinate negation and put $v_-=n_0v$; use $\tau(v_-)$
throughout. In the Weyl group \eqref{u-paired_rank_four_effective_four_decorated_source-eq-1} is multiplied by $-1$.
Thus each four-space remains negative, the core roots are
exchanged with their negatives, and the perpendicular
torus is still nonsplit over $Q_0$. On an individual
$A_1$, changing a root to its negative is the literal
$n_a$ inner automorphism, with $n_a^2=h_a(-1)$.
The paired product of these inner squares is the new
$h_0$. For the coefficient and central-word check choose the
actual Clifford lift $n_0$ of $E_i\leftrightarrow F_i$ on
all four hyperbolic planes. It is the product of the four
normalized prime-field vectors $E_i-F_i$; hence $n_0^2=1$.
The signed-cycle matrix of $v$ is orthogonal of determinant
one. It preserves their four-dimensional span and its
orientation. It therefore fixes its Clifford volume,
so $[n_0,v]=1$ \emph{in Spin}, not only in $SO$.
Consequently $v_-^2=v^2$ and $v_-^4=v^4$. In particular
the actual moving reflection is still $\tau(v^2)=n_H$.
Multiplying $n_0$ by a different toral longest-word
representative requires transporting that literal toral
coefficient as well; the stated frame uses this $n_0$.

On the core write $J_a=n_a$. The fixed pair has form
$(x,\operatorname{Ad}(J_a)F_q(x))$. Its first coordinate
is $F_{Q_0}$-fixed because $J_a^2=-I$. The action of
$r_-$ on that coordinate is
$\operatorname{Ad}(J_a)^2F_q(x)=F_q(x)$.
Thus the inner longest-root coefficients cancel in the
finite core identification; they do not introduce a
nonsquare diagonal or exchange $\rho_+,\rho_-$.
On the moving factor $r_-^2=n_H$ gives the same
$\operatorname{Int}(n)F_{Q_0}$ inner square as above.

Apply Lang on the actual connected rank-one factors to
these inner twists. If $a$ is that Lang element, replace
every field operator by its existing matrix correction
$aF_p^j(a)^{-1}$ and keep its crossed product identity.
The root-inner Weyl operator is the genuine $\rho(n_a)$;
it is not a new raw graph involution. This is the finite
pinned/raw transport of the cited primitive. Its square
has exactly the above central value, which is $+1$ on
\eqref{u-paired_rank_four_effective_four_decorated_source-eq-5}. Thus the transported version of \eqref{u-paired_rank_four_effective_four_decorated_source-eq-6}--\eqref{u-paired_rank_four_effective_four_decorated_source-eq-8} has the
same product defining word, the same canonical source
grading and every regular linear translate. This proves
the minus case with its own actual $\tau(v_-)F_q$ word,
rather than inferring an equality of raw field groups
from their rational isomorphism types.
\end{proof}

\endgroup

\subsection{Algebraic and rational quasi-isolated spectra}\label{construction-spin6_prime_three_source_audit}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname SU\endcsname
\renewcommand{\SU}{\operatorname{SU}}
\else
\newcommand{\SU}{\operatorname{SU}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi

\paragraph{Hypotheses.}
This is the lower-rank input needed by the proper Spin Levi
construction. Put $G=\SL_4^\epsilon(q)$, $q$ odd, $3\nmid q$,
$\widetilde G=\GL_4^\epsilon(q)$, $x=\epsilon q$, and
$e=\operatorname{ord}_3(x)\in\{1,2\}$. The dual of $G$ is
$\operatorname{PGL}_4$ with the signed Frobenius convention.
The determinant-one restriction on a dual lift is \emph{not}
imposed: $\widetilde G^*$, rather than $\operatorname{SL}_4$,
provides its rational lifts. This distinction retains central
characters which were absent from the earlier quarter-row input.
The document records an exact source classification and the
specific remaining block-assembly obligations. It is not a claim
that the full type-$D$ target is proved.

\begin{lemma}[Algebraic and rational quasi-isolated spectra]\label{result-spin6_prime_three_source_audit-0dfff6a913}
Apart from the central element, a quasi-isolated semisimple element
of $\operatorname{PGL}_4$ has a scalar lift of one of the forms
\begin{equation}
 \tau\{1,1,-1,-1\},\qquad
 \tau\{1,i,-1,-i\}.                                      \label{u-spin6_prime_three_source_audit-eq-1}
\end{equation}
For the first form Frobenius either preserves or exchanges the two
eigenpackets. For the second its action on the four indexed
eigenvalues is
\begin{equation}
                         j\longmapsto xj+a\quad(\bmod4). \label{u-spin6_prime_three_source_audit-eq-2}
\end{equation}
The possible cycle types are $1^4,2^2,4$ when $x\equiv1\pmod4$,
and $1^2 2,2^2$ when $x\equiv-1\pmod4$.
\end{lemma}
\begin{proof}
The connected centralizer of a semisimple projective element is
the block-diagonal Levi on its scalar eigenpackets. A component of
its full projective centralizer permutes those packets by scalar
multiplication. Unless that action is transitive, the sum of the
spaces in one orbit gives a proper invariant block decomposition,
placing the full centralizer in a proper Levi. A transitive scalar
group is cyclic, its eigenvalues are one coset of roots of unity,
and all their multiplicities agree. Its order divides four.
Orders two and four give \eqref{u-spin6_prime_three_source_audit-eq-1}; order one is central. Conversely
the transitive permutation in either displayed form excludes a
proper invariant block decomposition, proving quasi-isolation.
Rational stability of the scalar coset gives \eqref{u-spin6_prime_three_source_audit-eq-2}. Translations
of $\mathbb Z/4$ and its affine reflections have precisely the
cycle types stated.
\end{proof}

\begin{lemma}[All noncyclic non-toral sources in \eqref{u-spin6_prime_three_source_audit-eq-1}]\label{result-spin6_prime_three_source_audit-66e79d1332}
For the two-packet form in \eqref{u-spin6_prime_three_source_audit-eq-1}, every noncyclic three-block has
a toral canonical source. The same holds for the four-packet
form except for cycle type $1^2 2$ at $e=1$. In that exception
the source is
\begin{equation}
 C=S\bigl(\GL_2^\epsilon(q)\times
                 \GL_1^\epsilon(q)^2\bigr),                \label{u-spin6_prime_three_source_audit-eq-3}
\end{equation}
and its defect group is $Q=Z(C)_3$ of rank two.
\end{lemma}
\begin{proof}
The connected regular centralizer in the two-packet form has
finite factors $\GL_2^\epsilon(q)^2$ in the unfolded case and
$\GL_2(q^2)$ in the folded case. At three the only relevant
unipotent block of each two-dimensional factor has empty
effective core. Its retained source is therefore its effective
Sylow torus. In the folded case at $e=1$ the two toral coordinates
lose one coordinate on imposing total determinant one, leaving
cyclic defect. At $e=2$ the total determinant quotient is a
three-prime group and the two degree-two coordinates are toral
in the ambient four-dimensional type-$A$ root system. The
unfolded cases give the literal effective Sylow tori at $e=1,2$.

For the four-packet form the regular centralizer is a torus.
Its three-primary rank in the determinant-one group follows
directly from its cycle type:
\begin{equation}
\begin{array}{c|cc}
\text{cycle type}& e=1&e=2\\\hline
1^4&3&0\\
2^2&1&2\\
4&0&1\\
1^2 2&2&1.
\end{array}                                                \label{u-spin6_prime_three_source_audit-eq-4}
\end{equation}
These ranks also specify the full defect here, because all torus
cycle lengths and the scalar component have order prime to three.
The determinant norm removes exactly one $e=1$ coordinate and
no $e=2$ coordinate. Each coordinate is cyclic. Thus rank zero
is defect zero and rank one is cyclic. The $1^4,e=1$ and
$2^2,e=2$ rows are toral. In the $1^2 2,e=1$ row the two
weights on the length-two orbit agree on its three-part, so
their vanishing root gives the $\GL_2$ factor in \eqref{u-spin6_prime_three_source_audit-eq-3}; the other
two weights are independent singleton coordinates.
\end{proof}

\begin{lemma}[The source and its regular quadratic ratio]\label{result-spin6_prime_three_source_audit-8620ae4fba}
In \eqref{u-spin6_prime_three_source_audit-eq-3} let $\rho$ be the regular cuspidal character of
$\GL_2^\epsilon(q)$ on the length-two eigenorbit, and let
$\alpha,\alpha'$ label the two singleton eigenvalues. Write
$\kappa$ for the quadratic determinant character and
$\Sigma=\rho\otimes\alpha\otimes\alpha'$. Then
\begin{equation}
 \rho\kappa=\rho,\qquad \alpha'=\alpha\kappa,
 \quad \lambda=\Sigma|_C\in\Irr(C),\quad
 W_\Sigma=1,\quad W_\lambda\cong C_2.                      \label{u-spin6_prime_three_source_audit-eq-5}
\end{equation}
The source block of $\lambda$ has central defect $Q$, and
all its ordinary characters are its central odd linear twists.
\end{lemma}
\begin{proof}
For an affine reflection with two fixed points the singleton
eigenvalues are opposite. The other two eigenvalues are likewise
opposite, and belong to one signed Frobenius orbit. Scalar
multiplication by $-1$ therefore fixes the latter orbit and
exchanges the singleton labels. This proves the first two
equalities. A common total determinant selftwist of $\Sigma$
must fix each ordered singleton character, hence is trivial.
The cyclic-quotient Clifford formula proves its irreducible
restriction and diagonal stability. The singleton swap has the
quadratic total-determinant ratio and fixes this restriction;
it is the only nontrivial relative symmetry. A determinant-one
representative is obtained by multiplying the singleton swap
by a determinant-minus diagonal matrix in the two-dimensional
block. Its square is two-primary, and must be retained in
any actual normalizer extension.

Here $\rho(1)=q-\epsilon$. The source order has three-part
$|q-\epsilon|_3^3$, whereas $|Z(C)|_3=|q-\epsilon|_3^2$.
Consequently $\lambda$ has central three-defect. Its derived
group is $\SL_2(q)$ with centre of order two. Thus every
character of $Q$ extends to an odd linear character of $C$;
the quotient source block has a single defect-zero character,
and these $|Q|$ twists exhaust the ordinary source block.
\end{proof}

\paragraph{Actual local theorem available at three.}
Theorem 1.2 (\cite[Theorem~1.2]{A19}) of Brough--Sp\"ath,
arXiv:1901.04591, applies to \emph{every} $d$-split Levi of
$\SL_n$ or $\SU_n$, with no lower bound on the odd prime.
It gives maximal source extendibility and good origins on all
normalizer irreducibles. Its proof in
\cite[Theorem~4.1]{A19}, \cite[Theorem~4.3]{A19}, and
\cite[Proposition~4.5]{A19} also retains the actual $v\widehat F$ word.
The full regular quotient-linear upgrade is applied to that same
map using \cite[Proposition~2.3]{CS26}. The global type-$A$ iAM
Theorem 1.1 in that paper has a different hypothesis,
$\ell\nmid3q(q-\epsilon)$, and is \emph{not} an input at three.

For \eqref{u-spin6_prime_three_source_audit-eq-3}, $x\equiv-1\pmod4$, so the effective diagonal quotient
of $\widetilde G/G$ is $C_2$. The actual graph--field quotient
is cyclic: in split type $q\equiv3\pmod4$ the field exponent
is odd; in unitary type $q\equiv1\pmod4$ it is the signed
cyclic quotient of order $2f$. A source extension fixed by this
cyclic quotient extends genuinely over it, with the scalar of
the finite period normalized by a root. Since $W_\lambda=C_2$,
its relative upper group is central-by-cyclic and abelian;
each of the two linear relative labels extends. This gives a
good trivial-relative value from the same source map, including
the two-primary square of the physical singleton swap in \eqref{u-spin6_prime_three_source_audit-eq-5}.

\paragraph{Block certificate.}
In \eqref{u-spin6_prime_three_source_audit-eq-3} the source centre is connected (the block dimensions have
gcd one); the irreducible regular restriction in \eqref{u-spin6_prime_three_source_audit-eq-5} makes its
source and induced global/local blocks diagonal-stable. For a
regular source twist with singleton three-tags $z,z^{-1}$,
$z\ne1$, the singleton tags differ, even at three. No quadratic
scalar can then compensate their swap. The regular local value
has irreducible restriction to the determinant-one local group.
A source/relative map commuting with \emph{all} determinant
linear twists consequently gives a global value with irreducible
regular restriction, hence a character of the prescribed block
extendible to $\widetilde G$.

The toral two-packet rows have an equally explicit component
removal: put nonidentity three-tags in precisely one of the
opposite scalar packets. The packet fixed dimensions differ,
excluding scalar exchange. In the four-singleton toral row
choose tags supported asymmetrically on two coordinates,
with product one. Scalar rotation cannot preserve the decorated
multiset. Thus these rows also have an irreducible regular
restriction in the prescribed block. These are auxiliary
certificates, not assertions about every character's diagonal
stabilizer.

To certify the full lower-rank input, one must use the regular
height-zero map with its \emph{same} actual source extension:
the retained source/block theorem on $\operatorname{PGL}_4$,
Rossi's prime-free Lemmas 3.5--3.6, and global/local BR maps
on its actual connected torus or two-dimensional factors give
the regular labels. At good global/local origins their full
linear selftwists and semiratios must agree. At the full regular
inertia, actual block induction must agree; cover invariance
alone does not supply this premise. Ruhstorfer's
\cite[Lemma~2.2]{Ruh20} then gives every intermediate equality,
and \cite[Theorem~2.1]{Ruh20} gives $\geq_b$.

The source classification and \eqref{u-spin6_prime_three_source_audit-eq-5} are established above.
The final paragraph is deliberately an explicit assembly
obligation until its regular source normalization and full
inertia block equality receive independent argument. It is not
silently supplied by a decorated cyclic $\geq_c$ map.

\endgroup

\subsection{An actual block model and its normalizer}\label{construction-spin6_folded_four_cycle_cyclic_upgrade}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi

\paragraph{Exact scope.}
Let $q=p^f$ be odd, $\nu\in\{1,-1\}$,
$q\equiv-\nu\pmod4$, $\ell\ne p$ odd, and
$\ell\mid q-\nu$. Put
\[
 \epsilon=-\nu,\quad x=\epsilon q,\quad M=q-\nu,
 \quad M\equiv2\pmod4,\quad Q=C_{M_\ell}.
\]
The group is $G=SL_4^\epsilon(q)\cong Spin_6^\epsilon(q)$,
with regular group $\widetilde G=GL_4^\epsilon(q)$.
The canonical projective four-spectrum is $\tau\mu_4$ with
an odd affine Frobenius shift, hence one rational four-cycle.
Its type-$A$ effective order is two and its defect is cyclic.
This is the companion of a folded negative $D_1(q^2)$ residual
and one quarter toral coordinate in the opposite-sign order-four
row. It is not the unfolded two-$GL_2(q)$ source.

The inputs are the rank-one genuine Gelfand--Graev construction,
the actual-$d$-Levi source construction of Brough--Sp\"ath
\url{https://arxiv.org/abs/1901.04591}, Theorem~1.2
(\cite[Theorem~1.2]{A19}), Rossi's prime-free Theorem~3.2,
Corollary~3.3 and Lemmas~3.5--3.7, the regular full-linear
upgrade \cite[Proposition~2.3]{CS26}, and Ruhstorfer's full finite
block criterion with \cite[Lemma~2.3]{A19} and
\cite[Lemma~2.2]{Ruh20}. No global type-$A$ iAM theorem at
three is invoked. The explicit source and period checks below
are what permit those constructions to be used in this
disconnected-centre cyclic row.
The independent rational, operator and block argument is
Section~\ref{construction-spin6_folded_four_cycle_cyclic_upgrade};
its explicit Lang transport and Brauer-idempotent refinements
are incorporated below.

\begin{lemma}[An actual block model and its normalizer]\label{result-spin6_folded_four_cycle_cyclic_upgrade-7eab6a44e0}
Let $\gamma_j(A)=A^{-T}$ on $GL_j$, and put
\begin{equation}
 w=\begin{pmatrix}0&I_2\\ I_2&0\end{pmatrix},\quad
 \Phi=\operatorname{Int}(w)\gamma_4^{(1-\epsilon)/2}F_q,
 \quad \sigma=\gamma_2^{(1-\epsilon)/2}F_q.
                                                               \label{u-spin6_folded_four_cycle_cyclic_upgrade-eq-1}
\end{equation}
The matrix $w$ is $\Phi$-fixed, has determinant one and square
one. The actual source Levi groups are
\begin{equation}
 \widetilde C=\{\operatorname{diag}(A,\sigma A):
                          A\in GL_2(q^2)\}\cong X:=GL_2(q^2),
 \quad C=\widetilde C\cap G
       =\{A\in X:\det A\in C_M\}.                       \label{u-spin6_folded_four_cycle_cyclic_upgrade-eq-2}
\end{equation}
Moreover $C=\C_G(Q)$,
\begin{equation}
 N=\N_G(Q)=C\langle w\rangle,
 \quad\widetilde N=\N_{\widetilde G}(Q)
                       =X\langle w\rangle,
 \quad N/C=C_2,
 \quad\widetilde N/N\cong X/C=C_{q+\nu}.                 \label{u-spin6_folded_four_cycle_cyclic_upgrade-eq-3}
\end{equation}
Here $w$ acts on $X$ by $\sigma$.
\end{lemma}
\begin{proof}
Equation \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-1} exchanges the two two-dimensional blocks. Its
square is $F_{q^2}$. In split type the determinant in $G$ is
$(\det A)^{q+1}$, and in unitary type it is
$(\det A)^{1-q}$. Its kernel is exactly \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-2}, of index
$q+\nu$. The determinant norm is onto. In particular
$\widetilde N=N\widetilde C$ with the full quotient in \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-3}.

The two nontrivial $Q$-weights are reciprocal, distinct even
at three, and have multiplicity two. A centralizer preserves
each two-dimensional weight space; a normalizer may only
preserve or interchange them. Its algebraic Levi normalizer
quotient is the two-block permutation $C_2$. The literal
$w$ realizes it and is rational. Thus no extra $C_4$ normalizer
quotient occurs: the $C_4$ below is a regular linear-selftwist
group, not $N/C$.
\end{proof}

\begin{lemma}[Literal transport to the standard field group]\label{result-spin6_folded_four_cycle_cyclic_upgrade-fb6eab567e}
The flat model in \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-1} transports to the original standard
field/graph group with its inner corrections explicitly retained.
There exists $a\in SO_4$ with $a^{-1}F_q(a)=w$ and
$\gamma_4(a)=a$. Conjugation by $a$ identifies $\Phi$ with
$\gamma_4^{(1-\epsilon)/2}F_q$. For
\begin{equation}
 g_j=a^{-1}F_p^j(a)\in G^\Phi,
 \qquad g_f=w,\qquad
 g_{j+k}=g_jF_p^j(g_k),                                  \label{u-spin6_folded_four_cycle_cyclic_upgrade-eq-4a}
\end{equation}
the standard field transports to
$\operatorname{Int}(g_j)\widehat F_p^j$.
The graph itself transports unchanged.
\end{lemma}
\begin{proof}
The block-swap $w$ belongs to the connected group $SO_4$:
it is orthogonal and has determinant one. Lang's theorem
in that group supplies $a$. Inverse transpose fixes every
orthogonal matrix, so $\gamma_4(a)=a$. This proves the
conjugation identity. The displayed cocycle equation is
literal multiplication. Since $F_q(a)=aw$ and $w$ is
prime-field fixed, $F_q(g_j)=wg_jw$; also
$\gamma_4(g_j)=g_j$. Thus $g_j\in G^\Phi$ and $g_f=w$.
The conjugation formula for the standard field follows
directly. Removing this existing inner correction gives
the raw flat field and exactly the word \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-8}, not a new
free field generator. Source and normalizer operators
are transported by the same multiplication cocycle, so
all their finite periods are preserved.
\end{proof}

\begin{lemma}[The scalar-adjusted cuspidal parameter]\label{result-spin6_folded_four_cycle_cyclic_upgrade-ee57978c0d}
Choose $\alpha$ with
\begin{equation}
                     \alpha^{x-1}=i.                       \label{u-spin6_folded_four_cycle_cyclic_upgrade-eq-4}
\end{equation}
It can be chosen of $\ell'$ order dividing $4(q+\nu)$.
Then $\alpha^{q^2}=-\alpha$. The actual $GL_2(q^2)$
cuspidal source $\rho$ has regular parameter
$\{\alpha,-\alpha\}$. For a character $\eta$ of order four
of $X/C$ one has, with a consistent choice of orientation,
\begin{equation}
 \rho^\sigma=\rho\eta,\qquad
 \rho\eta^2=\rho,
 \qquad\rho|_C=\lambda_+ +\lambda_- .                  \label{u-spin6_folded_four_cycle_cyclic_upgrade-eq-5}
\end{equation}
The two irreducible sources have degree $(q^2-1)/2$ and
central defect $Q$.
\end{lemma}
\begin{proof}
Since $x\equiv1\pmod4$, equation \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-4} gives
$\alpha^{x^2-1}=i^{x+1}=-1$; $x^2=q^2$.
As $\ell\nmid q+\nu$, \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-4} has an $\ell'$ solution of the
stated order. Its two eigenvalues form a genuine degree-two
$q^2$-orbit. Primitive eighth roots without this scalar
adjustment would be fixed by $q^2$ and would not be cuspidal.
The four-dimensional regular eigenvalues are
$\alpha,i\alpha,-\alpha,-i\alpha$, one signed-$x$ orbit.
The other source block is $\{i\alpha,-i\alpha\}$.
Scalar $i$ is the order-four determinant-norm twist on $X/C$,
while $-1$ preserves the original two-eigenvalue orbit. This
proves \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-5}. No additional scalar preserves that orbit.
The cyclic Clifford formula therefore gives the two sources.

The source centre has order $2M$ and
\begin{equation}
                         C=SL_2(q^2)\Z(C).                \label{u-spin6_folded_four_cycle_cyclic_upgrade-eq-6}
\end{equation}
Indeed a scalar square root in $C_{2M}$ corrects every
determinant in $C_M$. On $S=SL_2(q^2)$ the two sources
are the two exceptional nonsplit quadratic cuspidal
characters $\chi_\pm$, of degree $(q^2-1)/2$ and
\begin{equation}
                  \chi_\pm(-I)=
                    (-1)^{(q^2+1)/2}=-1.                 \label{u-spin6_folded_four_cycle_cyclic_upgrade-eq-7}
\end{equation}
The scalar character $\vartheta$ on $\Z(C)$ has order four
and $\vartheta(-I)=-1$; it is the restriction of the central
character of $\rho$. Thus
$\lambda_\pm=\chi_\pm\vartheta$ descends across the
common $-I$. Its vector scalar is $-1$ in $G$.
The $\ell$-part of $|C|$ is $M_\ell^2$, that of its
centre is $M_\ell$, and its degree has $\ell$-part
$M_\ell$. This proves central defect. Every ordinary source
character in its block is $\lambda_\pm\xi$ for
$\xi\in\Lin(Q)$; odd central characters extend to $C$
because $Q\cap S=1$.
\end{proof}

\begin{proposition}[Physical source operators and the defining word]\label{result-spin6_folded_four_cycle_cyclic_upgrade-27bd70e3e1}
Both sources in \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-5}, and every odd twist, have a genuine
extension to their actual normalizer--companion inertia.
One can choose the same physical extension map so that the
finite word
\begin{equation}
               w\,\gamma_4^{(1-\epsilon)/2}
                       \widehat F_p^{\,f}=1               \label{u-spin6_folded_four_cycle_cyclic_upgrade-eq-8}
\end{equation}
holds after actual transport. At the untwisted source
$N_{\lambda_\pm}/C=C_2$. All relative signs are retained.
\end{proposition}
\begin{proof}
Let $J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$
in $S$, so $J^2=-I$ and
$\gamma_2|_S=\operatorname{Int}(J)$. Take the genuine
rank-one Gelfand--Graev module with prime-field trace
Whittaker character. The $\chi_+$ multiplicity-one
isotypic space gives an operator $P$ implementing $F_p$
with $P^{2f}=1$. The other exceptional source is obtained
by a nonsquare $GL_2(q^2)$ diagonal conjugator. Its transported
field intertwiner has $2f$-th power a scalar; normalize it
to one. This is a literal correction: if the nonsquare is
$b$ and the correction is
$\operatorname{diag}(b^{(1-p)/2},b^{(p-1)/2})$, its $2f$
product is $-I$, so the required correcting scalar has
$2f$-th power $-1$. This constructs $P$ for the second
branch as well. Since $J$ is prime-field defined,
$P$ commutes with the representation $R(J)$.

Put
\begin{equation}
                       A=iR(J),\qquad A^2=1.              \label{u-spin6_folded_four_cycle_cyclic_upgrade-eq-9}
\end{equation}
The equality uses \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-7}. On the core the literal block-swap
operator is
\begin{equation}
 W=\begin{cases}P^f,&\epsilon=1,\\ AP^f,&\epsilon=-1.
 \end{cases}
 \qquad W^2=1.                                          \label{u-spin6_folded_four_cycle_cyclic_upgrade-eq-10}
\end{equation}
On $\Z(C)$, $w$ acts by exponent $M-1\equiv1\pmod4$.
It fixes $\vartheta$ and inverts its odd twists. Thus both
untwisted sources are $w$-fixed. Give the canonical scalar
line value one on the block-swap symbol; \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-10} gives the
two actual source extensions by either sign of $W$.

Here are the full central-inertia companions. In split type,
$q\equiv1\pmod4$. If $p\equiv1\pmod4$, take
$u=\widehat F_p$ with operator $P$. Its actual relation is
$u^f=w$, and \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-10} gives $P^f=W$. If $p\equiv3\pmod4$,
$f$ is even: take $u=\gamma_4\widehat F_p$ with operator
$AP$. Then
$(AP)^f=A^fP^f=P^f=W$, since $A^2=1$ and $f$ is even.
Both companions commute with $W$. For the other relative sign
replace $W$ by $-W$ and multiply the split companion operator
by a scalar $c$ with $c^f=-1$. Its $f$-th power is then
the new literal $W$ and its $2f$-th power remains one.
Thus the two relative signs each retain the actual period;
one cannot keep the same split companion scalar for both.
In unitary type,
$q\equiv3\pmod4$, $p\equiv3\pmod4$, $f$ odd; the
central-inertia companion is $u=\widehat F_p^2$, with
operator $P^2$, and $u^f=1$. It commutes with $W=AP^f$.
The stabilizing graph--field symbol is represented by
$w u^{(f+1)/2}$ in this actual group. These formulas retain
the unitary graph--field period instead of introducing a
separate field generator with a false order.

In the flat model $\gamma_4$ on the scalar line inverts
$\vartheta$, and $F_p$ raises its parameter to the $p$-th
power. On their stable product these actions cancel where
required. Inducing the scalar line to its two-character
orbit gives literal graph/field permutation operators.
On its inertia the scalar line extends with companion
value one. Equations \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-9}--\eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-10}, with this scalar line,
give the defining-Frobenius operator exactly equal to
$W$; hence \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-8} acts as one. All other periods follow
from $P^{2f}=A^2=W^2=1$ and $[A,P]=1$.

For an odd twist use the same core module and the line
$\vartheta\xi$. Induce that line to its actual orbit in
$\langle w,u\rangle$ and extract its multiplicity-one
isotypic space at its inertia. The companion group just
displayed is cyclic, with its given relation $u^f=w$ or
$u^f=1$. Thus the line, and the full source, extend
genuinely to every inertia, including mixed $w u^j$
which fix $\xi$. This retains every ordinary relative
sign at zero and the single inertia label at nonzero
$\xi$. It is the explicit rank-one specialization of the
actual-$d$-Levi BS source construction, not an arbitrary
cyclic-block parametrization.
\end{proof}

\begin{lemma}[Full regular grading, with the quartic ratio]\label{result-spin6_folded_four_cycle_cyclic_upgrade-5481eb32b3}
The extension map from the preceding proposition has an
actual $NE$-stable $X$-transversal of its two source branches.
Its regular upgrade commutes with every character of
$\widetilde N/N$, including \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-5}, and keeps the same
finite word. For
\begin{equation}
 \widetilde\psi_\xi=\operatorname{Ind}_X^{\widetilde N}
                                      (\rho\xi),          \label{u-spin6_folded_four_cycle_cyclic_upgrade-eq-11}
\end{equation}
the linear selftwist groups are $C_4$ at $\xi=1$ and
$\langle\eta^2\rangle=C_2$ at $\xi\ne1$.
\end{lemma}
\begin{proof}
The core field and inner-graph operators above preserve either
exceptional branch. The actual scalar-inertia companion group
commutes with the effective diagonal $C_4$. Thus every
diagonal translate of a chosen branch is also good, and the
same source transversal is stable under actual $NE$.
This supplies the stable-transversal hypothesis of CS2410
Proposition~2.3 even though the source centre is disconnected.
Induction from $C$ to $X$ carries the strict $X/C$ coset
grading. Its diagonal multiplication implements all linear
characters; actual upper operators transport these grades.
Applying the proposition to this same source map preserves
\eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-8}. In particular it retains the quartic ratio
$\rho^\sigma/\rho=\eta$, whose square is the quadratic
source selftwist; it cannot be replaced by a purely quadratic
relative normalization.

The inertia of $\rho\xi$ in $\widetilde N$ is $X$, since
the $\ell'$ cuspidal factor $\rho^\sigma=\rho\eta$ differs
from $\rho$. Thus \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-11} is irreducible. At zero $\eta$ sends
its inducing character to its $w$-conjugate, giving all four
selftwists. At nonzero $\xi$, conjugation sends the odd tag
to $\xi^{-1}$; an order-four scalar twist cannot absorb this
change. Only $\eta^2$ remains. No other scalar preserves
the underlying two-eigenvalue cuspidal orbit. This proves
the exact assertions for the full quotient, not just its
odd part.
\end{proof}

\begin{lemma}[Canonical normalizer blocks and stabilizers]\label{result-spin6_folded_four_cycle_cyclic_upgrade-82712b07e7}
Let $c_\pm=\bl_C(\lambda_\pm)$. There is one canonical
block $b_\pm$ of $N$ above each $c_\pm$. Its characters are
the two relative signs over $\lambda_\pm$ and the inverse
pairs of nonzero $\lambda_\pm\xi$. Its diagonal stabilizer
is
\begin{equation}
 D=C_4,\qquad J_{b_\pm}=\langle\delta^2\rangle=C_2.
                                                               \label{u-spin6_folded_four_cycle_cyclic_upgrade-eq-12}
\end{equation}
Zero-tag character stabilizers are one; nonzero-tag
character stabilizers are $J_{b_\pm}$. Each $b_\pm$ has
$2+(|Q|-1)/2$ ordinary characters.
\end{lemma}
\begin{proof}
Here $Q\lhd N$, $\C_N(Q)=C$, and $c_\pm$ are
$N$-stable central-defect blocks of $C$. The normal-defect
Brauer-idempotent theorem (Navarro, Theorem~9.21, in its
normalizer/centralizer form) gives the unique block $b_\pm$
above the source idempotent. Equivalently, apply the same
central-defect source-pair covering uniqueness used in the
regular generic construction: its Brauer idempotent at
$Q$ is the prescribed $c_\pm$, and $Q$ is the full defect.
This proves block uniqueness independently of an integral
crossed-product assertion. Ordinary Clifford theory with
the genuine extension and inversion of $Q$ gives the
displayed two zero signs and inverse nonzero pairs.

Regular diagonal conjugation exchanges the two source branches
with orbit two by \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-5}, so the block orbit is two.
The regular characters \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-11} at zero restrict to four
constituents, the two signs over each branch. At nonzero
they restrict to two constituents, one over each branch.
These conclusions follow equally from the selftwist groups
in the preceding lemma. A block-stabilizing square diagonal
swaps the two zero relative signs, as the retained quartic
ratio in \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-5} shows. This explains $H_\psi=1<J_b=2$ at
zero without discarding either sign. At nonzero
$H_\psi=J_b=2$.
\end{proof}

\begin{proposition}[Regular canonical map and the exact certificate]\label{result-spin6_folded_four_cycle_cyclic_upgrade-f1b366c210}
There is a full source-preserving regular map to \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-11}, with
all quotient-linear and actual companion covariance and
the regular block equation. Its nonzero-tag certificate has
global stabilizer equal to the canonical block stabilizer:
\begin{equation}
                         H_\chi=J_B=C_2.                 \label{u-spin6_folded_four_cycle_cyclic_upgrade-eq-13}
\end{equation}
It therefore extends to $\widetilde G_B$, which has index
two in $\widetilde G$; extension to all $\widetilde G$ is
not asserted.
\end{proposition}
\begin{proof}
Every regular character of the canonical cyclic block has
the actual source $\rho\xi$. The original four-eigenvalue
packet has degree four, while the odd eigenvalues have degree
two and are scalar on its two-dimensional $q^2$ source.
Higher odd degree at $\ell=3$ would require natural degree
at least six and cannot occur. Thus these are precisely the
retained original source labels; the connected endoscopic
group is a torus. The ordinary source-degree calculation
also gives central defect directly. Use global/local BR on
this actual regular torus together with Rossi's prime-free
source parametrization for the same $d$-split Levi. Its
regular relative group is one. Define
\begin{equation}
 I^{\widetilde G}_{(\widetilde C,\rho\xi)}(1)
                          \longmapsto\widetilde\psi_\xi. \label{u-spin6_folded_four_cycle_cyclic_upgrade-eq-14}
\end{equation}
The global and local source Brauer subpairs correspond;
source-inertia covering uniqueness and Fong--Reynolds
give the actual regular block equation. The $\ell$-part
of $\widetilde G/G=q+\nu$ is one, so regular restriction
changes neither defect nor height. The source map above
and Rossi's ordinary formulas make \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-14} equivariant under
the actual companions, central values and \emph{all}
linear characters. This is not a map selected merely by
cyclic character counts.

Choose any nonidentity odd tag $u$. The global regular
four-spectrum is
\begin{equation}
       \{\alpha u,-\alpha u,i\alpha u^{-1},
                                      -i\alpha u^{-1}\}.  \label{u-spin6_folded_four_cycle_cyclic_upgrade-eq-15}
\end{equation}
Scalar $-1$ preserves it, and scalar $i$ would exchange
$u$ with $u^{-1}$, which is impossible for a nonidentity
odd tag. The determinant dual scalars have order dividing
$q+\nu$, prime to $\ell$, so no odd scalar can compensate.
Its scalar selftwist group is exactly $C_2$. At zero the
same spectrum has scalar group $C_4$. Clifford restriction
therefore matches precisely \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-12}. The characteristic-$Q$
canonical source Brauer pairs identify the two global
blocks with the two local source branches. There are no
further source fusions, since \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-3} fixes either branch.
Thus $J_B=C_2$ and the nonzero characters satisfy \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-13}.
Their inertia over $G$ is the actual $\widetilde G_B$.
Its quotient over $G$ is cyclic, so their extension is
genuine. This certificate allows the quadratic selftwist
to remain; it does not falsely require irreducible
restriction from $\widetilde G$.
\end{proof}

\begin{theorem}[Full decorated cyclic $\ge_b$ input]\label{result-spin6_folded_four_cycle_cyclic_upgrade-d1d1913ff2}
For either canonical block $B_\pm$ the map \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-14} descends
to an equivariant height-zero map
$\Irr_0(B_\pm)\to\Irr_0(b_\pm)$ with full $\ge_b$ for
the inherited ordinary upper group. It retains both zero
relative signs, every nonzero odd source twist, full regular
linear covariance, the vector and order-four scalar central
characters, and every intermediate Clifford-block equation.
\end{theorem}
\begin{proof}
Global good origins are the type-$A$ ordinary global
construction, valid on all characters; the local origins
and source extension are the explicit operators above
(equivalently the actual-$d$-Levi BS construction).
The central-inertia companion is cyclic and commutes with
$D=C_4$. Thus all diagonal translates of these origins
remain good. Full linear covariance of \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-14} matches their
stabilizers and Clifford semiratios, including the quartic
ratio at zero. The ordinary finite character-triple
criterion gives clauses (i)--(iv); the central values are
those of the same regular source. Choose its zero relative
value from \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-10}. Both signs are included, so no unique
trivial-relative orbit assumption is made.

For clause (v), the certificate \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-13} extends to the full
regular block stabilizer. At any intermediate group between
$G$ and $\widetilde G_B$, every block above the prescribed
$B_\pm$ contains a linear twist of this extension. All
such quotient-linear characters extend across the full
abelian quotient. Gallagher makes each of these covering
blocks invariant. A specified regular covering block
therefore covers at most one of them above $B_\pm$.
The same statement holds on the local side using \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-12}
and the regular local value corresponding to the certificate.

For an arbitrary matched pair $\chi,\psi$, full linear
covariance identifies its full regular inertia as
\begin{equation}
 T=\widetilde G_\chi=G\widetilde N_\psi,
 \qquad\N_T(Q)=\widetilde N_\psi.                         \label{u-spin6_folded_four_cycle_cyclic_upgrade-eq-16}
\end{equation}
The second equality follows by intersection with
$\widetilde N=\N_{\widetilde G}(Q)$ and
$\widetilde N\cap G=N\le\widetilde N_\psi$.
First use
\cite[Lemma~2.3]{A19} at its \emph{full} regular character
inertia $T=\widetilde G_\chi$. The global Clifford block
and the induced local Clifford block cover the same
specified lower block and lie below the same regular
block by \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-14}. The covering uniqueness just proved makes
them equal. Then \cite[Lemma~2.2]{Ruh20} supplies every
lower intermediate equality. At zero $T$ has effective
diagonal stabilizer one while the block stabilizer has
order two; at nonzero they agree. Both cases are included
by the preceding argument. This completes clause (v)
without invoking a blanket whole-$SL_4$ theorem at three
or an arbitrary cyclic-defect bijection.
\end{proof}

\paragraph{Use in the opposite folded order-four product.}
This is the lower whole-group input used in the folded
paired--toral companion construction
when $r=1$, $t=0$, $\delta=w_A=1$ and the folded residual
torus is negative. The source stabilizer and block stabilizer
are both $C_2$ in its scalar $C_4$, while zero relative
characters have smaller stabilizer one. Feed the entire
map, not a chosen source character alone, into the pure
paired factor product and common vector Lang induction.
Its nonzero certificate gives the exact full-block
covering premise; \eqref{u-spin6_folded_four_cycle_cyclic_upgrade-eq-8} is the finite word retained by the
common-period tensor construction.

\endgroup

\subsection{A simultaneous diagram-fixed rational torus model}\label{construction-natural_d4_2_intrinsic_Q_auxiliary}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname Bl\endcsname
\renewcommand{\Bl}{\operatorname{Bl}}
\else
\newcommand{\Bl}{\operatorname{Bl}}
\fi

\paragraph{Hypotheses.}
The finite factor in this construction is
\begin{equation}
 S=\operatorname{Spin}_8^+(2)=\Omega_8^+(2),\qquad
 |S|=2^{12}3^55^27,\qquad \operatorname{Out}(S)=\Gamma=S_3.
 \label{u-natural_d4_2_intrinsic_Q_auxiliary-eq-1}
\end{equation}
These are the natural characteristic-two finite points, not the
exceptional finite universal cover $2^2.S$. A proper algebraic Levi
can contain this physical factor. At $3$ its principal block needs
a map to $\N_S(Q)$, where $Q=C_3^4$ is intrinsic to the Sylow defect
group. A map to the smaller $\N_S(P)$ is insufficient. We construct
the former directly. All diagram subgroups inherited by an ambient
Levi are permitted. There is no nontrivial diagonal or field outer
action on this factor.

\begin{lemma}[A simultaneous diagram-fixed rational torus model]\label{result-natural_d4_2_intrinsic_Q_auxiliary-94bd12ffad}
\label{u-natural_d4_2_intrinsic_Q_auxiliary-model}
One can realize the finite pair $(S,\Gamma)$ with a maximal torus
whose rational group is $Q=C_3^4$ and with
\begin{equation}
 \N_S(Q)=Q\rtimes W(D_4),\qquad
 \N_{S\rtimes\Gamma}(Q)=(Q\rtimes W(D_4))\rtimes\Gamma.
 \label{u-natural_d4_2_intrinsic_Q_auxiliary-eq-2}
\end{equation}
The Weyl-group section in \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-2} is the honest characteristic-two
Tits section and is equivariant for every element of $\Gamma$.
\end{lemma}
\begin{proof}
Start with the split simply connected algebraic group, split torus
$\mathbf T$, and pinned simple roots numbered with outer vertices
$1,3,4$ and central vertex $2$. Put $n_i=n_{\alpha_i}(1)$.
In characteristic two, $n_i^2=h_{\alpha_i}(-1)=1$ and the braid
relations hold without a toral sign. They give a homomorphism
$n:W(D_4)\longrightarrow\N_{\mathbf G}(\mathbf T)$.
For the Coxeter element $c=s_1s_3s_4s_2$, its cube is
$w_0=-1$, so the literal representative is
\begin{equation}
 v=n(w_0)=(n_1n_3n_4n_2)^3.                         \label{u-natural_d4_2_intrinsic_Q_auxiliary-eq-3}
\end{equation}
The three outer rank-one subgroups commute. The symmetric products
$x_1(a)x_3(a)x_4(a)$, their negative-root analogues, and the
central-root subgroups generate the connected split $G_2$ subgroup
fixed by triality. Both generators of the full diagram group fix
these products and the central-root subgroups pointwise. Thus this
connected subgroup is fixed pointwise by $\Gamma$, and contains
$n_1n_3n_4$, $n_2$, and $v$.

Lang's theorem inside this connected, $F_2$-stable subgroup gives
$g$ with $g^{-1}F_2(g)=v$. Here $g$ is fixed by all of $\Gamma$.
Conjugating the split finite group by $g$ gives the rational model
$F'=\operatorname{Int}(v)F_2$ and retains the same literal diagram
group. There is no diagram correction or central cocycle in this
transport. On $\mathbf T$, $F'$ is inversion followed by squaring,
hence $\mathbf T^{F'}=C_3^4$. The section $n(W)$ is $F'$-fixed,
because $v$ is central in this section and $F_2$ fixes it.

At the odd prime $3$, the central two-isogenies identify the
coordinate lattice with four independent coordinates. Every root
$e_i\pm e_j$ restricts nontrivially to $Q$. Consequently
$\C_{\mathbf G}(Q)=\mathbf T$, whence
$\N_S(Q)=\N_S(\mathbf T)$ and \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-2}. In this model the actual
defining-period word is $vF_2=1$ on finite points. It supplies no
additional field outer generator and no scalar in a module.
\end{proof}

\begin{lemma}[The intrinsic base and the actual local block]\label{result-natural_d4_2_intrinsic_Q_auxiliary-9c247ed27c}
\label{u-natural_d4_2_intrinsic_Q_auxiliary-base}
Let $u\in W(D_4)$ cycle three coordinates and fix the fourth.
Then $P=Q\rtimes\langle u\rangle$ is a Sylow $3$-subgroup of
$S$. Every normal abelian subgroup of $P$ is contained in $Q$.
Thus $Q$ is its unique maximal normal abelian subgroup and is
characteristic. For $N=\N_S(Q)$, the principal block $b$ is the
unique block of full $P$-defect, and
\begin{equation}
 \Irr_0(b)=\Irr_{3'}(N),\qquad b^S=B_0(S).           \label{u-natural_d4_2_intrinsic_Q_auxiliary-eq-4}
\end{equation}
\end{lemma}
\begin{proof}
If a normal abelian subgroup contains $a u^j$, $j\ne0$, normality
and abelianness force $(u^j-1)^2Q=0$. On a coordinate vector on
the three-cycle this is
$e_i-2e_{u^ji}+e_{u^{2j}i}\ne0$ in $\mathbb F_3^4$.
This contradiction proves uniqueness. By Lemma \ref{u-natural_d4_2_intrinsic_Q_auxiliary-model},
\begin{equation}
 \C_S(P)=\C_S(Q)^u=Q^u=C_3^2=\Z(P).                \label{u-natural_d4_2_intrinsic_Q_auxiliary-eq-5}
\end{equation}
Brauer's first main theorem gives a unique full-defect block of
$\N_S(P)$ and then of every subgroup containing this normalizer.
In particular it gives the unique such block of $N$, with the
principal maximal pair. A character of $3'$-degree necessarily
has full Sylow defect and height zero, and conversely full-defect
height zero has $3'$-degree. This proves \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-4}.
\end{proof}

\begin{proposition}[The actual source extension and all relative labels]\label{result-natural_d4_2_intrinsic_Q_auxiliary-3c139d927e}
\label{u-natural_d4_2_intrinsic_Q_auxiliary-source}
For every $\theta\in\Irr(Q)$ write
$W_\theta=\operatorname{Stab}_{W(D_4)}(\theta)$ and
$N_\theta=Q\rtimes W_\theta$. The formula
\begin{equation}
 \Lambda(\theta)(q n(w))=\theta(q)\quad(w\in W_\theta)
 \label{u-natural_d4_2_intrinsic_Q_auxiliary-eq-6}
\end{equation}
is an $(N\rtimes\Gamma)$-equivariant extension map on all of
$\Irr(Q)$. The complete Clifford parametrization of $\Irr(N)$ is
\begin{equation}
 \psi_{\theta,\eta}
   =\operatorname{Ind}_{N_\theta}^{N}
           (\Lambda(\theta)\eta),\qquad
 \eta\in\Irr(W_\theta),                             \label{u-natural_d4_2_intrinsic_Q_auxiliary-eq-7}
\end{equation}
with $(\theta,\eta)$ taken up to $W(D_4)$-conjugacy. No relative
label is discarded. The same formula extends $\theta$ by $1$
on its stabilizer in $W(D_4)\rtimes\Gamma$.
\end{proposition}
\begin{proof}
The complement acts by actual conjugation on $Q$. The formula is
multiplicative exactly when it fixes $\theta$. The honest Tits
section and its diagram equivariance prove the equivariance
assertion, with extension ratio identically $1$. Clifford theory
then gives \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-7}, irreducibly and bijectively. In particular, the
induced action on $\eta$ is its actual relative-Weyl-group action;
it has no independently normalized ratio.
\end{proof}

\endgroup

For the exceptional universal cover of $D_4(2)$ see Section~\ref{sec:known-boundaries}.

\subsection{The three orthogonal-pair source classes in rank four}
\label{construction-rank_four_source_root_class}

The diagram projection of a source with residual rank two and moving
rank two is determined by its root-subsystem class. Its character
stabilizer is then computed inside this diagram stabilizer.

\begin{lemma}\label{lem:d4-three-root-classes}
Let $\Phi=\{\pm e_i\pm e_j:1\le i<j\le4\}$ and let
$W=W(D_4)$ be the even signed permutation group. Subsystems of the form
$\{\pm\alpha,\pm\beta\}$ with $(\alpha,\beta)=0$ have exactly
three $W$-orbits. With
\[
 \alpha_1=e_1-e_2,\quad \alpha_2=e_2-e_3,\quad
 \alpha_3=e_3-e_4,\quad \alpha_4=e_3+e_4,
\]
representatives are
\begin{equation}\label{eq:d4-three-root-classes}
 \{\pm\alpha_3,\pm\alpha_4\},\qquad
 \{\pm\alpha_1,\pm\alpha_3\},\qquad
 \{\pm\alpha_1,\pm\alpha_4\}.
\end{equation}
The diagram group $S_3$ acts on these classes as its natural action on
three points. The stabilizer of the first class is the transposition
subgroup interchanging $\alpha_3$ and $\alpha_4$.
\end{lemma}
\begin{proof}
Two orthogonal roots have equal or disjoint support; supports meeting
in one coordinate have inner product $1$ or $-1$. In the equal-support
case the roots are signed versions of $e_i-e_j,e_i+e_j$. Coordinate
permutations give the first representative. An unwanted single sign
change can be paired with a change on an unused coordinate. Thus this
case is one orbit.

In the disjoint-support case orient the two roots and take the product
of their four nonzero coefficients. Reversing either root changes two
signs, so this product $\varepsilon\in\{1,-1\}$ depends only on the
subsystem. An even signed permutation preserves it. Put the two
supports at $\{1,2\}$ and $\{3,4\}$. Two coefficient patterns with
the same product differ by an even coordinate sign change. Each value
therefore gives exactly one orbit. The last two representatives in
\eqref{eq:d4-three-root-classes} have products $1$ and $-1$.
Equal support cannot be carried to disjoint support by a signed
permutation, proving that all three orbits are distinct.

The diagram cycle
$\alpha_1\mapsto\alpha_3\mapsto\alpha_4\mapsto\alpha_1$
cycles the displayed classes. The diagram transposition exchanging
$\alpha_3,\alpha_4$ fixes the first class and exchanges the other two.
This proves the asserted action and stabilizer.
\end{proof}

\begin{lemma}[Pinned triality and finite-word transport]
\label{lem:d4-independent-triality-transport}
Let $\mathbf G$ be simply connected of type $D_4$, with the
simple roots of Lemma~\ref{lem:d4-three-root-classes} and a
Chevalley pinning. The pinned diagram cycle
$\tau:\alpha_1\mapsto\alpha_3\mapsto\alpha_4\mapsto\alpha_1$,
fixing $\alpha_2$, acts on the coordinate root space by
\begin{equation}\label{eq:d4-independent-triality-matrix}
 T=\frac12\begin{pmatrix}
 1&1&1&1\\
 1&1&-1&-1\\
 1&-1&1&-1\\
 -1&1&1&-1
 \end{pmatrix}.
\end{equation}
It preserves the root and weight lattices and the Cartan
form, and is an actual algebraic automorphism commuting
with the pinned $F_q$ and $F_p$.

For $\nu\in\{1,-1\}$ put
\[
 a_1=e_1-\nu e_3,\quad a_2=e_2-\nu e_4,
 \qquad b_1=e_1+\nu e_3,\quad b_2=e_2+\nu e_4.
\]
The exact images of these core and perpendicular root pairs are
\begin{equation}\label{eq:d4-independent-folded-pair-images}
\begin{array}{c|c|c}
 \nu&\tau\{a_1,a_2\}&\tau\{b_1,b_2\}\\\hline
 1&\{e_2-e_4,e_2+e_4\}&\{e_1+e_3,e_1-e_3\}\\
 -1&\{e_1+e_3,e_1-e_3\}&\{e_2-e_4,e_2+e_4\}.
\end{array}
\end{equation}
Thus triality identifies their physical paired-root
decompositions with an equal-support residual $D_2$ and
two perpendicular toral coordinates. For the other folded
pair $\{e_1-\nu e_2,e_3+e_4\}$, use $\tau^2$ at $\nu=1$
and $\tau$ at $\nu=-1$; its respective core images are
$\{e_3+e_4,e_3-e_4\}$ and $\{e_1+e_2,e_1-e_2\}$.
The perpendicular images are
$\{e_1+e_2,e_1-e_2\}$ and $\{e_3-e_4,e_3+e_4\}$,
respectively.

In the uniform quarter frame the core pair
$\{e_1+e_2,e_3+e_4\}$ maps under $\tau$ to
$\{e_1+e_2,e_1-e_2\}$, and the perpendicular pair
$\{e_1-e_2,e_3-e_4\}$ maps to
$\{e_3-e_4,e_3+e_4\}$. If $w_{12,34}=(12)(34)$,
the signed Frobenius action $-\nu w_{12,34}$ satisfies
\begin{equation}\label{eq:d4-independent-quarter-frobenius}
 T(-\nu w_{12,34})T^{-1}
        =-\nu\operatorname{diag}(1,1,-1,-1).
\end{equation}

All these transports carry the actual finite central
elements, root-normalizer lifts, graph operators, and
field words. They require no local extension or
block-correspondence input.
\end{lemma}
\begin{proof}
Direct subtraction of columns in
\eqref{eq:d4-independent-triality-matrix} gives
$T\alpha_1=\alpha_3$, $T\alpha_3=\alpha_4$,
$T\alpha_4=\alpha_1$, and $T\alpha_2=\alpha_2$.
These vectors form a basis of the root space. Their
Gram matrix is unchanged, so $T$ is orthogonal and
preserves the Cartan form. The root lattice is generated
by these simple roots, hence is preserved; its dual
weight lattice is preserved as well. Applying the
permutation of simple roots three times gives $T^3=1$.
The pinned diagram automorphism exists on the simply
connected root datum: it permutes the simple root
homomorphisms with the same parameter, and the
Chevalley presentation preserves their Cartan and
commutator relations. This yields the actual algebraic
$\tau$, as in the pinned automorphism convention of
\cite[Section 2.C]{CS26}. Its root parameters are
defined over the prime field, so it commutes with
$F_q$ and $F_p$.

Applying the displayed matrix to $a_1,a_2,b_1,b_2$
gives \eqref{eq:d4-independent-folded-pair-images}.
The second folded pair uses the same column calculation.
For the quarter pair, $e_1+e_2$ is the highest root and
is fixed by the outer node cycle, while $e_3+e_4=
\alpha_4$ maps to $\alpha_1=e_1-e_2$.
Its perpendicular roots are $\alpha_1,\alpha_3$,
with images $\alpha_3,\alpha_4$. The $+1$ and $-1$
eigenspaces of $w_{12,34}$ are therefore carried to
the coordinate planes on $1,2$ and $3,4$. This proves
\eqref{eq:d4-independent-quarter-frobenius}.
Likewise, for $w_{13,24}=(13)(24)$,
\[
 Tw_{13,24}T^{-1}=\operatorname{diag}(1,-1,1,-1).
\]
On the core plane in the first row of
\eqref{eq:d4-independent-folded-pair-images} this is
the common minus action; in the second row it is the
identity. Both are inner Weyl actions in that $D_2$.
Thus their rational core factors are $SL_2(q)^2$;
their moving tori have order $q-\nu$. This is a
root/Frobenius statement and does not use a character
extension.

For a root $a$ put $z_a=h_a(-1)$. Coroot functoriality
gives $\tau(z_a)=z_{\tau a}$. The product of the center
involutions of two same-support perpendicular $A_1$
factors is the vector kernel of their Spin-four packet:
both involutions have the same image on its vector
space, and their product is the nonidentity kernel
element. Consequently the core product
$c=z_{a_1}z_{a_2}$ in each paired frame maps to the
new vector kernel. A tensor core with equal center
scalars $\kappa\in\{1,-1\}$ has $c$-scalar
$\kappa^2=1$, so its transported scalar on this new
kernel is one. The old vector kernel is also
transported literally and need not equal the new one.
Perpendicular torus characters are carried by pullback
along the same map, so distinct quadratic and trivial
entries are retained.

More generally, let $v$ be any actual root-normalizer
word and let $F=\operatorname{Int}(v)F_q$. Then
\[
 \tau F\tau^{-1}=\operatorname{Int}(\tau(v))F_q.
\]
The same identity applies to a transported defining
graph factor if present. In particular the lift of a
Weyl element is $\tau(v)$, including every toral
coefficient in its word. An independently chosen
Chevalley lift with the same Weyl image is not used.
All identities involving $v$, central elements, and
an actual graph operator follow by applying $\tau$
to those identities. The field word
$v\widehat F_p^f$ becomes $\tau(v)\widehat F_p^f$,
since $\tau$ commutes with $F_p$.

If a subsequent rational-model change is conjugation
by $l$, its field operator is
$\operatorname{Int}(c_j)F_p^j$, with
\[
 c_j=lF_p^j(l)^{-1},\qquad
 c_{j+k}=c_jF_p^j(c_k).
\]
Thus its existing defining period and its graph
commutators are transported by that same conjugation.
The action on a representation, character, or Brauer
pair is then the ordinary pullback under this actual
finite-group isomorphism. This proves the finite-word
claim without constructing any such representation
or invoking its extendibility.
\end{proof}

\begin{lemma}\label{lem:d4-levi-class-conjugacy}
Levis containing a common maximal torus whose derived root systems
belong to different classes in \eqref{eq:d4-three-root-classes} are not
conjugate in $\mathbf G$. Regular diagonal conjugation does not merge
their algebraic conjugacy classes.
\end{lemma}
\begin{proof}
If $x\mathbf Lx^{-1}=\mathbf L'$, the maximal tori
$x\mathbf T x^{-1}$ and $\mathbf T$ of the connected group
$\mathbf L'$ are conjugate inside $\mathbf L'$. After that correction
$x$ normalizes $\mathbf T$, so its Weyl element would carry one
derived root system to the other, contradicting
Lemma~\ref{lem:d4-three-root-classes}.
Over the algebraic closure a regular embedding satisfies
$\widetilde{\mathbf G}=\mathbf G Z(\widetilde{\mathbf G})$.
Its conjugation on $\mathbf G$ is algebraically inner. The same
nonconjugacy conclusion therefore holds after regular diagonal
conjugation.
\end{proof}

\begin{proposition}\label{prop:d4-two-two-source-projection}
Let $F$ define an ordinary split or twisted $D_4$ group. Suppose a
canonical all-toral source $\mathbf L=C_{\mathbf G}(\mathbf S)$ has
two zero coordinates and two independent moving coordinates, with
positive one-cycles at $d=1$ or negative one-cycles at $d=2$.
Assume the canonical source pair is unique up to rational conjugacy,
as in \cite[Proposition 2.1.7]{Eng13}. The stabilizer of its regular
diagonal block orbit has diagram projection contained in a conjugate
of $C_2\le S_3$. This holds for every diagonal block stabilizer.
\end{proposition}
\begin{proof}
The roots vanishing on $\mathbf S$ are precisely the roots
$\pm e_i\pm e_j$ on the two zero coordinates. Independence of the
moving torus weights excludes both the roots on moving coordinates
and those joining a moving coordinate to a zero coordinate. Thus the
derived root system has equal support, the first class in
\eqref{eq:d4-three-root-classes}. This is an algebraic torus calculation
and does not use eigenvalue coincidences of individual finite elements.

An automorphism preserving the diagonal orbit of the block sends its
unique canonical source to a diagonal conjugate source. It therefore
preserves the algebraic conjugacy class of $\mathbf L$. Field actions
preserve the root-class labels; torus restoration and diagonal
corrections are algebraically inner. By
Lemma~\ref{lem:d4-levi-class-conjugacy} none of these corrections can
restore a class moved by a triality three-cycle. Its diagram projection
is consequently in the class stabilizer $C_2$.
Different rational forms can only reduce this stabilizer, because
rational conjugacy implies algebraic conjugacy. In twisted type the
defining diagram action is already the corresponding transposition.
The argument precedes the refinement by any diagonal character or
block stabilizer, proving the assertion for all of them.
\end{proof}

\chapter{Paired sources and blockwise correspondences}\label{mem:pairs}

\section{Paired and folded finite source modules}\label{sec:chapter-8}

\subsection{Actual determinant-one lifts and the full torus}\label{construction-actual_regular_type_a_torus_module_transport}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi

\paragraph{Hypotheses.}
Write $\mathbf R=\widetilde{\mathbf K}$ for the \emph{actual}
positive-coordinate Levi of the given Spin regular embedding,
and $R=\mathbf R^F$.  Its derived subgroup is the injected
$\mathbf S=\SL_m$, and $Z=\Z(\mathbf R)$ is connected.
The latter follows from the root datum: the root lattice is
primitive in the ambient character lattice for a connected-center
group, and the simple-root subset defining a Levi is primitive
in that root lattice.  The derived subgroup remains simply
connected.  Here $m=ew$, $e=2\delta$ is even, and the effective
type-$A$ sign is $\epsilon=\epsilon_A=\pm1$.
Let $\mathsf S$ be the physical Sylow torus and
\begin{equation}
 T=C_{\mathbf R}(\mathsf S)^F,
 \qquad N_A=N_{\mathbf R^F}(\mathsf S).
                                                               \label{u-actual_regular_type_a_torus_module_transport-eq-K1}
\end{equation}
The algebraic centralizer is a maximal torus.  Its derived
intersection $\mathbf T_S$ is connected; write
$T_S=\mathbf T_S^F$.  In the negative effective
sign the physical cyclotomic index is $d=e$ for $4\mid e$
and $d=e/2$ for $e\equiv2\pmod4$, since
$\Phi_e(-q)=\Phi_d(q)$.  Thus $\mathsf S$ is the actual
regular Sylow $d$-torus; the effective cycle length remains $e$.

This construction supplies the finite torus input used in
Section~\ref{construction-paired_moving_regular_transfer} and
Section~\ref{construction-pure_paired_uniform_morita_source_primitive}.
It does not identify $R$ with $\GL_m^\epsilon(q)$.
In particular it neither deletes the $\mu_m$ centre of
$\SL_m$ nor assumes that a rational central-product image
equals all rational points.  Every original character
$\Xi\in\Lin(T)$ is retained literally.

\paragraph{The inherited determinant-root fibre.}
Before adding the ambient regular center, the positive-coordinate
Spin Levi is
\begin{equation}
 \mathbf K_{\det}=
 \{(A,z):A\in GL_m,\ z^2=\det A\}.
                                                               \label{u-actual_regular_type_a_torus_module_transport-eq-K2}
\end{equation}
The standard $\SL_m$ embeds as $(A,1)$, without a quotient
kernel.  Multiplication gives a central isogeny
$\mathbf K_{\det}\times\Z(\widetilde{\mathbf G})
\longrightarrow\mathbf R$ whose kernel is the actual
$\Z(\mathbf G)\cong V_4$.  The finite fixed-point group
contains its full central Lang cosets.  Formula \eqref{u-actual_regular_type_a_torus_module_transport-eq-K2} is
used to identify the inherited geometry and its finite
loops, not to replace $R$ by
$\mathbf K_{\det}^F\Z(\widetilde{\mathbf G})^F$.
The source-module construction below takes place on $T$
and $N_A$ themselves, including those missing product-image
cosets.  The whole $m$-primary center remains in $\mathbf S$.

\begin{lemma}[Actual determinant-one lifts and the full torus]\label{result-actual_regular_type_a_torus_module_transport-f6602a109d}
\label{u-actual_regular_type_a_torus_module_transport-V}
In an adapted frame put
$F=\operatorname{Int}(v)F_1$ on $\mathbf S$, where
$F_1=\gamma_0^{(1-\epsilon)/2}F_q$ and
$\gamma_0(A)=A^{-T}$.  On the actual center use its
inherited Frobenius.  There are determinant-one signed
orthogonal cycle matrices $v_i\in\mathbf S$, with
\begin{equation}
 v_i^e=-I_e\text{ on packet }i,\quad
 v_i^{2e}=1,\quad\det v_i=1,\quad
 F_p(v_i)=\gamma_0(v_i)=v_i,
 \qquad v=\prod_i v_i.                                  \label{u-actual_regular_type_a_torus_module_transport-eq-K3}
\end{equation}
Together with equal-packet place permutations they give
\begin{equation}
 V\cong C_{2e}\wr\mathfrak S_w\ \leq\mathbf S^F,
 \quad H=V\cap T=\langle v_i^e\rangle\cong C_2^w,
 \quad N_A=TV,
 \quad N_A/T\cong C_e\wr\mathfrak S_w.                  \label{u-actual_regular_type_a_torus_module_transport-eq-K4}
\end{equation}
These equalities hold for both effective signs and include
every rational central Lang coset of $R$.
\end{lemma}
\begin{proof}
Take the standard signed cyclic shift on each $e$-space,
with its final entry $-1$.  Its determinant is
$(-1)^{e-1}(-1)=1$, its $e$-th power is $-I_e$, and it
is orthogonal.  Equal-packet permutations have determinant
$(-1)^e=1$.  Thus all these matrices lie in the
\emph{injected} $\SL_m$ and are fixed by raw inverse
transpose as well as the prime field.  The product $v$
is central in this monomial group, so all of $V$ is
fixed by $\operatorname{Int}(v)F_1$ for either sign.

The actual maximal torus is $F$-stable, with its derived
coordinate action given by the $w$ cycles of length $e$.
The normalizer component quotient is the centralizer of
that cycle action in the type-$A$ Weyl group, namely
$C_e\wr\mathfrak S_w$.  All its generators are lifted
by \eqref{u-actual_regular_type_a_torus_module_transport-eq-K3}.  Alternatively the exact normalizer sequence
has connected kernel the full algebraic torus; Lang's
theorem makes its rational map onto this entire fixed
component quotient surjective.  An arbitrary normalizer
therefore differs from a displayed lift by an element
of $T$, proving $N_A=TV$.

The action of $V$ on the torus has kernel exactly the
independent half-period rotations $v_i^e$.  In the
injected derived group they are independent block minus
identities, even though their product is the central
scalar $-I_m$.  Neither that scalar nor a packet minus
identity has been divided out.  A scalar of odd order
in $\mu_m$ is not in this signed matrix group, and
remains in $T_S$.  Thus $V\cap T=H$ exactly.  Adding
the inherited center changes the rational torus $T$,
not $V$ or its kernel; all Lang cosets lie in that
full torus by its connected-kernel sequence.
\end{proof}

\begin{lemma}[The exact finite source extension on $R$]\label{result-actual_regular_type_a_torus_module_transport-da64d952ec}
\label{u-actual_regular_type_a_torus_module_transport-finite}
For every original $\Xi\in\Lin(T)$ let
$\kappa=\Xi|_H$.  Choose $\zeta_+=1$ and
$\zeta_-=\exp(\pi i/e)$, so $\zeta_\pm^e=\pm1$.
On $V_\kappa$ assign $v_i$ the scalar
$\zeta_{\kappa(v_i^e)}$ and each permutation preserving
the two $\kappa$-color sets the scalar $1$.
This gives a genuine linear extension $\theta_\kappa$
of $\kappa$.  The formula
\begin{equation}
 \Lambda_A(\Xi)(tv)=\Xi(t)\theta_\kappa(v),
 \quad t\in T,\ v\in V_\Xi,
 \quad (N_A)_\Xi=TV_\Xi                             \label{u-actual_regular_type_a_torus_module_transport-eq-K5}
\end{equation}
is a genuine extension of $\Xi$ on its actual inertia.
It is $N_A$-equivariant and has exact covariance
\begin{equation}
 \Lambda_A(\Xi\rho)=\Lambda_A(\Xi)\rho
 \qquad\bigl(\rho\in\Lin(R/\mathbf S^F)\bigr).         \label{u-actual_regular_type_a_torus_module_transport-eq-K6}
\end{equation}
Thus it includes every required regular quotient-linear
character, including those of even order.
\end{lemma}
\begin{proof}
The rotations commute, have order $2e$, and the
permutation inertia only permutes coordinates with
the same chosen scalar.  This proves that
$\theta_\kappa$ is a linear character of the full
wreath inertia, rather than just its rotation subgroup.
Since $V_\Xi\leq V_\kappa$, the two characters in
\eqref{u-actual_regular_type_a_torus_module_transport-eq-K5} have the same restriction to $T\cap V_\Xi=H$.
The $V_\Xi$-invariance of $\Xi$ makes the product
formula multiplicative; its independence of the
decomposition follows from that common restriction.

Conjugating by a place permutation permutes the color
coordinates and the same chosen roots; rotation
conjugation leaves the phase character unchanged.
Conjugation by $t\in T$ is inner on the inertia group,
so its resulting linear character is unchanged.  This
gives $N_A$-equivariance.  A quotient-linear character
$\rho$ is trivial on every element of
$V\leq\mathbf S^F$, not merely on $H$.
It is invariant under normalizer conjugation, leaves
$\kappa$ and $V_\Xi$ unchanged, and the phase in
\eqref{u-actual_regular_type_a_torus_module_transport-eq-K5} is literally the same $\theta_\kappa$.
This proves the operator as well as character
covariance \eqref{u-actual_regular_type_a_torus_module_transport-eq-K6}.  No parity restriction on $\rho$
or on $m$-primary toral characters is involved.
\end{proof}

\begin{lemma}[Returning companions and the toral correction]\label{result-actual_regular_type_a_torus_module_transport-9ac65cad51}
\label{u-actual_regular_type_a_torus_module_transport-companions}
Let $y$ be an actual ordinary field companion after
the paired-source chamber correction, preserving $\mathbf R$
and $\mathsf S$.  Let its derived outer action be
$\gamma_0^aF_p^j$.  There is an automorphism $\beta$
of the \emph{actual} $R$, acting this way on
$\mathbf S^F$ and by $y$ on $Z^F$, and there is
$n\in N_A$ such that
\begin{equation}
             y=\operatorname{Int}(n)\beta.
                                                               \label{u-actual_regular_type_a_torus_module_transport-eq-K7}
\end{equation}
The automorphism $\beta$ fixes $V$ pointwise.  If
$n=tv_0$, the toral change of a displayed lift is
\begin{equation}
 y(u)=d_u v_0uv_0^{-1},\qquad
 d_u=[t,v_0uv_0^{-1}]\in T_S\quad(u\in V).               \label{u-actual_regular_type_a_torus_module_transport-eq-K8}
\end{equation}
Its value is $1$ under the corresponding torus character
whenever the displayed lift belongs to that character's
inertia.  Consequently \eqref{u-actual_regular_type_a_torus_module_transport-eq-K5} is equivariant for the full
actual $y$, including its inverse-Levi chamber and toral
Lang corrections.
\end{lemma}
\begin{proof}
As an algebraic group
$\mathbf R=(\mathbf S\times Z)/\mu_m$, with the
\emph{full} diagonal $\mu_m$.  The actions of $y$ on
the shared $\mu_m$ from its derived and central sides
agree.  Thus the prescription $\gamma_0^aF_p^j$ on
$\mathbf S$ and $y|_Z$ on $Z$ descends through that
existing central product and defines $\beta$.
It commutes with the adapted Frobenius: on $\mathbf S$
both raw inverse transpose and $F_p$ fix $v$ in \eqref{u-actual_regular_type_a_torus_module_transport-eq-K3},
and on $Z$ this is the actual commuting central action.
It preserves $\mathsf S$ and fixes $V$ pointwise.

The automorphism $y\beta^{-1}$ is trivial on $Z$ and
inner on $\mathbf S$.  It is therefore conjugation
by an $F$-fixed element of the actual adjoint group
$\mathbf R/Z$.  The map
$R\longrightarrow(\mathbf R/Z)^F$ is onto because
$Z$ is connected.  Choose its rational lift $n\in R$.
Since $y$ and $\beta$ preserve the source, this lift
normalizes $\mathsf S$, so $n\in N_A$.  This use of
Lang is the full actual center, not a discarded
$\mu_m$ kernel or a product-image approximation.
Equation \eqref{u-actual_regular_type_a_torus_module_transport-eq-K4} then gives $n=tv_0$.

Conjugation on an element of $\mathbf S$ by $t$ has
its commutator in $\mathbf S$; \eqref{u-actual_regular_type_a_torus_module_transport-eq-K8} is therefore in
$T_S$ and is an equality in the injected derived
group.  If $u'=v_0uv_0^{-1}$ fixes a torus character
$\Xi'$, then
$\Xi'([t,u'])=\Xi'(t)/\Xi'(t^{u'^{-1}})=1$.
This evaluates the chamber correction on the actual
inertia, without silently setting its toral element
equal to one.  The remaining place conjugation sends
$\theta_\kappa$ to the character with the permuted
color tuple.  Since $\beta$ fixes $H,V$, it leaves
the chosen roots unchanged.  Hence \eqref{u-actual_regular_type_a_torus_module_transport-eq-K5} has exact
$y$ covariance.  Every $\rho$ in \eqref{u-actual_regular_type_a_torus_module_transport-eq-K6} also kills
$d_u\in\mathbf S^F$, so this argument retains all
linear-twist covariance equations.
\end{proof}

\paragraph{The literal inverse-Levi coefficient.}
Orient each signed cycle so $v_i u_j=u_{j+1}$ and
$v_i u_{e-1}=-u_0$.  With the root convention
$x_{e_j+e_{j+\delta}}(t)$ acting from the negative
weight space by $E_{j,-(j+\delta)}-E_{j+\delta,-j}$,
its Tits representative sends
$u_j\mapsto-v_{j+\delta}$ and
$u_{j+\delta}\mapsto v_j$.  Consequently
\begin{equation}
 \begin{gathered}
 r_{\rm all}|_{\mathbf K_{\det}}:
        (A,z)\longmapsto(B A^{-T}B^{-1},z^{-1}),\\
 B|_{\langle u_j,u_{j+\delta}\rangle}
        =\begin{pmatrix}0&1\\-1&0\end{pmatrix},
 \qquad B=\prod_i v_i^{-\delta}\in Z(V),\\
 \det B=1,\quad B^2=-I_m,\quad F_p(B)=\gamma_0(B)=B,\\
 r_{\rm all}^{\,2}=(-I_m,(-1)^{m/2}),\quad
 B^2=(-I_m,1),\quad
 a=B^{-1}r_{\rm all},\quad a^2=k^{m/2},
 \qquad k=(I,-1).                                     \label{u-actual_regular_type_a_torus_module_transport-eq-K8a}
 \end{gathered}
\end{equation}
The exponent is checked on both halfway basis vectors:
$v_i^{-\delta}u_j=-u_{j+\delta}$ and
$v_i^{-\delta}u_{j+\delta}=u_j$.
Using the opposite uniform cycle orientation changes
the exponent by the corresponding packet $v_i^e$;
the same choice on all packets still lies in $Z(V)$.
The square of each paired-root Tits element is
$h_{e_j+e_{j+\delta}}(-1)$, with determinant-root
coordinates $(-I_2,-1)$ on its pair.  Their product
gives the square in \eqref{u-actual_regular_type_a_torus_module_transport-eq-K8a}, including its vector-kernel
factor; it is not replaced by a formal graph square.
Thus $r_{\rm all}$ fixes $V$ \emph{literally}, since
raw $\gamma_0$ fixes $V$ and $B$ is central in $V$.
Any rational Lang correction to this representative
is retained by \eqref{u-actual_regular_type_a_torus_module_transport-eq-K7}--\eqref{u-actual_regular_type_a_torus_module_transport-eq-K8} on the full torus.  The
matrix of the uncorrected or corrected lift's actual
square is evaluated in the original module in the
external period construction below.

\paragraph{Literal external periods.}
For a companion quotient of order $r$ or $2r$, keep
its final actual relation $y^r=x$ (or $y^{2r}=x$)
with $x\in N_A$.  On a $y$-invariant source extension
choose an intertwiner and normalize its power to
the existing matrix $\Lambda_A(\Xi)(x)$.
Alternatively use the actual free presentation
$k_0=v\widehat F_1$ of
Section~\ref{construction-norm_packet_whittaker_normalizers}, with
external tag order divisible by all actual factor
periods and $2f\operatorname{ord}(v)$.
The subgroup $\langle k_0\rangle$ projects injectively
to the abelian external group; its scalar inverse
extends from that cyclic image to the external
inertia.  This kills exactly $k_0$, leaving the
finite $T,V$ matrices unchanged.  The construction
includes all inherited central characters and
common rational fibre sectors.  Formula \eqref{u-actual_regular_type_a_torus_module_transport-eq-K6} proves
full $\Lin(R/\mathbf S^F)$ covariance of the
\emph{finite} extension map.  Individual upper
extensions retain their actual loop after scalar
normalization, but no multiplicative all-linear
choice of those upper normalizations is asserted
when a twisting character has $\rho(x)\ne1$.
For the pure primitive's required
$\Lin(\widetilde G^F/G^F)$ family, the final word
$x$ lies in the ordinary $G^F$, so $\rho(x)=1$.
Alternatively simultaneous left/right BR transport
has equal quotient degree on that word.  In these
scopes the strict quotient grading and
polynomial normalization of
Section~\ref{construction-paired_moving_coherent_family} apply:
$C_0=T_y^rD_x^{-1}$ commutes with the finite actions
and all $M_\rho$, so its polynomial root changes no
linear covariance equation.  A pinned versus raw
graph is converted by the finite determinant-one
Lang and central-isotypic operator construction in
Section~\ref{construction-pinned_raw_type_a_finite_module_transport};
its central power is evaluated, not suppressed.

\begin{lemma}[An independent common-center transport retaining $\mu_m$]\label{result-actual_regular_type_a_torus_module_transport-d622b738ef}
\label{u-actual_regular_type_a_torus_module_transport-pushout}
Let $i:\mu_m\hookrightarrow Z$ be the actual derived
center embedding, and form
\begin{equation}
\begin{aligned}
 Z_M&=(Z\times\mathbf G_m)/
       \{(i(\zeta),\zeta^{-1}):\zeta\in\mu_m\},\\
 \mathbf M&=(\SL_m\times Z_M)/\Delta\mu_m,\\
 \Delta\mu_m&=\{(\zeta,[i(\zeta^{-1}),1]):\zeta\in\mu_m\}.
\end{aligned}      \label{u-actual_regular_type_a_torus_module_transport-eq-K9}
\end{equation}
The actual $\mathbf R$ and standard
$\mathbf Y=\GL_m$ inject into $\mathbf M$ with the
same injected derived group.  All centers are
connected, and Frobenius on the added $\mathbf G_m$
is the effective signed $q$-action.  On finite points
and torus normalizers,
\begin{equation}
 M=RZ_M^F=Y^FZ_M^F,
 \quad N_M(\mathsf S)=N_A Z_M^F=N_Y(\mathsf S)Z_M^F,
 \quad T_M=TZ_M^F=T_YZ_M^F.                            \label{u-actual_regular_type_a_torus_module_transport-eq-K10}
\end{equation}
Thus a standard torus module, extended by a common
central character and restricted to $N_A$, is the
actual module \eqref{u-actual_regular_type_a_torus_module_transport-eq-K5}.  Its relative group, label $1$,
every $\eta$, and all linear twists are unchanged.
\end{lemma}
\begin{proof}
The maps $Z\to Z_M$ and $\mathbf G_m\to Z_M$ are
injective: a relation with one coordinate equal to
one forces $\zeta=1$.  The two central-product maps
in \eqref{u-actual_regular_type_a_torus_module_transport-eq-K9} consequently induce injections of
$(\SL_m\times Z)/\Delta\mu_m=\mathbf R$ and
$(\SL_m\times\mathbf G_m)/\Delta\mu_m=\mathbf Y$.
No quotient of $\mathbf S$ is taken.  Frobenius
preserves \eqref{u-actual_regular_type_a_torus_module_transport-eq-K9}, since its two actions on $\mu_m$
agree.  The actual companion action extends by the
same signed $p^j$ action on the new scalar factor;
inner-diagonal actions act trivially there.

The maps $Z_M\to\mathbf M/\mathbf R$ and
$Z_M\to\mathbf M/\mathbf Y$ have connected kernels
$Z$ and $\Z(\mathbf Y)$, respectively.  Lang's
theorem makes their maps on finite points onto.
This proves the first equality of \eqref{u-actual_regular_type_a_torus_module_transport-eq-K10} for
\emph{all} rational points, including every central
$H^1$ fibre.  Central factors commute with the
source, which gives the other equalities.  In
particular $N_A\cap Z_M^F=Z^F$, and the analogous
standard intersection is $\Z(\mathbf Y)^F$.
Here $N_Y(\mathsf S)$ denotes the subgroup of $Y^F$
normalizing the common source inside $\mathbf M$.
If the original source has a central $R$ part outside
$\mathbf Y$, this part is fixed by all conjugation
and can be omitted for the standard source domain.
The corresponding standard Sylow source has the same
adjoint image and regular derived Weyl domain;
$T_Y$ means its maximal torus centralizer.  Thus \eqref{u-actual_regular_type_a_torus_module_transport-eq-K10}
does not assume that every original central source
coordinate is a coordinate of $GL_m$.

Given the original $\Xi$, extend its character
on $Z^F$ to any $\nu\in\Lin(Z_M^F)$; finite
abelian character extension always permits this.
Then $\Xi_M(tz)=\Xi(t)\nu(z)$ is a character of
$T_M$ and restricts to $\Xi_Y$ on $T_Y$.
The standard finite extension has exactly the
same $H$ value and $V$ phases as \eqref{u-actual_regular_type_a_torus_module_transport-eq-K5}, since $V$
is in the common injected derived group.  Extend
it centrally by $\nu$ and restrict it to
$(N_A)_\Xi$.  Equations \eqref{u-actual_regular_type_a_torus_module_transport-eq-K4} and \eqref{u-actual_regular_type_a_torus_module_transport-eq-K5} show this
is precisely $\Lambda_A(\Xi)$, not a different
relative-label extension.

Two choices of $\nu$ differ by a character of
$M/R$, because $M=RZ_M^F$.  Full standard
quotient-linear covariance makes their extended
modules differ by that character, which is
trivial on $R$ and $N_A$.  This proves independence
of the auxiliary choice.  Conversely every
$\rho\in\Lin(R/\mathbf S^F)$ extends to the
finite abelian group $M/\mathbf S^F$; its restriction
to $Y$ is a standard quotient-linear character.
This proves all-linear covariance including even
characters, without extracting their squares.

For every relative $\eta$, the central extension
of $\operatorname{Ind}_{(N_Y)_{\Xi_Y}}^{N_Y}
(\Lambda_Y(\Xi_Y)\eta)$ restricts irreducibly
to $N_A$: an invariant subspace for $N_A$ is
invariant for $N_AZ_M^F=N_M$, since $Z_M^F$
acts by scalars.  The relative quotients on
the three groups are identical by \eqref{u-actual_regular_type_a_torus_module_transport-eq-K10}.
The same applies to the global generic characters.
For Deligne--Lusztig induction this is the
identity
\begin{equation}
 R_{T_M}^{\mathbf M}(\Xi_M)(yz)
       =\nu(z)R_{T_Y}^{\mathbf Y}(\Xi_Y)(y),             \label{u-actual_regular_type_a_torus_module_transport-eq-K11}
\end{equation}
and its version on $R$.  The flag and unipotent
groups are the same derived ones; central
translation only adds the displayed scalar.
Thus generic source and relative labels are
retained literally.  This supplies an independent
transport check, rather than appealing to a
routine change of regular embedding.
\end{proof}

\begin{theorem}[The actual generic type-$A$ input]\label{result-actual_regular_type_a_torus_module_transport-fa14d7cace}
The regular torus construction on the actual $R$
has its $\Lin(R/\mathbf S^F)$ and actual-companion
equivariance, all relative $\eta$, the same torus
character $\Xi$, canonical label $1$, central
scalars and actual field words.  It supplies the
individual source module used in
Section~\ref{construction-pure_paired_uniform_morita_source_primitive} and the
uniform pure source primitive, at every odd
$\ell$, including $\ell\mid m$.
\end{theorem}
\begin{proof}
Lemmas~\ref{u-actual_regular_type_a_torus_module_transport-V}--\ref{u-actual_regular_type_a_torus_module_transport-companions} prove the actual
full finite torus extension map, and the external
period paragraph proves its genuine word scope.
For the generic global/local character map one
can transport the complete standard type-$A$
parameter construction through \eqref{u-actual_regular_type_a_torus_module_transport-eq-K9}--\eqref{u-actual_regular_type_a_torus_module_transport-eq-K11}.
Equivalently reproduce the regular-number proof
of \cite[Proposition~4.14(a)]{CS26}, directly
on the actual connected-center $R$.  Its used
ingredients are the full equivariant torus map,
duality between \emph{the actual} $T$ and its
dual torus, the type-$A$ unipotent generalized
Harish--Chandra pair parametrization $(s,\eta)$,
and Clifford's torus-inertia parametrization.
The source is regular, and semisimple dual
centralizers are connected with type-$A$ root
factors, because $Z$ is connected.  The proof
identifies the same finite relative group on
the two sides and includes every $\eta$ before
height-zero retention.  It does not need an
additional maximal-extendibility assertion for
the whole simply connected normalizer under
its regular cover to perform this part (a)
parameter construction.

The standard finite inputs are
\cite[Propositions~5.5 and 5.9--5.10]{CS13A}, including
the free kernel word $v\widehat F_1$; their
GGGR and colored relative inputs are used
only in their actual standard groups.
Here \eqref{u-actual_regular_type_a_torus_module_transport-eq-K3}--\eqref{u-actual_regular_type_a_torus_module_transport-eq-K8} and \eqref{u-actual_regular_type_a_torus_module_transport-eq-K9}--\eqref{u-actual_regular_type_a_torus_module_transport-eq-K11} supply the
missing passage to the inherited group, so
those standard hypotheses have not silently
been changed to an arbitrary special-linear
quotient or disconnected-center cover.
The explicit construction retains $\mu_m$
in the derived group throughout.  It therefore
remains valid when its $\ell$-part is nontrivial.
\end{proof}

\endgroup

\subsection{Transported original fields remain orthogonal}\label{construction-paired_a1_finite_line_extension}

\begingroup

\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi

\paragraph{Physical scope.}
Consider $w$ moving positive $2\delta$-cycles in an ordinary
spin group in odd characteristic. Put $q=p^f$, $Q=q^\delta$,
$h=2\delta f$. The source has paired roots
$\alpha_j=e_j+e_{j+\delta}$; its positive unipotent group
$U$ is abelian, and $\psi$ is a nondegenerate trace character
on each rational $\SL_2(Q)$ factor. Write
$L=C_{\Spin}(S)^F$ for the actual moving source, including
its central rational Lang fiber. The central spin covering
involution is denoted $z$.

Let $H$ be an actual finite Whittaker-preserving normalizer
in the moving spin source normalizer and its transported
original field companions.
Its field quotient is the actual subgroup of the field group
$C_f$, not a freely generated copy of the raw adapted-coordinate
operator $F_p$. Every companion is required to act on the
natural moving coordinates by a monomial semilinear operator
with that field exponent and with orthogonal similitude
multiplier one. The latter restriction is essential. Independent
core graph operators and $D_4$ triality require their separate
transport. The assertion below concerns this actual spin--field
group, rather than the full diagonal normalizer of a connected-center
regular embedding.

\begin{lemma}[Transported original fields remain orthogonal]\label{result-paired_a1_finite_line_extension-3f00421c02}
Suppose the moving source was put in the stated coordinates
by conjugation with $x\in\Spin(\overline{\mathbb F}_p)$.
An original field automorphism $F_p^j$ then acts in those
coordinates as
\[
       \operatorname{Int}(x^{-1}F_p^j(x))F_p^j
\]
(with the inverse inner factor under the opposite convention).
Its natural orthogonal multiplier is one. The same remains
true after further corrections by finite spin elements.
Thus its membership in the orthogonal scope is unaffected
by the inner Lang coordinate changes.
\end{lemma}
\begin{proof}
The natural images of $x$ and $F_p^j(x)$ both belong to the
algebraic special orthogonal group. Their quotient is therefore
an isometry, as is every finite spin correction. Conjugating
the original actual finite spin--field group transports all
of its relations, including its field-period relation. This
does not assert that the raw adapted-coordinate $F_p$ has
the original field period.
\end{proof}

For comparison, a general conformal orthogonal companion
of multiplier $\mu$ has paired root coefficient
$N(a)/\mu$. Preservation of the Whittaker character then
need not force its positive-coordinate determinant to be
one. Such companions, including the extra similitude diagonal
bit in the full connected-center embedding, are excluded here;
their extension-map compatibility remains a separate input.

\begin{lemma}[Exact center of the rational line stabilizer]\label{result-paired_a1_finite_line_extension-a23caa08ce}
For the moving source one has
\[
 J=N_L(U,\psi)=U\bigl(T_\beta\times\langle z\rangle\bigr),
 \qquad T_\beta\cong(\mu_{Q+1})^w.
\]
The beta torus has its canonical determinant-one spin lift.
This formula includes even $\delta$, where the value on $z$
is independent of the value on the rank-one derived center.
Moreover $H=U\rtimes H_T$, where $H_T=H\cap N(T)$.
\end{lemma}
\begin{proof}
Inside the source Borel, preservation of a nondegenerate trace
character forces each rank-one root coefficient to be one.
Its toral centralizer is therefore the algebraic center of
the source. In positive orthogonal coordinates its two entries
on a pair are reciprocal. Rationality around a positive
$2\delta$-cycle gives $t_0^{Q+1}=1$. The corresponding
positive-coordinate matrix has determinant one, and so its
spin inverse image is precisely its canonical determinant-one
lift times $\langle z\rangle$. These factors meet trivially.
This proves the displayed actual rational center formula;
no surjectivity from the product of rational simply connected
rank-one factors is assumed.

The positive source Borel is $F$-stable: Frobenius cycles its
positive $\alpha$ root groups with a parameter sign at the
wrap. An element preserving $U$ normalizes that Borel. Its
conjugate of $T$ is an $F$-stable maximal torus in the Borel,
and is conjugate back by $U^F$ (Lang's theorem for connected
$U$). Since $U$ is abelian, this correction preserves $\psi$.
Finally $U\cap N(T)=1$, giving the asserted semidirect product.
\end{proof}

Choose $c\in\mathbb F_{Q^2}$ with $c^Q=-c$; the rational
positive root parameters are $cu$, $u\in\mathbb F_Q$.
Different Whittaker square-class profiles may be obtained
by replacing $c$ on each packet by $c a_i$ with
$a_i\in\mathbb F_Q^\times$.

\begin{lemma}[The pure rational normalizer has a determinant-one section]\label{result-paired_a1_finite_line_extension-6a7c4edbc8}
Let $H_0$ be the kernel of the actual field quotient of $H$.
Then
\[
 H_0=U\rtimes(H_{\rm SL}\times\langle z\rangle),
 \qquad H_{\rm SL}\leq\SL_{2\delta w},
\]
where the indicated special-linear subgroup is the canonical
positive-coordinate subgroup of the spin group. Field
companions in $H$ normalize this subgroup. In particular the
sign character on the displayed $\langle z\rangle$ is
$H$-invariant.
\end{lemma}
\begin{proof}
A chamber-preserving pure normalizer element is unsigned on
the moving coordinates, after its source root reflections
have been removed. Its natural matrix consists of packet
permutations and powers of the positive $2\delta$-cycles,
with rational toral coefficients.

For one packet, if its root coefficient is
$b=v c^{q^{-k}-1}$, the exact norm calculation is
\[
 N_{Q/q}(b)=N_{Q^2/q}(t_0)(-1)^k=det(A_n).
\]
Across packet permutations the extra Whittaker-profile norm
ratios cancel from their product. Thus in all packets the
product of root-coefficient norms equals the positive matrix
determinant. Correcting the root coefficients to one by
the actual source torus therefore gives determinant one.
Such a correction is rational in the spin group: its total
determinant is the inverse of an actual rational spin
determinant and is a square. Individual packet corrections
need not have rational spin lifts; only their actual total
lift is used. This retains the common rational Lang fiber.

An element already preserving $\psi$ has every corrected
coefficient one, so its positive matrix itself has determinant
one. Its spin preimages are $(A,1)$ and $(A,-1)$ in the
determinant-square model. The former gives the canonical
special-linear section; the latter differs by the actual $z$.
Semilinear and toral companions conjugate $(A,1)$ to another
lift with second coordinate one. Hence they normalize this
section and fix its sign character. This proves the result.
\end{proof}

\begin{lemma}[Explicit finite torus companion group]\label{result-paired_a1_finite_line_extension-ff028f0b51}
Put $T_0=\mu_{Q+1}$ and define the actual finite semilinear
group
\[
 A_c=\{aF_p^j:\ a\in\mathbb F_{Q^2}^{\times},\quad
                a^{Q+1}=c^{1-p^j},\quad j\pmod h\}.
\]
Multiplication is $(aF_p^j)(bF_p^k)=ab^{p^j}F_p^{j+k}$.
It has kernel $T_0$ and cyclic quotient $C_h$. If
$\gamma=aF_p$ with $a^{Q+1}=c^{1-p}$, then
\begin{equation}
 \gamma u\gamma^{-1}=u^p\quad(u\in T_0),\qquad
                       \gamma^h=-1\in T_0.        \label{u-paired_a1_finite_line_extension-eq-1}
\end{equation}
Every linear character of $T_0^w$ extends to its stabilizer
in $A_c\wr\mathfrak S_w$, and hence to its stabilizer in
every subgroup containing $T_0^w$.
\end{lemma}
\begin{proof}
The norm condition is preserved by the displayed multiplication,
and the norm map onto $\mathbb F_Q^\times$ is surjective.
Thus every residue $j$ occurs. The total field period is
the finite one $h=2\delta f$. Directly,
\[
 \gamma^h=N_{\mathbb F_{Q^2}/\mathbb F_p}(a)
 =N_{\mathbb F_Q/\mathbb F_p}(c^{1-p})
 =c^{-(Q-1)}=-1,
\]
which proves \eqref{u-paired_a1_finite_line_extension-eq-1}, including the finite scalar loop.

Let $\xi\in\Lin(T_0)$ have orbit length $d$ under the
$p$-power action. Its inertia quotient is generated by
$\gamma^d$ and has order $h/d$. Choose $R$ satisfying
$R^{h/d}=\xi(-1)$ and set
\begin{equation}
 \widehat\xi(u\gamma^{dt})=\xi(u)R^t.             \label{u-paired_a1_finite_line_extension-eq-2}
\end{equation}
Invariance of $\xi$ makes this a linear character, and \eqref{u-paired_a1_finite_line_extension-eq-1}
proves its actual finite period relation. Choose such
extensions for representatives of the $A_c$-orbits of
$\Lin(T_0)$. For a tuple of torus characters, first conjugate
its entries within $A_c^w$ to these representatives. Its
wreath inertia is then a product of wreath groups of the
respective factor inertias. Tensor the extensions in \eqref{u-paired_a1_finite_line_extension-eq-2}
and use the ordinary place-permutation action, which is
trivial on these one-dimensional tensor factors. Conjugating
back gives a genuine linear extension of the original tuple.
Restriction proves the subgroup assertion. No independent
abstract extension of a freely generated cycle is used.
\end{proof}

\begin{lemma}[The physical beta action]\label{result-paired_a1_finite_line_extension-234b99b80a}
The natural-coordinate action induces an injective map
\[
 H_T/\langle z\rangle\longrightarrow
                         A_c\wr\mathfrak S_w.
\]
Its image contains $T_0^w$. A different Whittaker profile
conjugates this finite model by the corresponding packet
diagonal operators; it does not change its existence or
the extension statement.
\end{lemma}
\begin{proof}
On one packet a chamber-preserving normalizer is a monomial
semilinear operator on the rational positive-coordinate
space $\mathbb F_{Q^2}$. If its total exponent is $j$, its
action on the paired root coefficient is its norm followed
by that field power. Preserving $cu$ therefore forces the
norm equation $a^{Q+1}=c^{1-p^j}$. Packet permutations give
the displayed wreath action. The exponent is read modulo
the actual finite field period $h$; actual field tags give
its residue modulo $f$, while rational cycle rotations
give the multiples of $f$. Thus a kernel element has field
tag zero, positive matrix identity, and hence is precisely
one of the two spin lifts $1,z$. The canonical beta torus
has norm one and supplies the full kernel $T_0^w$ in the
image. Conjugating the packet identification by norm
preimages of the profile $a_i$ gives the final assertion.
\end{proof}

\begin{proposition}[Actual finite Whittaker line extension]\label{result-paired_a1_finite_line_extension-43a2f65c8a}
Every $H$-invariant line character
\[
 \theta(u,t,z^a)=\psi(u)\,\xi(t)\,\kappa^a
 \qquad(\xi\in\Lin(T_\beta),\quad\kappa\in\{1,-1\})
\]
extends to $H$. In particular an even-$\delta$ independent
global-$z$ character is retained, rather than equated with
the rank-one derived central character.
\end{proposition}
\begin{proof}
The invariant character $\psi$ extends over $U\rtimes H_T$
by giving $H_T$ value one. By the preceding two lemmas,
$\xi$ extends to the physical image of $H_T/\langle z\rangle$
in the finite wreath group. Inflate that extension to $H_T$;
it is trivial on $z$ and its torus restriction is exactly
$\xi$.

It remains to retain $\kappa$. On $H_0$ give $U$ and the
canonical determinant-one subgroup value one and give $z$
value $\kappa$. This is a genuine $H$-invariant linear
character $\kappa_0$ by the determinant-one lemma.
The quotient $H/H_0$ is the actual cyclic field inertia.
Choose an actual lift $s$ of its generator, and put
$e=|H/H_0|$. Evaluate the actual finite word $s^e\in H_0$
using its canonical determinant-one decomposition, and
choose $B$ with
\begin{equation}
                     B^e=\kappa_0(s^e).             \label{u-paired_a1_finite_line_extension-eq-3}
\end{equation}
Then
$\widehat\kappa(h_0s^j)=\kappa_0(h_0)B^j$
is an extension. Its relation \eqref{u-paired_a1_finite_line_extension-eq-3} uses the physical field
period word; no order is imposed on an auxiliary raw field
generator. Multiply the three extensions just constructed.
Their restriction to $J$ is exactly $\theta$.
\end{proof}

\begin{lemma}[The quadratic source has one Whittaker orbit]\label{result-paired_a1_finite_line_extension-ccd88e44e0}
Let $\lambda\in\operatorname{Irr}(L)$ be a moving paired
source character whose pullback to the rational simply
connected $\alpha$-root factors has quadratic exceptional
$\SL_2(Q)$ constituents on every packet. Then the
nondegenerate characters of $U$ occurring in $\lambda|_U$
form one $L$-orbit, and each has multiplicity one.
If $N$ is its actual moving spin--field inertia, then
\[
          N=L H,\qquad H=N_N(U,\psi)
\]
for any one of these nondegenerate characters $\psi$.
\end{lemma}
\begin{proof}
The source torus acts on the $w$ rational positive root
parameters through the subgroup
\begin{equation}
 \{(b_i)\in(\mathbb F_Q^\times)^w:
                      \prod_i (b_i\mid Q)=1\}.             \label{u-paired_a1_finite_line_extension-eq-4}
\end{equation}
Indeed, for a toral positive-coordinate matrix on packet $i$
the coefficient is $b_i=N_{Q^2/Q}(t_i)$ and its determinant
over $\mathbb F_q$ is $N_{Q/q}(b_i)$.
An actual rational spin lift exists exactly when the product
of these determinants is a square in $\mathbb F_q$.
The equality of quadratic norm characters gives \eqref{u-paired_a1_finite_line_extension-eq-4}.
Conversely, choose norm preimages $t_i$ and a square root
in $\mathbb F_q$ of the total determinant; these are an actual
rational element of the determinant-square spin torus.
Thus \eqref{u-paired_a1_finite_line_extension-eq-4} is the full image, including its common rational
Lang fiber.

On $\SL_2(Q)$ each of the two quadratic exceptional characters
occurs in exactly one of the two nondegenerate Whittaker
orbits, with multiplicity one, and the nonsquare diagonal
automorphism exchanges the two characters and the two
orbits. This rank-one assertion follows also by restricting
the regular quadratic $\GL_2(Q)$ character: that restriction
is the sum of the two exceptional characters, its
Whittaker multiplicity is one, and a nonsquare diagonal
interchanges the two summands. The two square classes
are precisely the two orbits of $\SL_2(Q)$ on the
nondegenerate characters of its positive root group.

By Clifford theory the pullback of $\lambda$ to the
rational simply connected $\alpha$ factors has just one
orbit of irreducible constituents under $L$. Equation \eqref{u-paired_a1_finite_line_extension-eq-4}
shows that this orbit consists of the sign tuples with
one fixed total parity: the source diagonal action flips
exactly even numbers of exceptional labels. Consequently
the nondegenerate $U$-characters in $\lambda$ have exactly
this same fixed total parity, and \eqref{u-paired_a1_finite_line_extension-eq-4} makes them one
$L$-orbit. Their multiplicity is one: choose a regular
connected-center source character above $\lambda$.
Its Whittaker space is one-dimensional, so any constituent
of its restriction having this Whittaker character has
multiplicity one and a one-dimensional Whittaker space.
Here only the existence and multiplicity-one property of
the regular connected-center covering are used; no extension
map is transported through that covering.

Every $n\in N$ sends the rational source Borel to another
rational source Borel. Conjugate it back by $L$; its image
of $\psi$ is then a nondegenerate $U$-character occurring
in $\lambda$, since $n$ fixes $\lambda$. The orbit just
proved conjugates that image back to $\psi$ by $N_L(U)=B$:
equation \eqref{u-paired_a1_finite_line_extension-eq-4} supplies a toral conjugator, and the abelian
group $U$ itself fixes $\psi$.
Hence $n\in LH$, proving the asserted Frattini equality.
\end{proof}

The multiplicity-one physical Whittaker lemma, now with this
Frattini equality, turns the actual line extension into an
extension of the corresponding quadratic moving source
character to its actual normalizer--field inertia.
Choice-free comparison between connected-center coverings
and selected source constituents uses the induced-function
evaluation lemma in Section~\ref{construction-gg_semimap_coherence}.
This construction does not establish the entire ambient core/fiber
map or a blanket transport between arbitrary regular
embeddings. Those remain separate compatibility inputs.

\endgroup

\subsection{Exact restriction through a cyclic fiber}\label{construction-paired_source_clifford_extension}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi

\begin{lemma}[Exact restriction through a cyclic fiber]\label{result-paired_source_clifford_extension-2bf9010145}
Let $N_0\lhd N$, $L\lhd N$, $N=N_0L$, and $L_0=N_0\cap L$.
Suppose $N/N_0\simeq L/L_0$ is cyclic. Let
$\tau\in\Irr(N_0)$ satisfy $\tau|_{L_0}=\theta\in\Irr(L_0)$,
and suppose $L_\tau=L_\theta$.
Then every $\psi\in\Irr(N\mid\tau)$ restricts irreducibly to $L$.
Its restriction is a Clifford correspondent over $\theta$ with
multiplicity one. Let $A$ be an overgroup of $N$ normalizing
both $N$ and $L$, and put
$\lambda=\psi|_L$. A genuine extension of $\psi$ to $A_\psi$
supplies a genuine extension of $\lambda$ to
$A_\psi\cap A_\lambda$ (here $A_\psi\leq A_\lambda$).
An extension to the full source inertia $A_\lambda$ follows if
$A_\lambda\leq A_\psi$ has been established separately.
\end{lemma}
\begin{proof}
The character $\theta$ is $N_0$-invariant because it is the exact
restriction of $\tau$. Thus
\[
 N_\tau=N_0L_\tau,
 \qquad N_\tau\cap L=L_\tau=L_\theta.
\]
The cyclic-quotient extension theorem genuinely extends $\tau$
to $N_\tau$. Its restriction to $L_\theta$ has degree
$\theta(1)$ and restricts to $\theta$, so is an extension of
$\theta$. Every Clifford correspondent of $\tau$ differs by a
linear character of $N_\tau/N_0$. Mackey restriction has one
double coset because $N=N_0L$; it gives
\[
 \psi|_L=
 \operatorname{Ind}_{L_\theta}^{L}
                  (\widehat\tau\nu)|_{L_\theta},
\]
which is irreducible by Clifford theory and has source
multiplicity one. Restricting a genuine representation to this
isotypic subspace gives its extension on $A_\psi\cap A_\lambda$.
Multiplicity one alone does not put every source-restoring element
in $A_\psi$; the additional containment is required for the full
source inertia. No abstract replacement of the actual cyclic
period word is made.
\end{proof}

\paragraph{The actual paired fiber.}
Let $G_1$ be the even-rank pure paired moving Spin factor and
$G_2$ the residual core. Put
$L_1=C_{G_1}(S)^F$, $N_1=N_{G_1^F}(S)$, and
\[
 L=C_{M^\circ}(S),\quad N=N_{M^\circ}(S),\quad
 N_0=G_2^F\cdot N_1,\quad L_0=G_2^F\cdot L_1.
\]
The shared Spin kernel has order two. Its Lang map gives
\begin{equation}
 N=N_0L,\qquad N/N_0\simeq L/L_0\leq C_2.       \label{u-paired_source_clifford_extension-eq-1}
\end{equation}
Indeed $M^\circ/(G_1^F\cdot G_2^F)$ is its rational Lang
tag. A maximal torus in the connected source centralizer has
preimages of either central Lang tag; together with the core
preimage it represents the same tag inside $L$. Hence $L$
surjects onto this quotient. The paired-weight orientation test
excludes the odd moving component of the normalizer, so no
additional coupled graph coset occurs in $N$.

The canonical pure moving source has uniform quarter-turn
semisimple parameter. Chamber-preserving normalizer representatives
are unsigned on the positive coordinates. They preserve that
parameter and its actual Spin lift. Enguehard Proposition 2.4.2(a)
therefore fixes each canonical simply connected source $\lambda_1$
individually. The equality $A_{L_1}(s)=A_{G_1}(s)=C_2$ and
Proposition 2.4.3(b) remove the residual relative quotient.
The trivial regular relative character thus gives an actual
finite extension
\begin{equation}
 \psi_1\in\Irr(N_1),\qquad \psi_1|_{L_1}=\lambda_1.       \label{u-paired_source_clifford_extension-eq-2}
\end{equation}
Equivalently the finite quadratic Whittaker construction in
Section~\ref{construction-paired_a1_finite_line_extension} gives this
extension; no full mixed regular-source map is required here.

The paired regular character correspondence preserves the
quotient-linear selftwist group. Its canonical source and the
characters above it have the same moving diagonal stabilizer
$J$ of order two, as recorded in
Section~\ref{construction-paired_moving_bridge_domain}. In particular
$\psi_1$ in \eqref{u-paired_source_clifford_extension-eq-2} and $\lambda_1$ have equal stabilizers under
the rational diagonal bit in \eqref{u-paired_source_clifford_extension-eq-1}.

Choose the \emph{same} core character $\phi_2$ on both sides and set
\[
 \tau=\phi_2\cdot\psi_1\in\Irr(N_0),\qquad
 \theta=\phi_2\cdot\lambda_1\in\Irr(L_0).
\]
Both central product characters are defined when their shared
central characters agree. Equation \eqref{u-paired_source_clifford_extension-eq-2} gives exact restriction
$\tau|_{L_0}=\theta$. An element of $L$ stabilizes either tensor
precisely when it stabilizes its two factor characters. The core
factor is literally the same; the moving diagonal stabilizers
agree. Hence $L_\tau=L_\theta$. The finite-fiber lemma now proves
\begin{equation}
                 \psi|_L\in\Irr(L)
       \quad\text{for every }\psi\in\Irr(N\mid\tau).      \label{u-paired_source_clifford_extension-eq-3}
\end{equation}
All diagonal conjugates retain \eqref{u-paired_source_clifford_extension-eq-1}--\eqref{u-paired_source_clifford_extension-eq-3}.

\endgroup

\subsection{Strict quotient-character operators}\label{construction-paired_moving_coherent_family}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi

This construction concerns ordinary character triples over an algebraically closed
field of characteristic zero (one may then descend to a sufficiently
large splitting field).  It does not assert an integral extension when the
field-automorphism order is divisible by $\ell$.

\begin{lemma}[Strict quotient-character operators]\label{result-paired_moving_coherent_family-6041af9419}\label{u-paired_moving_coherent_family-grading}
Let $G\unlhd\widetilde G$ be the connected simply connected derived
subgroup in a regular embedding, with connected torus quotient
$\kappa:\widetilde G\to A=\widetilde G/G$.  Let
$\widetilde K$ be an $F$-stable Levi containing the regular center,
and write $K=\widetilde K\cap G$.  Then
\[
 \widetilde G^F/G^F=A^F=\widetilde K^F/K^F.
\]
For any unipotent radical $U$ of a parabolic with Levi
$\widetilde K$, the Deligne--Lusztig variety $Y_U$ has an open-and-closed
grading by $A^F$, given by $\kappa(gU)=\kappa(g)$.  If
$\rho\in\Lin(A^F)$, scalar multiplication by $\rho(a)$ on the component
of degree $a$ defines an operator $M_\rho$ on its cohomology.  These
operators satisfy
\[
 M_\rho M_\sigma=M_{\rho\sigma}.
\]
For a bijective morphism $y$ commuting with $F$, the geometric
transport $T_y$ to the variety with radical $y(U)$ satisfies the
exact conjugation relation
\[
 T_yM_\rho T_y^{-1}=M_{\rho^y},
 \qquad \rho^y(a)=\rho(y^{-1}a).
\]
The parabolic-comparison isomorphisms of Ruhstorfer, Theorem~2.27
and Lemma~3.1 of \emph{Derived equivalences and equivariant Jordan
decomposition}, can be chosen to preserve this grading.  The same
claims hold for the local normalizer varieties, with $\kappa$
restricted from $\widetilde G$.
\end{lemma}
\begin{proof}
Both displayed finite quotient identifications follow from Lang's
theorem, applied to the connected kernels $G$ and $K$.  The defining
condition $g^{-1}F(g)\in U F(U)$ implies
$\kappa(g)^{-1}F(\kappa(g))=1$, because every unipotent radical lies
in the derived subgroup.  The grading is therefore a map to the
finite discrete group $A^F$.  Left-right translation changes its
degree by $a\mapsto\kappa(x)a\kappa(z)^{-1}$, so the scalar operators
intertwine precisely the common left and right quotient-linear
twists.  Multiplication of the scalars proves the first relation;
geometric transport sends degree $a$ to degree $y(a)$ and proves the
second.

The explicit comparison in Ruhstorfer's proof uses the variety
$Y_{U,V}$, its closed subvariety, projection to $Y_U$, and the shift
$(g_1U,g_2V)\mapsto(g_2V,F(g_1U))$.  On $Y_{U,V}$, one has
$g_1^{-1}g_2\in UV$, hence $\kappa(g_1)=\kappa(g_2)$.
Both projection and closed immersion preserve this value, while the
shift preserves it because $F$ fixes $A^F$.  Consequently each map
and each inverse quasi-isomorphism on the relevant summands commutes
with $M_\rho$.  This is stronger than a character equality.

The same argument applies to the normalizer variety with radical
$C_U(Q)$: its radical also has trivial image under $\kappa$.  The
restriction and projection constructions of Ruhstorfer's
Theorem~5.2 and Corollary~5.4 preserve $\kappa(g)$ for the same
reason.  Surjectivity onto the same $A^F$ on both local sides follows
already from the rational maximal torus $\widetilde T^F$, whose
kernel $\widetilde T\cap G$ is connected.  No independent local
auxiliary quotient is introduced.
\end{proof}

\begin{lemma}[Exact cyclic normalization with linear covariance]\label{result-paired_moving_coherent_family-1a9f0d66ec}
\label{u-paired_moving_coherent_family-cyclic}
Let $B$ and $C$ be finite groups and let $Q$ be a
finite-dimensional $B$--$C$ bimodule over an algebraically closed
characteristic-zero field. Suppose an actual
companion $y$ normalizes both groups and its quotient over the base
diagonal subgroup is cyclic of order $r$, with defining relation
$y^r=x$ in that subgroup.  The two entries of $x$ are required
to have the same $\kappa$-value, and $y^r$ acts trivially on
$A^F$.  Denote its existing action on $Q$ by
$D_x$.  Suppose $T$ intertwines the action of $y$ and satisfies
$T M_\rho T^{-1}=M_{\rho^y}$ for the strict operators of
Lemma~\ref{u-paired_moving_coherent_family-grading}.  Then $T$ can be normalized to satisfy
\[
 T^r=D_x
\]
without changing any of its quotient-linear covariance equations.
In particular the resulting module retains the actual companion
loop, rather than replacing it by an abstract finite field relation.
\end{lemma}
\begin{proof}
The defect $C_0=T^rD_x^{-1}$ commutes with the bimodule action.
It commutes with $T$, because $y$ fixes its own power $x$.
The simultaneous diagonal action $D_x$ preserves the quotient
grading, so it commutes with every $M_\rho$.  Since $y^r$ acts
trivially on $A^F$, the covariance equations imply that $T^r$
also commutes with every $M_\rho$.  Thus $C_0$ commutes with them.

An invertible finite-dimensional operator over a splitting
characteristic-zero field has an $r$-th root that is a polynomial
in that operator: choose roots on its finitely many eigenvalues,
and use the truncated binomial series on each generalized
eigenspace, followed by Chinese remaindering.  Choose such a root
$R$ of $C_0$.  It commutes with $T$, the bimodule action, and all
$M_\rho$.  Replacing $T$ by $TR^{-1}$ therefore retains all
intertwining and covariance equations and gives $(TR^{-1})^r=D_x$.
\end{proof}

\paragraph{Application to a central-translate series family.}
Let $\widetilde s$ have connected dual centralizer of type $A$,
with the actual inclusion
$C_{\widetilde G^*}(\widetilde s)\subseteq\widetilde K^*$
in a fixed dual Levi.  Let $\Omega$ be its orbit under
the central elements dual to $\Lin(\widetilde G^F/G^F)$, and put
$e_\Omega=\sum_{u\in\Omega}e_u$, summing each distinct idempotent
once.  Central translates have the same connected centralizer and
the same cohomological degree.  The module
\[
 Q=H_c^{\dim Y_U}(Y_U,K)e_\Omega
\]
is consequently a finite direct sum of the individual BR sectors, and
$e_\Omega$ is stable under every field companion stabilizing the
central-translate orbit.  The strict operators $M_\rho$ permute
these summands and give their coherent common linear twists.
Each chosen sector is its actual Morita module. The whole sum need
not be a Morita equivalence of the summed algebras: two different
right-hand type-A series can have Weyl-conjugate left-hand labels.
All irreducibility and restriction multiplicities are therefore
computed inside one chosen sector. Common global selftwists identify
sectors through the actual $r_{\rm all}$ comparison on the parameter
orbit; they are not counted as separate left-hand characters.
The grading and cyclic normalization above use only a finite
bimodule, so they remain valid on this sum. Their defect operator
commutes with each right-hand sector idempotent, and its polynomial
root preserves those idempotents while retaining all $M_\rho$
covariance equations.

More explicitly, geometric transport satisfies
$T e_u=e_{y(u)}T$; it need not commute with each sector
idempotent.  For the actual cyclic quotient order $s=r$
or $2r$, the final word $x=y^s$ lies in the Levi.
Consequently inner $x$ fixes every right sector and
$[T^s,e_u]=[D_x,e_u]=0$.  Thus
$C_0=T^sD_x^{-1}$ and its polynomial $s$-th root
commute with every $e_u$.  The normalization preserves
the original sector permutation and evaluates the same
actual inverse-Levi square in $D_x$.

If a Frobenius root $F_0$ preserves the Levi, Ruhstorfer's
Lemma~5.1 is already formulated for a union $e_X$; the proof of
Proposition~5.7 therefore applies to this stable union.  The
restriction-of-scalars projection preserves $\kappa$ because it
retains the first coordinate.  Its finite cyclic permutation
operator thus retains the strict covariance as well.

If no such root preserves the actual rational Levi, choose an
actual rational companion $y$ stabilizing it.  Geometric transport
to $y(U)$ followed by the grading-preserving comparison of
Lemma~\ref{u-paired_moving_coherent_family-grading} gives the required $T$.  Lemma~\ref{u-paired_moving_coherent_family-cyclic}
then supplies the exact finite relation over $K$.  If the finite
loop lies in the nontrivial inner Levi-normalizer coset, use the
cyclic group generated by $y$ modulo the Levi: that coset is its
power, and the longer defining loop lies in the Levi.  One must
verify this actual cyclic subgroup and must not independently
choose an unrelated graph extension.

\paragraph{The rational cyclic companion.}
For a pure paired moving factor of rank $m\ge6$, the algebraic Levi normalizer quotient
is $C_2$ (positive type-$A$ Levi versus its global inverse-transpose).
Lemma~\ref{result-paired_moving_coherent_family-59f4cba92a} below
constructs a rational field companion whose quotient over the Levi
has order $r$ or $2r$. On its stable central-translate family,
Lemma~\ref{u-paired_moving_coherent_family-cyclic} therefore
normalizes the actual finite loop. An additional independent
normalizer generator is outside that cyclic lemma and requires a
separate commuting-operator argument.

\begin{lemma}[Chamber correction instantiates the cyclic companion]\label{result-paired_moving_coherent_family-59f4cba92a}
In the ordinary pure paired model of even moving rank $m\ge6$,
let $L=C_G(S)$, let $K$ be the positive-coordinate type-$A$ Levi,
and let $e$ be an actual normalizer-field companion stabilizing
the chosen regular constituent orbit.  There is $l\in L^F$ such
that $y=le$ preserves $K$ and a common maximal torus.  If the
field projection of $e$ has order $r$, the group generated by
$y$ modulo $K^F$ is cyclic of order $r$ or $2r$; its final
defining loop is an actual element of $K^F$.
\end{lemma}
\begin{proof}
Write the paired roots as
$\alpha_{i,j}=e_{i,j}+e_{i,j+\delta}$, for $w$ Frobenius
packets of length $\delta$. The return sign in every packet
is $\epsilon_A^\delta$. In each rational adjoint
$A_1(q^\delta)$ factor of $L$, the common maximal torus
$T$ is split when $\epsilon_A^\delta=1$ and nonsplit
when $\epsilon_A^\delta=-1$. Relative to a maximally split
rational torus of $L$, its rational conjugacy class is
therefore the uniform vector in
\[
 W(L)/(F-1)W(L)\simeq C_2^w.
\]
Here the displayed quotient is the quotient of the elementary
abelian paired-reflection group by the image of $F-1$.
An actual companion commuting with $F$ permutes these equal
rational factors and acts on each by inner, diagonal and field
automorphisms. Each of these actions preserves split and
nonsplit torus type. Consequently $e(T)$ represents the same
$F$-conjugacy class as $T$. The classification of rational
maximal tori by Weyl-group $F$-conjugacy now gives
$l_0\in L^F$ with $l_0e(T)=T$. This use of rational torus
classification is essential; connectedness alone does not
imply rational conjugacy.

Put $e_1=l_0e$. Its action on the paired roots commutes with
$F$, so the signs in $e_1(\alpha_{i,j})=\pm\alpha_{i',j'}$
are constant around each Frobenius packet. The product of
reflections in all negatively imaged target roots is thus an
$F$-fixed element of $W(L)$. The exact sequence with connected
kernel $T$, followed by Lang's theorem, lifts this product to
$l_1\in N_L(T)^F$. Set $l=l_1l_0$ and $y=le$.
Its resulting signed permutation takes each positive paired
root to a positive paired root, so both coordinate signs in
every pair are positive. All coordinates occur in a pair;
hence the permutation is unsigned. It preserves the
positive-coordinate difference-root system of $K$.

The intersection of the paired reflection group $W(L)$
with the normalizer of the difference-root system consists
of the identity and the product $r_{\rm all}$ of all paired
reflections.  Indeed signs must agree on every two coordinate
weights for every difference root to remain a difference
root, so either all signs are positive or all are negative.
Consequently
\[
 N_G(S)\cap N_G(K)=N_K(S)\langle r_{\rm all}\rangle.
\]
The $r$-th power of $y$ has field tag zero and lies in this
intersection.  Its image modulo $K$ is either trivial or
the indicated order-two coset.  The cyclic quotient thus has
order $r$ or $2r$, and the corresponding final word lies in
$K^F$.  Every comparison uses that actual word.

Finally $l\in L^F\subseteq N_G(S)$ acts inner on both
global and local characters.  Thus equivariance under $y$
is exactly equivariance under the original companion $e$
at character level; the correction is not an additional
abstract diagonal automorphism.
\end{proof}

\endgroup

\subsection{Actual pointwise-source component}\label{construction-paired_moving_regular_transfer}

\begingroup

\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi
\ifcsname GU\endcsname
\renewcommand{\GU}{\operatorname{GU}}
\else
\newcommand{\GU}{\operatorname{GU}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname SO\endcsname
\renewcommand{\SO}{\operatorname{SO}}
\else
\newcommand{\SO}{\operatorname{SO}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi

\paragraph{Hypotheses.}
Here $p$ and $\ell$ are odd and distinct. The construction treats
a \emph{pure moving factor}: its canonical dual semisimple element
has no residual orthogonal eigenpacket. Mixed
$D_a\times A\times D_a$ source labels require the separate
component certificates of Proposition~\ref{prop:component-certificates}
and the central-product constructions in
Sections~\ref{construction-combined_d_ge_3_block_triple_assembly}
and~\ref{construction-folded_order_four_two_colour_block_assembly}.

Fix an effective type-$A$ Frobenius sign $\epsilon_A\in\{1,-1\}$,
and suppose
\[
 e=\operatorname{ord}_\ell(\epsilon_Aq)=2\delta,
 \qquad m=2\delta w.
\]
The moving source is given by $w$ positive $2\delta$ coordinate
cycles, in a polarization where the scalar action is
$\epsilon_Aq$.  On each cycle its primitive source lattice has
\[
 e_{j+\delta}|_S=-e_j|_S.
\]
Let $H$ denote the adjoint group of type $D_m$, let $s\in H$
have orthogonal lift with all positive-coordinate eigenvalues
$i$, and put $L^*=C_H(S)$.  Its root subsystem on each packet is
$\{\pm(e_j+e_{j+\delta})\}$.

\begin{lemma}[Actual pointwise-source component]\label{result-paired_moving_regular_transfer-d970d71de4}\label{u-paired_moving_regular_transfer-component}
The algebraic component groups satisfy
\[
 A_H(s)=A_{L^*}(s)=C_2.
\]
The nontrivial component has a representative whose Weyl action
fixes $S$ pointwise.  For every $\ell$-element $t\in S$, the same
construction gives
\[
 A_H(st)=A_{L^*}(st)=C_2.
\]
If the displayed semisimple datum and source are $F$-stable, their
components are rational: the corresponding $F$-fixed component
groups also have order two.
\end{lemma}
\begin{proof}
Write $a$ for simultaneous negation of all $m$ weights and $c$
for the product of the swaps $j\leftrightarrow j+\delta$.
Then
\[
 ac=\prod_{\text{packets}}\prod_{j=0}^{\delta-1}
              r_{e_j+e_{j+\delta}}\in W(L^*).
\]
Since the two weights in a pair restrict oppositely to $S$,
this Weyl element fixes $S$ pointwise.  On the orthogonal lift
it sends $s$ to $-s$.  Thus it centralizes the adjoint image of
$s$ and represents the eigenpacket-inversion component.  The
connected centralizer is of type $A_{m-1}$ with central torus;
the full adjoint centralizer has precisely the one extra
eigenpacket-inversion component.  Consequently the injection
$A_{L^*}(s)\hookrightarrow A_H(s)$ is onto.

If the two entries of $t$ in a pair are $u,u^{-1}$, then
\[
 (iu,iu^{-1})\stackrel{r_{e_j+e_{j+\delta}}}{\longmapsto}
               (-iu,-iu^{-1}).
\]
The same product therefore sends $st$ to $-st$ and gives a
nontrivial element of $A_{L^*}(st)$.  On the other hand,
centralizing $st$ implies centralizing its commuting
$\ell'$- and $\ell$-parts.  The resulting injection into
$A_H(s)$ bounds $A_H(st)$ by two.  This proves the asserted
equalities.

Frobenius permutes the paired root reflections, so it fixes
their component.  For an algebraic representative $x$ in that
component, $F(x)x^{-1}$ lies in the connected centralizer in
$L^*$.  Lang's theorem there supplies a correction making the
representative rational.  The correction centralizes the
pointwise source torus.  Thus this is a rational component
calculation, not only an abstract Weyl quotient calculation.
\end{proof}

\begin{lemma}[Inverse labels belong to one rational factor]\label{result-paired_moving_regular_transfer-db694920cd}\label{u-paired_moving_regular_transfer-inverse}
Every actual rational $\ell$-label $u$ on a paired source cycle
satisfies the finite-order equality
\[
                    u^{(\epsilon_Aq)^\delta}=u^{-1}.
\]
The pointwise-source component in Lemma~\ref{u-paired_moving_regular_transfer-component} fixes
every rational unipotent character of $C_H^\circ(st)^F$ arising
from the retained source.  Hence
\[
                   A_H(st)^F_\beta=C_2
\]
for every such $\beta$.
\end{lemma}
\begin{proof}
Rationality on the cycle gives
$t_{j+\delta}=t_j^{(\epsilon_Aq)^\delta}$, whereas centrality
of $t$ in the original source Levi gives
$t_{j+\delta}=t_j^{-1}$.  These are actual equalities in the
finite torus.  Equivalently, the cyclic torus's $\ell$-part
has order dividing $q^\delta+\epsilon_A^\delta$; one must not
replace this argument by the weaker congruence modulo $\ell$.

The connected centralizer of $st$ has only general linear or
unitary root factors.  The pointwise-source component can
exchange algebraic factors labelled $u$ and $u^{-1}$, so
inverse-transpose alone does not prove invariance.  The
displayed finite-order equality shows that these two factors
belong to the \emph{same rational Frobenius orbit}.  On the
rational factor the action is a field power followed, if
necessary, by inverse-transpose.  Rational unipotent
characters of general linear and unitary groups are labelled
by partitions; these actions fix the partition.  The
$u=1$ factor is likewise a single general linear or unitary
factor on which inverse-transpose fixes its partition.
Thus every rational unipotent character is fixed.

There is a source-theoretic verification that only uses the
retained series.  Since $t\in Z(L^*)$ and
$C_{C_H^\circ(st)}(S)=C_{L^*}^\circ(st)$ is a torus, the
retained source character is $1$ on that torus.  The component
of $A_{L^*}(st)^F$ fixes $1$.  The inclusion in Enguehard,
\S2.4.2.2, then forces the same component to fix $\beta$.
\end{proof}

\begin{proposition}[Diagonal character and block stabilizers agree]\label{result-paired_moving_regular_transfer-39d0d97758}
\label{u-paired_moving_regular_transfer-HJ}
In the simply connected moving group, every canonical generic
parameter with $t\in S_\ell$ has diagonal character stabilizer
equal to the stabilizer of its canonical block.  In the notation
of the Clifford alignment problem this is $H=J$.
\end{proposition}
\begin{proof}
The connected source in the dual centralizer is a torus with
unipotent source $\alpha=1$.  Lemmas~\ref{u-paired_moving_regular_transfer-component}
and~\ref{u-paired_moving_regular_transfer-inverse} give
\[
 A_{L^*}(s)^F_\alpha=A_H(st)^F_\beta=C_2.
\]
Under the regular-embedding duality, the diagonal block
stabilizer is the annihilator of the first group, and the
diagonal character stabilizer is the annihilator of the
second.  They therefore agree, by Enguehard's character
stabilizer formula and Proposition~2.4.4(b).

This statement concerns the generic parameters and, after
the height-zero retention theorem, the height-zero characters.
It does not assert the same statement for positive-height
characters with higher-order $\ell$-elements outside $S_\ell$.
\end{proof}

\begin{lemma}[The other central line excludes the ordinary graph]\label{result-paired_moving_regular_transfer-d2b153d609}
\label{u-paired_moving_regular_transfer-othercentre}
Suppose $m\ge6$ is even.  The ordinary order-two orthogonal
graph automorphism, and every graph--field product containing
it, moves the canonical semisimple class above.  Its canonical
moving block thus has field-only outer projection.
\end{lemma}
\begin{proof}
In an orthogonal Clifford model choose mutually commuting
plane products $E_1,\ldots,E_m$ with $E_j^2=-1$.  A spin lift
of the orthogonal quarter-turn with eigenvalues $i,-i$ is
\[
 \widehat s=\prod_{j=1}^m\frac{1+E_j}{\sqrt2},
 \qquad \widehat s^2=\omega:=\prod_{j=1}^m E_j.
\]
Here $\omega^2=1$ and $\omega$ maps to $-I$ in $\SO$.
Thus $\omega$ is a central involution different from the
spin covering kernel $z=-1$.  Simultaneous weight inversion
sends $\widehat s$ to $\widehat s^{-1}$, so the commutator
image of the component group in $Z(\Spin_{2m})$ is
$\langle\omega\rangle$.  An odd Pin reflection negates one
plane product, sending $\omega$ to $z\omega$.  It does not
preserve that component line.  A graph automorphism fixing
the adjoint semisimple class would have to preserve its
central commutator image, a contradiction.  Scalar fields
fix the split $V_4$ center, so adding a field power does not
repair the line.

The canonical $\ell'$-class is uniquely attached to its
Brou\'e--Michel block series.  Hence an automorphism of that
block must stabilize this class.  The graph is therefore
excluded from its stabilizer.  The same pure moving factor
is split: the orthogonal form attached to a unitary
$\GU_m$ eigenpacket has sign $(-1)^m=1$.
\end{proof}

This excludes the ordinary graph for $D_4$ as well, but does
not exclude the different triality transposition fixing the
line $\langle\omega\rangle$.  That boundary is handled by
the following explicit source transport.

\begin{lemma}[The noncyclic paired $D_4$ boundary is toral after triality]\label{result-paired_moving_regular_transfer-8315cb292a}
\label{u-paired_moving_regular_transfer-D4}
In split $D_4$ at $d=2$, the paired source with roots
$e_1+e_2,e_3+e_4$ and two moving $2$-cycles is isomorphic,
with its rational source torus and normalizer, to the source
with residual $D_2$ and two negative moving $1$-cycles.
\end{lemma}
\begin{proof}
Use the root automorphism with columns
\[
 \tau=\tfrac12
 \begin{pmatrix}
 1&1&1&1\\1&1&-1&-1\\1&-1&1&-1\\1&-1&-1&1
 \end{pmatrix}.
\]
It is an outer triality involution and satisfies
\begin{align*}
 \tau(e_1+e_2)&=e_1+e_2,&
 \tau(e_3+e_4)&=e_1-e_2,\\
 \tau(12)(34)\tau&=\operatorname{diag}(1,1,-1,-1).
\end{align*}
The two root factors become the residual $D_2$ on coordinates
$1,2$, and the primitive $\Phi_2$ source becomes the two
negative $1$-cycles on coordinates $3,4$.

The algebraic triality operator commutes with the split scalar
Frobenius.  In an adapted model write
$F=\operatorname{Int}(n_w)F_q$ and
$\tau(n_w)=t n_{w'}$ with $t$ in the torus.  Put
$F'=\operatorname{Int}(n_{w'})F_q$.  Choose $g$ in that torus
with $g/F'(g)=t$, by Lang's theorem.  Then
\[
 \operatorname{Int}(g)F'\operatorname{Int}(g)^{-1}
                =\operatorname{Int}(t)F'.
\]
Conjugation gives exact fixed-point group, source, and
normalizer isomorphisms.  Since $g$ centralizes the source
torus, it retains that torus pointwise.

The transported field is
$\operatorname{Int}(g/F_p(g))F_p$.  This can be a
Lang-diagonal companion.  One must transport the full
automorphism stabilizer and the character triples through
the isomorphism, not identify it with the raw pinned field.
\end{proof}

\paragraph{The regular type-$A$ transfer and its exact named inputs.}
For a connected-center moving regular cover $\widetilde G$, the
dual connected centralizer of a rational lift $\widetilde s$ is
a proper Levi of type $A_{m-1}$ with central torus.  This follows
directly from the roots $e_i-e_j$ with all positive-coordinate
eigenvalues $i$; no roots $e_i+e_j$ centralize the lift.  Let
$\widetilde K$ be the dual Levi.  Its rational derived type is
general linear or unitary with effective scalar $\epsilon_Aq$.
The source $S$ is a Sylow $e$-torus there, with $w$ cycles of
length $e=2\delta$.  Its full $\ell$-base, including any central
auxiliary $\ell$-torus, is characteristic in the corresponding
monomial defect group.  The full-coordinate second-difference
proof of uniqueness of that base works for every odd $\ell$,
including $3$.

Ordinary global and local Bonnaf\'e--Rouquier equivalences are
therefore available on this \emph{regular cover}.  The precise
equivariant named inputs are Ruhstorfer,
\emph{Derived equivalences and equivariant Jordan decomposition},
Theorems~5.8 and~5.11
(\url{https://arxiv.org/abs/2010.04468}).  Section~5 supplies
these constructions for connected reductive groups once the
commuting actual morphisms and stable Levi/series are supplied.
For coefficient field $K$ there is no invertibility restriction;
over $\mathcal O$ the restriction is on the order of the
additional $\sigma$, not on the field order.  With field-only
stabilizer one may take $\sigma=1$.

The correspondence with quotient-linear twists is not an
extra assertion: it is the global and local induction identity
in Ruhstorfer, \emph{Jordan decomposition for the Alperin--McKay
conjecture}, Lemma~2.9
(\url{https://arxiv.org/abs/2010.04499}).  The same cohomology
module gives the central-character compatibility in Lemma~2.10.
Compose the actual global Morita map, the established generic
type-$A$ Sylow-torus parameter map, and the actual local Morita
map.  This produces the regular moving correspondence with
the same quotient-linear semiratios on the two sides.

The target here is \emph{all generic parameters}, not only the
prime-to-$\ell$ degree subset.  The inherited regular type-$A$
Levi need not be the finite group $GL_m(q)$.  Its actual torus
module and generic map are constructed in
Section~\ref{construction-actual_regular_type_a_torus_module_transport},
equations \eqref{u-actual_regular_type_a_torus_module_transport-eq-K1}--\eqref{u-actual_regular_type_a_torus_module_transport-eq-K8a} and its final theorem.  The full rational
torus, determinant-one signed monomial lifts, original torus
character, every relative label and all regular linear characters
are retained.  In particular the derived $SL_m$ centre $\mu_m$
is not discarded when $\ell\mid m$.  The actual companion
is a rational normalizer inner correction times the inherited
raw graph/field action; its toral coefficient and final power
word are evaluated there.  The regular-number pair proof of
Cabanes--Sp\"ath, arXiv:2410.20392v2, Proposition~4.14(a),
then applies to this full actual torus map and duality.  This is
precisely the torus-source setting on the regular type-$A$ Levi;
it is not a type-$D$ regular-torus theorem on the non-toral
original paired source.

\begin{lemma}[Exact local factorization]\label{result-paired_moving_regular_transfer-c7c2c3de2a}\label{u-paired_moving_regular_transfer-factorization}
Let $K$ be the positive-coordinate general linear Levi, with
roots $e_i-e_j$, in the same moving orthogonal group.  Then
\[
 N_G(S)=L\,N_K(S),\qquad L\cap K=T,
 \qquad N_G(S)/L\cong N_K(S)/T.
\]
These statements hold in the simply connected group and in
its connected-center regular cover.  If all subgroups are
$F$-stable, the factorization also holds on rational points.
\end{lemma}
\begin{proof}
Distinct coordinate weights have distinct restrictions to
$S$, although halfway weights are opposite.  Thus no
difference root of $K$ vanishes on $S$, and $C_K(S)=T$.
The intersection of the two Levi subgroups is connected:
it is the centralizer of the product of their commuting
defining subtori.  Its root system is empty, so $L\cap K=T$.

If $g$ normalizes $S$, it normalizes $L=C_G(S)$.  Conjugate
its image of $T$ back to $T$ by an element of $L$.  Its Weyl
element now permutes the paired roots.  Change every negative
image to positive by the corresponding reflection in $W(L)$.
A signed permutation taking every positive paired root
$e_i+e_j$ to a positive paired root has positive signs on
\emph{both} its coordinates.  All coordinates occur in a
pair, so the adjusted permutation is unsigned.  It has a
representative in $K$, and the remaining torus factor is
also in $K$.  This proves the algebraic factorization.

The exact sequences for the two normalizers have connected
kernels $L$ and $T$, respectively.  Lang's theorem makes
their maps onto the common $F$-fixed component quotient
surjective, proving the rational factorization.  Adding a
connected regular central torus preserves every step.
\end{proof}

\begin{proposition}[Regular source extension from the local Morita module]\label{result-paired_moving_regular_transfer-1208d455af}
\label{u-paired_moving_regular_transfer-regularLambda}
Work in the connected-center regular cover.  Put
$\widetilde N=N_{\widetilde G^F}(S)$,
$\widetilde N_A=N_{\widetilde K^F}(S)$, and
$\widetilde L=C_{\widetilde G}(S)$.
Let $\Xi$ be a torus parameter in the canonical $i$-packet
series and let
$\widetilde\mu=R_{\widetilde T}^{\widetilde L}(\Xi)$.
Then $\widetilde\mu$ is irreducible.  The local Morita image
of a degree-one relative torus extension of $\Xi$ has a
Clifford correspondent extending $\widetilde\mu$ to its
inertia group in $\widetilde N$.
\end{proposition}
\begin{proof}
Every derived factor of $\widetilde L$ is of type $A_1$.
In its connected-center rank-two cover the semisimple
parameter has two distinct eigenvalues $i,-i$, with the
actual common scalar and odd-order central twist retained.
Its connected dual centralizer is a torus.  Therefore
$R_{\widetilde T}^{\widetilde L}(\Xi)$ is, up to the common
Deligne--Lusztig sign, the irreducible regular-semisimple
character.  This assertion is made on the regular cover;
quadratic induction in an actual $\SL_2$ can split into
both exceptional constituents and is not used here.

The characteristic subgroup $Q=S_\ell$, with the regular
central $\ell$-torus adjoined if required, gives the actual
local Morita module of Ruhstorfer's Theorem~5.11.  By
Lemma~\ref{u-paired_moving_regular_transfer-factorization}, its two connected identity
components are $\widetilde L$ and $\widetilde T$, and their
component quotients agree.  Restriction of disconnected
Deligne--Lusztig induction satisfies
\[
 \operatorname{Res}_{\widetilde L^F}^{\widetilde N}
 R_{\widetilde N_A}^{\widetilde N}
  =R_{\widetilde T^F}^{\widetilde L^F}
       \operatorname{Res}_{\widetilde T^F}^{\widetilde N_A}.
\]
Indeed, in the induction variety the right component group
acts transitively and freely on the left connected
components, so taking the balanced tensor product with
the right module retains exactly its restriction to the
right identity component.  The left connected cohomology
is the displayed $R_{\widetilde T}^{\widetilde L}$.
This is also the disconnected character formula used in
Ruhstorfer's Lemma~2.9(b).

On the finite unsigned normalizer, the canonical torus
parameter is unique in its connected-source Weyl orbit:
every nonidentity paired reflection changes at least one
positive-coordinate $i$-colour to its $-i$-colour, whereas
the unsigned representatives retain the positive colour.
The two cosets $i\mu_{\ell^a}$ and $-i\mu_{\ell^a}$ are
disjoint because $\ell$ is odd.  Auxiliary central scalars
are retained on both sides.  Hence
$\widetilde N_{A,\Xi}=\widetilde N_{A,\widetilde\mu}$
for this finite parameter orbit.

Apply the local Morita functor to the torus-normalizer
character with degree-one relative label.  Its restriction
is consequently the sum of the conjugates of
$\widetilde\mu$, each once.  The Morita image is irreducible,
by the actual equivalence, rather than by the restriction
identity alone.  Its Clifford correspondent on the inertia
group of $\widetilde\mu$ restricts irreducibly to
$\widetilde\mu$ and is therefore an extension.
All physical squares and finite field loops are kept by
this genuine module construction.
\end{proof}

\paragraph{Global quotient-linear selftwists of the regular source.}
Arbitrary independent determinant twists on the rank-two
factors are not substituted for the global quotient-linear
group.  Its nontrivial selftwist in this canonical family is
the one dual to the component of Lemma~\ref{u-paired_moving_regular_transfer-component}.
Its orthogonal central shift is $-I$ and flips every paired
$i$-colour at once.  The actual correcting Weyl element is
\[
                  r_{\rm all}=\prod_jr_{e_j+e_{j+\delta}}=ac.
\]
It lies in $L$, fixes $S$ pointwise, and also normalizes
$K$: simultaneous negation sends difference roots to
difference roots and $c$ is unsigned.  Lang correction
inside the connected source torus provides its rational
representative without changing these properties.
On the torus parameter this is precisely
$\Xi\rho=\Xi^{r_{\rm all}}$ for the global selftwist
$\rho$.  Thus the automorphism and linear-twist
compatibilities of the actual type-$A$ torus map give
\[
 \pi(\psi\rho)=\pi(\psi^{r_{\rm all}})
              =\pi(\psi)^{r_{\rm all}}=\pi(\psi).
\]
The last equality uses $r_{\rm all}\in L$, acting inner
on the local image.  Central shifts with trivial
orthogonal image only change the auxiliary scalar label
and use ordinary quotient-linear naturality.  This is the
mechanism for the global selftwist compatibility; it is
not supplied by choosing arbitrary square roots for each
rank-two extension separately.

\begin{lemma}[The product bridge uses the connected product]\label{result-paired_moving_regular_transfer-5f9ca1245b}\label{u-paired_moving_regular_transfer-connectedbridge}
In the actual core--moving orthogonal product overgroup $M$,
let $M^\circ$ be its index-two connected product and let
$K_1$ be the moving factor.  For a paired moving source,
\[
 N_M(S)\subset M^\circ,\qquad
 M^\circ=K_1 N_{M^\circ}(S).
\]
The first assertion does not say $M=K_1N_M(S)$.
\end{lemma}
\begin{proof}
The disconnected coset of $M/M^\circ$ induces an odd signed
permutation on the moving orthogonal space.  If it normalized
$S$, correcting negative paired-root images by reflections
of the paired source would make that permutation unsigned.
Each correction changes two coordinate signs, so it preserves
the parity of the original signed permutation.  An unsigned
permutation has even sign parity.  This is a contradiction.
Thus the disconnected coset does not meet the normalizer.

The core part centralizes $S$.  A moving diagonal action
arising from the actual rational central fibre sends $S$ to
a rational conjugate under $K_1$: its algebraic inner
representative has Frobenius defect in the connected
centralizer $C_{K_1}(S)$, and Lang correction there makes
the conjugating representative rational without changing
its action on $S$.  This proves the displayed Frattini
factorization inside $M^\circ$.  It retains the common
rational central fibre rather than replacing it by a direct
product of independently rational factors.
\end{proof}

\begin{lemma}[Exact index-two Clifford transfer]\label{result-paired_moving_regular_transfer-fbb3538836}\label{u-paired_moving_regular_transfer-cliffordindextwo}
Let $M^\circ\triangleleft M\triangleleft A$, with
$|M:M^\circ|=2$.  Let $\mu\in\Irr(M^\circ)$ have inertia
group $M^\circ$ in $M$, and set
$\chi=\operatorname{Ind}_{M^\circ}^M\mu$.
Put $I=A_\mu$.  Then
\[
 A_\chi=M I,\qquad I\cap M=M^\circ,
 \qquad A_\chi/M\cong I/M^\circ.
\]
Projective representations associated to $\mu$ and $\chi$
can be chosen with the same quotient factor set under this
isomorphism.  Every actual extension of $\chi$ restricts on
the $\mu$-isotypic space to an actual extension of $\mu$ to
its corresponding inertia group.  Common ambient central
characters and actual generator loops are preserved.
\end{lemma}
\begin{proof}
For $r\in M\setminus M^\circ$ one has
$\chi|_{M^\circ}=\mu+\mu^r$.  Every element of $A_\chi$
either fixes $\mu$ or sends it to $\mu^r$; multiplication
by $r$ in the second case proves $A_\chi=M I$.  The other
two assertions follow from the assumed inertia group.

Take a projective representation $P$ of $I$ associated to
$\mu$, whose factor set is inflated from $I/M^\circ$.
Projective induction to $A_\chi$ gives an associated
representation of $\chi$.  Its quotient sections can all
be chosen in $I$, so its factor set is precisely the same
inflated quotient factor set.  Conversely, an actual
extension representation of $\chi$ has a unique
$\mu$-isotypic subspace, with multiplicity one.  Its
stabilizer is exactly $I$.  Restricting the existing
representation to that subspace gives an actual extension
of $\mu$.  In particular this argument also works when
the raw field/graph generator exchanges the two isotypic
spaces and its product with $r$ is the stabilizing
companion; no generator is replaced by an abstract outer
automorphism.

If a subgroup $Z$ of the common ambient center acts on
$\mu$ by a scalar character, then $r$ fixes $Z$, and it
acts by that same scalar on $\mu^r$ and on the induced
representation.  Every square, commutator, and finite
field-period word remains an equality in the original
representation and hence in its invariant isotypic
subspace.  This proves the claimed central and loop
compatibility.
\end{proof}

In the paired product problem the canonical moving
semisimple class is moved by the moving graph.  Consequently
characters of $M$ above the chosen canonical class are
induced from $M^\circ$.  Lemma~\ref{u-paired_moving_regular_transfer-connectedbridge}
permits the formal central-triple product construction
with $J=M^\circ$; Lemma~\ref{u-paired_moving_regular_transfer-cliffordindextwo} then transfers
the actual good extension supplied on $M$ to the required
inertia subgroup over $M^\circ$.  This preserves the full
shared center.  Copying a Frattini identity for $M$ would
miss precisely this index-two step.

\paragraph{The connected-product and finite-source interfaces.}
Proposition~\ref{u-paired_moving_regular_transfer-HJ} removes the affine Clifford-block
alignment obstruction for this pure moving factor: every
regular generic character has one constituent in each block
of its diagonal block orbit.  Quotient-linear compatible
regular correspondences can therefore be restricted by the
\emph{unique constituent in the chosen base block}.  For
$m\ge6$ its relevant field inertia quotient is cyclic by
Lemma~\ref{u-paired_moving_regular_transfer-othercentre}.  The ordinary character extensions
and the matched regular semiratios are then the concrete
premises of the central character-triple criterion.

The connected product and its central auxiliary torus are the
actual groups of
Lemma~\ref{u-paired_moving_regular_transfer-connectedbridge}
and Lemma~\ref{result-paired_moving_bridge_domain-26b499b1e0};
the disconnected index-two step is treated by
Lemma~\ref{u-paired_moving_regular_transfer-cliffordindextwo}.
The finite source comparison uses
Theorem~\ref{u-pure_paired_uniform_morita_source_primitive-uniform},
and Lemma~\ref{u-paired_all_relative_normalization-lemma}
identifies its regular map with the initial global and local
Morita maps on every retained relative character and every
quotient-linear translate. Proposition~\ref{prop:pure-paired-all-sector-diagonal-data}
supplies the corresponding regular-diagonal block equations.
These are statements about the specified pure paired domain;
the mixed $V_4/C_4$ source labels use their separate
central-product constructions.

\endgroup

\subsection{Finite local relative groups agree}\label{construction-paired_moving_bridge_domain}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname Uch\endcsname
\renewcommand{\Uch}{\operatorname{Uch}}
\else
\newcommand{\Uch}{\operatorname{Uch}}
\fi

\paragraph{Groups and domain.}
Let $G_1$ be the pure moving simply connected $D_m$ factor,
$m=2\delta w$, with canonical quarter-turn dual parameter $s$,
and let $S$ be its paired source torus.  Put
$L_1=C_{G_1}(S)^F$ and $N_1=N_{G_1^F}(S)$.
The effective type-$A$ number is
$e=\operatorname{ord}_\ell(\epsilon_Aq)=2\delta$.
Let $\widetilde G_1$ be a connected-center regular cover, and
$\widetilde K$ the actual proper Levi whose dual is
$C_{\widetilde G_1^*}(\widetilde s)$.
The parameter $\widetilde s$ is central in $\widetilde K^*$,
so its series on $\widetilde K^F$ is the linear twist $\xi_s$
of a unipotent series.  Let $\widetilde T=C_{\widetilde K}(S)$;
$S$ is a Sylow $e$-torus in $\widetilde K$, and
$\widetilde T$ is a torus.

The regular paired domain $\widetilde X$ is the set of the
global Bonnaf\'e--Rouquier images of the parameters
\[
 \xi_s\chi_{t,\beta_\eta}^{\widetilde K},\qquad
 t\in\widetilde T_\ell^*,\quad
 \eta\in\Irr\bigl(N_{C_{\widetilde K^*}(t)}
                         (\widetilde T^*)^F/\widetilde T^{*F}\bigr),
 \quad
 \beta_\eta=\pm I_{\widetilde T^*,1}^{C_{\widetilde K^*}(t)}(\eta).
\]
Every relative character $\eta$ is included.  This is not only
the height-zero subset.  Central auxiliary labels are included
in $t$ and $\xi_s$, and their quotient-linear translates are
included when taking the stable regular family.  Define
$X\subset\Irr(G_1^F)$ to be all constituents of restrictions
of these characters.  This is \emph{not} the set
$\mathcal G_d(G_1^F)$ of Cabanes--Sp\"ath Definition~4.13:
$S$ need not be Sylow $d$ in $G_1$.

On the local side let $\widetilde Y$ consist of all regular
normalizer characters above the canonical regular source and
all its central $\ell$-twists.  Equivalently, on the type-$A$
side they are
\[
 \bigl(\widetilde\Lambda(\Xi_t)\eta^*\bigr)
                  ^{N_{\widetilde K^F}(S)},
 \qquad \Xi_t=\xi_s|_{\widetilde T^F}\,\xi_t,
\]
with every relative $\eta$.  The local Morita map sends this
set to $\widetilde Y$.  Define $Y\subset\Irr(N_1)$ to be all
restriction constituents.  It is the complete local set above
the canonical source block, not all of $\Irr(N_1)$.

\begin{lemma}[Finite local relative groups agree]\label{result-paired_moving_bridge_domain-26b499b1e0}
For the canonical regular $d$-cuspidal source $\mu$ and any
chosen simply connected constituent $\lambda$,
\[
 N_{G_1^F}(L_1,\operatorname{Res}\mu)
                  =N_{G_1^F}(L_1,\lambda).
\]
The same restriction-orbit equality holds after the retained
odd-order central linear twists $\xi_t$.
For this paired canonical family the covering-character
inertia agrees as well, after the additional orientation
and global-center argument below.  The named proposition
alone does not assert that stronger equality.
\end{lemma}
\begin{proof}
The untwisted equality is precisely Enguehard,
Proposition~2.4.2(a).  For a retained central $\ell$-twist,
an element stabilizing the covering source preserves its
canonical $\ell'$-part and hence fixes $\lambda$ by the
untwisted equality.  Its semisimple odd-order central label
then fixes $\xi_t$: duality identifies these labels with
central $\ell$-elements, and the odd-order label cannot
be absorbed into the component's order-two central shift.
It therefore fixes $\lambda\xi_t$.  Conversely this constituent
determines the covering restriction orbit, proving the stated
restriction-orbit equality.

For the stronger covering-character equality, a normalizer
element can be corrected by $L$ to an unsigned moving
representative.  It fixes the positive-coordinate canonical
$i$-packet, including its actual Spin lift: with commuting
oriented plane elements $E_j$, $E_j^2=-1$, the quarter-turn
lift is $\widehat s=\prod_j(1+E_j)/\sqrt2$.
The inverse image of the positive-coordinate $GL_m$ centralizer
is connected (its determinant-square cover); hence it centralizes
$\widehat s$, not only its image in $SO_{2m}$.
In particular no hidden spin-kernel $z$ shift is introduced
by this unsigned correction.  If its action on the covering character differs
by a quotient-linear twist, the $\ell'$-part of that twist
is consequently either trivial or the actual global
order-two packet selftwist.  The latter is implemented by
$r_{\rm all}\in L$; it fixes the retained source torus
pointwise, so it is still a selftwist after every central
$\ell$-twist.  The odd-order part of the quotient-linear
twist is trivial on the common regular center: the
normalizer acts inner on that center's character.  Since
$\widetilde G/(GZ(\widetilde G))$ is a $2$-group, such an
odd-order twist must be trivial.  Thus the covering
character itself is fixed.  This argument is finite;
no field extension is deduced from it.
\end{proof}

\begin{lemma}[The type-$A$ local domain is one canonical block]\label{result-paired_moving_bridge_domain-a012713173}
Let $T=\widetilde T^F$, $Q=T_\ell$, and
$N_A=N_{\widetilde K^F}(S)$.  All characters of $N_A$ trivial
on $T_{\ell'}$ belong to its principal block.  After the
linear twist $\xi_s$, all local generic parameters above
$\xi_s|_{T_{\ell'}}$ belong to the corresponding one block.
\end{lemma}
\begin{proof}
The subgroup $T_{\ell'}$ is normal in $N_A$.  The summand
of the group algebra where it acts trivially is exactly
the group algebra of $N_A/T_{\ell'}$.  In this quotient,
$Q$ is a normal $\ell$-subgroup and is self-centralizing.
Indeed $C_{\widetilde K}(Q)=\widetilde T$: the monomial
cycle has effective order $e$ already on its elements of
order $\ell$, and its coordinate permutation action is
faithful.  This includes $\ell=3$.  Thus the quotient has
$C(Q)=Q$.

A normal $\ell$-subgroup lies in every block defect group.
The Brauer images at $Q$ of all block idempotents are
therefore nonzero.  But the centralizer algebra is $kQ$,
which has a unique block.  Orthogonality of the Brauer
images forces the quotient group to have exactly one
block, its principal block.  Twisting by the actual linear
character $\xi_s$ transports this statement, retaining
its values on normalizer generators.
\end{proof}

The type-$A$ generic global parameters belong to the
principal unipotent $e$-block before this twist: their
retained torus source is $(T,1)$ and their $e$-core is
empty because $m=ew$.  This is the ordinary type-$A$
block classification and the generalized Harish--Chandra
block membership theorem, for example Enguehard
Propositions~2.3.5--2.3.6.  It includes every $\eta$ above;
the restriction to generic $t\in T_\ell$ does not assert
that this parametrizes positive-height characters with
higher-order semisimple labels outside $T_\ell$.

The global regular Bonnaf\'e--Rouquier equivalence is
splendid.  At the characteristic toral base $Q$ its local
Morita module therefore carries the same Brauer pair.
Consequently $\widetilde X$ lies in the regular canonical
block $\widetilde B$, and $\widetilde Y$ lies in its actual
Brauer block $\widetilde b$.  Standard compatibility of
covering blocks with Brauer pairs makes their restrictions
cover the corresponding diagonal orbit of simply connected
blocks $B$ and $b_B$.  This paragraph requires that the
regular central $\ell$-torus be adjoined to $Q$ on both
sides; its adjunction does not change either normalizer.

\begin{lemma}[No local affine choice when character and block stabilizers agree]\label{result-paired_moving_bridge_domain-86c8fb4932}
\label{u-paired_moving_bridge_domain-localgood}
Let $D$ be the actual diagonal group, and suppose it acts
regularly on a global constituent orbit and on the matched
local constituent orbit with the same stabilizer $J$.
Suppose the blocks under the two regular blocks form
the corresponding $D/J$ orbits, so that each block has
exactly one constituent in its respective orbit.  Assume
the moving field action is trivial on $D$, the global
orbit admits a globally good origin, and the regular map
is equivariant for the actual normalizer-field companions.
Then the unique local constituent in $b_B$ has the usual
local diagonal--field stabilizer splitting.  It extends
to its actual normalizer-field inertia if the latter's
quotient over the local group is cyclic.
\end{lemma}
\begin{proof}
A globally good origin can be moved into $B$ by a
diagonal element.  Since fields act trivially on $D$, its
diagonal conjugate remains good: the change of each field
generator is inner modulo the regular center, and transport
of its actual extension retains all defining relations.
Write $E_X$ for the field projection stabilizing the
global constituent orbit.  Global splitting implies that
the chosen $\chi\in B$ is fixed by $E_X$, and therefore
$B$ is fixed by $E_X$.

For $e\in E_X$, Brauer-pair Frattini gives an actual
companion $ge$ normalizing $Q$; it fixes $b_B$ because it
fixes $B$ and the corresponding pair.  Regular equivariance
fixes the matched local constituent orbit.  Its unique
constituent $\psi\in b_B$ must therefore be fixed by $ge$.
Any mixed local diagonal--field stabilizer has its field
projection in $E_X$.  Multiply it by the inverse of the
just constructed pure normalizer-field stabilizer lift.
The result lies in the diagonal stabilizer of $\psi$.
This proves the required product splitting as actual
subgroups, not only equality of their sizes.

The normalizer-field inertia has cyclic quotient over
the local group.  An invariant irreducible character
extends across a cyclic quotient: an intertwiner for an
actual lift is normalized so that its power is the existing
matrix of that lift's finite period word.  This is a
genuine extension and retains the companion loop.  No
source-field extension or independent type-$A$ right
graph operator is assumed here.
\end{proof}

In the pure paired moving factor, the component computation
gives $D_\chi=D_B=J$ for generic characters.  The regular
quotient-linear map gives the same local selftwist group,
which has order two.  Clifford theory then gives
multiplicity one and two restriction constituents on both
sides: if $r$ is their number and $a$ their common
multiplicity, $a^2r=2$ forces $a=1,r=2$.  The block orbit
also has two elements.  The preceding Brauer-pair
certificate therefore gives precisely the unique points
required in Lemma~\ref{u-paired_moving_bridge_domain-localgood}.  For ordinary $D_m$
with $m\ge6$ the relevant graph is excluded by its action
on the other central line, so the field quotient is cyclic
and its action on the split $V_4$ diagonal group is trivial.
The paired $D_4$ boundary is transported to the established
toral source via triality, including its transported
Lang-diagonal field companion.

\paragraph{Direct character-triple criterion.}
The ordinary relation $\geq_c$ follows directly from
Ruhstorfer's criterion, Theorem~2.1 in
\emph{Jordan decomposition for the Alperin--McKay
conjecture}, once the globally good and locally good
constituents above are selected.  Its clauses (i),(ii)
are global goodness and Lemma~\ref{u-paired_moving_bridge_domain-localgood}; clause
(iii) follows from regular equivariance and the matched
diagonal stabilizers.  For clause (iv), take the Clifford
correspondents of matched regular characters on their
inertia groups.  Multiplicity one makes these actual
extensions.  Quotient-linear semiratios restrict to
these correspondents exactly because a field companion
fixing the selected constituent preserves its isotypic
summand.  Their common regular central character is
retained by the global and local Morita modules and the
type-$A$ torus map.  Thus no simply connected equivariant
Bonnaf\'e--Rouquier extension across the additional inner
$N(K)/K$ generator occurs among these four premises.
The block clause (v) is the covering-block certificate of
Proposition~\ref{prop:pure-paired-all-sector-diagonal-data}.
At the present connected-product step only the ordinary
central relation $\geq_c$ is used; the full block relation
is applied after that certificate.

\paragraph{Exact connected product interface.}
Let $M^\circ$ be the actual rational central product of
the moving factor $G_1^F$ and the residual core, including
the shared rational central fiber; let
$A=\widetilde M\,\underline E(M)$,
$A_0=A_X$ be the stabilizer of the chosen canonical moving
class domain, and $J_0=M^\circ$.  The coupled graph moves
this domain, so one must not replace $A_0$ by $A$ at this step.
Then
$A_0=J_0N_{A_0}(S)$,
$J_0=G_1^F N_{J_0}(S)$ and
$N_M(S)\subseteq M^\circ$.  The formal construction in
Cabanes--Sp\"ath Proposition~6.3(c), equivalently the
normal-subgroup central-triple construction cited there,
applies with overgroup $A_0$ to the stable domain $X\to Y$.
Its exact output is
\[
 \Pi:\Irr(J_0\mid X)\ \longrightarrow\
              \Irr(N_{J_0}(S)\mid Y),
\]
and it retains every residual core character $\phi_2$:
\[
 \Pi\bigl(\Irr(J_0\mid\phi_1\cdot\phi_2)\bigr)
 =\Irr\bigl(N_{J_0}(S)\mid\Omega_1(\phi_1)\cdot\phi_2\bigr).
\]
There is no height-zero restriction on $\phi_1$ or on its
relative $\eta$.  There is likewise no restriction on
$\phi_2$ except that the displayed central product character
is well defined, meaning that its shared central characters
match.  Quotient sections and their factor sets are the
ones of the moving $\geq_c$ relation; the residual factor
is retained by the central-triple construction.

The disconnected coset of $M/M^\circ$ moves the canonical
moving semisimple class.  Its corresponding characters are
therefore induced from $M^\circ$ with inertia exactly
$M^\circ$.  The index-two isotypic-space argument transfers
the extension supplied on $M$ to the actual stabilizing
inertia over $M^\circ$.  It preserves the common full center
and all actual field/graph companion period words.  Using
$M$ itself in the Frattini factorization would be incorrect
for a paired source.  More explicitly, if
$\mu\in\Irr(M^\circ\mid X)$,
$\chi=\operatorname{Ind}_{M^\circ}^M\mu$ and
$I=A_\mu$, then $I\subseteq A_0$,
$A_\chi=MI$, $I\cap M=M^\circ$, and
$A_\chi/M=I/M^\circ$.  Quotient sections in $I$ retain the
same factor set through induction.

\paragraph{Domain of the construction.}
For the pure ordinary $D_m$ factor with $m\ge6$, the source
and normalizer data are instantiated on the same connected-centre
embedding and characteristic toral base. The individual global
and local Morita sectors, common source extension and stable
source transversal are constructed in
Theorem~\ref{u-pure_paired_uniform_morita_source_primitive-uniform}
and Lemma~\ref{u-pure_paired_uniform_morita_source_primitive-transversal}.
The quotient-linear and actual field transports are those of
Section~\ref{construction-paired_moving_coherent_family};
Lemma~\ref{u-paired_all_relative_normalization-lemma}
retains every relative character. Global good origins use
\cite[Theorem~A]{Sp25}, while
Proposition~\ref{prop:pure-paired-all-sector-diagonal-data}
binds the local splitting and covering-Brauer certificate to
this same source map. The mixed $V_4/C_4$ component comparison
is handled by the separate mixed-source constructions.

\endgroup

\subsection{Exact selftwists, restrictions, and no fusion}\label{construction-pure_paired_uniform_morita_source_primitive}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname Res\endcsname
\renewcommand{\Res}{\operatorname{Res}}
\else
\newcommand{\Res}{\operatorname{Res}}
\fi
\ifcsname Ind\endcsname
\renewcommand{\Ind}{\operatorname{Ind}}
\else
\newcommand{\Ind}{\operatorname{Ind}}
\fi
\ifcsname St\endcsname
\renewcommand{\St}{\operatorname{St}}
\else
\newcommand{\St}{\operatorname{St}}
\fi

\paragraph{Hypotheses and inputs.}
Let $p,\ell$ be distinct odd primes, $q=p^f$, and
\begin{equation}
 \epsilon_A\in\{1,-1\},\qquad
 e=\operatorname{ord}_{\ell}(\epsilon_Aq)=2\delta,\qquad
 m=2\delta w\geq6.                                      \label{u-pure_paired_uniform_morita_source_primitive-eq-U1}
\end{equation}
There is no parity restriction on $\delta$ and no congruence
restriction on $q$ modulo four.  Let $G$ be the actual pure moving
simply connected group of type $D_m$, $S$ its paired source torus,
$L=C_G(S)^F$, and $N=N_{G^F}(S)$.  A tilde denotes the given
connected-center regular embedding.  Set
\begin{equation}
 \widetilde L=C_{\widetilde G}(S)^F,
 \quad\widetilde N=N_{\widetilde G^F}(S),
 \quad\widehat N=NE,
 \quad\widehat A=\widetilde L\widehat N.
                                                               \label{u-pure_paired_uniform_morita_source_primitive-eq-U2}
\end{equation}
Here $E$ consists of the actual ordinary source-normalizing field
companions, with their original finite period words.  The canonical
pure moving class has field-only outer projection: the graph moves
the nonvector component line, as proved by the Clifford-plane
calculation in Section~\ref{construction-paired_moving_regular_transfer}, Lemma
\emph{The other central line excludes the ordinary graph}.  This
calculation is independent of the character's value on the vector
kernel.  The group $G^F$ is split, fields act trivially on its
diagonal $V_4$, and $\widehat N/N$ is cyclic.  Arbitrary subgroups
of the actual field group are included.

The inputs precede any pure full-block theorem.  They are the
regular global and local Bonnaf\'e--Rouquier modules and the
actual inherited regular type-$A$ torus map of
Section~\ref{construction-actual_regular_type_a_torus_module_transport},
\eqref{u-actual_regular_type_a_torus_module_transport-eq-K1}--\eqref{u-actual_regular_type_a_torus_module_transport-eq-K8a} and its final theorem, followed by the local module in
Section~\ref{construction-paired_moving_regular_transfer}, Proposition
\emph{Regular source extension from the local Morita module};
the exact finite source and parameter domain in
Section~\ref{construction-paired_moving_bridge_domain}; and the strict
quotient-character operators, chamber correction, and literal
cyclic normalization in Section~\ref{construction-paired_moving_coherent_family}.
The named primary inputs are Ruhstorfer, Theorems 5.8 and 5.11 of
\emph{Derived equivalences and equivariant Jordan decomposition},
the quotient-character and center identities in Lemmas 2.9--2.10
of \emph{Jordan decomposition for the Alperin--McKay conjecture},
and the type-$A$ construction reformulated in Cabanes--Sp\"ath
Proposition 4.14(a).  The finite torus input lives on the
actual determinant-root and extra-center Levi, not only on
$GL_m(q)$; its full $\mu_m$ centre, all torus characters,
even linear twists, and actual returning words are retained.
Global $\mathbf A(\infty)$ supplies globally
good ordinary-$D$ origins.  These are permitted established
inputs.  No combined factor map, combined source extension, pure
quarter full map, or recursively completed moving theorem is used.

\paragraph{The same finite family, rather than an unspecified label.}
Let $\mathcal M$ be the regular source family $\mu_t$ obtained from
the canonical quarter parameter and every retained central odd
toral label $t$, together with \emph{all}
$\Lin(\widetilde L/L)$ translates.  All auxiliary central scalars
and the actual regular central $\ell$-torus are retained.  The
global regular map, type-$A$ torus map, and local Morita module
define a specific family $\mathcal P$ of regular local characters
$\widetilde\psi_t$: on the type-$A$ side the relative character
is $1$, and its extension is the established finite torus
extension.  This is a definition through that module, not a
subsequent choice of a Whittaker extension.  The strict operators
$M_\rho$ on the same module give
\begin{equation}
 M_\rho M_\sigma=M_{\rho\sigma},\qquad
 T_yM_\rho T_y^{-1}=M_{\rho^y},\qquad
 T_y^r=D(y^r).                                          \label{u-pure_paired_uniform_morita_source_primitive-eq-U3}
\end{equation}
The last equation uses the actual companion $y$ and its actual
loop.  If chamber correction places $y^r$ in the inverse-Levi
coset, its cyclic quotient over the type-$A$ Levi has order $2r$;
the final word is normalized there.  All three equations are
module equations.  In the negative effective sign this uses the
actual unitary torus and its signed wrap; it does not replace
$q^\delta-1$ by $q^\delta+1$ or change the original field.
Each character image and its coefficient-one restriction is
formed in an \emph{individual genuine Morita sector}.  The
direct sum of all central translates is only a transport family:
distinct right idempotents can correspond to the same left series
when a central shift is a selftwist.  That aggregate is not used
as a Morita equivalence or as a uniqueness argument.  If two
right sectors have the same left image, their difference is the
actual global $r_{\rm all}$ selftwist below; its conjugation
compatibility identifies their finite local images in the actual
orbit quotient.

\begin{lemma}[Exact selftwists, restrictions, and no fusion]\label{result-pure_paired_uniform_morita_source_primitive-5ba780347b}
\label{u-pure_paired_uniform_morita_source_primitive-finite}
For $\mu\in\mathcal M$ and its Morita-defined
$\widetilde\psi\in\mathcal P$, the quotient-linear selftwist
groups both have order exactly two.  Their restrictions have
multiplicity one and two regular-diagonal constituents.  For a
chosen $\lambda\in\Irr(L\mid\mu)$,
\begin{equation}
 N_{\Res\mu}=N_\lambda=N_\mu.                           \label{u-pure_paired_uniform_morita_source_primitive-eq-U4}
\end{equation}
There is exactly one $\psi\in\Irr(N\mid\widetilde\psi)$ above
the $N$-orbit of $\lambda$, and
\begin{equation}
 \psi|_L=\sum_{n\in N/N_\lambda}\lambda^n,
 \qquad
 \psi(1)=[N:N_\lambda]\lambda(1).                       \label{u-pure_paired_uniform_morita_source_primitive-eq-U5}
\end{equation}
Every $\lambda$-isotypic space has dimension $\lambda(1)$.
Distinct members of the displayed $N$-orbit lie in distinct
$\widetilde L$-orbits.  At the canonical zero odd tag,
$N_\lambda=N$ and $\psi|_L=\lambda$ is irreducible.
\end{lemma}
\begin{proof}
The actual pointwise-source component and inverse-label
calculations give
$A_{L^*}(s)^F=A_{G^*}(s)^F=C_2$, and the same equalities at $st$.
They fix every retained unipotent relative label.  Regular duality
therefore gives exactly two selftwists of $\mu$, from the actual
\emph{global} quotient-linear group.  Independent determinant
twists on individual rank-two factors are not substituted for
this group.

The nonidentity selftwist is realized by
$r_{\rm all}=\prod_jr_{e_j+e_{j+\delta}}\in L$, which fixes $S$
pointwise, normalizes the type-$A$ Levi, and satisfies
$\Xi\rho=\Xi^{r_{\rm all}}$ on its torus parameter.  Actual
linear and automorphism covariance of the type-$A$ map and the
local Morita module then make it a selftwist of
$\widetilde\psi$.  There are no additional ones.  Indeed
$\widetilde\psi\rho=\widetilde\psi$ forces $\mu\rho$ to be an
$N$-conjugate of $\mu$ on restriction to $\widetilde L$.
Both covering sources have the same restriction orbit in $L$.
The strengthened covering-character equality in
Section~\ref{construction-paired_moving_bridge_domain}, Lemma
\emph{Finite local relative groups agree}, then makes the
conjugating normalizer fix $\mu$ itself, so $\mu\rho=\mu$.
That strengthening uses the unsigned positive-$i$ orientation,
its actual Spin lift, the global $r_{\rm all}$ selftwist, and
the retained regular-center character.  Enguehard 2.4.2(a)
alone supplies the first equality in \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U4}, not its final one.

For an irreducible restriction with common multiplicity $a$
and number of constituents $r$, Clifford theory gives
$|\St|=a^2r$.  Thus $a^2r=2$ implies $a=1,r=2$ on both
sides.  This conclusion would not follow from an order-four
selftwist group.  In particular no split-even $V_4$ extension
is inferred from selftwist order alone.

Within one individual genuine Morita sector, the regular module
of the input proposition has its
$\mu$-Clifford correspondent extending $\mu$ to
$\widetilde N_\mu$.  Its degree is $\mu(1)$, and induction
has degree $[N:N_\mu]\mu(1)$, since
$\widetilde N=N\widetilde L$.  Hence every ordinary local
constituent has degree $[N:N_\lambda]\lambda(1)$.
An ordinary local constituent above $\lambda$ restricts to
an $N$-orbit with at least that degree.  Equality forces
precisely \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U5}.  There are two ordinary source diagonal
orbits in the regular restriction, and two ordinary local
constituents; \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U4} forbids an $N$-element from fusing the
two source restrictions.  These match bijectively.

More explicitly, if $\lambda^n$ is $\widetilde L$-conjugate
to $\lambda$, then $n\in N_{\Res\mu}=N_\lambda$ and the
two characters are equal.  At $t=0$ the unsigned type-$A$
normalizer preserves the uniform canonical torus parameter;
\eqref{u-pure_paired_uniform_morita_source_primitive-eq-U4} makes every normalizer fix each source constituent.
This proves the final assertion without a rational direct
product decomposition of $\delta$ root factors.
\end{proof}

\begin{lemma}[All linear translates give a unique ordinary family]\label{result-pure_paired_uniform_morita_source_primitive-c9de8bfcaa}
\label{u-pure_paired_uniform_morita_source_primitive-unique}
Let $\mathcal S$ be all ordinary source constituents of
$\mathcal M$ and let $\mathcal Y_1$ be all ordinary local
constituents of $\mathcal P$.  The relation \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U5} defines a
bijection
\begin{equation}
       \mathcal S/N\longleftrightarrow\mathcal Y_1.
                                                               \label{u-pure_paired_uniform_morita_source_primitive-eq-U6}
\end{equation}
It is equivariant for the full actual $\widehat A$ action.
In particular the Morita-defined local character above a fixed
ordinary source orbit is independent of its regular covering
source, and
\begin{equation}
       \widehat A_\lambda\leq\widehat A_\psi,
       \qquad \widetilde L_\lambda=\widetilde L_\psi.
                                                               \label{u-pure_paired_uniform_morita_source_primitive-eq-U7}
\end{equation}
\end{lemma}
\begin{proof}
Multiplicity one shows that a constituent $\lambda$ extends
to $\widetilde L_\lambda$ through its existing
$\lambda$-Clifford correspondent in $\mu$.  Since
$\widetilde L/L$ is abelian, every regular irreducible
covering $\lambda$ is $\mu\rho$ for some
$\rho\in\Lin(\widetilde L/L)$.  This is Clifford theory
and Gallagher on that correspondent; no blanket maximal
extendibility theorem for a larger family is needed.
Lang's theorem for the connected source kernel identifies
\begin{equation}
 \widetilde L/L=\widetilde N/N
                =\widetilde G^F/G^F.                    \label{u-pure_paired_uniform_morita_source_primitive-eq-U8}
\end{equation}
The module operators \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U3} therefore take the same covering
source translate to the same local translate
$\widetilde\psi\rho$.  A quotient-linear translate restricts
to the same ordinary local characters.  Lemma~\ref{u-pure_paired_uniform_morita_source_primitive-finite}
identifies the unique one above the given $N$-orbit.

Actual companions retain the central-translate family and
the relative label $1$; an induced automorphism of the
relative group fixes its trivial character.  The module
transport in \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U3}, not this last character observation alone,
ensures that it retains the \emph{same} finite torus extension
and the same local Morita source map.  Thus \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U6} is actually
equivariant.  Any element fixing $\lambda$ fixes its orbit
and therefore fixes $\psi$, proving the containment.
Conversely $d\in\widetilde L_\psi$ sends $\lambda$ to a
source constituent of $\psi|_L$.  It is at the same time
$\widetilde L$-conjugate to $\lambda$.  No fusion in
Lemma~\ref{u-pure_paired_uniform_morita_source_primitive-finite} makes it equal to $\lambda$.  This
proves the stabilizer equality in \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U7}.
\end{proof}

\begin{lemma}[Actual source transversal and simultaneous splitting]\label{result-pure_paired_uniform_morita_source_primitive-95b941c720}
\label{u-pure_paired_uniform_morita_source_primitive-transversal}
There is a $\widehat N$-stable $\widetilde L$-transversal
$\mathcal T\subseteq\mathcal S$.  Every
$\lambda\in\mathcal T$, with matched $\psi$, satisfies
\begin{equation}
 (\widetilde L\widehat N)_\lambda
       =\widetilde L_\lambda\widehat N_\lambda,
 \qquad
 \lambda\text{ extends genuinely to }\widehat N_\lambda.
                                                               \label{u-pure_paired_uniform_morita_source_primitive-eq-U9}
\end{equation}
For that extension every original companion word remains
the matrix of its actual element of $N_\lambda$.
\end{lemma}
\begin{proof}
The pointwise component and inverse-label proof gives
$H_\chi=J_B$ on the regular global domain.  Lemma~\ref{u-pure_paired_uniform_morita_source_primitive-finite}
gives the same local selftwists and diagonal stabilizer.
The global and local restrictions have two constituents
and the actual block orbit has two elements, so there
is exactly one constituent in each specified lower block.
The regular global/local map is equivariant, with the
same all-linear family.  Global $\mathbf A(\infty)$ good
origins and Lemma \emph{No local affine choice when character
and block stabilizers agree} of
Section~\ref{construction-paired_moving_bridge_domain} therefore give
a $\widehat N$-stable $\widetilde N$-transversal
$\mathcal T_N$ of $\mathcal Y_1$ and actual local splitting
\begin{equation}
 (\widetilde L\widehat N)_\psi
       =\widetilde L_\psi\widehat N_\psi.                \label{u-pure_paired_uniform_morita_source_primitive-eq-U10}
\end{equation}
Here replacing $\widetilde N$ by $\widetilde L$ in the
diagonal part is valid because $\widetilde N=N\widetilde L$
and $N$ acts inner on its characters.  This use concerns
ordinary block fibres and canonical relative label $1$;
it does not assume any combined factor map.

For each $\psi\in\mathcal T_N$ include in $\mathcal T$
\emph{all} constituents of $\psi|_L$.  They form one $N$-orbit
by \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U5}.  Distinct members of this orbit lie in distinct
$\widetilde L$-orbits, and \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U6} shows that every source
$\widetilde L$-orbit is represented exactly once.  If a
companion sends a chosen local character to another
one in $\mathcal T_N$, it sends its whole restriction
constituent set to the other's.  Thus $\mathcal T$ is
$\widehat N$-stable.  This is the required $N$-compensation
step when nonzero toral tags are permuted; choosing one
source constituent without its $N$-orbit would not suffice.

For $a\in(\widetilde L\widehat N)_\lambda$, \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U7} puts
$a$ in the stabilizer of $\psi$.  Write $a=dh$ using \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U10},
where $d\in\widetilde L_\psi$ and
$h\in\widehat N_\psi$.  By \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U7}, $d$ fixes $\lambda$;
then $h$ fixes $\lambda$ as well.  This proves \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U9}'s
simultaneous splitting.

The quotient $\widehat N_\psi/N$ is cyclic.  An invariant
irreducible module of $N$ extends across that actual
quotient: for an actual lift $u$ of order $r$ modulo $N$,
choose an intertwiner $U$ and normalize its scalar so
that $U^r=D(u^r)$.  The word $u^r\in N$ is evaluated in
the existing finite module.  Thus $\psi$ has a genuine
extension to $\widehat N_\psi$.  By \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U7}, every element of
$\widehat N_\lambda$ preserves its $\lambda$-isotypic
space.  By \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U5} that space has dimension $\lambda(1)$.
The restriction of the existing matrices to this space
extends $\lambda$ to the full $\widehat N_\lambda$.
All squares, commutators, central scalars, and field
loops restrict unchanged.  An extension merely to
$\widehat N_\lambda\cap\widehat N_\psi$ would have been
insufficient without the independently proved containment.
\end{proof}

\begin{theorem}[Uniform source and the same full regular map]\label{result-pure_paired_uniform_morita_source_primitive-103c52849e}
\label{u-pure_paired_uniform_morita_source_primitive-uniform}
In \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U1}--\eqref{u-pure_paired_uniform_morita_source_primitive-eq-U2} there is a $\widehat N$-equivariant finite
extension map $\Lambda$ on the retained ordinary source
family, a genuine extension $\Lambda^+(\lambda)$ to the
full ordinary source inertia for each member of a stable
transversal, and a
$\Lin(\widetilde N/N)\rtimes\widehat N$-equivariant
regular extension map $\widetilde\Lambda$ on $\mathcal M$.
The last map is the original Morita-defined finite map.
The resulting canonical local family is exactly
$\mathcal Y_1$ from the original relative-label-$1$ input,
with every regular linear translate.  All retained
relative $\eta$, including the height-zero subset, may
therefore be formed using this same map.  The statement
holds in both vector-central sectors and for even as
well as odd $\delta$.
\end{theorem}
\begin{proof}
For \emph{every} $\lambda\in\mathcal S$, define
$\Lambda(\lambda)$ directly as the $\lambda$-Clifford
correspondent of the unique Morita-defined $\psi$ in
\eqref{u-pure_paired_uniform_morita_source_primitive-eq-U6}, on $N_\lambda$.  By \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U5} it is an extension.
Equivariance of \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U6} and naturality of Clifford
correspondence make this finite map $\widehat N$-equivariant
on all of $\mathcal S$.  The genuine upper extension
$\Lambda^+(\lambda)$ for $\lambda\in\mathcal T$ is the
restriction of the module in Lemma~\ref{u-pure_paired_uniform_morita_source_primitive-transversal}.
The transversal is a $\widehat N$-stable
$\widetilde L$-transversal, not a set of $\widehat N$-orbit
representatives: an opposite diagonal orientation need
not be reachable by $\widehat N$-conjugation.  Thus the
direct definition on every source is essential.  This
chooses the finite $\Lambda$ \emph{before} using a lifting
theorem; Proposition 2.3 needs its restriction to
$\mathcal T$.

Apply Cabanes--Sp\"ath, \emph{The McKay Conjecture on character
degrees}, arXiv:2410.20392v2, Proposition 2.3
(\url{https://arxiv.org/html/2410.20392v2}), with
\begin{equation}
 X=\widetilde L,\quad A=\widetilde N,\quad
 \widehat A=\widetilde L\widehat N,
 \quad X_0=L,\quad A_0=N,\quad\widehat A_0=\widehat N.
                                                               \label{u-pure_paired_uniform_morita_source_primitive-eq-U11}
\end{equation}
The exact connected-kernel factorization gives
$\widetilde N=N\widetilde L$, $N\cap\widetilde L=L$,
$\widehat A\cap\widetilde G^F=\widetilde N$, and the
required abelian quotient.  On this retained stable
family maximal extendibility $L\lhd\widetilde L$
follows from the source multiplicity-one calculation
in Lemma~\ref{u-pure_paired_uniform_morita_source_primitive-finite}: the existing source Clifford
correspondent extends $\lambda$ to
$\widetilde L_\lambda$.  Lemma~\ref{u-pure_paired_uniform_morita_source_primitive-transversal} supplies
the stable $\widetilde L$-transversal and its equivariant
extension map.  The proof of Proposition 2.3 is orbitwise,
so these hypotheses on the retained stable family suffice.
It yields the asserted full regular map and linear
covariance.

In this common-extension construction the prescribed finite map
is used on the chosen transversal. For a regular source $\rho$,
let $\tau\in\mathcal T$ be its unique selected ordinary constituent
and $\beta$ its $\tau$-Clifford correspondent on $X_\tau$.
The common extension uses $\Lambda(\tau)$ restricted to
$B=(A_0)_\beta$, then induces from $X_\tau B$ to $A_\rho$.
In general $B$ can be smaller than $(A_0)_\tau$; no full
$X$-covariance of arbitrary ordinary extensions off the
transversal is required. For $\xi\in\Lin(A/A_0)$, the same
construction replaces $\beta$ by $\beta\xi|_{X_\tau}$ and
tensors its common extension by $\xi$. If $\rho\xi|_X=\rho$,
uniqueness of the Clifford correspondent forces
$\xi|_{X_\tau B}=1$, so the induced coset module still has
that selftwist. Thus all regular linears, including selftwists
of nonlinear regular sources, are included. Equality with a
previously prescribed regular map requires the separate
common-extension comparison below.

It remains to check equality with the \emph{initial}
Morita-defined regular map.  Otherwise relative label
$1$ could silently change.  For a fixed $\mu$ and selected
$\lambda$, \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U4}, the exact factorization, and no fusion give
\begin{equation}
 \widetilde N_\mu=\widetilde L N_\lambda,
 \quad
 \widetilde N_\lambda=\widetilde L_\lambda N_\lambda,
 \quad
 \widetilde L_\lambda\cap N_\lambda=L.                \label{u-pure_paired_uniform_morita_source_primitive-eq-U12}
\end{equation}
Let $\mu_\lambda$ be the existing $\lambda$-Clifford
correspondent of $\mu$ in $\widetilde L_\lambda$.
The initial Morita module restricted to its
$\lambda$-isotypic space is a common extension of
$\mu_\lambda$ and $\Lambda(\lambda)$ to
$\widetilde N_\lambda$.  These subgroups generate
$\widetilde N_\lambda$, so a common extension with those
two fixed restrictions is unique.  Concretely a ratio
of two such extensions is a quotient-linear character
trivial on both generating subgroups, hence trivial.
The common extension constructed in Proposition 2.3
is consequently this very one.  Induction to
$\widetilde N_\mu=\widetilde L N_\lambda$ reconstructs
the initial Morita extension of $\mu$.  This proves
equality of maps, not just equality of sets of characters.

No step has used an odd-$\delta$ rational product of
$A_1$ factors.  In particular the extra fixed central
kernel and Lang coinvariant present for even $\delta$
are already in the actual groups and the actual Morita
module; they have not been discarded because a central
character happens to kill one fixed kernel.  Since
central scalars and \eqref{u-pure_paired_uniform_morita_source_primitive-eq-U3}'s defining loops are retained
through invariant subspaces and common extensions,
both congruence and vector-central sectors are covered.
\end{proof}

\paragraph{The normalization of every relative label.}
The following argument fixes the stronger identification with the
initial global and local Morita maps. Equality at relative label
$1$ alone would not determine a parametrization of the other
irreducible relative characters.

\begin{lemma}[The same paired map on every relative character]
\label{u-paired_all_relative_normalization-lemma}
In the regular pure paired scope of the preceding constructions,
fix the type-$A$ unipotent generalized Harish--Chandra
parametrization once. Choose the relative-group isomorphisms in
Rossi's construction by the actual common normalizer quotient.
Then the regular Rossi map formed with the reconstructed
$\widetilde\Lambda$ is the initial global/type-$A$/local Morita
map on every retained relative character. This includes all
regular quotient-linear translates.
\end{lemma}
\begin{proof}
All algebraic groups in this proof are in the connected-centre
regular cover; we suppress the tildes in the group names.
Let $\mathbb K$ be an algebraically closed splitting field
of characteristic zero for the finite groups used below.
Write $\mathbf M$ for the positive-coordinate type-$A$ Levi
called $\widetilde{\mathbf K}$ above, and write
$\mathbf L=C_{\mathbf G}(S)$ and
$\mathbf T=\mathbf L\cap\mathbf M$. Thus $\mathbf T$ is
the full rational torus, including its actual regular centre.
The canonical dual parameter satisfies
$C_{\mathbf G^*}(s)=\mathbf M^*$ and is central in
$\mathbf M^*$. For a retained central odd tag $t$, the
source parameter $st$ satisfies
\begin{equation}
 C_{\mathbf L^*}(st)=\mathbf T^*,\qquad
 C_{\mathbf G^*}(st)=C_{\mathbf M^*}(t)=:\mathbf C_t.
 \label{u-paired_all_relative_normalization-eq-1}
\end{equation}
The first equality holds because the two canonical eigenvalues
in every paired rank-two factor remain distinct after the
central odd twist. For the second, the commuting factors $s,t$
have coprime orders, so each is a power of $st$; hence
$C_{\mathbf G^*}(st)=C_{\mathbf G^*}(s)\cap
C_{\mathbf G^*}(t)$. These equalities also hold after an
ambient central dual shift $z$: it does not change any of the
three centralizers. In particular no oddness restriction is
placed on $z$.

Here the generalized Harish--Chandra order is the physical
$d=\operatorname{ord}_\ell(q)$. The effective type-$A$ number
$e=\operatorname{ord}_\ell(\epsilon_Aq)$ is only the earlier
cycle bookkeeping. The actual dual source $S^*$ is a
$\Phi_d$-torus and
$C_{\mathbf C_t}(S^*)=C_{\mathbf L^*}(st)=\mathbf T^*$.
Thus $\mathbf T^*$ is $d$-split in $\mathbf C_t$, and
$(\mathbf T^*,1)$ is its unipotent $d$-cuspidal pair.
This supplies Rossi's physical $d$ hypothesis for the common
unipotent bijection even at repeated, nonprimitive or deeper
retained odd tags; the effective unitary order is not
substituted into that hypothesis.

Put $T=\mathbf T^F$, $L=\mathbf L^F$,
$N_A=N_{\mathbf M^F}(S)$ and $N=N_{\mathbf G^F}(S)$.
Let $\Xi_t$ be the retained torus parameter and let $\Sigma_t$
be the positive irreducible character associated with
$R_{\mathbf T}^{\mathbf L}(\Xi_t)$. The preceding finite
factorization and the unique positive-$i$ orientation give
\begin{equation}
 N=LN_A,\quad L\cap N_A=T,\quad
 (N_A)_{\Xi_t}=(N_A)_{\Sigma_t},\quad
 N_{\Sigma_t}=L(N_A)_{\Xi_t}.
 \label{u-paired_all_relative_normalization-eq-2}
\end{equation}
Thus inclusion induces an actual isomorphism
\[
 j_t:W_A(t):=(N_A)_{\Xi_t}/T
       \longrightarrow W_G(t):=N_{\Sigma_t}/L.
\]
Use the same full algebraic torus and its dual root datum.
For a representative $n\in(N_A)_{\Xi_t}$, let $w_n$ be its
action on the character lattice of $\mathbf T$. Its dual action
$w_n^*$ on the character lattice of $\mathbf T^*$, identified
with the cocharacter lattice of $\mathbf T$, is defined by
$\langle w_n x,w_n^*y\rangle=\langle x,y\rangle$.
This is root-datum duality, not merely the action on a finite
group of torus characters. The actual unsigned rotation and
packet words give these same dual signed-permutation matrices.
Positive-$i$ preservation and the retained torus tag imply that
$w_n^*$ fixes $st$. Lang's theorem in the connected dual torus
lifts it to a rational normalizer class in
$N_{\mathbf C_t}(\mathbf T^*)^{F^*}/\mathbf T^{*F^*}$.
Toral corrections vanish in this quotient. In particular
duality of finite torus characters has the equation
$\Xi_u^n=\Xi_{u^{w_n^*}}$ with the corresponding action
convention, for every retained dual parameter $u$.
The relative-group isomorphisms of Rossi
Corollary~3.3 can consequently be fixed so that
\begin{equation}
 i_G\circ j_t=i_A,
 \qquad
 i_A:W_A(t)\longrightarrow
 N_{\mathbf C_t}(\mathbf T^*)^{F^*}/\mathbf T^{*F^*}.
 \label{u-paired_all_relative_normalization-eq-3}
\end{equation}
Indeed both sides send $nT$ to the class with lattice action
$w_n^*$ on the same dual torus; the actual component quotient
is generated by these representatives. Connected central and
Lang factors have trivial image on both sides. This choice is
transported when an actual companion sends the source to another
one. It therefore has the automorphism covariance of
Corollary~3.3, and its same-centralizer identification under a
central dual shift. It does not choose an abstract automorphism
of a relative wreath group independently on the two sides.

Fix one unipotent bijection
$I^{\mathbf C_t}_{(\mathbf T^*,1)}$ in this same group and
use it on both sides of \eqref{u-paired_all_relative_normalization-eq-3}.
This is the type-$A$ choice in the earlier generic parameter
construction; its transport under actual companions fixes the
other members of the family. For $\eta\in\Irr(W_A(t))$, put
$\beta_\eta=I^{\mathbf C_t}_{(\mathbf T^*,1)}
(\eta^{i_A})$. The torus Jordan decomposition sends $\Xi_t$
to $1$, and \eqref{u-paired_all_relative_normalization-eq-1}
identifies the unipotent source of $\Sigma_t$ with this same $1$.
Rossi's definition (3.1) therefore sends $\eta^{j_t}$ to
$J_{\mathbf G,st}^{-1}(\beta_\eta)$.

On the type-$A$ side the positive generic character is
$\xi_s J_{\mathbf M,t}^{-1}(\beta_\eta)$, where $\xi_s$
is the central linear character dual to $s$. The sign in this
step is fixed by the positive Jordan decomposition. Let
$\mathcal R_{\mathbf M}^{\mathbf G}$ denote alternating
Deligne--Lusztig induction and put
\begin{equation}
 R_{\mathbf M}^{\mathbf G,+}
       =\epsilon_{\mathbf G}\epsilon_{\mathbf M}
                          \mathcal R_{\mathbf M}^{\mathbf G},
 \qquad
 (R_{\mathbf M}^{\mathbf G,+}\theta)(1)
       =\frac{|\mathbf G^F|_{p'}}{|\mathbf M^F|_{p'}}\theta(1).
 \label{u-paired_all_relative_normalization-eq-4a}
\end{equation}
This is the normalized induction of \cite[Section~1.3.1,
(1.3.1.2)]{Eng13}, with its positive degree convention.
The displayed positive degree fixes the normalization here;
no separate centre-rank parity calculation is used.
\cite[Section~1.3.3(b)]{Eng13} gives, for the commuting coprime-order
$s,t$ in \eqref{u-paired_all_relative_normalization-eq-1},
\[
 J_{\mathbf G,st}^{-1}(\beta_\eta)
       =R_{\mathbf M}^{\mathbf G,+}
               \bigl(\xi_sJ_{\mathbf M,t}^{-1}(\beta_\eta)\bigr).
\]
The Jordan collections in this identity and in Rossi's
definition are chosen coherently, rather than identified only
by their degree formula. Enguehard's condition (J.2) in
Section~1.3.2 determines their scalar products with all toral
Deligne--Lusztig characters. Here $\mathbf C_t$ is a product of
type-$A$ groups and tori. All its unipotent characters are
uniform: the type-$A$ partition parametrization and Weyl-character
orthogonality show that its toral Deligne--Lusztig unipotent
characters span the unipotent space, also for the unitary
Frobenius with the standard Weyl-character extensions.
Consequently (J.2) determines the positive Jordan bijection on
each of the inspected series. Rossi's proof of Theorem~3.2 uses
the canonical Digne--Michel Jordan collection with this same
torus identity, so we take his collection to be this coherent
one. Equivalently, Enguehard Section~1.3.3(a) records the
classical connected-center uniqueness of the Jordan
decomposition commuting with Lusztig induction. Rossi
Theorem~3.2(i),(iv) gives the automorphism and central-twist
naturality of this choice. Thus this identification imposes no
additional compatibility hypothesis on an independently fixed
Jordan bijection. The actual Morita sector is concentrated in its
degree $d_U$, so alternating induction there is
$(-1)^{d_U}\mathsf{BR}_{\mathrm{glob}}$. Its positive nonzero
degree, together with \eqref{u-paired_all_relative_normalization-eq-4a},
forces $(-1)^{d_U}=\epsilon_{\mathbf G}\epsilon_{\mathbf M}$.
Consequently $R^{+}$ is exactly the positive Morita character
map on that sector. Thus, equivalently by sign-normalized Jordan
commutation and Jordan injectivity,
\begin{equation}
 \mathsf{BR}_{\mathrm{glob}}
       \bigl(\xi_s J_{\mathbf M,t}^{-1}(\beta_\eta)\bigr)
   =J_{\mathbf G,st}^{-1}(\beta_\eta)
   =I^{\mathbf G}_{(\mathbf L,\Sigma_t)}(\eta^{j_t}).
 \label{u-paired_all_relative_normalization-eq-4}
\end{equation}
Here $\mathsf{BR}_{\mathrm{glob}}$ denotes the character map
of the actual Morita module; $\beta_\eta$ remains a positive
unipotent character. No assumption that $d_U$ is even occurs,
and the normalization is constant on the individual sector.
Ambient central dual shifts are then covered by Rossi
Theorem~3.2(iv) and Lemma~3.7 with the same centralizer and
same unipotent bijection, together with the previously constructed
Morita quotient-linear transport operators, including shifts of
even order. One does not apply the coprime-order argument anew
to $sz$ and $t$. This
argument does not use a transitivity formula through
$\mathbf L\subseteq\mathbf M$: these two Levi subgroups are
not nested.

For the local identification there is a stronger structure than
a bijection between sets of characters. The local disconnected
variety is
$Y_{C_U(Q)}^{N_{\mathbf G}(Q)}$. Its unipotent radical lies
in the identity component $\mathbf L$. Projection to
$N_{\mathbf G}(Q)/\mathbf L$ gives an open-and-closed grading
by the actual common finite component quotient $W$.
The defining equation $g^{-1}F(g)\in C_U(Q)F(C_U(Q))$
forces its degree to be $F$-fixed. The right normalizer has
the same quotient because its identity component is
$\mathbf T$ and \eqref{u-paired_all_relative_normalization-eq-2}
identifies its rational components with those on the left.
Use the usual right algebra action on its cohomology bimodule
$\mathcal B$; with this convention
\begin{equation}
 \mathcal B=\bigoplus_{w\in W}\mathcal B_w,
 \qquad a\mathcal B_w b\subseteq
          \mathcal B_{\bar a w\bar b}.
 \label{u-paired_all_relative_normalization-eq-5}
\end{equation}
Geometric right translations written as inverse translations
give the equivalent inverse convention; the tensor operator
below is written for \eqref{u-paired_all_relative_normalization-eq-5}.

The block projections used here preserve this grading. The
$c_Q,b_Q$ of the local Morita construction are centralizer
block idempotents, and $C_Q,B_Q$ are their normalizer traces.
They belong to the group algebras of $T,L$, respectively,
so all have degree one. Over the splitting field, the exact
source projections $e_{\Xi_t}$ and $e_{\Sigma_t}$ also have
degree one. The source corner is graded by $W_A(t)$, identified
with $W_G(t)$ by $j_t$. To see the last assertion, translate a
component to the identity component by its right representative.
The connected induction then sends the translated torus source
to the translated paired source. The positive-$i$ uniqueness
used in \eqref{u-paired_all_relative_normalization-eq-2} makes
the source corner zero outside their common inertia. Thus this
grading is available before selecting any relative character;
one does not project to an arbitrary primitive normalizer
character idempotent and assume that projection is homogeneous.

Let $P_A$ be the actual degree-one-relative extension module of
$\Xi_t$ on $(N_A)_{\Xi_t}$, and let $V_\eta$ afford an
arbitrary irreducible character $\eta$ of $W_A(t)$. On the
source corner there is a balanced bimodule isomorphism
\begin{equation}
 \mathcal B\otimes_{\mathbb K[(N_A)_{\Xi_t}]}(P_A\otimes_{\mathbb K} V_\eta)
   \longrightarrow
 (\mathcal B\otimes_{\mathbb K[(N_A)_{\Xi_t}]}P_A)\otimes_{\mathbb K} V_{\eta^{j_t}},
 \quad
 b_w\otimes(p\otimes v)\longmapsto
              (b_w\otimes p)\otimes\eta(w)v.
 \label{u-paired_all_relative_normalization-eq-6}
\end{equation}
For right balancing, a representative $b$ of degree $\bar b$
replaces $w$ by $w\bar b$. Both balanced expressions then
give $\eta(w)\eta(\bar b)v$. A left representative $a$
gives $\eta(\bar a)\eta(w)v$, which is exactly the diagonal
left action on the target. The inverse uses $\eta(w)^{-1}$
on each homogeneous component. This proves the isomorphism
for every dimension of $V_\eta$, not just for linear $\eta$.
All actual toral, central-kernel and Lang factors have degree
one, so their existing matrices are unchanged by this operation.
Balanced induction outside the common inertia gives the same
identity for the full normalizer characters.

At $\eta=1$ the source corner is the initial Morita extension
of $\Sigma_t$. The uniform source theorem reconstructs this
very extension as $\widetilde\Lambda(\Sigma_t)$: on its
chosen ordinary-source isotypic space the regular source
Clifford correspondent and the ordinary $\Lambda$ are fixed,
and their common extension is unique because their subgroups
generate the actual inertia subgroup. Substituting this equality
into \eqref{u-paired_all_relative_normalization-eq-6} proves
\begin{equation}
 \mathsf{BR}_{\mathrm{loc}}
 \left(\operatorname{Ind}_{(N_A)_{\Xi_t}}^{N_A}
                  (\Lambda_A(\Xi_t)\eta)\right)
   =\operatorname{Ind}_{N_{\Sigma_t}}^{N}
             (\widetilde\Lambda(\Sigma_t)\eta^{j_t}).
 \label{u-paired_all_relative_normalization-eq-7}
\end{equation}
Together \eqref{u-paired_all_relative_normalization-eq-4} and
\eqref{u-paired_all_relative_normalization-eq-7} prove the
claimed all-relative equality of maps.

Actual companions send component degree $w$ to $y(w)$.
The parabolic-comparison maps preserve component degree,
since all their unipotent radicals lie in the identity
component. Thus \eqref{u-paired_all_relative_normalization-eq-6}
is natural for these transports. Its $\eta(w)$ operator also
commutes with each simultaneous quotient-linear operator,
which is scalar on the regular torus-quotient degrees.

Here the period normalization retains each of those operators
by a separate calculation. Use the actual quotient
$\kappa:\widetilde{\mathbf G}\to A$ and the operators
$M_\rho$ for every $\rho\in\Lin(A^F)$ from
Lemma~\ref{u-paired_moving_coherent_family-grading}.
For the full cyclic period $y^r=x$ of
Lemma~\ref{u-paired_moving_coherent_family-cyclic}, including
the longer period when its intermediate power is in the
nontrivial Levi-normalizer coset, one has
\begin{equation}
 T_y^rM_\rho T_y^{-r}=M_{\rho^{y^r}}=M_\rho.
 \label{eq:paired-period-all-linear-commutation}
\end{equation}
The last equality uses the actual loop's trivial action on
$A^F$. Moreover its existing simultaneous action $D(x)$
changes quotient degree $a$ to
$\kappa(x_L)a\kappa(x_R)^{-1}=a$, since its two entries have
the same quotient value. Therefore $D(x)$ commutes with every
$M_\rho$, and so does $C_0=T_y^rD(x)^{-1}$.
The polynomial $r$-th root used to normalize $C_0$ commutes
with all the same operators and preserves every right sector
idempotent, by the full-period argument following
Lemma~\ref{u-paired_moving_coherent_family-cyclic}.
Independently, $C_0$ preserves each component degree $w$;
its polynomial root consequently preserves the all-relative
tensor identity. Preservation of component degree alone is
not used to infer the quotient-linear commutation.

The quotient identifications in
\eqref{u-pure_paired_uniform_morita_source_primitive-eq-U8}
are the homomorphisms induced by $\kappa$ on fixed points.
Thus the same rational $\rho$ evaluates as $\rho(\kappa(t))$
on every actual lift $t$, globally, in the source Levi and
in its normalizer. It is trivial on the kernel, so this value
is independent of the lift. The construction retains each
linear character pointwise, including those of order two or
four. For a returning companion, a fixed relative module
evaluates the image of its original finite period word in
$W_A(t)$. The period is not replaced by one. Alternatively,
Rossi's Lemma~3.14, calculations (3.7)--(3.8), gives the
character covariance for every $\eta$ with this already fixed
strict extension map. No uniqueness of an arbitrary global
preferred-label convention is invoked.
\end{proof}

\paragraph{Boundary and full-block interface.}
The theorem is a primitive source result for $m\geq6$,
not a whole-target completion assertion.  For $m=2$ the
actual $D_2$ defect-zero exceptional core times principal
toral rank-one construction is separate.  For $m=4,e=2$
the physical triality sends the paired source to residual
$D_2$ with two toral cycles; the native toral row with
beta labels $(1,1)$ retains both core central signs.
For $m=4,e=4$ the root transport to two minus-form $D_2$
factors by itself does not supply the decorated whole
map.  Its common Lang class, both central extension
signs, $C_4$ source rotation, and original field word
must be bound in its own endpoint proof.  In particular
if $v$ is the positive-coordinate four-cycle Tits lift,
$v^4=\omega$ and $vF_p^f=1$ forces the corresponding
raw adapted field loop.  Under the pinned triality,
$\tau(\omega)=h_{\alpha_3}(-1)h_{\alpha_4}(-1)$ is the
\emph{new vector involution} $h_0$.  Its scalar is $1$
on the canonical $SL_2(q^2)$ quadratic core and the
trivial beta source.  This involution is not the
common central Lang class $\Omega$; both $\Omega$
extension signs are retained independently.  An
$\omega=-1$ scalar is therefore not asserted for this
canonical endpoint.

Once the appropriate endpoint is supplied, the separate
pure full-block certificate may use Theorem~\ref{u-pure_paired_uniform_morita_source_primitive-uniform}
in place of an odd-$\delta$, faithful-vector source lemma.
It still must retain the intrinsic full $\ell$-base,
the canonical source Brauer pair, the same relative map
and all $\eta$, and the covering-block equations at
the complete regular inertia.  Graph exclusion and
source stability alone are not those block equations.

\endgroup

\subsection{Central kernel, source and orientations}\label{construction-folded_positive_moving_source_extension}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi

\paragraph{Hypotheses.}
Let $G=\Spin_{4w}$, $w\geq3$, with ordinary split Frobenius,
and let $\ell\ne p$ be odd. Put $\nu=1$ if $\ell\mid q-1$,
and $\nu=-1$ if $\ell\mid q+1$, where $q=p^f$.
This is the pure folded order-two row with connected dual
centralizer $D_w(q^2)$, not the quarter-turn type-$A$ row.
The positive coordinate two-cycles are $(i\ \ w+i)$.
Their $\Phi_d$ source satisfies $e_{w+i}|_S=\nu e_i|_S$.
Set
\begin{equation}
 \alpha_i=e_i-\nu e_{w+i},\qquad
 \beta_i=e_i+\nu e_{w+i}\quad(1\leq i\leq w).
                                                        \label{u-folded_positive_moving_source_extension-eq-1}
\end{equation}
The conclusions below are source and finite-normalizer statements.
The final paragraph records precisely the additional global
character-triple input needed for a full $\geq_c$ and $\geq_b$
assembly. In particular no characteristic-base assertion for
a nonabelian defect group is inferred from \eqref{u-folded_positive_moving_source_extension-eq-1}.

\begin{lemma}[Central kernel, source and orientations]\label{result-folded_positive_moving_source_extension-1fcc806f76}
The product of the $w$ disjoint $\Spin_4$ packets has map
\[
 \prod_i(\SL_{2,\alpha_i}\times\SL_{2,\beta_i})\longrightarrow G
\]
with kernel the even products of
$z_i=(-I_{\alpha_i},-I_{\beta_i})$.
The core $K=\prod_i\SL_{2,\alpha_i}$ and the perpendicular
group $P=\prod_i\SL_{2,\beta_i}$ each inject.
Writing $T=T_\beta$ for the full torus of $P$, one has
\begin{equation}
\begin{gathered}
 K\cap T=E\cong C_2^{w-1},\qquad
 \Z(L)^\circ=T,\quad \Z(L)/T=C_2,\\
 E=\{\text{even core minus signs}\}
   =\{\text{even perpendicular minus signs}\}.
\end{gathered}                                      \label{u-folded_positive_moving_source_extension-eq-2}
\end{equation}
where $L=C_G(S)=KT$.
Choose the exceptional core constituent $\chi_i^+$ of degree
$d_0=(q-\nu)/2$ and the quadratic character on every full
cyclic torus coordinate of order $q-\nu$. Then
\begin{equation}
 \kappa=\chi_i^+(-I)=(-1)^{(q+\nu)/2},\qquad
 \theta_i(-I)=a=(-1)^{(q-\nu)/2}=-\kappa.          \label{u-folded_positive_moving_source_extension-eq-3}
\end{equation}
The tensor descends across $E$. The full rational Lang fibre
is $L^F/K^FT^F\cong C_2^{w-1}$ and flips an even number of
the exceptional core choices. Its two parity inductions
$\lambda_0,\lambda_1$ are irreducible, with
\begin{equation}
             \lambda_j(1)=2^{w-1}d_0^w=(q-\nu)^w/2.\label{u-folded_positive_moving_source_extension-eq-4}
\end{equation}
Both have vector-central scalar $-1$. Their regular diagonal
orbit has size two. Its stabilizer $J$ has index two in the
full diagonal group $D$.
\end{lemma}
\begin{proof}
Each $z_i$ is the vector-covering kernel of its $\Spin_4$
packet and maps to the same global vector kernel $h_0$.
Thus exactly the even products vanish. No such nontrivial
product is supported solely in $K$ or solely in $P$,
which proves injectivity and the intersection in \eqref{u-folded_positive_moving_source_extension-eq-2}.
The center of $KT$ is generated by $T$ and the core minus
signs; modulo $T$ all those signs agree and give one $C_2$.
This also computes its connected component, rather than
assuming that the center is connected.

The folded lift has eigenlabels $1$ on the first coordinates
and $-1$ on the last coordinates, and is antirational.
It evaluates to $-1$ on both roots in every packet.
The canonical central-defect rank-one source is consequently
the quadratic exceptional constituent of degree $d_0$, giving
\eqref{u-folded_positive_moving_source_extension-eq-3}. On a shared even sign subset both evaluations are
$\kappa^{|I|}=a^{|I|}=1$, so the tensor descends.
The finite kernel $E$ is $F$-fixed. Its full first cohomology
is $E$, not one common $C_2$. A Lang lift with boundary sign
subset $I$ acts as the nonsquare diagonal automorphism
exactly on those core factors. It changes precisely those
exceptional signs. The tensor inertia is $K^FT^F$, so
Clifford induction proves irreducibility and \eqref{u-folded_positive_moving_source_extension-eq-4}.

Finally $h_0=z_{\alpha_i}z_{\beta_i}$ has scalar
$\kappa a=-1$. A regular diagonal element supplies an odd
core flip; hence it exchanges the two parity characters.
There are exactly those two orientations. At the block
level the core factors have singleton defect-zero blocks;
the same parity action on their full Lang-induced unions
gives the stated index-two $J$.
\end{proof}

\paragraph{The graph is excluded by the actual center.}
Put $c_\alpha=\prod_i z_{\alpha_i}$ and
$c_\beta=\prod_i z_{\beta_i}$. They are volume
involutions, with $c_\alpha c_\beta=h_0^w$;
they coincide when $w$ is even.
An ordinary graph sends a volume involution $c$ to $ch_0$.
Because $\lambda_j(h_0)=-1$, it moves their central character.
Fields fix the central involutions. Thus a graph--field
product also cannot lie in this source or block inertia.
This excludes actual orthogonal graphs; it does not rely
on an arbitrary graph action on the relative group.

\begin{lemma}[Literal frame and actual defining word]\label{result-folded_positive_moving_source_extension-3168f38a5c}
Let $n_i=n_{\beta_i}$ be the commuting Chevalley lifts.
There are literal pair permutations forming $\mathfrak S_w$
which permute all $\alpha_i,\beta_i$ pinnings exactly and
are $F_p$-fixed. With
$A=\N_P(T)\rtimes\mathfrak S_w$, one has
\begin{equation}
 \N_G(S)=LA,\quad L\cap A=T,\quad
 \N_G(S)^F=L^FA^F,\quad \N_G(S)^F/L^F=W(B_w).       \label{u-folded_positive_moving_source_extension-eq-5}
\end{equation}
Use the actual finite model $F=\operatorname{Int}(v)F_q$,
where
\begin{equation}
 v=\prod_i n_{\alpha_i}\ (\nu=1),\qquad
 v=\prod_i n_{\beta_i}\ (\nu=-1).                    \label{u-folded_positive_moving_source_extension-eq-6}
\end{equation}
Then $F_p(v)=v$, all pair permutations fix $v$, and
$v^2=c_\alpha$ or $c_\beta$, respectively.
The free field tag has order $4f$; its actual quotient
word is $v\widehat F_p^{\,f}$.
\end{lemma}
\begin{proof}
The Weyl stabilizer of the source equations in \eqref{u-folded_positive_moving_source_extension-eq-1} is
$C_2^{2w}\rtimes\mathfrak S_w$. Dividing by the core
reflections gives $C_2^w\rtimes\mathfrak S_w$ with the
displayed perpendicular representatives. A pair permutation
is an ordinary permutation of $w$ two-dimensional blocks
in $GL_{2w}$; it has determinant one. In the inverse image
of $GL_{2w}$ in Spin, represented by pairs $(M,z)$ with
$z^2=\det M$, its section $(M,1)$ is a genuine group
section on these permutations. It preserves the ordered
root pairs, so there is no pinning sign or projective
permutation scalar. The intersection in \eqref{u-folded_positive_moving_source_extension-eq-5} is the
connected torus $T$. Lang's theorem on that intersection
proves the rational product, retaining the full $E$ fibre
inside $L^F$. The products in \eqref{u-folded_positive_moving_source_extension-eq-6} have the positive
two-cycle Weyl action and the stated literal squares.
\end{proof}

\begin{proposition}[A genuine canonical source module]\label{result-folded_positive_moving_source_extension-71224480e6}
The all-plus parity representative $\lambda_0$ extends
to its full frame--field upper inertia, with
$v\widehat F_p^{\,f}$ in the kernel. The construction
retains the full $2^{w-1}$ Lang fibre.
It also extends $\lambda_0\xi_t$ on every combined
frame--field stabilizer for an odd central torus twist
$\xi_t$. The second parity is retained by regular diagonal
transport in the regular extension-map construction below.
\end{proposition}
\begin{proof}
On $K^FT^F$ use the tensor of the $w$ identical exceptional
modules and $\theta=\prod_i\theta_i$. For each factor the
trace Gelfand--Graev module has a genuine $F_p$ action
with $f$-th power one. Its chosen exceptional constituent
occurs with multiplicity one, so the corresponding
isotypic module gives a genuine field extension.
This is the rank-one application of Cabanes--Sp\"ath,
\href{https://arxiv.org/html/1305.6407v1}{arXiv:1305.6407},
Theorem~4.6; no type-$D$ theorem is inferred from that
type-$A$ statement. Identical tensor factors have their
ordinary place-permutation operators, of square one.

Set every perpendicular phase equal to $r$, where $r^2=a$.
The equations $n_i^2=z_{\beta_i}$, the commuting equations
and the literal pair-permutation equations are then all
satisfied. At $\nu=-1$ the core Frobenius is literally
$F_q$. Give the toral field tag scalar $\mu$ with
$\mu^f=r^{-w}$. Since $r^4=1$ it respects tag order $4f$.
The defining word acts as $r^w\mu^f=1$; its square acts
as $a^w\mu^{2f}=1$.

At $\nu=1$ the core inner twist must first be retained.
Choose identical rank-one Lang elements $l_i$ with
$l_i^{-1}F_q(l_i)=n_{\alpha_i}$ and set $l=\prod_i l_i$.
Pair permutations fix $l$; it commutes with the whole
perpendicular frame. Under $\phi(x)=lxl^{-1}$ put
\begin{equation}
 c_j=lF_p^j(l)^{-1}\in K^{F_q},\quad
 c_{j+k}=c_jF_p^j(c_k),\quad c_f=\phi(v^{-1}).       \label{u-folded_positive_moving_source_extension-eq-7}
\end{equation}
The transported adapted field acts on the ordinary core
module as $\pi(c_1)F_p$. Its $f$-th power is
$\pi(\phi(v^{-1}))$, not an assumed identity. Thus its
product with $\pi(\phi(v))$ kills the defining word.
The toral field scalar is one in this case.

These genuine modules are defined on
$K^FT^FA^F$ with its actual field tag and defining-word
quotient. Induce across the full common Lang fibre
to $L^FA^F$ with those same upper operators.
Its restriction to $L^F$ is exactly $\lambda_0$ by \eqref{u-folded_positive_moving_source_extension-eq-4},
so this is a genuine extension, not merely a projective
module. No commutation of a Lang lift with $A$ is assumed.

An odd $\xi_t$ kills every toral Tits square. The kernel
of the frame--field presentation over its monomial
quotient inside $T$ is generated by these two-primary
elements, including those obtained by mixed words.
Hence $\xi_t$ extends by value one on the presentation
lifts on its combined stabilizer. In particular the
defining word is still killed, even if neither its
field factor nor its $v$ factor separately fixes $t$.
Tensor and the same full-Lang induction give the result.
\end{proof}

\paragraph{Physical periods and common scalar.}
The square of the killed word is a relation of the
representation, not just an automorphism relation:
\begin{equation}
 \widehat F_p^{\,2f}=\pi(c_\alpha)^{-1}=\kappa^w
       \quad(\nu=1),\qquad
 \widehat F_p^{\,2f}=\pi(c_\beta)^{-1}=a^w
       \quad(\nu=-1).                               \label{u-folded_positive_moving_source_extension-eq-8}
\end{equation}
Both central scalars are unchanged by odd tags and by
relative characters. A matching global module has exactly
these scalars because its full ambient central character
agrees with the source. Lang transport to the ordinary
finite group retains \eqref{u-folded_positive_moving_source_extension-eq-7} and $c_f=\phi(v^{-1})$.
An alternative literal positive permutation lift can
have square $h_0^w$ and an $F_p$ commutator involving
$h_0$. It cannot silently replace \eqref{u-folded_positive_moving_source_extension-eq-6}, particularly
when $w$ is odd and the vector character is faithful.
Any such change requires its actual crossed cocycle.

\begin{lemma}[The actual regular relative subgroup]\label{result-folded_positive_moving_source_extension-0c81f0d739}
For a canonical regular source $\sigma$ above the two
parities,
\begin{equation}
 W_\lambda=W(B_w),\qquad W_\sigma=W(D_w)
       =\{\text{even perpendicular sign changes}\}.
                                                        \label{u-folded_positive_moving_source_extension-eq-9}
\end{equation}
If $t=(t_1,\ldots,t_w)$ has odd order, let $m_0$ count
its entries equal to one, and let $m_b$ count the entries
in each nontrivial inverse class $\{u,u^{-1}\}$. Then
\begin{equation}
 W_{\lambda\xi_t}=B_{m_0}\times\prod_b\mathfrak S_{m_b},
 \quad W_{\sigma\xi_t}=D_{m_0}\times\prod_b\mathfrak S_{m_b}.
                                                        \label{u-folded_positive_moving_source_extension-eq-10}
\end{equation}
Here $D_0,D_1$ are trivial. This is valid at $\ell=3$.
\end{lemma}
\begin{proof}
The connected dual centralizer in the folded row is
$(SO_{2w}\times SO_{2w})/\text{central kernel}$ with
Frobenius exchanging its two factors, so its actual
rational factor is $D_w(q^2)$. The source in it is the
torus source. To compute its position in $B_w$, correct
a perpendicular reflection by the corresponding core
reflection. Their product negates both coordinates of
that packet. On either connected $SO_{2w}$ packet this
is a single torus-coordinate inversion. An even number
lies in its connected $SO$ normalizer; an odd number
lies in its $O$ coset. The connected regular dual
centralizer excludes that coset. Pair permutations
lie in $SO$ and give the usual symmetric subgroup.
This proves the position in \eqref{u-folded_positive_moving_source_extension-eq-9}, not merely its index.

Choose orientations of all nonzero inverse labels.
An inversion fixes an odd label only when that label
is one. A signed permutation preserving a nonzero
inverse class has sign bits $b_i-b_{\pi(i)}$ for its
orientation bits $b_i$. Their sum is zero modulo two.
Thus each nonzero class contributes an embedded
symmetric group of even sign sum. All free sign bits
are on the zero class; imposing even total sign sum
gives \eqref{u-folded_positive_moving_source_extension-eq-10}. Only oddness, rather than $\ell\geq5$,
was used.
\end{proof}

\begin{lemma}[Relative branching and genuine cyclic fields]\label{result-folded_positive_moving_source_extension-50d5fdf92e}
The relative branching in \eqref{u-folded_positive_moving_source_extension-eq-10} is multiplicity one.
At $m=0$ both groups are trivial and there is no branching.
For $m\geq1$, nondegenerate $D_m$ characters, labelled by unordered
bipartitions $\{\rho,\tau\}$ with $\rho\ne\tau$, have
the two $B_m$ extensions labelled $(\rho,\tau)$ and
$(\tau,\rho)$. Choose the first by a fixed total order
on partitions. If $m>0$ and $\rho=\tau$, the $B_m$ character
restricts to the two degenerate $D_m$ constituents;
either constituent induces to that one $B_m$ character.
Individual degenerate constituents are not said to extend
to $B_m$.

The selected $B_m$ lifts, with the retained nonzero-class
partition labels, give a field-stable local transversal.
Each selected local character has a genuine extension
over its actual cyclic outer field inertia, retaining
all finite power relations.
\end{lemma}
\begin{proof}
The index-two color-sign character of $B_m$ interchanges
ordered bipartitions. Its fixed points are exactly
$(\rho,\rho)$, proving the stated branching by Clifford
theory. Fields fix the zero labels and the pinned zero
frame; a source-restoring companion acts there by an
inner $B_m$ action. It therefore does not interchange
the two ordered $B_m$ characters. On nonzero inverse
classes fields permute the classes and their partition
labels. Class inversion centralizes the corresponding
symmetric group, and equal tensor labels use genuine
place permutations. This proves stability of the choice.

For completeness the actual power normalization does
not invoke the type-$A$ wreath hypothesis of CS1305,
Proposition~5.12. Let $s$ be a generator of the actual
cyclic upper quotient stabilizing the chosen local
character $\psi$, and let $e$ be its order modulo $N$.
Compute $g=s^e\in N$ in that upper group, keeping the
inner period word. An intertwiner $T$ for $s$ satisfies
$T^e\pi(g)^{-1}=zI$ by Schur's lemma. Replace $T$ by
$bT$ with $b^e=z^{-1}$. Then $T^e=\pi(g)$ and the
extension is genuine. The order relation on $s$ follows
from that on $g$. In the untwisted odd-tag case the
canonical relative normalization can be read explicitly:
for $\nu=-1$, $v$ maps to the central all-color element
of $B_w$, with scalar $(-1)^{|\tau|}$ on $(\rho,\tau)$;
give the field tag $f$-th power its inverse. In the
degenerate case this is $(-1)^{w/2}$, not a nonexistent
extension of one degenerate $D_w$ constituent.
The source module already has the common scalar \eqref{u-folded_positive_moving_source_extension-eq-8},
and the relative square is one. Combined odd-tag
stabilizers use the computed $g$, with no undefined
evaluation of $\eta(v)$ outside their stabilizer.

This also checks the stabilizer decomposition. At $m_0=0$
the remaining diagonal line acts trivially on the
relative symmetric-group labels. The outside line
exchanges the two source parities, whereas fields
preserve the all-plus parity. Neither line can cancel
a genuine field move of the partition labels. At
$m_0>0$ the remaining diagonal line is the color-sign
twist. It exchanges ordered nondegenerate bipartitions,
while field companions act only by inner $B_{m_0}$
conjugation there. Degenerate $B$ lifts are fixed by
that twist. These alternatives show that every
selected local stabilizer splits; cyclic extendibility
is being applied to that computed stabilizer.
\end{proof}

\paragraph{Full regular extension map.}
Use the same full connected-center embedding on both
sides, and put $X=\widetilde L$, $A=\widetilde N$,
$\widehat A=\widetilde L\widehat N$, $X_0=L$,
$A_0=N$, $\widehat A_0=\widehat N$.
Regular restriction is multiplicity free (Enguehard,
\S1.3.4, invoking Lusztig's restriction theorem);
Clifford theory therefore gives maximal extendibility
$L\unlhd\widetilde L$. On this source family
$\sigma|_L=\lambda_0+\lambda_1$, with multiplicity one.
The all-plus $\lambda_0\xi_t$ choices are a field-stable
transversal for these two-element diagonal source orbits;
all source blocks and all central translates are retained.
The preceding genuine extension construction supplies
its $\widehat N$-equivariant extension map.
The exact product $\widetilde N=\widetilde L N$ and
the intersection $\widetilde L\cap\widehat N=L$
hold in the defining-word quotient. Thus Cabanes--Sp\"ath,
\href{https://arxiv.org/html/2410.20392v2}{arXiv:2410.20392},
Proposition~2.3 applies with its group hypotheses.
Restricting its common-extension/induction proof to the
stable source family gives the full
$\Lin(\widetilde N/N)\rtimes\widehat N$ covariance,
not merely covariance for a two-primary subgroup.
It retains both parity sources, the common Lang fibre,
the actual relative branching \eqref{u-folded_positive_moving_source_extension-eq-10}, and the word \eqref{u-folded_positive_moving_source_extension-eq-8}.

\paragraph{The correct cover certificate.}
Choose every $t_i\ne1$. Equation \eqref{u-folded_positive_moving_source_extension-eq-10} then gives equal
relative groups, while the source still has two diagonal
orientations. Thus the regular local restriction has
exactly two constituents, one over each parity source.
It is not irreducible. Full quotient-linear covariance
transfers its quotient-linear self-twist group to the
matched regular global character. Multiplicity-free
regular restriction then gives exactly two global
constituents and diagonal stabilizer $H=J$, not $H=D$.
With zero labels present, nondegenerate $D_{m_0}$
branching gives two $B$ lifts per source orientation;
degenerate branching gives one. These are the exact
local stabilizers supplied by this source construction.
In the full $D=C_2^2$ quotient they are exactly
\begin{equation}
 H_\psi=J\quad\text{if }m_0=0\text{ or the positive-rank
 zero label is degenerate},\qquad
 H_\psi=1\quad\text{otherwise}.                    \label{u-folded_positive_moving_source_extension-eq-10a}
\end{equation}
The same stabilizers hold globally once the full regular
linear-covariant correspondence is instantiated. Equivalently,
the simultaneous odd-orthogonal component fixes the
nondegenerate $D_{m_0}$ label and exchanges the two
degenerate labels. The nonzero $GL$ partition labels
are fixed. This explains the entire component action,
rather than merely the number of diagonal constituents.

There is an independent global height-zero certificate.
Take all labels equal to a nonidentity element $u$ of
order $\ell$. In $D_w(q^2)$ the connected centralizer
is $GL_w(q^2)$, with no residual orthogonal packet.
For $r=q^2$ and every odd $\ell\mid r-1$, the valuation
formula gives
\begin{equation}
 |SO_{2w}^{+}(r)|_\ell=|GL_w(r)|_\ell
      =(r-1)_\ell^w(w!)_\ell.                       \label{u-folded_positive_moving_source_extension-eq-11}
\end{equation}
The unipotent character one of this centralizer therefore
has height zero in the canonical block, by the Jordan
degree formula and Enguehard's source-block membership.
The product of the core reflections fixes $S$ pointwise
and exchanges the two original $\pm1$ packets; it
represents the source component $C_2$ and survives for
this $t$. The other rational component is simultaneous
odd orthogonal isometry on the two packets. A centralizer
of nonidentity odd reciprocal eigenvalues has only $GL$
factors, all with orthogonal determinant one. With no
residual zero packet that odd component cannot occur.
Consequently the source component is the full component
stabilizing the retained unipotent character one:
$A(st)^F_1=A_{L^*}(s)^F=C_2$. Enguehard's diagonal
duality then gives $H_\chi=J_B=J$. This uses the actual
folded rational components, not the quarter-turn
pointwise component. Equation \eqref{u-folded_positive_moving_source_extension-eq-11} includes three.

\begin{lemma}[The field-only diagonal orbit removes origin alignment]\label{result-folded_positive_moving_source_extension-851399bc1f}
The full split diagonal group is $D=C_2^2$, and every
odd-characteristic field acts trivially on $D$.
Suppose a regular global or local constituent orbit has
one good point whose diagonal--field stabilizer splits.
Every point of that diagonal orbit is then good, with
the same pure field stabilizer and a genuine extension
over its cyclic outer inertia. Thus the chosen global
and local origins can be moved independently into the
prescribed blocks $B$ and $b$.
\end{lemma}
\begin{proof}
Here $D$ is dual to the $F$-fixed two-dimensional
central $2$-group. The $p$-power map fixes its
involutions, so fields act trivially on $D$.
Actual source-restoring inner corrections preserve
this action on character orbits. If $E_*$ fixes one
point of a split orbit $D/H$, it fixes all its
translates since $D$ and $E$ commute on that orbit.
Thus none of those translates requires a nontrivial
diagonal correction to its field stabilizer.
Their outer quotient is cyclic because all graphs
were excluded by the actual central character.
For a chosen generator use $T^e=\pi(s^e)$ as above
to obtain its genuine extension, keeping the inner
period rather than replacing it by one. This applies
also to diagonal translates whose preferred original
extension was obtained with another scalar. The full
period has the unchanged central scalar \eqref{u-folded_positive_moving_source_extension-eq-8}.
This proof uses neither a graph Dade alignment nor
an assertion that degenerate $D_m$ characters extend
across the odd sign coset.
\end{proof}

\paragraph{Precise triple assembly boundary.}
The construction above proves the local source operators,
full regular extension map and local good transversal.
Together with the published global good-point input,
the lemma removes the separate Dade-origin alignment
problem in this faithful-vector, field-only family.
An abstract $B/D$ branching calculation alone would
not do so. To conclude $\geq_c$ one still needs the
regular global generic correspondence on this exact
folded $D_w(q^2)$ toral family and its full linear
covariance and central characters. Height-zero source
retention must place every prescribed character in
that family. The connected-factor source here is a
Sylow-one torus in $D_w(q^2)$, not the proper
type-$A$ Levi used by the quarter-turn route. These
global inputs must therefore be instantiated on the
folded domain itself. The actual characteristic-base
normalizer and Brauer-pair Frattini input below must
also be supplied. Once these are supplied,
the stabilizer equality from full linear covariance,
the local extensions proved here, the global good
extensions, and the common central character give
Ruhstorfer's Theorem~2.1(i)--(iv), hence $\geq_c$.

\begin{lemma}[Canonical subpair and unique local source block]\label{result-folded_positive_moving_source_extension-7cd28b0d67}
Put $Q=\Z(L)^F_\ell=T^F_\ell$ and
$c=\operatorname{bl}_L(\lambda_0)$. Then
$C_G(Q)=L$, $Q\unlhd N$, $c$ has central defect $Q$,
and $c$ is $N$-stable. There is exactly one block $b$
of $N$ over $c$. All the retained normalizer characters
above this source belong to $b$.
\end{lemma}
\begin{proof}
The independent order-$\ell$ source coordinates
detect every noncore root: its nonzero coefficient
is $\pm1$ or $\pm2$, which remains nonzero at odd
$\ell$. A signed permutation fixing all these
coordinates modulo $\ell$ also fixes them literally.
Thus the full centralizer, including components, is
$L$. Normality of $Q$ follows from \eqref{u-folded_positive_moving_source_extension-eq-5}.
The core factors are defect zero and the toral source
has central defect $Q$, which proves the defect
assertion. The genuine source extension proves
$N$-stability of $c$.

Let $e_b$ be a block idempotent of $kN$ covering $c$.
Since $c$ is $N$-stable, $e_bc=e_b$ and
$\operatorname{Br}_Q(c)=c$. The normal $\ell$-subgroup
$Q$ lies in every block defect group, so
$\operatorname{Br}_Q(e_b)\ne0$.
Its image is a central idempotent of
$kC_N(Q)=kL$ under the primitive idempotent $c$.
It therefore equals $c$. Two different covering
blocks would have orthogonal Brauer images both
equal to $c$, a contradiction. Existence follows
from ordinary covering-block theory. Every retained
normalizer character lies over the source block,
so it lies in this unique $b$.
\end{proof}

The pair $(Q,c)$ is the canonical subpair. It is not
maximal when an $\ell$-Sylow subgroup of $\mathfrak S_w$
is nontrivial: the maximal defect pair above it has
$D/Q$ a Sylow $\ell$-subgroup of the relative group.
Enguehard's Proposition~2.1.7 must be applied to that
maximal pair above $(Q,c)$, rather than identifying
$D$ with $Q$. The canonical Brauer normalizer block
is the unique $b$ just proved, yielding $b^G=B$.
In the full regular group a chosen source block
$\widetilde c$ can be moved by an odd perpendicular
reflection. Apply the same normal-toral argument
first in $\widetilde N_{\widetilde c}$ and then induce
across the source-block orbit. Fong--Reynolds preserves
the corresponding block. In particular one must not
assume $\widetilde c$ is all-$\widetilde N$-stable
when $W_\sigma=D_w<B_w$.

At $w\geq3$, an $\ell$-Sylow permutation subgroup can
contribute to the block defect, including $\ell=3$.
The toral source defect $Q=T_\ell$ still has
$C_G(Q)=L$ by the root equations, but its characteristic
status in the full defect group and the corresponding
Frattini factorization need independent input.
After the full regular global/local block equality and
the $H=J$ certificate are proved, one must first prove
the inertia-block equality at the full
$\widetilde G_\chi$; only then does Ruhstorfer,
\href{https://arxiv.org/abs/2010.04499}{arXiv:2010.04499},
Lemma~2.2 (\cite[Lemma~2.2]{Ruh20}) give all intermediate
equalities required by Theorem~2.1(v), and hence
upgrade the assembled $\geq_c$ to $\geq_b$.
The prime-free character lemmas of Rossi's Section~3
may be used at three; Lemma~3.13 and Theorem~3.19
may not. The characteristic-base assertion is Proposition~\ref{prop:intrinsic-quasi-base}. The full regular-inertia and intermediate block equations are established in Section~\ref{construction-folded_positive_pure_block_assembly}, in particular equation~\eqref{u-folded_positive_pure_block_assembly-eq-4}; their position in the simultaneous rank induction is specified in Section~\ref{sec:source-induction}.

\endgroup

\subsection{No small-subfield normalizer substitution}\label{construction-folded_odd_cycle_source_extension}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi

\paragraph{The additional domain.}
Let $d=\operatorname{ord}_\ell(q)$, with $\ell\ne p$ odd.
Suppose either $d=\delta$ is odd, or $d=2\delta$ with
$\delta$ odd. Put $\nu=1$ in the first case and $\nu=-1$
in the second. Thus $\ell\mid q^\delta-\nu$ and
$\ell\nmid2\delta$. We consider $\delta\ge3$, $w\ge1$,
$G=\Spin_{4\delta w}^{+}(q)$, and the folded order-two
semisimple row with connected dual centralizer
$D_{\delta w}^{+}(q^2)$. The source there is a Sylow
$\delta$ torus, with no residual cuspidal space.
This row is independent of the quarter-eigenvalue
type-$A$ route. It occurs because
$\operatorname{ord}_\ell(q^2)=\delta$ and a positive
$\delta$ cycle in the folded factor unfolds to a
positive $2\delta$ coordinate cycle in $G$.
For $\delta=1$ the full operators are in
Section~\ref{construction-folded_positive_moving_source_extension}.
The purpose here is to argument the additional rotation
relations for $\delta>1$ before applying any global
block assembly to this family.

\paragraph{Actual roots and the primitive source.}
In packet $i$ write its weights as
$e_{i,0},\ldots,e_{i,2\delta-1}$, with positive cyclic
Frobenius shift. Its primitive source has
$e_{i,a+\delta}|_S=\nu e_{i,a}|_S$. Put
\begin{equation}
 \alpha_{i,a}=e_{i,a}-\nu e_{i,a+\delta},\qquad
 \beta_{i,a}=e_{i,a}+\nu e_{i,a+\delta}
 \quad(0\le a<\delta).                             \label{u-folded_odd_cycle_source_extension-eq-1}
\end{equation}
Then $[L,L]=K=\SL_2^{\delta w}$ and
$\Z(L)^\circ=T_\beta$, where $L=C_G(S)$.
The actual finite core is $\SL_2(Q)^w$, where
$Q=q^\delta$, with its inner untwist retained below.
The full rational perpendicular torus is
$(C_{Q-\nu})^w$.

\begin{lemma}[No small-subfield normalizer substitution]\label{result-folded_odd_cycle_source_extension-c80c7bd054}
Put $Q_\ell=\Z(L)^F_\ell$. The full centralizer is
$C_G(Q_\ell)=L$, and its normalizer equals $\N_G(S)^F$.
Its relative group is $C_{2\delta}\wr\mathfrak S_w$.
\end{lemma}
\begin{proof}
On an order-$\ell$ generator of a full torus coordinate,
the natural weights are the powers $q^a$ and $\nu q^a$.
For $0\le a,b<\delta$, $q^a=\pm q^b$ only when
$a=b$, with the specified opposite-half coincidence.
Indeed $q$ has exact order $d$ modulo $\ell$; when
$d=\delta$ the odd order excludes a minus coincidence,
and when $d=2\delta$ the minus shift is exactly $\delta$.
Thus precisely the roots \eqref{u-folded_odd_cycle_source_extension-eq-1} vanish, including at the
level of the full centralizer rather than its identity
component. A signed permutation fixing all the weights
pointwise is a core reflection product.

A signed permutation normalizing this cyclic coordinate
must multiply its weight set by $\pm q^b$, and these
are exactly $2\delta$ distinct possibilities. This
also holds on its full $\ell$-power order, since
$q^\delta=\nu$ on the actual coordinate and the
order modulo $\ell$ excludes collapse. Independent
coordinates can only be permuted. Consequently the
normalizer quotient is the displayed wreath group.
The same multipliers preserve the primitive cyclotomic
source lattice, proving equality of the two normalizers.
The calculation uses primitive weights, not a torus
of order $q-\nu$ or the $\delta=1$ root stabilizer.
\end{proof}

\begin{lemma}[The rational common Lang fibre]\label{result-folded_odd_cycle_source_extension-1598958176}
The product of all $\delta w$ disjoint four-dimensional
root packets has kernel the even products of their
shared vector minus signs. For $L_0=K^FT_\beta^F$,
\begin{equation}
 L^F/L_0=C_2^{w-1},\qquad \Z(L)/\Z(L)^\circ=C_2.   \label{u-folded_odd_cycle_source_extension-eq-2}
\end{equation}
The Lang cosets flip an even number of the $w$
exceptional $\SL_2(Q)$ constituents.
With canonical quadratic perpendicular coordinates set
\begin{equation}
 \chi_i(1)=(Q-\nu)/2,\quad
 \kappa=\chi_i(-I)=(-1)^{(Q+\nu)/2},\quad
 a=\theta_i(-I)=(-1)^{(Q-\nu)/2}=-\kappa.          \label{u-folded_odd_cycle_source_extension-eq-3}
\end{equation}
There are two parity sources, each of degree
$(Q-\nu)^w/2$. Both have global vector scalar $-1$.
\end{lemma}
\begin{proof}
The algebraic kernel is the even subspace
$E\subset\mathbb F_2^{\delta w}$; Frobenius cycles
each block of length $\delta$. Since $\delta$ is odd,
$(F-1)E=(F-1)\mathbb F_2^{\delta w}$, and
$E/(F-1)E$ has dimension $w-1$. Its packet parity
vectors have even total sum. This computes the entire
rational Lang fibre, which is not $C_2^{\delta w-1}$.
It also computes the fixed intersection $K^F\cap T^F$:
even products of the $w$ rational packet minus signs.
Equations \eqref{u-folded_odd_cycle_source_extension-eq-3} are compatible on that intersection.
Each packet boundary gives the nonsquare diagonal
automorphism of its actual $\SL_2(Q)$ core. Induction
of one exceptional tensor across the full fibre
is irreducible by Clifford theory and gives the degree.

The global vector kernel equals the product of the
$\delta$ individual vector kernels in any one packet,
because $\delta$ is odd. Its rational central scalar
is therefore $\kappa a=-1$. One must use this packet
product: an individual root minus sign need not be
rational for $\delta>1$. The center calculation of
the even kernel leaves one component $C_2$, as at
$\delta=1$. Hence a regular diagonal supplies the
missing odd exceptional flip and exchanges the two
parity sources.
\end{proof}

\paragraph{A literal rotation frame.}
Let $s_i$ be the honest cyclic permutation of the
$\delta$ two-dimensional pairs in packet $i$.
It has determinant one; its Spin lift is the section
$(s_i,1)$ in the determinant-square cover of $GL$.
Choose all pair pinnings coherently, and set
\begin{equation}
 r_i=n_{e_{i,\delta-1}-e_{i,2\delta-1}}s_i,
 \quad b_i=\prod_a n_{\beta_{i,a}},\quad
 R=\prod_i r_i,\quad F=\operatorname{Int}(R)F_q.    \label{u-folded_odd_cycle_source_extension-eq-4}
\end{equation}
These are actual $F_p$-fixed elements, not only Weyl
actions. Packet permutations use the same determinant-one
section on blocks of size $2\delta$; they form a genuine
$\mathfrak S_w$, permute $r_i,b_i$ exactly, and are
$F_p$-fixed. Write
$c_{\alpha,i}=\prod_a h_{\alpha_{i,a}}(-1)$ and
$c_{\beta,i}=\prod_a h_{\beta_{i,a}}(-1)$.
The exact equations are
\begin{equation}
\begin{array}{c|c|c}
 &\nu=1&\nu=-1\\\hline
 r_i^\delta&v_{\alpha,i}=\prod_a n_{\alpha_{i,a}}&b_i\\
 r_i^{2\delta}&c_{\alpha,i}&c_{\beta,i}\\
 b_i^2&c_{\beta,i}&c_{\beta,i}
\end{array}                                                     \label{u-folded_odd_cycle_source_extension-eq-5}
\end{equation}
All different packets commute, and $[r_i,b_i]=1$.
In the plus case $r_i$ has relative order $\delta$,
not $2\delta$: it must be accompanied by $b_i$.
The generator $r_i b_i$ has relative order $2\delta$
and $(r_i b_i)^{2\delta}=h_0$. In the minus case
$r_i$ already has relative order $2\delta$.
The defining word is $R\widehat F_p^{\,f}$ in both
cases; replacing $R$ by $\prod_i r_ib_i$ would change
the actual word.

\begin{lemma}[Finite frame presentation retains the core loops]\label{result-folded_odd_cycle_source_extension-2f54a78023}
Let
\[
 H=L_0\langle r_i,b_i,\mathfrak S_w\rangle.
\]
Then $H$ maps onto $\N_G(S)^F/L^F$,
$H\cap L^F=L_0$, and
$[\N_G(S)^F:H]=2^{w-1}$. Thus the correct full
normalizer is assembled by this frame and the full
Lang fibre.
\end{lemma}
\begin{proof}
The generators \eqref{u-folded_odd_cycle_source_extension-eq-4} are rational because they commute
with $R$ and are $F_p$-fixed. They give every cyclic
multiplier and packet permutation in the first lemma.
Reducing a frame word with trivial relative action
using \eqref{u-folded_odd_cycle_source_extension-eq-5} leaves only $v_{\alpha,i}$ in the core
or $c_{\beta,i}$ in the torus. Both are in $L_0$.
The literal permutation equations introduce no further
kernel. This proves the intersection and, using \eqref{u-folded_odd_cycle_source_extension-eq-2},
the index. In particular one cannot apply the
$\delta=1$ connected-intersection product argument
while discarding $r_i^\delta=v_{\alpha,i}$.
\end{proof}

\begin{proposition}[Genuine source rotations and field word]\label{result-folded_odd_cycle_source_extension-4c2183be5a}
The all-plus parity source extends to the full
frame--field inertia with $R\widehat F_p^{\,f}$
in its kernel. Its $2\delta f$-th field power has
the common central scalar
\begin{equation}
 \widehat F_p^{\,2\delta f}=\kappa^w\quad(\nu=1),
 \qquad \widehat F_p^{\,2\delta f}=a^w\quad(\nu=-1).
                                                               \label{u-folded_odd_cycle_source_extension-eq-6}
\end{equation}
The same construction works for all odd central twists
on their combined frame--field stabilizers.
\end{proposition}
\begin{proof}
Use the trace Gelfand--Graev field extension of the
chosen exceptional constituent of $\SL_2(Q)$, with
ordinary operator $C=F_p$ of order $\delta f$.
It is genuine by multiplicity one and the rank-one
case of CS1305 Theorem~4.6. Use $w$ identical copies.

At $\nu=-1$ the core Frobenius is the literal cyclic
$F_0=\operatorname{Int}(S)F_q$, $S=\prod_i s_i$.
Thus its fixed core is $\SL_2(Q)^w$ and $r_i$ acts
on factor $i$ by $C_i^{-f}$. It has $\delta$-th power
one, as required by its core action in \eqref{u-folded_odd_cycle_source_extension-eq-5}.
Give the toral $r_i$ the same scalar $\zeta$ with
$\zeta^{2\delta}=a$; then $b_i$ has scalar
$\zeta^\delta$. Give the toral field tag scalar
$\mu$ with $\mu^f=\zeta^{-w}$, taking its free order
to be $4\delta f$. The core factors in
$R\widehat F_p^{\,f}$ cancel, and its toral scalar
is $\zeta^w\mu^f=1$. Its $2\delta$-th power gives
the second equation of \eqref{u-folded_odd_cycle_source_extension-eq-6}.

At $\nu=1$ write $R=VS$, with
$V=\prod_i n_{\alpha_{i,\delta-1}}$, and choose
identical packet Lang solutions
$l^{-1}F_0(l)=V$. Put $\phi(x)=lxl^{-1}$.
This identifies the adapted core with the same
$\SL_2(Q)^w$ fixed by $F_0$. Since $F_p(V)=V$,
the exact transported field cocycle is
\begin{equation}
\begin{gathered}
 c_j=lF_p^j(l)^{-1}\in K^{F_0},\qquad
 c_{j+k}=c_jF_p^j(c_k),\\
 c_f=\phi(R^{-1})S,\qquad
 c_{\delta f}=\phi\bigl((\prod_i v_{\alpha,i})^{-1}\bigr).
\end{gathered}                                                   \label{u-folded_odd_cycle_source_extension-eq-7}
\end{equation}
Let $A_i=\pi(c_{1,i})C_i$ on factor $i$, and assign
the core rotation $U_i=(A_i^f)^{-1}$.
More explicitly $\phi(r_i)=s_i c_{f,i}^{-1}$.
On the fixed core $s_i$ acts by $C_i^{-f}$, so its
operator is
$C_i^{-f}\pi(c_{f,i})^{-1}
 =(\pi(c_{f,i})C_i^f)^{-1}$.
This is precisely $U_i$; no commutation of
$c_{f,i}$ with $C_i^f$ is assumed.
Since $C_i^{\delta f}=1$, \eqref{u-folded_odd_cycle_source_extension-eq-7} gives
$U_i^\delta=\pi(\phi(v_{\alpha,i}))$ exactly;
its $2\delta$-th power is $\kappa$.
Moreover $U_i$ commutes with $A_i$.
Give every $b_i$ the same toral phase $z$ with $z^2=a$,
give $r_i$ toral phase one, and use toral field phase
one. Then $\prod_i U_i\cdot\prod_i A_i^f=1$,
which kills the actual defining word. The $2\delta f$
field power is $\kappa^w$, not an assumed identity.

Identical packet modules and identical Lang solutions
give honest packet place permutations. Equations \eqref{u-folded_odd_cycle_source_extension-eq-5}
and all their commutators hold on the entire $H$-module.
Induce it across the full index $2^{w-1}$ Lang fibre.
Its restriction to $L^F$ is irreducible by \eqref{u-folded_odd_cycle_source_extension-eq-2}, so
this is a genuine upper extension. No Lang lift is
assumed to commute with a rotation.

Here is the complete odd-twist presentation check.
Put $Y_0=\langle r_i,b_i,\mathfrak S_w\rangle$ and
let $\tau$ be the free field tag of order $4\delta f$.
Since all lifts are $F_p$-fixed, their upper subgroup
is the direct product $Y_0\times\langle\tau\rangle$.
In a $Y_0$ word with trivial relative permutation,
the normal form has no packet permutation. At
$\nu=1$ its rotation exponents are multiples of
$\delta$ and its $b_i$ exponents are even. By \eqref{u-folded_odd_cycle_source_extension-eq-5}
the kernel in $L$ is generated by the commuting
$v_{\alpha,i}$ and $c_{\beta,i}$, of order at most
four. At $\nu=-1$ it is generated by the
$c_{\beta,i}$, with $r_i^{2\delta}=c_{\beta,i}$.
Consequently $Y_0\cap L$ is a two-group in either
case. This includes every toral intersection; it
does not merely check generator squares.

For any odd-order central character $\xi$, let
$Y_\xi$ be the stabilizer of $\xi$ in that whole
rotation--field subgroup. Then
$Y_\xi\cap L\le Y_0\cap L$ is killed by $\xi$.
The formula $\widehat\xi(ly)=\xi(l)$,
$l\in L$, $y\in Y_\xi$, is therefore well defined
and multiplicative on $LY_\xi$. It gives value one
on every combined stabilizer word, even when
neither its rotation factor nor its field factor
separately stabilizes $\xi$.
The defining word $R\tau^f$ acts identically on
$L$ and lies in $Y_\xi$, hence is killed.
After its quotient, any word with zero outer field
power reduces by $\tau^f=R^{-1}$ to $Y_0$.
Thus that quotient introduces no odd-order toral
intersection. The finite tag relation introduces
only $R^{4\delta}=1$ and its central two-primary
subrelations. Tensoring and the same full-Lang
induction prove the assertion for every odd tag.
The full period scalar in \eqref{u-folded_odd_cycle_source_extension-eq-6} is unchanged.
\end{proof}

\paragraph{Actual ordinary finite transport.}
Globally $R$ is $F_p$-fixed, and
$R^{2\delta}$ is the ambient volume involution
$c_\alpha$ or $c_\beta$. Lang transport from $F$ to
ordinary $F_q$ uses an actual $l_G$ and retains
$l_GF_p^j(l_G)^{-1}$, its crossed cocycle and
$c_f=\phi(R^{-1})$. This global formula differs
from the partial core untwist \eqref{u-folded_odd_cycle_source_extension-eq-7}, where $S$ remains.
The full finite tag order is $4\delta f$; \eqref{u-folded_odd_cycle_source_extension-eq-6}
retains the actual central word. Arbitrary Spin lifts
with the same positive Weyl cycle cannot replace \eqref{u-folded_odd_cycle_source_extension-eq-4}.

\begin{lemma}[Regular parity and all odd colors]\label{result-folded_odd_cycle_source_extension-3ae3d0c007}
The regular relative group has its actual position
\begin{equation}
 W_\sigma=G(2\delta,2,w)
    =\ker\bigl(C_{2\delta}\wr S_w\longrightarrow C_2\bigr),
 \quad W_\lambda=C_{2\delta}\wr S_w.                \label{u-folded_odd_cycle_source_extension-eq-8}
\end{equation}
The map is cyclic-color parity. It sends $r_i$ to
zero and $b_i$ to one at $\nu=1$, and sends $r_i$
to one at $\nu=-1$. For any odd torus label $t$, let
$m_0$ count the zero labels and $m_b$ the nonzero
$\langle q,-1\rangle$ classes. Then
\begin{equation}
 W_{\lambda\xi_t}=(C_{2\delta}\wr S_{m_0})\times\prod_b S_{m_b},
 \quad W_{\sigma\xi_t}=G(2\delta,2,m_0)\times\prod_b S_{m_b}.
                                                               \label{u-folded_odd_cycle_source_extension-eq-9}
\end{equation}
\end{lemma}
\begin{proof}
In the actual connected factor $D_{\delta w}(q^2)$,
the relative $\delta$ rotations are even cyclic
colors: $q^2$ generates the order-$\delta$ subgroup.
Inversion of one positive $\delta$ packet has
orthogonal determinant $(-1)^\delta=-1$.
Thus the connected $SO$ normalizer requires even
total inversion parity, while packet permutations
are allowed. This gives exactly \eqref{u-folded_odd_cycle_source_extension-eq-8}, including its
position relative to \eqref{u-folded_odd_cycle_source_extension-eq-4}.

The action of $\langle q,-1\rangle$ on a nonidentity
odd label is free: reduction to its order-$\ell$
part has exact orbit length $2\delta$. In a class
choose color offsets $a_i$. A preserving permutation
has offsets $a_i-a_{\pi(i)}$, whose total parity
is zero. Hence it contributes an embedded symmetric
group wholly inside the regular parity subgroup.
All unrestricted cyclic colors are on the zero
labels, proving \eqref{u-folded_odd_cycle_source_extension-eq-9}. This uses equality on the full
torus labels, not only an order congruence.
\end{proof}

\paragraph{Relative branching and local good origins.}
An irreducible character of $C_{2\delta}\wr S_m$
has ordered $2\delta$-tuple of partition labels.
The index-two parity twist shifts those labels by
$\delta$. If the tuple is not fixed, restriction
to $G(2\delta,2,m)$ is irreducible and its two
wreath lifts are that half-shift pair. Choose their
origin by a fixed total order on tuples. If $m>0$
and the tuple is fixed, restriction splits into two
constituents, and either constituent induces to the
unique wreath character. A degenerate constituent
is not asserted to extend across the odd-color coset.
At $m=0$ both groups are trivial with no branching.

If an actual field companion exchanges the two
degenerate parity constituents, their induced
wreath module is still fixed: transport its
induction space with that companion, retaining
the odd-color coset operator. The projected
character is the single wreath character.
Its inertia may therefore contain a companion
outside the parity subgroup even though a chosen
individual split constituent is moved. The local
construction uses this induced module and its
computed inertia, not an extension of that split
constituent. The source module already retains the
square of every actual odd-color lift.

Fields fix the actual frame \eqref{u-folded_odd_cycle_source_extension-eq-4}. A source-restoring
companion acts on the zero wreath factor by an inner
action, so it cannot half-shift a nondegenerate tuple.
On the nonzero classes it can rotate all offsets
in a class; this centralizes its symmetric subgroup.
It can also permute classes, with genuine tensor
place operators for equal partition labels. This
gives a field-stable local good transversal for every
odd-color family, including $m_0=0$.
For a field-stabilizing local character and an actual
cyclic upper generator $s$, compute $g=s^e$ in the
physical upper group. Normalize an intertwiner by
$T^e=\pi(g)$. Schur's lemma and one scalar $e$-th
root give this genuine extension, retaining the
common period \eqref{u-folded_odd_cycle_source_extension-eq-6}. No type-$A$ relative-wreath
proposition is imported for $G(2\delta,2,m)$.

\paragraph{Regular map and precise assembly scope.}
The source center still has one $C_2$ component,
regular restriction is multiplicity free, and the
two source parities form one regular diagonal orbit.
Thus the actual maximal-extendibility and
Cabanes--Sp\"ath, arXiv:2410.20392, Proposition~2.3
check in the $\delta=1$ note applies to this newly
proved genuine source/frame map. It yields the same
full quotient-linear, actual-field covariant regular
extension map, retaining \eqref{u-folded_odd_cycle_source_extension-eq-8}--\eqref{u-folded_odd_cycle_source_extension-eq-9}.

The global vector scalar is $-1$, so every ordinary
graph--field product is excluded by its actual
central character. For even ambient rank the full
diagonal group is $C_2^2$ and fields fix it.
Accordingly the field-only good-orbit argument of
the cited $\delta=1$ note applies. All nonzero labels
remove the relative parity difference but leave
the two source orientations: the certificate is
$H=J$ of index two, not $H=D$.
Its independent height-zero degree check is
\begin{equation}
 |D_{\delta w}^{+}(q^2)|_\ell
   =|GL_w(q^{2\delta})|_\ell
   =(q^{2\delta}-1)_\ell^w(w!)_\ell.                \label{u-folded_odd_cycle_source_extension-eq-10}
\end{equation}
Use one nonzero primitive orbit and the unipotent
character one. The pointwise source component
survives; the odd orthogonal component has no
residual zero space and cannot centralize that
label. Thus it has the same $H=J$ certificate.

The full defect base is $(C_{Q-\nu})_\ell^w$;
the relative cyclic factor has order prime to
$\ell$, so its extra defect is a Sylow subgroup
of $S_w$. The full-coordinate characteristic-base
proof applies to these $w$ coordinates. The
primitive root-normalizer calculation above is
needed separately and prevents a subfield-torus
normalizer substitution.

To conclude a block character-triple theorem, the
Rossi regular generic map and height-zero source
retention must be instantiated on this folded
$D_{\delta w}(q^2)$ datum and its actual primal
$A_1^{\delta w}$ source, with the same full regular
embedding. The canonical source subpair, the
inertia-first regular source-block argument, the
full-inertia block equality and then
Ruhstorfer's \cite[Lemma~2.2]{Ruh20} must be
retained as in
Section~\ref{construction-folded_positive_pure_block_assembly}.
No residual folded core is included in this construction.
Its operators and coverage are independent of
the quarter-eigenvalue general-linear bridge.

\endgroup

\subsection{Finite paired-source inertia and sector comparisons}\label{sec:paired-finite-comparison}
Work over an algebraically closed splitting field of characteristic zero.
Let $\mathbf G$ be simply connected of type $D_m$ in odd characteristic,
where $m=2\delta w\geq6$, and let $\mathbf G\hookrightarrow\widetilde{\mathbf G}$
be its connected-center regular embedding. Fix the original Frobenius $F$
and an odd prime $\ell\ne p$. Write $G=\mathbf G^F$ and
$\widetilde G=\widetilde{\mathbf G}^F$. Let $S$ be the paired source torus,
$L=C_{\mathbf G}(S)^F$, $N=N_G(S)$, and let $\mathbf K$ be the
positive-coordinate type-$A$ Levi. Put
\[
 K=\mathbf K^F,\qquad
 \widetilde{\mathbf K}=\mathbf K Z(\widetilde{\mathbf G}),\qquad
 \widetilde K=\widetilde{\mathbf K}^{F},
\]
and set
\[
 \widetilde L=C_{\widetilde{\mathbf G}}(S)^F,
 \widetilde N=N_{\widetilde G}(S),\qquad
 T=C_{\widetilde{\mathbf K}}(S)^F,\quad N_A=N_{\widetilde K}(S).
\]
The rational factorizations are
\[
 N=L N_K(S),\qquad \widetilde N=\widetilde L N_A,
 \qquad \widetilde L\cap N_A=T.
\]
They follow from the algebraic paired-root factorization and Lang's
theorem for the connected intersection torus. In particular
$\widetilde N=N\widetilde L$ and
$\widetilde N/N=\widetilde L/L=\widetilde G/G$.

For each canonical torus character $\Xi_t$, retain the actual central
scalar and an odd-order toral label $t$ which is central in the dual
source Levi. Also retain every global quotient-linear translate.
The finite representation comparisons below hold on this full
odd-label domain. Within a specified $\ell$-block, the retained
labels are the $\ell$-primary tags supplied by its Jordan source;
an arbitrary odd tag is not declared to lie in that same block.
Let $\Lambda_A$ be the fixed finite type-$A$ torus extension map, with
its normalizer, actual-companion and quotient-linear covariance, and set
\[
 P_t=\Ind_{(N_A)_{\Xi_t}}^{N_A}\Lambda_A(\Xi_t).
\]
Thus the relative character is the trivial character, and the inducing
module has dimension one. Write $Q_i$ for the actual local
Deligne--Lusztig Morita bimodule in an individual right-hand sector $i$,
and $\pi_i$ for its character correspondence. The geometric inputs are
\cite[Theorem 2.27 and Lemma 3.1]{RuhDerived}, with the local comparison
from \cite[Theorem 5.2]{RuhDerived}. The underlying equivalence is the
individual local equivalence of \cite[Theorem 3.10]{RuhDerived}. No assertion
that a direct sum of different sectors is a Morita equivalence is made.

\begin{lemma}\label{lem:paired-unsigned-quarter-lifts}
An unsigned positive-coordinate Weyl representative centralizes the
quarter lift literally in the dual Spin group. For every odd-order
central source tag the global source has exactly two quotient-linear
selftwists, the identity and the volume twist.
\end{lemma}
\begin{proof}
In the Clifford model write
$\widehat s=\prod_{j=1}^m(1+E_j)/\sqrt2$, with
$E_j^2=-1$ and commuting $E_j$.
The inverse image of the positive-polarization $GL_m$ in $\Spin_{2m}$
is
\[
 H=\{(A,z)\in GL_m\times\mathbb G_m:z^2=\det A\}.
\]
Its torus is connected, because its defining character has primitive
exponent vector $(1,\ldots,1,-2)$, and its derived subgroup is $SL_m$.
Thus $H$ is connected. The orthogonal image of $\widehat s$ is the
scalar $i$ on the positive polarization and $-i$ on its dual, so
centralizes $GL_m$. The commutator map
$h\mapsto[h,\widehat s]$ takes values in the discrete kernel
$\{1,-1\}$. Connectedness and its value at the identity make it
identically one. Torus corrections also centralize $\widehat s$.

After removing the retained common central scalar, the positive
coordinates of an odd central twist belong to $i\mu_{\mathrm{odd}}$.
A paired reflection puts its two coordinates in
$-i\mu_{\mathrm{odd}}$. Centrality of the tag makes the exchange
and inversion retain the same odd coordinate values. These two
cosets are disjoint. A subset of paired reflections can multiply
the whole parameter by a global central scalar only if it flips
none or all of the coordinates. The corresponding kernel shifts
are $1$ and $\omega=\prod_j E_j$. Since $m$ is even,
$\omega^2=1$, and $\omega\ne1,-1$. The identity Weyl action on
the full torus cannot contribute an additional vector-kernel shift.
The all-pair reflection is Frobenius-fixed and has a rational lift
by Lang correction on the connected torus. Hence both shifts occur
and they are the only ones. Regular-embedding duality identifies
them with the two global quotient-linear selftwists.
\end{proof}

\begin{lemma}\label{lem:paired-physical-cuspidality}
The untwisted regular source is $d$-cuspidal for the physical
$d=\ord_\ell(q)$, so \cite[Proposition 2.4.2(a)]{Eng13} applies to
its ordinary source constituents.
\end{lemma}
\begin{proof}
Let the effective positive-coordinate action be $\epsilon_Aq$, with
$\ord_\ell(\epsilon_Aq)=2\delta$.
The sum roots $e_j+e_{j+\delta}$ form a $\delta$-cycle with wrap
$\epsilon_A^\delta$, whose toral polynomial is
$X^\delta-\epsilon_A^\delta$. But
\[
 q^\delta=-\epsilon_A^\delta\pmod\ell,\qquad
 q^\delta-\epsilon_A^\delta=-2\epsilon_A^\delta\ne0\pmod\ell.
\]
Consequently the derived sum-root torus has no physical
$\Phi_d$-part. The connected centralizer of the regular canonical
parameter is toral, and its connected central $\Phi_d$-part equals
that of $\widetilde{\mathbf L}^*$.
The toral unipotent character is $d$-cuspidal. The criterion in
\cite[Section 2.1.1]{Eng13} now establishes the asserted cuspidality.
The groups here are ordinary classical groups and $\ell$ is odd;
the exceptional and rational-triality exclusions in its Assumptions
2.1.2 and 2.2.3 do not apply. The Mackey hypothesis is the classical
one already fixed in the source construction.
\end{proof}

\begin{lemma}[Comparison of the actual sectors]
\label{paired-sector}
Let $a\in L$ be the rational representative of the product of all
paired-root reflections. Suppose $\rho\in\Lin(\widetilde G/G)$
is the central commutator character of this component. Then, on the
retained torus family,
\[
 \Xi_t^a=\Xi_t\rho,\qquad P_t^a=P_t\rho.
\]
If $P_t$ belongs to sector $i$, then its two transformed versions
belong to the same sector $j$, and
\[
 \pi_j(P_t\rho)=\pi_i(P_t)\rho,
 \qquad \pi_j(P_t^a)=\pi_i(P_t)^a.
\]
Consequently $\pi_i(P_t)\rho=\pi_i(P_t)$.
\end{lemma}
\begin{proof}
On every pair the reflection exchanges the two positive coordinates
and negates both. It fixes $S$ pointwise and normalizes $K$.
The product is Frobenius-fixed in the Weyl group; a rational
representative follows from Lang's theorem for the connected common
torus. In the dual Spin group its commutator with the quarter lift is
the nontrivial central packet shift. It fixes $t$, since $t$ belongs
to the pointwise source, and fixes the ambient central scalar.
Torus duality therefore gives the first displayed equality with the
\emph{global} character $\rho$. Covariance of the fixed $\Lambda_A$
and naturality of induction give the second.

For clarity, the module comparisons can be constructed without
inferring them from character invariance. The quotient morphism
$\kappa:\widetilde G\to\widetilde G/G$ grades the induction variety
by $(\widetilde G/G)^F$: its defining equation has unipotent
right-hand side and hence trivial quotient image. Multiplication by
$\rho(b)$ on the component of degree $b$ gives a bimodule
intertwiner for simultaneous left and right quotient twists.
It takes $Q_i$ to the sector corresponding to the right-hand twist,
and gives the first equality of character images.

Geometric conjugation by $a$ takes the induction variety to the one
with conjugated unipotent radical. The common Levi and the local
normalizer groups are preserved. In Ruhstorfer's comparison,
$g_1^{-1}g_2\in UV$ implies
$\kappa(g_1)=\kappa(g_2)$; projection, closed immersion and the
Frobenius shift all preserve this value. The comparison is thus an
actual grading-preserving bimodule isomorphism on the relevant
sector. Its local version uses $C_U(Q)$, whose quotient image is
also trivial. This gives the second equality of character images.
The two target sectors coincide because their right-hand characters
are equal. Finally $a\in L\leq N$ acts inner on the left-hand local
group, so $\pi_i(P_t)^a=\pi_i(P_t)$.
\end{proof}

\begin{lemma}[Covering-source inertia]
\label{paired-inertia}
Let $\mu_t$ be the regular source character defined by
$\pm R_T^{\widetilde L}(\Xi_t)$, and let $\lambda$ be any constituent
of $\mu_t|_L$. Then
\[
 N_{\Res_L\mu_t}=N_\lambda=N_{\mu_t}.
\]
These identities persist under all global quotient-linear translates
and do not require the odd-order label to be primitive.
\end{lemma}
\begin{proof}
The dual source centralizer at the canonical parameter has toral
identity component and component group $C_2$. The same statement
holds after $t$: taking the two-primary part bounds the component
group by the canonical one, and the pointwise paired reflection
represents its nontrivial component. Its central commutator is
unchanged by $t$. Regular-embedding duality therefore gives exactly
two global quotient-linear selftwists of $\mu_t$. In particular
its restriction to $L$ is multiplicity free with two constituents.

Replace any $n\in N$ by an unsigned representative
$b\in N_K(S)$, multiplying by an element of $L$.
In the regular dual group write the retained parameter as
$c\widehat s t$, with $c$ an ambient central scalar and
\[
 \widehat s=\prod_{j=1}^m(1+E_j)/\sqrt2,
 \qquad E_j^2=-1.
\]
The inverse image in Spin of the positive-coordinate $GL_m$
centralizer is the connected group
$\{(A,z):z^2=\det A\}$. Its commutator with $\widehat s$ takes
values in the discrete Spin covering kernel, so connectedness
forces that commutator to be trivial. Thus the unsigned dual
representative fixes $\widehat s$ literally, as well as $c$.
In particular the untwisted source $\mu_0$ is fixed by every $n\in N$.
\cite[Proposition 2.4.2(a)]{Eng13}, applied to this $d$-cuspidal
source, now makes every constituent of $\mu_0|_L$ $N$-invariant.
Here $d$ is the physical cyclotomic index, not necessarily the
effective type-$A$ cycle length.

Suppose $n$ fixes $\mu_t|_L$. Ordinary duality implies that
$\overline{\widehat s}\,\bar t^{\,b}$ and
$\overline{\widehat s}\,\bar t$ are conjugate in the ordinary
dual source Levi. Their odd parts are $\bar t^{\,b}$ and
$\bar t$; both are central there. Hence $\bar t^{\,b}=\bar t$.
The ordinary linear twist corresponding to $\bar t$ is therefore
$n$-invariant. Since every untwisted constituent is $N$-invariant,
$n$ fixes each constituent after this odd twist. Conversely an
element fixing one constituent fixes its covering restriction
orbit: the actions of $N$ and $\widetilde L/L$ on $\Irr(L)$
commute, since $[N,\widetilde L]\subseteq L$.
This proves $N_{\Res_L\mu_t}=N_\lambda$.

The equality $\bar t^{\,b}=\bar t$ also says that
$t^b t^{-1}$ lies in the global dual kernel. It has odd order,
so $\mu_t^b=\mu_t\tau$ for an odd-order global quotient-linear
character $\tau$. The central scalar $c$ and the Spin lift were
fixed exactly, so no extra two-primary kernel shift is present.
Conjugation by $b$ fixes the character on
$Z(\widetilde{\mathbf G})^F$, forcing $\tau$ to be trivial there.
The quotient
$\widetilde G/(G Z(\widetilde{\mathbf G})^F)$ is a $2$-group:
its diagonal part is controlled by $H^1(F,Z(G))$, with
$Z(G)=V_4$. Therefore $\tau=1$ and $n$ fixes $\mu_t$.
The reverse inclusion is immediate. Global quotient-linear
characters are invariant under $N$ and restrict trivially to
$L$, which proves the translate assertion.
\end{proof}

\begin{proposition}[Individual local images have coefficient one]
\label{paired-coefficient}
Let $\widetilde\psi_t=\pi_i(P_t)$ be formed inside its individual
Morita sector. Its Clifford correspondent over $\mu_t$ extends
$\mu_t$ to $\widetilde N_{\mu_t}$. Both $\mu_t$ and
$\widetilde\psi_t$ have exactly two global quotient-linear
selftwists. There is exactly one ordinary local constituent
$\psi$ above any given $N$-orbit of source constituents, and
\[
 \psi|_L=\sum_{n\in N/N_\lambda}\lambda^n,
 \qquad \psi(1)=[N:N_\lambda]\lambda(1).
\]
\end{proposition}
\begin{proof}
Clifford theory gives
$P_t|_T=\sum_{u\in N_A/(N_A)_{\Xi_t}}\Xi_t^u$, each term once.
Disconnected Deligne--Lusztig induction restricts to connected
Deligne--Lusztig induction because its two component quotients
agree. Thus
\[
 \widetilde\psi_t|_{\widetilde L}
       =\sum_{u\in N_A/(N_A)_{\Xi_t}}\mu_t^u.
\]
No duplication occurs in this sum. After removing the common
retained central scalar, every unsigned parameter has its
positive coordinates in $i\mu_{\rm odd}$. A nonidentity element
of the paired-reflection Weyl group changes at least one such
coordinate into $-i\mu_{\rm odd}$. These two cosets are disjoint.
Consequently two unsigned parameters can be conjugate in the
regular dual source Levi only when the paired-reflection element
is the identity, in which case the full torus parameters agree.
The actual central fibre remains present in this last equality.
Hence $(N_A)_{\Xi_t}=(N_A)_{\mu_t}$ and the sum has coefficient
one. The individual Morita equivalence makes its image
irreducible. Clifford correspondence then supplies an extension
of $\mu_t$, rather than merely a projective representation.

Lemma~\ref{paired-sector} supplies the nontrivial local selftwist.
If $\widetilde\psi_t\tau=\widetilde\psi_t$, its restriction
to $\widetilde L$ shows $\mu_t\tau=\mu_t^n$ for some $n\in N$.
These two covering sources have equal ordinary restrictions, so
Lemma~\ref{paired-inertia} makes $n$ fix $\mu_t$. Thus $\tau$ is already
a selftwist of $\mu_t$. There are exactly two local selftwists.

For a regular irreducible character restricting to a normal
subgroup with common multiplicity $a$ and $r$ constituents,
Clifford theory gives $|\St|=a^2r$. On both sides $|\St|=2$,
so $a=1$ and $r=2$. The regular local degree is
$[N:N_{\mu_t}]\mu_t(1)$; each of its two ordinary constituents
therefore has degree $[N:N_\lambda]\lambda(1)$.
An ordinary constituent above $\lambda$ has restriction containing
its full $N$-orbit and hence at least this degree. Equality proves
the displayed restriction and coefficient one. The equality
$N_{\Res_L\mu_t}=N_\lambda$ prevents fusion of the two source
diagonal constituents, so they match the two local constituents
bijectively.
\end{proof}

\begin{lemma}[The lifted map is the initial finite map]
\label{paired-samemap}
Define $\Lambda(\lambda)$ as the $\lambda$-Clifford correspondent
of the unique ordinary local character in
Proposition~\ref{paired-coefficient}. Suppose the stable-transversal
hypotheses of \cite[Proposition 2.3]{CS26}, are supplied
for this ordinary map, with
\[
 X=\widetilde L,\quad A=\widetilde N,\quad
 X_0=L,\quad A_0=N.
\]
Then its lifted regular extension map is the initial
Morita-defined finite extension map, pointwise.
\end{lemma}
\begin{proof}
Choose $\lambda\mid\mu_t$ and let $\mu_{t,\lambda}$ be its
existing Clifford correspondent in $\widetilde L_\lambda$.
Multiplicity one makes it an extension of $\lambda$.
Lemma~\ref{paired-inertia}, the rational factorization and no fusion give
\[
 \widetilde N_{\mu_t}=\widetilde L N_\lambda,
 \quad\widetilde N_\lambda=\widetilde L_\lambda N_\lambda,
 \quad\widetilde L_\lambda\cap N_\lambda=L.
\]
Restrict the initial Morita extension of $\mu_t$ to its
$\lambda$-isotypic space. Proposition~\ref{paired-coefficient} says this
space has dimension $\lambda(1)$, so it is a common extension of
$\mu_{t,\lambda}$ and $\Lambda(\lambda)$ to
$\widetilde N_\lambda$. Proposition 2.3 constructs a common
extension with precisely these two restrictions.

Two such extensions of the irreducible $\lambda$ differ by a
linear character of $\widetilde N_\lambda/L$. Equality on
$\widetilde L_\lambda$ and on $N_\lambda$ forces that character
to be trivial on each subgroup: an intertwiner restricting to
$\lambda$ is scalar, by Schur's lemma. These subgroups generate
$\widetilde N_\lambda$, so the character is trivial. The common
extensions coincide. Induction to $\widetilde N_{\mu_t}$
reconstructs the initial regular extension and proves equality
of maps. In particular its relative trivial character has not
been changed by an unnoticed linear twist.
\end{proof}

\subsection{Selected constituents in an induced-function model}
\label{construction-gg_semimap_coherence}

The next two lemmas compare connected-center coverings without
requiring a unique quotient-linear twist between them. The finite
relations of a physical normalizer are treated separately.

\begin{lemma}\label{lem:whittaker-selftwist-identity}
Let $L\lhd\widetilde L$ have abelian quotient, let $U\le L$, and
let $\vartheta\in\Lin(U)$. Realize
$V=\Ind_U^{\widetilde L}\vartheta$ as functions satisfying
$f(ug)=\vartheta(u)f(g)$, with right translation.
Suppose $\rho\in\Irr(\widetilde L)$ has
$\langle\rho|_U,\vartheta\rangle=1$.
There is exactly one constituent $\lambda$ of $\rho|_L$ with
nonzero $\vartheta$-multiplicity; its multiplicity and its
$\vartheta$-multiplicity are both one.
For $\nu\in\Lin(\widetilde L/L)$ put
$M_\nu f(g)=\nu(g)f(g)$.
If $\rho\nu=\rho$, the operator $M_\nu$ acts as the identity on
the selected $\lambda$-submodule of the unique copy of $\rho$ in $V$.
\end{lemma}
\begin{proof}
The $\vartheta$-multiplicity is the sum, over the constituents of
$\rho|_L$, of their multiplicities times their
$\vartheta$-multiplicities. Each summand is a nonnegative integer,
and their sum is one. This proves the first assertion.
Frobenius reciprocity also makes the multiplicity of $\rho$ in $V$
one. Multiplication by $\nu$ carries the $\rho$-submodule to the
$\rho\nu$-submodule and commutes with $L$. For a selftwist it
therefore preserves that unique submodule and is scalar on its
selected irreducible $\lambda$-submodule.

Evaluation $\varepsilon(f)=f(1)$ is a $\vartheta$-equivariant
functional. It is nonzero on the $\rho$-submodule: otherwise every
right translate of every function in that submodule would vanish at
$1$, so each such function would vanish everywhere. By the first
assertion it is nonzero on precisely the selected constituent.
Since $\varepsilon M_\nu=\varepsilon$, the scalar is one.
\end{proof}

\begin{lemma}\label{lem:whittaker-comparison-action}
Let $A$ act on $\widetilde L$, preserving $L,U,\vartheta$.
Retain $\rho,\lambda$ from
Lemma~\ref{lem:whittaker-selftwist-identity}. For each $a\in A_\lambda$
choose $\nu_a\in\Lin(\widetilde L/L)$ with
$\rho^a=\rho\nu_a$. Define
\[
 T_a f(g)=f(a^{-1}(g)),\qquad K_a=M_{\nu_a^{-1}}T_a.
\]
The restrictions of the $K_a$ to the selected $\lambda$-space
give a genuine action of $A_\lambda$. They are independent of the
choices of $\nu_a$ and fix its Whittaker functional.
\end{lemma}
\begin{proof}
The operator $T_a$ sends the unique $\rho$-submodule to its
$\rho^a$-submodule, so $K_a$ returns it to the original one.
The selected constituent is preserved because $a$ fixes $\lambda$
and preserves the Whittaker functional.
Precomposition gives $T_aT_b=T_{ab}$ and
$T_aM_\nu T_a^{-1}=M_{\nu^a}$.
The characters $\nu_a\nu_b^a$ and $\nu_{ab}$ have quotient a
selftwist of $\rho$. Thus $K_aK_bK_{ab}^{-1}$ is the
corresponding multiplication operator, which is the identity on the
selected constituent by
Lemma~\ref{lem:whittaker-selftwist-identity}. The same lemma proves
independence of each choice of $\nu_a$. Both precomposition and
multiplication fix evaluation at $1$, proving the last assertion.

Such choices exist here. Multiplicity one makes $\lambda$ extend
to its inertia in $\widetilde L$. Clifford theory and Gallagher's
theorem compare any two covering characters by a linear character of
that abelian inertia quotient. Extending that character to the full
abelian quotient $\widetilde L/L$ gives the required $\nu_a$.
\end{proof}

We record explicitly the additional requirement for physical
normalizers. Let $E=LH$ be an actual finite character inertia,
where $H$ preserves the inducing data and its automorphisms extend
to $\widetilde L$. Put $C=L\cap H$ and write the representation
on the selected space as $\Lambda_\lambda:L\to\mathrm{GL}(V_\lambda)$.
For $c\in C$ its action on evaluation has a scalar
$\vartheta_{\mathrm{line}}(c)$, defined by
$\varepsilon\Lambda_\lambda(c)=
\vartheta_{\mathrm{line}}(c)\varepsilon$.
This is a linear character of $C$. Both normalized precomposition
and $\Lambda_\lambda(c)$ implement the same inner automorphism,
so Schur's lemma and evaluation give
\begin{equation}\label{eq:physical-whittaker-inner}
 K_{\operatorname{Int}(c)}=
 \vartheta_{\mathrm{line}}(c)^{-1}\Lambda_\lambda(c).
\end{equation}

Choose representatives $q_a\in H$ of $E/L$, with $q_1=1$, and put
$q_aq_b=c(a,b)q_{ab}$, where $c(a,b)\in C$.
If $\alpha_a$ is the automorphism induced by $q_a$, then
\begin{equation}\label{eq:physical-whittaker-cocycle}
 K_{\alpha_a}K_{\alpha_b}=
 \vartheta_{\mathrm{line}}(c(a,b))^{-1}
 \Lambda_\lambda(c(a,b))K_{\alpha_{ab}}.
\end{equation}
Consequently the matrices $Q_a=s_aK_{\alpha_a}$ satisfy the
actual multiplication in $E$ precisely when
\begin{equation}\label{eq:physical-whittaker-phases}
 s_as_b/s_{ab}=\vartheta_{\mathrm{line}}(c(a,b)),
 \qquad s_1=1.
\end{equation}
In the paired source application,
Proposition~\ref{result-paired_a1_finite_line_extension-43a2f65c8a}
supplies the line extension
$\widehat\vartheta\in\Lin(H)$, with the Frattini equality of
Lemma~\ref{result-paired_a1_finite_line_extension-ccd88e44e0}.
In the general finite model of this paragraph, extension of
$\vartheta_{\mathrm{line}}$ to $H$ remains an explicit hypothesis.
Given this extension, set $s_a=\widehat\vartheta(q_a)$;
then \eqref{eq:physical-whittaker-phases} holds, and the
representation of $E$ is
$lq_a\mapsto\Lambda_\lambda(l)Q_a$.

These equations check every actual word. If a word in the $q_a$
and their inverses is $c\in C$, its normalized semimap matrix is
$\vartheta_{\mathrm{line}}(c)^{-1}\Lambda_\lambda(c)$.
The scalar supplied by $\widehat\vartheta$ is
$\vartheta_{\mathrm{line}}(c)$, so the physical matrix is exactly
$\Lambda_\lambda(c)$. In particular, $q_a^r=c$ implies
\[
 Q_a^r=\Lambda_\lambda(c),\qquad
 s_a^r=\vartheta_{\mathrm{line}}(c).
\]
Thus Pin squares, toral commutators, signed wraps and finite
field-period relations retain their actual right sides. Global
quotient-linear twists are trivial on words inside $G$; their
actual values are retained on words outside $G$.
The abstract comparison action does not replace the physical
line-extension hypothesis.

\section{Canonical source blocks and compatible origins}\label{sec:chapter-9}

\subsection{The regular canonical pair gives the full normalizer block}\label{construction-canonical_source_regular_block_induction}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi

\paragraph{Exact hypotheses and the prime three.}
Let $X=\mathbf X^F$ be the actual connected-centre regular
group of ordinary type $D$ (simply connected derived root datum),
$q$ odd, and $\ell\ne p$ odd. Let $s\in X^{*F}$ be the
canonical $\ell'$-parameter, and let $(\mathbf L,\lambda)$ be
its \emph{canonical} $d$-cuspidal pair obtained from the actual
unipotent Jordan pair $(\mathbf L_s^*,\alpha)$ by Enguehard
Propositions 2.1.4 and 2.1.7, with $d=\operatorname{ord}_\ell(q)$.
Put $L=\mathbf L^F$, $Q=Z(\mathbf L)^F_\ell$, and assume
\begin{equation}
 \mathbf L=C_{\mathbf X}(Q),\quad L=C_X(Q),\qquad
 \lambda(1)_\ell=|L:Q|_\ell.                           \label{u-canonical_source_regular_block_induction-eq-1}
\end{equation}
The actual source block $c=\bl_L(\lambda)$ has central
defect $Q$, and $B$ denotes the block corresponding to this
canonical pair. The ambient and intermediate groups used
below are classical; no rational ${}^3D_4$ component is present.

These data satisfy Enguehard Hypotheses 2.1.2 and 2.2.3 at
$\ell=3$: its exceptional-component and rational-triality
lower bound $\ell\geq5$ does not apply to ordinary $D$.
The Mackey hypothesis is available for the classical root
data used here. Source membership must retain the actual
Jordan pair; neither the degree in \eqref{u-canonical_source_regular_block_induction-eq-1} nor an arbitrary
genuine source extension substitutes for that hypothesis.

\begin{lemma}[The regular canonical pair gives the full normalizer block]\label{result-canonical_source_regular_block_induction-d681277995}
Put $N=\N_X(Q)$. There is one block $b$ of $N$ over the
$N$-orbit of $c$, and
\begin{equation}
                  b^X=B.                              \label{u-canonical_source_regular_block_induction-eq-2}
\end{equation}
Every retained character
$I^X_{(\mathbf L,\lambda\xi_t)}(\eta)$, with
$t\in Z(\mathbf L^*)^F_\ell$, belongs to $B$.
Every local Clifford parameter above the source characters
$\lambda\xi_t$ belongs to $b$. Consequently a same-source
regular parametrization matches these actual blocks for all
relative labels in its retained domain.
\end{lemma}
\begin{proof}
For the canonical $\ell'$-source, Enguehard Proposition
2.1.6 and \eqref{u-canonical_source_regular_block_induction-eq-1} give the Brauer-subpair inclusion
\begin{equation}
                        (1,B)\subseteq(Q,c).            \label{u-canonical_source_regular_block_induction-eq-3}
\end{equation}
This is the actual source-pair statement, not merely
Lusztig-series membership. Since $C_X(Q)=L$, block
induction from $c$ to $X$ is defined, and \eqref{u-canonical_source_regular_block_induction-eq-3} identifies
$c^X=B$.

In the inertia $N_c$, $Q$ is normal and $C_{N_c}(Q)=L$.
The central-defect covering result, Navarro Corollary 9.21,
gives one block $b_c$ above $c$; Fong--Reynolds gives its
unique block $b$ in $N$ over the orbit of $c$. Its defect
contains $Q$. Hence its defect centralizer in $X$ lies in
$C_X(Q)=L\leq N$, so block induction $b^X$ is defined.
Block induction inside $N_c$ and then $N$ gives $c^N=b$.
Transitivity therefore proves \eqref{u-canonical_source_regular_block_induction-eq-2}:
\begin{equation}
                  b^X=(c^N)^X=c^X=B.                 \label{u-canonical_source_regular_block_induction-eq-4}
\end{equation}
Thus the same canonical source subpair identifies both
global and local blocks, without requiring that $(Q,c)$
already be a \emph{maximal} Brauer pair.

For retained odd $t$, apply Enguehard Proposition 2.3.6
with its $s_0=t$ and $L_0=L$. This substitution is valid:
the unique odd-order orthogonal lift of the retained tag
has no eigenvalue $-1$. Its centralizer has one orthogonal
$+1$ factor and general-linear reciprocal factors, so
$C_{\mathbf X^*}(t)$ is an actual ordinary Levi,
with the same central two-isogeny and full determinant
tori. Thus the group $G(t)$ in Proposition 2.3.6 is
the dual actual Levi required there, not an unspecified
endoscopic centralizer transported as a group module.
Since $t\in Z(\mathbf L^*)$ and
$\mathbf L^*=C_{\mathbf X^*}(S)$ for the actual
$\Phi_d$-torus $S$, one has
\[
 C_{C_{\mathbf X^*}(t)}(S)=\mathbf L^*.
\]
Thus $\mathbf L^*$ is still the required $d$-split Levi
inside $C_{\mathbf X^*}(t)$, and the actual unipotent
source remains $(\mathbf L_s^*,\alpha)$. Its conjugacy
condition in that proposition is therefore satisfied
with the \emph{same} $\alpha$. Its new ambient Levi
$M^*=C_{\mathbf X^*}(Z^\circ(\mathbf L^*)_{\Phi_d})$
is again $\mathbf L^*$, and its new source is
$\mu=\lambda\xi_t$. The proposition's block-series
identity gives
\begin{equation}
 \Irr(B)\cap\mathcal E(X,st)
                  =\mathcal E(X,(\mathbf L,\lambda\xi_t)).
                                                               \label{u-canonical_source_regular_block_induction-eq-5}
\end{equation}
Linear twisting preserves $d$-cuspidality inside $\mathbf L$
by Rossi Lemma 3.7 applied \emph{to that group}. Hence the
actual characters $I^X_{(\mathbf L,\lambda\xi_t)}(\eta)$
on the left side belong to $B$.

The independent canonical retained-source calculation
on the domains used here gives
$\Irr(c)=\{\lambda\xi_t\}$. This exhaustion is not
asserted for an arbitrary central-defect source with
an odd derived central intersection. Every local
Clifford parameter above this specified family is
in the sole covering block $b_c$ and hence in $b$.
This proves the claimed block equation for a parametrization
using those actual sources and relative groups. Source
extensions supply its local characters, but \eqref{u-canonical_source_regular_block_induction-eq-3}--\eqref{u-canonical_source_regular_block_induction-eq-5}
supply their block correspondence. Rossi Lemma 3.13 is
not used: its $\ell\geq5$ hypothesis would fail at three.
\end{proof}

\paragraph{All regular linear translates.}
Include the full quotient-linear stable family in the
same regular embedding. Decompose a linear translate
$\mu$ into its $\ell'$ and $\ell$ parts. The $\ell'$ part
translates the canonical pair, $c,B,b$, and \eqref{u-canonical_source_regular_block_induction-eq-3}--\eqref{u-canonical_source_regular_block_induction-eq-4}
with it. The $\ell$ part is trivial on all $\ell$-regular
elements and therefore does not change the block; it is
covered by \eqref{u-canonical_source_regular_block_induction-eq-5}. If the chosen regular source extension
map satisfies full linear covariance, and Rossi's
global labels are used on that same family, Lemmas 3.5
and 3.7 give the matching translate of the global label.
The explicit proof of Rossi Lemma 3.14, equations
(3.7)--(3.8), applies on this stable family. No extension
map on the unretained cuspidal characters is assumed.

\paragraph{Full inertia before lowering.}
Suppose independently that global and local regular
restrictions are multiplicity free and their full-linear
parametrization matches the constituent inertias. For a
matched constituent pair $\chi,\psi$, put
\begin{equation}
 T=\widetilde G_\chi=G\widetilde N_\psi,
                       N_T(Q)=\widetilde N_\psi.         \label{u-canonical_source_regular_block_induction-eq-6}
\end{equation}
The required regular block equation is first the
equation \eqref{u-canonical_source_regular_block_induction-eq-2} with $X=\widetilde G$ and its actual
regular canonical source pair. Use the covering-Brauer
correspondence \cite[Lemma~2.3]{A19} with
$X=G$, full overgroup $\widetilde X=\widetilde G$,
$M=N_G(Q)$ and \emph{full}
$\widetilde M=N_{\widetilde G}(Q)$; take its intermediate
$\widehat M=\widetilde N_\psi$ and
$\widehat X=G\widehat M=T$.
The full-group hypothesis holds because
$Q$ is characteristic in the actual defect $D$, so
$\widetilde M\geq M N_{\widetilde G}(D)$.
It is not necessary, or valid without proof, to impose
that full-group hypothesis on $\widetilde N_\psi$ itself.

The Clifford block of the local extension in
$\widetilde N_\psi$ lies under the matched regular local
block. Part (a) of that correspondence induces it to
a block of $T$ over $B$ and under the matched regular
global block. The global Clifford block has these same
two properties. An independent certificate extending
to $\widetilde G_B$ makes every intermediate block over
$B$ invariant under that group; transitivity of the
covering blocks under a fixed regular block then makes
the two $T$-blocks equal. Only \emph{after} this equality
at the entire group \eqref{u-canonical_source_regular_block_induction-eq-6} is established may Ruhstorfer's
\cite[Lemma~2.2]{Ruh20} be applied to every smaller
$G\leq J\leq T$.

These last steps explicitly require the local multiplicity
premise and the independent global extension certificate.
A genuine source intertwiner by itself supplies neither.

\endgroup

\subsection{Parity of a pointwise torus stabilizer}\label{construction-mixed_component_residual_core}

\begingroup

\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi

All assertions in this construction concern ordinary type $D$ and odd defining
characteristic.  They identify a genuine primal Levi factor; they do not
replace its irreducible characters by tensor products of their Jordan
parameters.

\begin{lemma}[Parity of a pointwise torus stabilizer]\label{result-mixed_component_residual_core-317e0adfb7}
Let $S$ be a torus acting diagonally on an orthogonal coordinate packet
with weights $\lambda_1,\ldots,\lambda_m\in X(S)$ on one vector from
each hyperbolic pair.  A signed permutation $(\sigma,\epsilon)$ fixes
$S$ pointwise precisely when
\[
 \lambda_{\sigma(i)}=\epsilon_i\lambda_i
 \qquad(\epsilon_i\in\{1,-1\}).
\]
If every $\lambda_i$ is nonzero, then $\prod_i\epsilon_i=1$.
In particular an odd signed permutation fixing $S$ pointwise forces
a zero coordinate weight in that packet.
\end{lemma}
\begin{proof}
View the weights as nonzero linear polynomials in
$\operatorname{Sym}_{\mathbb Q}(X(S)\otimes\mathbb Q)$.
Multiplying the displayed equations gives
\[
 \prod_i\lambda_i=(\prod_i\epsilon_i)\prod_i\lambda_i.
\]
This polynomial ring is an integral domain of characteristic zero.
Its nonzero product therefore cancels, proving the claim.
The argument is on the actual torus lattice, and does not assume that
distinct torus weights remain distinct on an individual finite
$\ell$-subgroup.
\end{proof}

\begin{proposition}[The graph-stable line forces two zero packets]\label{result-mixed_component_residual_core-b5a5932b18}
Use the ordinary type-$D$ quasi-isolated parameter with equal orthogonal
packets in Enguehard, \emph{Towards a Jordan decomposition of blocks},
Section~3.2.4(a).  Write the full component group as
\[
 A=\langle a,b\rangle,\qquad a=\delta_1\delta_2.
\]
For even rank it is $C_2^2$ with $b=\tau\gamma_0$; for odd rank it
is $C_4$ with $b=\tau\delta_1\gamma_0$ and $b^2=a$.
Let $S$ be the actual source-center torus, let $L=\C_G(S)$ be its
primal Levi, and let $A_L$ be the image of
$H_s\cap L$ in $A$, using the actual endoscopic subgroup
$H_s=\pi^{-1}\C_{G^*}(s)\subseteq G$.
Let $A_{L,\alpha}\leq A_L$ be the retained source-label stabilizer.
Suppose $|A_{L,\alpha}|=2$ and $A_{L,\alpha}$ is stable under the single-packet graph
action $g$ satisfying
\[
 g(a)=a,\qquad g(b)=ab.
\]
Then $A_{L,\alpha}=\langle a\rangle\leq A_L$.  Each of the two orthogonal packets
has a nonzero-dimensional zero-weight space for $S$.  The primal
Levi $L$ therefore has a residual orthogonal factor of type
$D_r$ with $r\geq2$.
\end{proposition}
\begin{proof}
In $C_2^2$, the graph action exchanges the order-two lines
$\langle b\rangle$ and $\langle ab\rangle$ and fixes only
$\langle a\rangle$.  In $C_4$ there is only one order-two subgroup.
Thus in both cases $a\in A_{L,\alpha}\leq A_L$.

Choose a torus-normalizer representative of this component in
$H_s\cap L$.  Since $L$ centralizes $S$ pointwise, its Weyl action
fixes each coordinate weight of $S$.  On each orthogonal packet
the component $a$ is the odd diagram class $\delta_j$.  Multiplication
by the connected packet Weyl group changes its sign parity by an
even number; any general-linear packet Weyl correction does not
change this parity on the orthogonal packets.  The preceding lemma
therefore forces at least one zero coordinate weight in each packet.

The zero-weight part in the natural orthogonal space is the sum of
these two nondegenerate orthogonal subspaces.  A zero hyperbolic pair
contributes two dimensions.  The total zero space consequently has
dimension at least four.  The root groups on this total zero space
belong to $\C_G(S)$ and form the residual primal $D_r$ factor,
$r\geq2$.  This is one factor of the original Levi; the two packet
factors used to describe $\C_{G^*}^\circ(s)$ are not asserted to be
factors of the original primal representation.
\end{proof}

\begin{lemma}[A rational graph representative centralizing the odd center]\label{result-mixed_component_residual_core-9855570716}
In the preceding proposition suppose $S$ and $L$ are defined under
the actual source Frobenius and let $Q=Z(L)^F_\ell$, for odd $\ell$.
There is a rational determinant-$-1$ orthogonal reflection supported
on the residual zero-weight space.  Its conjugation on $\operatorname{Spin}$
is an $F$-equivariant graph automorphism, and it centralizes $Q$
pointwise.
\end{lemma}
\begin{proof}
The zero-weight space is Frobenius stable and carries a nondegenerate
quadratic form.  Its rational points contain a vector of nonzero norm:
otherwise the quadratic polynomial would vanish on every vector over
the finite field of odd characteristic, forcing the associated
bilinear form to be zero.  Reflection in such a vector is rational,
has determinant $-1$, and acts trivially on the orthogonal complement.
It induces the usual graph class on the residual even orthogonal
group and the ambient spin group.  Its square as an orthogonal
transformation is the identity, so its automorphism has its actual
order-two relation.

The algebraic center of the residual $D_r$ factor is two-primary.
The odd subgroup $Q$ thus acts trivially on the zero space and acts
only through the other central torus factors of $L$.  The supported
reflection commutes with it.  This remains valid if Frobenius folds
or interchanges the two endoscopic packets: their total zero-weight
space, and the rational quadratic form on it, are still stable.
The assertion does not require a rational Pin lift of the reflection.
\end{proof}

\paragraph{Application and exact scope.}
For a graph-stable block, invariance of its canonical source implies
stability of the source component subgroup, after the usual connected
normalizer correction.  In a graph-stable $H_\chi=1$, $J_B=2$ component
configuration this is the hypothesis that singles out
$A_{L,\alpha}=\langle a\rangle\leq A_L$.
The statement does not silently identify $A_L$ with $A_{L,\alpha}$.
An $A$-only source with $A_{L,\alpha}=\langle b\rangle$ is a different configuration:
its line is exchanged by the displayed graph transvection.  This construction
does not assert that every order-two source without graph stability
has an orthogonal core.

The rational reflection supplies a pointwise-$Q$ graph representative.
It does not prove extendibility of the original non-unipotent source
character to its full normalizer, or identify the linear discrepancy
$\delta_{\lambda,g}$ in a chosen extension map.  Those remain separate
representation-theoretic requirements.  In particular no tensor
operator on the original $D_r$ source character has been inferred from
its endoscopic Jordan parameters.

\endgroup

\subsection{An intrinsic central Frobenius tag}\label{construction-mixed_component_rational_tag_classification}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi

Write $z_v$ for the kernel element of $\operatorname{Spin}_{2n}\to
\operatorname{SO}_{2n}$.  In odd rank write $z_s$ for a generator
of the order-four center, so $z_s^2=z_v$; in even rank choose either
spin element $z_s\notin\langle z_v\rangle$.
The diagonal group is denoted $D$, its individual character
stabilizer $H_\chi$, and its block stabilizer $J_B$.

\begin{lemma}[An intrinsic central Frobenius tag]\label{result-mixed_component_rational_tag_classification-cd507c1d10}
Let $\pi:G_{\rm sc}\to G_{\rm ad}$ be a central isogeny with kernel
$Z$, and assume $F$ acts trivially on $Z$.  For $s\in G_{\rm ad}^F$
semisimple and a lift $t\in G_{\rm sc}$, put
\[
 c_F(s)=F(t)t^{-1}\in Z.
\]
This is independent of $t$ and invariant under rational adjoint
conjugacy.  If $\tau$ commutes with $F$, then
$c_F(\tau(s))=\tau(c_F(s))$.  In particular rational conjugacy
of $\tau(s)$ and $s$ forces $\tau(c_F(s))=c_F(s)$.
\end{lemma}
\begin{proof}
Changing $t$ by $zt$ multiplies the displayed value by
$F(z)z^{-1}=1$.  For a rational adjoint conjugator choose any
simply connected lift $x$; its Frobenius defect is central, so
\[
 F(xtx^{-1})(xtx^{-1})^{-1}=F(t)t^{-1}.
\]
The equivariance assertion follows by applying $\tau$ to the
same equation.  Inner or diagonal restoring corrections therefore
cannot change this tag.
\end{proof}

\begin{proposition}[All diagonal-size-four possibilities]\label{result-mixed_component_rational_tag_classification-bfbaa7ea0a}
In ordinary type $D_n$ in odd characteristic, the only cases
with $|D|=4$ are
\begin{equation}
 \begin{array}{c|c|c|c}
 n& G&\text{condition}&D\\ \hline
 \text{even}&D_n(q)&q\text{ odd}&C_2^2\\
 \text{odd}&D_n(q)&q\equiv1\pmod4&C_4\\
 \text{odd}&{}^2D_n(q)&q\equiv-1\pmod4&C_4.
 \end{array}                                                     \label{u-mixed_component_rational_tag_classification-eq-1}
\end{equation}
In each case $F$ acts trivially on the full simply connected
center.  In the first row fields act trivially on $D$, while a
graph transposition fixes $z_v$ and maps $z_s$ to $z_vz_s$.
In the cyclic rows the graph acts by inversion; a field power
$F_p^j$ acts by the exponent $p^j$ on $D$.
\end{proposition}
\begin{proof}
In even rank the center is elementary abelian of order four.
Odd-power field maps fix it, and the ordinary graph swaps its
two spin elements.  Twisted Frobenius therefore leaves only the
order-two vector line fixed.  In odd rank the center is cyclic
of order four; split and twisted Frobenius act by the exponents
$q$ and $-q$, respectively.  Their fixed groups have order four
exactly in the two cyclic rows.  The diagonal group is the Lang
cohomology quotient of this center and has the same order;
these computations also prove the asserted automorphism actions.
These are the standard root-data calculations also recorded in
Cabanes--Sp\"ath, arXiv:2410.20392v2, Section~2.E and 2.24.
\end{proof}

\begin{proposition}[Folded forms cannot be the obstructing inertia]\label{result-mixed_component_rational_tag_classification-57a1b58b08}
Consider a branch $H_\chi=1$, $|J_B|=2$ in one of \eqref{u-mixed_component_rational_tag_classification-eq-1}.
An outer action for which the fixed-point projection
$(D/H_\chi)^\tau\to(D/J_B)^\tau$ can fail to be onto is a graph
transvection in $C_2^2$, or inversion in $C_4$.
In either case $J_B=\langle z_v\rangle$ and a $\tau$-fixed
character has central character
\begin{equation}
 \omega(z_v)=1,\qquad \omega(z_s)\in\{1,-1\}.         \label{u-mixed_component_rational_tag_classification-eq-2}
\end{equation}
For its rational semisimple parameter, the special-orthogonal lift
is unfolded: $F(\widehat s)=\widehat s$.
If instead the lift were folded, $F(\widehat s)=-\widehat s$,
the rational series could not be $\tau$-stable.
\end{proposition}
\begin{proof}
In $C_2^2$ a graph transvection has the unique fixed order-two
line $\langle z_v\rangle$; the other two lines are exchanged.
In $C_4$ the order-two subgroup is unique.  Identity actions
have a surjective fixed-point projection and require no mixed
alignment argument.  A stable central character kills
$[Z,\tau]=\langle z_v\rangle$, proving \eqref{u-mixed_component_rational_tag_classification-eq-2}.

For a rational adjoint parameter the special-orthogonal lift
satisfies $F(\widehat s)=\pm\widehat s$, since the quotient
kernel is $\{1,-I\}$.  In the folded case the simply connected
tag $c_F(s)$ projects to $-I$ and therefore lies outside
$\langle z_v\rangle$.  Every transvection or inversion under
consideration changes such an element to $z_vc_F(s)$, contradicting
the preceding lemma if the rational series is stable.

Equivalently, central duality identifies $\omega$ with the tag
$c_F(s)$; see Cabanes--Sp\"ath, Lemma~3.13.  The vector class is
isotropic for the type-$D$ perfect pairing, so
$\omega(z_v)=1$ corresponds precisely to
$c_F(s)\in\langle z_v\rangle$.  The folded classes have
$\omega(z_v)=-1$; in odd rank their value on a spin generator is
$i$ or $-i$.  This also shows directly why they cannot supply
the mixed inertia in \eqref{u-mixed_component_rational_tag_classification-eq-2}.
\end{proof}

\paragraph{The cyclic field cases.}
In split odd rank with $q\equiv1\pmod4$, either $p\equiv1\pmod4$
and every field acts trivially on $D$, or $p\equiv3\pmod4$ and
the defining exponent is even.  In the latter case an odd field
power inverts $D$, as does the graph; their product acts trivially.
In twisted odd rank with $q\equiv3\pmod4$, one necessarily has
$p\equiv3\pmod4$ and odd defining exponent.  The graph-field
group can be cyclic with $F_p^f=\gamma$ on the finite group.
Its odd powers invert $D$ and are subject to the same exclusion.
Thus no field-inversion-only branch is lost from \eqref{u-mixed_component_rational_tag_classification-eq-1}--\eqref{u-mixed_component_rational_tag_classification-eq-2}.
For split $D_4$ an order-three triality action fixes no order-two
line; an individual order-two block stabilizer admits only its
graph transposition among nontrivial graph actions.

\begin{lemma}[Raw graph stability of every surviving free orbit]\label{result-mixed_component_rational_tag_classification-3c1d5f8dee}
Let $n\geq4$, $|D|=4$, and let $\chi\in\Irr(G^F)$ satisfy
\[
 D_\chi=1,\qquad z_v\in\ker\chi.
\]
Then the $\widetilde G^F$-orbit of $\chi$ is stable under the
raw graph $\gamma$.  This assertion holds even if its initially
specified outer inertia contains an inverting field but does
not yet contain the raw graph.
\end{lemma}
\begin{proof}
We repeat the portion of the proof of Cabanes--Sp\"ath,
Theorem~3.11 which uses only the two displayed hypotheses, rather
than applying its stated $\mathbb D/\mathbb E$ classification to
an arbitrary character.

Choose $s\in(G^*)^F$ and its simply connected lift $s_0$ in
the rational series of $\chi$.  Lemma~3.13 and $z_v\in\ker\chi$
give $F(s_0)\in s_0\langle z_v\rangle$.
The Clifford orthogonality formula used in that proof says that
the stabilizer of a regular-cover character under the component
linear characters is the annihilator of $D_\chi$.
Because $D_\chi=1$, this annihilator is the full order-four center.
Thus the component image itself is the full center and contains
$z_v$.  Consequently $s_0$ is conjugate to $s_0z_v$, and its
connected unipotent Jordan label $\phi$ is fixed by a rational
component $a$ realizing this commutator.

Proposition~3.8 supplies $F$-stable connected factors $C_1,C_2$
of the connected centralizer, a rational $a$ as above, and
$\gamma'\in(G^*)^F\gamma$ such that
\[
 [a\gamma',C_1]=1,\qquad [\gamma',C_2]=1,
 \qquad\gamma'(s)=s.
\]
Unipotent restrictions give the canonical product bijection on
the two factors, exactly as in the proof of Theorem~3.11.
Invariance $\phi^a=\phi$ makes the first factor label
$a$-invariant; the two displayed centralizing actions consequently
imply $\phi^{\gamma'}=\phi$.
The equivariant regular-cover Jordan parametrization and its
compatibility with restriction orbits (Sp\"ath II,
Propositions~3.16--3.17 in the published numbering, corresponding
to Propositions~2.15--2.16 cited in that proof) now
show that the orbit containing $\chi$ is $\gamma$-stable.
No tensor representation of the original source or global spin
character is used in this argument.
\end{proof}

\begin{lemma}[Canonical residual labels do not replace the pure graph by a mixed word]\label{result-mixed_component_rational_tag_classification-471c0ea534}
In the surviving $H_\chi=1$, $|J_B|=2$ row, let the actual
canonical source have unfolded orthogonal packets and a quarter
factor with residual partition of size $k_0$. Then its coarse
diagonal source orbit is stable under a supported \emph{pure}
graph, independently of any returning $\gamma F_p^j$.
This remains true when $k_0$ is odd and when either residual
orthogonal packet has rank one.
\end{lemma}
\begin{proof}
The preceding raw-graph lemma is a global character argument:
$H_\chi=1$ supplies the full component annihilator and
$z_v\in\ker\chi$ supplies the rational vector tag. These two
facts are exactly the hypotheses needed in the proof of CS
Theorem 3.11 up to its graph-stability conclusion. No assumption
that the initially specified orbit stabilizer contains $\gamma$
is used. Strict regular-map covariance transports the resulting
raw graph stability to the matched local diagonal orbit.

At the \emph{source}, the order-two retained component is
$a=\delta_1\delta_2$. Membership in the pointwise source
centralizer forces a zero weight in each orthogonal packet,
by Section~\ref{construction-mixed_component_residual_core}. Unfolded
rationality makes the two zero spaces separately rational.
Thus a rational reflection may be supported in the first
space, centralizing $Q$ and acting trivially on the entire
quarter factor. Write the connected source label, through
the actual central two-isogeny, as
$\alpha_1\otimes\alpha_A\otimes\alpha_2$.
The canonical source-inertia condition $\alpha^a=\alpha$
implies $\alpha_i^{\delta_i}=\alpha_i$ separately.
The supported first-packet graph therefore fixes this
connected label. It fixes $\alpha_A$ because it is the
identity on that factor, \emph{not} because a field power
returns its partition. Hence there is no restriction on the
parity of $k_0$. The regular Jordan restriction-orbit
correspondence gives the pure graph stability of the coarse
source orbit, with any regular lift changed only by a
quotient-linear twist.

The rank-one orthogonal packet is $D_1^\eta$, a torus.
Its connected unipotent source label is the literal character
$1$. Its original canonical semisimple coordinate is $+1$
or $-1$, so its canonical torus character has order dividing
two and is fixed by inversion. The pointwise source reflection
therefore has the same permutation conclusion at this edge.
There are two such orthogonal zero planes, so the original
primal residual rank is at least two; a lone residual
$\operatorname{Spin}_2$ cannot be this double-graph row.
Any $\operatorname{Spin}_2$ occurring in another branch is
kept as its actual torus and is handled by its cyclic inertia.

Finally, a folded or genuinely faithful quarter central
character in odd rank has value $i$ or $-i$ on the spin
generator. Invariance under $\gamma^gF_p^j$ requires
$(-1)^gp^j\equiv1\pmod4$. This is precisely the exponent
by which that companion acts on the effective diagonal
$C_4$. Its diagonal action is therefore the identity and
it is not the inversion boundary. This alternative does
not call DadeCompute on the mixed graph--field word.
\end{proof}

\paragraph{Consequence for good origins and exact scope.}
For an $A(\infty)$ origin, the stabilizer factorization implies that
every raw graph stabilizing its diagonal orbit fixes the origin
itself.  Thus surviving free-diagonal good origins are graph-fixed,
including those for which the initial obstruction was described as
field inversion.  The supported pointwise-$Q$ graph representative
differs from this raw graph by an actual inner automorphism once
its norm square class is matched, as in
Section~\ref{construction-source_graph_kummer_correction}.

The retained line $A_{L,\alpha}=\langle a\rangle$ forces a residual
orthogonal core by Section~\ref{construction-mixed_component_residual_core};
the canonical source character kills the same global $z_v$, since
Lusztig induction preserves its central character.  Apply the actual
special-orthogonal quotient duality of Sp\"ath II, Proposition~7.4,
to the source torus: its torus character, trivial on $z_v$, extends
to the rational quotient torus, giving a Frobenius-fixed
special-orthogonal lift of the source parameter.  The core projection
of this lift is rational as well.  This does not require Frobenius
to fix every element of the \emph{residual} spin center.
The graph permutation certificate
of Section~\ref{construction-source_graph_kummer_correction} consequently applies
precisely to these surviving branches.
This does not, on its own, supply a normalizer extension map or
the source-retention and block-induction premises of the proposed
Dade argument.  It resolves the rational-form and raw-graph
orbit-stability prerequisites without assuming the missing
component operator bridge.

\endgroup

\subsection{The weaker diagonal-source orbit certificate}\label{construction-source_graph_kummer_correction}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi

This construction concerns character permutations under actual finite
automorphisms.  It does not assert an equivariant crossed-product
enhancement of categorical endoscopy.

\begin{lemma}[The weaker diagonal-source orbit certificate]\label{result-source_graph_kummer_correction-3e8ca11aac}
In the unfolded scope of the preceding proposition let
$L\hookrightarrow\widetilde L$ be the actual regular embedding
and let $\sigma\in\Irr(\widetilde L^F)$ lie over a canonical
source character.  For the supported pointwise-$Q$ graph $g$,
\begin{equation}
 \sigma^g=\sigma\rho
 \quad\text{for some }\rho\in\operatorname{Lin}(\widetilde L^F/L^F).
                                                               \label{u-source_graph_kummer_correction-eq-6}
\end{equation}
Equivalently the canonical diagonal orbit of source characters
is $g$-stable.  The assertion remains valid without evaluating
the correction local system on an individual component label.
\end{lemma}
\begin{proof}
The supported graph preserves the actual rational
special-orthogonal semisimple lift, the source torus, and all
moving parameters.  Its action on the connected unipotent
source label is first-packet graph; the retained double-graph
invariance fixes this label, as in the preceding proof.
The regular-embedding Jordan parametrization identifies
diagonal source orbits by the projected rational semisimple
parameter together with this connected unipotent label.
This is the restriction-orbit compatibility in Sp\"ath II,
Propositions~3.16--3.17 (published numbering), applied factorwise to the actual
residual orthogonal core and the general-linear/torus factors.
These data are preserved, so the orbit is $g$-stable.

One can instead use Eteve's per-isogeny character permutation:
its correction is quotient-linear on the endoscopic component
group.  Such a twist preserves the connected unipotent label
and therefore preserves the entire diagonal source orbit,
irrespective of its action on an individual extension label.

Characters of $\widetilde L^F$ above one $L^F$ diagonal orbit
are transitive under quotient-linear twists, by Clifford theory
for the abelian quotient.  This gives \eqref{u-source_graph_kummer_correction-eq-6}.
\end{proof}

\begin{lemma}[Source extraction needs only the chosen origin]\label{result-source_graph_kummer_correction-5c4cb43d57}
Let $L\lhd N\leq\widehat N$ and assume $g\in\widehat N$ normalizes
the canonical diagonal source orbit above.  Suppose
$\psi\in\Irr(N)$ is $g$-fixed, extends to $N\langle g\rangle$,
and its restriction to $L$ is multiplicity-free within that orbit.
Assume the no-fusion equality of Enguehard~2.4.2(a):
\[
 N_{N}(\operatorname{Res}_{L}^{\widetilde L}\sigma)=N_{N}(\lambda)
 \quad\text{for every constituent }\lambda\text{ of the restriction}.
\]
Assume also the actual regular-normalizer condition
$[N,\widetilde L]\subseteq L$, so that $N$ sends diagonal
constituent orbits to diagonal constituent orbits.
Then the constituent $\lambda$ below this chosen $\psi$ is $g$-fixed
and extends to $N_\lambda\langle g\rangle$.
No such extension is inferred for a constituent below another
diagonal conjugate of $\psi$.
\end{lemma}
\begin{proof}
Clifford theory makes the restriction of $\psi$ one $N$-orbit.
Thus $\lambda^g$ is $N$-conjugate to $\lambda$.
By \eqref{u-source_graph_kummer_correction-eq-6}, it is also a constituent of the same regular-source
restriction.  If $n\in N$ sends $\lambda$ to $\lambda^g$,
the regular-normalizer condition implies that $n$ sends the full
$\widetilde L$-orbit of $\lambda$ to the full $\widetilde L$-orbit
of $\lambda^g$, which is the same orbit.  Hence $n$ fixes
$\operatorname{Res}_{L}^{\widetilde L}\sigma$.
The no-fusion equality forbids $N$ from moving one
constituent of that restriction to another; hence
$\lambda^g=\lambda$.
The $\lambda$-isotypic space in an actual representation extending
$\psi$ to $N\langle g\rangle$ is invariant under
$N_\lambda\langle g\rangle$.  Multiplicity one makes its dimension
exactly $\lambda(1)$ and its restriction precisely $\lambda$.
It is therefore the required genuine extension, including the
actual word relations for $g$.
\end{proof}

\paragraph{Global graph coset.}
The supported reflection can be chosen in the same ambient graph
coset, rather than graph times a diagonal coset.  Every nonzero
norm class is represented in a nondegenerate even-dimensional
orthogonal packet of dimension at least two: for a hyperbolic plane
this is explicit, and for an anisotropic plane it is the surjective
finite-field norm map.  Choose its norm square class equal to that
of the ambient pinned graph reflection.  The product of the two
reflections has determinant $+1$ and spinor norm one.  It is in
$\Omega$ and hence lifts to the rational spin group, making their
automorphisms differ by an actual inner automorphism.

\paragraph{Rational scope and remaining requirements.}
The zero coordinate spaces are forced in the graph-stable retained
order-two line by Section~\ref{construction-mixed_component_residual_core}.
The proposition requires the unfolded rational parameter: the two
orthogonal packets and the actual source rational component must
be preserved by the first-packet graph.  If Frobenius exchanges
the packets, a first-packet graph can send the rational endoscopic
component $F_\beta$ to $F_{\beta a}$; it must not be silently treated
as a fixed source character.  Field-restoring or packet-restoring
operators need their actual rational component action checked
separately.  A monomial Spin/Pin transport tag is likewise only
$z_v$, so the same pairing computation controls its $a$-sign once
that actual component preservation is established.

This construction proves the source-character permutation in the stated
scope.  It does not construct a coherent full normalizer extension
map, prove the discrepancy $\delta_{\lambda,g}$ vanishes on every
relative Weyl character, or prove complete iAM.

\endgroup

\subsection{The quotient-action version of the cyclic branch}\label{construction-good_origin_block_fibre_second_independent_audit}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi
\ifcsname Ind\endcsname
\renewcommand{\Ind}{\operatorname{Ind}}
\else
\newcommand{\Ind}{\operatorname{Ind}}
\fi
\ifcsname Res\endcsname
\renewcommand{\Res}{\operatorname{Res}}
\else
\newcommand{\Res}{\operatorname{Res}}
\fi
\ifcsname Ann\endcsname
\renewcommand{\Ann}{\operatorname{Ann}}
\else
\newcommand{\Ann}{\operatorname{Ann}}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi

\paragraph{Hypotheses.}
The argument in
Section~\ref{construction-global_good_origins_semiratios_adversarial_audit}
passes on its retained odd-characteristic ordinary-$D$ families,
with the explicit repairs proved below. Its $H=1,J=2$ raw-graph
argument is not used to justify the new noncyclic $H=J<\Delta$
case. That case has an independent pointwise-component proof,
including $H=J=1$. The cyclic $H=J=2$ case needs trivial action
on $\Delta/H$, rather than on $\Delta$ itself. The canonical
source block is selected only after an actual good local
trivial-label character is available. A full source extension,
not just its graph restriction, is used for the field step.
The statements here are conditional on the separately proved
physical factor maps, intrinsic $Q$, canonical retention and
local regular multiplicity-one inputs specified below. They
do not assert the whole original iAM condition.

Write
\begin{equation}
 G\lhd\widetilde G,\qquad
 \Delta=\widetilde G/(GZ_0),\qquad
 Z_0=\Z(\widetilde{\mathbf G})^F,
 \quad L=\C_G(Q),\quad N=\N_G(Q).
                                                        \label{u-good_origin_block_fibre_second_independent_audit-eq-1}
\end{equation}
The actual source cover satisfies
$\widetilde N=N\widetilde L$,
$N\cap\widetilde L=L$ and
$\widetilde G=G\widetilde L$.
Let $H$ be constituent inertia and $J$ ordinary block
inertia in $\Delta$. A constituent orbit is $\Delta/H$;
its block orbit is $\Delta/J$, with $H\leq J$.
All companion groups are the actual transported finite
normalizers, including their Lang and field-period words.

\paragraph{Primary hypotheses, with the two different component groups.}
Enguehard, \emph{Towards a Jordan decomposition of blocks},
1.3.5 supplies the injective pairing $\sigma_s$ and its
annihilator map $\tau_s$. Its 1.3.6.2 concerns character
inertia, whereas 2.4.4(b) concerns ordinary block inertia.
For a retained canonical source $({\mathbf L},\lambda)$
with connected dual label $\alpha$, the latter formula is
\begin{equation}
 K_s=A_{{\mathbf L}^*}(s)^F_\alpha,\qquad
 J=\tau_s(K_s)/(GZ_0),\qquad
 \sigma_s(K_s)=\Ann_{\widehat\Delta}(J).
                                                        \label{u-good_origin_block_fibre_second_independent_audit-eq-2}
\end{equation}
Characters in the image of $\sigma_s$ are trivial on $Z_0$:
they arise from the finite kernel in the derived group of
the regular dual cover. Formula \eqref{u-good_origin_block_fibre_second_independent_audit-eq-2} is therefore a pairing
on $\Delta$, not on the whole central torus quotient.
The source group $K_s$ is the component group represented
\emph{inside} $\C_{{\mathbf L}^*}(s)$, fixing the dual
source torus pointwise. It is not
$A_{{\mathbf G}^*}(s,{\mathbf L}^*)^F_\alpha$, which only
normalizes the source datum. Enguehard 2.4.2(a) is the
separate finite no-fusion equality used below.
His hypotheses 2.2.3 are imposed in their actual classical,
odd nondefining-prime scope. These identifications cannot
be replaced by a source selftwist calculation.

\begin{lemma}[The quotient-action version of the cyclic branch]\label{result-good_origin_block_fibre_second_independent_audit-0eaa370e6b}
Let $E_X$ act on a constituent orbit $\Delta/H$ and suppose
it has an actual good fixed origin. If the linear action
on $\Delta/H$ is trivial, every point of that orbit is
$E_X$-fixed. If its actual companion quotient is cyclic,
every point extends to its actual companion inertia.
In particular this applies to $H=J$ of order two when
$\Delta=V_4$ and the companion transvection fixes $J$,
or when $\Delta=C_4$ and the companion acts by inversion.
\end{lemma}
\begin{proof}
Write the affine action relative to the existing fixed
origin. Its translation is zero and its linear action
is the induced action on $\Delta/H$. If this is trivial,
every point is fixed. In $V_4$, a nonidentity transvection
has one invariant order-two line, its fixed line; it acts
trivially modulo that line. In $C_4$, inversion acts
trivially modulo its order-two subgroup. Since an
orbit-stabilizing companion preserves block inertia,
these are exactly the possible proper order-two $J$.
For a cyclic inertia quotient choose its actual generator
$u$ and a genuine base representation $\rho$. If the
period is $r$, an intertwiner $U$ has
$U^r\rho(u^r)^{-1}$ scalar. Rescale $U$ to impose
$U^r=\rho(u^r)$. This constructs the required extension
without discarding $u^r$.
\end{proof}

\begin{lemma}[The small effective diagonal cases have cyclic companions]\label{result-good_origin_block_fibre_second_independent_audit-19be700bcc}
In odd characteristic, an ordinary type-$D$ group with
$|\Delta|\leq2$ has cyclic ordinary graph--field quotient,
apart from the separate full-diagram rank-four inputs.
Thus the preceding cyclic argument has no unhandled
noncyclic trivial-action branch at those ranks and forms.
\end{lemma}
\begin{proof}
For twisted ordinary type the actual field generator has
the defining graph as a period power, so its graph--field
group is cyclic. In split odd rank the order-two diagonal
case has $q\equiv3\pmod4$. Writing $q=p^f$ forces
$p\equiv3\pmod4$ and $f$ odd, so $C_f\times C_2$ is
cyclic. Split even rank in odd characteristic has
$\Delta=V_4$, not an additional order-two case. For the
native rank-four families considered below a proper
nontrivial block-inertia line restricts the diagram
projection to its actual order-two stabilizer; the
entire-torus and $A_1T_3$ families have $J=\Delta$ and
use their independent full-diagram good-origin inputs.
\end{proof}

\begin{lemma}[The native $D_2T_2$ source component is exactly $C_2$]\label{result-good_origin_block_fibre_second_independent_audit-e1d4bffa03}
For each residual $D_2T_2$ row of
Section~\ref{construction-native_rank_four_D2_toral_regular_extendibility_audit},
and for each of its actual disjoint-$A_1^2T_2$ triality
transports, one has
\begin{equation}
 K_s=\langle a\rangle\cong C_2,\qquad
                J=\Ann_{\Delta}(\sigma_s(a)),\quad |J|=2.
                                                        \label{u-good_origin_block_fibre_second_independent_audit-eq-2a}
\end{equation}
Every diagram projection stabilizing a constituent orbit
therefore belongs to the order-two triality stabilizer
of this line. After the specified transport it is the
ordinary supported graph, not an additional $S_3$ inertia.
\end{lemma}
\begin{proof}
On the two zero coordinates the exact dual Levi isogeny
has derived group $SO_4$: projection of the adjoint
$D_4$ character lattice to those coordinates is
$\mathbb Z^2$. On the other two coordinates the dual
source torus has nonzero independent weights. Lift the
Levi to the natural orthogonal group, where it is
$SO_4\times(\mathbf G_m)^2$ modulo its indicated
central isogeny. Its pointwise source-centralizing
elements preserve each moving weight space. If such
an element centralizes the adjoint parameter, it can
send its natural lift only to $s_{SO}$ or $-s_{SO}$.
The moving entries are fixed individually and are
nonzero, so the second possibility is impossible in
odd characteristic.

Consequently its centralizer is the image of
$S(O_2\times O_2)\times(\mathbf G_m)^2$, because the
two zero-plane labels are opposite $1,-1$. Its
connected component is
$SO_2\times SO_2\times(\mathbf G_m)^2$ and its only
other component is the simultaneous zero-plane
reflection. The global central minus identity lies
in that connected component, so quotienting by it
does not add or identify a component. Thus the
geometric pointwise source component has order
exactly two. The connected label is the trivial
unipotent character of this torus. Frobenius fixes
the unique nonidentity component, whose rational
representative follows by Lang in the connected
centralizer. It fixes the label. This proves the
first equality of \eqref{u-good_origin_block_fibre_second_independent_audit-eq-2a}, including rational and label
stabilizer qualifications. Its dual commutator is
the actual vector involution, by the explicit
$(i,-i)\mapsto(-i,i)$ Spin$_4$ calculation in the
cited native note. Formula \eqref{u-good_origin_block_fibre_second_independent_audit-eq-2} now proves the exact
order of $J$.

The diagram group $S_3$ permutes the three nonzero
lines of $\Delta=V_4$. An orbit-stabilizing projection
preserves $J$, since diagonal conjugation does not
change block inertia. Its diagram part therefore
belongs to the transposition stabilizer of $J$.
The actual $\tau,\tau^2$ source transports in
Section~\ref{construction-folded_positive_two_cycle_coverage_audit},
and the signed unfolded $A_3$ transport, carry the
torus, the pointwise centralizer, the common vector
and the full field words. Hence the same argument
applies to both disjoint paired classes. An abstract
bound $J\leq2$ alone would not prove this restriction,
because $J=1$ would permit the full diagram group.
\end{proof}

\begin{proposition}[The noncyclic proper $H=J$ source graph]\label{result-good_origin_block_fibre_second_independent_audit-1af0cee784}
Suppose $H=J<\Delta$, $|\Delta|=4$, and the ordinary
orbit-stabilizing graph--field projection $E_X$ is noncyclic.
Assume the canonical source belongs to the unfolded
orthogonal/quarter source domains of
Lemma~\ref{lem:ordinary-source-decision}, after the pinned
native triality transport of
Lemma~\ref{lem:d4-independent-triality-transport} when needed.
Then a supported pure graph $g$ belongs to the actual source
upper, centralizes $Q$ pointwise, and stabilizes the coarse
canonical source orbit. This holds for both $|J|=2$ and $J=1$.
\end{proposition}
\begin{proof}
The twisted ordinary companion group is cyclic. In the
split case a subgroup of $C_f\times C_2$ not containing
the pure graph has injective projection to $C_f$ and is
cyclic. Hence $E_X$ contains the raw pure graph. The
global good-origin theorem supplies a graph-fixed point
of the orbit. In split even rank its spin central values
must agree on the two graph-exchanged spin involutions;
their product is $h_0$, so its value on $h_0$ is one.
In odd rank graph inversion fixes a spin central character
only when its value on the square $h_0$ is one.

The equivariant central Frobenius-tag duality gives
$F(s_0)s_0^{-1}\in\langle h_0\rangle$ for an actual
simply connected dual lift $s_0$. Its image in the natural
special orthogonal group is therefore rational. This is
the intrinsic tag calculation of
Section~\ref{construction-mixed_component_rational_tag_classification};
the primary duality is Cabanes--Sp\"ath Lemma 3.13,
\url{https://arxiv.org/html/2410.20392v2}.
It is not a projectively rational representative with
an unspecified affine Frobenius correction.

Use the actual dual component presentation
\begin{equation}
 a=\delta_1\delta_2,\qquad
 A=\langle a,b\rangle,
 \quad
 A=V_4\ (n\text{ even}),\quad
 A=C_4,\ b^2=a\ (n\text{ odd}).                       \label{u-good_origin_block_fibre_second_independent_audit-eq-3}
\end{equation}
The $V_4$ graph fixes $a$ and interchanges $b,ab$;
on $C_4$ it induces inversion. These are the natural
orthogonal components of Enguehard 3.2.4(a). The
unequal involution row has just the component
$a=\delta_1\delta_2$ (3.2.4(b)). The source pairing \eqref{u-good_origin_block_fibre_second_independent_audit-eq-2}
is equivariant. Since $J$ is graph-stable, its order-two
annihilator, when $|J|=2$, is the fixed vector dual line
$\langle a\rangle$; the other two lines of $V_4$ are
exchanged. If $J=1$, \eqref{u-good_origin_block_fibre_second_independent_audit-eq-2} puts the full order-four
component group in $K_s$, in particular $a$. The latter
case is allowed only when this full component actually
exists; it is not manufactured in the unequal involution
row. Thus in both cases $a\in K_s$.

This is pointwise source membership. On each orthogonal
packet the representative of $a$ has odd orthogonal
determinant and centralizes the dual source torus.
To see its consequence directly, choose torus coordinates
with nonzero weights $\lambda_i$. A signed permutation
fixing the torus pointwise satisfies
$\lambda_{\pi(i)}=\epsilon_i\lambda_i$.
If all weights are nonzero, taking the product round
each finite permutation cycle gives
$\prod_i\epsilon_i=1$. Odd determinant is therefore
impossible unless that packet contains a zero-weight
hyperbolic pair. This proves a nondegenerate even
zero space $U_i$ in \emph{each} orthogonal packet.
Rationality above makes the packets and their $U_i$
separately rational. No pointwise conclusion is inferred
merely from setwise stability of a primitive lattice.

The retained connected source label pulls back through
the central two-isogeny as
$\alpha_1\otimes\alpha_A\otimes\alpha_2$.
The condition $\alpha^a=\alpha$ fixes each $\alpha_i$
under its separate graph: tensor equality cannot exchange
the two factors under $a$. On a rank-one orthogonal
packet $\alpha_i=1$ and the canonical semisimple
coordinate is $1$ or $-1$, so its source torus character
has order at most two and is inversion-fixed.

Here is the actual rational graph correction. Choose
the physical graph element $e$ of the two-scope model,
including its diagonal-corrected exceptional generator,
and multiply by the simultaneous odd block component if
necessary to give determinant parities $(-,+)$ on the
residual/moving decomposition. The rational even space
$U_1$ represents both nonzero norm square classes.
Choose $v\in U_1^F$ with norm class equal to the total
spinor-norm class of $e$. Then
\begin{equation}
 r_ve^{-1}\in SO(W)^F,\qquad
 \theta(r_ve^{-1})=1.                                 \label{u-good_origin_block_fibre_second_independent_audit-eq-4}
\end{equation}
It has a rational Spin lift preserving the same
decomposition. Multiplying $e$ by that inner lift
produces the actual supported graph $g$.
It centralizes the source torus and $Q$, fixes the moving
coordinates, and acts as the separate graph on the
first orthogonal label. It is the identity on the quarter
core for every $k_0$, including odd $k_0$.
This proves connected-source fixedity. The rank-one
checks above prove fixedity there as well.
All graph squares and central phases remain the physical
ones. The companion in \eqref{u-good_origin_block_fibre_second_independent_audit-eq-4} has the same actual graph
projection as $e$; Lemma 6.11 transports the complete
source upper to the original Frobenius. Thus it is not
an arbitrary representative in the outer graph coset.

Finally the regular Jordan-source correspondence and
Enguehard 1.3.5--1.3.6 transport the fixed connected
source orbit to its ordinary restriction orbit. Hence
for a regular canonical source $\sigma$ one has
$\sigma^g=\sigma\rho_g$ with
$\rho_g\in\Lin(\widetilde L/L)$. This is the needed
coarse source stability. No $H=1$ raw-graph lemma was
used at any step.
\end{proof}

\paragraph{The cyclic $H=J=1$ edge.}
If a cyclic returning projection has nontrivial action
on $\Delta$ and $H=J=1$, the preceding quotient-action
lemma alone is insufficient. Here the free-character
raw-graph argument has exactly the hypotheses $H=1$
and $h_0\in\ker\chi$; it never uses $|J|=2$.
The nontrivial central action and the global good point
give that vector kernel. The annihilator of $H=1$ is
the full component selftwist subgroup, so it contains
the vector commutator. Cabanes--Sp\"ath's rational
centralizer proposition and Jordan restriction-orbit
compatibility give pure graph stability. Separately,
\eqref{u-good_origin_block_fibre_second_independent_audit-eq-2} with $J=1$ gives $a\in K_s$ and the source proof
above applies. The field-stable graph-cover proof below
then supplies the selected seed fibre and its genuine
extension. Other fibres use the complete normalized-family
transport of Lemma~\ref{lem:seed-family-finite-transport}. Thus the $H=1,J=2$ title is not an essential
restriction of the raw-graph proof, but its separate
source conclusion still has to be proved using \eqref{u-good_origin_block_fibre_second_independent_audit-eq-2}.

\begin{lemma}[A good trivial-label seed from the same full-upper source map]\label{result-good_origin_block_fibre_second_independent_audit-5675cdbe0a}
Let $L\lhd N\lhd\widehat N$ and retain \eqref{u-good_origin_block_fibre_second_independent_audit-eq-1}. Assume:
\begin{enumerate}
\item a $\widehat N$-stable $\widetilde L$-transversal
      $\mathcal T_L$ on the retained source family, with
      $(\widetilde L\widehat N)_\lambda
       =\widetilde L_\lambda\widehat N_\lambda$;
\item genuine source extensions $\Lambda^+(\lambda)$
      to $\widehat N_\lambda$, inducing an equivariant
      map $\Lambda(\lambda)=\Lambda^+(\lambda)|_{N_\lambda}$;
\item a full quotient-linear regular map
      $\widetilde\Lambda$ chosen by the restricted-family
      \cite[Proposition~2.3]{CS26} construction from this very
      $\Lambda$;
\item source restriction is multiplicity-free and has
      Enguehard's no-fusion equality. For
      $\sigma\in\Irr(\widetilde L\mid\lambda)$,
      the same-map lift has $N_\sigma\leq N_\lambda$ and
      its $\lambda$-isotypic character is
      $\Lambda(\lambda)|_{N_\sigma}$.
\end{enumerate}
Then
\begin{equation}
 \psi_0=\Ind_{N_\lambda}^{N}\Lambda(\lambda)           \label{u-good_origin_block_fibre_second_independent_audit-eq-5}
\end{equation}
is an actual good local character, belongs to the
restriction of the regular trivial-label character
$\widetilde\psi_1=
 \Ind_{\widetilde N_\sigma}^{\widetilde N}
 \widetilde\Lambda(\sigma)$, and has source
$\lambda$ with multiplicity one. Its source block can
therefore be defined below this selected $\psi_0$.
\end{lemma}
\begin{proof}
Clifford induction makes \eqref{u-good_origin_block_fibre_second_independent_audit-eq-5} irreducible. The regular
Mackey restriction has one double coset because
$\widetilde L\leq\widetilde N_\sigma$ and
$\widetilde N=N\widetilde L$. The term belonging to
$\lambda$ is
\begin{equation}
 \Ind_{N_\sigma}^{N}
        \bigl(\Lambda(\lambda)|_{N_\sigma}\bigr).
                                                        \label{u-good_origin_block_fibre_second_independent_audit-eq-6}
\end{equation}
By Frobenius reciprocity \eqref{u-good_origin_block_fibre_second_independent_audit-eq-6} contains \eqref{u-good_origin_block_fibre_second_independent_audit-eq-5}. In the actual
order-two component rows the relative quotient is cyclic,
and \eqref{u-good_origin_block_fibre_second_independent_audit-eq-6} decomposes as
\begin{equation}
 \sum_{\eta\in\Lin(N_\lambda/N_\sigma)}
       \Ind_{N_\lambda}^{N}\bigl(\Lambda(\lambda)\eta\bigr).
                                                        \label{u-good_origin_block_fibre_second_independent_audit-eq-7}
\end{equation}
Each summand is irreducible and each source appears once;
the no-fusion equality separates distinct source points.
In the combined physical source the corresponding
calculation is the tensor of the two trivial-relative
Clifford characters followed by its free common-vector
Lang induction. The same single isotypic space has
dimension $\lambda(1)$. Cyclicity of an arbitrary relative
Weyl group is not asserted.

The genuine character
\begin{equation}
 \Ind_{\widehat N_\lambda}^{N\widehat N_\lambda}
                      \Lambda^+(\lambda)             \label{u-good_origin_block_fibre_second_independent_audit-eq-8}
\end{equation}
restricts to \eqref{u-good_origin_block_fibre_second_independent_audit-eq-5} by the one-coset Mackey formula. Its
degree is $\psi_0(1)$, so it is an irreducible genuine
extension. If $u\in\widehat N$ fixes $\psi_0$, Clifford
theory on $L\lhd N$ supplies $n\in N$ such that $nu$
fixes $\lambda$. Conversely a source-fixing element
fixes $\Lambda(\lambda)$ by the equivariance in hypothesis~2.
Consequently
\begin{equation}
 \widehat N_{\psi_0}=N\widehat N_\lambda.             \label{u-good_origin_block_fibre_second_independent_audit-eq-9}
\end{equation}
For an element of $\widetilde N\widehat N$ fixing
$\psi_0$, first remove its inner $N$-part to fix
$\lambda$. The source-transversal factorization splits
the result into $\widetilde L_\lambda$ and
$\widehat N_\lambda$. The latter already fixes
$\psi_0$, so the former fixes it also. Thus
\begin{equation}
 (\widetilde N\widehat N)_{\psi_0}
      =\widetilde N_{\psi_0}\widehat N_{\psi_0}.       \label{u-good_origin_block_fibre_second_independent_audit-eq-10}
\end{equation}
Equations \eqref{u-good_origin_block_fibre_second_independent_audit-eq-8}--\eqref{u-good_origin_block_fibre_second_independent_audit-eq-10} prove the actual good-origin clauses.
The finite powers and commutators are restrictions of
the genuine source module, not separately normalized
formal field and graph generators.

If the coarse source orbit is $g$-stable, the stable
source transversal makes its selected point $\lambda$
$g$-fixed. Then \eqref{u-good_origin_block_fibre_second_independent_audit-eq-5} is $g$-fixed as well. One may now
set $c=\bl_L(\lambda)$, $b=c^N$, and $B=c^G$.
Equivalently one can start with the actual good point
$\psi_0$ of \eqref{u-good_origin_block_fibre_second_independent_audit-eq-5} and recover its unique canonical source
by its isotypic restriction. This is the required seed
ordering. It never defines $c$ by an unrelated preferred
source and subsequently hopes that a good local point
lies in $c^N$.
\end{proof}

\paragraph{Why the full-upper input is literal in the actual source families.}
For the all-toral residual model, the proof of CS
Proposition 6.7 first extends each selected source to
$\widehat N_\lambda$ and only then restricts to
$N_\lambda$. Its proof uses Lemma 6.6's trivial moving
label and the same good residual source choice. This
supplies the precise inputs of \eqref{u-good_origin_block_fibre_second_independent_audit-eq-8}--\eqref{u-good_origin_block_fibre_second_independent_audit-eq-10}, including
the fields; the printed $C\lhd N$ extension-map statement
alone would not suffice. The decorated moving-rank-one
substitution has the literal torus identity; moving rank
three has its same-map inverse-good type-$A$ proof.
The exact finite verifications are
Section~\ref{construction-opposite_folded_small_moving_augmentation} and
Section~\ref{construction-opposite_folded_small_moving_augmentation};
the separate signed Spin$_6$ four-cycle uses the actual
source modules in
Section~\ref{construction-spin6_folded_four_cycle_cyclic_upgrade}.
The rank-four $(2,2)$ finite bridge reproduces that
source-induction argument with the actual split or
negative $D_2$ factors and their common Lang fibre.
It does not invoke the rank-five statement verbatim.
The rank-four bridge's final proposition uses the
literal rank-one maps and its finite analogues of
CS Lemma 6.6 and the full-source part of Proposition 6.7.
The separate native $A_1T_3$ source has its full-upper
module in the lemma ``The canonical central line and
its source extension'' of
Section~\ref{construction-rank_four_A1_local_assembly}, with its actual
twisted addendum; its block has $J=\Delta$ and does not
require the Dade seed construction here.

In the combined toral/paired family the paired orientation
is selected inside the actual CS good $M$ module.
Every allowed source companion preserves that orientation;
the orientation-isotypic module therefore retains the
genuine upper extension. The two factor normal-product
maps and the free common-vector Lang induction preserve
this same trivial-label source space. These are the
explicit hypotheses proved in Proposition 2 of
Section~\ref{construction-combined_d_ge_3_block_triple_assembly}.
The graph is supported on the residual first orthogonal
packet, and is the identity on the paired factor and
quarter core. The $\lambda$-isotypic extraction must be
made from the full upper module \eqref{u-good_origin_block_fibre_second_independent_audit-eq-8}, not merely from an
$N\langle g\rangle$ extension. This is the distinction
needed to make both source graph covers field-stable.

There is a precise convention for a source-orbit
correction. First select the representative in the
proved stable source transversal $\mathcal T_L$;
the full-upper extension $\Lambda^+(\lambda)$ is the
one supplied on that representative. Do not conjugate
an arbitrary old extension by a diagonal element and
claim it still extends to the old pure field upper.
The correction chooses a point of a transversal on
\emph{all} of whose points the full-upper extension
has already been proved. Subsequent inner-$N$ changes
conjugate $\widehat N$ to itself and transport the
genuine module. The restricted-family CS2.3 lift is
then built from this corrected ordinary map, retaining
all regular-linears. This explains why the source
correction preserves the required extension input,
without presuming a good point in the prescribed block.
Its block has not yet been defined.

\begin{lemma}[Only the zero-tag $N\widetilde L$ source orbit is needed]\label{result-good_origin_block_fibre_second_independent_audit-7bd91eb664}
For every retained tagged source character $\lambda_t$,
assume its source block has central defect $Q$ and a
unique canonical $Q$-killing character. Denote that
character by $\kappa(\lambda_t)$. The zero-tag sources
of the retained family form the $N\widetilde L$-orbit
of the chosen canonical source $\lambda_0$.
If an actual returning companion $u\in\widehat N$
stabilizes a retained local constituent diagonal orbit,
then it preserves this zero-tag $N\widetilde L$-orbit.
It need not preserve an individual $\widetilde L$-orbit.
The preferred seed \eqref{u-good_origin_block_fibre_second_independent_audit-eq-5} is nevertheless $u$-fixed and
its blocks $b,B$ are $u$-stable.
\end{lemma}
\begin{proof}
Clifford theory on $L\lhd N$ and
$\widetilde N=N\widetilde L$ gives actual
$n\in N$, $\widetilde l\in\widetilde L$ with
\begin{equation}
             \lambda_t^u=\lambda_t^{n\widetilde l}.
                                                        \label{u-good_origin_block_fibre_second_independent_audit-eq-10a}
\end{equation}
Indeed the $u$-image of a local character is a
$\widetilde N$-conjugate in its constituent orbit;
restrict to $L$, choose the matching $N$-conjugate
source, and decompose the actual conjugator as
$n\widetilde l$. This does not impose a primitive tag
or a particular relative label.

The canonical projection $\kappa$ is equivariant.
For an actual normalizing automorphism $a$, the block
of $\lambda_t^a$ is the $a$-image of its source block.
Its central defect is still $Q$ and
$\kappa(\lambda_t)^a$ kills $Q$, so canonical uniqueness
gives
\[
 \kappa(\lambda_t^a)=\kappa(\lambda_t)^a.
\]
Apply this to \eqref{u-good_origin_block_fibre_second_independent_audit-eq-10a}. It yields the zero-tag equation
\begin{equation}
       \kappa(\lambda_t)^u
          =\kappa(\lambda_t)^{n\widetilde l}           \label{u-good_origin_block_fibre_second_independent_audit-eq-10b}
\end{equation}
with the \emph{same actual} $n,\widetilde l$.
Since $u$ normalizes $N\widetilde L$, \eqref{u-good_origin_block_fibre_second_independent_audit-eq-10b} proves
preservation of its whole zero-tag source orbit.
Consequently for the chosen $\lambda_0\in\mathcal T_L$
there are $n_u\in N$, $\widetilde l_u\in\widetilde L$
with $\lambda_0^u=\lambda_0^{n_u\widetilde l_u}$.
Both $\lambda_0^u$ and $\lambda_0^{n_u}$ belong to the
upper-stable source transversal. They are in the same
$\widetilde L$-orbit, so they are equal. After the
appropriate inner-$N$ correction the resulting actual
companion $u_0$ fixes $\lambda_0$.

The genuine full source module supplies $u_0$ on
$\Lambda^+(\lambda_0)$, hence fixes \eqref{u-good_origin_block_fibre_second_independent_audit-eq-5} after induction.
The difference from $u$ is inner $N$, so $u$ itself
fixes $\psi_0$. Its block $b$ is therefore $u$-stable;
equivariance of $b^G=B$ makes $B$ stable too.
All products in $u_0^r$ are the actual products of
the normalizer corrections. No corrected field is
assigned a formal new period. In particular an odd
quarter core with $p\equiv3\pmod4$ may require this
$N$ correction; unchanged connected core partitions
alone would not prove \eqref{u-good_origin_block_fibre_second_independent_audit-eq-10b}.

Equivalently, in the retained dual labels one erases
the commuting semisimple odd $\ell$-part $t$ from
$st$. Canonical source retention keeps the same
connected label and the component pairing, since
the odd lift has no nontrivial commutator in the
central two-kernel. The finite canonical-character
argument above proves the ordinary orbit statement
without choosing a projectively rational dual lift.
The independent literal regular-source equation, with
this same normalizer correction, is proved in
Section~\ref{construction-good_origin_returning_tag_erasure}:
$\Sigma_t^u=\Sigma_t^n\rho$ yields
$\Sigma_0^u=\Sigma_0^n\rho_{\ell'}$ and the same-map
regular trivial-label equation. This supplies the
regular formulation as well as the finite ordinary
canonical projection \eqref{u-good_origin_block_fibre_second_independent_audit-eq-10b}, for every retained tag
and relative label.
\end{proof}

\begin{lemma}[All retained orbits meet the seed fibres]\label{result-good_origin_block_fibre_second_independent_audit-6bcb0e8b75}
Assume canonical retention puts every matched regular
character, with any allowed odd tag and relative label,
in the regular blocks $\widetilde B,\widetilde b$ defined
by the selected source. Assume these regular blocks cover
the ordinary diagonal block orbits of $B,b$. Then every
ordinary constituent orbit of each such regular character
meets $B$ or $b$, respectively. There is no primitive-tag
or trivial-relative-label restriction in this conclusion.
\end{lemma}
\begin{proof}
For a normal subgroup, the blocks covered by one block
form a conjugacy orbit. The constituents of a fixed
regular irreducible character form one diagonal orbit.
The map sending a constituent to its ordinary block is
equivariant, and its image is nonempty. Its image is
therefore the full block orbit covered by that regular
block. This proves incidence with each prescribed seed
block. In finite terms the map is
\begin{equation}
                     \Delta/H\longrightarrow\Delta/J.
                                                        \label{u-good_origin_block_fibre_second_independent_audit-eq-11}
\end{equation}
It is onto and its fibres have $|J:H|$ elements.
Nothing in this calculation depends on the order of
the odd tag or its rotation orbit length, or on the
relative character's degree. Canonical retention is a
separate block-membership premise: the argument cannot
put a character from another regular block into these
fibres.
\end{proof}

\begin{proposition}[The selected seed fibres for all labels]\label{result-good_origin_block_fibre_second_independent_audit-08b2515462}
Retain the canonical central-defect source $c$ chosen
below \eqref{u-good_origin_block_fibre_second_independent_audit-eq-5}, its common maximal pair, and intrinsic
$Q\mathrel{\rm char}D$. Suppose the supported graph
centralizes the actual chosen defect group
$D=Q\rtimes P_{\rm def}$ and the canonical source
extends to its full actual source inertia. Then the
pure-graph double-Dade and field-cover argument supplies
compatible good points in the selected seed blocks
$B_0=c^G$, $b_0=c^N$ in every retained matched orbit
of the free $H=1,J=2$ row and every proper $H=J$ row
requiring that argument. Write $B=B_0$, $b=b_0$ in
the proof. The conclusion concerns this selected pair;
after the independent source inputs are established,
Lemmas~\ref{lem:seed-fibre-affine-map} and
\ref{lem:seed-family-finite-transport} construct its
complete normalized correspondence and transport it
to the other block fibres with the actual companion.
\end{proposition}
\begin{proof}
The source has central defect $Q$ and a unique canonical
$Q$-killing character. In $L\langle g\rangle$ it has two
distinct canonical extensions. The unique-centralizer
covering theorem sends their blocks to two different
blocks over $b$ in $N\langle g\rangle$. They remain
different because the genuine full source extension
makes both canonical extension characters invariant
under the entire source inertia.

Apply Harris--Kn\"orr at the actual common defect
normalizer, twice:
\begin{equation}
 K=\N_G(D)=\N_N(D),\qquad
 \widehat K=\N_{G\langle g\rangle}(D)
                    =\N_{N\langle g\rangle}(D).       \label{u-good_origin_block_fibre_second_independent_audit-eq-12}
\end{equation}
The equalities follow from $Q\mathrel{\rm char}D$;
the common canonical pair and transitive induction give
the same Brauer correspondent in $K$. The supported
graph is away from every moving coordinate, hence from
its actual $\ell$-Sylow permutation/rotation subgroup
$P_{\rm def}$; residual cores have defect zero and the
remaining Lang quotient is a $2$-group. Thus $g$ really
centralizes $D$, not only $Q$. The two comparisons in
\eqref{u-good_origin_block_fibre_second_independent_audit-eq-12} transfer the two local graph-cover blocks to two
global graph-cover blocks. No defect-normalizer theorem
is applied directly to $N_G(Q)$.

The order-two quotient-linears act freely on these two
cover blocks. If an ordinary character were moved by
the graph or had nontrivial Clifford multiplicity, the
number of upper irreducibles over its orbit would be
smaller than two and one would have a nontrivial linear
selftwist fixing a cover block. Hence \emph{every}
character in $B$ and $b$ is graph-fixed and extends,
with exactly one extension in each graph-cover block.
This is the finite central-defect Dade argument; it
concerns all block characters, not a certificate chosen
with a primitive nonzero tag.

For $H=1,J=2$, the $g$-fixed points of the free orbit
form one coset of $\Delta^g=J$. By \eqref{u-good_origin_block_fibre_second_independent_audit-eq-11} and the all-character
graph fixedity, the selected $B$-fibre or $b$-fibre is
exactly this coset. Therefore the independent actual
good fixed origins in the two matched regular orbits
belong to the selected corresponding fibres. This is
an equality of the actual fixed-point coset with the
selected seed fibre. The other fibres are obtained by
whole-family transport with a conjugated companion;
the argument does not require good origins for the
old pinned companion in every fibre.

For $H=J$, \eqref{u-good_origin_block_fibre_second_independent_audit-eq-11} has one constituent per block. The
zero-tag seed \eqref{u-good_origin_block_fibre_second_independent_audit-eq-5} makes $b$ stable under its actual
orbit-restoring companion upper; canonical retention
and equivariant induction make $B$ stable as well.
The field returns for any retained tag or relative
label preserve the zero-tag $N\widetilde L$ source
orbit by \eqref{u-good_origin_block_fibre_second_independent_audit-eq-10a}--\eqref{u-good_origin_block_fibre_second_independent_audit-eq-10b}. The actual inner-$N$ correction
then fixes the preferred source, and its genuine
full-upper module makes the seed blocks stable. No
individual $\widetilde L$ source-orbit preservation is
claimed.
Thus the unique constituent in each selected fibre is
fixed by its actual orbit projection. This argument
also covers $J=1$; it does not assert that all four
points of a free orbit are graph-fixed.

There remains a genuine extension issue when the
projection contains a graph and a field. For a raw
field return $\sigma$ fixing $B$, choose the inner
Brauer-pair correction $f=x\sigma$ fixing the common
maximal pair. Characteristic $Q$ makes $f$ normalize
$Q$, and the canonical subpair at $Q$ makes it fix
$c$. Equivalently use the local maximal pair and an
inner $N$ correction when starting with $b$.
The canonical source character is unique, so $f$ fixes
$\lambda$. Since $g$ is pointwise on $Q$ and the
ordinary graph and field images commute,
\begin{equation}
 [f,g]\in L,\qquad
             (L\langle g\rangle)^f=L\langle g\rangle.
                                                        \label{u-good_origin_block_fibre_second_independent_audit-eq-13}
\end{equation}
The full source extension in \eqref{u-good_origin_block_fibre_second_independent_audit-eq-8} makes one graph-source
extension $f$-fixed. Its other extension differs by the
unique nontrivial character of $C_2$, which is fixed
by every automorphism, so it too is $f$-fixed.
Unique covering and the natural two comparisons \eqref{u-good_origin_block_fibre_second_independent_audit-eq-12}
make both local and global graph-cover blocks field-stable.
Inner $x\in G$ has no action on global blocks; locally
one retains this actual corrected normalizer companion.

A field-fixed ordinary character has exactly one graph
extension in a selected stable cover block. It is
therefore invariant under its remaining cyclic field
inertia, and the cyclic extension construction extends
it genuinely to that full inertia. This retains $g^2$,
the field-period word and the commutator \eqref{u-good_origin_block_fibre_second_independent_audit-eq-13}.
For $H=J$, the selected block fibres are singleton
and stable, so every returning projection fixes their
unique constituents. For the free $H=1,J=2$ row,
use the independently proved full-upper good origins:
their graph fixedity and the fixed-coset calculation
put them in the selected seed fibres, and their full
good-origin decompositions retain all returning fields.
In both rows, every additional diagonal/companion
stabilizer separates into the same diagonal inertia
and this full returning projection. The actual
source/Brauer-pair correction identifies its local
action with the global one before the ordinary map
is chosen. The source matrices and period words are
retained; an affine diagonal return is not declared
a pure field.
\end{proof}

\paragraph{All relative labels and the actual family boundaries.}
In a folded or paired source a zero-colour relative
group can be $G(2\delta,2,m_0)$ inside
$G(2\delta,1,m_0)$. A degenerate constituent is not
declared extendible; its actual induced larger-group
module is retained. Nonzero odd tags are grouped by
their genuine finite rotation orbits, including shorter
orbits for nonprimitive tags. Identical tensor factors
carry the actual place permutations and the source
words carry their actual field/rotation periods.
These are independent inputs to the full regular maps.
For the present fibre argument, canonical retention
and \eqref{u-good_origin_block_fibre_second_independent_audit-eq-11} suffice for every one of those modules, and
the all-character graph-cover conclusion supplies the
same field-stable cover choice whenever Dade is used.
Thus it cannot reduce the relative family to $\eta=1$.
Only the \emph{seed} uses the trivial label. The
field-stable cover choice concerns the selected seed
block pair. Its full source map $\Lambda$, all relative
modules, common inertia ratios and regular-linear
translates are normalized once on the seed family.
Lemma~\ref{lem:seed-family-finite-transport} carries
that entire normalization and its actual companion
words to the other blocks, rather than selecting
new ordinary origins separately for their characters.

The faithful-vector folded families, including both
two-colour congruences, do not require the graph-source
proposition. In even split rank their vector scalar
excludes every natural graph--field word; surviving
fields act trivially on $\Delta=V_4$. In odd rank the
faithful spin character imposes
$(-1)^g p^j\equiv1\pmod4$, so the surviving projection
is cyclic and acts trivially on $\Delta=C_4$.
The cyclic quotient-action lemma therefore aligns any
prescribed block fibres. The pure quarter-paired
component line is exchanged by the natural graph,
which likewise leaves only the field-only branch.
These are central or component computations, not
inferences from the nonzero covering-block certificate.

For native split $D_4$, the all-torus and $A_1T_3$
families have $J=\Delta$ and use the independently proved
full diagram good-origin input. The residual $D_2T_2$
component and paired $A_1^2T_2$ transports instead use
the physical two-scope graph after the actual
$\tau,\tau^2$ transport, with the common-vector scalar
and signed Frobenius word transported too. The exact
pointwise component bounds its proper block inertia
and gives all-label local regular extension as proved
in Section~\ref{construction-native_rank_four_D2_toral_regular_extendibility_audit}.
It does not by itself align global origins; that is
the supported-graph proof \eqref{u-good_origin_block_fibre_second_independent_audit-eq-12}--\eqref{u-good_origin_block_fibre_second_independent_audit-eq-13} above. No full
$S_3$ inertia is added to the two-scope model.
The small inherited rank-four $(3,1)$ lower factor has
only the natural-vector-preserving upper inherited
from ambient rank at least five, as already stated in
the opposite-congruence augmentation.

\begin{lemma}[The semiratio conclusion uses the same actual map]\label{result-good_origin_block_fibre_second_independent_audit-1b979aea74}
After the above fibre selection, suppose the regular
map is defined using the same genuine ordinary source
extension and its CS2.3 lift, with full regular-linears
and companion covariance. Suppose global and local
regular restrictions have been independently proved
multiplicity-free. Then their constituent inertias and
returning-companion semiratios agree on the entire
common inertia.
\end{lemma}
\begin{proof}
The full linear selftwist groups are the annihilators
of constituent inertia because both restrictions have
multiplicity one. Full-linear covariance of the
regular bijection identifies those annihilators and
hence $H$. Companion covariance identifies the orbit
projection $E_X$. The source modules are genuine on
the actual upper, so their stabilizing extension-ratio
character is one before lifting. The CS2.3 lift uses
the same ordinary map, and the Rossi relative-label
construction is restricted to its actual upper-and-linear
stable source family; no unrestricted version of the
published Lemma 3.14 is assumed.

If $m$ fixes the selected ordinary origins and
$\widetilde\chi^m=\widetilde\chi\xi$, then the matched
regular local character satisfies
$\widetilde\psi^m=\widetilde\psi\xi|_{\widetilde N}$.
The Clifford correspondent over a fixed ordinary
origin is unique. Restricting these equalities to
$\widetilde G_\chi$ and $\widetilde N_\psi$ therefore
gives the same ratio character on their common regular
quotient. It is the entire inertia, rather than only
a chosen field generator. In the efficient target
upper the centralizer of $G$ is $Z_0$; its values are
the matched regular central character, fixed by the
actual source construction. Any finite presentation
kernel has the same prescribed scalar because the
period and Pin words used for the two source maps are
the same. Centralizer equalities for the nonperfect
determinant factors remain a separate finite-criterion
premise; they are not inferred from this selftwist
calculation.
\end{proof}

\paragraph{Domain of the construction.}
The necessary additions are \eqref{u-good_origin_block_fibre_second_independent_audit-eq-2}'s pointwise source
annihilator in both noncyclic proper $H=J$ cases,
the quotient-action cyclic lemma, and the full-upper
same-map seed \eqref{u-good_origin_block_fibre_second_independent_audit-eq-5}--\eqref{u-good_origin_block_fibre_second_independent_audit-eq-10}. With the literal factor
inputs, they close the origin/block-fibre implication
in the main argument. A graph-only extension of a seed
would not justify field-stable graph covers; an
extension map chosen independently of the regular
trivial-label map would not justify \eqref{u-good_origin_block_fibre_second_independent_audit-eq-6}. Those weaker
claims are not used here. Uniformity of $N_G(Q_D)$,
the all-intermediate full block relation, arbitrary
proper-Levi factor instantiation, central quotient
descent and exceptional universal covers are separate
clauses and remain outside this scoped verdict.

\endgroup

\subsection{\texorpdfstring{Erasure retains the actual normalizer and the $\ell'$ twist}{Erasure retains the actual normalizer and the ell-prime twist}}\label{construction-good_origin_returning_tag_erasure}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi
\ifcsname Ind\endcsname
\renewcommand{\Ind}{\operatorname{Ind}}
\else
\newcommand{\Ind}{\operatorname{Ind}}
\fi

\paragraph{Exact scope.}
Let $G\lhd\widetilde G$ be an ordinary type-$D$ regular
embedding, let $Q$ be the intrinsic full abelian base of an
odd-prime block defect, and put
\[
 L=C_G(Q),\quad N=\N_G(Q),\quad
 \widetilde N=N\widetilde L,\quad
 N\cap\widetilde L=L.
\]
The actual source upper is $\widehat N$, with
$N\lhd\widehat N$ and
$\widehat N\cap\widetilde N=N$ in the efficient actual
automorphism realization. Any finite presentation kernel is
retained with its prescribed central scalar. Every element
below is an element of this finite source upper, including
its inner Lang correction and its defining field word.

The retained regular source family is the union of actual
normalizer conjugates and \emph{all} regular-linear translates
of central-defect sources
$\Sigma_t=\Sigma\xi_t$. Its Jordan label is $(s t,\alpha)$,
where $s$ is the canonical $\ell'$ label, $t$ has $\ell$-power
order and is central in the retained source dual, and
$\alpha$ is the unchanged connected canonical label.
Only the previously proved height-zero retention is used.
There is no assertion that a positive-height ambient
character retains this source.

\begin{lemma}[Erasure retains the actual normalizer and the $\ell'$ twist]\label{result-good_origin_returning_tag_erasure-68dfb0632c}
\label{u-good_origin_returning_tag_erasure-erase}
Suppose an actual returning companion $u\in\widehat N$
and a regular quotient-linear character
$\rho\in\Lin(\widetilde N/N)$ satisfy
\begin{equation}
 \widetilde\psi_{t,\eta}^{\,u}
       =\widetilde\psi_{t,\eta}\rho,\qquad
 \widetilde\psi_{t,\eta}
       =\Ind_{\widetilde N_{\Sigma_t}}^{\widetilde N}
                        (\widetilde\Lambda(\Sigma_t)\eta).
                                                               \label{u-good_origin_returning_tag_erasure-eq-1}
\end{equation}
Here $\eta$ is any retained relative label, and the same
ordinary source map and CS2.3 lift define
$\widetilde\Lambda$. Then there is an actual $n\in N$ such that
\begin{equation}
 \Sigma_t^{\,u}=\Sigma_t^{\,n}\rho|_{\widetilde L},
 \qquad
 \Sigma^{\,u}=\Sigma^{\,n}\rho_{\ell'}|_{\widetilde L}.
                                                               \label{u-good_origin_returning_tag_erasure-eq-2}
\end{equation}
In particular the canonical zero-tag
$N\widetilde L$-source orbit is preserved. The conclusion
does not assert that a raw field fixes a source point
or its individual $\widetilde L$-orbit.
\end{lemma}
\begin{proof}
Restriction of an irreducible character of $\widetilde N$
to its normal subgroup $\widetilde L$ is homogeneous on one
$\widetilde N$-orbit of irreducible characters. The inducing
source in \eqref{u-good_origin_returning_tag_erasure-eq-1} is one such constituent. Restrict \eqref{u-good_origin_returning_tag_erasure-eq-1} and
compare these source orbits. Since
$\widetilde N=N\widetilde L$ and inner conjugation by
$\widetilde L$ fixes its own characters, a conjugator can
be chosen in the \emph{actual} $N$. This proves the first
equation of \eqref{u-good_origin_returning_tag_erasure-eq-2}, independently of the degree, primitivity
or orbit length of the odd tag and independently of $\eta$.

Decompose $\rho=\rho_\ell\rho_{\ell'}$ in the finite
abelian regular quotient. Dual centrality represents these
two factors by commuting central semisimple labels
$z_\ell,z_{\ell'}$ in the regular source dual. The Jordan
label of the first equation of \eqref{u-good_origin_returning_tag_erasure-eq-2} has equality, up to the
same $n$, of
\[
 ((s t)^u,\alpha^u)
   =((s t)^n z_\ell z_{\ell'},\alpha^n).
\]
Taking the $\ell'$ part of the semisimple element gives
\begin{equation}
                 s^u=s^n z_{\ell'},\qquad
                 \alpha^u=\alpha^n.                   \label{u-good_origin_returning_tag_erasure-eq-3}
\end{equation}
Automorphisms and the actual normalizer transport commute
with the $\ell/\ell'$ decomposition. Central dual twisting
does not change $\alpha$. Thus \eqref{u-good_origin_returning_tag_erasure-eq-3} gives the second equation
of \eqref{u-good_origin_returning_tag_erasure-eq-2}, with the same $n$ and with $\rho_{\ell'}$, rather
than with the entire $\rho$.

Equivalently each central-defect regular source block has
its unique canonical character killing its central
$\ell$-defect. Erasure takes this canonical character.
An odd central twist stays in that block, an actual
automorphism transports its canonical character, and a
regular $\ell'$-linear twist transports the whole block
and its canonical character. This is the canonical
central-defect uniqueness used in Enguehard's source
pair and normalizer-cover constructions. It proves \eqref{u-good_origin_returning_tag_erasure-eq-3}
without assuming a newly chosen equivariant Jordan
module. The retained canonical label is unchanged.
\end{proof}

\begin{lemma}[The same-map lift sends erasure to the trivial relative label]\label{result-good_origin_returning_tag_erasure-34815a3fcc}
\label{u-good_origin_returning_tag_erasure-trivial}
With the source extension map in Lemma~\ref{u-good_origin_returning_tag_erasure-erase}, put
\[
 \widetilde\psi_1=
   \Ind_{\widetilde N_\Sigma}^{\widetilde N}
                                   \widetilde\Lambda(\Sigma).
\]
For every return \eqref{u-good_origin_returning_tag_erasure-eq-1},
\begin{equation}
             \widetilde\psi_1^{\,u}
                      =\widetilde\psi_1\rho_{\ell'}.    \label{u-good_origin_returning_tag_erasure-eq-4}
\end{equation}
No additional relative character is inserted in \eqref{u-good_origin_returning_tag_erasure-eq-4}.
\end{lemma}
\begin{proof}
The map is equivariant for the actual source upper and
strictly equivariant for \emph{all} characters of
$\widetilde N/N$. Apply those two identities to the
second equation of \eqref{u-good_origin_returning_tag_erasure-eq-2}, retain the actual $n$, and induce.
Induction removes its inner $N$ conjugation. The relative
character is $1$, which stays $1$ under conjugation.
Consequently the resulting twist is exactly
$\rho_{\ell'}$ as a character of $\widetilde N$.
An independently normalized extension map could insert
a relative linear discrepancy; that is why the same
$\Lambda$ and its same CS2.3 lift are hypotheses.
\end{proof}

\begin{proposition}[Every returning tag projection fixes the selected seed block]\label{result-good_origin_returning_tag_erasure-27eabc1fcd}
\label{u-good_origin_returning_tag_erasure-seed}
Suppose the full-upper preferred-source construction gives
the trivial-label ordinary constituent
\[
 \psi_0=\Ind_{N_\lambda}^{N}\Lambda(\lambda)
       \quad\hbox{below }\widetilde\psi_1,
\]
and gives the actual factorization
\begin{equation}
 (\widetilde N\widehat N)_{\psi_0}
       =\widetilde N_{\psi_0}\widehat N_{\psi_0}.        \label{u-good_origin_returning_tag_erasure-eq-5}
\end{equation}
Define $c=\bl_L(\lambda)$, $b=c^N$ and $B=c^G$
\emph{after} selecting this full-upper source seed.
Then every returning pure projection $u$ in \eqref{u-good_origin_returning_tag_erasure-eq-1}
fixes $\psi_0$ and $b$, and fixes $B$ by equivariant
canonical block induction.
\end{proposition}
\begin{proof}
The regular quotient-linear twist in \eqref{u-good_origin_returning_tag_erasure-eq-4} kills $N$.
Thus \eqref{u-good_origin_returning_tag_erasure-eq-4} says that the constituent diagonal orbit
of $\widetilde\psi_1|_N$ is $u$-stable. Choose an actual
$d\in\widetilde N$ such that $\psi_0^u=\psi_0^d$.
Then $u d^{-1}$ fixes $\psi_0$. By \eqref{u-good_origin_returning_tag_erasure-eq-5}, it is a product
of a member of $\widetilde N_{\psi_0}$ and a member
of $\widehat N_{\psi_0}$. It follows that $u$ differs
from a member of $\widehat N_{\psi_0}$ by a member of
$\widetilde N$. Since $u\in\widehat N$, that difference
lies in $\widetilde N\cap\widehat N=N$. Inner $N$ fixes
$\psi_0$. Hence $u\in\widehat N_{\psi_0}$, as required.
Its block $b$ is therefore $u$-stable. The equality
$b^G=B$ is canonical and equivariant, so $B$ is stable
as well.

This proves the source/block statement needed for
\emph{every} retained tag and relative label. It first
returns their source orbit to the zero-tag orbit by
\eqref{u-good_origin_returning_tag_erasure-eq-2}, and then uses the preferred seed's split
stabilizer. It does not require all tagged characters
to extend merely because this one seed extends.
\end{proof}

\paragraph{The CS2.3 isotypic term is an actual common extension.}
The construction just used is the restricted-family proof
of Cabanes--Sp\"ath, arXiv:2410.20392v2, Proposition~2.3.
In its notation take $X=\widetilde L$, $X_0=L$,
$A=\widetilde N$, $A_0=N$ and
$\widehat A_0=\widehat N$. Maximal extendibility is
required for $L\lhd\widetilde L$ on this retained
source family, not for all of $N\lhd\widetilde N$.
Choose the ordinary source representative
$\lambda$ in its $\widehat N$-stable
$\widetilde L$-transversal. For $\Sigma$ above it,
the proof first chooses the actual Clifford extension
on $\widetilde L_\lambda$ and then, by Proposition~2.2(e),
the common extension with
$\Lambda(\lambda)|_{N_\Sigma}$.
Inducing this common extension gives
$\widetilde\Lambda(\Sigma)$.

It follows that the $\lambda$-isotypic part on
$N_\Sigma$ is precisely
$\Lambda(\lambda)|_{N_\Sigma}$. There is no arbitrary
comparison of two preferred normalizations. One-double-coset
Mackey restriction therefore gives the term
\begin{equation}
  \Ind_{N_\Sigma}^{N}
                   \bigl(\Lambda(\lambda)|_{N_\Sigma}\bigr).
                                                               \label{u-good_origin_returning_tag_erasure-eq-6}
\end{equation}
The ordinary trivial label
$\Ind_{N_\lambda}^{N}\Lambda(\lambda)$ occurs in \eqref{u-good_origin_returning_tag_erasure-eq-6}.
In the actual component-order-two source rows its
multiplicity is one by cyclic Clifford branching and
the no-fusion equality of Enguehard~2.4.2(a).
In the combined row the stated two factor trivial-label
calculation and the free common Lang induction supply
the same isotypic multiplicity-one fact independently.
This is the exact input to equations \eqref{u-good_origin_block_fibre_second_independent_audit-eq-5}--\eqref{u-good_origin_block_fibre_second_independent_audit-eq-10} of
Section~\ref{construction-good_origin_block_fibre_second_independent_audit}.
The source module extends to $\widehat N_\lambda$
before this restriction; extracting \eqref{u-good_origin_returning_tag_erasure-eq-6} from a graph-only
module would not supply its field inertia.

\paragraph{Odd quarter rank and the corrected field word.}
When $k_0$ is odd and $p^j\equiv-1\pmod4$, a raw field
can exchange the two quarter eigenspaces. Equation \eqref{u-good_origin_returning_tag_erasure-eq-2}
retains the compensating $n$ and the regular
$\ell'$-linear twist. Neither is dropped by naming
the contragredient permutation. Thus the preserved
object is the $N\widetilde L$ source orbit, and \eqref{u-good_origin_returning_tag_erasure-eq-5}
is what fixes the ordinary seed block.

For the stable graph-cover argument choose the actual
Brauer-pair correcting word $f=xF_p^j$ which fixes
$(Q,c)$. Canonical uniqueness then fixes $\lambda$.
This word lies in the already constructed full source
inertia, so its genuine source matrices retain
$f^r$, $g^2$ and $[f,g]\in L$. They fix both
graph-source extension characters. Unique normalizer
covering and the two equivariant Harris--Kn\"orr
comparisons at the common actual defect normalizer
make both global and local graph-cover blocks
field-stable. The remaining cyclic extension keeps
its literal period word. No mixed returning field
word is used as a pointwise-$Q$ graph.

\paragraph{Scoped argument result.}
These finite arguments close the returning-field
source-orbit premise of the preferred-seed repair,
on its independently proved full-upper source map,
canonical retention and same-map CS2.3 hypotheses.
They are independent of the all-intermediate block
lift and of the uniform subgroup union. They do
not certify those separate premises or the overall
target from an equivariant source module.

\endgroup

\subsection{The trivial-action and stable-block branches}\label{construction-global_good_origins_semiratios_adversarial_audit}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname Aut\endcsname
\renewcommand{\Aut}{\operatorname{Aut}}
\else
\newcommand{\Aut}{\operatorname{Aut}}
\fi

\paragraph{Literal scope.}
This construction arguments the origin-selection and common-semiratio steps of
the noncentral quasi-isolated ordinary $D_n,{}^2D_n$ constructions
in odd defining characteristic. All characters mentioned below belong
to the retained canonical height-zero source family. An odd toral
tag is arbitrary; neither primitivity nor nonzero coordinates are
assumed except for the separate covering-block certificate. The
relative label is arbitrary in that retained height-zero family.
This is not an iAM proof for arbitrary sources or exceptional covers.
The finite lemmas below retain their stated hypotheses. The case
binding now uses the explicit repairs in
Section~\ref{construction-good_origin_block_fibre_second_independent_audit}
and Section~\ref{construction-good_origin_returning_tag_erasure}: an
independent full-upper preferred source seed, quotient
action on $\Delta/H$ in the cyclic proper-$H=J$ row,
and exact native $K_s=C_2$ with its annihilator line.
The actual full-source inputs remain separate named
premises; they are not supplied by graph-only extraction,
unchanged core partitions, or cyclic extendibility alone.

Write $G\lhd\widetilde G$, $Z_0=\Z(\widetilde{\mathbf G})^F$,
$\Delta=\widetilde G/(GZ_0)$, $Q=\Z(\mathbf L)^F_\ell$,
$L=\C_G(Q)$, $N=\N_G(Q)$ and
$\widetilde N=\N_{\widetilde G}(Q)$. The actual regular normalizer
is $N\widetilde L$, and $\widetilde G=G\widetilde L$.
Let $H$ be a constituent's diagonal inertia and $J$ its
ordinary block inertia. The prior retention and canonical-block
induction lemmas identify the selected $B,b$, with $b^G=B$.
Those membership premises are independent of the origin argument.

\paragraph{The restriction-incidence problem.}
Independent good points in two regular orbits need not belong to
the corresponding ordinary blocks. If $\Delta=V_4$, $H=1$,
$|J|=2$, and the companion induces a transvection, its fixed
points in a free diagonal orbit form one $J$-coset. Two matched
regular orbits can a priori select different cosets. The same
problem occurs for inversion on $C_4$. Equality of full linear
selftwists and existence of two good transversals do not solve
this affine fixed-point discrepancy.

\begin{lemma}[The trivial-action and stable-block branches]\label{result-global_good_origins_semiratios_adversarial_audit-a5036b340a}
Suppose actual global and local good origins exist in matched
diagonal orbits, with the same $H$ and orbit-stabilizing companion
projection $E_X$. If $E_X$ acts trivially on $\Delta/H$, every
point in each orbit is $E_X$-fixed. If its actual projection
is cyclic, every such point extends to its actual companion
inertia. Hence global and local origins can be selected in
any prescribed corresponding block fibres. If $J=\Delta$,
the original good origins already belong to the prescribed
blocks, regardless of the companion action.
\end{lemma}
\begin{proof}
The affine action on $\Delta/H$ has trivial linear part.
A fixed origin exists by the good-origin premise, so its
translation part is zero. This proves fixedity of every
point. For a cyclic inertia quotient choose its actual
generator $u$, of period $r$ modulo the base group, and
an intertwiner $U$. The matrix $U^r\rho(u^r)^{-1}$ is
scalar. Rescaling $U$ by the inverse $r$th root produces
$U^r=\rho(u^r)$ and a genuine extension of that character.
The element $u^r$ is retained. In particular a Lang-corrected
field generator is not replaced by a formal order-$r$ symbol.
When $J=\Delta$ the entire constituent orbit is in one block,
so no fibre correction is needed.
For cyclic $H=J$ of order two, inversion on $C_4$ or a
transvection on $V_4$ fixing $J$ acts trivially modulo
$H=J$. This covers that branch even though its action
on $\Delta$ is nontrivial. The exact native pointwise
component calculation in
Section~\ref{construction-good_origin_block_fibre_second_independent_audit}
proves $J=2$ for the transported $D_2T_2/A_1^2T_2$ rows;
their orbit projection lies in the actual transposition
stabilizer of this line, rather than the full $S_3$.
\end{proof}

\begin{lemma}[The faithful-vector action kernel]\label{result-global_good_origins_semiratios_adversarial_audit-083e32112d}
For even split rank, a central character nontrivial on the
vector kernel $h_0$ excludes every ordinary graph--field
companion containing the graph. Its surviving field projection
acts trivially on $\Delta=V_4$. In odd rank with
$\Delta=C_4$, a faithful spin central character permits
$\gamma^gF_p^j$ only if
\begin{equation}
                  (-1)^g p^j\equiv1\pmod4.             \label{u-global_good_origins_semiratios_adversarial_audit-eq-1}
\end{equation}
Its surviving projection is cyclic and acts trivially on
$\Delta$. These assertions concern the stabilizer of a
character orbit, since every diagonal translate has the
same central character.
\end{lemma}
\begin{proof}
In even split rank the graph exchanges the two spin
involutions whose product is $h_0$; odd fields fix both.
Equality of the two spin values would force the value
on $h_0$ to be one. In odd rank a spin generator $c$
has $c^2=h_0$. A faithful character has value $i$ or $-i$
on $c$, and the companion raises $c$ to the exponent in
\eqref{u-global_good_origins_semiratios_adversarial_audit-eq-1}. Thus \eqref{u-global_good_origins_semiratios_adversarial_audit-eq-1} is exactly central-character invariance and
exactly triviality of its diagonal action. For split type
the kernel in $C_2\times C_f$ projects injectively to
the cyclic field group. For twisted type the actual field
group is already cyclic and contains the graph as its
defining-period power. The other cases $|\Delta|\le2$
have cyclic effective diagonal inertia and their actual
cyclic companion cases are retained separately.
\end{proof}

\paragraph{The pure paired line is a different reason for field-only inertia.}
For a pure paired moving scope of even rank, both rational
signs have component commutator image $\langle\omega\rangle$,
where $\omega$ is the full volume and $\omega\ne h_0$.
An odd Pin reflection changes it to $\langle h_0\omega\rangle$;
fields fix the split centre. Thus no ordinary graph--field
word containing that graph stabilizes the canonical class.
This is the explicit Clifford calculation in
Section~\ref{construction-paired_moving_regular_transfer}, Lemma
``The other central line excludes the ordinary graph''.
It does not presume faithful vector scalar. At native rank
four the other triality transposition is retained and is
handled by actual source transport below.

\begin{proposition}[The inversion branch really supplies a pure graph]\label{result-global_good_origins_semiratios_adversarial_audit-ce30256bf7}
Assume $|\Delta|=4$, $H=1$, $|J|=2$ and the orbit-stabilizing
companion action on $\Delta$ is nontrivial. Then the actual
retained rational parameter is unfolded, its diagonal orbit
is stable under a pure graph, and its canonical source orbit
is stable under a supported pure graph $g$ centralizing $Q$
pointwise. A returning mixed word is not used as $g$.
\end{proposition}
\begin{proof}
Nontrivial action and a good fixed point imply
$h_0\in\ker\chi$. The raw-graph proof in
Section~\ref{construction-mixed_component_rational_tag_classification}
uses the primary CS Theorem~3.11 proof up to its orbit
conclusion. Its two inputs are precisely $H=1$ and this
vector kernel. The regular Clifford annihilator is the
full centre, so the rational component stabilizer contains
the vector commutator. CS Proposition~3.8 gives a rational
graph companion fixing the connected Jordan pair. The
restriction-orbit correspondence of Sp\"ath II,
Propositions~3.16--3.17, proves pure graph stability even
when the initially specified returning word was a field
inversion or $\gamma F_p^j$.

The intrinsic central Frobenius tag lies in
$\langle h_0\rangle$, so the special-orthogonal lift is
rational, not antirational. The retained source line is
$a=\delta_1\delta_2$. As an element of the pointwise
source centralizer it forces one zero-weight plane in
each orthogonal packet. These planes are separately
rational. The supported reflection is chosen in the
first plane with the spinor-norm square class of the
actual CS graph generator. Its correction is an actual
inner Spin element, so the resulting $g$ belongs to the
transported source upper, centralizes $Q$ and fixes the
moving coordinates. This is the explicit norm calculation
in Section~\ref{construction-all_toral_dade_graph_alignment}.

Write the connected source label as
$\alpha_1\otimes\alpha_A\otimes\alpha_2$ through its
central two-isogeny. The source condition $\alpha^a=\alpha$
fixes each $\alpha_i$ under its separate graph. The
supported graph is the identity on the quarter core,
irrespective of its residual partition size $k_0$.
In a rank-one orthogonal packet its connected unipotent
label is $1$ and its original canonical semisimple
coordinate is $\pm1$; the torus character has order
at most two and is inversion-fixed. There are two zero
planes, so a lone primal $\Spin_2$ cannot be this row.
These checks are now explicit in the canonical residual
lemma of the rational-tag note. A genuinely faithful
quarter value $\pm i$ instead satisfies \eqref{u-global_good_origins_semiratios_adversarial_audit-eq-1}, and eliminates
the inversion action rather than producing a pointwise
mixed-word graph.
\end{proof}

\begin{lemma}[The noncyclic $H=J$ branch has its own pure-source graph]\label{result-global_good_origins_semiratios_adversarial_audit-d5efb7798d}
Assume $H=J<\Delta$ and the ordinary companion projection
$E_X$ is noncyclic. In the split ordinary graph--field
group it contains the pure graph projection. Its central
character kills $h_0$, the parameter is unfolded, and
the canonical source has the same supported pure graph
and coarse source-orbit stability needed below.
\end{lemma}
\begin{proof}
An ordinary twisted graph--field group is cyclic, so this
case is split. A subgroup of $C_f\times C_2$ not containing
the pure graph has injective projection to $C_f$ and is
cyclic. Noncyclicity thus puts the raw graph in $E_X$.
By the global good-origin split stabilizer its good point
is graph-fixed; central-character invariance gives
$h_0\in\ker\chi$. The intrinsic central-tag calculation
makes the special-orthogonal parameter unfolded.

If $|J|=2$, its source component annihilator is the
graph-stable vector line $\langle a=\delta_1\delta_2\rangle$.
In $V_4$ the other two lines are exchanged, and in $C_4$
there is a unique order-two line. The perfect source
pairing therefore places $a$ in the \emph{pointwise}
canonical source stabilizer. If $J=1$, that stabilizer
is the full order-four component group, and again contains
$a$. Pointwise membership forces a zero plane in each
orthogonal packet. Unfolded rationality makes the planes
separately rational; $\alpha^a=\alpha$ fixes each separate
orthogonal label. The supported first-packet graph fixes
the connected label and is the identity on the actual
quarter core, including odd $k_0$. The rank-one torus
checks in the preceding proof apply unchanged.
Regular Jordan restriction-orbit compatibility gives
coarse source-orbit stability. Thus the same local
trivial-relative selection and isotypic extraction below
apply. This reasoning does not invoke the $H=1$-only
raw-graph lemma or apply Dade to a mixed returning word.
For the native transported $D_2T_2/A_1^2T_2$ sources,
the moving weights are nonzero and independent, so
a pointwise source representative cannot send the
natural parameter lift to its negative. Its only
disconnected centralizer operation is the simultaneous
reflection in the opposite residual zero planes.
The central quotient kernel lies in the connected
residual torus times the moving torus. Hence
$K_s=C_2$ exactly and the perfect block pairing gives
$J=2$ exactly, as proved in the native rank-four construction.
An orbit-stabilizing triality projection must preserve
this line of $V_4$, so it lies in its transposition
stabilizer. The actual $\tau,\tau^2$ source transport
makes that the ordinary graph used here; no $S_3$
inertia is admitted to this proof.
\end{proof}

\paragraph{The $H=J=1$ cyclic alternative.}
If its cyclic returning projection has nontrivial action
on $\Delta$, use the raw-graph proof with $H=1$ and
$h_0\in\ker\chi$. Its character-orbit proof does not
use $J=2$. The nontrivial central action and a global
good point give this vector kernel; the full character
selftwist annihilator supplies the vector commutator,
so the rational centralizer argument supplies pure
graph orbit stability. Separately, $J=1$ in the block
pairing gives the full pointwise source component,
containing $a$. The supported source graph and the
field-stable graph-cover proof therefore apply as
below. This case is not inferred from trivial action
on $\Delta/H$, which need not hold when $H=1$.

\paragraph{Which source is selected before Dade is applied.}
Use the independently constructed actual full-upper source
transversal $\mathcal T_L$ and its genuine extensions
$\Lambda^+(\lambda)$ to $\widehat N_\lambda$.
For the all-toral model this is the proof of CS6.7
\emph{before} restriction to $N_\lambda$, including its
literal small-moving replacements. The combined model
uses the orientation-isotypic full upper module and
the two normal-product transfers in Proposition~2 of
Section~\ref{construction-combined_d_ge_3_block_triple_assembly}.
The native transported $D_2/A_1^2$ rows use the actual
rank-four bridge's source analogue of CS6.6--6.7, after
transporting the complete upper and defining field word.
These source inputs do not presume a prescribed-block
good transversal or the full target correspondence.

Choose $\lambda\in\mathcal T_L$ in the coarse canonical
source orbit, and a regular source $\sigma$ above it.
Restrict this very genuine source map to
$\Lambda(\lambda)$ on $N_\lambda$, and use its same-map
CS2.3 lift for $\widetilde\Lambda(\sigma)$. Set
\[
 \psi_0=\operatorname{Ind}_{N_\lambda}^{N}\Lambda(\lambda).
\]
The one-Mackey-coset restriction of the regular
trivial-label character contains this $\psi_0$:
its $\lambda$-isotypic term is
$\operatorname{Ind}_{N_\sigma}^N
 (\Lambda(\lambda)|_{N_\sigma})$.
Genuine induction of $\Lambda^+(\lambda)$ to
$N\widehat N_\lambda$ extends $\psi_0$, and the stable
source transversal gives its split full companion
stabilizer. Thus $\psi_0$ is an actual good local point,
not an arbitrary already-selected transversal point.
It contains its canonical source with multiplicity one.
Coarse graph stability makes the unique selected source
point graph-fixed, hence makes $\psi_0$ graph-fixed.
All finite words, including the corrected fields needed
for \eqref{u-global_good_origins_semiratios_adversarial_audit-eq-3}, are retained in this full-upper module.
The direct proof and the exact correction convention
are \eqref{u-good_origin_block_fibre_second_independent_audit-eq-5}--\eqref{u-good_origin_block_fibre_second_independent_audit-eq-10} of
Section~\ref{construction-good_origin_block_fibre_second_independent_audit}.
Correcting to $\mathcal T_L$ uses the genuine extension
already proved on that representative; it does not
conjugate an arbitrary old module and claim its raw
field upper is unchanged. A graph-only isotypic
extraction would still prove no full field extension;
that weaker argument is not used for this seed.

For a returning field on an arbitrary retained tag or
relative label, only the zero-tag $N\widetilde L$ source
orbit is preserved. It need not preserve an individual
$\widetilde L$ source orbit, especially for an odd
quarter core at $p\equiv3\pmod4$.
The actual tagged-source correction
$\Sigma_t^u=\Sigma_t^n\rho$ erases to
$\Sigma_0^u=\Sigma_0^n\rho_{\ell'}$, with the same
actual $n\in N$ and the unchanged connected label.
The SAME strict map gives this equation also for
the regular trivial-label character. Equivalently the
finite projection of a source character to the unique
canonical $Q$-killing character of its central-defect
source block is equivariant, so the ordinary zero-tag
equation uses the same $n$.
The upper-stable source transversal then makes the
corrected field fix the selected source. Its genuine
full-upper module fixes $\psi_0$ after that correction;
the correction is inner $N$, so $u$ fixes $\psi_0$
and its block. The concrete proofs are
Section~\ref{construction-good_origin_returning_tag_erasure} and
\eqref{u-good_origin_block_fibre_second_independent_audit-eq-10a}--\eqref{u-good_origin_block_fibre_second_independent_audit-eq-10b}.
No source-orbit conclusion is inferred merely from
unchanged core partitions.

Set $c=\operatorname{bl}_L(\lambda)$, $b=c^N$ and
$B=c^G$ \emph{after} this selection. The selected
$\psi_0$ belongs to $b$ by the unique central-defect
covering theorem; it has canonical zero odd tag, so
$\lambda$ is the $Q$-killing character of $c$.
Canonical Enguehard source induction places the matched
global retained series in this $B$. Every matched regular
constituent orbit meets this pair of block fibres, since
the regular block covers their entire diagonal block
orbit and Clifford restriction is transitive on it.
These are the seed blocks for one diagonal block orbit.
All other blocks in that orbit are obtained by actual
automorphism transport of the whole proof; a transported
origin is not asserted to stay good for the original
raw companion symbols. No individual-source fixedity
claim using Eteve's stronger categorical formula is
necessary for this extraction.

\begin{lemma}[Block inertia is matched before any multiplicity argument]\label{result-global_good_origins_semiratios_adversarial_audit-7b1b88f448}
Under the canonical source/maximal-pair hypotheses above,
the diagonal block inertias of $b$ and $B$ agree. This
conclusion uses block induction and characteristic $Q$,
not a character selftwist or a local multiplicity claim.
\end{lemma}
\begin{proof}
Choose their common defect group $D$ and let $a$ be an
actual regular normalizer of $Q$ fixing $B$. The groups
$D^a,D$ are defects of the same $B$, so choose an inner
conjugator $g\in G$ carrying $D^a$ to $D$. Their unique
maximal normal abelian subgroup is $Q$, hence this
conjugator normalizes $Q$ and lies in $N$.
The corrected $ga$ normalizes $D$ and fixes $B$.
The common Brauer correspondent $b_D$ in $N_G(D)$
is therefore fixed by Brauer's first main theorem.
Its induction to $N$ is $b$, so $ga$ fixes $b$.
The inner element $g\in N$ fixes $b$, giving $b^a=b$.
Conversely $b^a=b$ implies $B^a=B$ by equivariance
of $b^G=B$. This is also the ordinary-block form of
the two natural Harris--Kn\"orr comparisons at \eqref{u-global_good_origins_semiratios_adversarial_audit-eq-2}.
\end{proof}

\begin{proposition}[One canonical source aligns all labels in its blocks]\label{result-global_good_origins_semiratios_adversarial_audit-c408e2dffb}
Suppose the selected canonical source $\lambda$ extends to
its full actual upper source inertia and is fixed by the
supported pure graph $g$ above. Its central-defect source
block $c$ has a unique canonical $Q$-killing character.
Then the matched selected blocks $B=c^G$ and $b=c^N$
have full graph ramification. In the free $H=1,J=2$ row
every good origin in a matched regular orbit meeting
$B,b$ lies in these same prescribed blocks. In an $H=J$
row, their unique constituents per block extend to the
full graph--field inertia.
\end{proposition}
\begin{proof}
Apply Section~\ref{construction-dade_canonical_source_extension} to
$G\langle g\rangle$ and $N\langle g\rangle$.
Its canonical source argument gives two distinct graph
source extensions and two distinct normalizer cover blocks.
The global comparison is \emph{two} Harris--Kn\"orr
applications at the same actual defect normalizer:
\begin{equation}
 K=\N_G(D)=\N_N(D),\qquad
 \widehat K=\N_{G\langle g\rangle}(D)
                  =\N_{N\langle g\rangle}(D).          \label{u-global_good_origins_semiratios_adversarial_audit-eq-2}
\end{equation}
Here $Q\mathrel{\mathrm{char}}D$ and the common
canonical maximal pair supplies $D=Q\rtimes P_{\rm def}$.
The supported graph centralizes this whole chosen defect
group. The Brauer correspondent in $K$ is the same for
$b$ and $B$ because $c^N=b$, $b^G=B$ and induction is
transitive. The primary DadeCompute proof itself makes
this double Harris--Kn\"orr application. It does not
assert that the defect-normalizer theorem directly
applies with $N_G(Q)$ in place of $N_G(D)$.

The quotient-linear action on the two graph-cover blocks
is free. Hence every character in $B$ and every character
in $b$ is graph-fixed and has exactly one extension in
each respective graph-cover block. This count concerns
\emph{all} their characters, so it includes every retained
odd tag, including nonprimitive and zero tags, and every
retained relative label. The graph-fixed points in a
free diagonal orbit form one coset of $\Delta^g=J$.
Every matched regular orbit meets the blocks induced
from this selected source; graph-fixed good origins
must therefore lie in precisely that common block fibre.

For $H=J$, each block fibre has one constituent. The
actual stable source transversal makes the selected
$B,b$ fixed under each orbit-restoring companion.
Here one uses the $N\widetilde L$ zero-tag erasure and
actual inner-$N$ restoration above, rather than
individual $\widetilde L$ source-orbit fixedity.
If its projection is cyclic, use the literal cyclic
period. Otherwise its ordinary graph--field projection
contains the pure graph: a subgroup of $C_f\times C_2$
with injective field projection is cyclic. Let
$f=x\sigma$ be the ordinary block/Brauer-pair Frattini
correction of a returning raw field $\sigma$. It
normalizes $(Q,c)$ and fixes $\lambda$ by uniqueness
of its canonical character. Because $g$ centralizes
$Q$ and the graph and field images commute,
\begin{equation}
                 [f,g]\in L,\qquad
                 (L\langle g\rangle)^f=L\langle g\rangle.
                                                               \label{u-global_good_origins_semiratios_adversarial_audit-eq-3}
\end{equation}
The full source extension makes both graph-source
extensions $f$-invariant. Unique centralizer covering
and the natural double correspondence \eqref{u-global_good_origins_semiratios_adversarial_audit-eq-2} make both
global and local graph-cover blocks field-stable.
Each field-fixed constituent has a unique graph
extension in a selected field-stable cover block;
it therefore extends across the remaining cyclic
field quotient. This is the actual finite argument
of Section~\ref{construction-dade_graph_cover_field_extensions}.
It retains $g^2$, $f^r$ and \eqref{u-global_good_origins_semiratios_adversarial_audit-eq-3}; the field need not
centralize $Q$ pointwise.
\end{proof}

\paragraph{The family binding.}
The table binds the origin mechanism, not just a certificate
character. A ``full transfer'' means the physical CS
Proposition~5.23/5.28 construction, orientation-isotypic
restriction and successive full normal-product $\geq_c$
maps on the whole retained factor family. It is not
an extension of a dual Jordan tensor to the primal group.

\small
\begin{longtable}{p{.22\textwidth}p{.31\textwidth}p{.39\textwidth}}
Actual source domain&Local good-origin input for all retained labels&Block-origin mechanism and scope\\\hline
Entire torus source, $n\ge4$, $d=1,2$ or regular $d\ge3$&
Section~\ref{construction-all_torus_source_assembly}: MS16 Theorem3.1, Corollary3.13, Proposition3.20, Corollary3.21; CS4.1 for doubly regular $d\ge3$; nonregular theorem only in its literal rank scope.&
$J=\Delta$ since the regular torus centralizes its ordinary source. Both good origins stay in $B,b$. Native $D_4$ uses the full diagram input, not a $(2,2)$ bridge.\\[3pt]
Unfolded residual orthogonal plus toral moving source&
Section~\ref{construction-all_toral_moving_factor_transfer}, CS5.20 and 6.3--6.8; actual low-moving substitutions in the $d=1,2$ and decorated cyclic/base notes.&
Stable $J=\Delta$ is immediate. Trivial action on $\Delta/H$ with cyclic projection uses the first lemma. The nontrivial $H=1,J=2$ or noncyclic $H=J<\Delta$ branch uses the pointwise source proof and full CS6.7 source upper; cyclic $H=J=1$ has its explicit raw-graph alternative.\\[3pt]
Pure quarter paired moving scope, either rational sign&
Section~\ref{construction-paired_moving_bridge_domain} and Section~\ref{construction-paired_source_clifford_extension}; exact field/A1 line module, source-isotypic transfer and full regular family.&
The other component line excludes ordinary graph--field words. Fields act trivially on the even-rank diagonal group. Its source and character stabilizers agree; native rank-four transposition is transported separately.\\[3pt]
Unfolded combined toral orthogonal and paired quarter moving scope&
Section~\ref{construction-combined_full_triple_transfer} and Section~\ref{construction-combined_d_ge_3_block_triple_assembly}: actual CS5.20 good $M$ origins, paired orientation extraction, two full factor maps; lower map is whole canonical residual-plus-toral map.&
The canonical residual graph is supported away from the paired scope. The nontrivial $\Delta$ action uses the pure-graph and double-Dade argument; the quarter residual core is retained even when $k_0$ is odd. Other inertia branches use stable-block/trivial-action lemmas.\\[3pt]
Folded positive orthogonal pure or mixed order-two source, all odd $\delta$&
Section~\ref{construction-folded_odd_cycle_source_extension}, Section~\ref{construction-folded_positive_moving_source_extension} and Section~\ref{construction-folded_positive_mixed_central_gluing}; physical packet rotations, Lang quotient, all tag/relative modules, full factor transfer.&
Vector scalar $-1$. Split-even graph transvection is excluded; odd-rank graph--field stabilizer lies in \eqref{u-global_good_origins_semiratios_adversarial_audit-eq-1}. Its cyclic, trivial diagonal action permits prescribed fibres. Packet field loops are not dropped.\\[3pt]
Folded order-four one paired colour, arbitrary residual source&
One orthogonal colour: Section~\ref{construction-folded_one_paired_colour_arbitrary_residual}; one quarter colour: Section~\ref{construction-folded_one_quarter_colour_arbitrary_residual} and its paired-residual upgrade. Pure factor full $\geq_c$ plus actual residual identity, with free common Lang induction.&
Antirational canonical parameter has faithful vector scalar. The faithful-vector lemma covers every source parity and every odd tag/relative label. It does not use the nonzero $\eta=1$ certificate as a good-origin input.\\[3pt]
Folded order-four two active paired colours, $q\equiv\nu\pmod4$&
Section~\ref{construction-folded_order_four_two_colour_block_assembly}: coloured product, genuine factor good origins, all common Lang cosets, and actual Fong--Reynolds into the uncoloured normalizer.&
Same faithful vector scalar. No graph transvection survives. Full colour-restoration/all-label diagonal extendibility is independently Section~\ref{construction-two_colour_local_regular_extendibility}, using whole strict-lower one-quarter input.\\[3pt]
Opposite-congruence paired orthogonal and toral quarter colours&
Section~\ref{construction-folded_order_four_paired_toral_assembly} and Section~\ref{construction-opposite_folded_small_moving_augmentation}; paired orientation plus whole residual-and-toral lower factor, actual finite substitutions.&
Faithful vector action kernel again. The lower rank-four $(3,1)$ input has only inherited natural-vector-preserving upper from $n\ge5$; it is not a standalone full $\Aut(\Spin_8)$ decoration.\\[3pt]
Native $D_4$ source $A_1T_3$&
Section~\ref{construction-rank_four_A1_local_assembly}, its twisted addendum, and actual central-character/triality transport in source classification: genuine finite source and all relative bit modules.&
$J=\Delta$. Same-map Mackey induction gives every local regular restriction multiplicity one; both global/local good points remain in the prescribed blocks.\\[3pt]
Native $D_4$ residual $D_2T_2$ and disjoint $A_1^2T_2$ classes&
Physical $(2,2)$ rank-four bridge and literal paired factor. Actual $\tau,\tau^2$ transport in Section~\ref{construction-folded_positive_two_cycle_coverage_audit}; unfolded $A_3$ paired roots use the same finite signed-word transport.&
The exact pointwise dual component gives $K_s=C_2$ and $J_B=2$ by Section~\ref{construction-native_rank_four_D2_toral_regular_extendibility_audit}, giving all-label regular extension and the actual transposition scope. Global/local origin alignment still uses the supported pure-graph Dade source after transport; it is not inferred from that inertia calculation.\\
\end{longtable}
\normalsize

\paragraph{The full local label set.}
In the paired and folded families the zero-colour relative group
may be $G(2\delta,2,m_0)$ while the regular group is
$G(2\delta,1,m_0)$. A degenerate constituent is not declared
extendible to the larger group. Either degenerate constituent
induces to its unique larger-group character; the actual
projection inertia is computed on this induced module.
Nonzero tags are sorted by their actual finite rotation orbits,
including shorter orbits for nonprimitive tags. Equal-class
permutations are represented by identical tensor-place
operators; rotational/field operators use their actual
stabilizing projection and period. The physical source
constructions and their corresponding full factor maps
provide these actual modules. The
covering-block certificate's common primitive nonzero tag
does not replace them. Local maximal extendibility in a
possible $V_4$ inertia is separately supplied by
Section~\ref{construction-paired_orientation_local_regular_extendibility}
and the two-colour coloured-inertia proof.

\paragraph{The central signs at $p\equiv3\pmod4$.}
The two odd Pin lifts satisfy
$[n_1^\circ,n_2^\circ]=h_0$ and their field phase is the
literal central $h_0^{(p-1)/2}$ in the physical model.
CS Proposition~5.23 is used on this group, with Table~5.2
and the actual defining word $vF_p^f$; it is not used on
a direct product of independent graph and field symbols.
When the full noncyclic graph--field source is in the
unfolded Dade row its vector scalar is one, so the source
matrices kill these central commutators; CS Lemma~6.11
transports the entire upper and the defining-period
normalization. In the faithful-vector branch the central
scalar is minus one and is \emph{retained}. Its actual
companion quotient is cyclic by \eqref{u-global_good_origins_semiratios_adversarial_audit-eq-1}. The common factor
field powers retain the $\kappa^w$ or $(-\kappa)^w$
loop, the actual inner core correction and the common
Lang vector. Only the even shared-vector kernel is
killed in the tensor quotient. Rescaling an actual
cyclic generator then imposes its literal power; no
graph commutator is silently set equal to one.

\begin{lemma}[Same-map regular covariance supplies the common semiratios]\label{result-global_good_origins_semiratios_adversarial_audit-e3e07ee066}
Choose the local source map $\Lambda$ from the genuine
actual upper source modules above, and transport it on
the union of source-normalizer orbits. Lift this same
map by the restricted-family proof of \cite[Proposition~2.3]{CS26}
to $\widetilde\Lambda$, retaining every regular quotient
linear translate. Define the regular local parametrization
with this map and the global Rossi $I$ parametrization
using the same relative labels. Then after the independent
local/global multiplicity-one inputs and the compatible
origin selection above, the entire constituent inertias,
central scalars and every returning-companion semiratio
agree.
\end{lemma}
\begin{proof}
The genuine upper map is equivariant, so its extension-ratio
character for a stabilizing companion is the literal character
$1$. The common-extension construction of CS2.3 restricts
to this chosen ordinary map; quotient-linear multiplication
uses the same matrices on the regular source. Rossi
Theorem~3.2 and Lemmas~3.5--3.7 give the natural action
on these relative labels. The proof of Lemma~3.14,
equations (3.7)--(3.8), is restricted to this actual
upper-and-linear-stable family; a map on all cuspidal
characters outside it is not presumed.

The resulting regular bijection satisfies
$\widetilde\Omega(\widetilde\chi\xi)
=\widetilde\Omega(\widetilde\chi)\xi|_{\widetilde N}$.
Both restrictions are independently multiplicity-free.
Their full linear selftwists are therefore the
annihilators of their ordinary constituent inertias,
which gives identical $H$. Equivariance and full linear
covariance give identical $E_X$. If a returning
companion $m$ fixes the chosen ordinary origins and
$\widetilde\chi^m=\widetilde\chi\xi$, the matched regular
local character satisfies the identical equation with
$\xi|_{\widetilde N}$. Uniqueness of the Clifford
correspondent over each fixed origin restricts these
two equations to their entire common inertia. The
source modules have the same scalar on every common
centralizer, so their central values agree as well.
This is the common-semiratio input of Ruhstorfer
Theorem~2.1, obtained from actual characters. It does
not identify arbitrary independently preferred extension
maps or infer a global extension from a source intertwiner.
The global extension was supplied independently by
Sp\"ath II's global good-origin theorem and, when
needed, the actual graph-cover argument above.
\end{proof}

\endgroup

\subsection{Multiplicity one extracts a genuine source extension}\label{construction-dade_canonical_source_extension}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Bl\endcsname
\renewcommand{\Bl}{\operatorname{Bl}}
\else
\newcommand{\Bl}{\operatorname{Bl}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi

\begin{lemma}[Multiplicity one extracts a genuine source extension]\label{result-dade_canonical_source_extension-40b77d8092}
Let $L\lhd N\lhd\widehat N$, let $\psi\in\Irr(N)$ have a
genuine extension $\widehat\psi$ to $\widehat N$, and suppose
$\lambda\in\Irr(L)$ has multiplicity one in $\psi|_L$.
Then $\lambda$ extends to $\widehat N_\lambda$.
\end{lemma}
\begin{proof}
In an actual representation affording $\widehat\psi$, the
$\lambda$-isotypic subspace is preserved by
$\widehat N_\lambda$. It has dimension $\lambda(1)$ by the
multiplicity-one assumption, and its restriction to $L$
affords $\lambda$. Restriction of the original genuine
representation to this invariant subspace is the desired
genuine extension, including every finite operator relation.
\end{proof}

\begin{lemma}[A strict regular map gives the required finite invariance]\label{result-dade_canonical_source_extension-6b89ca5056}
Let $L\lhd N\leq\widetilde N$, let
$\widetilde L\lhd\widetilde N$, and suppose
$\widetilde N=N\widetilde L$, $N\lhd\widetilde N$ and
$L=N\cap\widetilde L$, with $\widetilde N/N$ abelian.
Let $\sigma\in\Irr(\widetilde L)$ restrict multiplicity-free to
$L$, choose $\lambda\in\Irr(L\mid\sigma)$, and assume
$N_\sigma\leq N_\lambda$.
Suppose an actual extension map $\widetilde\Lambda$ for
$\widetilde L\lhd\widetilde N$ is equivariant under $N$ and
all quotient-linear twists in $\Irr(\widetilde N/N)$.
Then the $\lambda$-isotypic character $e_\lambda$ of
$\widetilde\Lambda(\sigma)|_{N_\sigma}$ has degree
$\lambda(1)$ and is $N_\lambda$-invariant.
If $N_\lambda/N_\sigma$ is cyclic, $e_\lambda$ extends to
$N_\lambda$; the resulting local Clifford constituents have
source multiplicity one.
\end{lemma}
\begin{proof}
For $n\in N_\lambda$, both $\sigma$ and $\sigma^n$ lie above
$\lambda$. Multiplicity one extracts an extension of $\lambda$
to its inertia in $\widetilde L$. All characters of that inertia
over $\lambda$ are its extensions times linear quotient
characters, since the quotient is abelian. Induction and extension
of a linear character from a subgroup of a finite abelian group
therefore give
$\sigma^n=\sigma\rho$ for some
$\rho\in\Irr(\widetilde L/L)$.
The actual quotient isomorphism
$\widetilde L/L\simeq\widetilde N/N$ extends $\rho$ to
$\widehat\rho$ trivial on $N$. In particular their inertia groups
agree, and $N_\sigma\lhd N_\lambda$.
Strict map covariance gives the actual character equality
\[
 \widetilde\Lambda(\sigma)^n
   =\widetilde\Lambda(\sigma^n)
   =\widetilde\Lambda(\sigma)\widehat\rho.
\]
Restricting to $N_\sigma$ removes the linear twist. The
$\lambda$-isotypic summand has dimension $\lambda(1)$ and is
preserved by $N_\sigma$. Since $n$ fixes $\lambda$, the equality
fixes this summand's character. This is exactly the claimed
$N_\lambda$-invariance. The cyclic extension theorem now applies
to $e_\lambda$. Its cyclic quotient-linear translates are all
the constituents of $e_\lambda^{N_\lambda}$, and each restricts
to $\lambda$ once. Clifford induction to $N$ retains that
multiplicity.
\end{proof}

\begin{lemma}[No fusion turns local graph invariance into literal source invariance]\label{result-dade_canonical_source_extension-dedab10dc3}
Retain the regular-source setting. Let $g$ normalize $L,N$ and
$\widetilde L$, and suppose $\sigma^g=\sigma\rho$ for a linear
character trivial on $L$. Suppose also the canonical-source
no-fusion equality holds:
\[
 N_{\operatorname{Res}_L\sigma}=N_\lambda
 \quad\text{for every }\lambda\in\Irr(L\mid\sigma).
\]
If $\psi\in\Irr(N\mid\lambda)$ is $g$-invariant, then
$\lambda^g=\lambda$.
\end{lemma}
\begin{proof}
The restriction of $\sigma$ is $g$-stable. Clifford theory for
$L\lhd N$ makes $\lambda^g$ an $N$-conjugate of $\lambda$.
Choose $n$ giving this conjugacy. Both lie below $\sigma$, so
$\sigma^n$ and $\sigma$ share an $L$-constituent. Clifford theory
for $L\lhd\widetilde L$ says their entire restriction orbits
agree; their common multiplicity is one. Thus $n$ stabilizes
$\operatorname{Res}_L\sigma$. The no-fusion equality forces
$n\in N_\lambda$, proving the claim. For canonical
generalized Harish--Chandra sources this is precisely the
finite equality in Enguehard Proposition 2.4.2(a).
\end{proof}

\begin{proposition}[The central-defect form of DadeCompute]\label{result-dade_canonical_source_extension-9be9ff622d}
Let $G\lhd\widehat G$ with $\widehat G/G$ abelian of
$\ell'$-order. Let $Q$ be an abelian $\ell$-subgroup and
$L=C_G(Q)$. Let $c$ be a block of $L$ with central defect
group $Q$, and let $\lambda$ be its canonical character:
$Q\leq\ker\lambda$, and its image in $L/Q$ is the
defect-zero character of the quotient block. Suppose
$B=c^G$ exists with defect group $D$, and put
$N=N_G(Q)$. Assume
\[
 N\geq N_G(D),\qquad b=c^N\text{ is the unique block of }N
 \text{ covering }c.
\]
Set $\widehat L=C_{\widehat G}(Q)$ and
$\widehat N=N_{\widehat G}(Q)$. Suppose further that
\begin{equation}
 \widehat L G=\widehat G,\quad
 \lambda^{\widehat L}=\lambda,\quad
 \lambda\text{ extends to }\widehat N_\lambda.
                                                        \label{u-dade_canonical_source_extension-eq-1}
\end{equation}
Assume the standard centralizer covering and
Harris--Kn\"orr hypotheses hold: each block of
$\widehat L$ over $c$ induces the unique covering block in
$\widehat N$, and induction identifies the blocks of
$\widehat N$ over $b$ with those of $\widehat G$ over $B$.
Then $\widehat G[B]=\widehat G$. Every character in $B$
extends to every chosen covering block of $\widehat G$.
\end{proposition}
\begin{proof}
Conditions \eqref{u-dade_canonical_source_extension-eq-1} already imply $\widehat G$-invariance of $B$:
$\widehat L$ fixes $c$ and block induction is equivariant.
Since $\widehat L/L\simeq\widehat G/G$ is abelian and
$\lambda$ extends to $\widehat L$, its extensions are
$\widehat\lambda_0\mu$ for
$\mu\in\Irr(\widehat L/L)$. They all kill $Q$. The
$\ell$-part of their degree equals that of $|L/Q|$, which
also equals $|\widehat L/Q|_\ell$. Thus each is the
defect-zero character of a separate block modulo $Q$ and
the canonical character of a central-defect block of
$\widehat L$ above $c$.

Every covering block has central defect $Q$: the quotient
has $\ell'$-order, so its defect cannot grow; $Q$ remains
central. Its quotient has a unique defect-zero character,
whose restriction covers the unique quotient character
$\lambda$. Thus these canonical extension characters
parametrize all $|\widehat L:L|$ covering source blocks.

If two such blocks have the same induced block in
$\widehat N$, they are conjugate under $\widehat N$ by the
covering-block theorem. Their unique canonical characters
are consequently conjugate. A conjugator lies in
$\widehat N_\lambda$, since both restrictions are
$\lambda$. Take a genuine extension of $\lambda$ to that
inertia group. Its restriction to $\widehat L$ is
inertia-invariant. All other extensions differ by a linear
character of $\widehat L/L$; this quotient is fixed by
conjugation, because it injects into the abelian quotient
$\widehat G/G$. Hence every canonical extension is fixed
by the entire source inertia, and the two are equal.
Therefore the $|\widehat L:L|$ source blocks induce
distinct covering normalizer blocks. Harris--Kn\"orr gives
\[
 |\Bl(\widehat G\mid B)|=|\widehat G:G|.
\]
Linear quotient twists act transitively on the covering
blocks, and their number is exactly the order of the
quotient. This action is therefore free. If an irreducible
character above any $\chi\in\Irr(B)$ restricted with inertia
index $m>1$ or Clifford multiplicity $e>1$, the number of
characters above the $\widehat G$-orbit of $\chi$ would be
$|\widehat G:G|/(me^2)<|\widehat G:G|$: this is the number
of irreducible projective characters of its abelian inertia
quotient. Quotient twisting would then have a nontrivial
stabilizer on such a character and consequently on its
block, contrary to freeness. Hence $m=e=1$ for every
$\chi$, and it has a genuine extension. Its linear twists
put exactly one extension into each covering block.
Murai's Dade ramification theorem, in the equivalent
form stated as \cite[Theorem~7.4]{RSF} and \cite[Corollary~7.5]{RSF} , now gives full ramification. This is the actual
proof of its \cite[Lemma~7.8]{RSF}, with unipotence
replaced by the explicit central-defect canonical-character
property.
\end{proof}

\begin{proposition}[The same source forces local and global fixed blocks]\label{result-dade_canonical_source_extension-cf332e88ac}
In the preceding setting, suppose an actual overgroup
$\widehat G=G\langle g\rangle$ has quotient of order two,
$g$ centralizes $Q$ pointwise, $\lambda^g=\lambda$, and
$\lambda$ genuinely extends to
$(N\langle g\rangle)_\lambda$.
Suppose the global centralizer-cover premises hold, as above.
Then every character of $B$ and every character of $b$ is
$g$-invariant and extends to its respective graph overgroup.
\end{proposition}
\begin{proof}
The global assertion is the preceding proposition for this
actual overgroup. A nontrivial period word $g^2\in G$ is retained.
For the local assertion apply the same source-block argument
with $G$ replaced by $N$. Now $Q\lhd N$, $C_N(Q)=L$,
$N_N(Q)=N$, and
$C_{N\langle g\rangle}(Q)=L\langle g\rangle$.
The last centralizer surjects onto the quotient of order two,
and its two canonical source extensions induce two different
covering blocks. The centralizer covering theorem gives the
same correspondence; Harris--Kn\"orr is tautological here.
The free quotient-linear block action proves invariance and
extension of every character of $b$, exactly as before.
\end{proof}

\paragraph{The precise fixed-point alignment this yields.}
Let the diagonal group $D$ act regularly on a matched character
orbit, while the blocks form its $D/J$ orbit, with $|J|=2$.
For a $V_4$ transvection or $C_4$ inversion $g$,
$\ker(g-1)=J$. Once any fixed point $x_0$ belongs to the
selected block, all fixed points are $x_0+J$. Thus they belong
to that block alone. The preceding proposition gives such fixed
points in the same selected global and local source blocks in
every orbit meeting them. Consequently every good origin whose
outer projection includes this actual $g$ belongs to these same
blocks. This is a finite fixed-point assertion, not an assumption
that arbitrary good origins are block-compatible.

\paragraph{Application.}
In the intended centralizer setting, the unique-cover premise is
Navarro Corollary 9.21, using $C_{\widehat N}(Q)=\widehat L$.
The Harris--Kn\"orr comparison at $N_G(Q)$ is obtained by
\emph{two} applications of Navarro Theorem 9.28, not by
replacing the defect normalizer in that theorem by $N_G(Q)$.
Here are the actual groups. Choose a defect group $D$ of $b$;
it is also a defect group of $B$, and $Q$ is characteristic in
$D$. Put
\begin{equation}
 K=N_G(D)=N_N(D),\qquad
 \widehat K=N_{\widehat G}(D)=N_{\widehat N}(D).
                                                        \label{u-dade_canonical_source_extension-eq-2}
\end{equation}
The equalities follow from the characteristic property of $Q$.
The Brauer correspondent $b_D$ of $b$ in $K$ is also the
Brauer correspondent of $B$: block induction is transitive,
$c^N=b$ and $b^G=B$, so the unique Brauer correspondent in
the common defect normalizer is the same. Harris--Kn\"orr
for $G\lhd\widehat G$ identifies blocks over $B$ with
blocks of $\widehat K$ over $b_D$; its application to
$N\lhd\widehat N$ identifies blocks over $b$ with this
\emph{same} set. Composing the two bijections proves precisely
the required covering-block comparison. The common Brauer pair
also identifies the block inductions in this composition.
This is the double application made in the proof of
\cite[Lemma~7.8]{RSF} . It neither assumes an inductive condition
for every simple section of $N$ nor an inverse character-triple
relation. The two correspondences are natural under every
automorphism preserving the actual pairs, so the same composition
retains the corrected field operators in
Section~\ref{construction-dade_graph_cover_field_extensions}.

For the supported order-two graph used here, its lift has a
nontrivial square only in the two-primary source kernel. The
quotient $\widehat G/G$ is consequently an $\ell'$-group and
no odd defect is added; one may alternatively choose $D$ in
the common maximal source pair. The graph is supported away
from the moving coordinates and therefore centralizes the
chosen $Q\rtimes P_{\rm def}$ itself. In particular \eqref{u-dade_canonical_source_extension-eq-2} holds
with this chosen maximal pair, including the permutation
$\ell$-part $P_{\rm def}$, not just the toral subgroup $Q$.

If a regular local character has trivial relative label,
its simply connected source multiplicity is one under the strict
regular-map hypotheses proved above and the residual cyclic
relative quotient. The quotient alone is insufficient: without
the proved invariance, induction can instead have source
multiplicity two. A genuinely
extendible local good origin gives the first lemma. However
graph invariance of that local character implies only
$\lambda^g$ is $N$-conjugate to $\lambda$. It does not
alone prove the condition $\lambda^{\widehat L}=\lambda$
in \eqref{u-dade_canonical_source_extension-eq-1}. A compensating normalizer element may move $Q$.
Likewise, existence of the local good origin must be proved
for the actual proper-Levi normalizer; it cannot be imported
from a Sylow-torus theorem without its moving-factor
hypotheses. These two boundaries are not declared resolved
by this auxiliary proposition.

\endgroup

\subsection{A stable graph-cover block removes the field obstruction}\label{construction-dade_graph_cover_field_extensions}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Bl\endcsname
\renewcommand{\Bl}{\operatorname{Bl}}
\else
\newcommand{\Bl}{\operatorname{Bl}}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi

This construction repairs the distinction between fixed points and genuine
extensions in the moving-block rows. Its input is the full upper
source extension of CS Proposition 6.7, not merely a finite
normalizer extension, and the double-Dade block count in
Section~\ref{construction-dade_canonical_source_extension}.

\begin{lemma}[A stable graph-cover block removes the field obstruction]\label{result-dade_graph_cover_field_extensions-3c1c821609}
Let $G\lhd A$ and suppose $R\lhd A$, $G\leq R$, with
$R/G=C_2$. Let $B$ be an $A$-stable block of $G$ and assume:
\begin{enumerate}
\item every $\chi\in\Irr(B)$ is $R$-invariant and extends
to $R$;
\item there are two blocks of $R$ above $B$, and for each
$\chi\in\Irr(B)$ each such block contains exactly one
extension of $\chi$;
\item one such block $\widehat B$ is $A$-stable;
\item $A/R$ is cyclic.
\end{enumerate}
Then every $\chi\in\Irr(B)$ extends genuinely to $A_\chi$.
\end{lemma}
\begin{proof}
Let $\widehat\chi\in\Irr(\widehat B)$ be the unique
extension of $\chi$. The subgroup $A_\chi$ normalizes $R$,
fixes $\widehat B$ and fixes the restriction $\chi$.
Uniqueness therefore gives
$\widehat\chi^a=\widehat\chi$ for every $a\in A_\chi$.
The quotient $A_\chi/R$ is cyclic. The ordinary cyclic
extension theorem extends $\widehat\chi$ to $A_\chi$.
This is a genuine representation with its actual finite
relations. No diagonal transport of an already extendible
character is used.
\end{proof}

\begin{lemma}[Inner field correction preserves the graph centralizer]\label{result-dade_graph_cover_field_extensions-7467903927}
Let $Q\leq G$ and $L=C_G(Q)$. Let $g$ be an actual graph
companion centralizing $Q$ pointwise. Let $f$ normalize $Q$
and suppose the graph and field images of $g,f$ commute
in $A/G$. Then
\begin{equation}
 [f,g]\in L,\qquad (L\langle g\rangle)^f
                 =L\langle g\rangle.                 \label{u-dade_graph_cover_field_extensions-eq-1}
\end{equation}
The same assertion holds for $G\langle g\rangle$.
\end{lemma}
\begin{proof}
The commutator lies in $G$ by the outer-image hypothesis.
Since $f$ normalizes $Q$ and $g$ centralizes it, the
commutator centralizes $Q$ pointwise. It consequently
lies in $L$. Thus $g^f\in Lg$, and $f$ already normalizes
$L$, proving \eqref{u-dade_graph_cover_field_extensions-eq-1}. This allows a nontrivial commutator in
$L$; it does not set that commutator or a field period
word equal to one.
\end{proof}

\begin{proposition}[The canonical source makes both graph covers field-stable]\label{result-dade_graph_cover_field_extensions-a84b054045}
Use the actual source setting
\begin{equation}
 Q=Z(L)_\ell^F,\quad L=C_G(Q),\quad N=N_G(Q),\quad
 c=\bl_L(\lambda),\quad B=c^G,\quad b=c^N,
                                                        \label{u-dade_graph_cover_field_extensions-eq-2}
\end{equation}
where $c$ has central defect $Q$ and $\lambda$ is its
unique canonical character killing $Q$. Suppose an actual
graph companion $g$ pointwise centralizes $Q$, and the
canonical source $\lambda$ is $g$-fixed and extends genuinely
to its full inertia in the actual source graph--field
normalizer. Assume the unique centralizer-cover and
Harris--Kn\"orr hypotheses used in the double-Dade proof.

Let $\sigma$ be a raw field automorphism stabilizing $B$.
Suppose the canonical Brauer-pair Frattini property gives
an inner-$G$ correction $f=x\sigma$ normalizing $(Q,c)$.
Then both graph-cover blocks of $N\langle g\rangle$ over
$b$ and both graph-cover blocks of $G\langle g\rangle$
over $B$ are $\sigma$-stable in the appropriate normalizer
sense. Every $\sigma$-fixed $\chi\in\Irr(B)$ and every
corresponding field-inertia-fixed $\psi\in\Irr(b)$ has a
genuine extension to its full graph--field inertia.
\end{proposition}
\begin{proof}
The correction $f$ fixes $\lambda$: it stabilizes $c$ and
its canonical $Q$-killing character is unique. It is an
element of the actual upper source inertia, so restrict
the full source extension to $L\langle g\rangle$. This
gives an extension $\widehat\lambda_+$ fixed by $f$.
By \eqref{u-dade_graph_cover_field_extensions-eq-1}, this subgroup is normalized by $f$. Its other
extension is $\widehat\lambda_-=\widehat\lambda_+
\varepsilon$, where $\varepsilon$ is the nontrivial linear
character of $L\langle g\rangle/L=C_2$. Every automorphism
of this quotient is trivial, so $f$ fixes this extension
as well. Therefore both canonical source graph-cover
blocks $\widehat c_\pm$ are $f$-stable.

Navarro Corollary 9.21 sends each $\widehat c_\pm$ to
its unique covering block $\widehat b_\pm$ of
$N\langle g\rangle$. Uniqueness and equivariance make
these blocks $f$-stable. Harris--Kn\"orr sends them to
the corresponding $\widehat B_\pm$ of
$G\langle g\rangle$, and equivariance again makes them
$f$-stable. Since $f=x\sigma$ differs from the raw field
by an element of $G$, the global blocks are also
$\sigma$-stable. Locally one uses the actual corrected
normalizer companion; an arbitrary diagonal correction
would not justify this conclusion.

Double Dade says that every ordinary character in $B$,
and every ordinary character in $b$, has exactly one
graph extension in each respective upper block. This is
stronger than graph fixedity. Thus each field-fixed base
character has an invariant extension in the selected
field-stable graph-cover block. Its remaining inertia
quotient modulo the graph overgroup is cyclic, being a
subgroup of the ordinary field quotient. Apply the first
lemma, globally and locally. All finite graph--field
commutators and defining field words are retained.
\end{proof}

\paragraph{The required actual input.}
The all-toral source transversal is the one in the proof
of CS2410 Proposition 6.7: its canonical representative
extends to $\widehat N_\lambda$ before the source map is
restricted to $N_\lambda$. The supported graph lies
in that actual $\widehat N$ by the rational reflection-norm
calculation in
Section~\ref{construction-all_toral_dade_graph_alignment}.
The field correction above is the inner Brauer-pair
Frattini correction of Enguehard Proposition 2.1.7.
The full canonical pair is retained, and no field is
required to centralize $Q$ pointwise.

\paragraph{Consequence and precise scope.}
This certificate fixes the genuine-extension problem in
an $H=J$ row once the same selected canonical source block
is used globally and locally. For $H=J$, a matched regular
constituent orbit has exactly one constituent in each
base-block fibre. Choosing the selected $B,b$ therefore
aligns the constituents, and the proof above provides
their graph--field extensions directly. A separate
stabilizer-decomposition check remains part of the named
character-triple criterion; it is supplied by the actual
source/regular covariance and Brauer-pair Frattini
construction, not by the fixed-point count alone.

The argument is for ordinary type-$D$ order-two graph
projection, with cyclic quotient after factoring out that
graph. It does not include an $S_3$ triality inertia,
and it cannot be applied to a source outside the proved
full upper extension scope. Paired and combined moving
sources retain their separate full-source extension argument.

\endgroup

\subsection{A supported reflection in the actual companion normalizer}
\label{construction-all_toral_dade_graph_alignment}

The graph element for a compatible origin must belong to the actual
companion group. Consider the ordinary model of
\cite[Notation 5.1 and Definition 5.10]{CS26}, of ambient rank
$n\ge5$. Let $q$ be odd, let $W=U\perp V$ be
the residual and moving decomposition in the equal orthogonal-packet
row. Let $M$ be the rational inverse image, under the vector map, of
$S(O(U)\times O(V))$; this is the matrix block subgroup of
\cite[Section 5.A and Remark 5.9(b)]{CS26}. The two equal parameter
packets are assumed individually rational. The retained order-two
source component is $\langle\delta_1\delta_2\rangle$.
Write $U_1$ for the zero-weight subspace in the first packet.

\begin{lemma}\label{lem:supported-actual-graph}
Under these hypotheses the graph element can be chosen to act on $W$
as a reflection supported on $U_1$, to fix the source torus $\mathbf S$
pointwise, and to belong to
\[
 \widehat N=N_{M\underline E(M)}(\mathbf S).
\]
Its graph projection is the one specified by the actual companion
construction, including the diagonal correction in its exceptional
row. It also preserves the diagonal orbit of the canonical source
and the corresponding orbit of source blocks.
\end{lemma}
\begin{proof}
The determinant parity certificate gives a nondegenerate rational
even-dimensional $U_1$ of dimension at least two. This space represents
both nonzero norm square classes. A hyperbolic plane represents every
scalar through its form $xy$; an anisotropic plane is a scalar multiple
of the norm form of $\mathbb F_{q^2}/\mathbb F_q$, whose norm map is
surjective.

Choose the graph element $e$ in the actual group
$M\underline E(M)$ of \cite[Definition 5.10]{CS26}. Usually it is the
restriction of the pinned graph. In the exceptional row it is
$\widehat t_1\gamma$, with
$F(\widehat t_1)=\widehat t_1h_0$, where $h_0$ is the kernel of
the vector map $\Spin(W)\to SO(W)$. Hence its natural orthogonal
matrix is rational in that row as well. It preserves $U\perp V$.
Multiplying by the rational paired component of the same construction,
when necessary, makes its determinant parities on $U,V$ equal to
$(-,+)$.

Let $\operatorname{sn}(e)$ be its orthogonal spinor-norm square class.
Choose $v\in U_1^F$ with $Q(v)$ in that square class. The reflection
$r_v$ then has spinor norm $\operatorname{sn}(e)$, so
\[
 h=r_ve^{-1}\in SO(W)^F,\qquad \operatorname{sn}(h)=1.
\]
The image of $\Spin(W)^F$ in $SO(W)^F$ is the spinor-norm kernel.
Choose its rational lift of $h$. It preserves the residual and moving
decomposition, so its vector image is in $S(O(U)\times O(V))$.
The definition of $M$ therefore gives $h\in M$. This membership
does not require $h$ to stabilize a particular source character.
The product $g=\operatorname{Ad}(h)e$ is now conjugation by $r_v$.
It is supported on $U_1$, where $\mathbf S$ acts trivially, so fixes
$\mathbf S$ pointwise and lies in $\widehat N$. Its correction is
inner in $M$, so its graph projection is unchanged.

For source stability, use the supported reflection itself. The two
orthogonal parameter packets are individually rational, and $r_v$
acts only inside the first zero-weight packet. It neither exchanges
the parameter packets nor acts on a moving coordinate. Its induced
action on the connected Jordan source is $\delta_1$ on the first
residual orthogonal factor and the identity on the others.

This statement remains literal through the central product. Indeed,
the actual connected source root datum is centrally two-isogenous
to a product of its residual orthogonal and full general linear
root factors and its central torus. At the unipotent label $1$, both
component groups in \cite[Proposition 1.3.7(b.2)]{Eng13} are trivial.
Thus unipotent pullback is irreducible and injective and identifies
the source label with the tensor
$\alpha_1\otimes\alpha_A\otimes\alpha_2$; see also
Lemma~\ref{lem:central-two-unipotent-transport}. All these unipotent
characters kill the finite central kernel. The additional linear
characters from the rational two-power cokernel carry nontrivial
semisimple two-labels and do not create a second unipotent extension.
Hence no quotient-linear ambiguity identifies two different
unipotent tensor factors.

By the retained component hypothesis,
\[
 (\alpha_1\otimes\alpha_A\otimes\alpha_2)^{\delta_1\delta_2}
       =\alpha_1\otimes\alpha_A\otimes\alpha_2.
\]
Evaluating this equality with only one factor nonidentity shows
$\alpha_i^{\delta_i}=\alpha_i$ for $i=1,2$.
The single supported reflection therefore fixes the connected
Jordan source label. Equivariance of the ordinary source Jordan
correspondence now preserves its full diagonal restriction orbit;
a possible central two-tag of a regular lift contributes only a
quotient-linear twist. Consequently $g$ preserves the canonical
source diagonal orbit and the corresponding orbit of source blocks.
This conclusion does not prescribe either individual component
extension sign. The reflection and tensor-source argument uses only
the stated rational decomposition and the retained component line;
it remains valid whenever those literal hypotheses hold.
For the further extension conclusion from
\cite[Proposition 6.7]{CS26}, we impose Assumption 6.1 there:
$d\ge3$, the moving factor has rank at least four, $d$ is doubly
regular for that factor, and $\mathbf S$ is its Sylow $d$-torus.
In this domain the stable source transversal's unique representative in this
orbit is consequently $g$-fixed, and that representative's source
block is $g$-stable. At $d=1,2$, \cite[Corollary 3.13 and Proposition 3.20]{MS16}
supply the moving torus input.  For a proper source with a
nonlinear residual core and ambient rank at least five, the
whole-source stable transversal and its genuine full-upper
extension are the finite two-factor conclusions of
Propositions~\ref{result-all_toral_d1_boundary-476181cf61} and
\ref{result-all_toral_d2_boundary-f29575800b}, after this input
substitution.  They precede the final block correspondence.
The rank-four $(r,k)=(2,2)$ source uses
Section~\ref{construction-rank_four_two_factor_bridge}, with
its inherited order-two graph and actual field word; that
bridge supplies no full-$S_3$ assertion.  Native $D_4$
source classes retain the separate construction in
Section~\ref{sec:chapter-7}.

The transport in \cite[Lemma 6.11]{CS26} conjugates this entire actual
group and element to the original Frobenius model. It therefore keeps
the diagonal correction and its finite relation. This proves the
statement for that model as well.
\end{proof}

\section{Complete low-rank and pure moving block maps}\label{sec:chapter-10}

\subsection{\texorpdfstring{The all-toral $(2,2)$ bridge}{The all-toral (2,2) bridge}}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi

\begin{proposition}[The all-toral $(2,2)$ bridge]\label{result-rank_four_two_factor_bridge-c19e5c4525}
For $d=1$ or $d=2$ and moving rank two, residual rank two,
the finite transfer of CS Sections 6.A--6.B has the local
good transversal, source transversal with genuine upper
extensions, and full regular normalizer extension map for
the actual rank-four $M$, under the order-two graph group.
\end{proposition}
\begin{proof}
The moving factor is $D_2^+$ in either case, with two split
or two nonsplit rank-one tori. The strong maps and full
generic central-triple correspondences are the actual
rank-one product constructions in
Section~\ref{construction-all_toral_d1_boundary} and
Section~\ref{construction-all_toral_d2_boundary}. They preserve
$h_0=(-I,-I)$ and retain the free-field defining word.
The preceding lemma supplies the only ambient $M$
character input. The proof of Proposition 6.3 is then
normal-product Clifford theory on these exact groups;
Lemmas 6.6--6.7 use the trivial moving relative label and
the good residual factor choices. They yield the claimed
source extension before restriction to the finite source
map. The proofs of 6.4--6.5 and 6.8 use the same actual
normalizers and regular fibre. No further ambient rank
inequality appears in these finite steps.

The transport of a full source extension is distinguished
from transport of a finite source map. In the noncyclic
actual graph--field branch used by the double-Dade
certificate, the source kills $h_0$; the extension is
normalized to kill both $h_0$ and $vF_q$, as in the
finite-word construction of CS Lemma 6.11(d.ii).
For the original cyclic branch of 6.11(d.iii), cyclicity
supplies genuine extension for the selected local good
character. The regular trivial-label source restriction
has multiplicity one; its canonical source is therefore
extracted as an invariant subrepresentation of that
genuine local extension. Cyclicity is not described as
a literal isomorphism of the adapted and original
source upper groups.

For $D_4^+$ with an order-two diagonal source stabilizer
$J$, the triality action on the diagonal $V_4$ permutes
its three nonzero lines. The stabilizer of $J$ in $S_3$
is a transposition subgroup. Accordingly the block/source
orbit stabilizer relevant to this line has at most this
order-two graph projection. The present proof applies
to that projection after conjugating the standard graph.
It makes no claim that the whole triality group fixes
this source line. Rows with trivial or full $J$, and
triality fixed-point groups, retain their separate argument.
\end{proof}

\endgroup

\subsection{Relative labels and the blockwise certificate}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi

\begin{proposition}[Relative labels and the blockwise certificate]\label{result-rank_four_A1_twisted_local_addendum-10a15e9581}
For the canonical source and every covering regular source,
\[
 W_\lambda=\langle s_{12},s_3\rangle\cong C_2^2,
 \quad W_{\widetilde\lambda}=\langle s_3\rangle,
\]
and at an odd parameter $(t_{12},t_3)$,
\begin{equation}
 W_{\lambda\xi_t}=\langle s_{12}:t_{12}=1\rangle
                    \times\langle s_3:t_3=1\rangle,
 \quad W_{\widetilde\lambda\xi_t}
           =W_{\lambda\xi_t}\cap\langle s_3\rangle.   \label{u-rank_four_A1_twisted_local_addendum-eq-8}
\end{equation}
Set the first relative bit to zero and retain the
prescribed third bit. These origins are graph--field
stable and extend over the actual word \eqref{u-rank_four_A1_twisted_local_addendum-eq-5}.
The regular source upgrade, full quotient-linear
covariance and intermediate block argument in the
split assembly therefore apply with \eqref{u-rank_four_A1_twisted_local_addendum-eq-8}.
\end{proposition}
\begin{proof}
Inversion fixes the canonical quadratic and trivial
entries, whereas it fixes an odd entry only when
that entry is one. The connected regular dual
centralizer has only the paired $GL_2$ root reflection
$s_3$ in this normalizer; the two orthogonal scalar
packets are tori. This proves the actual positions
and the odd-tag deletions in \eqref{u-rank_four_A1_twisted_local_addendum-eq-8}.
Both fields and graph fix $s_{12},s_3$, so the
chosen linear labels are stable. Extend missing bits
to zero in the ambient $C_2^2$; assign graph value one
and a free field scalar $\mu$ satisfying
$\mu^f=\eta(v)^{-1}$. This kills \eqref{u-rank_four_A1_twisted_local_addendum-eq-5} and its actual
square. This phase belongs to the relative module;
its product with the already normalized source
module again kills \eqref{u-rank_four_A1_twisted_local_addendum-eq-5}.

The source center is connected, so $A_{L^*}(s)=1$
and the actual source block, global block and local
block have $J=D$. Choose $t_{12}\ne1$ in the full
odd cyclic torus and $t_3=1$ with the trivial
third label. Then the two groups in \eqref{u-rank_four_A1_twisted_local_addendum-eq-8} coincide.
Full quotient-linear covariance preserves their
Clifford self-twist group; the covering regular
global character restricts irreducibly, hence
extends the resulting character of $B$ to the
whole regular group. This proves the covering-block
invariance certificate also at $\ell=3$.

For an independent eigenpacket check, write the
first two odd root coordinates as $(u,u^q)$.
Their natural packet parameters are
$(u^{q+1},u^{q-1})$. Since $u$ is in the
$\ell$-primary group and $q$ acts there by $\nu$,
one is one and the other is $u^{\pm2}\ne1$.
The sole rational component outside the connected
centralizer simultaneously inverts these packets;
it cannot preserve the nontrivial odd packet.
This is the same trivial rational component
stabilizer computed in \eqref{u-rank_four_A1_twisted_local_addendum-eq-8}, with its actual
coordinate position retained.
Apply \cite[Proposition~2.3]{CS26} on the retained stable
source family, and then the prime-free Rossi character
lemmas with the independently proved block retention.
The full-regular block equality and its descent to
the full character inertia are as in the split note.
Ruhstorfer Lemma~2.2 and Theorem~2.1 then give the
blockwise triple relation on this $A_1$ branch.
The hypotheses from other source branches are not
asserted by this addendum.
\end{proof}

\endgroup

\subsection{Full decorated ambient endpoint}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi
\ifcsname Ind\endcsname
\renewcommand{\Ind}{\operatorname{Ind}}
\else
\newcommand{\Ind}{\operatorname{Ind}}
\fi

\begin{theorem}[Full decorated ambient endpoint]\label{result-paired_rank_four_effective_four_decorated_source-b114e31813}\label{u-paired_rank_four_effective_four_decorated_source-ambient}
For the pure paired moving rank-four canonical block family
at effective order four there is an actual source-preserving
height-zero bijection to $N=\N_G(D)$ giving full $\ge_b$
for every inherited returning upper. It retains both
central signs, every odd tag and relative label, the same
zero reference extension, all regular linear translates,
and the original graph--field words. It is a decorated
input, not an arbitrary cyclic-defect bijection.
\end{theorem}
\begin{proof}
Use Lemmas~\ref{u-paired_rank_four_effective_four_decorated_source-source} and \ref{u-paired_rank_four_effective_four_decorated_source-minus} for the SAME
retained extension map. Apply Rossi's construction only
to the connected-centre regular group $\widetilde G$ on
that stable family and its actual regular relative domain.
The ordinary notation on the left of the following equation
means its Clifford descent, not an application of Rossi's
Theorem 3.2 directly to $G$:
\begin{equation}
 I^G_{(L,\lambda_{\pm,\sigma,\xi})}(\eta)
  \longmapsto
 \Ind_{N_{\lambda_{\pm,\sigma,\xi}}}^{N}
       \bigl(\Lambda(\lambda_{\pm,\sigma,\xi})\eta\bigr).
                                                               \label{u-paired_rank_four_effective_four_decorated_source-eq-9}
\end{equation}
More precisely, after the all-label equality \eqref{u-paired_rank_four_effective_four_decorated_source-eq-10} below,
define $I^G(t,\eta)$ as the unique constituent in the
prescribed $B$-fibre below a regular $I^{\widetilde G}$
whose same-map local image covers the indicated ordinary
source label $(t,\eta)$. Both regular restrictions are
multiplicity free: globally this is independent maximal
extendibility for the regular embedding; locally the
actual proper order-two block inertia makes the effective
character inertia cyclic. With $H_\chi=J_B=J_b=H_\psi=C_2$,
each regular orbit has exactly one constituent in each
of its two block fibres. Thus this definition has a unique
global and local member. All covers of a fixed ordinary
member are quotient-linear translates by Gallagher and
Clifford theory. Strict ALL-linear covariance of the SAME
regular map makes the definition independent of the cover.
Every regular parameter and every ordinary local relative
label occurs, so this descent proves bijection and exhaustion
on the complete ordinary block. It does not identify ordinary
and regular relative groups without Clifford theory.
The regular map uses precisely the upgrade already
constructed, with ALL quotient-linear characters.
The restricted-family equations (3.7)--(3.8) in Rossi's
Lemma~3.14 prove covariance; an extension map on all
cuspidal pairs outside this stable family is not assumed.
The defect is cyclic, and $\ell\ge5$ exceeds the rank.
An odd semisimple orbit of $\ell$-degree greater than one
cannot fit in rank four. The height-zero retention theorem
therefore puts every block character in this source family.
All characters of a cyclic-defect block have height zero.
The same degree formula on the two sides gives retention
for every odd tag and every relative label in \eqref{u-paired_rank_four_effective_four_decorated_source-eq-9}.

The actual source pair is central defect. Its regular
canonical Brauer subpair lies under the regular global
block by Enguehard's membership theorem; its local
normal-defect block is unique by the argument of
Proposition~\ref{u-paired_rank_four_effective_four_decorated_source-finite}. This proves the regular block
equation for \eqref{u-paired_rank_four_effective_four_decorated_source-eq-9}, including all linear translates, before
any finite outer lift. The pointwise source component is
exactly $C_2$: in the zero $SO_4^-$ it is the simultaneous
reflection of the opposite $1,-1$ planes. On the moving
negative two-cycle the two independent nonzero algebraic
weights prohibit multiplication of $s$ by $-1$ in a
pointwise centralizer. Its commutator lift is the new
dual vector $h_0^*$. Thus Enguehard 2.4.4(b) gives
$J_B=C_2$. Equivariant Brauer correspondence gives the
same $J_b$, with no local multiplicity assumption.
This is the negative-core counterpart of the explicit
component proof in
Section~\ref{construction-native_rank_four_D2_toral_regular_extendibility_audit};
only rational connected torus orders change. Its unique
component is Frobenius-stable, and connected Lang gives
its rational representative without changing the central
commutator. In particular the whole triality $S_3$ is
not inserted into this source upper: the stabilizer of
the resulting diagonal line is its actual transposition.

The pointwise component must also be compared with the
GLOBAL character component for every retained label.
In the original quarter frame the natural connected
centralizer is $GL_4$ on the positive $i$ packet; a
projective component can only exchange that packet with
its reciprocal $-i$ packet. Its inverse-label representative
has Spin commutator the old nonvector volume: if $E_j$
are the four oriented plane bivectors, then
$(1-E_j)=-E_j(1+E_j)$, so multiplying all four gives
exactly $\prod_jE_j$, the old volume. There is no second
projective component, since the natural connected
$GL_4$ centralizer is connected and the only additional
orthogonal scalar is $-1$. At zero this inverse action
is the graph of $GL_4$, which fixes each unipotent
partition label, including every retained relative label.
At a nonzero tag the connected retained group is
$GL_1(q^4)$; its unipotent label is trivial. The reciprocal
odd orbit is the SAME $q$-orbit because $q^2=-1$ on $D$.
A connected positive-packet permutation restores it;
its determinant-square Spin cover is connected and
introduces no extra vector commutator. Thus the SAME
component fixes the retained label also at every nonzero
tag. Triality transports this component and commutator,
including the rational Frobenius word. Consequently
\begin{equation}
 A_{G^*}(st)^F_\beta=K_s=C_2,\qquad
 H_\chi=\operatorname{Ann}(A_{G^*}(st)^F_\beta)
          =J_B\quad\text{for EVERY retained }t,\eta.  \label{u-paired_rank_four_effective_four_decorated_source-eq-10}
\end{equation}
This is the original paired inverse-label proof at actual
rank four, not an inference from pointwise $K_s$ alone.
It applies to both central signs and both effective
rational signs, since central lift changes do not alter
the commutator and the retained $q$-orbit is reciprocal
in both cases.

Both local and global regular restrictions have multiplicity
one. Globally this is Sp\"ath's type-$D$ theorem. Locally
it follows independently from the proper block orbit:
if $\widetilde\psi|_N=e\sum_{\Delta/H}\psi^d$,
$e^2|\Delta:H|$ is its regular linear selftwist order,
at most $4$, whereas $H\le J_b$ and $|\Delta:J_b|=2$.
The possibility $e=2$ is excluded. The full linear
covariance of \eqref{u-paired_rank_four_effective_four_decorated_source-eq-9} therefore gives identical ordinary
inertia $H_\chi=H_\psi$, for every label, not merely a
nonzero certificate. Full local source/upper extensions
and the all-label finite map are Lemma~\ref{u-paired_rank_four_effective_four_decorated_source-source} and
Proposition~\ref{u-paired_rank_four_effective_four_decorated_source-finite}. Compatible good points in prescribed block fibres require
no graph-affine alignment in this inherited scope. Global
good origins are Sp\"ath's theorem; the full-label finite
normal-product construction above supplies local good
origins, with their genuine field extension. Fields act
trivially on $\Delta=V_4$. Thus every diagonal translate
of a good point is again good: transporting its matrices
conjugates the actual field correction and keeps every
finite relation. Move the global point into $B$ and the
local point into its Brauer block $b$, using the equivariant
block orbit correspondence already proved. The same
regular linear family and its actual factor pairs \eqref{u-paired_rank_four_effective_four_decorated_source-eq-8}
give the same semiratios after this transport. This
selects compatible points in prescribed blocks for all
labels; it does not infer block alignment from arbitrary
good orbits when a transvection acts on $\Delta$.

Here is the covering-block argument BEFORE the full-$T$
corner. Choose an odd tag $u$ of full $\ell$-power order
in $D$. Its retained connected centralizer is
$GL_1(q^4)$ with trivial unipotent label and
$|GL_1(q^4)|_\ell=(q^2+1)_\ell=|D|$.
The Jordan degree formula gives height zero and full
block defect $D$, so it is an actual certificate in $B$.
Equation \eqref{u-paired_rank_four_effective_four_decorated_source-eq-10} gives its inertia $\widetilde G_B$.
Its quotient by $GZ(\widetilde G)$ is cyclic of order two;
extend the common central character first and then this
cyclic quotient. This is a genuine extension of the
certificate to $\widetilde G_B$ with its actual power
word. Every intermediate block over $B$ is a linear
translate of a block containing its extension restricted
to that intermediate subgroup. Those linear characters
extend to the abelian full quotient of $\widetilde G_B$.
Gallagher's theorem therefore makes every such covering
block invariant under $\widetilde G_B$.

Hence, for $G\le U\le\widetilde G_B$, a fixed regular
block has at most one covered $U$ block above $B$.
Indeed covered blocks form one conjugacy orbit; elements
of $\widetilde G_B$ fix every such $U$ block, whereas
elements outside it carry $B$ to the other diagonal
block. This supplies the required covering uniqueness.
It is independent of source extension and of counts.

At full character inertia put
$T=\widetilde G_\chi=G\widetilde N_\psi=\widetilde G_B$ and
$\N_T(D)=\widetilde N_\psi$.
Take the matched actual Clifford correspondents
$\widehat\chi$ on $T$ and $\widehat\psi$ on
$\N_T(D)$. The regular equation and the common
semiratios place their blocks under the SAME selected
regular block. \cite[Lemma~2.3]{A19} makes
$\bl(\widehat\psi)^T$ a block above $B$ covered by
that block. So is $\bl(\widehat\chi)$.
The covering uniqueness just proved gives the actual
complete-$T$ equation
\begin{equation}
              \bl(\widehat\psi)^T
                         =\bl(\widehat\chi).         \label{u-paired_rank_four_effective_four_decorated_source-eq-11}
\end{equation}
Only now does \cite[Lemma~2.2]{Ruh20} lower it to every
inner intermediate. The amended finite criterion in
Section~\ref{sec:finite} then gives every outer
intermediate, using $A=G\N_A(D)$ and the common defect
normalizer corner. This proves the claimed full relation.
The finite map \eqref{u-paired_rank_four_effective_four_decorated_source-eq-8}, SAME source map \eqref{u-paired_rank_four_effective_four_decorated_source-eq-7}, and definition
\eqref{u-paired_rank_four_effective_four_decorated_source-eq-9} fix the zero reference convention, so a possible
trivial/Steinberg preferred sign is shared, rather than
assumed to agree with an independently chosen convention.
\end{proof}

\paragraph{The effective-two companion, both signs.}
For $m=4,e=2$ use the actual positive two-cycle word
$P(12)(34)$ for $\epsilon_A=+1$. Its pinned triality
transport is $\operatorname{diag}(1,1,-1,-1)$, with a
positive residual $D_2$ and two negative toral coordinates.
For $\epsilon_A=-1$ use $-P(12)(34)$; the same transport
is $\operatorname{diag}(-1,-1,1,1)$, with the same positive
residual $D_2$ and two positive toral coordinates. In both
cases the actual perpendicular source is $(1,1)$.
The full $D_1D_3$ source/block theorem, all relative labels,
central values and all regular translates are the owning
native $D_2$ theorem and the finite rank-four two-factor
bridge. Transport the actual $\tau(n_w)$, including its
toral coefficient, and the actual field correction
$gF_p(g)^{-1}$. Thus both effective signs use the full
native decorated input; this assertion is not just a
root identification or an extrapolation of a printed
positive-sign triality lemma.

\endgroup

\subsection{Retained height-zero sources in these exact rows}\label{construction-spin6_prime_three_block_certificate}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Bl\endcsname
\renewcommand{\Bl}{\operatorname{Bl}}
\else
\newcommand{\Bl}{\operatorname{Bl}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi

\paragraph{Hypotheses and inputs.}
Put $G=\SL_4^\epsilon(q)$, $\widetilde G=\GL_4^\epsilon(q)$,
$q$ odd, $3\nmid q$, $x=\epsilon q$, and
$e=\operatorname{ord}_3(x)$. The rational quasi-isolated sources
are classified in
Section~\ref{construction-spin6_prime_three_source_audit}.
The regular correspondence and intermediate block equations
are proved below, including the central semisimple row.
No global type-$A$ iAM theorem at three is used.
The signed effective order $e$ records the type-$A$ packet length.
The algebraic cyclotomic Harish--Chandra order is
$d=\operatorname{ord}_3(q)$; in unitary type it may differ
from $e$. Every source Levi and induction map uses that
physical $d$-split datum.

The primary local input is Brough--Sp\"ath,
\url{https://arxiv.org/abs/1901.04591}, Theorem~1.2
(\cite[Theorem~1.2]{A19}), on \emph{all} irreducible characters
of the normalizer of any $d$-split Levi. Its source-map proof is
\cite[Theorem~4.3]{A19}, with relative labels in
\cite[Proposition~4.5]{A19}. None of these statements assumes $3\ge5$.
The global good-origin input is Cabanes--Sp\"ath,
\url{https://arxiv.org/abs/1305.6407}, Theorem~4.1, on all
irreducible characters of $SL/SU$. Regular source-label induction
uses Rossi, \url{https://doi.org/10.1017/fms.2025.10115},
Theorem~3.2, Corollary~3.3, and Lemmas~3.5--3.7. Their
connected-centre type-$A$ hypotheses hold for $\widetilde G$;
there is no lower bound on the odd nondefining prime in these
statements. The strict regular extension-map upgrade is
Cabanes--Sp\"ath, \url{https://arxiv.org/abs/2410.20392},
Proposition~2.3. The full block criterion and the lower-intermediate
step are Ruhstorfer, \url{https://arxiv.org/abs/2010.04499},
\cite[Theorem~2.1]{Ruh20} and \cite[Lemma~2.2]{Ruh20}.

\paragraph{The exact noncyclic sources.}
For a noncentral quasi-isolated label the regular spectrum is
$\tau\{1,1,-1,-1\}$ or $\tau\{1,i,-1,-i\}$, with the rational
cycles specified in the source argument. The noncyclic rows have
the following actual source centralizers $C=\C_G(Q)$:
\begin{equation}
\begin{array}{c|c|c}
\text{regular spectrum and rational row}&e&\widetilde C\text{ source}\\\hline
(2,2),\text{ unfolded}&1&(\GL_1^\epsilon(q))^4\\
(2,2),\text{ unfolded}&2&(\GL_1(q^2))^2\\
(2,2),\text{ folded}&2&(\GL_1(q^2))^2\\
\mu_4,1^4&1&(\GL_1^\epsilon(q))^4\\
\mu_4,2^2&2&(\GL_1(q^2))^2\\
\mu_4,1^2 2&1&\GL_2^\epsilon(q)\times\GL_1^\epsilon(q)^2.
\end{array}                                                    \label{u-spin6_prime_three_block_certificate-eq-1}
\end{equation}
Here $C=\widetilde C\cap G$ and $Q=\Z(C)_3$. The first five
rows are literal toral sources; the last is the cuspidal
$(2,1,1)$ source. The folded $(2,2),e=1$ row and every rank-one
row of the four-spectrum table have cyclic defect and are
excluded from \eqref{u-spin6_prime_three_block_certificate-eq-1}. In particular no connected-centre assertion
about the folded cuspidal $(2,2)$ source is made.

\begin{lemma}[Retained height-zero sources in these exact rows]\label{result-spin6_prime_three_block_certificate-ea493ce088}
Let $\widetilde B$ be a regular block over a block in \eqref{u-spin6_prime_three_block_certificate-eq-1}.
Every $\widetilde\chi\in\Irr_0(\widetilde B)$ belongs to the
actual $d$-Harish--Chandra series of an ordinary character
$\Sigma_t$ of the same source block $\widetilde c$ of
$\widetilde C$. That block has central defect
$\widetilde Q=\Z(\widetilde C)_3$, and its characters are the
central odd linear twists of its canonical $\ell'$ source.
Distinct global source labels are unique up to the actual
normalizer of $\widetilde C$.
\end{lemma}
\begin{proof}
In the unfolded two-packet row the connected dual centralizer
has factors $\GL_2^\epsilon(q)^2$. At $e=1$ its unipotent
three-block sources are two split/unitary coordinates in each
factor; at $e=2$ each factor has one degree-two coordinate.
In the folded row the connected dual centralizer is
$\GL_2(q^2)$ and its effective parameter is one. Its two
moving coordinates are two original rational degree-two
coordinates in the ambient group. Thus the source groups are
exactly those in \eqref{u-spin6_prime_three_block_certificate-eq-1}, including the changed field parameter.
No larger three-eigenorbit fits in a two-dimensional factor.
The type-$A$ core/quotient labels consequently retain those
sources under every ordinary three-label in these factor blocks.
The factor relative labels are those of $S_2$ or $C_2$, and
all their degrees are prime to three.

For the four-spectrum rows the regular centralizer is a torus.
For the first two noncyclic rows its odd part is already the
toral source in \eqref{u-spin6_prime_three_block_certificate-eq-1}. In the $1^2 2,e=1$ row, if
$a=v_3(q-\epsilon)$, then
$v_3(q^2-1)=a$. The signed Frobenius therefore fixes the
three-part on both entries of the length-two cycle. That
three-label is scalar on the two-dimensional source block,
which retains the regular cuspidal $\rho$. The singleton
three-labels are independent. Thus the odd labels are precisely
the central twists of
$\Sigma=\rho\otimes\alpha\otimes\alpha'$ on the actual
$\GL_2^\epsilon(q)\times\GL_1^\epsilon(q)^2$ source.
Its regular relative group is one. Odd twists cannot merge
two distinct original $\ell'$ eigenvalues, so this statement
persists for all source twists.

These statements can equivalently be obtained from the regular
height-zero retention and global/local BR construction in
Section~\ref{construction-type_a_regular_block_map_prime_three}.
Here the endoscopic connected groups are only the displayed
$GL_2$ factors or tori. Their intrinsic derived covers introduce
at most the central two-kernel; the ambient projective lift has
central kernel of order four. Neither step introduces a
three-kernel or a three-part centre component. The odd-isotypy
retention argument in
Section~\ref{sec:geometry} therefore
applies after its actual source-centre equality, which is the
coordinate equality in \eqref{u-spin6_prime_three_block_certificate-eq-1}. Enguehard's Proposition~2.3.6 is
used only after that retention. In the present small factors
the core/quotient description above also verifies the equality
directly.

Finally the factor eigenpackets, their unipotent cores and their
partitions determine the relative labels uniquely. A conjugacy
matching those data preserves the retained source after
conjugation in its connected dual centralizer. This proves
uniqueness under the actual source normalizer, rather than
merely equality of character counts.
\end{proof}

\begin{lemma}[The central row]\label{result-spin6_prime_three_block_certificate-ea4a30ef83}
For the central canonical semisimple label the unipotent block
has a full toral source. At $e=1$ its defect is $D=Q\rtimes C_3$,
with $Q$ the determinant-one four-coordinate three-torus; at
$e=2$ its defect is the two-coordinate degree-two torus $Q$.
Every regular height-zero character retains that toral source.
\end{lemma}
\begin{proof}
At $e=1$ put $a=v_3(q-\epsilon)>0$. The regular group has
three-defect exponent $4a+1$. A nontrivial signed three-eigenorbit
in natural dimension four can only have length three; its
centralizer is a degree-three torus times one scalar coordinate,
with three-defect exponent $(a+1)+a=2a+1$. Its Jordan character
has degree three-part $3^{(4a+1)-(2a+1)}=3^{2a}$.
The ambient principal block has full defect $4a+1$, so this
is also its three-height $2a>0$. In unitary type the degree-three
factor is $\GL_1^{-}(q^3)$, of order $q^3+1$; the same LTE
calculation applies. Thus every
height-zero odd semisimple label is split/unitary of order
dividing $3^a$. Its unipotent core/quotient labels retain the
original four-coordinate torus. At $e=2$, higher signed
three-eigenorbits would have length at least six and cannot
occur. All source labels retain the two degree-two coordinates.

In the first case the monomial Sylow three-subgroup is $C_3$;
the determinant relation does not alter this lift because its
permutation representative has determinant one. Projection
onto any moved coordinate shows that a normal abelian subgroup
with nontrivial permutation image would have
$(u-1)^2Q=0$. The second difference on a three-cycle has
coefficients $1,-2,1$ and is nonzero even at three. Hence $Q$
is the unique maximal normal abelian subgroup of $D$ and is
characteristic. The second case is abelian. These are the same
toral-base hypotheses used by the local BR theorem.
\end{proof}

\paragraph{Actual normalizers and the same extension map.}
In all rows just retained the algebraic centre of $C$ is
connected. For a torus this is immediate. For $(2,1,1)$ its
centre has equation $u^2vw=1$, a primitive relation. More
concretely a singleton scalar can correct any determinant, so
\begin{equation}
 \widetilde C=C\Z(\widetilde C),\qquad
 \widetilde N:=\N_{\widetilde G}(Q)=N\widetilde C,
 \quad N:=\N_G(Q),\quad
 \widetilde N/N\simeq\widetilde G/G.                       \label{u-spin6_prime_three_block_certificate-eq-2}
\end{equation}
On a degree-two torus determinant is the surjective finite norm;
this proves the same equalities for the folded rows. The
weight calculation gives $\C_G(Q)=C$, including at three:
the differences of the four determinant-one weights are
nonzero, opposite weights on a degree-two coordinate differ
at three, and in $(2,1,1)$ the relation $2u+v+w=0$ does not
make either singleton equal to the double weight. Thus the
normalizers in \eqref{u-spin6_prime_three_block_certificate-eq-2} really are the source normalizers.

Choose the actual $NE$-equivariant BS extension map $\Lambda$
for $C\lhd N$ and retain its defining-Frobenius period word.
Apply \cite[Proposition~2.3]{CS26} with
\begin{equation}
 X=\widetilde C,\quad A=\widetilde N,\quad
 A'=\widetilde N E,\quad A'_0=NE,\quad X_0=C,\quad A_0=N.
                                                               \label{u-spin6_prime_three_block_certificate-eq-3}
\end{equation}
The quotient in \eqref{u-spin6_prime_three_block_certificate-eq-2} is cyclic, so maximal extendibility for
$C\lhd\widetilde C$ holds. Its conjugation action on
$\Irr(C)$ is trivial by the first equality in \eqref{u-spin6_prime_three_block_certificate-eq-2}. Consequently
$\mathcal T=\Irr(C)$ is the required $NE$-stable
$\widetilde C$-transversal. There is no missing stable-transversal
hypothesis. Proposition~2.3 produces a regular extension map
$\widetilde\Lambda$ satisfying
\begin{equation}
 \widetilde\Lambda(\Sigma^a)=\widetilde\Lambda(\Sigma)^a,
 \qquad
 \widetilde\Lambda(\Sigma\nu|_{\widetilde C})
       =\widetilde\Lambda(\Sigma)\nu|_{\widetilde N_\Sigma}
 \quad(a\in NE,\ \nu\in\Lin(\widetilde N/N)).              \label{u-spin6_prime_three_block_certificate-eq-4}
\end{equation}
This is the upgrade of the \emph{same} $\Lambda$, after passing
to the actual finite period quotient. It does not replace the
physical determinant-one transpositions by formal order-two
symbols. In the $(2,1,1)$ row $W_\Sigma=1$, so there is no
regular relative-label phase to normalize separately.

For completeness, when the graph--field quotient is noncyclic,
BS \cite[Theorem~4.3]{A19} gives extension of the values of $\Lambda$
on its transversal with the defining word in the kernel.
Here the transversal is all of $\Irr(C)$, as just checked.
When the quotient is cyclic, its invariant value extends over
that cyclic quotient, with the finite period scalar normalized
by a root. BS \cite[Proposition~4.5]{A19} supplies good relative lifts
in both cases. In $(2,1,1)$ the effective diagonal group is
$C_2$ and the graph--field quotient is cyclic; the relative
$C_2$ is central in its cyclic upper quotient. Both relative
labels therefore extend. The trivial relative label chosen
from this $\Lambda$ retains the two-primary square of the
physical singleton swap.

\begin{proposition}[Regular labels, all linear twists and regular blocks]\label{result-spin6_prime_three_block_certificate-68e48341bc}
On the family of regular blocks covering a retained lower block
define
\begin{equation}
 \widetilde\Omega\left(I^{\widetilde G}_{(\widetilde C,\Sigma_t)}
                                    (\eta)\right)
   =\operatorname{Ind}_{\widetilde N_{\Sigma_t}}^{\widetilde N}
                         \left(\widetilde\Lambda(\Sigma_t)\eta\right).
                                                               \label{u-spin6_prime_three_block_certificate-eq-5}
\end{equation}
This is a height-preserving bijection on the full regular covers
of the height-zero characters. It is equivariant under the
actual graph--field normalizers, preserves $\Z(\widetilde G)$
values, and commutes with \emph{all} characters of
$\widetilde G/G$. Its values satisfy
\begin{equation}
 \bl(\widetilde\Omega(\widetilde\chi))^{\widetilde G}
                    =\bl(\widetilde\chi).                    \label{u-spin6_prime_three_block_certificate-eq-6}
\end{equation}
\end{proposition}
\begin{proof}
Source retention proves completeness of the global labels.
Rossi Lemma~3.5 supplies their actual global series and
equivariance. Ordinary Clifford theory with $\widetilde\Lambda$
supplies the local labels with exactly the same source orbits.
Their degree three-parts are
\begin{equation}
 \widetilde\chi(1)_3
  =|\widetilde G:\widetilde N_{\Sigma_t}|_3
                            \Sigma_t(1)_3\eta(1)_3,
 \quad
 \widetilde\Omega(\widetilde\chi)(1)_3
  =|\widetilde N:\widetilde N_{\Sigma_t}|_3
                            \Sigma_t(1)_3\eta(1)_3.          \label{u-spin6_prime_three_block_certificate-eq-7}
\end{equation}
The first identity is Rossi Lemma~3.6; the second is ordinary
induction. The normalizer block and the global block have the
same defect, proving equality of heights. Regular restriction
to $G$ and $N$ also preserves heights: their orbit degree
ratios divide four, while the three-part of the determinant
quotient is represented by the central scalar group. Its
defect and group-order shifts cancel in the height formula.

The source block $\widetilde c$ has central defect
$\widetilde Q$ and $\C_{\widetilde G}(\widetilde Q)
=\widetilde C$. Navarro Corollary~9.21 gives the unique
normalizer block over $\widetilde c$. The regular connected
dual-centralizer Levi is a product of the exact $GL_2$ factors
or tori considered above. Global and local BR on that actual
Levi transport its canonical source Brauer pairs and identify
this normalizer block with the block inducing the given
$\widetilde B$. This proves \eqref{u-spin6_prime_three_block_certificate-eq-6} at three; it does not use the
$\ell\ge5$ block conclusion in BS \cite[Theorem~5.2]{A19}.
Equivalently one may read this off directly from the small
factor core/quotient blocks. The choice of an extension map
does not change this block argument: every local label in
\eqref{u-spin6_prime_three_block_certificate-eq-5} lies over the same ordinary source block. Relative-label
renormalization cannot move such a label to a second block
over that source.

Rossi Corollary~3.3 identifies the relative groups compatibly
with central dual multiplication, and Lemma~3.7 gives
\begin{equation}
 I_{(\widetilde C,\Sigma_t\nu)}^{\widetilde G}(\eta)
       =I_{(\widetilde C,\Sigma_t)}^{\widetilde G}(\eta)\nu
       \quad(\nu\in\Lin(\widetilde G/G)),                    \label{u-spin6_prime_three_block_certificate-eq-8}
\end{equation}
with the \emph{same} relative label. Together with \eqref{u-spin6_prime_three_block_certificate-eq-4} this
proves full linear covariance in \eqref{u-spin6_prime_three_block_certificate-eq-5}, including two-primary
characters. Automorphism covariance follows from \eqref{u-spin6_prime_three_block_certificate-eq-4} and
Rossi Lemma~3.5. Central values agree because both Lusztig
induction and ordinary induction retain the source value on
$\Z(\widetilde G)$. Thus the map has the full regular data;
no global degree-prime-to-three theorem is being substituted
for a height-zero block map.
\end{proof}

\begin{lemma}[An extendible character in every retained lower block]\label{result-spin6_prime_three_block_certificate-368778ab7f}
Every lower block in \eqref{u-spin6_prime_three_block_certificate-eq-1} is diagonal-stable and contains a
character extending to $\widetilde G$. The central row has
the same property.
\end{lemma}
\begin{proof}
Let $c$ be its canonical $C$ block, of defect $Q$. Since
$\widetilde C=C\Z(\widetilde C)$, it fixes $(Q,c)$.
Surjectivity of its determinant gives $\widetilde G=G\widetilde C$.
The global block determined by this maximal Brauer pair is
therefore diagonal-stable. Its normalizer block $b$ is also
$\widetilde N$-stable. In the central row the trivial global
character gives the required extension certificate.

For the other rows choose a nontrivial three-root $z$.
In an unfolded two-packet row tag one scalar packet by
$z,z^{-1}$ and leave the other packet untagged. Its odd-tag
multisets differ, so scalar multiplication by $-1$ cannot
exchange them, even after connected Weyl compensation.
In the folded two-packet row tag one original rational
degree-two cycle by $z,z^{-1}$ and leave the second cycle
untagged. The opposite scalar packets then have tag multisets
$\{z,1\}$ and $\{z^{-1},1\}$, which differ. This is the
Frobenius-stable version of the construction; tagging just
one geometric packet in the folded row would not be rational.

In the four-singleton row tag two adjacent indexed eigenvalues
by $z,z^{-1}$ and leave the other two untagged. No nonidentity
rotation of $\mathbb Z/4$ preserves this pattern. In a
two-degree-two-cycle row put $z,z^{-1}$ on one rational cycle
and leave the other untagged; a translation either moves the
tag support or exchanges $z,z^{-1}$. In $(2,1,1)$ put those
two tags on the singleton eigenvalues and leave the cuspidal
two-cycle untagged. A quadratic scalar exchanges the two
different singleton tags and a fourth-order scalar moves the
tag support. All these tags have total product one and are
rational with the signed Frobenius.

Each resulting regular character belongs to its prescribed
regular block by source retention. The original $\ell'$ spectrum
shows that any scalar stabilizer has order dividing two or
four. The preceding comparisons exclude every such
nonidentity scalar already on the decorated eigenvalue
multiset; there is no remaining unipotent-label compensation.
Thus its regular determinant selftwist group is trivial.
Cyclic-quotient Clifford theory gives an irreducible restriction
to $G$. This restriction belongs to the prescribed lower block,
since that block is diagonal-stable, and the regular character
itself is its extension to $\widetilde G$. Formula \eqref{u-spin6_prime_three_block_certificate-eq-5} also
gives the same conclusion from the actual local source labels:
its full linear covariance identifies global and local
selftwists, rather than imposing an independently normalized
regular map.
\end{proof}

\begin{lemma}[A full-inertia block equation from the covering certificate]\label{result-spin6_prime_three_block_certificate-1471862787}
Let $B$ be a retained lower block, $b$ its $N$ correspondent,
and let matched constituents $\chi\in\Irr_0(B)$ and
$\psi\in\Irr_0(b)$ lie under
$\widetilde\chi$ and $\widetilde\psi=widetilde\Omega
(\widetilde\chi)$. Suppose their matched regular inertias are
$J=\widetilde G_\chi=G\widetilde N_\psi$.
Let $\chi_0,\psi_0$ be their Clifford correspondents on
$J$ and $\N_J(Q)=\widetilde N_\psi$. Then
\begin{equation}
                           \bl(\psi_0)^J=\bl(\chi_0).       \label{u-spin6_prime_three_block_certificate-eq-9}
\end{equation}
Every lower-intermediate restriction satisfies the same block
induction identity.
\end{lemma}
\begin{proof}
First, if $G\lhd X$ with abelian quotient and $B$ contains a
character extending to $X$, every block of an intermediate
$G\le U\le X$ covering $B$ is $X$-invariant. Indeed block
covering supplies a character above that chosen character
in every cover. Gallagher's theorem writes it as the
restriction of its extension times a linear character of
$U/G$. The latter extends to $X/G$, making that character,
and therefore its block, $X$-invariant. A fixed $X$ block
consequently covers at most one such $U$ block: block Clifford
theory makes the covered blocks one $X$-orbit. Apply this
with $X=\widetilde G$ and the preceding extension certificate.

Now apply the prime-free BS lemma \cite[Lemma~2.3]{A19} with
\begin{equation}
 X=G,\quad \widetilde X=\widetilde G,\quad M=N,\quad
 \widetilde M=\widetilde N,\quad
 \widehat M=\N_J(Q),\quad \widehat X=J.                    \label{u-spin6_prime_three_block_certificate-eq-10}
\end{equation}
All its group hypotheses hold. The characteristic toral base
gives $\N_G(D)\le N$ and
$N\N_{\widetilde G}(D)\le\widetilde N$.
Equation \eqref{u-spin6_prime_three_block_certificate-eq-2} identifies their regular quotients, and matched
inertias give $G\widehat M=J$. The block $b$ is
$\widetilde N$-invariant by its canonical source Brauer pair,
so $\widehat M\le\widetilde N_b$. The actual block
$\widehat b=\bl(\psi_0)$ covers $b$ and lies under
$\widetilde b=\bl(\widetilde\psi)$. Its induced block
$\widehat b^J$ therefore covers $B$ and lies under
$\widetilde B=\widetilde b^{\widetilde G}
=\bl(\widetilde\chi)$, by part (i) of that lemma and \eqref{u-spin6_prime_three_block_certificate-eq-6}.
The actual block $\bl(\chi_0)$ has the same two properties.
Covering-block uniqueness proves \eqref{u-spin6_prime_three_block_certificate-eq-9}. No invariance claim
about the local intermediate covers is required.

Both Clifford correspondents extend their lower characters,
since the regular quotients are cyclic. Ruhstorfer's
\cite[Lemma~2.2]{Ruh20}, whose precise premise is \eqref{u-spin6_prime_three_block_certificate-eq-9}, now
gives every identity at $G\le U\le J$. This verifies the
block condition on every intermediate group, rather than
assuming it from equality at $\widetilde G$ alone.
\end{proof}

\paragraph{Matching good origins, including effective $C_4$.}
Global and local good origins are supplied by the primary
theorems above. The local construction is on every normalizer
character, so it applies also to height-zero characters of
positive three-degree. Work simultaneously in a regular
character/linear orbit of \eqref{u-spin6_prime_three_block_certificate-eq-5}. Let
$\Delta=\widetilde G/G\Z(\widetilde G)$, a cyclic group
of order dividing four. Full linear covariance identifies
the orbit sizes and therefore the diagonal stabilizers;
each is the unique subgroup of its given order in $\Delta$.
Automorphism and linear covariance identify the projection
stabilizer $E_*$ of the regular/linear orbit.

At a good global or local origin the pure graph--field
stabilizer is precisely this full projection stabilizer,
by its stipulated stabilizer decomposition. Thus the two
origins have the same full stabilizer
$\Delta_\chi E_*$. This argument is valid when inversion
acts nontrivially on $C_4$: it uses the uniqueness of its
subgroups and the split stabilizers, and does not assert
that the entire diagonal--graph group is abelian. Pair
these origins, then transport the pair by the same diagonal
elements. Stabilizer equality makes this well defined and
equivariant. All chosen points remain in the prescribed
blocks, because these blocks are diagonal-stable.

For an actual upper element $m$ fixing both selected
constituents, cyclic Clifford theory supplies
$\nu_m\in\Lin(\widetilde G/G)$ such that
\begin{equation}
 \widetilde\chi^m=\widetilde\chi\nu_m,
 \qquad
 \widetilde\psi^m=\widetilde\psi\nu_m|_{\widetilde N}.     \label{u-spin6_prime_three_block_certificate-eq-11}
\end{equation}
The second identity follows from \eqref{u-spin6_prime_three_block_certificate-eq-4}--\eqref{u-spin6_prime_three_block_certificate-eq-8}, not from an
independent choice of an extension ratio. Restricting the
same $\nu_m$ to the matched inertias gives the identical
semiratio on $\chi_0,\psi_0$. Central values agree by \eqref{u-spin6_prime_three_block_certificate-eq-5}.
This verifies conditions (i)--(iv) of Ruhstorfer's
\cite[Theorem~2.1]{Ruh20}; \eqref{u-spin6_prime_three_block_certificate-eq-9} and its lower-intermediate version
verify condition (v). Its graph--field quotient is abelian
in type $A_3$, which is the precise quotient needed by its
proof. The full outer quotient is allowed to be dihedral.

\begin{theorem}[The quasi-isolated Spin-six input at three]\label{result-spin6_prime_three_block_certificate-294a8325de}
Every quasi-isolated three-block of the group
\[
                 \Spin_6^\epsilon(q)\simeq\SL_4^\epsilon(q),
\]
where $q$ is odd and
$3\nmid q$, has a full block character-triple correspondence
at its characteristic toral base. It can be constructed with
full determinant-linear covariance and the actual
defining-Frobenius words. The noncyclic cases use the regular
map \eqref{u-spin6_prime_three_block_certificate-eq-5}, including the central row and all rows in \eqref{u-spin6_prime_three_block_certificate-eq-1}.
\end{theorem}
\begin{proof}
For the noncyclic rows apply the five verified conditions of
Ruhstorfer's finite character-triple theorem just described.
It gives full $\ge_b$ after dividing by the common central
kernel $Z\le\Z(G)$, of order dividing four. Inflate its
associated projective representations to the actual upper
groups. Their matrices on $Z$ are the identity. For every
intermediate group $U$, the normal three-prime kernel corner
$\mathcal O U e_Z\simeq\mathcal O(U/Z)$ transports its blocks
and Brauer pairs, exactly as in the finite-kernel argument of
Section~\ref{construction-proper_spin_levi_block_lift}. Thus the full
block identities inflate as well. Butterfly is then used only
between upper groups inducing the same action on the same
base $G$, not between the different bases $G$ and $G/Z$.
The selected
regular map is \eqref{u-spin6_prime_three_block_certificate-eq-5}, so the coherent regular-cover construction
and conditional extension statements are retained. The
remaining rank-zero and rank-one rows use the full
cyclic-defect iAM theorem (defect zero included), followed by
Butterfly to the actual upper action; no decorated
$\ge_c$-only map is substituted for that theorem.
\end{proof}

\paragraph{Non-quasi-isolated blocks and the finite lift dependency.}
An arbitrary non-quasi-isolated $A_3$ block has a proper rational
Levi containing its full dual centralizer. The direct global
and local BR correspondence has no $\ell\ge5$ restriction
for this datum. Its proper ordinary-$D_3$ vector Levi is
assembled from the original determinant-root $GL/GU$ packets,
toral factors and at most $D_2=A_1^2$; the factor proof in
Section~\ref{construction-determinant_cover_block_assembly} and the
full cyclic $A_1$ input supply these factors. Consequently the
finite lift in Section~\ref{construction-proper_spin_levi_block_lift},
including its coherent regular map, supplies the three
premises of Ruhstorfer Theorem~2.12 on that proper Levi.
With the actual BR upper stabilizers this reduces an arbitrary
$A_3$ block to the theorem above or to those proper factors.
This last reduction is a dependency on the already stated
finite lift and BR upper-group hypotheses, rather than an
invocation of Ruhstorfer's all-subgraph reduction with its
$\ell\ge5$ hypothesis. It introduces no new all-block
$SL_4$ theorem as an input.

\endgroup

\subsection{Global retention, degrees, and equivariance}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname Bl\endcsname
\renewcommand{\Bl}{\operatorname{Bl}}
\else
\newcommand{\Bl}{\operatorname{Bl}}
\fi

\begin{proposition}[Global retention, degrees, and equivariance]\label{result-natural_d4_2_intrinsic_Q_auxiliary-b9b82d5d4d}
\label{u-natural_d4_2_intrinsic_Q_auxiliary-bijection}
There is a $(N\rtimes\Gamma)$-equivariant bijection
\begin{equation}
 \Omega:\Irr_0(B_0(S))\longrightarrow\Irr_0(b),
 \qquad \chi_{\theta,\eta}\longmapsto\psi_{\theta,\eta},
 \label{u-natural_d4_2_intrinsic_Q_auxiliary-eq-8}
\end{equation}
using \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-6}--\eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-7}, for exactly the labels with
$[W(D_4):W_\theta]_3\eta(1)_3=1$.
\end{proposition}
\begin{proof}
Use the adjoint primal algebraic realization to apply connected-
center character theory. The simply connected-to-adjoint central
two-isogeny is a universal homeomorphism in characteristic two
and induces an isomorphism on finite points and on the finite
torus and normalizer in \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-2}. Deligne--Lusztig induction and its
characters are transported through this isogeny; equivalently its
universal-homeomorphism transport leaves the relevant etale
cohomology unchanged. The diagram action is transported by the
same pinned isogeny. Use the simply connected realization when
applying the block-retention theorem below. These two operations
do not change the physical finite group $S$ or the source $Q$.

The pair $(\mathbf T,1_Q)$ is a unipotent $2$-cuspidal pair,
and its block is the principal block: $1_S$ occurs with nonzero
coefficient in $R_{\mathbf T}^{\mathbf G}(1)$ and the source
torus is a Sylow $\Phi_2$-torus. The canonical source block of
$Q$ is its unique block and has all $81$ characters of $Q$.
For $\theta\in\Irr(Q)$ it defines the corresponding $2$-cuspidal
pair $(\mathbf T,\theta)$.

Rossi, \emph{Inductive local-global conditions and generalised
Harish--Chandra theory},
\href{https://doi.org/10.1017/fms.2025.10115}{Forum of Mathematics,
Sigma, DOI 10.1017/fms.2025.10115}, Lemmas 3.5 and 3.6 give the
global Jordan/BMM labels and the exact equations
\begin{equation}
 \chi_{\theta,\eta}(1)_3
    =|S:N_\theta|_3\eta(1)_3
    =|S:N|_3\psi_{\theta,\eta}(1)_3.                \label{u-natural_d4_2_intrinsic_Q_auxiliary-eq-9}
\end{equation}
Their printed hypotheses are Hypothesis 3.1 and connected center:
the derived algebraic group is simple, not $E_6,E_7,E_8$, and
$\ell\ne p$. Notation 2.3 imposes no $\ell\ge5$ condition.
Neither lemma assumes Hypothesis 2.4. They therefore apply here
with the adjoint algebraic $D_4$, $q=2$, and $\ell=3$.
Lemma 3.5 gives full diagram equivariance of the global labels.
The local labels have that same action by Proposition \ref{u-natural_d4_2_intrinsic_Q_auxiliary-source}.

For exhaustion use Ruhstorfer--Schaeffer Fry,
\href{https://arxiv.org/abs/2602.14902}{\emph{Galois automorphisms
and blocks covering unipotent blocks}}, \cite[Definition~7.7, Theorem~7.16, and Lemma~7.17]{RSF}. Apply them to the simply connected algebraic
$D_4$ and $\widehat{\mathbf G}=\mathbf G$, so the disconnected
quotient is $1$ and its cyclic $\{p,\ell\}'$ hypothesis holds.
The prime $3$ is good for $D_4$, does not divide its finite center,
and this group is ordinary $D_4$, not rational ${}^3D_4$.
The ramification condition $\widehat G[B]=\widehat G$ is automatic.
These statements do not require the finite points to be the
finite universal cover. The later exclusion of ordinary $D_4$
in that paper's applications is not a hypothesis of these three
statements.

The retention lemma gives exactly all height-zero characters of
$B_0(S)$ in the generalized source series for the $81$ characters
of the unchanged source block. Its proof also puts the constituents
obtained by twisting this toral source by the corresponding
central $3$-power characters in the principal block. Hence the
global labels of $3'$-degree are exactly those with the condition
in \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-8}. The local labels satisfying the same condition are exactly
$\Irr_{3'}(N)=\Irr_0(b)$ by \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-4} and \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-7}. Equation \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-9}, with
$|S:N|_3=1$, proves height equality, and gives \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-8}.
\end{proof}

\paragraph{A numerical check, not the proof of \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-8}.}
In four independent coordinates over $\mathbb F_3$, the $W(D_4)$
orbits on $\Irr(Q)$ have the following data:
\begin{equation}
\begin{array}{c|rrrrrr}
\text{number of nonzero coordinates}&0&1&2&3&4_+&4_-\\\hline
\text{orbit size}&1&8&24&32&8&8\\
\text{stabilizer}&W(D_4)&S_4&C_2^3&S_3&S_4&S_4\\
\text{contributing }3'\text{ labels}&6&3&0&3&3&3
\end{array}                                                   \label{u-natural_d4_2_intrinsic_Q_auxiliary-eq-10}
\end{equation}
The two last orbits are the two sign parities. In the zero orbit
the six degrees are $1,1,2,4,4,8$. Thus \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-8} has $18$ labels,
consistent with the natural-group block distribution in
Table~\ref{tab:natural-d4-2-block-distribution}. Triality is allowed to permute the nonzero
toral orbits; it is not silently required to preserve the coordinate
count in this vector model.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$\ell$&maximum defect&$k$&$k_0$&other defect-$1$ blocks&defect-$0$ blocks\\
\midrule
$3$&$5$&$42$&$18$&$3$&$2$\\
$5$&$2$&$16$&$16$&$3$&$22$\\
$7$&$1$&$7$&$7$&$0$&$46$\\
\bottomrule
\end{tabular}
\caption{The natural $\Omega_8^+(2)$ factor. Each row has exactly
one block of maximum defect; $k$ and $k_0$ refer to that block.
Every remaining block has defect zero or one.}
\label{tab:natural-d4-2-block-distribution}
\end{table}
The table uses the ordinary table \texttt{O8+(2)} in
\cite{CTblLib}; its group order is $174182400=2^{12}3^55^27$.
For completeness, the following exact calculation reproduces
its block and height data in GAP~4.16.0 with CTblLib~1.3.11:
\begin{verbatim}
LoadPackage("ctbllib");;
ct := CharacterTable("O8+(2)");;
pb := fail;; b := 0;;
Assert(0, Sum(Irr(ct), x -> x[1]^2) = Size(ct));
for ell in [3, 5, 7] do
  pb := PrimeBlocks(ct, ell);;
  Print(ell, ": defects ", pb.defect, "\n");
  for b in [1..Length(pb.defect)] do
    rows := Filtered([1..Length(Irr(ct))],
                    i -> pb.block[i] = b);;
    Print(b, ": k = ", Length(rows), ", k0 = ",
          Number(rows, i -> pb.height[i] = 0), "\n");
  od;
od;
\end{verbatim}
The direct character construction above supplies the principal
$3$-block bijection. This calculation supplies the remaining
block-distribution assertions for this physical auxiliary factor.

\begin{theorem}[Full block triples at $\N_S(Q)$]\label{result-natural_d4_2_intrinsic_Q_auxiliary-f09028303a}\label{u-natural_d4_2_intrinsic_Q_auxiliary-full}
For every matched pair $\chi,\psi=\Omega(\chi)$ in \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-8}, with
$A=(S\rtimes\Gamma)_\chi$ and $H=\N_A(Q)$, there is a full
block-isomorphic character-triple relation
\begin{equation}
 (A,S,\chi)\ge_b(H,N,\psi).                         \label{u-natural_d4_2_intrinsic_Q_auxiliary-eq-11}
\end{equation}
In particular its character correspondence satisfies block induction
at every $S\le J\le A$, with local subgroup $J\cap H=\N_J(Q)$.
The statement restricts to every inherited diagram subgroup.
\end{theorem}
\begin{proof}
In the simultaneous model $\Gamma$ fixes $Q$. Equivariance of
\eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-8} gives $\Gamma_\chi=\Gamma_\psi$, so
\begin{equation}
 A=S\rtimes\Gamma_\chi,
 \qquad H=N\rtimes\Gamma_\chi,
 \qquad A=SH,\quad S\cap H=N.                       \label{u-natural_d4_2_intrinsic_Q_auxiliary-eq-12}
\end{equation}
Also $\C_A(S)=1$ because $S$ is centerless and the diagram
action is faithful. Since $Q$ is characteristic in $P$,
$\C_A(P)\le H$. These verify the centralizer and local-subgroup
requirements for block triples.

Both characters extend to their actual inertia groups in \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-12}.
Indeed the two inertia quotients are the same subgroup of $S_3$,
hence are $1,C_2,C_3$ or $S_3$. Each has trivial complex Schur
multiplier; the Clifford obstruction for an invariant irreducible
character vanishes. This proves genuine extensions, after the
explicit equivariant source bijection \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-8} has been established.
These local extensions retain the prescribed source extension:
restrict an extended module to its $\theta$-isotypic component
and the stabilizer $H_\theta$. Formula \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-6} already extends
$\theta$ to $H_\theta$ by $1$ on its honest complement.
Tensoring that component by the inverse of this linear extension
gives the corresponding genuine relative-$\eta$ module. Thus
the assertion holds for every label in \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-7} with the same $\Lambda$;
it does not replace the canonical source by a new character.

Apply the finite group-theoretic construction in the proof of
Ruhstorfer,
\href{https://arxiv.org/abs/2010.04499}{\emph{Jordan decomposition
for the Alperin--McKay conjecture}}, Theorem 2.1, with
$\widetilde G=S$, companion group $\Gamma$, and $M=N$.
This is use of its proof under its verified finite premises,
not substitution of $S$ for a finite universal cover in the theorem's
algebraic scope. Explicitly, (i) and (ii) are the two extension
statements, with trivial diagonal factorization; (iii) is \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-12};
(iv) has identical central scalar $1$ and matching twist $1$;
and (v) has the sole inner intermediate subgroup $S$, with
$b^S=B_0(S)$ from \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-4}. These are all of its five premises.

Use the full finite outer correction of
Section~\ref{sec:finite}, whose two ramification corners
are proved independently in
Section~\ref{sec:finite}.
Its additional normalizer hypotheses hold here with the common
defect $D=P$. Indeed $Q$ is characteristic in $P$, so
$\N_S(P)\le N$. The invariant local principal block $b$ has
defect $P$; conjugacy of its defect groups inside $N$ gives
\[
 H=N\N_H(P)=N\N_A(P).
\]
The last equality follows because every element of $\N_A(P)$
normalizes its characteristic subgroup $Q$ and therefore lies
in $H$. The base centralizer is $\C_A(S)=1$, so the two genuine
extensions have the same scalar matrices on its whole centralizer.
Take the initial normal intermediate group to be $S$; its only
initial block equation is the already proved $b^S=B_0(S)$.
The quotient $A/S\le S_3$ is solvable and its derived subgroup
has order dividing three. The finite correction at $\ell=3$
therefore extends the Hall-$3'$ ratio through the abelianization,
while its global and local Murai ramification equations both
apply. It obtains the block equations at every intermediate
group, including intermediates with quotient $C_3$ or $S_3$.
Its final LocalRep Proposition~4.4 step includes every irreducible
quotient character, so no relative-$\eta$ label from \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-7} is
removed. The full Butterfly theorem gives \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-11} for this actual
upper group. Genuine extension alone was not used to infer any
of these outer block equations.

Thus there are associated projective representations whose
character correspondences $\sigma_J$ satisfy, for every
$S\le J\le A$ and $\rho\in\Irr(J\mid\chi)$,
\begin{equation}
 \Bl(\rho)=\Bl(\sigma_J(\rho))^J,
 \qquad \sigma_J(\rho)\in\Irr(\N_J(Q)\mid\psi).     \label{u-natural_d4_2_intrinsic_Q_auxiliary-eq-13}
\end{equation}
This is the complete block equation, rather than a conclusion
from extension existence alone. Restriction gives the same result
for any inherited subgroup of $\Gamma$.
\end{proof}

\paragraph{Use as a proper-Levi factor, including all linear grading.}
The map has all source characters and all relative labels by
\eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-6}--\eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-9}. On a finite central direct product $S\times Z$ its
extension is $\chi\otimes\zeta\mapsto\Omega(\chi)\otimes\zeta$
for every $\zeta\in\Irr(Z)$, with the same block equations on
all intermediate central products. It commutes with every quotient
linear twist. There are no auxiliary source characters or diagonal
tags to erase on $S$ itself. For an actual inherited upper group,
the kernel of its action on $S$ centralizes $S$ and belongs to
the full $Q$-normalizer; the actual automorphism image is a
subgroup of $S\rtimes S_3$. The full-relation Butterfly theorem
(\cite[Theorem~1.10]{Ruh20}) transports \eqref{u-natural_d4_2_intrinsic_Q_auxiliary-eq-11} to this actual upper
group with the centralizer kernel retained. It is the same full
relation used in the tensor/product and covering-block transfer of
Section~\ref{construction-proper_spin_levi_block_lift}; no weak quotient
descent assertion is invoked.

\paragraph{Other blocks and primes.}
Table~\ref{tab:natural-d4-2-block-distribution} shows that at $3$
every other nonzero defect has order $3$ and is cyclic. For those
blocks the intrinsic subgroup is $Q_D=D$, so the existing
cyclic-defect full block theorem already has local subgroup
$\N_S(D)=\N_S(Q_D)$. At $5$, $P=C_5^2$ is abelian, so
$Q_D=P$ for the full-defect block and its existing full-normalizer
map is already at $\N_S(Q_D)$. Every other nonzero defect at
$5$, and every nonzero defect at $7$, is cyclic. A defect-zero
factor uses the identity map. For the full-defect five-block (the principal block),
\cite[Theorem~9.1 and Section~10.3]{TangFurther} gives the natural-group
block comparison at the actual normalizer. The cyclic cases use
\cite[Theorem~6.6 in the preprint]{KS16} on the universal cover in
the trivial central sector; the normalizer identification is the one
in Section~\ref{construction-d4_2_exceptional_cover}. Only the full-defect $3$-block
needed the new construction above. This establishes the required
natural-factor auxiliary input at the intrinsic subgroup, and
makes no new assertion about the exceptional universal cover.

\endgroup

\subsection{Scalar tags in every residual rank}\label{construction-folded_order_four_one_colour_central_gluing}

\begingroup

\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi

\paragraph{Hypotheses.}
Let $q=p^f$ be odd, $\ell\ne p$ odd, and
$d=\operatorname{ord}_\ell(q)$ equal to $\delta$ or $2\delta$,
with $\delta$ odd and $\nu=1$ or $-1$, respectively.
Assume $q\equiv\nu\pmod4$.  The connected folded
dual group is
$D_{r+\delta w_O}^{\epsilon_O}(q^2)\cdot
GL_{t+2\delta w_A}^{-\nu}(q)$, with precisely one
positive $w_O,w_A$; call it $w$.
The moving factor has rank $2\delta w$, positive
orthogonal form, and $\delta w$ core roots.
Its perpendicular canonical character is quadratic
in the orthogonal colour and trivial in the quarter
colour.  The residual primal group $G_O=\Spin(U)^F$
has rank $R=2r+t\ge1$, with its actual canonical
defect-zero character $\rho_O$.  Ambient rank is
$n=R+2\delta w\ge5$.
No quasi-isolation of the residual block is assumed.

The actual folded residual label has
$F(\widehat s_O)=-\widehat s_O$, so rational
$SO\to PSO$ duality gives $\rho_O(k_O)=-1$.
This is a condition on the specified rational
row, not every defect-zero character.
The empty residual is the separate pure case.
Two active paired colours require the additional
source-inertia construction indicated at the end.

\begin{lemma}[Scalar tags in every residual rank]\label{result-folded_order_four_one_colour_central_gluing-b4d883ab84}
Put
\[
 Z_i^{\rm scal}=\pi_i^{-1}(\{I,-I\}),\qquad
 h_i:Z_i^{\rm scal}\to C_2,\quad
 \ker h_i=\langle k_i\rangle .
\]
This is the ordinary Spin centre in rank at least two.
For $R=1$ it is the distinguished $\mu_4$ in the
connected torus $\Spin_2$, rather than its whole centre.
The actual factor tag domain and ambient effective
diagonal group are
\begin{equation}
 D_i=Z_i^{\rm scal}/(F-1)Z_i^{\rm scal},\qquad
 S_D=\ker(\bar h_A+\bar h_O),\qquad
 \Delta_G=S_D/\langle([k_A],[k_O])\rangle .                \label{u-folded_order_four_one_colour_central_gluing-eq-1}
\end{equation}
Here $D_A=C_2^2$.  For even $R$, $D_O=C_2^2$ in
split type and $C_2$ in twisted type.
For odd $R$, $Z_O^{\rm scal}=\langle\omega_O\rangle=C_4$,
$\omega_O^2=k_O$, and $F(\omega_O)=\omega_O^{\epsilon q}$.
Thus $D_O=C_4$ if $\epsilon q\equiv1\pmod4$ and
$D_O=C_2$ otherwise; $\Delta_G$ is respectively
cyclic of order four or two.
\end{lemma}
\begin{proof}
The inverse image of an ambient scalar consists of
factor scalars having equal half bits:
$K_Z=\ker(h_A+h_O)$.  Frobenius fixes those bits,
so its differences have half bit zero and give
exactly $S_D$ on coinvariants.  The product kernel
is the common vector pair, proving \eqref{u-folded_order_four_one_colour_central_gluing-eq-1}.
Toral Lang realizes each representative
$(z_A,z_O)\in K_Z$, and an inverse Lang solution
in the connected regular centre makes its product
rational.  These representatives centralize the
source.  The common vector pair already has
ambient Lang value one and is represented in $L$.

For $D_O=C_4$, the class of $(a,\omega_O)$,
where $\bar h_A(a)=1$, has square $(0,k_O)$.
Modulo the common vector this is $(k_A,0)\ne0$.
Hence the order-four quotient is cyclic.
For $D_O=C_2$, $[k_O]=0$ and the quotient is $C_2$.
\end{proof}

\begin{lemma}[Faithful vector central character gives cyclic inertia]\label{result-folded_order_four_one_colour_central_gluing-b2b4979b44}
For ordinary $D_n$ or $\,{}^2D_n$, $n\ge5$,
the graph--field inertia of a central character
with $k=-1$ is cyclic.  With graph supported on
$U$, it acts trivially on both tag groups in \eqref{u-folded_order_four_one_colour_central_gluing-eq-1}.
\end{lemma}
\begin{proof}
For even $n$ in split type, graph sends the rational
volume to its product with $k$, while fields fix
it; graph--field products are excluded.  Only
the cyclic field group remains.
In twisted type graph--field is cyclic of outer
order $2f$, generated by $F_p$, with
$\gamma=F_p^{-f}$ modulo inner automorphisms;
the residual coinvariant is $C_2$.

For odd $n$ and rational centre $C_4$,
the character sends $\omega$ to $\pm i$.
Its inertia is the kernel of the sign action.
The complete table, with outer orders, is
\begin{equation}
\begin{array}{c|c|c|c}
\text{form}&\Z(G)&\text{arithmetic}&\text{central inertia}\\ \hline
D_n&C_4&p\equiv1\ \eqref{u-folded_order_four_one_colour_central_gluing-eq-4}&\langle F_p\rangle=C_f\\
D_n&C_4&p\equiv3\ \eqref{u-folded_order_four_one_colour_central_gluing-eq-4},\, f\ {\rm even}
 &\langle\gamma F_p\rangle=C_f\\
D_n&C_2&p\equiv3\ \eqref{u-folded_order_four_one_colour_central_gluing-eq-4},\, f\ {\rm odd}
 &\langle\gamma,F_p\rangle=C_{2f}\\
{}^2D_n&C_4&p\equiv3\ \eqref{u-folded_order_four_one_colour_central_gluing-eq-4},\, f\ {\rm odd}
 &\langle F_p^2\rangle=C_f\\
{}^2D_n&C_2&\epsilon q\equiv-1\ \eqref{u-folded_order_four_one_colour_central_gluing-eq-4}
 &\langle F_p\rangle=C_{2f}.
\end{array}                                                    \label{u-folded_order_four_one_colour_central_gluing-eq-2}
\end{equation}
In the second row graph and field invert $\omega$,
and their product has order $f$ since $f$ is even.
In the third row $C_2\times C_f$ is cyclic since
$f$ is odd.  In the fourth precisely even powers
fix $\omega$.
Moving rank is even, so the residual and ambient
odd-rank scalar Frobenius exponents agree.
Every $C_4$-row generator acts on $\omega_O$
with exponent one modulo four, cancelling
graph/field inversions as needed.
For $D_O=C_2$ its action is automatically trivial.
The moving tags are fixed by fields and by
the residual-supported graph.  Inner corrections
fix scalar tags.  Each actual character or block
inertia is a subgroup of this cyclic group.
\end{proof}

\begin{lemma}[Quarter source on the actual moving frame]\label{result-folded_order_four_one_colour_central_gluing-4e78afea37}
Put $q_0=q^\delta$.  In both colours
$\kappa=(-1)^{(q_0+\nu)/2}=-1$ and
$a=(-1)^{(q_0-\nu)/2}=1$.
The two moving parity sources have degree
$(q_0-\nu)^w/2$ and vector scalar $-1$.
The quarter source and all retained odd twists
have genuine full frame--field extensions with
the literal word $R\widehat F_p^f=1$.
\end{lemma}
\begin{proof}
Transport the frame of
Section~\ref{construction-folded_odd_cycle_source_extension}
and its $\delta=1$ note by the following
$F_p$-fixed signed coordinate change.
For $\nu=1$ invert the odd-indexed coordinates
in each full $2\delta$-cycle; for $\nu=-1$
make no change.  In the first case it
maps the positive shift to the uniformly
negative shift.  The core and perpendicular
roots become $(-1)^j(e_j+e_{j+\delta})$
and $(-1)^j(e_j-e_{j+\delta})$; retain these
transported pinnings.  In the second case
the quarter and orthogonal root frames
already agree.  It transports Frobenius,
its actual $R$, every generator and every
word; the moving form is still positive.
The source now has
$e_{j+\delta}|_S=-e_j|_S$, with the
original quarter scalar Frobenius $-\nu q$.

On the physical subgroup
$H=L_{A,0}\langle r_i,b_i,\mathfrak S_w\rangle$
before even Lang induction, tensor its module
with the inverse quadratic perpendicular
character $\zeta$.  Give $\zeta$ value one
on the cores, every frame generator and the
field tag.  The quadratic torus character
is invariant under all rotations, inversions,
permutations and odd field powers.  Its value
on each rational perpendicular minus is $a=1$.
It therefore kills every Tits square and core
loop in the literal frame presentation.
It also has value one on $R\widehat F_p^f$.
This defines an actual one-dimensional
frame--field module, with trivial perpendicular
character after tensoring.

Induce across the full moving even Lang
fibre $C_2^{w-1}$.  Its distinct exceptional
choices prove irreducibility and exact
source restriction, with strict induction
grading.  Field stability of $H$ gives
the genuine full upper module.
No linear extension of $\zeta$ to the entire
Lang-enlarged normalizer is asserted:
individual Lang lifts can require order-four
choices.  The vector scalar is $\kappa a=-1$
or $\kappa\cdot1=-1$, respectively.
Odd twists kill all two-primary loops, so
the same strict torus induction works on
their actual combined stabilizers.
\end{proof}

\begin{lemma}[Exact mixed source orbit]\label{result-folded_order_four_one_colour_central_gluing-618113e618}
In either colour the moving SOURCE stabilizer is
$H_A=\langle[c_\beta]\rangle<C_2^2$, where
$c_\beta=\prod_jz_{\beta,j}$,
$[k_A]\notin H_A$, and $\bar h_A(c_\beta)=1$.
For the actual $H_O\le D_O$ stabilizing $\rho_O$,
the combined source orbit has size $|D_O:H_O|$
and stabilizer
\begin{equation}
 H_\lambda=\{([c_\beta]^{\bar h_O(x)},x)
                  \bmod\langle k_D\rangle:x\in H_O\}
                  \cong H_O .                           \label{u-folded_order_four_one_colour_central_gluing-eq-3}
\end{equation}
\end{lemma}
\begin{proof}
A $c_\beta$ Lang lift lies in the connected
perpendicular torus and centralizes the source.
A vector-boundary lift flips one exceptional
core choice and exchanges parity, whether
the perpendicular label is quadratic or trivial.
This proves the claim about $H_A$.
Its half-one element makes $S_D$ transitive on
$(D_A/H_A)\times(D_O/H_O)$.  The common vector
acts freely because its moving component is
outside $H_A$.  Actual sources are inductions
identified by this action.  Their stabilizer
is $S_D\cap(H_A\times H_O)$ modulo the common
vector, giving \eqref{u-folded_order_four_one_colour_central_gluing-eq-3}.  Its displayed map is
injective since no nontrivial common vector
lies in $H_A\times H_O$.  The argument includes
the cyclic residual $C_4$.
\end{proof}

\paragraph{Residual inputs and the common finite word.}
Use actual-character good origins of
\href{https://arxiv.org/html/2304.07373}{Sp\"ath II,
Theorem A} for $R\ge4$.
For $R=3$ use $SL_4(q)$ or $SU_4(q)$ and the
type-$A$ theorem; for $R=2$ use the rank-one
product or $SL_2(q^2)$ folding.
For $R=1$, scalar tags centralize the torus:
$H_O=D_O$, so \eqref{u-folded_order_four_one_colour_central_gluing-eq-3} gives one source orbit and
$H_\lambda=\Delta_G$.  Its actual canonical
quarter torus has order $q+\nu$ and
$\epsilon=-\nu$, hence scalar coinvariant
$C_2$.  No nonexistent rank-one antirational
$C_4$ quarter row is included.

By \eqref{u-folded_order_four_one_colour_central_gluing-eq-2} diagonal translates remain good.
Equation \eqref{u-folded_order_four_one_colour_central_gluing-eq-3} supplies a good inducing pair
in the prescribed source orbit.
Every companion in its orbit inertia fixes
the pair: residual goodness removes a
compensating diagonal move, while common
Lang compensation would flip moving parity.
Set $L_0=L_A G_O$, $N_0=N_A G_O$.
Every moving nonzero weight has multiplicity
two, so $\N_{O(V_A)}(Q)\subseteq SO(V_A)$.
The zero space is $U$.  Thus
$N=\N_G(Q)\subseteq(\mathbf G_A\mathbf G_O)^F$,
$N=N_0L$, and $N/N_0=L/L_0=C_2$,
moving the inducing pair.

For an actual companion lift $u$ of order
$h$ modulo $N$, one has $u^h=n_Ag_O\in N_0$,
unique up to $(k_A,k_O)$.
Factor intertwiners satisfy
$T_A^h=b_A\tau_A(n_A)$ and
$T_O^h=b_O\rho_O(g_O)$.
Since $u$ commutes with its power it either
fixes both factors or changes both by $k$.
The latter is impossible: $T_i$ commutes
with $T_i^h$, while its right side would
change by $-1$.  Normalize the powers
to the literal matrices; the descended
tensor obeys
\begin{equation}
 (T_A\otimes T_O)^h=
                     \tau_A(n_A)\otimes\rho_O(g_O).      \label{u-folded_order_four_one_colour_central_gluing-eq-4}
\end{equation}
It is a genuine module of $N_0\langle u\rangle$.
Induction to $N\langle u\rangle$ is irreducible
on $N$ and restricts to the canonical source
on $L$ by Mackey and $N=N_0L$.
This also handles the residual torus matrix
and each subgroup of the actual cyclic inertia.

\begin{proposition}[Pure quarter full block upgrade]\label{result-folded_order_four_one_colour_central_gluing-226131eb14}
The scope of this proposition is independent of the earlier
odd-$\delta$ and $q\equiv\nu\pmod4$ restrictions.
Let $p,\ell$ be distinct odd primes, $q=p^f$,
$\epsilon_A\in\{1,-1\}$, and
\[
 e=\operatorname{ord}_\ell(\epsilon_Aq)=2\delta,
 \qquad m=2\delta w\geq6,
\]
with arbitrary $\delta\geq1$ and $w\geq1$.
The full generic height-zero paired domain in
Section~\ref{construction-paired_moving_bridge_domain} has full
$\ge_b$ under its actual ordinary moving upper
action, all relative labels and all regular
quotient-linear characters.  Both congruences modulo four
and both occurring vector-central sectors are included.
\end{proposition}
\begin{proof}
That domain permits both signs $\epsilon_A$
and the antirational uniform $i$-packet;
its regular BR construction imposes no
vector-central value one hypothesis.
The pointwise-source and inverse-label
lemmas of Section~\ref{construction-paired_moving_regular_transfer}
prove $A(s)=A_{L^*}(s)=C_2$ and
$A(st)^F_\beta=C_2$ for every retained
relative unipotent label.  The finite
equality $u^{(\epsilon_Aq)^\delta}=u^{-1}$
uses the full actual cyclic coordinate, including
zero and nonprimitive retained odd labels.
Thus every generic constituent has
the source/block diagonal stabilizer.
Theorem \emph{Uniform source and the same full regular map}
of Section~\ref{construction-pure_paired_uniform_morita_source_primitive}
supplies the actual full ordinary source-inertia extension,
stable source transversal, and all-linear regular extension map
for this scope.  Its application of Cabanes--Sp\"ath,
arXiv:2410.20392v2, Proposition 2.3 reconstructs the
\emph{same} initial finite Morita map; canonical relative
label $1$ and all regular linear translates are retained.
It uses no combined or pure full-factor theorem.
Rossi's actual prime-free character map uses that same
adapted map and actual relative group for every $\eta$.
The regular BR/local Morita domain description identifies
these parameters; the primal source Brauer-pair argument
below supplies the integral block clause.
Its source Brauer pair gives the unique
normalizer covering block in the source
inertia, then Fong--Reynolds.

Each regular and block orbit has two
orientations, with one constituent in
each selected block.  The domain's
local-good-origin lemma therefore gives
split local inertia from global good
origins under the actual cyclic fields.
The natural moving graph and every graph--field product
are excluded by the actual pure-quarter component line:
the nonvector line $\langle\omega\rangle$ is sent to
$\langle z\omega\rangle$, whereas fields fix the split
four-group. This is the lemma \emph{The other central line
excludes the ordinary graph} in
Section~\ref{construction-paired_moving_regular_transfer} in the present
moving rank at least six. This argument does not require
the moving character to be faithful on the vector kernel.
Take all moving labels nonidentity
and equal, with primitive effective
orbit length $2\delta$.  The connected
type-$A$ centralizer is $GL_w(q^{2\delta})$.
Its unipotent character one gives height
zero by LTE and the source component
stabilizer, so extends to the full
regular block stabilizer.

Every intermediate block above the
specified lower block contains a linear
twist of that extension.  These twists
extend to the full abelian regular
quotient.  Gallagher makes all such
covering blocks invariant; a regular
block covers at most one over the
specified lower block.  First apply
\cite[Lemma~2.3]{A19} at the complete
regular character inertia: the local
induced Clifford block and global
Clifford block cover the same lower
block under the same regular block,
so uniqueness makes them equal.
Then \cite[Lemma~2.2]{Ruh20} gives
every lower intermediate equation.
This supplies clause (v) of Ruhstorfer
Theorem 2.1 beyond the existing
clauses (i)--(iv), giving full $\ge_b$.
\end{proof}

\paragraph{Separate small pure-factor inputs.}
The proposition just proved is a rank-at-least-six result.
Moving rank two is directly
$SL_{2,\alpha}(q)\times SL_{2,\beta}(q)$,
with exceptional defect-zero first
block and principal rank-one second
block, trivial canonical torus source.
The decorated rank-one map, tensor
identity and the same source-pair/
covering proof give all clauses.
Quadratic beta exceptional labels are
outside its retained odd-label
principal series.
For moving rank four with $e=2$, the actual paired triality
transport and the native residual $D_2T_2$ proof in
Section~\ref{construction-native_rank_four_D2_toral_regular_extendibility_audit}
use the beta $(1,1)$ row and retain both core scalars.
Both effective signs require their literal adapted word:
the two-cycle product and its negative transport to
$\operatorname{diag}(1,1,-1,-1)$ and
$\operatorname{diag}(-1,-1,1,1)$ respectively.  The source,
common Lang fibre, all linear characters, and transported
field $\operatorname{Int}(g/F_p(g))F_p$ are retained.
The distinct $m=4,e=4,w=1$ decorated input must be supplied
by its own actual finite endpoint proof, including the
common central Lang class and all relative labels; it is
not a consequence of the $e=2$ triality row or of the
rank-at-least-six proposition.

\begin{lemma}[One-colour source and whole-block certificate]\label{result-folded_order_four_one_colour_central_gluing-a10409859e}
Give all moving coordinates the same nonidentity
primitive order-$\ell$ label with its actual orbit.
The connected centralizer is the unchanged residual
dual group times $GL_w(q^{2\delta})$.
Retain its actual residual unipotent character and
the actual GL image $\beta_*$ of the local relative
label one. This gives a height-zero certificate with
\begin{equation}
 H_{\chi_*}=H_{\psi_*}=H_\lambda=J_B=J_b.                 \label{u-folded_order_four_one_colour_central_gluing-eq-5}
\end{equation}
Its diagonal stabilizer is \eqref{u-folded_order_four_one_colour_central_gluing-eq-3}, and $\chi_*$ extends
to the regular block stabilizer.
\end{lemma}
\begin{proof}
Orthogonal colour has an odd $q^2$ orbit
of length $\delta$ disjoint from its
inverse.  Quarter colour has an even
effective $-\nu q$ orbit of length
$2\delta$.  Both give the stated GL
factor. Use the actual full common-Lang construction,
finite $Q$-normalizer and maximal-pair nonfusion proof
in Section~\ref{construction-folded_one_paired_colour_arbitrary_residual}
for orthogonal colour. For quarter colour the exact
independent construction is
Section~\ref{construction-folded_one_quarter_colour_arbitrary_residual},
with its retained-family and small-rank verification in
Section~\ref{construction-folded_one_quarter_paired_residual_upgrade}.
In the latter case the perpendicular character is
trivial, $\kappa=-1$, $a=1$, and the actual half-one
moving stabilizer is $\langle[c_\beta]\rangle$.
These source actions are not inferred from component
removal in the global dual group.

The full defect is $Q\rtimes P$ with $P$ an odd Sylow
packet-permutation subgroup, and $Q$ is characteristic
by the full-coordinate second-difference argument.
Conjugacy of maximal Brauer pairs reduces a diagonal
block restorer to $N_G(Q)$. Every primitive moving
weight has multiplicity two; reciprocal switches,
linear reciprocal centralizers and packet permutations
have determinant one. Thus $N=N_0L$ with the single
common vector Lang quotient. Its physical frame and
even moving Lang fibre preserve exceptional parity.
They cannot fuse distinct diagonal source-block
translates. This proves $J_B=J_b=H_\lambda$, with
the exact arbitrary residual action in \eqref{u-folded_order_four_one_colour_central_gluing-eq-3}.

For the chosen nonzero tag no nonidentity cyclic
frame multiplier is fixed. Ordinary and regular
relative inertia are both $S_w$. A uniform
$c_\beta$ perpendicular toral Lang solution commutes
with the determinant-one place permutations and fixes
their relative label one. The vector class still
exchanges exceptional parity. The local character
therefore has $H_{\psi_*}=H_\lambda$.

The residual defect-zero Jordan degree
cancels its full residual $\ell$-order.
LTE gives the moving order
$|GL_w(q^{2\delta})|_\ell=
(q^\delta-\nu)_\ell^w(w!)_\ell$.
The actual matched $\beta_*$ has $\ell$-prime degree:
in the common preferred normalization it is one;
the place-permutation sign convention gives Steinberg.
Rephasing both maps by that same sign preserves every
field and defining word. All component indices are
two-primary. Enguehard's retained-source membership
theorem and the same actual Rossi map place this
height-zero row in the prescribed block orbit.
Full regular quotient-linear covariance equates the
local and global selftwist annihilators, giving
$H_{\chi_*}=H_{\psi_*}=J_B$. Maximal regular
extendibility then gives the last claim. No equality
of mixed component groups or removal of moving
components is asserted.
\end{proof}

\paragraph{Full one-colour assembly and its boundary.}
The full source cover
$G_O\times SL_2^{\delta w}\times T_\beta$
has kernel
$(k_O^{\sum u_j},(z_{\alpha,j}^{u_j}),
(z_{\beta,j}^{u_j}))$, $u\in\mathbb F_2^{\delta w}$.
Its fixed kernel and Lang coinvariants
are $C_2^w$.  Each rational generator
has scalar $(-1)(-1)(1)=1$.
Free induction on all exceptional
choices gives degree
$(q^\delta-\nu)^w\rho_O(1)$,
including a torus residual.

Tensor the pure-colour full map with
residual defect-zero identity, descend
the common central two-kernel, and
use the full normal-subgroup covering
construction and Fong--Reynolds on
the actual common Lang $C_2$.
At every intermediate upper,
$\mathcal OUe_K\simeq\mathcal O(U/K)$
and its Brauer maps commute.
The kernel meets each factor trivially,
so the whole upper centralizer
descends.  Every local relative label
survives in the irreducible
$\operatorname{Ind}_{N_0}^N(\tau_A\rho_O)$.
This supplies local good origins;
it does not transfer a $J$-block to $G$.

The ambient map is the actual Rossi
generic-series parametrization with
$W_{\Sigma_t}=\N_{\widetilde G}
(\mathbf L,\Sigma_t)/\widetilde L$:
$I^{\widetilde G}_{(\widetilde L,\Sigma_t)}(\eta)
\mapsto\operatorname{Ind}_{\widetilde N_{\Sigma_t}}^{\widetilde N}
(\widetilde\Lambda(\Sigma_t)\eta)$.
Use the general ordinary-$D$
height-zero retention proof and the
prime-free Theorem 3.2, Corollary 3.3,
Lemmas 3.5--3.7.  The strict source
map gives all actual companion and
full linear covariance; the source
Brauer pair gives the regular block
equation and the degree formula
gives height equality.  No fixed
abstract relative group is substituted.

The detailed finite argument in
Section~\ref{construction-folded_positive_mixed_central_gluing}
applies with \eqref{u-folded_order_four_one_colour_central_gluing-eq-1}, \eqref{u-folded_order_four_one_colour_central_gluing-eq-4}, \eqref{u-folded_order_four_one_colour_central_gluing-eq-5}.
The certificate gives covering
uniqueness, first at
$\widetilde G_\chi$ by
\cite[Lemma~2.3]{A19}, then below by
\cite[Lemma~2.2]{Ruh20}.
Good origins move independently
to the prescribed blocks because
their cyclic companions commute
with \eqref{u-folded_order_four_one_colour_central_gluing-eq-1}.  Full linear covariance
matches split stabilizers, central
characters and every Clifford
semiratio; \eqref{u-folded_order_four_one_colour_central_gluing-eq-4} keeps the actual
period.  These are all five
clauses of the full $\ge_b$
criterion for this one-colour row.

For two active paired colours
the full normalizer may permute
equally sized packets across colours.
Only its source/block inertia
preserves the quadratic versus
trivial perpendicular labels.
Construct there and induce to
the full normalizer; no such
two-colour conclusion is asserted
in the present note.

\endgroup

\subsection{The actual characteristic source base}\label{construction-folded_positive_pure_block_assembly}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname Bl\endcsname
\renewcommand{\Bl}{\operatorname{Bl}}
\else
\newcommand{\Bl}{\operatorname{Bl}}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi

\paragraph{Hypotheses.}
This construction instantiates the global assembly for the local constructions in
Section~\ref{construction-folded_positive_moving_source_extension} and
Section~\ref{construction-folded_odd_cycle_source_extension}.
Let $\delta$ be odd and let $d=\operatorname{ord}_\ell(q)$ be
either $\delta$ or $2\delta$, with $\nu=1$ or $-1$, respectively.
Let $G=\Spin_{4\delta w}^+(q)$, $q$ odd, $2\delta w\ge6$, and put
$q_0=q^\delta$. Thus $\ell\mid q_0-\nu$ and $\ell\nmid2\delta$.
The canonical dual label is the folded order-two
row with connected rational centralizer $D_{\delta w}^+(q^2)$ and toral
unipotent source. There is no residual cuspidal orthogonal core
in this construction. It does not include the quarter-eigenvalue row.
Take the two parity sources $\lambda_j$, their actual common Lang
fiber, and the defining words of the cited local note. Put
\[
 Q=\Z(\mathbf L)^F_\ell,
 \quad L=\C_G(Q),\quad N=\N_G(Q),
 \qquad c=\bl_L(\lambda_j),\quad B=b_G(\mathbf L,\lambda_j).
\]
Let $\widetilde G$ be a connected-center regular embedding and
let $\widetilde L,\widetilde N,\widetilde c,\widetilde B$ be its
actual covering groups and blocks. Include its central odd torus
in the regular source defect throughout.

\begin{lemma}[The actual characteristic source base]\label{result-folded_positive_pure_block_assembly-702c6a5c5e}
The block has defect $D_B=Q\rtimes P$, with $P$ a Sylow
$\ell$-subgroup of $\mathfrak S_w$ permuting the $w$ full cyclic
coordinates of $Q$. Each coordinate has order $(q_0-\nu)_\ell$.
The subgroup $Q$ is the unique maximal normal abelian subgroup
of $D_B$ and is characteristic. The algebraic centralizer of
$Q$ is precisely $\mathbf L$, of derived type $A_1^{\delta w}$.
Consequently $\N_G(D_B)\le N<G$.
\end{lemma}
\begin{proof}
Enguehard's ordinary-$D$ defect construction has only full cyclic
moving coordinates and relative sign kernels of order prime to
$\ell$. Here its connected folded endoscopic factor is split
$D_{\delta w}(q^2)$, and its retained toral source has no residual defect.
Its relative cyclic factors have order dividing $2\delta$, prime to
$\ell$, so its relative Sylow subgroup is the displayed permutation
group. The source centre equality and two-isogeny transport in
Section~\ref{sec:geometry} identify its full odd base
with $Q$, including at three. There is no odd determinant relation
on these coordinates.

If $A\lhd Q\rtimes P$ is abelian and $x\in A$ has permutation
image $v\ne1$, then $[x,Q]\le A\cap Q$ and commutativity gives
$(v-1)^2Q=0$. On a cycle of length at least $\ell\ge3$ a full
coordinate gives three distinct positions with coefficients
$1,-2,1$, hence a nonzero vector modulo every odd $\ell$,
a contradiction. Thus $A\le Q$.
For $\delta=1$, the source weights satisfy $e_{w+i}=\nu e_i$
and only the roots $\alpha_i=e_i-\nu e_{w+i}$ vanish on $Q$.
For $\delta>1$, use the primitive-weight calculation in
Section~\ref{construction-folded_odd_cycle_source_extension}:
on each cyclic coordinate the weights are
$\{\pm q^a:0\le a<\delta\}$, with precisely the paired coincidences
$e_{i,a+\delta}=\nu e_{i,a}$. The exact order of $q$ modulo $\ell$
excludes all further coincidences, also on the full $\ell$-power
coordinate. Different coordinates remain independent. This proves
the full centralizer assertion, with derived type $A_1^{\delta w}$,
and gives the actual normalizer quotient $C_{2\delta}\wr S_w$.
Its normalizer is proper because this is a noncentral proper
source torus. Characteristicity proves the required containment.
\end{proof}

\begin{lemma}[The source Brauer pair determines both regular blocks]\label{result-folded_positive_pure_block_assembly-a2073beb55}
The canonical regular source block $\widetilde c$ has central
defect $\widetilde Q=\Z(\widetilde L)_\ell$.
There is exactly one block $\widetilde b$ of $\widetilde N$
above the $\widetilde N$-orbit of $\widetilde c$. It is the actual normalizer block with
defect $\widetilde D_B$ corresponding to $\widetilde B$, and
\begin{equation}
                    \widetilde b^{\widetilde G}=\widetilde B.
                                                               \label{u-folded_positive_pure_block_assembly-eq-1}
\end{equation}
\end{lemma}
\begin{proof}
The $A_1$ exceptional core blocks have defect zero; the odd torus
is central. The actual regular restriction and its central torus
give the same central-defect assertion for $\widetilde c$.
Enguehard Propositions 2.1.6--2.1.7 give the actual global Brauer
pair $(\widetilde Q,\widetilde c)$ for $\widetilde B$ because
$\C_{\widetilde G}(\widetilde Q)=\widetilde L$.
Since $\widetilde Q$ is normal in $\widetilde N$, the centralizer
block correspondence (Navarro Corollary 9.21) gives its unique
block $\widetilde b$ above that orbit. Here $\widetilde c$
need not be invariant under all of $\widetilde N$: the odd
perpendicular sign coset can move it. Inside
$\widetilde N_{\widetilde c}$ the source idempotent is
primitive and invariant. For any covering block $e$, normality
of $\widetilde Q$ puts it in every defect group; thus
$\operatorname{Br}_{\widetilde Q}(e)\ne0$.
Its product with the primitive source idempotent is the whole
Brauer image, hence equals that source idempotent. Orthogonality
of Brauer images prohibits two covering blocks. Induction
across the source orbit is Fong--Reynolds correspondence and
gives the unique block on $\widetilde N$.
The corresponding maximal pair contains the same source pair,
The source pair is a subpair, not a maximal pair when
$w\ge\ell$; the defect construction in the preceding lemma gives its
defect $\widetilde D_B$. Brauer correspondence and the shared
source pair give \eqref{u-folded_positive_pure_block_assembly-eq-1}. No proper general-linear Levi in the ambient
group, or module-level Jordan equivalence, is used.
\end{proof}

\begin{proposition}[The exact regular height-zero map]\label{result-folded_positive_pure_block_assembly-ebcb9e4017}
Use the full regular extension map $\widetilde\Lambda$ from the
local note, obtained from the same canonical source map by
Cabanes--Sp\"ath, arXiv:2410.20392, Proposition 2.3.
For each retained regular source $\Sigma_t$, define
\begin{equation}
 \widetilde\Omega\bigl(I^{\widetilde G}_{(\widetilde L,\Sigma_t)}
                                  (\eta)\bigr)
  =\operatorname{Ind}_{\widetilde N_{\Sigma_t}}^{\widetilde N}
                           (\widetilde\Lambda(\Sigma_t)\eta).
                                                               \label{u-folded_positive_pure_block_assembly-eq-2}
\end{equation}
Its height-zero domains are the full regular covers of the
prescribed global and local block orbits. It preserves heights
and central characters, commutes with all characters of
$\widetilde G/G$, is equivariant for the actual fields and
normalizer companions, and satisfies
\begin{equation}
 \bl(\widetilde\Omega(\widetilde\chi))^{\widetilde G}
                                =\bl(\widetilde\chi).          \label{u-folded_positive_pure_block_assembly-eq-3}
\end{equation}
\end{proposition}
\begin{proof}
The complete regular height-zero retained-source union is
Section~\ref{sec:geometry}, applied to
the actual connected folded $D_{\delta w}(q^2)$ root datum. In it the
unipotent source is a Sylow $\Phi_\delta$ torus; its primal source is
precisely the $A_1^{\delta w}$ Levi here. It need not be a split
torus for $\delta>1$. The central-two isogeny and original
rational cycles are retained. In particular the source is not
replaced by a proper $GL_w$ Levi in $G$.

On the connected-center ambient group, Rossi Hypothesis 3.1
holds: its derived group is simple type $D$. Theorem 3.2,
Corollary 3.3 and Lemmas 3.5--3.7 provide the actual generic
series bijections, relative groups, automorphism covariance,
degree valuations and full central-linear covariance at every
odd prime. None of these lemmas imposes $\ell\ge5$.
The actual relative groups are $G(2\delta,2,m_0)\times\prod_b S_{m_b}$
in the regular source and $(C_{2\delta}\wr S_{m_0})\times\prod_b S_{m_b}$
below it, with the branching and degenerate constituents retained
as in the local note.
Clifford induction with this same $\widetilde\Lambda$ gives
all local characters over the ordinary source block.
The global and local degree valuations differ by
$|\widetilde G:\widetilde N|_\ell$; the block defects coincide,
so the heights agree. Regular restriction changes degrees only
by powers of two, while the additional central odd defect
and group order cancel in the height formula.

Every local label in \eqref{u-folded_positive_pure_block_assembly-eq-2} covers its actual retained source block
$\widetilde c$. The preceding lemma puts it in the unique
normalizer block satisfying \eqref{u-folded_positive_pure_block_assembly-eq-1}. This proves \eqref{u-folded_positive_pure_block_assembly-eq-3} before
descending to constituents, for each regular covering block.
The strict covariance of $\widetilde\Lambda$ and Rossi Lemma
3.7 use the same relative label under every quotient-linear
twist, including the quadratic twists. Central values are the
common source values in both induction maps. This establishes
all the stated regular data.
\end{proof}

\begin{lemma}[A certificate extending to the block stabilizer]\label{result-folded_positive_pure_block_assembly-16292259f3}
The effective diagonal group is $\Delta=C_2^2$. Its stabilizer
$J_B$ on either parity block has index two. That block contains
a height-zero character extending to $\widetilde G_B$.
\end{lemma}
\begin{proof}
Give all moving coordinates the same nonidentity order-$\ell$
label $u$, choosing the same primitive $\langle q,-1\rangle$ orbit
on each coordinate. In the connected folded factor
$H=D_{\delta w}(q^2)$ the centralizer is $GL_w(q^{2\delta})$.
Indeed $q^2$ has order $\delta$ on that label, and this order is
odd, so its $q^2$ orbit is disjoint from its inverse. LTE gives
\[
 |H|_\ell=|GL_w(q^{2\delta})|_\ell
                  =(q^{2\delta}-1)_\ell^w\,(w!)_\ell.
\]
The trivial unipotent character of this centralizer therefore
gives height zero in the retained toral block. The pointwise
source component survives; an odd-orthogonal component does
not, because every nonidentity reciprocal packet has a full
general-linear centralizer of orthogonal determinant one and
there is no remaining zero packet. Thus the exact component
stabilizer is the source component $C_2$.
Equivalently \eqref{u-folded_positive_pure_block_assembly-eq-2} has equal regular/lower relative groups when
$m_0=0$, but its source still has two parity orientations. Its
local restriction has exactly two constituents. Full linear
covariance makes the matched global restriction have exactly
two constituents, so its diagonal inertia is $J_B$.
Regular maximal extendibility gives an extension of each such
constituent to its full regular inertia, which is
$\widetilde G_B$. Both parity blocks occur by diagonal transport.
\end{proof}

\paragraph{The full intermediate-block equation.}
The regular blocks lie above the corresponding diagonal orbit
of $B,b$. By the preceding certificate and the abelian quotient
$\widetilde G_B/G$, every block of an intermediate
$G\le U\le\widetilde G_B$ covering $B$ is
$\widetilde G_B$-invariant. Quotient-linear twists act
transitively on the blocks over $B$ for an abelian quotient:
first use the unique cover through its $\ell$-part, then
the twists through its $\ell'$-part. One covering block contains
an extension of the certificate. Gallagher's theorem and that
transitivity show that every covering block contains an
extension of the certificate. Its linear quotient twist
extends to $\widetilde G_B/G$, so its character and its block
are $\widetilde G_B$-invariant. Hence a regular block covers
at most one such $U$ block over the prescribed $B$.
If two covered $U$ blocks are conjugate under $\widetilde G$,
their common lower block $B$ forces the conjugator into
$\widetilde G_B$, where both blocks are invariant.
For matched Clifford correspondents at
$J=\widetilde G_\chi$ and $\N_J(Q)$, the prime-free
Brough--Sp\"ath lemma \cite[Lemma~2.3]{A19} makes the induced
local Clifford block cover $B$ and lie below the same regular
block as the global Clifford block. Covering-block uniqueness
therefore gives
\begin{equation}
                     \bl(\psi_0)^J=\bl(\chi_0).               \label{u-folded_positive_pure_block_assembly-eq-4}
\end{equation}
This invokes the lemma on the actual regular-block stabilizers
if $B$ is not invariant under all of $\widetilde G$; it does
not substitute whole-group invariance. All its normalizer
containments follow from characteristicity of $Q$.
Ruhstorfer's \cite[Lemma~2.2]{Ruh20} now gives the equation
at every lower intermediate. Multiplicity-free regular
restriction supplies the needed extending Clifford characters.

\paragraph{Good origins and the block correspondence.}
The vector-central value is $-1$. Thus every graph--field
product changes the central character; only fields occur in
the block inertia. Fields fix $\Delta=C_2^2$.
Sp\"ath II gives global good origins; the genuine source/frame
module and the ordered $B/D$ branching in the local note give
local good origins. Since their pure field actions commute
with $\Delta$, every diagonal translate of either good origin
remains good. Move the two origins into $B,b$ independently.
Full linear covariance in \eqref{u-folded_positive_pure_block_assembly-eq-2} identifies their diagonal
stabilizers and the projections of their regular/linear orbit
stabilizers. Their split stabilizers are therefore identical.
Cyclic field inertia provides genuine extensions with the
actual defining word, whose central scalar is unchanged.
The same covariance identifies every Clifford semiratio, and
the central values agree.
These are Ruhstorfer Theorem 2.1(i)--(iv); \eqref{u-folded_positive_pure_block_assembly-eq-4} and its
lower-intermediate consequences give (v). The preceding
constructions therefore give the
full strong block character-triple relation for this pure
folded family at all odd cycle lengths, including $w=1,2$ when
$\delta>1$. Residual folded cores, other quasi-isolated
rows and proper-Levi upper actions require their own assembly.

\endgroup

\subsection{The full rank-one generic labels form the canonical block}\label{construction-folded_rank_one_block_upgrade}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi

\paragraph{Exact input and domain.}
Let $q=p^f$ be odd, $\ell\ne p$ odd, and $\nu=\pm1$ with
$\ell\mid q-\nu$. Thus $d=1$ for $\nu=1$ and $d=2$ for
$\nu=-1$. In the folded positive one-packet moving group
\[
 G_A=SL_{2,\alpha}(q)\times SL_{2,\beta}(q)
\]
the core factor has a chosen exceptional defect-zero character
$\rho_\alpha$ of degree $(q-\nu)/2$; its minus scalar is
$\kappa=(-1)^{(q+\nu)/2}$. The perpendicular factor has torus
$T_\beta=C_{q-\nu}$ and quadratic source $\theta$, with
$\theta(-I)=a=(-1)^{(q-\nu)/2}=-\kappa$.
Its block $B_\beta$ is the canonical cyclic block of
$SL_2(q)$ with source $(T_\beta,\theta)$, not necessarily the
principal block. Set $Q_\beta=(T_\beta)_\ell$ and
$N_\beta=\N_{SL_2(q)}(Q_\beta)=\N_{SL_2(q)}(T_\beta)$.

The full decorated rank-one generic map and strong source
extension are the literal type-$A_1$ constructions used in
Section~\ref{construction-all_toral_d1_boundary} and
Section~\ref{construction-all_toral_d2_boundary}: CS, arXiv:1305.6407,
Propositions 5.9, 5.13 and Theorem 6.1 with its full
quotient-linear formula. They include the quadratic exceptional
constituents, all odd torus twists and all relative labels.
The purpose of this construction is to check their block upgrade;
existence of an unrelated cyclic-defect iAM bijection is not
used. An odd nondefining prime dividing $q-\nu$ forces
$q\ge5$, so the exceptional $SL_2(3)$ abelianization is absent.

\begin{lemma}[The full rank-one generic labels form the canonical block]\label{result-folded_rank_one_block_upgrade-0852c2d889}
Put $c=\bl_{T_\beta}(\theta)$. Its characters are
$\theta\xi$, $\xi\in\Irr(Q_\beta)$, inflated trivially on
$(T_\beta)_{\ell'}$. There is a unique block $b_\beta$ of
$N_\beta$ covering $c$, and $b_\beta^{SL_2(q)}=B_\beta$.
The generic rank-one labels above this source are all
characters of these blocks, and all have height zero.
\end{lemma}
\begin{proof}
The actual normalizer representative $n$ satisfies
$n^2=-I$ and acts on the torus by inversion. The source
has central defect $Q_\beta$, and
$\C_{SL_2(q)}(Q_\beta)=T_\beta$. In the inertia of $c$,
$Q_\beta$ is normal and its centralizer is the torus.
The Brauer image of a block covering $c$ is $c$;
orthogonality prohibits two such blocks. This is the
centralizer-cover argument, or Navarro's normal-subgroup
covering-block theorem. Its maximal pair has defect
$Q_\beta$, since the remaining normalizer quotient has
order two. The canonical source Brauer pair therefore
identifies its induced block with $B_\beta$.

For $\xi=1$, the torus source has relative group $C_2$.
Its two extensions give the two local degree-one characters;
globally these are the quadratic exceptional pair, each of
degree $(q+\nu)/2$. For $\xi\ne1$, inversion does not fix
the odd-order label, so its relative group is trivial.
The local induced degree is two and the global degree is
$q+\nu$. Inversion identifies the two labels $\xi,\xi^{-1}$.
These are the standard complete rank-one semisimple-series
labels of the source block. Equivalently the connected-center
rank-one retained-source theorem and ordinary cyclic block
classification give precisely this same list. Its cardinality
is $2+(|Q_\beta|-1)/2$, the canonical block's cardinality.
Both displayed global degrees and both local degrees are
prime to $\ell$. Thus every character in the domain has
height zero, and the decorated generic map is a block map
on the entire canonical block.
\end{proof}

\paragraph{Regular covers and all linear characters.}
Use the actual regular $GL_2(q)$ cover of $SL_2(q)$,
with the split or nonsplit source torus induced by $\nu$.
For each regular source and all quotient-linear translates,
Rossi's connected-center character lemmas 3.5--3.7 give
the global series labels and the exact degree identity.
The regular source map is the full CS extension map, so
the local map uses the same relative label. Its source block
has central defect after adjoining the regular central odd
torus. The preceding centralizer-cover argument on the
regular normalizer gives its unique covering block. The
same canonical source Brauer pair determines the corresponding
regular global block. Consequently the full generic
regular map preserves each covering block and is equivariant
for every character of the entire regular quotient, including
its quadratic part. These character lemmas allow $\ell=3$;
Rossi Lemma 3.13 and Theorem 3.19 are not used.

\begin{lemma}[An extension certificate and every intermediate block equation]\label{result-folded_rank_one_block_upgrade-2947529a50}
$B_\beta$ and $b_\beta$ are diagonal-stable. The global
block contains a character extending to the entire regular
group. The decorated map satisfies the block induction
equation at the full regular character inertia, and then
at every intermediate subgroup below that inertia.
\end{lemma}
\begin{proof}
The regular torus centralizes the ordinary torus, hence
fixes $\theta$ and its source block. Canonical block-source
uniqueness gives global diagonal stability, and normalizer
block uniqueness gives local diagonal stability.

Choose any nontrivial $\xi\in\Irr(Q_\beta)$.
The corresponding global character has degree $q+\nu$.
Its regular semisimple parameter has eigenvalue ratio
$-u^2$ for a nontrivial odd-order $u$. This ratio is not
$-1$; it therefore has no nontrivial projective scalar
selftwist. Its regular character restricts irreducibly
to $SL_2(q)$ and is an extension of this character.
This provides an extension certificate in $B_\beta$.

For any $SL_2(q)\le U\le GL_2(q)$, block covering
transitivity under linear quotient characters shows that
every $U$-block over $B_\beta$ contains a linear twist of
an extension of the certificate. These linear characters
extend to the abelian full regular quotient. Gallagher's
theorem makes each such $U$-block invariant under the
regular group. Thus any fixed regular block covers at
most one such $U$-block over $B_\beta$.

For a matched Clifford pair first take its full regular
inertia $T=\widetilde G_\chi=G\widetilde N_\psi$.
The regular block map just proved and the prime-free
covering-Brauer-correspondence lemma
\cite[Lemma~2.3]{A19} put the induced local Clifford block
and the global Clifford block under the same regular
block, both covering $B_\beta$. Covering uniqueness gives
\[
                  \bl(\psi_0)^T=\bl(\chi_0).
\]
Ruhstorfer's \cite[Lemma~2.2]{Ruh20} now gives all lower
intermediate block equations. This order of argument is
necessary when an exceptional constituent has smaller
diagonal inertia than its block.
\end{proof}

\begin{proposition}[Full decorated $\ge_b$ one-packet input]\label{result-folded_rank_one_block_upgrade-eaa2f084e4}
The stated rank-one generic map on $B_\beta$ is a full
strong iAM map with local group $N_\beta$, all retained
relative labels, all regular quotient-linear covariance,
and the actual finite field period. Tensoring it with
the identity on $\bl(\rho_\alpha)$ supplies the full
$\ge_b$ moving-factor input on $G_A$ required in
Section~\ref{construction-folded_positive_mixed_central_gluing}.
\end{proposition}
\begin{proof}
The global and local good origins are the literal
rank-one type-$A$ inputs. The effective diagonal is
$C_2$ and fields act trivially on it. The remaining
pure companion quotient is cyclic; the type-$A_1$
graph acts inner. Diagonal translation preserves
goodness and the cyclic extension property, so the
matched origins can be selected in the prescribed
blocks. The strong source map retains
$n^2=-I$ and its actual $v\widehat F$ defining word.
The full regular linear formula gives the same
Clifford semiratios and central values. These are
Ruhstorfer Theorem 2.1(i)--(iv), and the preceding
lemma gives (v). That theorem yields full $\ge_b$
after the common central kernel quotient, not only
$\ge_c$.

The core identity map preserves every character,
central scalar and intermediate block. Tensor the
full block triples on the actual direct product.
For this block the core is defect zero and the
perpendicular block has nonzero cyclic defect, so
an inertia companion cannot interchange the two
factors. The tensor construction restricts to the
actual common regular center and factor companion
action through the butterfly theorem. Its vector
scalar is $\kappa a=-1$, as required by the folded
one-packet realization. All two-factor and field
power relations remain matrix equations in this
product construction. In particular the inner
core loop for $\nu=1$ and the perpendicular loop
for $\nu=-1$ are retained, rather than replacing
them by two independently declared raw periods.
The two exceptional core constituents are in
distinct singleton defect-zero blocks; the vector
Lang diagonal exchanges those blocks. The map
is transported to that other block, rather than
asserting that either singleton block is invariant
under the common Lang element.
\end{proof}

\endgroup

\subsection{The pure paired factor in every effective and central sector}
\label{construction-pure-paired-all-sector-data}

\begin{lemma}\label{lem:pure-paired-all-label-local-splitting}
In the pure paired domain of
Theorem~\ref{u-pure_paired_uniform_morita_source_primitive-uniform},
let $\widehat N=NE$ be its actual field-companion group.
For every retained local relative character $\psi$,
\[
 (\widetilde N\widehat N)_\psi
        =\widetilde N_\psi\widehat N_\psi.
\]
It has a genuine extension to $\widehat N_\psi$
using the chosen source extension and actual field
period.  This applies to every retained relative label.
\end{lemma}
\begin{proof}
Use the $\widehat N$-stable $\widetilde L$-transversal
$\mathcal T$ of
Lemma~\ref{u-pure_paired_uniform_morita_source_primitive-transversal}.
Its source no-fusion and regular factorization are
\[
 N_{\Res\mu}=N_\lambda=N_\mu,\qquad
 \widetilde N_\lambda=\widetilde L_\lambda N_\lambda.
\]
For $\lambda\in\mathcal T$, its canonical character
$\psi_1$ has Clifford correspondent $\Lambda(\lambda)$
on $N_\lambda$ and
$\widetilde L_\lambda=\widetilde L_{\psi_1}$.
For $d\in\widetilde L_\lambda$, Clifford uniqueness
above $\lambda$ consequently gives
$\Lambda(\lambda)^d=\Lambda(\lambda)$.
Both $N$ and $\widetilde L$ are normal in
$\widetilde N=N\widetilde L$, and their intersection
is $L$.  Thus $[\widetilde L,N]\le L$ and
$d$ acts trivially on $N_\lambda/L$.
For every retained $\eta\in\Irr(N_\lambda/L)$, it
therefore fixes
\[
 \psi_\eta=\Ind_{N_\lambda}^{N}
                       \bigl(\Lambda(\lambda)\eta\bigr).
\]
This proves the all-label diagonal assertion from
the same trivial-relative source module.

Suppose $a\in(\widetilde N\widehat N)_{\psi_\eta}$.
Its action preserves the $N$-orbit of $\lambda$.
Multiply $a$ by an element of $N$ to obtain
$a'$ fixing $\lambda$; this still fixes $\psi_\eta$,
because $N$ acts inner on its own characters.
Write $a'=dh$ with $d\in\widetilde L$ and
$h\in\widehat N$.  The equality $\lambda^{dh}=\lambda$
gives $\lambda^d=\lambda^{h^{-1}}$.
Both $\lambda$ and $\lambda^{h^{-1}}$ belong to
$\mathcal T$, so being $\widetilde L$-conjugate
they are equal.  Thus $d$ and $h$ each fix $\lambda$.
The first part shows that $d$ fixes $\psi_\eta$,
and hence $h$ fixes it as well.  Restoring the
existing ordinary element proves the
stated inertia decomposition.  The stable source
transversal and no fusion are essential here;
cyclic field extendibility alone would not prove it.

The source already has its genuine extension
$\Lambda^+(\lambda)$ on the actual source inertia.
On the relative module the returning quotient is
cyclic.  For its actual generator $y$, normalize
an intertwiner $U$ by $U^r=D(y^r)$.
Tensor it with the existing source operator and
induce from the source inertia.  The resulting
module extends $\psi_\eta$ to
$\widehat N_{\psi_\eta}$ with the actual period
and with source matrices from $\Lambda^+(\lambda)$.
The graph is excluded in this domain by its
nonvector component line, so no further external
generator has been omitted in the cyclic step.
\end{proof}

\begin{proposition}\label{prop:pure-paired-all-sector-diagonal-data}
Let $q=p^f$ be odd, let $\ell\ne p$ be odd, and let
\[
       e=\ord_\ell(\epsilon_Aq)=2\delta,
       \qquad m=2\delta w\ge6,
       \qquad \epsilon_A\in\{1,-1\}.
\]
For the pure paired moving factor $\Spin_{2m}^+(q)$,
the canonical retained block families have the finite
source extension, actual full-upper central-triple map,
same regular map, compatible global and local good origins,
and block equations at every inner and regular-diagonal
intermediate required in the subsequent factor transfers.
The data include both vector-central sectors, every
$\delta$, every retained odd tag, every height-zero relative
label, and all regular quotient-linear translates.
The ordinary graph has no returning projection in this
pure paired domain.  No oddness assumption on $\delta$
or congruence assumption modulo four is imposed.
\end{proposition}
\begin{proof}
Take the initial coherent regular type-$A$ torus map and
individual global and local Morita sectors used in
Theorem~\ref{u-pure_paired_uniform_morita_source_primitive-uniform}.
That theorem defines the finite extension $\Lambda$
by its ordinary Clifford correspondent before applying
the regular lifting construction.  It proves equality
with the initial source extension, including its trivial
relative-label family. Lemma~\ref{u-paired_all_relative_normalization-lemma}
then identifies the global and local Morita maps with the
Rossi correspondence for every retained relative character.
Thus every such character is formed from this same $\Lambda$.
Its module identities retain the actual companion loop
and the full quotient-linear action.  This step uses
neither a combined factor construction nor an adapted
regular Rossi map from a later source extension.

We first verify the component calculation for all retained
tags and relative labels.  These tags are
$t\in Z(\mathbf L_s^*)_\ell^F$ from the canonical
height-zero source union.  On one of their
$\ell$-primary paired coordinates $u$ one has
\[
                 u^{(\epsilon_Aq)^\delta}=u^{-1}.
\]
Since $e=2\delta$, $\ell$ does not divide
$(\epsilon_Aq)^\delta-1$ and does divide
$(\epsilon_Aq)^\delta+1$.  The finite torus has
order dividing $(\epsilon_Aq)^{2\delta}-1$, so
its $\ell$-part divides the latter factor.
This proves the identity for precisely these
$\ell$-primary source coordinates, including zero,
nonprimitive and full-order tags.  Arbitrary odd-order
characters of the whole finite torus are not included
in this identity.  Regular quotient-linear translates
are retained by module covariance; their restriction
to the ordinary group has the same canonical source
tag and the same coordinate identity.
An inverse label lies in the
same rational effective-orbit factor.  The actual
inverse-packet component fixes its unipotent partition
label.  At zero it is the type-$A$ graph action, which
fixes each partition label; with repeated tags it
acts in each of their same rational general-linear
centralizers.  The positive-packet connected
centralizers restore the labels without introducing
another component.  The actual pointwise and global
component groups are consequently the same $C_2$:
\[
 A_{L^*}(s)^F=A_{G^*}(st)^F_\beta=C_2
\]
on every retained pair $(t,\beta)$.
The component and graph-exclusion computations are
Lemma~\ref{u-paired_moving_regular_transfer-component}
and its inverse-label calculation.  The latter also
shows that the nonvector component line is carried
to a different line by the ordinary graph, independently
of the character's value on the vector kernel.
Thus the external projection remaining here is field-only.

The component pairing and the canonical block-inertia
formula give, for every ordinary constituent $\chi$,
\begin{equation}\label{eq:pure-paired-all-sector-inertia}
 H_\chi=\operatorname{Ann}(C_2)=J_B,
                          \qquad [\Delta:J_B]=2,
 \quad\Delta=\widetilde G/(GZ_0)\simeq C_2^2.
\end{equation}
The original regular Rossi/source parametrization
using $\Lambda$ is a height-zero bijection by
Proposition~\ref{prop:regular-height-zero-source-union}
and the prime-free regular parametrization.  It is
equivariant for every quotient-linear character.
The canonical source Brauer pair gives its block
equation by
Lemma~\ref{result-canonical_source_regular_block_induction-d681277995}.
Hence the two regular linear selftwist groups agree.
Globally their order is two by the component formula.
Clifford's equality $a^2r=2$ gives multiplicity one
and two constituents also locally.  Equivariant
Brauer correspondence gives $J_b=J_B$, and regular
linear covariance now matches the ordinary inertia
groups.  This proof covers each height-zero relative
label and does not infer multiplicity one from an
order-four selftwist group.

Lemma~\ref{lem:pure-paired-all-label-local-splitting}
gives local good origins for every retained relative label
using the same source matrices.  Global good origins
are the ordinary type-$D$ automorphism theorem.
Fields act trivially on $\Delta$, so transporting
these matrices by any diagonal element preserves
the good-origin properties.  The matched inertia
\eqref{eq:pure-paired-all-sector-inertia}, the same
source map and its full linear covariance then give
compatible global and local representatives in the
prescribed block fibers, with the common ratios of
Lemma~\ref{lem:linear-covariance-ratios}.
Lemma~\ref{lem:common-factor-set} supplies their
actual full-upper central-triple relation.

The covering-block certificate follows from an
ordinary height-zero character; it requires no
integral extension of the characteristic-zero
Morita module. Put all moving
coordinates in one nonzero primitive order-$\ell$
effective orbit of length $2\delta$ and take unipotent
label $1$ in its connected type-$A$ centralizer.
For either effective sign that centralizer is
$\GL_w(q^{2\delta})$, and LTE gives
\[
 |\GL_w(q^{2\delta})|_\ell
       =(q^{2\delta}-1)_\ell^w(w!)_\ell=|D|.
\]
The equality uses the actual central torus on both
sides; its additional $\ell$-part cancels in the
Jordan height comparison.  Thus the resulting
ordinary character $\chi_*$ has height zero in $B$.
Its character inertia equals the full regular block
inertia by \eqref{eq:pure-paired-all-sector-inertia}.
Regular restriction has multiplicity one, so its
existing Clifford correspondent is a genuine
extension to that inertia.  Proposition
\ref{prop:cover-certificate} and Corollary
\ref{cor:unique-lower-cover} imply invariance of
every intermediate covering block and uniqueness
below a fixed regular covering block.

At full ordinary character inertia put
$T=\widetilde G_\chi=G\widetilde N_\psi$.
Here the equality follows from the matching diagonal
character inertias in \eqref{eq:pure-paired-all-sector-inertia}
and $\widetilde G=G\widetilde N$.  The literal source
normalizer is $\N_{\widetilde G}(Q)=\widetilde N$,
and $G\cap\widetilde N=N\le\widetilde N_\psi$.
Consequently $T\cap\widetilde N=\widetilde N_\psi$,
so $\N_T(Q)=\widetilde N_\psi$.  Since $Q$ is
characteristic in the common defect $D$, one has
$\N_T(D)\le\widetilde N_\psi$ and
$\N_T(D)=\N_{\widetilde N_\psi}(D)$.
The actual covering-Brauer correspondence places
the global Clifford block and the induced local
Clifford block under the same chosen regular block.
Both lie above $B$, so the preceding uniqueness
gives
\[
             \bl(\widehat\psi)^T=\bl(\widehat\chi).
\]
Restricting the matched projective pairs and the
block-induction theorem gives this equation at
every inner intermediate.  These are exactly the
regular-diagonal certificate equations needed by
the later finite criterion.  All central scalars
remain represented throughout. The uniform source
theorem provides these data at every effective
order, including even $\delta$ and both vector-central
sectors.
\end{proof}

\section{All-toral ambient families}\label{sec:chapter-11}

\subsection{Full source extension fixes both graph-cover labels}\label{construction-all_toral_block_triple_assembly_audit}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname Bl\endcsname
\renewcommand{\Bl}{\operatorname{Bl}}
\else
\newcommand{\Bl}{\operatorname{Bl}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi
\ifcsname Res\endcsname
\renewcommand{\Res}{\operatorname{Res}}
\else
\newcommand{\Res}{\operatorname{Res}}
\fi
\ifcsname Ind\endcsname
\renewcommand{\Ind}{\operatorname{Ind}}
\else
\newcommand{\Ind}{\operatorname{Ind}}
\fi

\paragraph{Exact scope.}
Let $G=\mathbf G^F$ be an ordinary algebraic universal cover of
type $D_n$ or ${}^2D_n$ in odd characteristic, with $n\geq5$,
and let $\ell\ne p$ be odd and $d=\operatorname{ord}_\ell(q)\geq3$.
Consider a quasi-isolated block whose actual source
$\mathbf L=\C_{\mathbf G}(\mathbf S)$ has a residual orthogonal
core of rank $r\geq1$ and only toral moving factors.  The moving
orthogonal factor has rank $k\geq4$ and is doubly regular for
$d$, as in Section~\ref{construction-all_toral_moving_factor_transfer}.
Thus $\mathbf S$ is Sylow $d$ in that factor; it need not be
Sylow $d$ in the ambient group.  Paired positive even cycles,
$d=2$, moving rank at most three, and exceptional Schur covers
are not included in this theorem.  No order-three graph companion
occurs in this scope.

All source and normalizer groups below are the actual rational
groups.  Shared Spin Lang fibres and finite graph--field periods
are retained by the CS Section 6 construction and its Lemma 6.11
transport.  Write
\[
 Q=\Z(\mathbf L)^F_\ell,\qquad L=\mathbf L^F=\C_G(Q),
 \qquad N=\N_G(Q)=\N_G(\mathbf S).
\]
The odd-prime source and defect argument establishes that $Q$ is
characteristic in the block defect group, including at $\ell=3$.
Use an actual regular embedding $G\lhd\widetilde G$ and put
$\widetilde L=\C_{\widetilde G}(Q)$,
$\widetilde N=\N_{\widetilde G}(Q)$.
Lang gives $\widetilde G=G\widetilde L$ and
$\widetilde N=N\widetilde L$, hence
\begin{equation}
 U:=\widetilde G/G\simeq\widetilde L/L
                  \simeq\widetilde N/N.                       \label{u-all_toral_block_triple_assembly_audit-eq-1}
\end{equation}
The effective diagonal group $D$ is the quotient of $U$ by
the image of $\Z(\widetilde G)$; $D$ has order at most four.

\begin{lemma}[Full source extension fixes both graph-cover labels]\label{result-all_toral_block_triple_assembly_audit-af59deed81}
Let $G\lhd A$, let $X=G\langle g\rangle\lhd A$ with
$X/G\cong C_2$, and suppose $A/X$ is cyclic.  Let $Q,L,N,c,B,b$
be as above.  Assume $g$ pointwise centralizes $Q$ and that the
canonical central-defect character $\lambda$ of $c$ extends to
\begin{equation}
 \N_A(Q)_\lambda.
                                                               \label{u-all_toral_block_triple_assembly_audit-eq-2}
\end{equation}
Assume the centralizer-cover and Harris--Kn\"orr hypotheses of
Section~\ref{construction-dade_canonical_source_extension}.  Suppose also
$X[B]=X$ and $(N\langle g\rangle)[b]=N\langle g\rangle$,
as supplied by that central-defect Dade argument.
For every $f\in\N_A(Q)_\lambda$ which normalizes $X$, both
blocks of $X$ covering $B$ and both blocks of $N\langle g\rangle$
covering $b$ are $f$-invariant.  Every $A$-invariant
$\chi\in\Irr(B)$ extends to $A$.  The analogous assertion holds
for the actual local inertia group of $\psi\in\Irr(b)$.
\end{lemma}
\begin{proof}
Since $g$ pointwise centralizes $Q$,
$\C_X(Q)=L\langle g\rangle$.  Restrict a genuine extension
in \eqref{u-all_toral_block_triple_assembly_audit-eq-2} to this subgroup.  Its character is one extension
$\widehat\lambda_+$ of $\lambda$.  The other extension is
$\widehat\lambda_-=\widehat\lambda_+\varepsilon$, where
$\varepsilon$ is the nontrivial character of
$L\langle g\rangle/L\cong C_2$.
The subgroup is normalized by $f$; the first extension is
$f$-invariant because it is restricted from a genuine character
of a group containing $f$, and the second is invariant since
every automorphism of $C_2$ is trivial.  Their two canonical
central-defect source blocks are therefore invariant.

The centralizer-cover theorem gives their distinct blocks in
$N\langle g\rangle$, and Harris--Kn\"orr gives the distinct
blocks $\widehat B_+,\widehat B_-$ in $X$.  These correspondences
are equivariant, proving invariance of all four blocks.

Full Dade ramification says that each $\chi\in\Irr(B)$ has
exactly one extension in each $\widehat B_\pm$.
If $f$ fixes $\chi$, it therefore fixes both extensions:
their images remain extensions of $\chi$ in the same invariant
block, in which uniqueness applies.  They are invariant under
the whole actual $\chi$-inertia over $X$ by the same argument.
That quotient is cyclic, so either extension extends across it.
Normalize an intertwiner for a quotient generator so that its
power is the representation of its existing period word.
This is the usual cyclic extension proof; it retains a word
such as $f^m\in G\langle g\rangle$ and does not replace $f$
by an independent free field generator.  The local proof uses
the two invariant covering blocks of $N\langle g\rangle$ in
the identical way.
\end{proof}

\begin{lemma}[Pure inner source restoration and the actual commutator]\label{result-all_toral_block_triple_assembly_audit-c1b0b969d0}
Let $\lambda$ be the CS Proposition 6.7 source-transversal member
in a canonical diagonal source orbit.  A field or graph--field
projection stabilizing the diagonal orbit of its global block
has an actual companion $f\in\N_{GE}(Q)$ which fixes $\lambda$,
and differs from that projection by an inner element of $G$.
If $g$ is a pointwise-$Q$ graph companion and the two outer
projections commute, then
\begin{equation}
                    [f,g]\in L.                              \label{u-all_toral_block_triple_assembly_audit-eq-3}
\end{equation}
\end{lemma}
\begin{proof}
The uniqueness of the canonical $\ell'$ source pair
(Enguehard Proposition 2.1.7) makes the image pair conjugate
under $\widetilde G$.  The regular embedding and Lang in the
connected Levi make the $\widetilde G$-class of $\mathbf L$
one $G$-class: a regular conjugator can be written as a $G$
conjugator times an element of $\widetilde L$.
An inner-$G$ correction therefore restores $L,Q$ and carries
$\lambda$ to its same $\widetilde L$-orbit.
CS Proposition 6.7(a) is a $\widehat N$-stable
$\widetilde L$-transversal.  Its unique member in this orbit
must be fixed by that corrected companion.  Its proof gives
the full flat upper extension, not only an extension to
$N_\lambda$.  When \eqref{u-all_toral_block_triple_assembly_audit-eq-2} is used in the noncyclic graph--field
case, the next lemma transports that extension to the actual
upper group.  In the cyclic alternative only the stable
transversal is required here; the characters of $G$ and $N$
extend directly across their cyclic pure-companion quotients.

Commuting ordinary graph--field projections put $[f,g]$ in
$G$.  Conjugation of the pointwise-$Q$ element $g$ by an
element normalizing $Q$ still pointwise centralizes $Q$.
Thus their commutator is in $\C_G(Q)=L$, proving \eqref{u-all_toral_block_triple_assembly_audit-eq-3}.
In particular $f$ normalizes $L\langle g\rangle$ and
$G\langle g\rangle$.  No diagonal correction outside $G$
has been substituted for the inner correction.
\end{proof}

\begin{lemma}[Actual upper-normalizer transport and its defining loop]\label{result-all_toral_block_triple_assembly_audit-e57ab29423}
The source-restoring companions in the preceding lemma belong
to the transported CS upper normalizer.  In the noncyclic cases
of CS Lemma 6.11(d.ii), a CS source extension for a character
killing $h_0=z_v$ can be chosen to kill the defining loop
$vF_q$ as well.  It therefore descends to the actual source
inertia after transport.
\end{lemma}
\begin{proof}
In the adapted CS model every natural normalizer of
$\mathbf S$ preserves its zero-weight space $U$ and its
orthogonal complement $V$.  Hence its inner part belongs
to the full paired-parity block group $M$.
The CS companion group preserves the moving factor $K_1$;
its image of $\mathbf S$ is another Sylow $d$-torus of $K_1$,
and an element of $K_1$ restores it.  Consequently
\[
 \N_{G E(M)}(\mathbf S)
           =\N_{M E(M)}(\mathbf S).
\]
This is the proof of the last containment in CS Lemma
6.10(b), using only Sylow-ness inside $K_1$.
It needs no ambient Sylow assumption.  Conjugation in
Lemma 6.11(d) transports the full flat overgroups and
their normalizers to the original defining Frobenius.
Thus a pure inner-$G$ source-restoring companion is in
the indicated actual upper normalizer.

In the sole noncyclic quotient alternative the source has
$h_0$ in its kernel.  The formal loop $z=vF_q$ acts
trivially on the finite source group, and
$z^2=h_0$; both are the actual relations used in the proof
of CS Lemma 6.11(a.i), (d.ii).
Here $({\epsilon},{\epsilon}_1,{\epsilon}_2)=(1,-1,-1)$
and the two factor centers are not both of order four.
Equation (6.4) there gives $[F_p,v]=[\gamma,v]=1$.
Thus $z$ centralizes the whole flat finite overgroup;
its appearance is an actual kernel word of that overgroup,
not a new independent field generator.
In a genuine source extension its matrix is therefore a
scalar $c\in\{1,-1\}$.  In this case CS Definition 5.10
has $E(M)=\langle F_p,\gamma\rangle$ with a cyclic field
factor of order $2f$, and the loop projects to
$F_q=F_p^f$ of order two in that factor.
The element $F_q$ in this automorphism subgroup is nontrivial:
on the flat finite group it acts as $\operatorname{Int}(v^{-1})$,
and $v$ induces the nontrivial factor graph actions on the two
negative factors.  Its square is trivial since $v^2=h_0$.
The projection of the source inertia to $E(M)$ is abelian
and contains this field element.  A linear character on
its order-two subgroup taking $F_q$ to $c^{-1}$ extends
to this abelian projection.  Inflate it to the source
inertia and twist the genuine extension.
The twist leaves the source character unchanged and
makes $vF_q$ act as one.  It also leaves $h_0$ acting as
one, so the extension factors through
$\langle h_0,vF_q\rangle$ and the actual isomorphism
of Lemma 6.11(d.ii) applies.  Alternative (d.i) is a literal
isomorphism.  In (d.iii) the actual outer quotient is cyclic,
so the assembly needs no transported full source-upper
extension: genuine extension of its invariant global and
local characters follows directly from the cyclic quotient.
No finite field relation has been dropped.
\end{proof}

\paragraph{The regular height-zero correspondence.}
Fix the diagonal orbit $\mathcal O$ of an all-toral block and
include all quotient-linear translates of regular covering
characters. The explicit central-two Jordan bridge in
Section~\ref{sec:geometry}, using
Enguehard's connected-center Jordan block map, ordinary
unipotent block transport under central two-isogeny, and
the actual RSF Lemma 7.17, identifies every regular
height-zero character with an
actual retained source
\begin{equation}
       \widetilde\theta_t=\widetilde\lambda\xi_t,
       \qquad t\in\Z(\widetilde{\mathbf L}^{*})^F_\ell,
                                                               \label{u-all_toral_block_triple_assembly_audit-eq-4}
\end{equation}
and a relative character $\eta$.
Here $\widetilde\lambda$ may be nonunipotent.
The central-defect source block has exactly these central
odd-order twists: its canonical character kills its central
defect group, and the residual derived type-$D$ group has only
two-primary center.  This assertion concerns this source
block, not arbitrary type-$D$ characters.

Use Rossi Lemmas 3.5--3.6 in the connected-center regular group,
and the full $\Lin(U)\rtimes\widehat N$ extension map in
\cite[Proposition~6.8]{CS26}, to define
\begin{equation}
 \widetilde\Omega\bigl(I_{\widetilde L,\widetilde\theta_t}
                                    (\eta)\bigr)
  =\Ind_{\widetilde N_{\widetilde\theta_t}}^{\widetilde N}
       \bigl(\widetilde\Lambda(\widetilde\theta_t)\eta\bigr).
                                                               \label{u-all_toral_block_triple_assembly_audit-eq-5}
\end{equation}
Actual source uniqueness makes \eqref{u-all_toral_block_triple_assembly_audit-eq-5} well-defined across its
source conjugacy classes.  Rossi Hypothesis 3.1 here only
requires classical type and connected center; it adds no
$\ell\geq5$ requirement to Lemmas 3.5--3.6.
The source block in $\widetilde L$ has a unique covering block
in $\widetilde N$ because it is the centralizer of its central
defect subgroup.  The actual Brauer pair and Enguehard's
induction-membership theorem put both sides of \eqref{u-all_toral_block_triple_assembly_audit-eq-5} in the
matched regular blocks.  Their degrees satisfy
\begin{equation}
 \widetilde\chi(1)_\ell
       =|\widetilde G:\widetilde N|_\ell
                         \widetilde\Omega(\widetilde\chi)(1)_\ell.
                                                               \label{u-all_toral_block_triple_assembly_audit-eq-6}
\end{equation}
Matching defect orders therefore gives matching heights.
Regular restrictions have two-power Clifford indices and
multiplicity one, so \eqref{u-all_toral_block_triple_assembly_audit-eq-6} descends to the height-zero subsets.
No parametrization of all positive-height characters is needed.

The covariance in \eqref{u-all_toral_block_triple_assembly_audit-eq-5} is strict under actual normalizer companions
and under every quotient-linear character, including even-order
ones.  Both sides have the same character on $\Z(\widetilde G)$:
Lusztig induction preserves it, and the local extension restricts
to its source.  Thus \eqref{u-all_toral_block_triple_assembly_audit-eq-5} has the full regular covariance and
central scalar properties required below.

\begin{lemma}[Equal constituent inertias and regular semiratios]\label{result-all_toral_block_triple_assembly_audit-676c278b04}
Let $X$ and $Y$ be the matched constituent diagonal orbits under
\eqref{u-all_toral_block_triple_assembly_audit-eq-5}.  Their stabilizers in $D$ agree, say $H$, and their
graph--field orbit stabilizers agree, say $E_X$.
If $\chi\in X$ and $\psi\in Y$ have matching base blocks,
are fixed by the corresponding pure $E_X$ companions, and
extend to their actual pure graph--field inertias, then they
satisfy clauses (i)--(iv) of Ruhstorfer Theorem 2.1.
\end{lemma}
\begin{proof}
Quotient-linear equivariance makes the self-twist subgroups of
$\widetilde\chi$ and $\widetilde\psi$ equal.  Multiplicity-free
Clifford theory identifies these with the annihilators in
$\Lin(U)$ of their constituent inertia groups.  Hence the
groups themselves agree.  The same covariance identifies the
stabilizers of their full quotient-linear orbits under companions,
so $E_X$ agrees.  The assumed pure fixedity gives the two
stabilizer decompositions and the full stabilizer equality in
clauses (i)--(iii).

Choose the Clifford correspondents $\widehat\chi$ and
$\widehat\psi$ below the matched regular characters.  If a
companion $m$ fixes both base constituents, then
$\widetilde\chi^m=\widetilde\chi\nu$ for some
$\nu\in\Lin(U)$.  Equation \eqref{u-all_toral_block_triple_assembly_audit-eq-5} gives
$\widetilde\psi^m=\widetilde\psi\nu|_{\widetilde N}$.
Uniqueness of the respective Clifford correspondents over the
fixed base constituents gives the identical equations for
$\widehat\chi$ and $\widehat\psi$ on their inertia groups.
The common central character noted after \eqref{u-all_toral_block_triple_assembly_audit-eq-6} gives the other
part of clause (iv).  These are genuine character equations;
no equality of unproved geometric component operators is used.
\end{proof}

\paragraph{Selecting matching origins: all diagonal possibilities.}
Write $J\leq D$ for the stabilizer of a base block, so $H\leq J$.
Proposition~\ref{prop:component-certificates} gives a character
in each base block extending to its full diagonal block stabilizer.

If $J=D$, both regular constituent orbits lie in one base block;
the independent global Sp\"ath II Theorem A and local CS
Theorem 6.4 good origins therefore have matching blocks.

For $|D|\leq2$, the ordinary graph--field quotient is cyclic.
In twisted type its generator is $F_p$, with
$\gamma=F_p^f$ on the finite group.  The remaining odd-rank
split case has $q\equiv3\pmod4$, hence $p\equiv3\pmod4$
and $f$ odd; its quotient $\langle\gamma\rangle\times
\langle F_p\rangle\cong C_2\times C_f$ is therefore cyclic.
Source-transversal selection restores the
same base block under every orbit-stabilizing projection.
When $H=J$ its unique constituent is fixed; when $H=1<J$
the block is already diagonal-stable.  Cyclic extension preserves
the actual period relation.  Thus matching origins exist.

Let now $|D|=4$.  The cases $H<J<D$ are exactly
$H=1$, $|J|=2$.  If $E_X$ acts nontrivially on $D$, this is
the transvection or inversion boundary.  The rational-center classification in
Section~\ref{construction-mixed_component_rational_tag_classification}
shows that the surviving character has vector central character
$\omega(z_v)=1$ and an unfolded source; folded rational rows
are not stable under that action.  The retained source component
is $\langle a=\delta_1\delta_2\rangle$ and forces a zero
orthogonal weight space in each packet.  The supported graph
$g$ belongs to the actual CS upper normalizer and pointwise
centralizes $Q$.
The raw-graph orbit lemma in that rational-tag argument is needed
here even when the original returning companion was
$\gamma F_p^j$ or an inverting field alone. Its proof uses
CS Theorem~3.11's component argument with $H=1$ and the
vector kernel; it supplies pure graph stability independently.
The canonical residual-label lemma there retains arbitrary
quarter-core size $k_0$ and the $D_1$ torus edges. Thus Dade
is applied to this supported pure graph, never to a returning
graph--field word whose field part acts nontrivially on $Q$.

The weaker orbit certificate in
Section~\ref{construction-source_graph_kummer_correction} makes the
canonical diagonal source orbit $g$-stable; CS Proposition 6.7
selects its $g$-fixed fully extendible member.
The central-defect Dade argument gives full graph ramification
on its selected global block $B_0$ and its local block $b_0$.
Every regular constituent orbit meets both selected blocks.
In a free diagonal orbit the graph-fixed points are one coset
of $D^g=J$, hence occupy precisely one base-block fibre.
All global and local good origins are graph-fixed and therefore
lie in $B_0,b_0$.  This proves the required base alignment.

For $H=J<D$ there is precisely one constituent in each
base-block fibre of a matched regular orbit.  The source
transversal and the inner restoration lemma make $B_0,b_0$
fixed under every relevant orbit-stabilizing projection.
Their unique constituents are therefore fixed.
If the pure companion quotient is cyclic, extend directly.
Otherwise it contains a graph projection.  Only the vector
line is stable under this projection when $J$ has order two;
when $J=1$ the source component stabilizer is the full
order-four group.  In either case the retained double graph
forces residual zero spaces.  The unfolded rational-center
certificate supplies the same supported pointwise-$Q$ graph.
For completeness, the vector-kernel requirement here follows
already from the noncyclic projection.  A subgroup of
$C_f\times C_2$ not containing the raw graph has an injective
projection to $C_f$ and is cyclic.  Thus the noncyclic case
contains the raw graph and preserves the central character.
In even rank this graph exchanges the two spin central
elements, whose product is $z_v$; in odd rank it inverts a
generator whose square is $z_v$.  In both cases graph
invariance gives $\omega(z_v)=1$.  The rational SO-tag
certificate then excludes its folded row.  This argument
does not extend the free-orbit tag assertion to an unrelated
diagonal-inertia case.
Apply the first two lemmas: both graph-covering blocks remain
fixed under every source-restoring field, and the unique
constituents extend to their full actual graph--field inertia.
This is the step which cannot be replaced by arbitrary diagonal
translation of a good origin.

If $E_X$ acts trivially on $D$, the remaining outer projection
is cyclic: in even-rank split type it is the field group, and
in cyclic-four type the action kernel is cyclic, generated if
necessary by graph times an inverting field.
Existence of a good origin makes this trivial-linear affine
action fix every constituent.  Cyclic extension then gives
matching origins in any chosen base block.  This finishes the
finite list $H\leq J\leq D$.

\begin{theorem}[Block triples on the all-toral height-zero family]\label{result-all_toral_block_triple_assembly_audit-7ce028fa74}
In the exact scope of this construction, the height-zero correspondence
can be selected on one representative $B_0$ of every diagonal
block orbit so that every corresponding pair satisfies
the full block-isomorphic character-triple relation of
Ruhstorfer Theorem 2.1, hence the inductive AM condition for
that block.  Transport by actual diagonal automorphisms gives
the same conclusion for the other blocks in that orbit.
The family is stable under its actual normalizer companions,
and may be restricted to height zero throughout.
\end{theorem}
\begin{proof}
The preceding case analysis and the semiratio lemma prove
clauses (i)--(iv) of that theorem, including the extension
clauses; the new graph-cover argument is used precisely where
independent diagonal translations would be unsafe.

For clause (v), put $X_\chi=\widetilde G_\chi$ and take the
matched diagonal Clifford correspondents
$\widehat\chi,\widehat\psi$.  Their block induction is
defined: the local defect contains the normal toral base $Q$,
and the defect centralizer is contained in its normalizer.
Koshitani--Sp\"ath Theorem B and the actual Brauer pair give
compatibility with intermediate covering and restriction.
The induced local block and $\operatorname{bl}(\widehat\chi)$
cover the same already-matched $B_0$, and the same regular
block covers both of them, by \eqref{u-all_toral_block_triple_assembly_audit-eq-5}.

The component certificate supplies a character of $B_0$
extending to $\widetilde G_{B_0}$.  Gallagher's theorem then
makes every block above $B_0$ in a diagonal intermediate
group invariant under $\widetilde G_{B_0}$.
The two blocks just found must be conjugate under
$\widetilde G$.  A conjugator preserving their unique base
block belongs to $\widetilde G_{B_0}$ and hence fixes them.
They are therefore equal.

For every $G\leq J_1\leq X_\chi$, the irreducible restriction
$\widehat\chi|_{J_1}$ is $X_\chi$-invariant, so its block
is the sole block of $J_1$ covered by
$\operatorname{bl}(\widehat\chi)$.  The local restricted
block induces a block covered by that same block, so it is
this unique block.  This proves every intermediate induction
equation in clause (v), not only its equation at $G$.

Ruhstorfer Theorem 2.1 now supplies $\geq_b$, including
the common central quotient by
$\ker\chi\cap\Z(G)$ and all the block-isomorphism equations.
In this scope the outer graph--field quotient is abelian;
the exceptional $D_4$ nonabelian repair is unnecessary.
Source retention and \eqref{u-all_toral_block_triple_assembly_audit-eq-5}--\eqref{u-all_toral_block_triple_assembly_audit-eq-6} exhaust the height-zero characters
of the selected block and its actual local block.  The matched
origins extend uniquely by the diagonal action in each orbit,
since their diagonal stabilizers agree.  Equivariance under
orbit-stabilizing companions follows from their pure fixedity;
extend to the full stable family by companion transport.
This gives the required equivariant height-zero bijection.

Finally block-isomorphic triples and their scalar and induction
equations are preserved by transporting actual groups and
characters by an automorphism.  Thus a block-diagonal conjugate
of the verified $B_0$ is verified without claiming that an
arbitrary transported origin remains a raw-$E$ good origin.
All constructions use only the family of regular characters
above height-zero constituents.  No positive-height completeness
claim has been added to the CS moving-factor input.
\end{proof}

\paragraph{Domain of the construction.}
The theorem applies to the all-toral source domain stated at
the start of the subsection. The paired $A_1$ moving sources
and small moving ranks use their distinct finite normalizer
constructions. Their respective domains and the strict rank
order of whole-factor calls are specified in
Lemmas~\ref{lem:ordinary-source-decision}
and~\ref{lem:ordinary-strict-rank-edges}; no assertion that all
nonunipotent sources are all-toral is used.

\endgroup

\begin{lemma}[The trivial-relative generic value and its good preimage]
\label{lem:boundary-generic-trivial-good-preimage}
Let $q$ be odd, let $d=1,2$, and fix the actual strong moving torus extension map
$\Lambda$ and its same-map regular lift. Let $\mathbf S$ be the
actual regular Sylow $d$-torus of the moving group $\mathbf K$,
and put
\[
 K=\mathbf K^F,\quad \mathbf T=\C_{\mathbf K}(\mathbf S),
 \quad T=\mathbf T^F,\quad N=\N_K(\mathbf S),
 \quad \widetilde T=\C_{\widetilde K}(\mathbf S),
 \quad \widetilde N=\N_{\widetilde K}(\mathbf S),
 \quad \widehat N=\N_{KE}(\mathbf S).
\]
Here $\widetilde K$ is the actual regular finite group and $E$
is the represented finite field--diagram companion, with its
original defining words. Its normalizing lifts are used in
$\widehat N$; a raw field generator need not normalize $T$.
Use the generic moving
central-triple correspondence $\Omega':\mathcal G_d(K)\to\Irr(N)$
constructed from this lift by \cite[Proposition~4.14]{CS26}, or
by its actual rank-one tensor-product instance, after
$A(d),B(d)$ have been supplied by the MS16 or small type-$A$
source inputs.  For every $\lambda\in\Irr(T)$,
$\psi_\lambda=\Ind_{N_\lambda}^{N}\Lambda(\lambda)$ is a good
local origin and $\chi_\lambda=(\Omega')^{-1}(\psi_\lambda)$ is
a good global origin.  No assumption $\ell\nmid[N:N_\lambda]$
is required.  This generic preimage is not yet the choice in
a prescribed ordinary block fibre.
\end{lemma}
\begin{proof}
Use the fixed parameter map
$\Pi(\lambda,\eta)=\Ind_{N_\lambda}^{N}(\Lambda(\lambda)\eta)$.
If $\psi_\lambda^{te}=\psi_\lambda$, with
$t\in\widetilde T$ and $e\in\widehat N$, the parameter orbit and diagonal
ratio formulas give, after an inner $n\in N$ correction,
\[
 (\lambda,1)=(\lambda^{ne},1^{ne}\nu_t).
\]
Thus $\nu_t=1$, and the source-map equivariance shows that
$t,e$ each fix $\psi_\lambda$.  Since
$\widetilde N=N\widetilde T$, this gives
$(\widetilde N\widehat N)_{\psi_\lambda}
 =\widetilde N_{\psi_\lambda}\widehat N_{\psi_\lambda}$.
The genuine source extension from MS16 Corollary~3.13, or the
corresponding small type-$A$ source construction, induces from
$\widehat N_\lambda$ to
$\widehat N_{\psi_\lambda}=N\widehat N_\lambda$.
Its restriction to $N$ is exactly $\psi_\lambda$, irreducibly,
so this is a genuine extension and retains the actual defining
word $v\widehat F$ on every induced coset.

The generic correspondence has the full actual equivariance
and central-triple relation for every member of $\mathcal G_d(K)$.
As $\widetilde K=K\widetilde N$ and $KE=K\widehat N$, its
stabilizer computation is
\[
 (\widetilde K E)_{\chi_\lambda}
 =K(\widetilde N\widehat N)_{\psi_\lambda}
 =K\widetilde N_{\psi_\lambda}\widehat N_{\psi_\lambda}
 =\widetilde K_{\chi_\lambda}E_{\chi_\lambda}.
\]
The actual-group Butterfly transfer and
\cite[Lemma~2.6(c)]{CS26} restrict the generic central-triple
relation to $KE_{\chi_\lambda}$ and
$\widehat N_{\psi_\lambda}$.
\cite[Lemma~2.6(b)]{CS26} then transfers the genuine extension
of $\psi_\lambda$ to $KE_{\chi_\lambda}$.
In the printed proof of Corollary~4.12(b), the prime-index
hypothesis places $\psi_\lambda$ in the degree-prime-to-$\ell$
domain of $\Omega_{K,\ell}^{-1}$.  Here its inverse is defined
on the entire generic domain, and neither the stabilizer
argument nor this extension transfer uses that hypothesis.
The source map has been fixed before the generic map, and the
selected-source block-fibre alignment is a later independent
step; an arbitrary old global transversal or a completed
ambient block map is not used to obtain this source input.
\end{proof}

\subsection{Positive moving coordinates}\label{construction-all_toral_d1_boundary}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi

This is the positive-cycle companion of
Section~\ref{construction-all_toral_d2_boundary}. It concerns a proper
all-toral source; it does not classify every $d=1$ block as an
already solved case. The named moving inputs are Malle--Sp\"ath,
\emph{Characters of odd degree}, Annals 184 (2016), Corollary
3.13, Proposition 3.20 and Corollary 3.21, and the type-$A$
torus results CS arXiv:1305.6407, Proposition 5.9 and Corollary
5.14. The actual finite bridge is the proof of CS
arXiv:2410.20392v2, Sections 6.A--6.B.

\begin{lemma}[Positive moving coordinates]\label{result-all_toral_d1_boundary-3e68a16405}
Let $S$ have $k$ independent positive one-coordinate cycles
in a moving quadratic space of dimension $2k$. Then its
moving simply connected factor and toral centralizer are
\[
 K=\Spin_{2k}^{+}(q),\qquad T=C_K(S),\qquad |T|=(q-1)^k
\]
with the usual central-isogeny convention for rational torus
orders. This is a regular Sylow $1$-torus of $K$. For $k=2,3$,
\begin{equation}
 K=SL_2(q)\times SL_2(q),\qquad K=SL_4(q),
                                                        \label{u-all_toral_d1_boundary-eq-1}
\end{equation}
respectively. A noncyclic remaining source has $k\geq2$.
\end{lemma}
\begin{proof}
The Frobenius acts as $q$ on each independent coordinate.
No $D_k$ root $\pm e_i\pm e_j$ vanishes on $S$, so the
centralizer is toral. The moving form is positive. The
$\Phi_1$ multiplicity in the $D_k^+$ order polynomial is $k$.
The root-data isomorphisms $D_2=A_1+A_1$ and $D_3=A_3$
give \eqref{u-all_toral_d1_boundary-eq-1} with split finite forms. One coordinate gives a
cyclic toral base and relative quotient of order two, and
thus cyclic defect at odd $\ell\mid q-1$.
\end{proof}

\begin{lemma}[Full-domain strong moving maps]\label{result-all_toral_d1_boundary-9b4c4d1cf0}
For every $k\geq2$, the moving factor has a strong
graph--field normalizer-equivariant extension map
$T\lhd N_K(S)$ on all torus characters. Its values genuinely
extend to their graph--field source inertia, retaining
the free-field defining word
\begin{equation}
 \widehat\Lambda(\lambda)(v\widehat F)=1.              \label{u-all_toral_d1_boundary-eq-2}
\end{equation}
There is a full regular quotient-linear and graph--field
equivariant torus extension map. The full generic moving
correspondence to $\Irr(N_K(S))$ preserves central character
triples, including the moving central element $h_0$.
\end{lemma}
\begin{proof}
For $k\geq4$, the strong map is the literal $d=1$ case of
MS16 Corollary 3.13. Lemma 3.12 supplies \eqref{u-all_toral_d1_boundary-eq-2}, Proposition
3.4 performs the quotient by the actual free-field word,
and Proposition 3.20 and Corollary 3.21 supply the regular
quotient-linear map and maximal extendibility. MS16 Theorem
3.18 supplies the all-character local good transversal;
its relative-Weyl-group construction is on all local labels.
These are $A(1)$ and $B(1)$ for this regular moving torus.
\cite[Proposition~4.14]{CS26}, whose statement allows $d\geq1$
and is not restricted to $d\geq3$ in type $D$, therefore
supplies the full generic central-triple correspondence.
The fixed strong source map and this full generic central-triple
correspondence give the good preimage of its trivial relative value
by Lemma~\ref{lem:boundary-generic-trivial-good-preimage}.  This uses
the generic inverse, not Corollary~4.12(b) outside its stated
prime-index domain.

For $k=3$ use \cite[Proposition~5.9]{CS13A} for $SL_4(q)$.
Its statement is on all characters of the torus and retains
$v\widehat F$ in the kernel. Corollary 5.14 supplies the
regular map. \cite[Proposition~4.14]{CS26} is applicable with
type $A_3$ and $d=1$, and its generic correspondence includes
all relative labels, not merely those selected by one prime.

For $k=2$ apply the rank-one type-$A$ result to each split
torus in $SL_2(q)$. The two Chevalley lifts $n_1,n_2$ satisfy
\begin{equation}
 n_i^2=-I_i,\qquad F_p(n_i)=n_i,\qquad [n_1,n_2]=1.
                                                        \label{u-all_toral_d1_boundary-eq-3}
\end{equation}
Tensor their extensions, making the same choice on identical
labels. Place permutation gives the genuine factor-interchange
operator. Thus the field and graph finite words are retained.
The scalar on $h_0=(-I_1,-I_2)$ is the product of the two
prescribed scalars.

For any odd $\ell\mid q-1$, the rank-one split normalizer has
degrees one and two, all of $\ell'$-degree. Its generic global
set is $1$, Steinberg, split semisimple-series characters of
degree $q+1$, and the split quadratic exceptional constituents
of degree $(q+1)/2$. The nonsplit degrees $q-1$ and
$(q-1)/2$ are divisible by $\ell$ and are excluded. Consequently
the established rank-one type-$A$ correspondence covers this
whole generic domain. Tensor products and place permutation
preserve the central-triple equality and its $h_0$ scalar.
The rational common-centre subgroup induced by the actual
type-$D$ embedding is obtained by restricting these genuine
representations, rather than declaring the two central factors
independent.
\end{proof}

\begin{proposition}[The proper all-toral $d=1$ bridge]\label{result-all_toral_d1_boundary-476181cf61}
Let $G=\Spin_{2n}^{\epsilon}(q)$, $n\geq5$. Suppose its
source torus $S$ has $k\geq2$ positive moving coordinates
and a residual rank $r=n-k\geq1$. A residual rank-one
torus must be negative: a positive rank-one torus belongs
to the full $\Phi_1$ moving centre and must be counted in
$k$. Then the actual all-toral normalizer has the source
transversal, genuine upper source extensions, local good
transversal and full regular extension map constructed in
CS Sections 6.A--6.B.
\end{proposition}
\begin{proof}
Let $U$ be the zero-weight residual space and $V$ the
positive moving space. The group $M$ is the actual Spin
inverse image of $S(O(U)\times O(V))$; its connected rational
points need not equal the product of the two rational simply
connected factors. The factor signs are $\epsilon_U=\epsilon$
and $\epsilon_V=+$. Their numbering satisfies CS Notation
5.1, and its ranks two and three are the actual groups in
Definition 3.17.

In the finite argument of CS Sections 6.A--6.B, the numerical
Assumption 6.1 provides a strong moving torus map, its full
generic central-triple correspondence, and the good preimage
of its trivial relative label. The preceding lemma gives
these exact inputs for the present positive moving factor.
Theorem 5.20 concerns $M$ independently of $d$. Proposition
6.3 then uses normal-product Clifford theory, and its resulting
Theorem 6.4, Corollary 6.5 and Propositions 6.7--6.8 have
the same finite proofs. In particular, the proof of 6.7
establishes extension from $C=L$ to its actual upper inertia
before restricting the finite extension map. The torus map
retains \eqref{u-all_toral_d1_boundary-eq-2}, and the exact Lemma 6.11 transport retains the
actual graph--field relation in the original group.

The identity $N_G(S)=N_M(S)$ follows because $U$ is the
zero-weight space of $S$; every normalizer preserves it.
It does not require $S$ to be Sylow in the whole group.
No blanket claim that $d=1$ is an already solved case, and
no substitution of a raw field for a transported companion,
is used here.
\end{proof}

\paragraph{Which source extension survives transport.}
The preceding finite source transversal is first constructed
in the adapted group. For the actual noncyclic graph--field
boundary used in the Dade certificate, the canonical source
kills $h_0$, and its full upper extension is normalized to
kill both $h_0$ and the actual word $vF_q$ before applying
CS Lemma 6.11(d.ii). In the cyclic branch 6.11(d.iii),
one uses the genuine extension of the selected local good
character; the trivial-relative-label restriction has
source multiplicity one, so its canonical source extension
is extracted as an invariant subrepresentation. The
cyclic conclusion is not asserted to be a literal
isomorphism of source upper groups. In the present $d=1$
positive moving case, the split ambient form has $v=1$;
the twisted ambient form has cyclic ordinary field--graph
projection.

\paragraph{Rank four.}
The proper noncyclic boundary with $r,k\geq2$ is $r=k=2$.
The moving lemmas remain valid, but the ambient $M$ proof
must be justified for total rank four separately from the
literal rank bound in CS Notation 5.1. The standard order-two
graph input is established in Section~\ref{construction-rank_four_two_factor_bridge}.
The full $S_3$ triality group is not substituted for that
order-two graph input.

\endgroup

\subsection{\texorpdfstring{The moving factor at $d=2$}{The moving factor at d=2}}\label{construction-all_toral_d2_boundary}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi

\paragraph{Hypotheses and inputs.}
We use Malle--Sp\"ath, \emph{Characters of odd degree},
Annals 184 (2016), Corollary 3.13, Propositions 3.4, 3.20,
and Corollary 3.21; and Cabanes--Sp\"ath,
\emph{Equivariant character correspondences and inductive McKay
condition for type A}, arXiv:1305.6407, Proposition 5.9,
Corollary 5.14, and its type-$A$ character correspondence.
The type-$D$ construction to be supplied with these inputs is
CS arXiv:2410.20392v2, Sections 6.A--6.B. Its source group
$M$ is the actual rational two-factor Spin group, not the
product of its two simply connected rational factors.

\begin{lemma}[The moving factor at $d=2$]\label{result-all_toral_d2_boundary-177eb97433}
Let $S$ have $k$ independent negative one-coordinate cycles
in a type-$D$ moving space of dimension $2k$. Then
\[
 K=\Spin_{2k}^{(-1)^k}(q),\qquad
 T=C_K(S),\qquad |T|=(q+1)^k,
\]
up to the usual central isogeny convention for rational torus
orders. The torus is Sylow $2$ and regular in this moving
factor. In the noncyclic-defect case $k\geq2$.
For the two small moving ranks,
\begin{equation}
 K\cong SL_2(q)\times SL_2(q)\quad(k=2),
 \qquad K\cong SU_4(q)\quad(k=3).
                                                        \label{u-all_toral_d2_boundary-eq-1}
\end{equation}
\end{lemma}
\begin{proof}
The finite Frobenius has signed action $-1$ on the $k$
orthogonal coordinates. Distinct coordinate restrictions
on $S$ are independent and nonzero, so no root
$\pm e_i\pm e_j$ vanishes. Its determinant is $(-1)^k$,
which gives the displayed rational type. The $\Phi_2$
multiplicity in
$\prod_{i=1}^{k-1}(X^{2i}-1)(X^k-(-1)^k)$ is $k$.
This equals the rank of the displayed torus. The accidental
root-data isomorphisms $D_2=A_1+A_1$ and $D_3=A_3$
give \eqref{u-all_toral_d2_boundary-eq-1}, including the negative $D_3$ form.
For odd $\ell\mid q+1$, a single moving coordinate has a
cyclic toral base and a relative group of order two;
its defect is cyclic. Thus the remaining noncyclic case
has $k\geq2$.
\end{proof}

\begin{lemma}[Strong moving torus maps retain the finite period]\label{result-all_toral_d2_boundary-4ef5222e06}
For every moving rank $k\geq2$ there is a graph--field
normalizer-equivariant extension map $T\lhd N_K(S)$
whose values extend to their full graph--field source
inertia. In the free field model, write $v$ for the
canonical torus twist and $\widehat F$ for its defining
field--graph word. The extensions satisfy
\begin{equation}
 \widehat\Lambda(\lambda)(v\widehat F)=1
                 \qquad(\lambda\in\Irr(T)).           \label{u-all_toral_d2_boundary-eq-2}
\end{equation}
There is also a full regular quotient-linear and
graph--field-equivariant moving torus extension map,
and maximal extendibility to the regular moving normalizer.
\end{lemma}
\begin{proof}
For $k\geq4$ these are exactly MS16 Corollary 3.13,
Proposition 3.20, and Corollary 3.21. The $d=2$ type-$D$
case is included explicitly in the proof of its Theorem
3.7: the rational Tits subgroup is $V$ or $C_V(\gamma)$.
MS16 Lemma 3.12 proves the precise normalization \eqref{u-all_toral_d2_boundary-eq-2},
and Proposition 3.4 quotients by this actual defining
word under the Lang transport. It does not replace
the adapted field by a raw field of artificially declared
period.

For $k=3$, apply the literal type-$A$ Proposition 5.9
to $SU_4(q)$ under \eqref{u-all_toral_d2_boundary-eq-1}. It gives both normalizer-field
covariance and a genuine extension with
$v\widehat F_1$ in its kernel. Corollary 5.14 gives the
regular quotient-linear map. These statements concern
all torus characters, not only odd-degree constituents.

For $k=2$, apply the same rank-one type-$A$ theorem to
each $SL_2(q)$ nonsplit torus. In physical Chevalley
coordinates its normalizer has generator $n_i$ with
$n_i^2=-I_i$ and $F_p(n_i)=n_i$. The two physical lifts
commute, since the two $A_1$ factors are a direct product.
Take tensor products of the rank-one extensions and use
the same choice on identical torus labels. The factor
interchange acts by place permutation, yielding its
genuine extension. The common field operator is the
tensor product of the two rank-one field operators.
Consequently the product defining word has value one
by \eqref{u-all_toral_d2_boundary-eq-2} on each factor. The actual nontrivial square
$n_i^2=-I_i$ is retained; it is not set to one in this
construction. Quotient-linear and regular diagonal
covariance come from the rank-one regular maps and
remain true under restriction to the induced actual
regular embedding. In particular the scalar on the
moving central element $h_0=(-I_1,-I_2)$ is the product
of the two prescribed central scalars.
\end{proof}

\begin{lemma}[Small moving generic correspondences have the full domain]\label{result-all_toral_d2_boundary-b95619c779}
For $k=2,3$, the moving maps needed by CS Section 6.A
exist on the full generic moving set, with centrally
isomorphic character triples and prescribed central
characters. For $k=2$ this is a product of the actual
rank-one nonsplit-torus correspondences; for $k=3$ it
is the type-$A$ instance of \cite[Proposition~4.14]{CS26} with
$d=2$.
\end{lemma}
\begin{proof}
The type-$A$ conditions $A(2)$ and $B(2)$, including
the strong torus map just proved, give the $k=3$
statement directly from Proposition 4.14. Its statement
allows $d\geq1$ and types other than $D$; its construction
uses all generic relative labels.

For rank one and any odd $\ell\mid q+1$, all characters
of the nonsplit torus normalizer have degree one or two
and are therefore $\ell'$-characters. The generic global
domain consists precisely of $1$, the Steinberg character,
the nonsplit semisimple-series characters of degree
$q-1$, and their quadratic exceptional constituents of
degree $(q-1)/2$. The split semisimple-series degrees
$q+1$ and $(q+1)/2$ are divisible by $\ell$ and are
excluded. Hence this generic domain is exactly the
rank-one $\ell'$-domain, and the established type-$A$
correspondence applies to its entire local normalizer.
Its central character equality is part of the named
character-triple correspondence.

Tensor the two rank-one correspondences. Matching
projective representations have the same central
$(-I_i)$ scalars. Tensor products therefore match the
scalar on $h_0=(-I_1,-I_2)$ as well. Choosing identical
models on identical factors and using place permutation
extends this correspondence to the factor interchange.
This is the standard tensor construction for direct
products and their permutation overgroups, and can
then be restricted to the actual subgroup induced by
the type-$D$ normalizer.
\end{proof}

\begin{proposition}[The proper all-toral bridge for $d=2$, $n\geq5$]\label{result-all_toral_d2_boundary-f29575800b}
Let $G=\Spin_{2n}^{\epsilon}(q)$, $n\geq5$, and let
$S$ be an all-toral source with moving rank $k\geq2$
and residual rank $r=n-k\geq1$. The residual rank-one
torus is required to have positive sign; otherwise it
is another moving negative coordinate and belongs in
$k$. Then the CS constructions of Theorem 6.4,
Corollary 6.5, and Propositions 6.7--6.8 apply to
the actual normalizer $N_G(S)$, with $d=2$ replacing
their stated numerical Assumption 6.1. In particular
the source transversal extends genuinely to its full
actual graph--field normalizer, retaining the free
field defining word.
\end{proposition}
\begin{proof}
The group $M$ is the actual inverse image of
$S(O(U)\times O(V))$, with ranks $r,k$, numbered to
satisfy CS Notation 5.1. That notation permits ranks
one, two and three and defines their groups using the
actual small-rank root-data isomorphisms. The only
uses of $d\geq3$ and moving rank at least four in
Sections 6.A--6.B are to obtain the moving torus
maps, moving full generic correspondence, and its
trivial-relative-label good-character preimage.
The preceding two lemmas supply these same inputs
for $d=2$ and every $k\geq2$.

For the last input, apply
Lemma~\ref{lem:boundary-generic-trivial-good-preimage} to the
fixed strong torus map and its full generic correspondence.
The parameter equality forces the diagonal ratio to be one;
the genuine source extension induces to the local inertia,
and the generic central-triple relation transfers it to the
moving global preimage.  The inverse is defined even when
$\ell\mid[N:N_\lambda]$.  This supplies exactly the input
used in the proof of CS Lemma~6.6, before any prescribed
ordinary block-fibre choice.

The remainder of Proposition 6.3 is finite normal-product
Clifford theory, and Theorem 5.20 for $M$ has no $d$
or source-torus hypothesis. The proofs of 6.4--6.8
therefore give the stated constructions. Their
transversal source extension is explicitly proved
before restricting to the finite source map. The
shared Spin Lang fibre and the Table 5.1 graph/field
words are the same actual finite groups in this
application. The moving normalization \eqref{u-all_toral_d2_boundary-eq-2}, followed
by the exact CS Lemma 6.11 transport, retains the
defining finite word. The natural zero-weight-space
argument gives $N_G(S)=N_M(S)$ independently of
ambient Sylow maximality of $S$.
\end{proof}

\paragraph{Which source extension survives transport.}
The source transversal is constructed in the actual adapted
finite group. In the noncyclic original graph--field branch
needed for the Dade certificate, the canonical source kills
$h_0$; its genuine upper extension is normalized to kill
both $h_0$ and $vF_q$ before the quotient in CS Lemma
6.11(d.ii). The strong moving normalization \eqref{u-all_toral_d2_boundary-eq-2} is retained
in that step. In the cyclic branch 6.11(d.iii), the selected
local good character extends to its actual inertia by
cyclicity; the trivial-relative-label source restriction
has multiplicity one and extracts the required canonical
source extension. Cyclicity does not assert a literal
isomorphism of the adapted and original source upper groups.

\paragraph{The ambient rank-four boundary is separate.}
The preceding proposition does not use CS Notation 5.1
outside its literal total-rank hypothesis $n\geq5$.
For $n=4$, $d=2$, noncyclic defect and residual rank
at least two leave moving rank $k=2$, residual rank
$r=2$. The moving lemmas are still actual and valid. The
separate note Section~\ref{construction-rank_four_two_factor_bridge}
proves the rank-four finite character argument for the
standard order-two graph and its order-two source-line
stabilizer. Full $D_4$ triality must not be silently replaced
by that graph group. Trivial and full source-line stabilizers
and triality fixed-point groups retain their separate argument.

\endgroup

\subsection{The only small doubly regular moving factors}\label{construction-decorated_cyclic_moving_bases}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi

\paragraph{The full orthogonal-factor map.}
Existence of cyclic-defect iAM does not by itself supply a map
preserving the regular source, its trivial relative branch, every
quotient-linear translate, and all actual mixed diagonal--field
triples. This construction replaces that inference by a small moving-factor
construction. Its application is the $d\geq3$ common-graph combined
row, with orthogonal toral weight $w_O=1$ and a residual core.
The whole residual-plus-moving group $G_O$ is not identified with
the small moving factor below.

\begin{lemma}[The only small doubly regular moving factors]\label{result-decorated_cyclic_moving_bases-2700efa2e6}
Put $\delta=d/\gcd(d,2)$. If $\delta<4$, $d\geq3$ and the
moving source has one orthogonal toral cycle, the possibilities are
\begin{equation}
\begin{array}{c|c|c|c}
d&\delta&K_1&\text{type-A effective order}\\\hline
4&2&{}^2D_2(q)=SL_2(q^2)&2\text{ over }q^2\cr
3&3&D_3(q)=SL_4(q)&3\cr
6&3&{}^2D_3(q)=SU_4(q)&3.
\end{array}                                                   \label{u-decorated_cyclic_moving_bases-eq-1}
\end{equation}
The torus is a Sylow torus of the stated effective order in each
factor. Its finite normalizer quotient is $C_2,C_3,C_3$ respectively.
\end{lemma}
\begin{proof}
The moving signed cycle is positive for odd $d$ and negative for
even $d$, of length $\delta$. These are precisely the rational
forms in \eqref{u-decorated_cyclic_moving_bases-eq-1}. The ordinary root isomorphism $D_3=A_3$ identifies
the negative form with the unitary form. A negative two-cycle on
the two $A_1$ roots gives restriction of scalars of $SL_2$, namely
$SL_2(q^2)$. The torus orders have the required primitive factors
$\Phi_4(q)$, $\Phi_3(q)$ and $\Phi_6(q)$. In the two rank-three
type-A models the natural moving cycle has length three and the
residual coordinate has length one. In rank one over $q^2$ it is
the nonsplit two-cycle. Thus the residual ranks in the original
CS type-A normalizer construction are $0,1,1$, within its literal
Sylow hypotheses. The Weyl quotients follow from those same cycles.
\end{proof}

\begin{lemma}[All local characters lie in the ordinary McKay domain]\label{result-decorated_cyclic_moving_bases-a2eb4267be}
For the factors and torus normalizers $N_1$ in \eqref{u-decorated_cyclic_moving_bases-eq-1}, every
irreducible character of $N_1$ has degree prime to $\ell$.
The canonical generic torus family in $K_1$ is exactly its
ordinary McKay domain.
\end{lemma}
\begin{proof}
The torus is abelian and normal, with quotient of order two or
three. Clifford degrees divide that quotient. In the $d=4$ case
$\ell\geq5$, and in the order-three cases $\ell\geq7$. Thus every
local degree is prime to $\ell$. The canonical Sylow-torus
McKay parametrization of Malle identifies its whole local domain
with the generic torus family globally. There is no need here to
enlarge a height-zero map to positive-height generic labels.
For $SL_2(q^2)$ this can also be read directly: the global domain
is $1$, Steinberg, and the nonsplit-torus characters, including
the two quadratic exceptional constituents; split-torus degrees
are divisible by $\ell$.
\end{proof}

\begin{proposition}[The precise decorated moving-factor inputs]\label{result-decorated_cyclic_moving_bases-519da794aa}
Each factor in \eqref{u-decorated_cyclic_moving_bases-eq-1} has the following inputs with its actual
natural companions: a canonical regular generic bijection to
all $\Irr(N_1)$, full regular quotient-linear and graph--field
covariance, centrally isomorphic triples for every corresponding
simply connected pair, and a torus-source extension map whose
values extend to their full actual graph--field inertias.
All retained quotient-linear translates and relative labels,
including the regular trivial relative family, are included.
\end{proposition}
\begin{proof}
Use the actual type-A construction in Cabanes--Sp\"ath,
\emph{Equivariant character correspondences and inductive
McKay condition for type A}, arXiv:1305.6407. The source input
is Proposition~5.9, the local good origin is Proposition~5.13,
and the regular torus-map construction is Section~5.6. In its
adapted model every source value has a full inertia extension
with the literal central word $v\widehat F_1$ in its kernel.
The Lang transporting element belongs to the special linear
group. These are source and normalizer statements, not merely
the conclusion that a simple type-A group is iAM-good.

The regular global map is specifically CS Theorem~6.1. Its
proof, Section~6, writes the global and local characters using
the same semisimple, unipotent and relative labels
$(s,\lambda,\eta)$, and proves the full quotient-linear formula
at the end of that proof. Hence it has the required source
and quotient-linear covariance. Choose good constituents
orbitwise in matched
regular orbits. The character-triple criterion gives the full
$\geq_c$ relation; only the ordinary relation is needed at this
moving-factor stage. Quotient-linear semiratios are retained by
restriction to the chosen multiplicity-one isotypic spaces.
The preceding lemma shows that the ordinary McKay domain already
contains every local relative label. In particular the regular
trivial-relative family is preserved as a family, with no
extra choice of an unrelated cyclic-block bijection.

The companion identification is literal. On $D_3$ the natural
orthogonal graph is the type-A inverse-transpose graph, up to
its fixed pinned root identification. Fields are the usual
scalar fields. On ${}^2D_2(q)$ the root swap is the $q$-field
on $SL_2(q^2)$; its full actual field group is the same cyclic
field group, not a newly independent graph generator. The
defining finite words are those retained by Proposition~5.9
and its Lang transport. Hence this input includes the original
mixed diagonal--field actions required by Butterfly transfer.
\end{proof}

\begin{lemma}[The trivial relative value itself is a good origin]\label{result-decorated_cyclic_moving_bases-94c7e699ab}
Let $\Lambda$ be the source map of CS Proposition~5.9 for one
of the small factors in \eqref{u-decorated_cyclic_moving_bases-eq-1}. For every torus character $\xi$,
the character
\begin{equation}
          \psi_\xi=\operatorname{Ind}_{(N_1)_\xi}^{N_1}
                                      \Lambda(\xi)              \label{u-decorated_cyclic_moving_bases-eq-2}
\end{equation}
has the diagonal--field stabilizer decomposition and extends
to its actual graph--field inertia, with the literal defining
word $v\widehat F_1$ in the kernel. The full $\geq_c$ map
of the preceding proposition can be chosen so that every
preimage of \eqref{u-decorated_cyclic_moving_bases-eq-2} is a global good origin.
\end{lemma}
\begin{proof}
In CS Proposition~5.12 take $\eta_0=1$ and choose every cyclic
base extension and every permutation character to be trivial.
Its resulting character $\eta$ is then $1$. The proof of
Proposition~5.13 now applies to $\psi_\xi$ itself. Explicitly,
after the normalizer conjugation restoring the source, a mixed
diagonal--field stabilizer gives
\[
                     1=1^w\nu.
\]
Thus $\nu=1$, so both its diagonal and its field part stabilize
the same character. The extension is the induction of the
genuine source-inertia extension of Proposition~5.9; the relative
representation is trivial. Its central defining word is killed
on every induced coset.

For the last assertion, construct the simply connected map from
the fixed regular CS Theorem~6.1 map by matched good origins.
A diagonal orbit containing a value \eqref{u-decorated_cyclic_moving_bases-eq-2} has that value as a good
origin. Its source torus restriction is unique. Diagonal action
on the extension changes the relative label from $1$ to $\nu$;
another value with relative label $1$ is the same character by
CS Proposition~5.10. Hence no incompatible prescriptions occur
in that orbit. Match it with a global good origin in its regular
image and extend the map equivariantly. The full $\geq_c$ relation
and the equality of the actual stabilizers transfer extension
of the local good origin to the global origin. This is the
finite-group argument of CS Corollary~4.12(b), with the small
type-$A$ source map providing its local input.
\end{proof}

\paragraph{How to obtain the whole $G_O$ input.}
The small factor $K_1$ is inserted into the actual two-factor
maximal-rank group $M$ of CS Section~5, with the residual
orthogonal core as the other factor. Theorem~5.20 already
includes these small factor ranks. The proof of CS
Proposition~6.3(c) is the formal Rossi normal-subgroup transfer;
once the decorated $K_1$ input above is supplied, its use is
independent of the printed sufficient bound $\operatorname{rank}
K_1\geq4$. The proof of Theorem~6.4 then transfers the actual
good transversal, with the same finite loop. Lemma~4 supplies
the additional good-preimage hypothesis used in Lemma~6.6;
one cannot replace it by ordinary McKay counting. The
source-extension argument of Section~6.B therefore applies
with the full torus-source map above and the trivial regular
relative family kept fixed.

Apply the regular global block correspondence, exact central-defect
block content and height-zero source retention of
Section~\ref{construction-all_toral_block_triple_assembly_audit}
to $G_O$ itself with the decorated small moving inputs just
constructed, as specified in Lemma~\ref{lem:ordinary-strict-rank-edges}.
Its graph-cover Dade argument and block-triple criterion give
the whole-$G_O$ canonical-normalizer map. This is an application
of that explicit assembly with new small moving inputs; it is
not a deduction that a proper-subgroup CS map was already a
whole-$G_O$ correspondence.

For $w_O=0$ the auxiliary factor has defect zero and its local
group is itself. For $w_O\geq2$, the common-graph residual rank
is at least two and $\delta w_O\geq4$, so the all-toral moving
input proved above applies directly. This supplies the exact
decorated cyclic moving bases in the $d\geq3$ combined row.
The $d=1,2$ rows and a full $D_4$ triality upper group are not
silently included by \eqref{u-decorated_cyclic_moving_bases-eq-1}.

\endgroup

\subsection{Low-rank unfolded source classification}\label{construction-decorated_low_rank_all_toral_bases}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi
\ifcsname GU\endcsname
\renewcommand{\GU}{\operatorname{GU}}
\else
\newcommand{\GU}{\operatorname{GU}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname SU\endcsname
\renewcommand{\SU}{\operatorname{SU}}
\else
\newcommand{\SU}{\operatorname{SU}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi

\paragraph{Scope and required decoration.}
This construction concerns the whole residual-plus-orthogonal-moving factor
$G_O$ of rank at most three, at $d=1,2$. It does not replace $G_O$
by a proper Sylow-torus subgroup. The required map includes the
canonical source and all its odd central twists, all height-zero
relative labels, full regular quotient-linear covariance (including
quadratic twists), actual mixed diagonal--field centrally isomorphic
triples, and a chosen good preimage of the trivial relative family.
Existence of a cyclic-defect iAM bijection alone does not give this
decoration.

\begin{lemma}[Low-rank unfolded source classification]\label{result-decorated_low_rank_all_toral_bases-ce05bc6839}
Put $\nu=1$ for $d=1$ and $\nu=-1$ for $d=2$. In the balanced
quasi-isolated quarter row, after deleting all multiplicity-two
moving scopes, a remaining factor of rank at most three has two
one-dimensional orthogonal packets, and possibly one inactive
quarter coordinate. Write $\delta_1,\delta_2$ for their orthogonal
form signs. An orthogonal coordinate is active exactly when
$\delta_i=\nu$.

If neither is active, the remaining block has defect zero. If both
are active, the rank-two case is $A_1\times A_1$ with its literal
Sylow torus; the rank-three case has type $A_3$ effective order two
and a literal Sylow effective-order-two torus. If exactly one is
active and the quarter coordinate is present, then
\begin{equation}
 \begin{array}{c|c|c|c}
 d&G_O&q\pmod4&\text{canonical source}\\\hline
 1&\SL_4(q)&3&S(\GL_2(q)\times\GL_2(q))\\
 2&\SU_4(q)&1&S(\GU_2(q)\times\GU_2(q)).
 \end{array}                                                   \label{u-decorated_low_rank_all_toral_bases-eq-1}
\end{equation}
Its canonical defect is one cyclic odd-primary coordinate.
If the pointwise-source double graph has a nonzero residual
orthogonal axis in each packet, neither packet can be active in
these ranks.
\end{lemma}
\begin{proof}
The balanced row has equal orthogonal multiplicities. In these
ranks their common multiplicity is one. A moving quarter packet
has even rank and has already been removed; a surviving quarter
core can therefore only have rank one. Its centre is prime to
$\ell$: its effective type-$A$ order is two, whereas $d=1,2$.
Consequently it has form sign $\epsilon_A=-\nu$. The ambient form
is $\delta_1\delta_2\epsilon_A$. With exactly one active coordinate
this is $\nu$, giving the split or unitary type-$A_3$ models in \eqref{u-decorated_low_rank_all_toral_bases-eq-1}.
With both active coordinates it is $-\nu$, so their type-$A$
effective order is two. The signed cycle consists of two
length-two effective-order-two coordinates, a Sylow torus.
With neither active, every source centre coordinate is an
$\ell'$ coordinate. The relative quotients here have order
dividing eight and $\ell$ is odd, so the zero-coordinate case
has defect zero and the one-coordinate case is cyclic.

For the last assertion, a pointwise-source odd orthogonal
reflection must be supported on a zero natural source weight.
There must be such a zero weight in each packet. A rank-one
packet then cannot also contain a nonzero source weight.
\end{proof}

The literal Sylow cases in the lemma use the finite constructions
of Cabanes--Sp\"ath, arXiv:1305.6407, Propositions~5.9 and 5.13
and Theorem~6.1. In rank two use the two rank-one factors and their
actual field/permutation companions. In rank three the effective
order is two, and the torus Weyl quotient has order eight, prime
to every odd $\ell$. Every local character is therefore in the
ordinary McKay domain. Proposition~5.13 with relative label $1$
gives that label itself as a good origin; the defining word
$v\widehat F_1$ is retained. Theorem~6.1 uses the same regular
source and relative labels and includes its full quotient-linear
formula. The whole-$G_O$ input in these particular Sylow cases
is thus literal, rather than an extrapolation of arbitrary
type-$A_3$ iAM at $\ell=3$.

\begin{lemma}[The two primitive-eighth-root cuspidal packets]\label{result-decorated_low_rank_all_toral_bases-d797a4929a}
In \eqref{u-decorated_low_rank_all_toral_bases-eq-1} put $\epsilon=1$ in the split case and $\epsilon=-1$
in the unitary case, and $x=\epsilon q$. Let $a$ be a primitive
eighth root of unity. Then $x\equiv3$ or $7\pmod8$. The four
eigenvalues
\begin{equation}
                   a,-a,a^{-1},-a^{-1}                        \label{u-decorated_low_rank_all_toral_bases-eq-2}
\end{equation}
form two distinct orbits of length two under $z\mapsto z^x$.
Negation exchanges those two orbits. They label distinct regular
cuspidal characters $\rho,\rho'$ of $\GL_2^\epsilon(q)$, and
\begin{equation}
                         \rho'=\rho\eta_{\det},               \label{u-decorated_low_rank_all_toral_bases-eq-3}
\end{equation}
where $\eta_{\det}$ is its quadratic determinant character.
Their degrees are $q-\epsilon$, and they have central
$\ell$-defect when $\ell\mid q-\epsilon$.
\end{lemma}
\begin{proof}
In the split case $q\equiv3\pmod4$, and in the unitary case
$-q\equiv3\pmod4$; hence $x$ is $3$ or $7$, never $5$, modulo
eight. For $x=3$ the orbits are
$\{a,-a^{-1}\}$ and $\{-a,a^{-1}\}$; for $x=7$ they are
$\{a,a^{-1}\}$ and $\{-a,-a^{-1}\}$. This proves distinctness
and the negation assertion. The usual regular torus character
parametrization of $\GL_2^\epsilon(q)$ then gives the two
cuspidal characters. Central duality for the scalar $-1$ gives
\eqref{u-decorated_low_rank_all_toral_bases-eq-3}, including in the unitary model with signed Frobenius.
Their degree $q-\epsilon$ follows from the torus of order
$q^2-1$. Since
$|\GL_2^\epsilon(q)|_\ell=(q-\epsilon)_\ell^2$, the defect
is exactly its scalar-centre $\ell$-part.

Under $\Spin_6\cong\SL_4$ the exterior-square orthogonal
eigenvalues of \eqref{u-decorated_low_rank_all_toral_bases-eq-2} are $1,1,-1,-1,i,-i$, after choosing
$a^2=i$. Thus these are the actual orthogonal quasi-isolated
labels under discussion, not a newly introduced semisimple row.
The signed unitary eigenvalue rule is $z\mapsto z^{-q}$,
which is precisely the operation used above.
\end{proof}

\begin{proposition}[A genuine full source extension with its quadratic
regular selftwist retained]\label{result-decorated_low_rank_all_toral_bases-3938501a91}
Let $X=\GL_2^\epsilon(q)^2$,
$C=S(\GL_2^\epsilon(q)^2)$, and $\Sigma=\rho\otimes\rho'$.
Its restriction $\lambda=\Sigma|_C$ is irreducible and invariant
under $X$. The actual block swap $w$ has determinant one and
order two. Then
\begin{equation}
 \Sigma^w=\Sigma\eta_{\rm tot},\qquad
 W_\Sigma=1,\qquad W_\lambda=\langle w\rangle\cong C_2,
                                                               \label{u-decorated_low_rank_all_toral_bases-eq-4}
\end{equation}
where $\eta_{\rm tot}$ is quadratic on the total determinant.
The character $\lambda$ extends genuinely to its full actual
graph--field normalizer inertia. One may choose its normalizer
extension as a good trivial-relative value. The corresponding
regular source construction retains every character of $X/C$.
\end{proposition}
\begin{proof}
A total determinant twist fixes $\Sigma$ only if it fixes
each of its two ordered cuspidal factors. A scalar preserving
either length-two orbit in \eqref{u-decorated_low_rank_all_toral_bases-eq-2} is one: the nontrivial scalar
$-1$ exchanges the orbits, and multiplication by $i$ does not
preserve either one. The cyclic-quotient Clifford formula thus
gives irreducible restriction to $C$. It is $X$-invariant because
it is the restriction of $\Sigma$. Equation \eqref{u-decorated_low_rank_all_toral_bases-eq-3} gives \eqref{u-decorated_low_rank_all_toral_bases-eq-4}.
On the natural four-dimensional space the block permutation
$w=\left(\begin{smallmatrix}0&I_2\\I_2&0\end{smallmatrix}\right)$
has determinant one and square one. In unitary type it is also
a unitary matrix. These are the actual finite representatives.

Here is an explicit multiplicity-one source module. Let
$S=\SL_2(q)^2=[C,C]$. Take the two identical genuine
graph--field extensions of the rank-one Gelfand--Graev module
provided by CS Proposition~4.6. Their tensor product extends
over the literal swap $w$ by tensor-place permutation. Induction
from $S$ to $C$, retaining the actual companion group, gives a
genuine upper-group module $\Gamma_C$ whose induction to $X$
is the tensor product of the two general-linear Gelfand--Graev
modules. Regularity gives
\begin{equation}
                  \langle\Sigma,\operatorname{Ind}_C^X
                                      \Gamma_C\rangle=1.
                                                               \label{u-decorated_low_rank_all_toral_bases-eq-5}
\end{equation}
By irreducible restriction and Frobenius reciprocity,
$\langle\lambda,\Gamma_C\rangle=1$. The $\lambda$-isotypic
space therefore gives a genuine extension to its actual upper
inertia, exactly the multiplicity-one construction of CS
Proposition~4.5. In particular its restriction to $C\langle w\rangle$
is a source normalizer extension. This is a character-level
construction, so every finite graph/field period of the primary
Gelfand--Graev extension and the relation $w^2=1$ is retained.

Induction from $C$ to $X$ has its strict $X/C$ coset grading.
Its multiplication operators implement all quotient-linear
twists and are covariant for the actual graph and field action.
The swap has total determinant one. Consequently \eqref{u-decorated_low_rank_all_toral_bases-eq-5} extracts
the source extension with the same quotient-linear normalization;
the quadratic character in \eqref{u-decorated_low_rank_all_toral_bases-eq-4} is retained rather than removed
by a change of the source parametrization. Equivalently apply
\cite[Proposition~2.3]{CS26} to this same multiplicity-one source map.
\end{proof}

\begin{proposition}[Whole canonical cyclic block, with the required
decoration]\label{result-decorated_low_rank_all_toral_bases-99a6584dc2}
Let $B$ be the canonical block of $G_O$ in \eqref{u-decorated_low_rank_all_toral_bases-eq-1}, let
$Q=Z(C)_\ell$, and put $N=N_{G_O}(Q)$. The above construction
gives a source-preserving regular height-zero bijection and a
simply connected height-zero bijection
\begin{equation}
                         \Irr_0(B)\longrightarrow\Irr_0(b),   \label{u-decorated_low_rank_all_toral_bases-eq-6}
\end{equation}
where $b$ is the canonical block of $N$ with the same source
Brauer pair. It retains every odd source twist, every height-zero
relative label, the chosen good trivial-relative values, full
regular quotient-linear covariance, and centrally isomorphic
triples for all actual mixed diagonal--field inertias.
\end{proposition}
\begin{proof}
The source $\lambda$ is ordinary cuspidal and has central
$\ell$-defect; its degree is $(q-\epsilon)^2$. The source
block consists of $\lambda\xi$, $\xi\in\Lin(Q)$. There are
$|Q|$ distinct characters: their odd-order central characters
distinguish them, and a central-defect block has exactly $|Q|$
ordinary characters. The swap acts as inversion on $Q$.
Thus $W_{\lambda\xi}=1$ for $\xi\ne1$, and $W_\lambda=C_2$.
The associated local labels have cardinality
\begin{equation}
                            2+(|Q|-1)/2.                     \label{u-decorated_low_rank_all_toral_bases-eq-7}
\end{equation}
The two labels at $\xi=1$ are the restrictions of the one
regular induced value above $\Sigma$; the nonzero odd twists
are identified in inverse pairs.

Use the exact height-zero source-retention argument of
Section~\ref{sec:geometry}. It applies
also to the actual $\Spin_6=A_3$ root model: its endoscopic
groups are in the same orthogonal--general-linear central
two-isogeny class, and the needed source-centre equality here
is immediate from the displayed two-block determinant source.
It places every height-zero character of $B$ in the original
source families $\lambda\xi$. The regular correspondence is
Rossi's generalized Harish--Chandra parametrization, which here
is ordinary Harish--Chandra induction. It uses the same source
extension and relative label, with full regular quotient-linear
and graph--field formulas. It therefore gives precisely \eqref{u-decorated_low_rank_all_toral_bases-eq-7}
globally as well as locally and retains the auxiliary relative
label $1$. The block membership is the canonical central-defect
Brauer pair, not a choice of an unrelated cyclic-block map.

At regular level the group and defect shifts are the same:
$\widetilde D=Q\widetilde Z_\ell$ and
$|\widetilde G:G_O|_\ell=|\widetilde Z_\ell|$.
Multiplicity-free regular restriction has unchanged $\ell$-part
of degree. The extra central defect and extra group order thus
cancel in the height formula. The regular and simply connected
height-zero domains used in \eqref{u-decorated_low_rank_all_toral_bases-eq-6} are exactly the corresponding
ones.

The source is diagonally stable, hence the canonical global
and local blocks are diagonally stable: their component source
stabilizer is trivial, as also follows from the absence of a
total determinant selftwist of $\Sigma$. Good origins therefore
remain in these very blocks. At this rank the effective diagonal
group has order at most two. In split type $q\equiv3\pmod4$
the actual graph--field group is $C_2\times C_f$ with $f$ odd,
hence cyclic; in unitary type its actual companion group is
$C_{2f}$. Use global good origins from the finite type-$A$
construction, and local good origins from the preceding genuine
source extension. The cyclic-inertia triple construction gives
the full $\geq_c$ relation. Applying the regular character-triple
criterion to the same quotient-linear map retains the mixed
diagonal--field semiratios, including the quadratic selftwist
in \eqref{u-decorated_low_rank_all_toral_bases-eq-4}. For the auxiliary family choose the local normalizer
extension just constructed and a matched global good origin;
its source restriction has multiplicity one. There is therefore
no conflicting trivial-relative prescription.
\end{proof}

\paragraph{Exact remaining boundary.}
Positive folded two-cycles in the orthogonal packets have repeated
or opposite source weights and a vanishing $A_1$ root. They are
multiplicity-two moving scopes, and must be treated by the paired
scope construction before this lower all-toral lemma is used.
They are not silently turned into quarter-$i$ packets by this
note. Negative folded two-cycles have no $\Phi_1$ or $\Phi_2$
coordinate and give the zero-defect lower case when the surviving
quarter core has effective order two. Likewise this construction does
not assert a general result about all nonunipotent $\SL_4$
blocks at three; it constructs the specific actual low-rank
canonical families occurring above.

\endgroup

\chapter{Diagonal extensions and mixed source families}\label{mem:mixed}

\section{Independent diagonal extensions on paired local domains}\label{sec:chapter-12}

\subsection{Cyclic effective diagonal quotients}\label{construction-paired_orientation_local_regular_extendibility}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi
\ifcsname Ind\endcsname
\renewcommand{\Ind}{\operatorname{Ind}}
\else
\newcommand{\Ind}{\operatorname{Ind}}
\fi

\paragraph{Multiplicity and source extensions.}
Let $X\lhd\widetilde X$ have abelian quotient $\Delta$, and
write the restriction of an irreducible character as
\[
 \widetilde\chi|_X=e\sum_{a\in\Delta/H}\chi^a.
\]
Character orthogonality and Frobenius reciprocity give
\begin{equation}
 |\{\mu\in\operatorname{Lin}(\Delta):
                   \widetilde\chi\mu=\widetilde\chi\}|
       =\langle\widetilde\chi|_X,\widetilde\chi|_X\rangle
       =e^2|\Delta:H|.                                  \label{u-paired_orientation_local_regular_extendibility-eq-1}
\end{equation}
Indeed $\Ind_X^{\widetilde X}\operatorname{Res}_X^{\widetilde X}
\widetilde\chi=\sum_{\mu\in\operatorname{Lin}(\Delta)}
\widetilde\chi\mu$; taking its inner product with
$\widetilde\chi$ proves the first equality. If the common
regular central character is prescribed, every selftwist is
trivial on the regular centre, so this selftwist group has
order at most the effective diagonal order, which is at most
four here. If the block stabilizer $J_b$ is proper in that
effective group, then $|\Delta:H|\geq|\Delta:J_b|\geq2$.
Thus the only possible multiplicity obstruction is
$J_b=\Delta$, selftwist order four, $e=2$ and
$|\Delta:H|=1$. Pure paired and pure folded blocks have their
independently proved order-two block stabilizer; their
restriction is therefore already multiplicity free. This
bound alone does not settle diagonal-stable mixed blocks.
Consequently a map respecting all linear twists need not identify
the constituent stabilizer $H$ unless multiplicity one is established
on both sides. For example the numerical possibilities
$(e,|\Delta:H|)=(1,4)$ and $(2,1)$ have the same selftwist count.
This construction supplies the local extension independently of the
ambient Rossi parametrization. It uses full central-triple inputs,
not the extension of a source constituent alone.

\paragraph{Actual groups.}
The ambient group is ordinary $D_n$ or ${}^2D_n$, $n\geq5$, $q$ odd.
There is a positive, even-dimensional-rank paired scope $V_A$ of
orthogonal rank $m_A=2\delta w_A>0$, and a perpendicular nonzero
scope $V_O$, of rank $m_O=n-m_A\geq1$. Put
\begin{equation}
 G_i=\operatorname{Spin}(V_i)^F,\quad
 G_0=G_AG_O,\quad J=(\mathbf G_A\mathbf G_O)^F,
 \quad M=\mathbf M^F.                                  \label{u-paired_orientation_local_regular_extendibility-eq-2}
\end{equation}
Here $\mathbf M$ is the actual two-scope group of Cabanes--Sp\"ath,
arXiv:2410.20392, Notation 5.1: besides its connected component it
has the coupled determinant-minus-one isometry on the two scopes.
The multiplication kernel of $G_A\times G_O\to G_0$ is
$\langle(z_A,z_O)\rangle$. The rational common Lang fibre gives
$J/G_0\leq C_2$, and $M/J=C_2$. Choose its actual coupled coset
representative $n$; its square and its field commutators retain the
vector involution, as in that source's Table 5.1. They are not
replaced by relations of an abstract direct product.

For a common rational maximal torus $T$ and its torus
$\widetilde T$ in the ambient regular embedding, define
\begin{equation}
 \widetilde M=M\widetilde T,\qquad
 \widetilde J=J\widetilde T\lhd\widetilde M.              \label{u-paired_orientation_local_regular_extendibility-eq-3}
\end{equation}
The convention of Notation 5.1 causes no restriction here: label the
negative scope first in the twisted case. When the two scopes are
negative and $n$ is odd, the paired scope is positive, so that
alternative does not arise. Notation 5.1 allows $m_O=1$ (its factor
is the specified torus), $m_O=2,3$, and $n\geq5$.
No standalone full triality action on a lower rank-four factor is
introduced by these groups.

Let $Q=Q_AQ_O$ be the actual characteristic toral defect base, with
$Q_O=1$ permitted, and $S=S_AS_O$ its algebraic source torus. On the
specified domains the intrinsic weight multiplicities and perpendicular
zero space give
\begin{equation}
 N=\N_G(Q)=\N_J(Q),\qquad
 \widetilde N=\N_{\widetilde G}(Q)
                =\N_{\widetilde J}(Q).                 \label{u-paired_orientation_local_regular_extendibility-eq-4}
\end{equation}
For a paired moving weight its natural multiplicity is two; its
reciprocal switch and packet permutations have determinant one.
The ordinary toral weights, if present, are in $V_O$. Thus a
normalizer cannot compensate a residual determinant-minus-one
isometry by an odd isometry of the paired scope. This proves the
first equation, and the connected regular central torus does not
change the determinant or weight-space action, proving the second.
These are the actual normalizer equations proved in
Section~\ref{construction-combined_moving_rank_induction_audit} and, for
the one-paired-colour case,
Lemma~\ref{u-folded_one_quarter_paired_residual_upgrade-nonfusion}. Their use requires the specified primitive full $Q$;
it does not assert the same normalizer for a proper subfield torus.

\begin{lemma}[Cyclic effective diagonal quotients]\label{result-paired_orientation_local_regular_extendibility-27cdfbc62b}
If $\widetilde N/(N Z(\widetilde G))$ is cyclic, every
$\psi\in\Irr(N)$ extends to $\widetilde N_\psi$.
\end{lemma}
\begin{proof}
Choose any regular irreducible cover of $\psi$, and use its
central character $\zeta$ on $Z(\widetilde G)$.
It agrees with $\psi$ on $N\cap Z(\widetilde G)=Z(G)$.
The matrices $\psi(n)\zeta(z)$ therefore define a genuine
extension to $N Z(\widetilde G)$. This character is invariant
under $\widetilde N_\psi$. Its remaining quotient is cyclic.
For an actual generator $u$ and its actual relation
$u^h\in N Z(\widetilde G)$, choose an intertwiner $U$;
Schur's lemma gives $U^h=b\pi(u^h)$. Multiplying $U$ by
a scalar whose $h$-th power is $b^{-1}$ imposes the literal
relation and gives the extension. This proves the assertion
without a covariance or source-map hypothesis.
\end{proof}

Thus odd ambient rank, twisted even rank, and the other
cyclic effective diagonal cases are independently settled.
Only split even-rank effective $V_4$ needs the mixed-domain
repair below.

\begin{lemma}[Diagonal extensions on the connected orientation domain]\label{result-paired_orientation_local_regular_extendibility-057fb648a4}
Suppose $X_A\subseteq\Irr(G_A)$ is stable under the actual
orientation-preserving diagonal upper and is disjoint from its
image under the coupled coset $n$. For any stable
$X_O\subseteq\Irr(G_O)$ with the matching shared vector scalar,
every
$\varphi\in\Irr(J\mid X_A\cdot X_O)$ extends to
$\widetilde J_\varphi$.
\end{lemma}
\begin{proof}
The restriction of $\varphi$ to $G_0$ consists of the common
Lang orbit of factor tensors. Its moving factor lies in $X_A$.
The coupled coset sends that factor outside $X_A$, and an inner
common Lang tag is orientation preserving. Hence
$\varphi^n\ne\varphi$, independently of its source twist or
relative label. In particular
\begin{equation}
 \chi=\Ind_J^M\varphi\in\Irr(M),\qquad
                        \chi|_J=\varphi+\varphi^n.       \label{u-paired_orientation_local_regular_extendibility-eq-5}
\end{equation}
By \cite[Proposition~5.28]{CS26}, $\chi$ extends genuinely to
$\widetilde M_\chi$. An element of $\widetilde J_\varphi$ fixes
$\Ind_J^M\varphi$, so $\widetilde J_\varphi\leq
\widetilde M_\chi$. The $\varphi$-isotypic subspace in \eqref{u-paired_orientation_local_regular_extendibility-eq-5} has
dimension $\varphi(1)$ and is preserved by this actual inertia
group. Restricting the genuine extension matrices to it gives
the required genuine extension. All elements centralizing $J$
act with the original extension's central scalars on this
subspace. In particular no vector or volume scalar is dropped.
Every finite toral power relation remains a matrix relation after
this restriction. This uses Proposition 5.28, not the graph--field
good-origin theorem 5.20.
\end{proof}

\begin{proposition}[All retained local characters have diagonal extensions]\label{result-paired_orientation_local_regular_extendibility-d2653b7df8}
Assume the factor correspondences on $X_A,X_O$ give the full actual
central-triple relations on the factor automorphisms induced by
$\widetilde J$, including mixed factor Lang diagonals. Assume their
normal-product construction exhausts the designated local domain
$Y\subseteq\Irr(N)$. Then every $\psi\in Y$ extends to
$\widetilde N_\psi$. The assertion includes every relative
irreducible occurring in these domains, not merely label $1$ or a
nonzero-tag certificate.
\end{proposition}
\begin{proof}
Use precisely $A=\widetilde J$ in
Section~\ref{construction-combined_full_triple_transfer}, with
\[
 A_A=\N_{\widetilde J}(S_A),\quad
 H=\N_{\widetilde J}(S_AS_O)=\widetilde N.
\]
The simultaneous actual Frattini equations are
\begin{equation}
 \widetilde J=G_AA_A,\qquad A_A=G_O\widetilde N,
 \qquad J=G_AJ_A,\quad J_A=G_ON.                        \label{u-paired_orientation_local_regular_extendibility-eq-6}
\end{equation}
Both factors' source-centralizer tori solve the same vector Lang
value. Their product is the rational common tag in $J$.
For an ambient regular diagonal its central Lang value is canceled
in the connected regular centre; the resulting representative
centralizes both source tori. Thus all the regular diagonals in
\eqref{u-paired_orientation_local_regular_extendibility-eq-3}, including the extra volume component of the common centre
kernel, are represented in $\widetilde N$. This proves \eqref{u-paired_orientation_local_regular_extendibility-eq-6} for
these actual groups, rather than for a product of unrelated
regular covers.

The first normal-product lift transfers the $G_A$ factor and retains
the $G_O$ factor; the second transfers $G_O$ and retains the first
factor's normalizer character. Their composition provides, for the
preimage $\varphi$ of every $\psi\in Y$,
\begin{equation}
 (\widetilde J_\varphi,J,\varphi)
          \geq_c(\widetilde N_\psi,N,\psi).              \label{u-paired_orientation_local_regular_extendibility-eq-7}
\end{equation}
This is the actual construction of Rossi's normal-subgroup
Proposition 2.4, as detailed in the cited transfer note. It uses
matched projective representations, so their restrictions on the
centralizers in \eqref{u-paired_orientation_local_regular_extendibility-eq-7} have the same scalar. The retained factor has
its original scalar; on the common $z$ the scalars agree in both
factors, so their tensor kills $(z_A,z_O)$. On the additional volume part
of the regular central gluing fibre, the scalar is supplied by
the actual first representation and the two \emph{full}
central-triple inputs. No arbitrary choices of independent
factor extensions are tensored to prescribe that scalar.

The preceding lemma makes the first representation in \eqref{u-paired_orientation_local_regular_extendibility-eq-7}
genuine. Therefore its multiplier is a coboundary on
$\widetilde J_\varphi/J$; the same coboundary makes the second
representation genuine on its corresponding quotient. This is
Cabanes--Sp\"ath Lemma 2.6(b), applied to \eqref{u-paired_orientation_local_regular_extendibility-eq-7}, and proves the
extension of $\psi$ to the entire $\widetilde N_\psi$.
This is the proof mechanism of their Corollary 6.5, used with
the two-factor transfers rather than an assumed ambient source
map. It does not descend an unspecified weak bijection.
\end{proof}

\paragraph{Application to the combined source.}
For Section~\ref{construction-combined_d_ge_3_block_triple_assembly},
$X_A$ is the independent paired generic orientation domain and
$X_O$ is the whole lower orthogonal decorated all-toral domain.
Disjointness is the actual quarter-class calculation in
Section~\ref{construction-paired_moving_regular_transfer}, the lemma
``The other central line excludes the ordinary graph'': the
quarter lift's component commutator line is
$\langle\omega_A\rangle$, whereas the coupled graph sends it
to $\langle z_A\omega_A\rangle$. This moves the canonical
$\ell'$-class, which cannot be changed by a retained odd tag or
relative character. It holds for both rationality signs.
For the paired rank-four boundary use its stated actual
triality transport; the coupled coset here is the natural
vector-preserving graph inherited from the ambient decomposition.
This proof does not assume vector scalar $-1$ in the rational
quarter row.
The cited two-transfer note includes the full mixed regular
diagonal upper in both inputs. For the full generic domains the
proposition applies to all relative labels. For a retained
height-zero restriction it applies to all its relative labels,
since two-primary product and Lang indices give additive factor
heights; both factors then lie in the factor height-zero domains.
It needs neither the ambient combined $\widetilde\Omega$ nor
its asserted equality of constituent stabilizers. The lower
factor rank is strictly smaller. Its proper rank-four scope is
only the inherited vector-preserving upper specified by that
input, which is also exactly the upper induced by \eqref{u-paired_orientation_local_regular_extendibility-eq-3}.

\paragraph{One quarter colour with an arbitrary residual.}
For Section~\ref{construction-folded_one_quarter_paired_residual_upgrade},
take $Q_O=1$, $G_O=G_R$, and $X_O$ to be the actual diagonal orbit
of the residual defect-zero ordinary character $\rho_R$.
Use the identity correspondence on this factor, with target
again $G_R=\N_{G_R}(1)$. Its full central-triple relation is
the identity relation on the actual upper group and on all
centralizer scalars; it assumes no type-$A$ block map at three.
The other input is the independent pure-quarter full
orientation-preserving map, on its generic retained source
family and every relative label. The common Lang vector moves
the moving character, because it moves its exceptional-core
parity. It therefore moves the factor tensor even if the
residual action is trivial, and induction across $J/G_0=C_2$
is unique. Conversely each local character restricts to this
one factor orbit, so the normal-product lift exhausts the
mixed local domain. This is the common cyclic Lang relation,
and it retains the actual vector scalar $-1$ on each factor.
Here there is also a direct disjointness proof: the positive
even-rank moving scope has its rational volume involution
$c_A\in Z(G_A)\subseteq Z(J)$, and
$nc_An^{-1}=c_Az_A$. Since $z_A$ acts as $-1$, the coupled
coset changes the $c_A$ scalar of every $\varphi$.

Thus \eqref{u-paired_orientation_local_regular_extendibility-eq-5} holds for every odd tag and every relative label in
this antirational arbitrary-residual domain. The residual rank
may be one, two, three, or larger: Proposition 5.28 is a
statement about all characters of the actual $M$, and its
Notation 5.1 permits these ranks. Thus the proposition proves
local diagonal extendibility throughout this arbitrary-residual
domain without a graph--field extension assumption on an
independently chosen pair of diagonal factor extensions.
Graph--field good origins and their finite cyclic period remain
the construction in
\eqref{u-folded_one_quarter_paired_residual_upgrade-eq-8}--\eqref{u-folded_one_quarter_paired_residual_upgrade-eq-9}. This lemma supplies the additional full \emph{diagonal}
extension needed by the full-inertia argument.

\paragraph{One orthogonal paired colour.}
The same proof applies to
Section~\ref{construction-folded_one_paired_colour_arbitrary_residual}
and the folded order-two mixed assembly. Replace the moving
pure-quarter input by the independently proved pure folded
orthogonal full map, with its quadratic perpendicular source.
Its moving rank $2\delta w$ is positive and even, its moving
form is positive, and its vector scalar is $-1$. The same
volume-scalar disjointness proof and the same residual identity
give \eqref{u-paired_orientation_local_regular_extendibility-eq-5}--\eqref{u-paired_orientation_local_regular_extendibility-eq-7}, with all actual common centre scalars unchanged.
The rank-one and rank-two moving boundaries require the exact
decorated full factor maps named in that pure input; an
arbitrary cyclic-defect bijection does not supply this premise.
This is a one-active-colour argument. It does not by itself
establish extendibility for a colour-mixing full normalizer
in the two-active-colour assembly.

\paragraph{Opposite congruence: paired plus toral moving packets.}
In Section~\ref{construction-folded_order_four_paired_toral_assembly},
take $G_A$ to be the paired orthogonal moving factor, and
$G_O=G_B$ to be the \emph{whole} lower residual-plus-quarter-toral
factor in \eqref{u-folded_order_four_paired_toral_assembly-eq-2}. Its moving rank is
$\delta w_A$, and its residual rank is $2r_O+r_A$.
The lower decorated all-toral input includes its coupled
odd toral/residual isometries and the full induced regular
diagonal upper. It is not an identity map on the residual
source or a map on just its proper moving subgroup.
Its precise small moving-rank-one and moving-rank-three
substitutions are those in
Section~\ref{construction-opposite_folded_small_moving_augmentation};
its rational Spin-six four-cycle uses the separately proved
Section~\ref{construction-spin6_folded_four_cycle_cyclic_upgrade}.
These are the full factor inputs to \eqref{u-paired_orientation_local_regular_extendibility-eq-7} on this domain.

The paired moving factor has vector scalar $-1$, so the volume
argument gives disjointness. The toral weights of multiplicity
one lie entirely in $V_O$, where their odd isometries may be
coupled with residual odd isometries. They do not change the
determinant-one action on the paired $V_A$. Thus the actual
normalizer still lies in $J$, by
\eqref{u-folded_order_four_paired_toral_assembly-eq-6}, and \eqref{u-paired_orientation_local_regular_extendibility-eq-4}--\eqref{u-paired_orientation_local_regular_extendibility-eq-7} apply verbatim to these actual groups.
Every retained height-zero local label has a preimage in the
paired pure domain and the whole lower toral decorated domain;
the factor heights add across the common two-primary fibre.
Consequently all these local characters have diagonal
extensions. If $w_O=0$, the paired cut is absent and the whole
domain is all toral; use its native CS local extension instead.
This application depends on the named decorated lower inputs,
whose full actual regular central-triple clause is essential.

\paragraph{Consequences and limits.}
For these domains $\operatorname{Res}_N^{\widetilde N}
\widetilde\psi$ is multiplicity free: extend one constituent
to its inertia and apply ordinary Clifford theory for the
abelian quotient. Global regular restrictions are multiplicity
free by the ordinary simply connected regular-embedding
extension theorem. Hence a full linear-covariant regular map
now identifies the constituent stabilizers by their annihilators
in \eqref{u-paired_orientation_local_regular_extendibility-eq-1}, and also their Clifford extension ratios. This is a
comparison of the constituent stabilizers under the explicitly
named full factor hypotheses.
It does not prove regular block induction, the existence of
global graph--field extensions, or the source-retention theorem.
Those remain separate premises of Ruhstorfer Theorem 2.1.

\endgroup

\section{Combined toral and quarter-paired families}\label{sec:chapter-13}

\subsection{Why ambient central enlargement is not a product shortcut}\label{construction-combined_central_gluing_orbit}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi

\paragraph{Hypotheses.}
The paired moving scope has even rank $m_A=2\delta w_A$ and positive
orthogonal rational form. Let $\mathbf G_A=\operatorname{Spin}(V_A)$,
$\mathbf G_O=\operatorname{Spin}(U\perp V_O)$ and
$\mathbf J=\mathbf G_A\mathbf G_O$. The common kernel of the product
map is $\langle(z_A,z_O)\rangle$. The second factor has semisimple
orthogonal rank at least two in the common-graph application. Ordinary
$D_2$ centres are included; a rank-one torus is addressed separately
below. All groups and tori carry the actual induced Frobenius $F$.
Write $G_i=\mathbf G_i^F$, $G_0=G_A G_O$, $J=\mathbf J^F$.

\begin{lemma}[Why ambient central enlargement is not a product shortcut]\label{result-combined_central_gluing_orbit-1b12e9b59a}
Let $Z=\Z(\widetilde{\mathbf G})$ be connected in an ambient regular
embedding. Then
\begin{equation}
 (\mathbf G_A Z)\cap(\mathbf G_O Z)
       \ \supseteq\ Z\langle\omega_A\rangle\ne Z.
 \label{u-combined_central_gluing_orbit-eq-1}
\end{equation}
Here $\omega_i$ is the Spin volume element and
$\omega_A\omega_O=\omega_{\rm ambient}\in\Z(\mathbf G)\subseteq Z$.
Thus the multiplication kernel has an additional component of order
two. In general $\mathbf G_A Z$ has disconnected centre and is not the
independently chosen connected-centre regular cover of $\mathbf G_A$.
\end{lemma}
\begin{proof}
The displayed volume identity gives
$\omega_A=\omega_{\rm ambient}\omega_O^{-1}$, so $\omega_A$ belongs to
both groups in \eqref{u-combined_central_gluing_orbit-eq-1}. Its natural orthogonal image is $-I$ on $V_A$
and $+I$ on the other nonzero scope. It is not central in the ambient
orthogonal group, and hence not in $Z$. Since $m_A$ is even,
$\omega_A^2=1$. These facts prove the extra component and invalidate
an argument that invokes Lang for a connected diagonal-$Z$ kernel.
\end{proof}

\paragraph{The exact finite centre sequence.}
Let $Z_i=\Z(\mathbf G_i)$. Each has a canonical half-volume map
\[
 h_i:Z_i\longrightarrow C_2,
 \qquad \ker h_i=\langle z_i\rangle.
\]
For even rank the centre is $V_4$; for odd rank it is $C_4$ with
$\omega_i^2=z_i$. These are algebraic finite centres in odd defining
characteristic. Define
\[
 K=\ker(h_A+h_O)\leq Z_A\times Z_O.
\]
The exact sequence is
\begin{equation}
 1\longrightarrow\langle(z_A,z_O)\rangle
   \longrightarrow K\longrightarrow\Z(\mathbf G)
   \longrightarrow1,                                      \label{u-combined_central_gluing_orbit-eq-2}
\end{equation}
where the last centre is that of the actual ambient Spin group on
$V_A\perp(U\perp V_O)$.

\begin{lemma}[Actual centre preimage and Frobenius coinvariants]\label{result-combined_central_gluing_orbit-81bb5367c8}
The preimage of $\Z(\mathbf G)$ under
$\mathbf G_A\times\mathbf G_O\to\mathbf G$ is exactly $K$.
Frobenius fixes both half-volume quotients. Put
\[
 D_i=Z_i/(F-1)Z_i,\qquad
 S=\operatorname{im}\bigl(K\to D_A\times D_O\bigr).
\]
Then
\begin{equation}
 S=\ker(\bar h_A+\bar h_O),\qquad
 [D_A\times D_O:S]=2.                                  \label{u-combined_central_gluing_orbit-eq-3}
\end{equation}
The diagonal groups are coinvariants, not automatically the groups of
Frobenius-fixed central elements.
\end{lemma}
\begin{proof}
The natural images of a central pair are scalar on their respective
orthogonal scopes. Their product is scalar on the whole space exactly
when the two scalar signs agree, that is, when $h_A=h_O$. Conversely
the inverse image of either scalar consists of the two Spin central
elements with that half-volume bit. This proves \eqref{u-combined_central_gluing_orbit-eq-2} and the first
assertion. Field powers and the ordinary graph send the volume to
the volume times a vector element, so they fix its half bit.
Every $(F-1)$ value therefore belongs to $K$. A coinvariant class
lies in the kernel in \eqref{u-combined_central_gluing_orbit-eq-3} precisely when any of its representatives
has equal half bits, and such a representative lies in $K$. This
proves equality without an assumption about fixed centres. The map
is onto $C_2$ because $F$ acts trivially on the paired even-rank
positive centre and $\omega_A$ retains half bit one. Hence its kernel
has index two. For example in an odd-rank $q\equiv3\pmod4$ factor,
the vector tag can vanish in $D_O$; \eqref{u-combined_central_gluing_orbit-eq-3} still applies.
\end{proof}

\begin{lemma}[Every gluing tag is an actual source-normalizer diagonal]\label{result-combined_central_gluing_orbit-6ff0136137}
Let $S_A,S_O$ be the actual source tori. Every element of $S$ in \eqref{u-combined_central_gluing_orbit-eq-3}
is induced on the two factors by conjugation with an element of
$\N_{\widetilde G}(S_A S_O)$, where the regular group is the actual
ambient $\widetilde{\mathbf G}^F$. The shared rational Lang coset of
$J/G_0$ acts by
\begin{equation}
 k=(\bar z_A,\bar z_O)\in S.                              \label{u-combined_central_gluing_orbit-eq-4}
\end{equation}
\end{lemma}
\begin{proof}
Choose $F$-stable maximal tori $T_i$ of the source centralizers
containing $S_i$. Given $(u_A,u_O)\in K$, solve
$\mathcal L_F(t_i)=u_i$ in $T_i$, using connected-torus Lang.
The product $t=t_A t_O$ has Lang value the image $u$ of this pair
in $\Z(\mathbf G)$. Solve $\mathcal L_F(a)=u^{-1}$ in the connected
ambient regular centre $Z$. Then $ta\in\widetilde{\mathbf G}^F$ and
centralizes both source tori. Its factor conjugations have precisely
the two prescribed diagonal tags. Multiplying a factor lift by a
central element changes its tag by $(F-1)Z_i$, explaining the
coinvariant classes.

For $(u_A,u_O)=(z_A,z_O)$ the product Lang value is one. Thus $t$
itself lies in $J$ and represents the shared rational coset.
Conversely a rational element of the algebraic product, after
factoring it between the two commuting scopes, has equal Lang vector
tags modulo the common kernel. This is the usual exact sequence for
$\langle(z_A,z_O)\rangle$ and gives $J/G_0\cong C_2$.
No auxiliary field generator or replacement of an actual period is
used: all representatives are elements of the original finite
normalizer or its original regular cover.
\end{proof}

\paragraph{The paired character invariant.}
Let $X_A$ be one constituent orbit of the paired regular auxiliary
character, and let $Y_A$ be its matched local orbit. Its actual
stabilizer is $H_A$, which equals the paired block stabilizer $J_A$
only by the separately proved pure-paired certificate. The diagonal
vector $\bar z_A$ acts freely on both orbits. In discriminant-lattice
coordinates $v=e_1$, $c=(e_1+\cdots+e_{m_A})/2$ one has
$(v,c)=1/2$, the paired component has tag $c$, and
\begin{equation}
 H_A=\langle c\rangle\quad(m_A\equiv0\pmod4),\qquad
 H_A=\langle c+v\rangle\quad(m_A\equiv2\pmod4).             \label{u-combined_central_gluing_orbit-eq-5}
\end{equation}
In particular
$|H_A|=2$, $\bar z_A\notin H_A$ and $\bar h_A(H_A)=C_2$.
These assertions concern the actual paired character inertia, not an
arbitrary block inertia.

\begin{proposition}[One actual diagonal orbit despite the extra component]\label{result-combined_central_gluing_orbit-8fea9ac433}
Let $X_O=D_O/H_O$ be a toral factor constituent orbit, with arbitrary
stabilizer $H_O$, and assume the matched local orbit has the same
stabilizer. Then $S$ acts transitively on
\begin{equation}
 X_A\times X_O=(D_A/H_A)\times(D_O/H_O).                    \label{u-combined_central_gluing_orbit-eq-6}
\end{equation}
The combined characters of $J$ above these factor pairs form one
actual regular-diagonal orbit. The same holds for the simultaneous
source normalizer and its matched local factor pairs.
\end{proposition}
\begin{proof}
Choose an element of $H_A$ of half bit one. It supplies the missing
coset of $S$ in $D_A\times D_O$, so
\[
 S(H_A\times H_O)=D_A\times D_O.
\]
This is precisely transitivity on \eqref{u-combined_central_gluing_orbit-eq-6}, for every $H_O$.
The shared inner Lang element $k$ in \eqref{u-combined_central_gluing_orbit-eq-4} is nontrivial and acts
freely on \eqref{u-combined_central_gluing_orbit-eq-6}, because its $A$ component is the vector excluded by
$H_A$. The stabilizer in $J$ of a central-product factor character
is consequently $G_0$. Clifford theory gives its unique character
$\operatorname{Ind}_{G_0}^J(\alpha_A\cdot\alpha_O)$, and identifies
combined characters with the $\langle k\rangle$-orbits of factor
pairs. Transitivity of $S$ descends to this quotient. The preceding
Lang lemma realizes every $S$ action by an actual regular diagonal
normalizing the source. Thus this is one actual diagonal orbit, not
an abstract transitivity statement on an artificially enlarged group.

On the local side the common Lang tag is realized in the source
centralizer, so the actual normalizer is $N=N_0L$ over the same
index-two fibre. It is again free on the paired local factor.
The local induction is unique, and the same argument applies.
No odd paired component is present: a signed normalizer of the
paired source has equal signs on the opposite coordinates of each
pair, hence even moving parity. The coupled odd component of the
maximal-rank overgroup changes the paired orientation class and is
kept outside this local domain.
\end{proof}

\begin{lemma}[The actual good transversal is supplied by transfer]\label{result-combined_central_gluing_orbit-8cb61ece16}
Suppose the two factor correspondences have the full actual
$\geq_c$ and regular quotient-linear properties in
Section~\ref{construction-combined_full_triple_transfer}. In the standard
ordinary graph--field companion scope of CS Section~5, the actual
combined local auxiliary family has a $\widehat N$-stable
$\widetilde N$-transversal, every member of which extends to its
actual $\widehat N$-inertia.
\end{lemma}
\begin{proof}
Use CS Theorem~5.20 on the actual two-factor group $M$, including
its shared rational central fibre. It gives a stable
$\widetilde M$-transversal whose members have genuine actual
graph--field inertia extensions. Restrict to the union of the
auxiliary paired orientation family and its coupled-coset image.
All activity and residual variables here are normalized by
Lemma~\ref{lem:rootless-source-activity} using the full
actual source torus. The coupled coset changes the moving
orientation. Every ordinary source-inertia graph--field
companion preserves the chosen orientation for the following
reason. The paired weight spaces have multiplicity two;
the toral and zero-weight spaces have multiplicity one and
zero, respectively. An actual source normalizer preserves
these multiplicities, hence preserves $V_A$ and its whole
orthogonal complement $U\perp V_O$. The ambient graph may
be represented on this whole complement. Its restriction
is the actual inherited graph of $G_O$, with the torus
restorer and field word of the completed decorated lower
map; it is not required to be supported on a zero-weight
residual plane. At the normalized negative folded
rank-two endpoint this restriction is the $q$-field on
$\Spin_4^-(q)=\SL_2(q^2)$, inside its actual cyclic
$C_{2f}$ field group. The source and full companion
operators are those of
Lemma~\ref{lem:literal-cyclic-type-a-whole-bases}, including
$n^2=-I$ and its transported defining word.
The paired scope is unchanged by this supported graph;
all $p$-power inversions affect its even number $m_A$
of quarter-turn coordinates, and its signed normalizer
has equal signs on opposite coordinate pairs. These
facts establish orientation preservation on the actual
upper, including mixed elements, before any source
extension is extracted. A pointwise-supported residual
graph is used later for Dade only when the genuine
zero-plane and whole-defect hypotheses of that argument
hold. Thus an induced good
$M$-character has exactly one constituent in the chosen orientation
family on $J=M^\circ$. That isotypic space is stable under its
actual upper inertia and yields a genuine extension of that
$J$-constituent, retaining the original period words.

Unique orientation also descends the good stabilizer splitting
and the regular transversal. An odd coupled coset is excluded
from the orientation stabilizer. Its regular part is therefore
the actual $\widetilde M^\circ$, and its actual pure companion
part preserves the chosen constituent. In particular the chosen
$J$-transversal is stable under all actual source-normalizer
companions.

Apply the two successive normal-subgroup transfers to this
transversal. They are equivariant for the full actual normalizer
of both source tori and for its regular subgroup. Source-torus
Lang gives $\widetilde M^\circ=J\widetilde N$: every diagonal
coset can be represented in the source centralizer, as proved
above. Consequently the equivariant transfer identifies its
regular diagonal orbits bijectively with the $\widetilde N$
orbits locally. The image is a $\widehat N$-stable
$\widetilde N$-transversal. The transferred $\geq_c$ relation
has the same factor set on the two actual inertias, so the genuine
extension of the selected global $J$-constituent transfers to a
genuine extension of the local member. This is the precise
extension property of the normal-subgroup construction; no
factorwise multiplication of independently chosen pure field
extensions is used.

The actual flat-source upper is bound to the normalized
rational factor forms, not only their outer images. Since the
paired form is positive, number the factors as $(+,+)$ when
$G_O$ is positive and as $(-,+)$ when it is negative, as in
\cite[Notation~5.1 and Definition~5.10]{CS26}. At the smallest
newly normalized endpoint the ordered forms are
$(\epsilon_1,l_1)=(-1,2)$ for $G_O$ and
$(\epsilon_2,l_2)=(1,4)$ for $G_A$. The finite root centres
have $|Z_1|=2$, $|Z_2|=4$ for every odd $q$ and every $f$.
Thus Hypothesis~5.11 applies and the actual model uses
$E(M)=\langle F_p,\gamma_1\rangle$, with
$v=n_1^\circ$ and $n=\widehat t_1n_1^\circ n_2^\circ$.
Here $\widehat t_1=\mathbf h_{J_1}(\varpi)$ is $F_p$-fixed
because this block has even rank. The actual induced factor
uppers are those of \cite[Lemma~5.14]{CS26}; the full finite
upper identification is \cite[Lemma~6.11(b)]{CS26}.
It retains Table~5.2's central commutators and finite power
words. In particular the negative rank-two graph is the
$q$-field of $\SL_2(q^2)$, inside the same actual $C_{2f}$.

For larger $(-,+)$ factors, Hypothesis~5.15 occurs precisely
when both $|Z_i|=4$. It forces $f$ odd and $p\equiv3\pmod4$,
and the model's actual corrected companion is
$E(M)=\langle F_p^2,\widehat t_1\gamma_1\rangle$.
Use \cite[Lemmas~5.17--5.19 and 6.11(c),(d)]{CS26}, including
the full regular-diagonal conjugation $\iota_1$ with
\[
 \iota_1(G^{\nu F_q}E(M))=G^F E(G),\qquad
 \iota_1(\widetilde G^{\nu F_q})=\widetilde G^F.
\]
Conjugacy of factor images in $\operatorname{Out}$ alone is
not the input. Choose its central volume-Lang correction in
the ambient maximal torus containing both source tori, and
cancel its central Lang value in the connected regular centre.
This gives the same rational regular-diagonal conjugation,
centralizes the source tori and preserves paired orientation.
Transport both factors, their source characters and maximal
Brauer pairs, and all upper matrices and scalar kernels by
this one isomorphism. Explicitly the transported module is
$P'(a)=P(\iota_1^{-1}(a))$, so every relation
$P(f)^h=P(u)$, including its scalar $P(u)$, is retained.
For further source restoration use the normalizer in this
identified actual upper; its regular-diagonal portions are
included in the full mixed-upper factor maps. A correction
normalizing the full source has equal signs on each opposite
pair of $V_A$, hence even paired orientation. Transport the
entire inertias and their matrix operators before extracting
the invariant isotypic space. The extracted source extension
is on the transported actual $NE$ inertia of
\eqref{u-combined_central_gluing_orbit-eq-7}; this does not
assert fixedness of the same local point under the entire
external regular-diagonal source inertia. Thus the statement
covers the actual corrected source companions, not merely
their outer projections.
The other $(+,+)$ and $(-,+)$ cases use Lemma~6.11(b).
The two-negative quotient case of Lemma~6.11(a) does not occur
in this combined model. No vector, Pin scalar or transported
finite field word is deleted in the present source extraction.
\end{proof}

\begin{proposition}[Auxiliary source inertia and genuine extraction]\label{result-combined_central_gluing_orbit-bb0e2087c6}
Assume the factor correspondences in
Section~\ref{construction-combined_full_triple_transfer} are the actual regular
parameter correspondences on their auxiliary trivial-relative
families, with full automorphism and quotient-linear covariance.
Use the local good transversal supplied by the preceding lemma
in its exact CS companion scope. Choose its member $\psi_0$
in the single auxiliary orbit just proved and a canonical source
constituent $\lambda$ of $\psi_0|_L$. If the source restriction has
multiplicity one, then
\begin{equation}
 \widehat N_\lambda\leq\widehat N_{\psi_0},\qquad
 \lambda\text{ extends genuinely to }\widehat N_\lambda.
 \label{u-combined_central_gluing_orbit-eq-7}
\end{equation}
\end{proposition}
\begin{proof}
Let $f\in\widehat N_\lambda$. The restriction of the combined source
to $L_A L_O$ is an irreducible central product or the two-element
orbit under the shared Lang tag; paired vector freeness gives the
second case when the fibre is nontrivial. Since $f$ fixes $\lambda$,
it preserves this factor-source orbit. Each independent regular
covering source is consequently sent to a quotient-linear translate
of itself, after its allowed factor diagonal correction. This is
Clifford theory for the abelian regular-source quotient.
The relative label $1$ is fixed by every relative-group automorphism.
The full factor regular covariance therefore preserves its auxiliary
constituent orbit. The normal-subgroup transfer preserves both factor
families and their common quotient-linear translates; hence $f$
preserves the combined local auxiliary family. By the preceding
proposition that family is one $\widetilde N$-orbit.

An $\widehat N$-stable $\widetilde N$-transversal has exactly one
member in this orbit, so $f$ fixes $\psi_0$. This proves containment
in \eqref{u-combined_central_gluing_orbit-eq-7} without asserting that any external regular-diagonal source
inertia fixes $\psi_0$. The common Lang diagonal here belongs to $N$
and acts inner on its irreducible characters.
The chosen good local origin has a genuine extension to its full
actual inertia. Restrict its matrices to the unique $\lambda$-isotypic
subspace. Its dimension is $\lambda(1)$ by multiplicity one, and it
is $\widehat N_\lambda$-stable by \eqref{u-combined_central_gluing_orbit-eq-7}. This is the required genuine
extension of the source, retaining every actual field and graph word.
\end{proof}

\paragraph{Height and scope checks.}
For each ordinary or regular auxiliary factor $i\in\{A,O\}$,
write $c_i$ for its central-defect source block, $Q_i$ for its
full central odd defect, $\lambda_i$ for its canonical
$Q_i$-killing source, and $I_i=(N_i)_{c_i}$.
The pure moving construction and the strict lower whole-factor
input have already supplied the genuine canonical source
extensions. Lemma~\ref{lem:central-source-height-filter}
therefore gives
$\lambda_i(1)_\ell=|L_i:Q_i|_\ell$ and
$|D_i|=|Q_i|\,|I_i:L_i|_\ell$ on these auxiliary factors.
Since $(N_i)_{\lambda_i}=I_i$, their labels $\eta_i=1$
have height zero. For a retained twisted factor, the same label
is height zero exactly on the tag domain
$[I_i:(N_i)_{\lambda_i\xi_i}]_\ell=1$; every height-zero
relative family satisfies this criterion.

The current combined source extension is extracted only after
this factor calculation. Its defect order is the independently
constructed central-defect/full-coordinate defect, and is not
deduced from the combined extension under construction.
The shared central kernels and rational Lang index are powers
of two. Its defect and character degree have the products of
the factor $\ell$-parts, so heights add at odd $\ell$.
For the toral whole-factor map the lower rank must lie in the
all-toral scope or the cyclic defect base of
Lemma~\ref{lem:ordinary-strict-rank-edges}; a proper-product
CS map is not a replacement.

Once \eqref{u-combined_central_gluing_orbit-eq-7} is supplied, the global and local central-defect Dade
arguments select the same graph-ramification blocks. Restriction of
the full source extension to the graph centralizer fixes both source
cover labels under every actual source-restoring field. The two
induced global and local graph-cover blocks are therefore invariant,
and each character has a unique extension in each. A fixed field
cannot exchange those extensions inside one fixed block, so the
extensions continue over its actual cyclic field quotient. This is
the separately established double-Dade lemma, not a new inference from
the size of a diagonal orbit.

If the remaining factor has rank one, its full centre is a torus
and $Z_O/\langle z_O\rangle$ is not literally $C_2$. The semisimple
centre calculation above is then inapplicable as written. Its
diagonal action on its own characters is trivial, and the shared
Lang vector is free on the paired orbit; induction identifies its
two paired points immediately, giving a single combined character.
This elementary torus case has no independent nontrivial $H_O$
choice. The main common-graph row has residual rank at least two
and needs no such substitution.

\endgroup

\subsection{Actual simultaneous Frattini equations}\label{construction-combined_full_triple_transfer}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi

\paragraph{Hypotheses and inputs.}
This is a finite-group transfer statement for the actual combined source
$S=S_A S_O$.  It does not manufacture the lower-rank correspondence.
Write $G_A=\operatorname{Spin}(V_A)^F$ for the paired moving factor,
$G_O=\operatorname{Spin}(U\perp V_O)^F$ for the remaining orthogonal
factor, and $G_0=G_A G_O$ for their central product.  The common
involution is $z$.  The rational connected product $J=M^\circ$ has
$J/G_0$ of order at most two, represented by the simultaneous Lang
tag.  Let $A$ be an actual upper group preserving the three intrinsic
weight scopes and the paired orientation domain.  Set
\[
 A_A=\N_A(S_A),\qquad H=\N_A(S_A S_O),\qquad
 J_A=\N_J(S_A),\qquad N=\N_J(S_A S_O).
\]
In particular all field generators and their finite period words belong
to these actual groups.

Suppose there are stable correspondences
\begin{equation}
 \Omega_A:X_A\longrightarrow Y_A\subseteq\Irr(\N_{G_A}(S_A)),
 \qquad
 \Omega_O:X_O\longrightarrow Y_O\subseteq\Irr(\N_{G_O}(S_O)),
 \label{u-combined_full_triple_transfer-eq-1}
\end{equation}
which preserve the common central scalar and satisfy the full
$\geq_c$ relation for every actual automorphism induced by the relevant
upper group.  For the first correspondence, this means the full
orientation-preserving diagonal--field group, including its mixed
diagonal--field elements.  For the second, it means the full actual
factor automorphism group, including the common Lang diagonal followed
by a field element.  Genuine extensions only to the separate pure field
groups are not sufficient inputs to this statement.

\begin{lemma}[Actual simultaneous Frattini equations]\label{result-combined_full_triple_transfer-a8b81dfb01}
Assume the actual source-centralizer torus fills the shared Lang tag.
Then
\begin{equation}
 A=G_A A_A,\qquad A_A=G_O H,\qquad
 J=G_A J_A,\qquad J_A=G_O N.
 \label{u-combined_full_triple_transfer-eq-2}
\end{equation}
\end{lemma}
\begin{proof}
Choose the upper group in the form
$A=J\N_A(S_A S_O)$, as obtained from the actual source-normalizer
companions.  In each factor choose a maximal torus of its source
centralizer.  Lang's theorem solves
$\mathcal L_F(t_A)=z=\mathcal L_F(t_O)$.  The product $t_A t_O$ is
rational, represents the only possible quotient tag, and centralizes
both $S_A$ and $S_O$.  Consequently
$J=G_A G_O\C_J(S_A S_O)$ and hence $A=G_A G_O H$.
Since $G_O$ and the common source-centralizer commute with $S_A$,
this gives $A=G_A A_A$ and $J=G_A J_A$.
Intersecting with the normalizer of $S_A$ gives
$A_A=\N_{G_A}(S_A)G_O H$.  Its $G_A$ normalizer factor centralizes
$S_O$ and already lies in $H$, so $A_A=G_O H$.  Intersecting with
$J$ gives the last equation.  These are equations between actual
subgroups, retaining the Lang representative and its powers.
\end{proof}

\begin{proposition}[Two successive central-triple transfers]\label{result-combined_full_triple_transfer-0b4dcb1341}
Under \eqref{u-combined_full_triple_transfer-eq-1}--\eqref{u-combined_full_triple_transfer-eq-2} there is an $H$-equivariant bijection
\begin{equation}
 \Pi:\Irr(J\mid X_A\cdot X_O)
       \longrightarrow\Irr(N\mid Y_A\cdot Y_O)
 \label{u-combined_full_triple_transfer-eq-3}
\end{equation}
such that for every corresponding pair $\varphi,\psi$,
\begin{equation}
 (A_\varphi,J,\varphi)\ \geq_c\ (H_\psi,N,\psi).
 \label{u-combined_full_triple_transfer-eq-4}
\end{equation}
The notation restricts to pairs of factor characters with the same
scalar on $z$.  It is enough for $X_A,X_O$ to be stable subsets.
\end{proposition}
\begin{proof}
Apply the actual normal-subgroup construction in Rossi,
\emph{The McKay Conjecture and central isomorphic character triples},
Proposition~2.4, first with normal subgroup $G_A\lhd A$, upper subgroup
$A_A$, and intermediate group $J$.  Its hypotheses are $A=G_A A_A$,
an $A_A$-stable character set, an $A_A$-equivariant bijection, and the
per-character central-triple relation.  The first input in \eqref{u-combined_full_triple_transfer-eq-1} gives
these via the Butterfly Theorem for the actual automorphisms of $G_A$.
There is no hypothesis that its domain be all irreducible characters or
that their degrees be prime to $\ell$ in this part of Proposition~2.4.
The output sends characters above $\alpha_A\cdot\alpha_O$ to
characters of $J_A$ above $\Omega_A(\alpha_A)\cdot\alpha_O$.
Retention of the centralizing factor is precisely Rossi Lemma~3.3
(equivalently CS Proposition~6.3(c.ii)): a central-triple map on one
factor retains the character of its centralizer.  The shared $z$
scalars agree, so both central product characters are defined.

Apply the same construction a second time to $G_O\lhd A_A$, upper
subgroup $H$, and intermediate group $J_A$.  Equation \eqref{u-combined_full_triple_transfer-eq-2} supplies its
Frattini hypothesis and the second input in \eqref{u-combined_full_triple_transfer-eq-1} supplies its full actual
central-triple hypothesis.  Now the first factor normalizer character is
retained.  The output group is $N$.
The two outputs satisfy $\geq_c$ and are equivariant under $H$.
Transitivity gives \eqref{u-combined_full_triple_transfer-eq-4}.  This proof never tries to multiply two
independently chosen pure-field extensions: the shared mixed Lang--field
factor set is part of the actual upper-group relation at both stages.
\end{proof}

\begin{lemma}[Quotient-linear naturality of the normal-subgroup lift]\label{result-combined_full_triple_transfer-ee5b8b4517}
Fix the projective representations used in Rossi Proposition~2.4.
For an intermediate group $K\leq J\leq A$, its induced character
map $\Phi_J$ satisfies
\begin{equation}
 \Phi_J(\chi\nu)=\Phi_J(\chi)\,\nu|_{J\cap A_0}
 \label{u-combined_full_triple_transfer-eq-5}
\end{equation}
for every $\nu\in\operatorname{Lin}(J/K)$.  In particular the two
successive transfers can be made simultaneously natural under the
common quotient-linear characters of an actual regular cover; those
characters are trivial on both $G_A$ and $G_O$.
\end{lemma}
\begin{proof}
On a $K$-inertia group the standard character-triple map is
$P|_J\otimes Q\mapsto P'|_{J\cap A_0}\otimes Q|_{J\cap A_0}$,
where $Q$ is a projective representation of the quotient $J/K$
with inverse multiplier to that of $P$.  Tensoring the first
representation with $\nu$ replaces $Q$ by $Q\nu$ and therefore
tensors the second with the restriction of $\nu$.  Induction from
the inertia groups commutes with these tensor products.  Conjugacy
transport on the chosen upper-group transversal gives \eqref{u-combined_full_triple_transfer-eq-5} throughout
the domain.  This follows from the actual construction, not from
the bare assertion that some $\geq_c$ bijection exists.  Apply it
with the regular intermediate group and successively with the two
normal factors.  The common quotient-linear character is trivial
on each factor, so the same argument applies at both stages.
\end{proof}

\begin{lemma}[Transfer of a genuine good origin]\label{result-combined_full_triple_transfer-4ebe0649ad}
Suppose the paired orientation domain $X_A$ is disjoint from its image
under the coupled index-two coset of $M/J$.  Let a good character of
$M$ be $\chi=\operatorname{Ind}_J^M\varphi$, and let $I\leq A_\varphi$
be its actual stabilizing upper group on the unique $X_A$-constituent
$\varphi$.  If $\chi$ extends genuinely to $MI$, then $\varphi$ extends
to $I$, and the character $\psi=\Pi(\varphi)$ extends genuinely to
$I\cap H$.  All period words are preserved.
\end{lemma}
\begin{proof}
Disjointness makes the $\varphi$-isotypic subspace in the restriction of
the genuine extension of $\chi$ unique and multiplicity one.  It is
$I$-stable and has dimension $\varphi(1)$; restricting the matrices to
it gives the genuine extension of $\varphi$.  Restrict \eqref{u-combined_full_triple_transfer-eq-4} to $I$.
The matched projective representations have the same factor set.  The
first is equivalent to a genuine representation, so the same
coboundary makes the second genuine.  This is CS Lemma~2.6(b), or the
extension clause of CS Proposition~6.3(c.i).  Since all groups in this
argument are actual finite groups, a relation $f^m=u$ is still a matrix
relation $P(f)^m=P(u)$ after restriction and transfer.
\end{proof}

\begin{lemma}[Source multiplicity across the shared Lang fibre]\label{result-combined_full_triple_transfer-c1c2030501}
Let $N_0=\N_{G_A}(S_A)\N_{G_O}(S_O)\lhd N$, let
$L_0=L_A L_O=N_0\cap L$, and suppose $N=N_0 L$ with quotient of
order at most two.  Let $\tau=\tau_A\cdot\tau_O\in\Irr(N_0)$,
where $\tau_A|_{L_A}=\lambda_A$ is irreducible and
$\tau_O|_{L_O}$ is multiplicity free.  Suppose the nontrivial shared
Lang element moves $\lambda_A$.  Then every source constituent in the
restriction to $L$ of a character of $N$ above $\tau$ has multiplicity
one.
\end{lemma}
\begin{proof}
In the index-two case the shared Lang element moves $\tau_A$ because
it moves its unique $L_A$-constituent.  Thus $N_\tau=N_0$ and the
character above $\tau$ is $\operatorname{Ind}_{N_0}^N\tau$.
There is one $(L,N_0)$ double coset because $N=N_0 L$, so Mackey gives
\[
 \operatorname{Res}_L^N\operatorname{Ind}_{N_0}^N\tau
       =\operatorname{Ind}_{L_0}^L\operatorname{Res}_{L_0}^{N_0}\tau.
\]
The source characters on the right are
$\lambda_A\cdot\theta_i$, each with multiplicity one.  None is
$L/L_0$-invariant, because its $A$ factor is moved, and no two belong
to the same $L$-orbit: such conjugation would move their identical
$\lambda_A$ factor.  Each induced source is therefore irreducible and
the induced sources are distinct.  The index-one case is immediate.
\end{proof}

\paragraph{Actual canonical paired input.}
For the pure paired canonical source, the uniform quarter-turn regular
source is fixed by the unsigned moving normalizer, including its Spin
lift.  Enguehard Proposition~2.4.2(a) fixes its individual simply
connected constituents.  Its source and global component groups are
both $C_2$, so Proposition~2.4.3 gives equal finite relative groups.
The finite extension $\tau_A=\Lambda(\lambda_A)$ has
$\tau_A|_{L_A}=\lambda_A$ exactly.  The common SO Lang diagonal is
the vector direction $v$ and its paired component tag is the
half-volume direction $c$; the discriminant pairing $(v,c)=1/2$
makes that Lang action free on $\lambda_A$.  These are the input facts
to the preceding lemma, not consequences of mere cyclic fibre order.

To extract extension of a selected combined canonical source from the
transferred good local character, multiplicity one is sufficient only
after its actual source inertia is contained in the local character
inertia.  A strict regular extension map at the trivial relative label,
together with the canonical no-fusion equality, can provide that
containment.  It must be checked at the full common upper group;
cyclicity of $N/N_0$ alone does not provide it.

\paragraph{The auxiliary trivial-relative orbit.}
The formal lift preserves a designated auxiliary orbit if its input
factor maps already preserve their regular trivial-relative families.
Here the paired factor uses the canonical uniform source and its
regular relative label $1$; the toral factor uses
$I_{\widetilde L_O,\widetilde\sigma_O}(1)$ and its corresponding
normalizer extension.  The paired common Lang action is free on both
factor source and normalizer characters.  Hence the shared index-two
fibre has inertia equal to the base product, and its characters are
induced uniquely: there is no choice of extension across that fibre
that could leave the chosen auxiliary factor families.  Rossi
Lemma~3.3 retains the other factor, so the first lift preserves the
paired auxiliary factor and the second preserves the toral one.
Equation \eqref{u-combined_full_triple_transfer-eq-5} retains every common regular quotient-linear translate.
The actual single-orbit assertion is supplied by
Section~\ref{construction-combined_central_gluing_orbit}, not by an asserted
irreducible tensor product in the ambient regular embedding.  In its
notation the preimage of the ambient centre is
$K=\ker(h_A+h_O)$, its diagonal image is
$S=\ker(\bar h_A+\bar h_O)$, and
$S(H_A\times H_O)=D_A\times D_O$ because the paired character
stabilizer $H_A$ has half bit one.  The shared inner Lang vector is
free on the paired orbit.  Unique induction through that actual
index-two fibre therefore gives one global and one local diagonal
orbit.  The extra volume element in the central gluing kernel is
retained throughout; no connected-kernel shortcut is used.

This isolates the source-inertia step.  An actual upper element fixing
the canonical source sends its regular covering source to a
quotient-linear translate.  The trivial relative label is fixed by
every induced relative-group automorphism, so the auxiliary regular
global orbit is stabilized.  Its local orbit is then stabilized by
the equivariant lift just constructed.  A good local origin is fixed
by each corresponding pure graph--field projection.  Canonical
no-fusion makes its multiplicity-one source constituent literally
fixed, and restriction to that isotypic space extracts the genuine
source extension.  Here the claimed full source inertia is inside
the actual $NE$ group.  Its common Lang diagonal belongs to $N$
and fixes every character of $N$ by inner conjugation.  This does not
assert that the entire regular-diagonal source inertia in
$\widetilde N E$ fixes the same local character: the source's external
diagonal inertia can exceed the character's.  Nor does good splitting
by itself prove equality with every source-restoring companion; the
auxiliary single-orbit identification above is the required input.

\paragraph{Remaining scope.}
The formal product transfer above is proved under its explicit input
correspondences.  To apply it to every combined source, the whole lower
$G_O$ canonical all-toral correspondence must exist in its actual rank
and rational form.  CS Section~6.A by itself supplies a map from a
proper product subgroup, not this whole-factor input.  Rank-four,
small moving rank and $d=2$ are not silently included.  This construction does
not assert full type-$D$ iAM.

\endgroup

\subsection{Simultaneous Lang Frattini}\label{construction-combined_moving_rank_induction_audit}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi

\paragraph{The combined source is not a pure paired source.}
A canonical quasi-isolated source can have
$S=S_O\times S_A$, with an orthogonal toral scope $V_O$,
a paired quarter-turn scope $V_A$ and a residual scope $U$.
On the natural module their $S$-weight multiplicities are
respectively one, two and zero. In a paired packet the two
opposite coordinate weights each occur twice on the natural
orthogonal module; in an orthogonal toral packet they occur
once. The character lattice distinguishes independent packets.
Thus the three sums of weight spaces are intrinsic, and the
normalizer of $S$ preserves them. This proof uses algebraic
torus weights, not eigenvalue coincidences on elements of order
$\ell$, so it also applies to $\ell=3$.

The paired normalizer has even sign parity. The total Spin
condition therefore permits a coupled odd component only
between $U$ and $V_O$, not between either and $V_A$.
Set
\[
 G_A=\operatorname{Spin}(V_A),\qquad
 G_O=\operatorname{Spin}(U\perp V_O).
\]
The outer two-factor Section 5 model contains the source
normalizer. The paired orientation argument restricts it to
its actual $A_0$ domain stabilizer. Its rational connected
fiber has Lang quotient of order at most two.

\begin{lemma}[Simultaneous Lang Frattini]\label{result-combined_moving_rank_induction_audit-00bccae23b}
Let $M^\circ$ be that rational connected product, and let
$M_0=G_A^F\cdot G_O^F$. Then
\[
 M^\circ=M_0 C_{M^\circ}(S_A S_O).
\]
After localizing the $A$ factor, the corresponding group
$J_A=N_{M^\circ}(S_A)$ satisfies
$J_A=G_O^F N_{J_A}(S_O)$.
\end{lemma}
\begin{proof}
The only quotient over $M_0$ is the shared Spin Lang tag.
Solve the Lang equations $\mathcal L_F(t_A)=z$ and
$\mathcal L_F(t_O)=z$ in maximal tori contained in the
two source centralizers. Their product is rational and
centralizes both tori. It therefore represents that tag
inside the source centralizer. For the second equality,
the pure paired factor's local normalizer is already present;
the $G_O$ factor and the same common source-centralizer
tag give every remaining coset. These are rational elements
with actual multiplication, not abstract tag replacements.
\end{proof}

\paragraph{The available product construction.}
If one has stable, central-character-compatible relations
\[
 \Omega_A:X_A\longrightarrow Y_A\subseteq
          \Irr(N_{G_A^F}(S_A)),\qquad
 \Omega_O:X_O\longrightarrow Y_O\subseteq
          \Irr(N_{G_O^F}(S_O)),
\]
with character triples $\geq_c$ on both sides, the actual
normal-product construction in Cabanes--Sp\"ath
Proposition 6.3(c) can be applied sequentially. First
localize $G_A$ in $M^\circ$; the resulting $J_A$ still
contains normal $G_O^F$. Then localize $G_O$ inside $J_A$.
The second output is the simultaneous source normalizer.
At each step the shared central scalar is retained; the
tensor representation descends across $(z,z)$ because the
two scalars agree. The Lang lemma supplies its actual
Frattini hypotheses. The construction works per character
on a stable subset and does not require all positive-height
characters in its domain.

\paragraph{What is not supplied by the existing toral theorem.}
Cabanes--Sp\"ath Section 6.A supplies a toral correspondence
from a proper maximal-rank product subgroup to its torus
normalizer. It does \emph{not} by itself supply the displayed
map $\Omega_O$ from the entire group $G_O^F$.
The earlier pure paired bridge retains the entire other
factor and cannot therefore be invoked unchanged when
$S_O$ is nontrivial.

A potential structural induction uses
\[
 \operatorname{rank}(G_O)
       =n-2\delta w_A\leq n-2<n.
\]
The lower input is the whole-factor map at the canonical
normalizer $N_{G_O^F}(Q_O)$, with its stable height-zero
character-triple relation. It is the strict lower-rank input of
Lemma~\ref{lem:ordinary-strict-rank-edges}, subsequently completed
by Proposition~\ref{prop:ordinary-fixed-defect-map}; an unspecified
local subgroup does not provide this input. In the actual
full-component common-graph row, deleting $V_A$ leaves the two
orthogonal packets and may leave a nonempty quarter-turn
type-$A$ core. Its effective-$e_A$ core partition may have
positive size. The remaining SO parameter is therefore
$+I_{2a}\oplus-I_{2a}\oplus s_{A,c_0}$, with $a\ge1$,
where $s_{A,c_0}$ has eigenvalues $i,-i$ on paired isotropic
spaces. It is an involution exactly when $c_0=0$.
The following root calculation proves that its full adjoint
centralizer is quasi-isolated, including the rank-one
orthogonal-packet boundary.

Its identity-component roots are $D_a\sqcup D_a\sqcup A_{c_0-1}$,
omitting the last term when $c_0=0$.
The full centralizer contains a determinant-minus-one
orthogonal element on each eigenspace, whose total
determinant is plus one. Its Weyl action negates one
coordinate in each orthogonal packet. For $a\geq2$ the two
orthogonal root systems span their coordinate spaces; for $a=1$
the indicated component negates both remaining orthogonal scalar
directions. The sole additional cocharacter centralizing the
connected type-A factor is its scalar line. The full-component
packet-reversing element interchanges the two equal orthogonal
packets and sends this type-A scalar line to its negative.
After requiring invariance under the double graph, only that
type-A line could remain; invariance under packet reversal removes
it. For $c_0=0$ this last step is unnecessary. Thus the full
centralizer centralizes no nonzero cocharacter. A subgroup in a
proper Levi would centralize a nonzero cocharacter in
that Levi's connected center, a contradiction. This is
a criterion in the actual adjoint orthogonal group;
passing to the central quotient does not remove the
double-odd orthogonal element. Rational Frobenius forms
do not change the algebraic criterion.

The packet-reversing component survives this deletion: its
quarter-turn inversion determinant changes by
$(-1)^{\dim(V_A)/2}=(-1)^{2\delta w_A}=1$, while the two orthogonal
packet dimensions remain equal. Its square is either the identity
component tag or the double-graph tag according to the parity of
the remaining quarter multiplicity; this parity is unchanged by
the even deletion. This records the $V_4/C_4$ distinction rather
than presuming the component group is elementary abelian.
In the unfolded split full-diagonal rows the component injection
into the Spin center has the same Frobenius action: total rank
parity and the paired factor's positive orthogonal rational sign
are unchanged. This rational statement is scoped to those rows;
it does not infer quasi-isolation for an arbitrary nonbalanced
connected centralizer with a free type-A center.

The rank induction stays within these actual toral
quasi-isolated rows, including the residual quarter core when
$c_0>0$. Lemma~\ref{lem:ordinary-strict-rank-edges} records the
strict inequality $\operatorname{rank}(G_O)<n$ and the literal
source decoration; Lemma~\ref{lem:ordinary-source-data} and
Proposition~\ref{prop:ordinary-fixed-defect-map} supply the
matched regular correspondence and canonical normalizer at
that lower rank.

The already constructed lower-factor canonical extensions
satisfy Lemma~\ref{lem:central-source-height-filter}.
On a tag having a height-zero relative label its source
inertia has index prime to $\ell$ in the source block inertia,
so the canonical relative label $\eta_0=1$ is also height zero.
The lower whole-factor map therefore applies to the stable
auxiliary height-zero subsets used for extraction. The
independently known combined defect and the two-primary
kernel and rational Lang quotient make heights add at odd
$\ell$; this step does not use the combined extension to
calculate its own defect.
The combined source extension is constructed before the
ambient regular map. Thereafter every relative character and
every quotient-linear translate is retained by
Proposition~\ref{result-combined_full_triple_transfer-0b4dcb1341}
and Lemma~\ref{result-combined_full_triple_transfer-ee5b8b4517},
on their stated stable source domains.
For a pure paired moving factor of rank at least six,
Lemma~\ref{u-paired_all_relative_normalization-lemma}
identifies the initial regular map for every relative character.
The small bases and their literal source domains are those of
Lemma~\ref{lem:ordinary-strict-rank-edges}.

\paragraph{Base and reduction boundaries.}
No blanket type-$A_3$ result at $\ell=3$ is assumed.
In the common-graph row the pointwise-$S$ double graph
requires a zero natural $S$-weight in each orthogonal packet,
so the residual rank is $r\ge2$. If
$\operatorname{rank}(G_O)\le3$, the orthogonal moving
weight is $w_O\le1$. For $w_O=1$ its rational torus
$\ell$-part is cyclic: the relative colour order divides
$4d$, which is prime to $\ell$, and $\mathfrak S_1$
contributes no permutation $\ell$-part. The canonical
residual factors have defect zero; the residual type-$A$
centres are $\ell'$ when their effective order exceeds one,
and their cores are empty in order one. Consequently
$D_O=Q_O$ is cyclic and
$N_{G_O^F}(D_O)=N_{G_O^F}(Q_O)$.
The prescribed whole-factor maps, with their literal torus
source extension, are
Lemma~\ref{lem:literal-cyclic-type-a-whole-bases}
and Lemma~\ref{lem:spin6-unfolded-decorated-block-ending}
in their respective physical domains. The weight-zero
auxiliary factor uses its defect-zero identity map.

The base arguments above and the strict lower-rank calls of
Lemma~\ref{lem:ordinary-strict-rank-edges} supply the specified
whole-factor input. Simultaneous projective gluing uses
Proposition~\ref{result-combined_full_triple_transfer-0b4dcb1341}
and Proposition~\ref{result-combined_d_ge_3_block_triple_assembly-a576df6a6f},
which retain the common central and Lang fibres. This root
calculation proves the induction domain; it does not replace
those source-transfer and block equations.

\endgroup

\subsection{The selected paired source genuinely extends}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi

\begin{proposition}[The selected paired source genuinely extends]\label{result-paired_source_clifford_extension-22aacd79c5}
Let $\widehat N=NE$ be the actual ordinary upper group, where $E$
consists of the source-normalizing graph and field companions with
their finite period words. Use the stable-domain product bridge and
the actual Section~5 good transversal: Cabanes--Sp\"ath Theorem~5.20,
restricted to the unique paired orientation constituent, followed by
the product character-triple construction. On the designated canonical
auxiliary relative-label-$1$ family, require the factor maps to retain
that family and all its regular quotient-linear translates. Use the
single local diagonal orbit and transferred $\widehat N$-stable
transversal proved in
Section~\ref{construction-combined_full_triple_transfer}, auxiliary
trivial-relative orbit, and
Section~\ref{construction-combined_d_ge_3_block_triple_assembly},
auxiliary-orbit and canonical-source extension results. In the orbit
of the degree-minimal character in \eqref{u-paired_source_clifford_extension-eq-3}, let $\psi'$ be the selected
local good origin and put $\lambda'=\psi'|_L$. Then
\begin{equation}
 \widehat N_{\lambda'}\leq\widehat N_{\psi'},
 \qquad \lambda'\text{ genuinely extends to }
              \widehat N_{\lambda'}.
                                                        \label{u-paired_source_clifford_extension-eq-4}
\end{equation}
If the canonical regular source orbit is stable under an actual graph
companion $g$ up to a quotient-linear twist, this same auxiliary orbit
and canonical no-fusion give $\psi'^g=\psi'$ and $\lambda'^g=\lambda'$.
The upper group in \eqref{u-paired_source_clifford_extension-eq-4} is the ordinary $NE$ group; no containment of
external regular-diagonal source inertia in $\widetilde N E$ is asserted.
\end{proposition}
\begin{proof}
The orientation domain is stable under every actual source
normalizer; its coupled inner translate is disjoint. Thus the
Section 5 genuine extension restricts to its unique orientation
isotypic constituent, and the product character-triple comparison
transfers that genuine extension to $\psi'$. The product bridge
retains the same core character, so diagonal transport preserves the
equal-inertia and exact restriction calculation above. The additional
full-source containment does not follow from that calculation alone.
An element of $\widehat N_{\lambda'}$ sends a regular covering source
to a quotient-linear translate. Relative label $1$ is fixed by each
induced relative-group automorphism. The designated factor-family
retention and the two normal-subgroup lifts therefore preserve the
auxiliary local family. The actual central-gluing calculation makes
this family one diagonal orbit, and the transferred
$\widehat N$-stable transversal has just one member $\psi'$ in that
orbit. Thus every element of $\widehat N_{\lambda'}$ fixes $\psi'$,
proving the containment in \eqref{u-paired_source_clifford_extension-eq-4}. The common inner Lang diagonal belongs
to $N$ and fixes its characters; the argument also includes all actual
graph--field companions in $\widehat N$.

The genuine good extension of $\psi'$ is consequently defined on
$\widehat N_{\lambda'}$. Equation \eqref{u-paired_source_clifford_extension-eq-3} gives its
$\lambda'$-isotypic space dimension $\lambda'(1)$. Restricting to that
space yields \eqref{u-paired_source_clifford_extension-eq-4}, preserving every graph, field and central period
word. For the last assertion the canonical regular-source condition
preserves the same auxiliary orbit, so transversal stability fixes
$\psi'$. Clifford theory makes $\lambda'^g$ an $N$-conjugate of
$\lambda'$. Enguehard's canonical no-fusion equality, applied to the
regular source whose restriction is unchanged by the linear twist,
then gives $\lambda'^g=\lambda'$, as in
Section~\ref{construction-dade_canonical_source_extension}. This use is confined to
the canonical relative-label-$1$ family; it supplies neither arbitrary
relative-label source multiplicity one nor an external regular-diagonal
source extension.
\end{proof}

\paragraph{Exact scope.}
The construction selects one canonical source in its diagonal orbit;
it does not assert graph extension for the opposite source-block sign.
The actual graph must centralize the source defect pointwise to apply
the global/local Dade propositions. The product bridge uses its actual
$A_0$ domain stabilizer; no simply connected Bonnaf\'e--Rouquier
extension across the disjoint coupled-inner domain is claimed.
Rank-four triality transport and the Section 5 low-rank hypotheses
remain separate boundary certificates.

\endgroup

\subsection{One auxiliary orbit in the actual rational fibre}\label{construction-combined_d_ge_3_block_triple_assembly}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi
\ifcsname Ind\endcsname
\renewcommand{\Ind}{\operatorname{Ind}}
\else
\newcommand{\Ind}{\operatorname{Ind}}
\fi

\paragraph{Exact scope.}
Let $G=\mathbf G^F$ be the ordinary simply connected group of
type $D_n$ or ${}^2D_n$, with $n\geq5$ and $q$ odd. Let
$\ell\ne p$ be odd and $d=\operatorname{ord}_\ell(q)\geq3$.
Consider a quasi-isolated source having an orthogonal toral moving
scope $V_O$, a paired quarter-turn moving scope $V_A$, and residual
scope $U$. Write
\begin{equation}
 S=S_AS_O,\quad Q=\Z(\mathbf L)^F_\ell,\quad
 L=\C_G(Q)=\C_G(S),\quad N=\N_G(Q)=\N_G(S).             \label{u-combined_d_ge_3_block_triple_assembly-eq-1}
\end{equation}
The activity and residual ranks are the full-source-normalized
ranks of Lemma~\ref{lem:rootless-source-activity}.
In particular a negative folded $D_1^-(q^2)$ at $d=4$
is included in $V_O$ as one negative toral cycle, so its
$Q_O=C_{(q^2+1)_\ell}$ is not removed from
\eqref{u-combined_d_ge_3_block_triple_assembly-eq-1}.
The paired rank $m_A=2\delta w_A>0$, where $\delta=d/\gcd(d,2)$,
is even and has positive orthogonal rational form. The residual
rank is at least two in the pointwise common-graph branch;
this restriction concerns the genuine zero-weight graph
argument, not the inherited graph on the whole lower factor.
The lower factor
$G_O=\operatorname{Spin}(U\perp V_O)^F$ is used with its
\emph{whole-group decorated canonical all-toral map}, retaining
the source, its trivial relative family, quotient-linear translates
and full actual mixed diagonal--field triples. Its local group is
$\N_{G_O}(Q_O)$; a proper-subgroup CS map is not this input.

The lower $G_O$ is used with its completed whole-group map
from strict lower-rank induction. When its moving rank is at
least four, the source construction uses the all-toral assembly.
When $0<\delta w_O<4$, the moving-normalizer component uses
Section~\ref{construction-decorated_cyclic_moving_bases}, with
its prescribed $SL_2(q^2),SL_4(q),SU_4(q)$ source maps and
good trivial-relative preimage. This moving component is not
itself a whole map for a larger $G_O$; that whole map is
supplied at the strictly smaller total rank by
Lemma~\ref{lem:ordinary-strict-rank-edges}
and Proposition~\ref{prop:ordinary-fixed-defect-map}.
An auxiliary rank-four $G_O$ uses only the natural order-two
graph companion inherited from the ambient $n\ge5$
decomposition. For $w_O=0$ the auxiliary block has defect zero
and the identity map is used. Deleting $V_A$ strictly decreases
total rank and retains the quasi-isolated residual-quarter-core
source proved above.

The pure paired input is the full orientation-preserving $\geq_c$
map in Section~\ref{construction-paired_moving_bridge_domain}, including mixed
diagonal--field elements and regular quotient-linear covariance.
At $m_A=4$, use the same source operators of
Lemma~\ref{u-paired_rank_four_effective_four_decorated_source-source},
the all-relative finite map of
Proposition~\ref{u-paired_rank_four_effective_four_decorated_source-finite},
and its completed ambient map of
Theorem~\ref{u-paired_rank_four_effective_four_decorated_source-ambient}.
Their upper is exactly the inherited vector-preserving upper
in this ambient $n\ge5$ decomposition; a full native
$S_3$ upper is not substituted. Its actual character
stabilizer equals its block stabilizer and has half-volume
bit one; the vector Lang tag remains free.
The structural and retention inputs are
Propositions~\ref{prop:rational-rows},
\ref{prop:component-certificates} and
\ref{prop:regular-height-zero-source-union}.
All conclusions below are restricted to the source domains
just stated.

\begin{lemma}[One auxiliary orbit in the actual rational fibre]\label{result-combined_d_ge_3_block_triple_assembly-73dcd15383}
The paired canonical relative label $1$ and the lower toral
canonical relative label $1$ produce one regular-diagonal
auxiliary orbit on the rational connected product $J$ and one
matched orbit locally. Actual source-inertia companions preserve
that local orbit.
\end{lemma}
\begin{proof}
The exact fibre of Section~\ref{construction-combined_central_gluing_orbit}
has algebraic centres $Z_A,Z_O$ and half-volume maps $h_i$.
Put $K=\ker(h_A+h_O)$ and $D_i=Z_i/(F-1)Z_i$. Then
\begin{equation}
 1\to\langle(z_A,z_O)\rangle\to K\to Z(\mathbf G)\to1,
 \qquad T=\operatorname{im}K=\ker(\bar h_A+\bar h_O).     \label{u-combined_d_ge_3_block_triple_assembly-eq-2}
\end{equation}
For the actual factor character stabilizers $H_A,H_O$,
$\bar h_A(H_A)=C_2$ gives
\begin{equation}
                  T(H_A\times H_O)=D_A\times D_O.       \label{u-combined_d_ge_3_block_triple_assembly-eq-3}
\end{equation}
Thus $T$ is transitive on factor pairs. The shared inner vector
$(\bar z_A,\bar z_O)$ is free by the paired certificate, so each
factor character induces uniquely across the rational index-two
fibre. Passing to vector orbits preserves transitivity.
Every $T$ tag is realized in the actual regular source normalizer:
solve $\mathcal L_F(t_i)=u_i$ in the source-centralizer tori,
then cancel the product's central Lang value in the connected
ambient regular centre. The resulting rational element centralizes
both source tori. Locally $N=N_0L$ has precisely the same fibre.

A companion fixing the combined canonical source preserves its
factor-source orbit up to the shared tag. Its independent regular
covering sources are sent to quotient-linear translates. Both
factor maps retain those translates and relative label $1$.
The two normal-subgroup transfers retain the other factor, so
they preserve this designated family, which \eqref{u-combined_d_ge_3_block_triple_assembly-eq-3} makes one local
diagonal orbit. The extra volume component in \eqref{u-combined_d_ge_3_block_triple_assembly-eq-2} is retained.
\end{proof}

\begin{proposition}[Full genuine extension of a selected canonical source]\label{result-combined_d_ge_3_block_triple_assembly-a576df6a6f}
The combined canonical source orbit has an actual upper-stable
regular-diagonal transversal of members $\lambda$ extending to
$\widehat N_\lambda$. Every character of the central-defect
source block has a compatible actual-inertia extension.
\end{proposition}
\begin{proof}
CS Theorem~5.20 on the actual two-factor maximal-rank group $M$
supplies good origins with genuine full actual inertia extensions.
The coupled odd component changes paired orientation. The
whole-orthogonal-complement argument in
Section~\ref{construction-combined_central_gluing_orbit}
proves that the actual source companions preserve orientation,
also when the normalized zero-weight residual has rank zero.
The inherited lower graph, its torus-return element and its
field word are supplied by the whole decorated $G_O$ map.
The two-factor model still has factor ranks at least two
and total rank at least five; for the smallest normalized
$\Phi_4$ case the forms are paired positive rank four and
orthogonal negative rank two. Thus the Section~5 finite
good-origin input is applied to its actual model, without
requiring a residual-supported graph or enlarging either
factor upper. A good $M$-character restricts to a unique
chosen-orientation constituent on $J=M^\circ$; its invariant
isotypic space extracts a genuine good extension.

The two factor maps are full $\ge_c$ maps on the actual
induced mixed uppers. Source-centralizer torus Lang gives
the shared vector tag, so the actual Frattini equations
\eqref{u-combined_full_triple_transfer-eq-2} hold independently
of a nonempty zero-weight residual. The two normal-subgroup
transfers of
Proposition~\ref{result-combined_full_triple_transfer-0b4dcb1341}
therefore retain the other factor, every central scalar,
and the same mixed field--Lang factor set. A genuine
extension of the selected $J$-constituent consequently
gives a genuine local good extension on that same actual
upper: its factor set is one on both sides, including
the represented finite kernel word. This conclusion is
conditional on the two separately completed factor maps,
and precedes the current source-isotypic extraction.
Finally \eqref{u-combined_d_ge_3_block_triple_assembly-eq-3}
uses only the paired half-volume stabilizer and makes
the retained trivial-relative family one local diagonal
orbit, even for the rank-two toral $G_O$. Its stable
good transversal then fixes the designated local point
under every actual source-inertia companion. The
coefficient-one source space extracts the stated genuine
canonical source extension with all original periods.

Apply Section~\ref{construction-combined_full_triple_transfer} first to $G_A$
and then to $G_O$. The actual equations are
\begin{equation}
 A=G_AA_A,\quad A_A=G_OH,\quad J=G_AJ_A,\quad J_A=G_ON.   \label{u-combined_d_ge_3_block_triple_assembly-eq-4}
\end{equation}
The full $\geq_c$ transfer retains common central scalars and
quotient-linear twists. It transports the good transversal to a
$\widehat N$-stable $\widetilde N$-transversal of genuinely
extendible local origins. Source-torus Lang identifies diagonal
orbits. Its flat transport is CS Lemma~6.11, with the established
quotient-linear normalization of the actual kernel word $vF_q$.

Choose the unique good local member $\psi_0$ in the orbit of
Lemma~\ref{result-combined_d_ge_3_block_triple_assembly-73dcd15383}.
Every element of $\widehat N_\lambda$ preserves that orbit and
therefore fixes $\psi_0$. Its source restriction has multiplicity
one: the paired factor restricts irreducibly, the lower trivial
relative factor restricts multiplicity-free, and shared vector
freeness gives one Mackey coset across $N=N_0L$. Two source pairs
cannot be fused by the shared tag, which moves their identical
paired factor. The invariant $\lambda$-isotypic space consequently
has dimension $\lambda(1)$ and extracts the genuine full source
extension, retaining every finite word. Enguehard
Proposition~2.4.2(a) makes the source fixed literally, rather
than merely conjugate under $N$. The same unique-orbit construction
provides the stated stable source transversal.

The source block $c$ has
\begin{equation}
                 \Irr(c)=\{\lambda\xi:\xi\in\Lin(L)_\ell\}. \label{u-combined_d_ge_3_block_triple_assembly-eq-5}
\end{equation}
Indeed $Q$ is killed by canonical $\lambda$, its quotient block
has one defect-zero character, and the derived source has only
two-primary centre. The odd part of the abelianization is its
full toral central defect. Its distinct odd linear twists exhaust
the $|Q|$ source characters. The actual two-primary Tits companion
construction in Section~\ref{construction-odd_linear_tits_extensions}
extends $\xi$ by $\xi(lu)=\xi(l)$, since the companion intersection
with $L$ is two-primary. Fixing $\lambda\xi$ fixes the unique
canonical character and then $\xi$ separately. Multiply their
extensions on its actual inertia. This argument requires central
defect and canonical uniqueness, not unipotence of $\lambda$.
\end{proof}

\begin{lemma}[Complete block-preserving regular height-zero map]\label{result-combined_d_ge_3_block_triple_assembly-9fab0c905f}
On the regular characters above the chosen height-zero block orbit,
there is a central-character preserving
$\Lin(\widetilde G/G)\rtimes\widehat N$-equivariant bijection
\begin{equation}
 \widetilde\Omega\bigl(I_{\widetilde L,\widetilde\lambda\xi_t}(\eta)\bigr)
 =\Ind_{\widetilde N_{\widetilde\lambda\xi_t}}^{\widetilde N}
          \bigl(\widetilde\Lambda(\widetilde\lambda\xi_t)\eta\bigr). \label{u-combined_d_ge_3_block_triple_assembly-eq-6}
\end{equation}
It maps the actual regular global block to its actual local Brauer
block and preserves height zero.
\end{lemma}
\begin{proof}
Section~\ref{sec:geometry} first uses
Enguehard's connected-centre Jordan block map. Its endoscopic
central-two cover has irreducible odd-series isotypy by
Propositions~1.3.7(b.2), 1.3.4, preserves source blocks and heights,
and permits the SC-derived unipotent retention proof of RSF
Lemma~7.17. The actual centre equality places its label in
$Z(\widetilde{\mathbf L}^{*})^F_\ell$. Hence every global
height-zero character has the retained original source in \eqref{u-combined_d_ge_3_block_triple_assembly-eq-6}.
This is not fixed-source retention for all positive heights.

Proposition~\ref{result-combined_d_ge_3_block_triple_assembly-a576df6a6f}
supplies the regular source map by CS
Proposition~2.3, as in Proposition~6.8. Its required maximal
extendibility $L\lhd\widetilde L$ follows from CE Theorem~15.11
for the SC derived Levi and CS Proposition~2.2(b). The remaining
hypotheses are the actual equations $\widetilde N=N\widetilde L$,
$\widetilde L/L\simeq\widetilde N/N$ abelian and the proved stable
source transversal. The construction restricted to this stable
source family gives full quotient-linear covariance, including
even-order twists. Explicitly, choose the canonical source
transversal first, then all its odd central twists. A companion
fixing a twisted source fixes its canonical block character and
then the twist separately, while regular diagonal conjugation
acts trivially on the source abelianization. Thus this is an
actual upper-stable transversal on the whole family \eqref{u-combined_d_ge_3_block_triple_assembly-eq-5}.
\cite[Proposition~2.3]{CS26} lifts this same extension map, not an unrelated
choice of regular extensions. Rossi Lemmas~3.5--3.6 in the connected-centre
classical group and ordinary Clifford induction give \eqref{u-combined_d_ge_3_block_triple_assembly-eq-6}.
Full automorphism and linear covariance use the explicit
proof of Rossi Lemma~3.14, equations (3.7)--(3.8), on
this upper- and linear-stable retained family. They do
not assume an extension map on its complement.

The independent local diagonal extension on every
retained relative label is
Section~\ref{construction-paired_orientation_local_regular_extendibility}:
actual \cite[Proposition~5.28]{CS26} on $M\lhd\widetilde M$,
the disjoint paired orientation isotypic subspace,
and the two full actual regular central-triple
transfers prove extension to $\widetilde N_\psi$.
This precedes, and does not use, \eqref{u-combined_d_ge_3_block_triple_assembly-eq-6}'s inertia matching.

Canonical source uniqueness makes \eqref{u-combined_d_ge_3_block_triple_assembly-eq-6} well defined. The actual
source Brauer pair determines its unique local covering block;
Enguehard's retained-source induction membership places both sides
in the matched regular blocks. The exact prime-free
chain is Section~\ref{construction-canonical_source_regular_block_induction}:
Enguehard~2.1.6 gives $c^{\widetilde G}=\widetilde B$;
normalizer covering uniqueness and Fong--Reynolds give
$c^{\widetilde N}=\widetilde b$, and transitivity gives
$\widetilde b^{\widetilde G}=\widetilde B$.
Proposition~2.3.6 supplies retained membership for
every central odd tag with the same actual Jordan source.
Their degrees satisfy
\begin{equation}
 \widetilde\chi(1)_\ell=|\widetilde G:\widetilde N|_\ell
                     \widetilde\Omega(\widetilde\chi)(1)_\ell. \label{u-combined_d_ge_3_block_triple_assembly-eq-7}
\end{equation}
Matching defects gives matching heights. Locally every character
above the source block is a Clifford induction from \eqref{u-combined_d_ge_3_block_triple_assembly-eq-5} and a
relative irreducible, so \eqref{u-combined_d_ge_3_block_triple_assembly-eq-6}--\eqref{u-combined_d_ge_3_block_triple_assembly-eq-7} exhaust the local height-zero
domain too. To descend heights one needs more than two-power
restriction indices. Put $Z=Z(\widetilde G)$ and $Z_\ell=Z^F_\ell$.
The actual central-two regular embedding gives
$[\widetilde G:GZ^F]$ a power of two,
$Z_\ell\cap G=1$, and
$|\widetilde G:G|_\ell=|Z_\ell|$. A covering defect group is
$\widetilde D=DZ_\ell$: adjoining this central $\ell$-subgroup
enlarges the source Brauer pair by $Z_\ell$, and the remaining
index is $\ell'$; its maximal Brauer pair has the same odd
defect. Thus its defect exponent increases by
$v_\ell(|Z_\ell|)$, exactly the increase in group-order exponent.
Multiplicity-one restriction with two-power indices leaves the
character-degree $\ell$-part unchanged. The height formula
therefore gives $h(\widetilde\chi)=h(\chi)$. The same argument
applies to the actual local covering block. Both characters
have their common source central character. The two actual
parametrizations and the regular source map supply the stated
automorphism and quotient-linear covariance.
\end{proof}

\begin{theorem}[Block triples on the combined $d\geq3$ family]\label{result-combined_d_ge_3_block_triple_assembly-5899bd201d}
In the scope stated above, the height-zero map can be selected on
one block in each diagonal orbit to satisfy the full $\geq_b$
relation with canonical local group $N$. Actual diagonal transport
verifies the other blocks in that orbit.
\end{theorem}
\begin{proof}
Let $D$ be the effective diagonal group, $J_B$ the block stabilizer
and $H_\chi$ a constituent stabilizer. Equation \eqref{u-combined_d_ge_3_block_triple_assembly-eq-6} matches
$H_\chi$ and every quotient-linear semiratio. Global good origins
are Sp\"ath II Theorem A; local good origins are supplied by
Proposition~\ref{result-combined_d_ge_3_block_triple_assembly-a576df6a6f}. The finite selection proof in
Section~\ref{construction-all_toral_block_triple_assembly_audit} uses these
origins, full source extension, component certificates and \eqref{u-combined_d_ge_3_block_triple_assembly-eq-6}.
It does not use an all-toral source beyond supplying those inputs.
Its finite cases $H_\chi\le J_B\le D$ therefore apply here.

For $J_B=D$ origins have matching base blocks. For a cyclic pure
companion quotient, extend with its existing finite period.
At the order-four boundary $H_\chi=1<|J_B|=2$, the unfolded
rational tag has vector central character one. The retained
double-graph source has zero weight in each orthogonal packet,
so its supported graph $g$ pointwise centralizes $Q$, including
the independent paired scope.
Proposition~\ref{result-combined_d_ge_3_block_triple_assembly-a576df6a6f}
gives a fixed source
orbit with a pure graph projection: the free-diagonal raw-graph
lemma in Section~\ref{construction-mixed_component_rational_tag_classification}
is applied before source extraction, independently of an initially
returning graph--field word. Its canonical residual-label lemma
retains odd quarter-core size and rank-one orthogonal tori.
We apply Dade to that supported pure graph, whose action on the
quarter core is the identity, not to a mixed word acting by a
field power on $Q$.
Proposition~\ref{result-combined_d_ge_3_block_triple_assembly-a576df6a6f}
then selects a fixed source
with full genuine normalizer extension. Apply the central-defect
Dade proposition to $G\langle g\rangle$ and to $N\langle g\rangle$.
Both selected source blocks are fully ramified. Each character in
the selected $B,b$ is $g$-fixed and has one extension in each
graph-cover block. The fixed points of a free diagonal orbit form
one coset of $D^g=J_B$, so global and local good origins occupy
the same selected base-block fibres.

If $H_\chi=J_B<D$, each block fibre has one constituent and
source restoration fixes it under every relevant companion.
For noncyclic companion inertia the full source extension makes
both source graph extensions invariant under all source-restoring
fields. Centralizer covering and Harris--Kn\"orr make both
global and local graph-cover blocks invariant. Dade uniqueness
fixes the graph extensions of every field-fixed constituent;
these extend across the actual cyclic field quotient. Independent
diagonal translation of pure-field extensions is not used.
This proves Ruhstorfer's clauses (i)--(iv), with the identical
Clifford semiratios inherited from \eqref{u-combined_d_ge_3_block_triple_assembly-eq-6}.

For clause (v), the component certificates give a character of
$B$ extending to $\widetilde G_B$. The covering-block lemma
makes every intermediate block above $B$ invariant under that
group. The induced local Clifford block and global Clifford block
cover the same $B$ and are covered by the same regular block in
\eqref{u-combined_d_ge_3_block_triple_assembly-eq-6}. Their conjugator stabilizes $B$, hence fixes both blocks;
they are equal. Restriction to every intermediate diagonal
subgroup gives its unique covered block and every required
intermediate induction equation. Ruhstorfer Theorem~2.1 yields
the full $\geq_b$ relation and common central quotient.
Equal stabilizers extend the matched origins along diagonal and
companion orbits equivariantly.
Lemma~\ref{result-combined_d_ge_3_block_triple_assembly-9fab0c905f}
exhausts both height-zero
domains. Actual automorphism transport preserves all triple and
block equations for the other diagonal-conjugate blocks.
\end{proof}

\paragraph{Separate coverage boundaries.}
The same finite gluing and double-Dade proof works at $d=1,2$
when the two decorated factor inputs have their literal domains:
the moving source uses the established MS16 full graph--field maps,
and the lower whole-group map must retain its canonical source
and regular relative family. The small $d\ge3$ lemma does not
decorate a low whole-group cyclic block at $\ell=3$ from existence
of a Koshitani--Sp\"ath map. Those bases, full abstract $D_4$
uppers, nonquasi-isolated transfer and exceptional covers remain
separate certificates. This scoped theorem does not assert the
entire requested type-$D$ resolution.

\endgroup

\section{One paired colour with an arbitrary residual}\label{sec:chapter-14}

\subsection{The full source kernel and both signs}\label{construction-folded_one_paired_colour_arbitrary_residual}

\begingroup

\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname Br\endcsname
\renewcommand{\Br}{\operatorname{Br}}
\else
\newcommand{\Br}{\operatorname{Br}}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi

\paragraph{Exact scope.}
Let $q=p^f$ be odd, $\ell\ne p$ odd, and
$d=\operatorname{ord}_\ell(q)=\delta$ or $2\delta$, where
$\delta$ is odd; put $\nu=1$ or $-1$, respectively.
There are $w\ge1$ active folded orthogonal positive
$2\delta$-cycles and no active quarter cycle. The zero-weight
complement is $U$, of dimension $2R$, where $R\ge1$, and
$n=2\delta w+R\ge5$. The ambient group is the actual ordinary
$\Spin_{2n}^{\epsilon}(q)$, split or order-two twisted.
We assume the specified canonical pair has an actual residual
defect-zero character
\begin{equation}
 G_R=\Spin(U)^F,\qquad \rho_R\in\Irr(G_R),\qquad
                    \rho_R(k_R)=-1.                       \label{u-folded_one_paired_colour_arbitrary_residual-eq-1}
\end{equation}
Here and below a scalar value denotes the central character,
rather than the unnormalized character value. In the folded
order-four rows, $R=2r_O+r_A$ includes every inactive quarter
core; \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-1} is supplied by their actual residual rational label
$F(\widehat s_R)=-\widehat s_R$ and rational $SO\to PSO$
duality. No residual order-two, unipotent uniqueness, or
quasi-isolation assumption is imposed. This is a lemma for
these specified canonical pairs, not a claim that every
defect-zero character defines such a row. The empty residual
is the separately established pure case.

The pure paired input is the physical full source module and
full $\ge_b$ map in
Section~\ref{construction-folded_odd_cycle_source_extension} and
Section~\ref{construction-folded_positive_pure_block_assembly}.
For $\delta=1,w=1$ use
Section~\ref{construction-folded_rank_one_block_upgrade}; for $\delta=1,w=2$
use \eqref{u-folded_positive_two_cycle_coverage_audit-eq-3}--\eqref{u-folded_positive_two_cycle_coverage_audit-eq-6}.
Only the actual vector-preserving upper action inherited from
the ambient group is transported in the rank-four input.
An abstract full triality action on that proper factor is
not needed. These inputs apply at both $q\bmod4$ signs.

\begin{lemma}[The full source kernel and both signs]\label{result-folded_one_paired_colour_arbitrary_residual-4866e108b5}
Put $q_0=q^\delta$ and, in each packet,
$\alpha_j=e_j-\nu e_{j+\delta}$,
$\beta_j=e_j+\nu e_{j+\delta}$. The intrinsic cover of
$\mathbf L=\C_{\mathbf G}(S)$ is
\begin{equation}
 \mathbf G_R\times\SL_2^{\delta w}\times\mathbf T_\beta
       \longrightarrow\mathbf L,
\quad
 K_L=\{(k_R^{\sum u_j},z_\alpha^u,z_\beta^u):
                                   u\in\mathbb F_2^{\delta w}\}.
                                                               \label{u-folded_one_paired_colour_arbitrary_residual-eq-2}
\end{equation}
The rational core is $\SL_2(q_0)^w$. Its exceptional sources
and quadratic perpendicular characters have scalars
\begin{equation}
 d_0=(q_0-\nu)/2,\quad
 \kappa=(-1)^{(q_0+\nu)/2},\quad
 a=(-1)^{(q_0-\nu)/2}=-\kappa.                            \label{u-folded_one_paired_colour_arbitrary_residual-eq-3}
\end{equation}
Thus $(\kappa,a)=(-1,1)$ when $q\equiv\nu\pmod4$, and
$(\kappa,a)=(1,-1)$ when $q\equiv-\nu\pmod4$.
Their tensor with $\rho_R$ kills $K_L^F$ in both cases.
If $B_0$ is the rational image of the cover, then
\begin{equation}
 L/B_0=H^1(F,K_L)=C_2^w,
 \qquad \lambda(1)=(q_0-\nu)^w\rho_R(1).                 \label{u-folded_one_paired_colour_arbitrary_residual-eq-4}
\end{equation}
The full induction defining $\lambda$ is irreducible.
\end{lemma}
\begin{proof}
Each paired product $z_{\alpha,j}z_{\beta,j}$ is the
moving vector kernel, identified with $k_R$. This gives
exactly \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-2}, including the residual vector tag. Frobenius
permutes its coordinates in $w$ cycles of odd length
$\delta$. Both fixed and coinvariant spaces consequently
have dimension $w$. On each rational kernel generator the
tensor scalar is $(-1)\kappa a=1$.
A Lang coordinate flips the exceptional constituent of its
actual $\SL_2(q_0)$ factor; it also applies the residual
vector diagonal action when its total parity is odd.
The $2^w$ exceptional tensors are distinct regardless of
whether that residual action fixes $\rho_R$.
Thus their tensor has inertia $B_0$, and Clifford induction
gives \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-4}. This retains every Lang coordinate, not just
the common final one. Equivalently induce first across
the moving even fibre $C_2^{w-1}$ to its parity source
$\lambda_A$, and then across the common vector fibre
in $L/L_0=C_2$, where $L_0=L_A G_R$.
\end{proof}

\paragraph{The actual moving phase at the opposite sign.}
The pure module is valid for the values in \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-3}, including
$\kappa=1,a=-1$. To make this explicit, retain the physical
generators $r_i,b_i,s_i$ and $R_A=\prod_i r_i$ from the
odd-cycle note. Different packets commute, packet
permutations are genuine determinant-one lifts, and
\begin{equation}
\begin{array}{c|cc}
 &\nu=1&\nu=-1\\\hline
 r_i^\delta&v_{\alpha,i}&b_i\\
 r_i^{2\delta}&c_{\alpha,i}&c_{\beta,i}\\
 b_i^2&c_{\beta,i}&c_{\beta,i}.
\end{array}                                                    \label{u-folded_one_paired_colour_arbitrary_residual-eq-5}
\end{equation}
For $\nu=-1$, on the core give $r_i$ the operator
$C_i^{-f}$, with $C_i^{\delta f}=1$. Choose the toral
phase $\zeta^{2\delta}=a$, give $b_i$ phase $\zeta^\delta$,
and give the field tag phase $\mu$ with
$\mu^f=\zeta^{-w}$. Then $R_A\widehat F_p^{\,f}=1$
and the literal $2\delta f$ field power is $a^w$.
For $\nu=1$, the actual inner untwist gives
$A_i=\pi(c_{1,i})C_i$ and $U_i=(A_i^f)^{-1}$,
with $U_i^\delta=\pi(v_{\alpha,i})$ and
$U_i^{2\delta}=\kappa$. Give $r_i$ toral phase one,
$b_i$ phase $z$ with $z^2=a$, and the toral field phase
one. Then $\prod_i U_i\prod_i A_i^f=1$ and the literal
$2\delta f$ field power is $\kappa^w$.
All these are equations in the transported actual group;
the Lang cocycle in that note identifies the ordinary
global field with its inner-corrected field, rather than
declaring a raw adapted field to be the original one.
The free field tag of order $4\delta f$ retains the
central powers. Its defining word has the displayed
value one. For every odd retained twist the whole
frame--field stabilizer intersects the source only in
the two-primary loops of \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-5}; strict torus induction
therefore gives its genuine module as well.

\begin{lemma}[The actual normalizer and source nonfusion]\label{result-folded_one_paired_colour_arbitrary_residual-35b9b412bf}
Let $Q=S_\ell^F$ be the full primitive moving base,
$\mathbf J=\mathbf G_A\mathbf G_R$, and
$N_A=\N_{G_A}(Q)$. Then
\begin{equation}
 N=\N_G(Q)=\N_J(Q),\quad
 N_0=N_A G_R,\quad N=N_0L,\quad
                 N/N_0=L/L_0=C_2.                       \label{u-folded_one_paired_colour_arbitrary_residual-eq-6}
\end{equation}
The $N$-orbit of an undecorated canonical source block
contains no distinct effective-diagonal translate of it.
\end{lemma}
\begin{proof}
The moving natural weights and their negatives have
multiplicity two. Within each first half of length
$\delta$, the exact order of $q$ modulo $\ell$ excludes
additional equalities up to sign; distinct packet
coordinates are independent. The residual space is
exactly the zero-weight space. Permuting paired weight
spaces of dimension four has determinant one;
exchanging two dual spaces of dimension two has determinant
$(-1)^2=1$; a centralizing $GL_2$ acts as $(A,A^{-T})$
and also has determinant one. Thus every moving
orthogonal normalizer lies in $SO(V_A)$ and an ambient
special isometry also lies in $SO(U)$ on the residual.
Its Spin preimage is exactly $\mathbf J$. This proves
the first equality in \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-6}, including on finite $Q$.
The common-kernel Lang sequence and toral Lang
representatives centralizing $Q$ give the other equalities.

The actual generators \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-5}, packet permutations and
the even moving Lang fibre preserve each moving
exceptional parity. Hence $N_A$ fixes each
undecorated parity source $\lambda_A$.
The group $G_R$ acts inner on $\rho_R$.
The remaining common Lang coset is in $L$ and fixes
its induced source $\lambda$, even though it moves
the inducing pair. These exhaust $N$. The same
argument applies to each diagonal-translated inducing
pair. Since all its source-block characters are the
canonical source times odd central twists, $N$
cannot fuse two distinct such source blocks.
No classification of residual order-four components
has been used or suppressed.
\end{proof}

\begin{lemma}[The exact scalar fibre and both block stabilizers]\label{result-folded_one_paired_colour_arbitrary_residual-f0011f6b72}
Use the distinguished scalar centre
$Z_i^{\rm scal}=\pi_i^{-1}(\{I,-I\})$ and its half map
$h_i:Z_i^{\rm scal}\to C_2$, with kernel $\langle k_i\rangle$.
Put
\begin{equation}
 D_i=Z_i^{\rm scal}/(F-1)Z_i^{\rm scal},\quad
 S_D=\ker(\bar h_A+\bar h_R),\quad
 \Delta=S_D/\langle([k_A],[k_R])\rangle .                  \label{u-folded_one_paired_colour_arbitrary_residual-eq-7}
\end{equation}
Here $D_A=C_2^2$. Write $H_R=\operatorname{Stab}_{D_R}(\rho_R)$.
Then
\begin{equation}
 H_A=\langle[c_\beta]\rangle,\quad
 \bar h_A(c_\beta)=1,\quad [k_A]\notin H_A,
\quad
 H_\lambda=\{([c_\beta]^{\bar h_R(x)},x)\bmod k_D:
                                       x\in H_R\}.       \label{u-folded_one_paired_colour_arbitrary_residual-eq-8}
\end{equation}
The source orbit has size $|D_R:H_R|$ and
$H_\lambda\cong H_R$. For its canonical ambient and
normalizer blocks $B,b$, their exact diagonal stabilizers are
\begin{equation}
                         J_B=J_b=H_\lambda.              \label{u-folded_one_paired_colour_arbitrary_residual-eq-9}
\end{equation}
\end{lemma}
\begin{proof}
The inverse image of an ambient scalar is the equal-half
subgroup of the factor scalar centres. Its Frobenius
differences have half bit zero. Since $F$ fixes $D_A$,
factor difference representatives can be adjusted in
the moving half-one centre, giving precisely the fibre
$S_D$ on coinvariants. Toral Lang in factor tori,
followed by inverse Lang in the connected regular
centre, realizes every element of $S_D$ by a rational
regular element centralizing $Q$. The common vector
pair is already rational in $L$.
A $c_\beta$ Lang solution lies in the perpendicular
torus and centralizes the moving source. A vector
boundary flips one exceptional core constituent.
This proves $H_A$ in \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-8} at both signs, keeping
$\lambda_A(c_\beta)=a^w$. On the product of source
orbits, $S_D$ is transitive because $H_A$ has half bit
one. The common vector acts freely on the moving
orbit. Quotienting that inner action gives exactly
\eqref{u-folded_one_paired_colour_arbitrary_residual-eq-8}, with no restriction on $H_R$.

The defect is $D_B=Q\rtimes P$, with
$P\in\operatorname{Syl}_\ell(\mathfrak S_w)$; the
residual block contributes no defect. The full
coordinates of $Q$ have order $(q_0-\nu)_\ell$.
If an abelian normal subgroup contains a nontrivial
permutation $v$, commutativity forces $(v-1)^2Q=0$.
A full coordinate on a nontrivial odd cycle gives
three distinct coefficients $1,-2,1$, a contradiction
modulo every odd $\ell$. Thus $Q$ is the unique maximal
normal abelian subgroup of $D_B$, and is characteristic.
Also $\C_{\mathbf G}(Q)=\mathbf L$ by the preceding
weight calculation.

A diagonal fixing $B$ sends a maximal Brauer pair to
a $G$-conjugate. After that conjugacy its characteristic
subpair at $Q$ is carried to the original source pair,
so the conjugator normalizes $Q$ and lies in $N$.
Conversely preserving that source-pair orbit preserves
the canonical block. The nonfusion lemma therefore
identifies $J_B$ with the source stabilizer. The same
source-pair argument inside $N$ gives $J_b$.
The residual block is defect zero, hence has exactly
one ordinary character; its block and character
stabilizers are both $H_R$. This proves \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-9}.
\end{proof}

\paragraph{Residual low ranks and the central companion.}
For even $R\ge2$, $D_R$ is $C_2^2$ or $C_2$ in split
or twisted type. For odd $R$, the scalar centre is
$\langle\omega_R\rangle=C_4$, $\omega_R^2=k_R$, and
$F(\omega_R)=\omega_R^{\epsilon_R q}$. Thus $D_R=C_4$
or $C_2$ according as $\epsilon_R q\equiv1$ or $-1$
modulo four. In rank one this is the distinguished
$\mu_4$ in the connected $\Spin_2$ torus, not its
whole centre. Its scalar Lang tags centralize the
torus, so $H_R=D_R$ and $H_\lambda=\Delta$.
An actual defect-zero torus source requires
$\ell\nmid|G_R|$. This condition is not inferred
from rank alone.

For $R\ge4$, actual residual ordinary-character good
origins and genuine graph--field extensions are supplied
by Sp\"ath II. For $R=3$ use the corresponding global
ordinary-character theorem for $\SL_4$ or $\mathrm{SU}_4$;
for $R=2$ use the $\SL_2$ product or folded
$\SL_2(q^2)$ construction; for $R=1$ use its linear
torus module. These small-rank ordinary inputs are
also recorded in
\href{https://arxiv.org/html/2410.20392v2}{CS2410,
Theorem 3.16}. No whole type-$A$ block map at three
is an input: the residual block map is the identity.

The ambient central character has $k=-1$. Its actual
graph--field inertia is cyclic and acts trivially on
\eqref{u-folded_one_paired_colour_arbitrary_residual-eq-7}. In even split rank the natural graph changes
the rational volume by $k$, and is excluded; in
twisted rank the outer group is cyclic of order
dividing $2f$. In odd rank with rational centre $C_4$
the faithful value $\omega\mapsto\pm i$ imposes the
sign equation $(-1)^g p^j\equiv1\pmod4$.
In split type its inertia is $\langle F_p\rangle$
if $p\equiv1\pmod4$, and $\langle\gamma F_p\rangle$
if $p\equiv3\pmod4$ and $f$ is even. In twisted
type with centre $C_4$ it is $\langle F_p^2\rangle$
of order $f$. If the rational centre is $C_2$, the
split odd-rank case has $p\equiv3$, $f$ odd, so
$C_2\times C_f$ is cyclic; the twisted outer group
is already cyclic. Support graph on $U$. The moving
rank is even, so ambient and residual scalar
Frobenius exponents agree; every allowed companion
acts trivially on $D_R$, and fields fix $D_A$.
All actual character inertias are subgroups of this
cyclic central inertia. Consequently all diagonal
translates of residual good origins remain good.

\begin{lemma}[A genuine simultaneous module with the actual common period]\label{result-folded_one_paired_colour_arbitrary_residual-c217f45c70}
On every retained source family $\lambda\xi$ there
is an actual normalizer--companion equivariant source
extension map. It retains the literal field word
and all regular quotient-linear characters.
\end{lemma}
\begin{proof}
Choose the pure paired good source and a residual
good origin, using their actual-upper equivariant
maps. Fix paired orientation. The equal-half fibre
in \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-7} identifies a mixed regular source orbit
with exactly the residual $D_R$-orbit: a residual
tag $x$ is matched uniquely by the paired stabilizer
$c_\beta^{\bar h_R(x)}$. Thus the induced factor
good transversals give a genuine $\widehat N$-stable
$\widetilde L$-transversal. Equation \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-6} shows that
normalizer action is factor action plus the inner
common Lang coset. Companions commute with the
tags, so these good choices are stable on companion
orbits. A source-restoring companion fixes the
selected inducing pair; the common coset would
change its paired parity. Equivariance of the
\emph{chosen} factor source maps implies it fixes
their chosen extensions, not just the sources.

Let $u$ generate such a cyclic inertia, and let
$h$ be its actual order modulo $N$. Because the
nontrivial common coset moves the inducing pair,
\begin{equation}
 u^h=n_A g_R\in N_0.                                    \label{u-folded_one_paired_colour_arbitrary_residual-eq-10}
\end{equation}
Its factorization is unique up to $(k_A,k_R)$.
Conjugation by $u$ either fixes both factors or
changes both by their vector kernels. For the
irreducible factor intertwiners one has
\begin{equation}
 T_A^h=b_A\tau_A(n_A),\qquad
 T_R^h=b_R\rho_R(g_R).                                  \label{u-folded_one_paired_colour_arbitrary_residual-eq-11}
\end{equation}
The simultaneous-vector alternative would negate
both right-hand matrices. Each $T_i$ commutes with
its own power, so this is impossible, since each
vector scalar is $-1$. Normalize $b_A,b_R$
\emph{individually} to one. The normalized operators
have finite order and their tensor kills the common
kernel. It satisfies the actual word \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-10}, not an
independently imposed raw-field period. Induce from
$N_0\langle u\rangle$ to $N\langle u\rangle$.
The common coset changes paired parity, so its
restriction to $N$ is irreducible; its restriction
to $L$ is exactly $\lambda\xi$ by induction in stages.
The pure odd-twist frame construction following
\eqref{u-folded_one_paired_colour_arbitrary_residual-eq-5} supplies every combined frame--field stabilizer.

To obtain full regular covariance use
$X=\widetilde L$, $A=\widetilde N$,
$\widehat A=\widetilde N\widehat N$,
$\widehat A_0=\widehat N$, $X_0=L$, $A_0=N$.
Toral Lang gives $\widetilde N=N\widetilde L$;
after the actual finite-period quotient the
intersections are $\widetilde L\cap\widehat N=L$
and $\widetilde N\cap\widehat N=N$.
Maximal extendibility for $L\lhd\widetilde L$
follows from its simply connected derived Levi,
CE Theorem 15.11 and \cite[Proposition~2.2(b)]{CS26}, as
in \cite[Proposition~6.8]{CS26}. It is not inferred merely
from an abelian quotient. The stable transversal
and genuine map above satisfy \cite[Proposition~2.3]{CS26}.
Its strict regular induction grading gives all
$\Lin(\widetilde N/N)\rtimes\widehat N$
covariance, including the component of order two
and the full Clifford semiratios.
\end{proof}

\begin{proposition}[All local relative labels and good origins]\label{result-folded_one_paired_colour_arbitrary_residual-e071e30e95}
Tensor pure paired full $\ge_b$ with the identity
on the actual residual defect-zero block. Its
central-product/common-Lang construction supplies
local good origins in $N$ on \emph{every} relative
height-zero family, with split regular-diagonal
and companion stabilizers, genuine actual upper
extensions, and full quotient-linear covariance.
\end{proposition}
\begin{proof}
The pure paired canonical source extension was constructed
before this good-origin transfer. Its retained height-zero
tag domain is the one in
Lemma~\ref{lem:central-source-height-filter}, and its
trivial relative label is height zero on that domain.
The actual residual block has defect zero, so
$Q_R=1$ and $\rho_R(1)_\ell=|G_R|_\ell$.
The independently known product defect, central two-kernel
and rational two-primary Lang fibre make the product height
the sum of the factor heights. Thus the whole-factor block
input is used only on its height-zero characters; arbitrary
relative source modules are constructed by the preceding
source-extension argument.

The product kernel $K_0=\langle(k_A,k_R)\rangle$
has order two and intersects each factor trivially.
Both the global and local tensor blocks kill it.
For each intermediate upper group its integral
kernel-trivial corner is the quotient group algebra;
Brauer maps commute with the corner and centralizers
descend by coprime complement conjugacy. The actual
upper preserves the zero and nonzero scopes, so
centralizing the quotient factor groups is equivalent
to centralizing both injected factors. Thus product
block triples and butterfly retain the full upper
centralizer scalars and all intermediate block equations.

The common Lang representative can be chosen to
centralize the whole defect $Q\rtimes P$. Choose
one odd $P$-orbit of packets and identical toral
Lang solutions at corresponding positions. Its
boundary is $k_A$ because both its orbit size and
$\delta$ are odd. Pair it with a residual toral
solution with boundary $k_R$; $P$ acts trivially
there. Their rational image centralizes $Q$ and
the actual permutation lifts. Let $X$ be the
actual stabilizer of the covered $J$-block in
its chosen upper group, and put $G_0=G_A G_R$,
$H=\N_X(Q)$ and $M=G_0\cap H=N_0$. The
covering proposition needs, explicitly,
\begin{equation}
 X=G_0H,\qquad H=M\N_X(D_0),\quad D_0=Q\rtimes P.
                                                               \label{u-folded_one_paired_colour_arbitrary_residual-eq-12a}
\end{equation}
The tensor blocks of $G_0$ covered by this
$J$-block form its actual common-Lang orbit.
Correct an element of $X$ by that common
representative if needed to fix the selected
tensor block. Block Frattini corrects it by
$G_0$ to normalize $D_0$, hence its characteristic
$Q$, proving the first equality. For the second,
an element of $H$ sends the tensor block either
to itself or to its common conjugate. Correct
it by the common representative centralizing
$D_0$. It now stabilizes the canonical
$N_0$-block, by factor-map equivariance and
uniqueness above its source pair. Block
Frattini in $N_0$ corrects it by $M$ to
normalize $D_0$. This proves \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-12a} in the
actual covered-block inertia. At a regular
intermediate adjoin its central odd torus
to $D_0$; the same representatives centralize
it and give the same equations.
Use the normal-subgroup covering-block proposition
in \href{https://arxiv.org/html/2010.04499v2}{Ruhstorfer,
arXiv:2010.04499}, and Fong--Reynolds induction.
This is a $J\to N$ construction of local data;
it does not transfer a $J$-block to $G$.

For every pure local character $\psi_A$ over
$\lambda_A\xi_A$, including every relative $\eta$,
\begin{equation}
 \operatorname{Ind}_{N_0}^{N}(\psi_A\rho_R)               \label{u-folded_one_paired_colour_arbitrary_residual-eq-12}
\end{equation}
is irreducible because the common coset changes its
paired source parity. These exhaust the local family.
Factor full maps give good origins and split
stabilizers. The fixed paired orientation and the
equal-half fibre show that a companion restoring
\eqref{u-folded_one_paired_colour_arbitrary_residual-eq-12} must restore the two factor regular orbits;
their good origins then remove any diagonal
compensation. It cannot use the common coset to
return the chosen inducing pair. This proves the
inherited split. The proof \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-10}--\eqref{u-folded_one_paired_colour_arbitrary_residual-eq-11} applies to
these arbitrary local modules as well, since
their vector scalar is still $-1$. It gives a
genuine upper extension of \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-12}. All diagonal
translates remain good because companions commute
with the fibre. Source multiplicity can be
$\eta(1)$; no multiplicity-one or auxiliary
$\eta=1$ orbit hypothesis is used for this proposition.
The same matched projective matrices on every
intermediate group commute with restriction,
induction and all quotient-linear twists.
\end{proof}

\begin{lemma}[A local certificate and its ambient image]\label{result-folded_one_paired_colour_arbitrary_residual-28616d8853}
Choose the same nonidentity primitive order-$\ell$
label on all $w$ moving coordinates and the relative
label $\eta=1$. Its local character $\psi_*$ has
height zero and exact diagonal stabilizer
\begin{equation}
                   H_{\psi_*}=H_\lambda=J_B.              \label{u-folded_one_paired_colour_arbitrary_residual-eq-13}
\end{equation}
The full-linear ambient retained-source map gives
a height-zero character $\chi_*\in\Irr(B)$ with
$H_{\chi_*}=J_B$. It extends to $\widetilde G_B$.
\end{lemma}
\begin{proof}
On the pure paired factor all nonzero coordinates
have the same signed primitive orbit and no zero
coordinate remains. Both its regular and ordinary
relative stabilizers are $\mathfrak S_w$, as in
\eqref{u-folded_odd_cycle_source_extension-eq-9}. Genuine place
permutations give $\eta=1$. The half-volume Lang
line centralizes the torus and fixes these equal
place permutations; the missing vector diagonal
exchanges parity. Thus the pure local stabilizer
is exactly $H_A$. This is also the pure block's
all-nonzero certificate, including the two low
moving ranks. The residual identity factor has
character and block stabilizer $H_R$.
Induction across the common coset identifies
stabilizing pairs precisely modulo $k_D$, so
\eqref{u-folded_one_paired_colour_arbitrary_residual-eq-8} gives \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-13}. The factors have height zero,
and the common index and kernel have order two;
thus \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-12} has height zero.

Use the regular ambient map in the next theorem
with the same source extension map. Its full
$\Lin(\widetilde G/G)$ covariance identifies the
annihilators of regular selftwist groups, hence
the exact effective diagonal inertia of matched
ordinary constituents. The height and block
equations there put the image in $\Irr_0(B)$.
Equation \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-13}, rather than a residual component
classification, therefore gives $H_{\chi_*}=J_B$.
Multiplicity-free regular restriction gives
maximal extendibility and an extension to its
full regular character inertia, which is
$\widetilde G_B$. No irreducible restriction
from the entire regular group is asserted.
\end{proof}

\begin{theorem}[Full ambient block assembly]\label{result-folded_one_paired_colour_arbitrary_residual-9805947d93}
For every specified canonical pair in the scope
above there is a full strong block character-triple
correspondence $\Irr_0(B)\to\Irr_0(b)$ with local
group $N=\N_G(Q)$. It retains all relative labels,
all regular linear characters and every required
intermediate block-induction equation. In particular
this includes the folded order-four rows with
$w_O>0,w_A=0$, arbitrary actual inactive quarter
core, and either $q\equiv\nu$ or $-\nu\pmod4$.
\end{theorem}
\begin{proof}
The residual source is defect zero, the core blocks
are defect zero and the perpendicular odd defect
is central in $L$. Hence the regular source block
$\widetilde c$ has central defect $\widetilde Q$.
In its actual inertia in $\widetilde N$, normality
of $\widetilde Q$ and the centralizer-block
correspondence (Navarro Corollary 9.21) give the
unique covering block. Fong--Reynolds gives the
unique $\widetilde b$ above its orbit, and its
shared source Brauer pair gives
$\widetilde b^{\widetilde G}=\widetilde B$.
The source pair need not be maximal when
$w\ge\ell$; characteristicity of $Q$ and the
actual defect construction were proved above.
This uniqueness is not inferred from an ordinary
genuine module being an integral crossed-product module.

For each retained regular source $\Sigma_t$ use
the actual group
$W_{\Sigma_t}=\N_{\widetilde G}(\mathbf L,\Sigma_t)/
\widetilde L$. Rossi's generic parametrization and
the strict source map define
\begin{equation}
 \widetilde\Omega\bigl(I^{\widetilde G}_{(\widetilde L,
                  \Sigma_t)}(\eta)\bigr)
 =\operatorname{Ind}_{\widetilde N_{\Sigma_t}}^{\widetilde N}
                   (\widetilde\Lambda(\Sigma_t)\eta).     \label{u-folded_one_paired_colour_arbitrary_residual-eq-14}
\end{equation}
The full height-zero retained-source union in
Section~\ref{sec:geometry}
applies to the actual connected ordinary-$D$
Jordan datum, with its folded orthogonal and
inactive general-linear residual factors.
It uses only their central-two root datum, so
does not require a residual order-two label.
Defect zero removes residual moving support.
All odd source-defect characters extend to its
abelianization because their intersection with
the core and residual derived groups is two-primary.
Thus the local Clifford parametrization exhausts
the same union, with every $\eta$.
On the connected-centre ambient group Rossi
Theorem 3.2, Corollary 3.3 and Lemmas 3.5--3.7
give \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-14}, its actual relative group, height
valuation, automorphism covariance and all
central-linear covariance at every odd prime.
Its lemmas requiring $\ell\ge5$ are not used.
The global retained-source block membership and
the local source-pair uniqueness give, for each
regular cover,
\begin{equation}
 \bl(\widetilde\Omega(\widetilde\chi))^{\widetilde G}
                       =\bl(\widetilde\chi).             \label{u-folded_one_paired_colour_arbitrary_residual-eq-15}
\end{equation}
The regular extra central odd torus enlarges
group and defect orders equally. Its degree
valuation cancels in the height comparison.
Do not replace $W_{\Sigma_t}$ by a fixed complex
reflection group for arbitrary zero labels.

The preceding certificate now uses \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-14}--\eqref{u-folded_one_paired_colour_arbitrary_residual-eq-15}
and gives an extension of $\chi_*$ to
$\widetilde G_B$. For each
$G\le U\le\widetilde G_B$, quotient-linear twists
act transitively on blocks over $B$: first use
the unique cover through the $\ell$-part of the
abelian quotient, then the linear twists through
its prime-to-$\ell$ part. One cover contains
an extension of $\chi_*$; Gallagher and extension
of every quotient-linear twist to
$\widetilde G_B/G$ make each cover invariant.
A regular block therefore covers at most one
such $U$-block over the specified $B$.

For every matched Clifford pair first state the
whole regular character inertia and its normalizer:
\begin{equation}
 T=\widetilde G_\chi=G\widetilde N_\psi,
 \qquad \N_T(Q)=\widetilde N_\psi.                       \label{u-folded_one_paired_colour_arbitrary_residual-eq-16}
\end{equation}
The second equality is the actual normalizer
intersection; $\N_G(D_B)\le N$ by characteristicity.
Apply the prime-free Brough--Sp\"ath lemma
\cite[Lemma~2.3]{A19} at this $T$ and the actual
regular block stabilizers. Its induced local
Clifford block covers $B$ and lies below the
same regular block as the global Clifford block.
Covering uniqueness proves
$\bl(\psi_0)^T=\bl(\chi_0)$.
Only then use Ruhstorfer's
\cite[Lemma~2.2]{Ruh20} for every smaller
intermediate. This verifies the full block
clause, not just the equation on $G$.

Global good origins come from the ordinary
type-$D$ theorem at ambient rank at least five;
local good origins for every $\eta$ are the
product/common-Lang construction above.
Companions commute with $\Delta$, so every
diagonal translate of either origin is good.
The full-linear map identifies their diagonal
stabilizers, orbit-inertia projections and all
Clifford semiratios. Their split stabilizers
match and their genuine actual upper modules
have the same central scalars and finite period.
These are clauses (i)--(iv) of Ruhstorfer
Theorem 2.1; \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-16} and the preceding block equation
give (v), hence full $\ge_b$. The ordinary
ambient map is \eqref{u-folded_one_paired_colour_arbitrary_residual-eq-14}; no global character has
been asserted to be a tensor from $J$.
\end{proof}

\paragraph{Precisely excluded extensions of this statement.}
The argument requires one active paired colour
and a whole defect-zero residual source. If
an active toral quarter coordinate is present,
its multiplicity-one normalizer can have odd
determinant and compensate a residual Pin coset;
the nonfusion lemma no longer applies. That
case requires the whole companion assembly in
Section~\ref{construction-folded_order_four_paired_toral_assembly}.
Two active paired colours require their actual
source-inertia construction. Neither domain is
claimed by this one-colour theorem.

\endgroup

\subsection{Quarter source line and normalizer nonfusion}\label{construction-folded_one_quarter_colour_arbitrary_residual}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi

\paragraph{Exact additional scope.}
Let $d=\delta$ or $2\delta$, with $\delta$ odd, put
$\nu=1$ or $-1$ respectively, and suppose
$q\equiv\nu\pmod4$. In a folded order-four row suppose
$w_O=0,w_A=w>0$. The moving quarter factor has rank
$2\delta w$ and the actual zero-weight residual has rank
$R\ge1$, so $n=2\delta w+R\ge5$. Retain its actual
defect-zero character $\rho_R$ with vector scalar $-1$.
This construction extends the \emph{mechanism}, rather than the
stated orthogonal-colour theorem, of
Section~\ref{construction-folded_one_paired_colour_arbitrary_residual}.
There is no active toral quarter coordinate or second
active paired colour in this domain.

The moving input is the pure antirational quarter
full $\ge_b$ proposition in
Section~\ref{construction-folded_order_four_one_colour_central_gluing},
using the explicit maps in
Section~\ref{construction-paired_moving_regular_transfer}.
That pure proposition uses its own pointwise-source
lemma and does not depend on the mixed component
certificate. Its rank-two and rank-four
inputs have the actual inherited upper action. For a
rank-four proper factor inside rank at least five that
action preserves its natural vector direction; a new
standalone triality action is not introduced.

\begin{lemma}[Quarter source line and normalizer nonfusion]\label{result-folded_one_quarter_colour_arbitrary_residual-b9391a26fc}
The moving canonical module has
\begin{equation}
 \kappa=-1,\qquad\vartheta_\beta=1,\qquad
 a=\vartheta_\beta(z_\beta)=1,\qquad
 H_A=\langle[c_\beta]\rangle,
 \quad\bar h_A(c_\beta)=1,
 \quad[k_A]\notin H_A.                                  \label{u-folded_one_quarter_colour_arbitrary_residual-eq-1}
\end{equation}
Its normalizer preserves each moving exceptional parity.
For the mixed source and its global and local blocks,
\begin{equation}
 H_\lambda=J_B=J_b
 =\{([c_\beta]^{\bar h_R(x)},x)\bmod k_D:x\in H_R\},
 \qquad H_R=\operatorname{Stab}_{D_R}(\rho_R).            \label{u-folded_one_quarter_colour_arbitrary_residual-eq-2}
\end{equation}
\end{lemma}
\begin{proof}
The transported antirational pure-quarter frame has
the same exceptional core and trivial perpendicular
torus character, including all retained odd twists.
Its $c_\beta$ Lang solution is in the perpendicular
torus and centralizes the source. A vector-boundary
solution flips one exceptional core choice and hence
its parity. These actual source facts prove \eqref{u-folded_one_quarter_colour_arbitrary_residual-eq-1},
including the half bit; a component-group guess is
not used. The physical source cover has kernel
\[
 \{(k_R^{\sum u_j},z_\alpha^u,z_\beta^u):
                                u\in\mathbb F_2^{\delta w}\}.
\]
Its represented scalar is $(-1)^{\sum u_j}
\kappa^{\sum u_j}a^{\sum u_j}=1$. Frobenius has $w$
odd-length cycles on this kernel. All $C_2^w$ Lang
coordinates flip distinct exceptional tensors, so its
full induction is irreducible, of degree
$(q^\delta-\nu)^w\rho_R(1)$.

The primitive moving weights have multiplicity two;
the residual weights are zero. A reciprocal switch
has determinant $(-1)^2$, a packet permutation
exchanges even-dimensional paired scopes, and a
linear weight centralizer has form $(A,A^{-T})$.
Each has determinant one. Consequently the entire
finite $Q$-normalizer lies in the connected two-scope
Spin product, and
\[
 N=N_0L,\qquad N_0=N_A G_R,\qquad N/N_0=C_2.
\]
The actual pure-quarter frame and even moving Lang
fibre preserve exceptional parity; the residual group
acts inner on $\rho_R$. The remaining common coset
is in $L$ and acts inner on its induced source.
These facts prove nonfusion of distinct diagonal
source-block translates exactly as in the
orthogonal-colour proof.

The defect is $Q\rtimes P$, with
$P\in\operatorname{Syl}_\ell(\mathfrak S_w)$.
The full-coordinate second-commutator argument makes
$Q$ intrinsic and characteristic. Conjugacy of global
maximal Brauer pairs therefore reduces any diagonal
block restorer to $N$ on the characteristic $Q$
subpair. Nonfusion makes its stabilizer exactly the
source stabilizer. The equal-half scalar fibre and
\eqref{u-folded_one_quarter_colour_arbitrary_residual-eq-1} give that source stabilizer as \eqref{u-folded_one_quarter_colour_arbitrary_residual-eq-2}; the same
argument inside $N$ gives $J_b$. The actual residual
block has its unique character $\rho_R$, so its
block and character stabilizers are both $H_R$.
The characteristic subpair is not presumed maximal.
\end{proof}

\paragraph{All relative labels and actual periods.}
The pure-quarter canonical extension has already been
constructed. Lemma~\ref{lem:central-source-height-filter}
identifies its height-zero tag and relative-label domain;
the label $1$ lies in every contributing tag family.
The residual identity has defect zero and
$\rho_R(1)_\ell=|G_R|_\ell$. With the independently known
product defect, the central two-kernel and rational Lang
fibre preserve the sum of factor heights.
Tensor the \emph{full} pure-quarter block triples on these
height-zero factor families with the actual residual
defect-zero identity and descend the common vector two-kernel. Integral kernel corners
and Brauer maps commute, and the factors are injected,
so the whole upper centralizer scalar is retained.
Choose a common toral Lang representative uniformly
on one odd Sylow-permutation orbit. It centralizes
the entire $Q\rtimes P$. The block-Frattini equations
in the covered-product block inertia are consequently
\eqref{u-folded_one_paired_colour_arbitrary_residual-eq-12a}. Its normal-cover and Fong--Reynolds argument
applies to this quarter input on every local label.
No ambient character is transferred by tensoring.

For a source-restoring cyclic companion $u$, its
existing word is $u^h=n_Ag_R$, unique up to both
vector involutions. The pure-quarter equivariant map
and residual good origin give intertwiners
$T_A^h=b_A\pi_A(n_A)$ and
$T_R^h=b_R\rho_R(g_R)$. Changing both factors by
their vector involutions negates both right-hand
matrices, contradicting commutation with their own
powers. Normalize both scalar powers individually.
The descended tensor then satisfies this actual
word, and strict induction across the common coset
gives a genuine upper module for every relative
character. Formula \eqref{u-folded_one_quarter_colour_arbitrary_residual-eq-1} changes the perpendicular
phase to one; the pure-quarter finite frame, not a
quadratic orthogonal frame, supplies its normalizer
and field words. \cite[Proposition~2.3]{CS26} on the same
stable scalar-fibre transversal gives \emph{all}
regular quotient-linear covariance.

\begin{lemma}[The local certificate survives the trivial perpendicular label]\label{result-folded_one_quarter_colour_arbitrary_residual-227581ce9b}
Give every moving coordinate the same nonidentity
primitive order-$\ell$ tag, and take its relative
label one. The resulting local character has
$H_{\psi_*}=H_\lambda=J_B$ and height zero.
\end{lemma}
\begin{proof}
The effective signed quarter orbit has length
$2\delta$, so no nonidentity cyclic frame multiplier
stabilizes this tag. Both ordinary and regular
relative stabilizers are precisely $\mathfrak S_w$.
This freeness depends on the odd tag and is unchanged
when the canonical perpendicular character is trivial.
Choose the $c_\beta$ Lang solution identically on all
packets. Literal determinant-one place permutations
commute with it in the Spin torus, and its chosen
relative label one is fixed. Thus its pure local
diagonal stabilizer is exactly \eqref{u-folded_one_quarter_colour_arbitrary_residual-eq-1}. The missing
vector class still exchanges exceptional parity.
Tensoring the residual identity and inducing across
the common coset gives exactly \eqref{u-folded_one_quarter_colour_arbitrary_residual-eq-2}. The Young
relative label has height zero, and the shared
kernel and common index have order two. This proves
the assertion without claiming equality of global
Jordan component groups.
\end{proof}

\begin{proposition}[Full quarter-colour ambient clause]\label{result-folded_one_quarter_colour_arbitrary_residual-beaf459759}
This one-active-quarter-paired domain has a full
strong block character-triple correspondence at
$N=\N_G(Q)$, with all relative labels and actual
regular/intermediate block equations.
\end{proposition}
\begin{proof}
The actual retained-source Rossi map, using this
same source extension map, has full linear
covariance. The central-defect source and its
normalizer Brauer pair give the regular block
equation before applying the certificate. Its
selftwist annihilators then identify the exact
diagonal inertia of the certificate's global
constituent: $H_{\chi_*}=H_{\psi_*}=J_B$.
Actual regular maximal extendibility gives an
extension to $\widetilde G_B$ and hence invariance
of every intermediate block over $B$.

For every matched pair use the whole inertia
$T=\widetilde G_\chi=G\widetilde N_\psi$ and
$\N_T(Q)=\widetilde N_\psi$. The full covering-block
correspondence at $T$ gives its Clifford block
equation; only then does
\cite[Lemma~2.2]{Ruh20} lower that equation.
The faithful vector-central inertia is cyclic
and commutes with the scalar fibre, so diagonal
translates of the constructed global and local
good origins remain good and can be placed in
their prescribed blocks. The genuine common-period
operators above and all-linear covariance give
the remaining central-triple premises. These are
the actual five premises of Ruhstorfer's
Theorem~2.1. The proof replaces a mixed
component-removal assertion by \eqref{u-folded_one_quarter_colour_arbitrary_residual-eq-1}--\eqref{u-folded_one_quarter_colour_arbitrary_residual-eq-2} and the
local certificate; it introduces no claim about
$A(st)$ for an arbitrary residual label.
\end{proof}

\endgroup

\subsection{Common Lang and exact nonfusion}\label{construction-folded_one_quarter_paired_residual_upgrade}

\begingroup

\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi
\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi

\paragraph{Hypotheses.}
Let $q=p^f$ be odd, $\ell\ne p$ odd,
$d=\operatorname{ord}_\ell(q)=\delta$ or $2\delta$, with
$\delta$ odd and $\nu=1$ or $-1$, respectively. Suppose
$q\equiv\nu\pmod4$. In the folded order-four row take
$w_O=0,w_A=w>0$, with moving rank $m=2\delta w$ and
actual residual rank $R\ge1$, $n=m+R\ge5$.
The residual is the \emph{whole actual}
$G_R=\Spin(U)^F$, with its specified canonical
defect-zero character $\rho_R(k_R)=-1$.
Its rational order-four source can have both inactive
orthogonal and inactive quarter packets. Their actual
Frobenius and character are retained; no residual
quasi-isolation assumption is made.

This independently verifies
Section~\ref{construction-folded_one_quarter_colour_arbitrary_residual}.
It supplies an explicit retained-family certificate for its
ambient block upgrade, replacing the mixed component-removal
paragraph in the older one-colour note. It does not include
an active orthogonal colour, an active toral quarter packet,
or a second paired colour.

\paragraph{The moving input and its finite words.}
The pure moving input is the \emph{Pure quarter full block
upgrade} proposition in
Section~\ref{construction-folded_order_four_one_colour_central_gluing}.
Its pure-component proof uses the pointwise-source and
inverse-label lemmas of
Section~\ref{construction-paired_moving_regular_transfer}; it does not use
the subsequent mixed component assertion. Its effective
type-$A$ scalar is $-\nu q$ and
\begin{equation}
 e=\operatorname{ord}_\ell(-\nu q)=2\delta.                \label{u-folded_one_quarter_paired_residual_upgrade-eq-1}
\end{equation}
It retains the actual BR/global and local Morita domain,
all relative characters and all regular quotient-linear
translates on the same embedding.

For the pure physical source put $q_0=q^\delta$.
Its core is $\SL_2(q_0)^w$ and its perpendicular
character is trivial. Its exceptional core scalar and
torus-minus scalar are
\begin{equation}
 \kappa=(-1)^{(q_0+\nu)/2}=-1,\qquad
 \vartheta_\beta=1,\qquad a=1,\qquad k_A=\kappa a=-1.
                                                               \label{u-folded_one_quarter_paired_residual_upgrade-eq-2}
\end{equation}
The frame is the $F_p$-fixed signed transport of the
odd-cycle frame: for $\nu=1$ invert the odd coordinates
in each $2\delta$ packet; for $\nu=-1$ leave the frame
unchanged. This transports the actual core/perpendicular
roots, Frobenius and the rotation word $R_A\widehat F_p^f$.
On the pre-even-Lang physical subgroup tensor with the
inverse quadratic perpendicular character, giving that
character value one on every frame generator and field
tag. Its torus-minus value is one, so it kills every
Tits square and core loop in this presentation. In
particular its value on $R_A\widehat F_p^f$ is one.
Induce over the even moving Lang fibre $C_2^{w-1}$.
The distinct exceptional tensors give irreducibility,
strict induction grading, and a genuine module with
\begin{equation}
                    \widehat\Lambda_A(R_A\widehat F_p^f)=1.
                                                               \label{u-folded_one_quarter_paired_residual_upgrade-eq-3}
\end{equation}
Odd twists kill all two-primary loops. The same construction
on each actual frame--field inertia retains \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-3} and its
existing central powers. It does not assert a linear
extension of the quadratic inverse character to unrelated
individual Lang lifts of the enlarged group.

\paragraph{Two explicit small moving inputs.}
For $\delta=w=1$ the factor is
$\SL_{2,\alpha}(q)\times\SL_{2,\beta}(q)$.
The first block is the singleton defect-zero exceptional
block; the second is the principal cyclic block with
canonical torus character $1$. At zero odd tag its
global labels are $1,\mathrm{St}$ and its local relative
group is $C_2$, with actual $n_\beta^2=-I_\beta$.
At nonzero odd tag its global degree is $q+\nu$, its
local degree is two, and inversion is the only label
identification. Quadratic exceptional labels on the beta
torus have a different two-primary semisimple part and
are outside this retained principal domain.
The actual CS rank-one map, its full regular linear formula
and field word supply these labels. The nonzero parameter
has no scalar selftwist: its eigenvalue ratio is an odd
nonidentity value, hence cannot be $-1$. It gives an
extension certificate in the diagonal-stable principal
block. The central-defect torus Brauer pair gives its
unique normalizer block. Thus the same covering argument
as in Section~\ref{construction-folded_rank_one_block_upgrade}, now with
trivial torus source, proves all intermediate block
equations for this precise map. Tensor the core identity;
a block-inertia companion cannot interchange a defect-zero
factor with the factor carrying nonzero odd defect.
No unrelated cyclic iAM map is substituted. Here $q\ge5$,
so $\SL_2(3)$ is not an input.

For $\delta=1,w=2$, the two core roots are
$e_1+e_2,e_3+e_4$, with beta roots
$e_1-e_2,e_3-e_4$ and trivial beta labels.
The actual split triality involution with matrix
\[
 \tau=\tfrac12\begin{pmatrix}
 1&1&1&1\\1&1&-1&-1\\1&-1&1&-1\\1&-1&-1&1
 \end{pmatrix}
\]
sends the cores to $e_1+e_2,e_1-e_2$ and the beta roots
to $e_3+e_4,e_3-e_4$. In the uniform quarter polarization
the signed twist is $v=-\nu(12)(34)$, and
\begin{equation}
 \tau v\tau^{-1}=-\nu\operatorname{diag}(1,1,-1,-1).
                                                               \label{u-folded_one_quarter_paired_residual_upgrade-eq-4}
\end{equation}
Thus both $\nu$ signs give the actual residual-rank-two,
moving-rank-two toral bridge. The two moving tori have
order $q-\nu$ and trivial canonical character. Both core
factors remain rational $\SL_2(q)$ after their inner
untwist. The new vector kernel is the image of the
core-product involution, killed because $\kappa^2=1$.
If the pinned representatives in \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-4} differ by a torus
element $t$, toral Lang gives the conjugator $g$; the
transported field is $\operatorname{Int}(g/F_p(g))F_p$.
This transports the actual normalizer, finite defining
word and every regular linear character to the established
toral bridge. Only the inherited vector-preserving upper
of this proper moving factor is needed in ambient rank
at least five. It is not a claim that a field-only
physical frame realizes a new full abstract triality group.

\begin{lemma}[Common Lang and exact nonfusion]\label{result-folded_one_quarter_paired_residual_upgrade-3f0d77d27b}\label{u-folded_one_quarter_paired_residual_upgrade-nonfusion}
Let $Q=S_\ell^F$, $L=\C_G(Q)$, $N=\N_G(Q)$,
$L_0=L_A G_R$ and $N_0=N_A G_R$, where $N_A=\N_{G_A}(Q)$.
The mixed source is induced irreducibly across all its
$C_2^w$ Lang coordinates, with
\begin{equation}
 \lambda(1)=(q_0-\nu)^w\rho_R(1),\qquad
 N=N_0L,\quad L/L_0=N/N_0=C_2.                            \label{u-folded_one_quarter_paired_residual_upgrade-eq-5}
\end{equation}
Its diagonal source and global/local block stabilizers
are exactly
\begin{equation}
 H_\lambda=J_B=J_b
 =\{([c_\beta]^{\bar h_R(x)},x)\bmod k_D:x\in H_R\},
 \qquad H_R=\operatorname{Stab}_{D_R}(\rho_R).             \label{u-folded_one_quarter_paired_residual_upgrade-eq-6}
\end{equation}
\end{lemma}
\begin{proof}
The intrinsic source cover has kernel
\[
 K_L=\{(k_R^{\sum u_j},z_\alpha^u,z_\beta^u):
                       u\in\mathbb F_2^{\delta w}\}.
\]
Each rational generator has tensor scalar
$(-1)\kappa a=1$ by \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-2}. Frobenius has $w$ cycles of
odd length $\delta$ on this kernel, giving both fixed
and Lang-coinvariant dimension $w$. Each Lang coordinate
flips a different exceptional core choice; hence all
$2^w$ inducing tensors are distinct, irrespective of
the residual action. Induction is irreducible and gives
the degree in \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-5}. Moving even induction first gives
$L_0$; the last common vector induction gives $L$.

On the natural quadratic space each primitive nonzero
moving weight and its negative has multiplicity two.
Order \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-1} excludes coincident first-half weights up to
sign on the finite order-$\ell$ base, and distinct
packet coordinates are independent. The zero-weight
space is exactly $U$. Each moving reciprocal switch
has determinant $(-1)^2=1$, each packet permutation
exchanges even-dimensional scopes, and each weight
centralizer is $(A,A^{-T})$. All are determinant one.
Thus a special ambient isometry also has residual
determinant one. Its Spin preimage belongs to the
connected two-scope product; no residual Pin coset
can compensate an odd moving normalizer here.
The common vector Lang sequence, with toral representatives
centralizing $Q$, now gives all equations in \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-5}.

Use the actual scalar-centre fibre
\begin{equation}
 D_i=Z_i^{\rm scal}/(F-1)Z_i^{\rm scal},\quad
 S_D=\ker(\bar h_A+\bar h_R),\quad
 \Delta=S_D/\langle([k_A],[k_R])\rangle.                   \label{u-folded_one_quarter_paired_residual_upgrade-eq-7}
\end{equation}
The moving group has $D_A=C_2^2$ and its actual source
stabilizer is
$H_A=\langle[c_\beta]\rangle$, with half bit one and
$[k_A]\notin H_A$. A $c_\beta$ Lang solution is in the
perpendicular torus and centralizes the trivial-beta
source. A vector-boundary solution flips one core choice
and exchanges parity. These are physical source actions,
not guessed dual components. The equal-half fibre is
transitive on the factor source-orbit product and gives
the character stabilizer in \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-6}, since its unique moving
adjustment for $x\in H_R$ is $c_\beta^{\bar h_R(x)}$.

The pure frame, packet permutations and moving even
Lang coordinates preserve moving exceptional parity.
The residual group acts inner; the final common coset
is inside $L$ and is inner on the induced source.
These exhaust $N$ by \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-5}, and cannot fuse distinct
effective-diagonal source-block translates. Canonical
source-block characters are the source times odd central
twists, so this is block nonfusion as well.
The full defect is $D_0=Q\rtimes P$,
$P\in\operatorname{Syl}_\ell(\mathfrak S_w)$.
The full-coordinate second-difference proof makes $Q$
characteristic in $D_0$. A diagonal fixing $B$ returns
its maximal pair by $G$-conjugacy and therefore returns
the characteristic $Q$ subpair by an element of $N$.
Nonfusion yields $J_B=H_\lambda$; the same argument in
$N$ yields $J_b=H_\lambda$. The residual block has its
unique ordinary character, so its block stabilizer is
the actual $H_R$. No residual component classification
is needed.
\end{proof}

\paragraph{Residual centre and genuine whole upper modules.}
In residual rank one use only the distinguished scalar
subcentre $Z_R^{\rm scal}=\mu_4$ in the connected
$\Spin_2$ torus; toral scalar tags centralize this torus,
so $H_R=D_R$. An actual defect-zero torus source requires
$\ell\nmid|G_R|$. The actual inactive quarter rank-one
row has torus order $q+\nu$ and scalar coinvariant $C_2$;
an arbitrary rank-one antirational $C_4$ row is not inferred.
In rank two use the actual rank-one
product or rational folding; in rank three use the
global ordinary-character type-$A$ extension theorem;
in rank at least four use Sp\"ath II. All are actual
ordinary-character good origins; the residual block
map is the identity, and no whole type-$A$ block map
at three is assumed.

The faithful vector scalar $k=-1$ forces the ambient
graph--field central inertia to be cyclic and to commute
with \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-7}, by the explicit even-rank and odd-rank $C_4$
sign calculation in
Section~\ref{construction-folded_one_paired_colour_arbitrary_residual}.
Support the graph on $U$. All diagonal translates of
the factor good origins remain good. The half-one
moving stabilizer in \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-7} gives a stable inducing-pair
transversal, and a source-restoring companion fixes
that selected pair: a common Lang correction would
change its moving parity.

For a generator $u$ of actual companion inertia, with
order $h$ modulo $N$, its existing power is
\begin{equation}
 u^h=n_Ag_R\in N_0,
 \quad T_A^h=b_A\pi_A(n_A),\quad
 T_R^h=b_R\rho_R(g_R).                                  \label{u-folded_one_quarter_paired_residual_upgrade-eq-8}
\end{equation}
The factorization is unique up to both vector involutions.
The simultaneous-vector alternative under conjugation
by $u$ would negate both right-hand matrices in \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-8},
contradicting commutation of each $T_i$ with its own
$h$-th power. Normalize $b_A,b_R$ separately to one.
Their tensor kills the common central kernel and obeys
the literal word \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-8}. Strict induction across the common
coset gives a genuine upper extension for every retained
source and every local relative module. This retains
the pure word \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-3} and all residual words in the same
actual finite group.

Tensor the pure full $\ge_b$ map with residual identity,
descend the common central two-kernel, and use normal
covered-block transfer and Fong--Reynolds on this common
Lang orbit. For its actual covered-product block inertia
$X$, the groups are
\begin{equation}
 G_0=G_A G_R,\quad H=\N_X(Q),\quad M=G_0\cap H=N_0,
 \quad X=G_0H,\quad H=M\N_X(D_0).                        \label{u-folded_one_quarter_paired_residual_upgrade-eq-9}
\end{equation}
A common toral Lang representative chosen uniformly on
one odd $P$-orbit centralizes the whole $D_0$, since
both its orbit size and $\delta$ are odd. It corrects
the common block orbit, and block Frattini then proves
both equalities in \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-9}. The integral kernel-trivial
corner is the quotient group algebra; its Brauer maps
commute with the coprime kernel, which meets both
injected factors trivially. Thus the full upper
centralizer scalars and every intermediate block
equation descend. This constructs all local good
origins in $N$; it does not transfer a $J$-block to $G$.
The stable transversal and \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-8} satisfy CS Proposition
2.3 on the actual source embedding. Its strict induction
grading retains every regular linear character,
including the component of order two and all Clifford
semiratios.

\begin{lemma}[Nonzero certificate and its exact retained ambient row]\label{result-folded_one_quarter_paired_residual_upgrade-8bdfd02755}
Choose the same nonidentity primitive order-$\ell$ tag
on all $w$ moving coordinates and relative label $1$.
It gives $\psi_*\in\Irr_0(b)$ with
$H_{\psi_*}=J_B$. Its ambient retained-source image
belongs to $\Irr_0(B)$ and has $H_{\chi_*}=J_B$.
\end{lemma}
\begin{proof}
By \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-1} the effective quarter orbit of the tag has
length $2\delta$. No nonidentity cyclic multiplier
fixes the chosen tag. Both ordinary and regular
relative stabilizers are precisely $\mathfrak S_w$:
literal packet permutations occur with determinant-one
lifts. A $c_\beta$ toral Lang solution chosen identically
on every packet commutes with those place permutations.
It fixes relative label $1$ and the source; the vector
class exchanges source parity and cannot fix this local
character. Its pure stabilizer is therefore exactly
$H_A$. Tensoring residual identity and inducing the
common coset gives exactly the fibre \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-6}, so
$H_{\psi_*}=H_\lambda=J_B$.

To check the ambient row without a mixed component
removal, let $s_R$ denote the actual residual dual
parameter, and let $\alpha_R$ be its actual unipotent
Jordan character. On the connected-centre regular
dual the nonzero tag $t_*$ is central in the specified
source Levi. Its semisimple centralizer has the
actual rational decomposition, up to the existing
central two-isogeny and common regular centre,
\begin{equation}
 \C^\circ(st_*)^F
   =\C_R^\circ(s_R)^F\cdot\GL_w(q^{2\delta}).             \label{u-folded_one_quarter_paired_residual_upgrade-eq-10}
\end{equation}
Here is the actual rational Frobenius calculation. In the
transported quarter polarization of \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-3}, Frobenius is the
signed $2\delta$-shift with uniform sign $-\nu$, followed
by $q$-power. Since $q\equiv\nu\pmod4$, one has
$i^q=\nu i$. For $\nu=1$ the negative shift inverts the
quarter coordinate, and for $\nu=-1$ the positive shift
permutes it. In both cases the orthogonal quarter lift
$\widehat s_A$ satisfies
$F(\widehat s_A)=-\widehat s_A$. Its projective image is
rational. To obtain its actual rational connected-centre
regular lift, solve the inverse of its central Lang value
in the connected regular centre. Multiplying by this
central solution preserves its root centralizer and the
permutation of the two quarter eigenpackets. In particular
Frobenius exchanges those packets even when $i\in\mathbb F_q$.

On the retained odd toral label the same physical frame has
$u_{j+\delta}=u_j^{-1}$ and successive action
$u\mapsto u^{-\nu q}$. Equation \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-1} makes its nonzero
primitive orbit have length $2\delta$. Its inverse is
the other half of that same actual Frobenius orbit, not
a second rational general-linear factor. Thus it gives
the displayed $GL_w(q^{2\delta})$, rather than
$GL_w(q^\delta)$. The zero residual tag leaves its
entire actual residual parameter unchanged. Retain
$\alpha_R\otimes\beta_*$, where $\beta_*$ is the actual
type-$A$ image of the local relative label $1$. With
the common preferred normalization it is $1$ on the
general-linear factor. The physical place-permutation
extension can differ from that preferred extension by
the sign character of $\mathfrak S_w$; in that convention
$\beta_*$ is Steinberg instead. The packet-permutation
sign character is field invariant, is trivial on the
rotation word \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-3}, and may be used to rephase both
maps together. In either convention
$\beta_*(1)_\ell=1$, and all following arguments use
that actual matched label, not an arbitrary label switch.
Defect zero of $\rho_R$, Jordan degree decomposition
and two-primary component indices give
\begin{equation}
 \alpha_R(1)_\ell=|\C_R^\circ(s_R)^F|_\ell,
 \qquad
 |\GL_w(q^{2\delta})|_\ell
       =(q^\delta-\nu)_\ell^w(w!)_\ell=|D_0|.            \label{u-folded_one_quarter_paired_residual_upgrade-eq-11}
\end{equation}
The last identity is LTE for odd $\ell$; it also holds
when $\ell=3$ and $w\ge3$. The regular extra central
odd torus enlarges both ambient and defect orders
equally and cancels in this comparison. Equations
\eqref{u-folded_one_quarter_paired_residual_upgrade-eq-10}--\eqref{u-folded_one_quarter_paired_residual_upgrade-eq-11} give the ambient height-zero valuation.

Membership in the chosen block is the retained-source
membership theorem, not just this degree calculation.
The connected ordinary-$D$ Jordan datum retains its
full general-linear determinant torus and has only
two-primary fundamental/centre defects, as proved in
Section~\ref{sec:geometry}.
Enguehard's connected-centre Jordan block description
and Proposition 2.3.6 put the series with central tag
$t_*$ and the unchanged residual source, with the
retained general-linear label $\beta_*$, in the
specified regular block. That note's two-isogeny
height argument places all its lower constituents
in the corresponding diagonal orbit of $B$ at
height zero. Choose the constituent in $B$.

Use the actual Rossi map with the same strict source
extension and relative label:
\begin{equation}
 \widetilde\Omega
   \bigl(I^{\widetilde G}_{(\widetilde L,\Sigma_t)}(\eta)\bigr)
 =\operatorname{Ind}_{\widetilde N_{\Sigma_t}}^{\widetilde N}
                  (\widetilde\Lambda(\Sigma_t)\eta),
 \quad W_{\Sigma_t}=\N_{\widetilde G}(\mathbf L,\Sigma_t)/
                         \widetilde L.                  \label{u-folded_one_quarter_paired_residual_upgrade-eq-12}
\end{equation}
Its full regular linear covariance equates the scalar
selftwist groups and therefore their diagonal
annihilators. The matched lower constituent has
$H_{\chi_*}=H_{\psi_*}=J_B$. Multiplicity-free regular
restriction and maximal extendibility give its
extension to the full regular block stabilizer
$\widetilde G_B$. This argument neither identifies
mixed component groups nor assumes their action on
an arbitrary residual cuspidal character is trivial.
\end{proof}

\paragraph{The full ambient block clause.}
On every retained source in \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-12}, its source block
has central odd defect. In its actual normalizer
inertia, normality of that defect and Navarro
Corollary 9.21 give the unique covered block;
Fong--Reynolds gives its block in $\widetilde N$.
The shared characteristic-source Brauer pair gives
$\bl(\widetilde\Omega(\widetilde\chi))^{\widetilde G}
=\bl(\widetilde\chi)$.
This is the canonical-source chain proved in
Section~\ref{construction-canonical_source_regular_block_induction},
using Enguehard~2.1.6, normalizer covering uniqueness,
Fong--Reynolds and transitive block induction.
Enguehard~2.3.6 uses the same actual Jordan source
for every retained odd central tag; degree alone
does not identify this block.
The full retained-source theorem cited above exhausts
every height-zero ambient label; the local Clifford
parametrization exhausts the same source families
with every relative $\eta$. Rossi's prime-free
Theorem 3.2, Corollary 3.3 and Lemmas 3.5--3.7 give
height, automorphism and full linear covariance of
\eqref{u-folded_one_quarter_paired_residual_upgrade-eq-12}. The relative group here is the actual
$W_{\Sigma_t}$, with no blanket reflection-group
formula for arbitrary zero tags.

The extension certificate makes every intermediate
block over $B$ invariant under $\widetilde G_B$:
quotient-linear twists act transitively on the
covering blocks, and each contains a twist of
the certificate extension whose quotient twist
extends to the full abelian regular quotient.
For every matched Clifford pair state first
\begin{equation}
 T=\widetilde G_\chi=G\widetilde N_\psi,
                       \N_T(Q)=\widetilde N_\psi.          \label{u-folded_one_quarter_paired_residual_upgrade-eq-13}
\end{equation}
The prime-free covering-Brauer-correspondence lemma
\cite[Lemma~2.3]{A19} at this entire inertia places
the induced local and global Clifford blocks under
the same regular block and over the same $B$;
covering uniqueness makes them equal. Only then
does \cite[Lemma~2.2]{Ruh20} give every smaller
intermediate block equation. All regular quotient
linear twists are included.

For the full local domain, independent diagonal
extendibility is
Section~\ref{construction-paired_orientation_local_regular_extendibility}.
The pure-quarter full central-triple input and
residual identity are lifted at actual
$\widetilde J=J\widetilde T$; CS~5.28 and the
disjoint orientation isotypic subspace give
extensions of every transferred local character
to $\widetilde N_\psi$. Thus regular restrictions
are multiplicity free on every retained relative
label, before full linear covariance is used to
identify the constituent inertias in \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-13}.

The global ordinary good origins at ambient rank
at least five, all local good origins from \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-8}--\eqref{u-folded_one_quarter_paired_residual_upgrade-eq-9},
their split stabilizers, full-linear matched
semiratios and common finite matrices satisfy
Ruhstorfer Theorem 2.1(i)--(iv). Equation \eqref{u-folded_one_quarter_paired_residual_upgrade-eq-13} and
the full intermediate block equations supply (v).
Thus the specified one-active-quarter-paired
canonical block has the full strong $\ge_b$ map
at $\N_G(Q)$, including its actual central quotient.
The proof uses the residual defect-zero identity
and actual pure-quarter full map, and closes the
mixed gap by characteristic-source nonfusion and
the local certificate rather than by unproved
mixed component removal.

\endgroup

\section{Mixed folded and two paired-colour families}\label{sec:chapter-15}

\subsection{The only noncyclic diagonal case has no small lower edge}\label{construction-two_colour_local_regular_extendibility}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname Ind\endcsname
\renewcommand{\Ind}{\operatorname{Ind}}
\else
\newcommand{\Ind}{\operatorname{Ind}}
\fi

\paragraph{Actual domain and independent inputs.}
Use the canonical ordinary folded order-four row in
Section~\ref{construction-folded_order_four_two_colour_source} and its block
assembly, with $q\equiv\nu\pmod4$, $\delta$ odd,
$w_O,w_A>0$, ambient $n\geq5$, and
\[
 n=2\delta(w_O+w_A)+R,\qquad R=2r_O+r_A.
\]
The residual ordinary source $\rho_R$ has defect zero and
is the actual canonical Jordan source of that row.
This last hypothesis is needed in the low-rank exclusion
below; it is not an assertion about an arbitrary
defect-zero residual character.

Let $L=C_G(Q)$, $N=N_G(Q)$, $c$ be its canonical source
block, and $b_c$ the block of $C=N_c=N_\lambda$ over $c$.
The actual ordinary source inertia is the coloured group
\begin{equation}
 N/L=C_{2\delta}\wr S_{w_O+w_A},\qquad
 C/L=(C_{2\delta}\wr S_{w_O})\times
                              (C_{2\delta}\wr S_{w_A}). \label{u-two_colour_local_regular_extendibility-eq-1}
\end{equation}
Proposition~\ref{result-folded_order_four_two_colour_source-d6f3c4bb6d}
proves \eqref{u-two_colour_local_regular_extendibility-eq-1}
from the perpendicular quadratic label on colour $O$ and the
trivial label on colour $A$; the genuine frame fixes the
canonical parity source.
The full local group is $N$, not $C$.

Independent inputs are the pure folded paired full map,
the pure quarter paired full map, and the one-quarter
arbitrary-residual full map in ambient rank at least five.
Their local regular extendibility is established in
Section~\ref{construction-paired_orientation_local_regular_extendibility}
without the two-colour ambient theorem. The one-quarter
map uses residual identity and pure quarter, not the
two-colour theorem. This fixes the direction of the
dependencies used here.

\begin{lemma}[The only noncyclic diagonal case has no small lower edge]\label{result-two_colour_local_regular_extendibility-ee4fefd625}
If local multiplicity one does not already follow from
the cyclic effective diagonal quotient or from a proper
diagonal block stabilizer, the ambient group is split
even-rank with effective diagonal $V_4$, $R$ is positive
and even, and the whole lower rank $n'=2\delta w_A+R$
is at least five.
\end{lemma}
\begin{proof}
The cyclic quotient and the selftwist bound are proved
independently in the cited local-extendibility note.
For $R=0$, the actual two-colour source/block stabilizer
is its order-two half-volume line, as proved from the
scalar-centre fibre in the source and block notes.
The bound $e^2r\leq4$ with $r\geq2$ proves multiplicity
one. Hence only $R>0$ remains. Both moving ranks are
even, so split even ambient rank forces $R$ even.

If $n'<5$, positivity and evenness force
$\delta=w_A=1$ and $R=2$. The actual canonical residual centralizer
is $D_{r_O}^{+}(q^2)GL_{r_A}^{-\nu}(q)$, up to its
existing central two-isogeny and regular centre.
The positive sign is forced by the actual split even
full-$V_4$ row. Since $2r_O+r_A=2$, the possibilities
are $(r_O,r_A)=(1,0)$ or $(0,2)$.
In the first case $D_1^+(q^2)$ is the torus of order
$q^2-1$. Here $\delta=1$ and $\ell\mid q-\nu$, so this torus has
nontrivial $\ell$-part. Its unipotent source is $1$.
The Jordan degree formula therefore gives strictly
smaller $\ell$-degree than the full residual group
order, contradicting defect zero of $\rho_R$.
In the second case the quarter effective order is two.
Neither partition $(2)$ nor $(1,1)$ is a $2$-core;
equivalently the two unipotent characters have degrees
$1$ and $q$, whereas $GL_2^{-\nu}(q)$ has nontrivial
$\ell$-part. The required residual unipotent source
cannot give a defect-zero residual ordinary character.
Central two-isogenies do not change these valuations;
the regular central torus cancels from the Jordan
degree comparison. Enguehard's retained-source block
description transports the same actual residual label,
so one cannot replace it by another residual semisimple
parameter to avoid the contradiction.

Thus the lower rank-four case
$\delta=w_A=1,R=2$ does not occur in this canonical
domain. The precise conclusion used below is
\begin{equation}
                    n'=2\delta w_A+R\geq5.             \label{u-two_colour_local_regular_extendibility-eq-2}
\end{equation}
This formulation avoids excluding legitimate larger-$\delta$
residuals. Odd $R$ is covered independently by cyclic
effective diagonals, including the apparent lower rank-three
case. No opposite-congruence Spin-six four-cycle theorem is
used in this branch.
\end{proof}

\begin{lemma}[The actual regular coloured overgroup]\label{result-two_colour_local_regular_extendibility-c3462ca426}
In the fixed regular embedding define
$\widetilde C=C\widetilde L$. Then
\begin{equation}
 \widetilde C\cap N=C,\qquad
 \widetilde N=N\widetilde L=N\widetilde C.               \label{u-two_colour_local_regular_extendibility-eq-3}
\end{equation}
Every element of $\widetilde N$ stabilizing the canonical
source block $c$ lies in $\widetilde C$.
\end{lemma}
\begin{proof}
The regular Levi acts by toral diagonal conjugation on
its derived root factors. It preserves their packet
positions and the perpendicular torus abelianization.
Consequently it normalizes the coloured subgroup
$C=L$ times its two frame/permutation groups; hence
$C\widetilde L$ is an actual subgroup. Since
$\widetilde L\cap N=L\leq C$, the first identity follows.
The source toral Lang representatives give
$\widetilde N=N\widetilde L$, proving the other identities.

Every regular Levi conjugate of $c$ has the same
restrictions on $T_\beta^F{}_{\ell'}$:
the nontrivial quadratic character on colour $O$
and the trivial character on colour $A$. Here
$q^\delta-\nu$ is divisible by four, so the
quadratic character remains nontrivial on this
$\ell'$-part. Regular toral conjugation fixes the
perpendicular torus pointwise. All retained odd
source twists preserve this restriction, and every
regular quotient-linear twist is trivial on $L$.
These restrictions are distinct. Conjugation cannot
turn a quadratic character into the trivial character;
the two-primary Tits square only changes a central
scalar and does not identify these torus characters.
Thus if $a=n\widetilde l$ fixes $c$, its permutation
part $n$ must preserve the two coordinate colours.
By the actual source-inertia equality \eqref{u-two_colour_local_regular_extendibility-eq-1}, every such
ordinary normalizer lies in $C$. Hence
$a\in C\widetilde L=\widetilde C$.
This argument distinguishes coordinate-colour preservation
from a scalar translate of a regular covering parameter.
It retains any global central $i$-shift; such a shift
does not invalidate the original perpendicular-torus
$\ell'$ character obstruction.
\end{proof}

\begin{proposition}[Extensions at the full colour-mixing local inertia]\label{result-two_colour_local_regular_extendibility-fb634f857d}
Every retained height-zero character $\psi\in\Irr_0(b)$
extends to its actual full diagonal inertia
$\widetilde N_\psi$. Every relative label in this
height-zero domain is included.
\end{proposition}
\begin{proof}
The cyclic and proper-block-orbit cases are already
settled by the first lemma. In the remaining case use
the paired orthogonal moving scope as the first cut.
Its rank is $2\delta w_O$ and its vector scalar is $-1$.
The other \emph{whole} factor has rank \eqref{u-two_colour_local_regular_extendibility-eq-2}, consists of
the quarter paired scope and the original residual
source, and carries the full one-quarter arbitrary-residual
map. This is a strict lower rank than $n$.
Write explicitly
\[
 J=(\operatorname{Spin}(V_O)\operatorname{Spin}(V_A\perp U))^F,
 \quad \widetilde J=J\widetilde T,
 \quad C=N_J(Q),\quad\widetilde C=N_{\widetilde J}(Q)
                                      =C\widetilde L.
\]
The two normal-product transfers start with actual
upper $\widetilde J$ and end at its normalizer
$\widetilde C$. They use the pure-fold full
central-triple map and that whole lower one-quarter
map. The paired volume argument makes
the auxiliary connected orientation constituents
disjoint under the coupled coset. \cite[Proposition~5.28]{CS26},
the orientation isotypic subspace, and the two full
normal-product transfers therefore give, as proved in
Section~\ref{construction-paired_orientation_local_regular_extendibility},
\begin{equation}
 \theta\in\Irr_0(b_c)\quad\Longrightarrow\quad
      \theta\text{ extends to }(\widetilde C)_\theta.    \label{u-two_colour_local_regular_extendibility-eq-4}
\end{equation}
The physical common centre kernel and its volume
component are the same in these actual groups; the
full central-triple inputs match their scalars. All
factor heights add over two-primary indices, so the
factor domain covers every height-zero $\theta$, not
only a nonzero certificate or relative label $1$.

Fong--Reynolds supplies a unique $\theta\in\Irr(b_c)$
with $\psi=\Ind_C^N\theta$. An element
$a\in\widetilde N_\psi$ sends the source block $c$ to
an $N$-conjugate of $c$, since these are exactly the
source blocks covered by $\psi|_L$. Correct $a$ by an
element of $N$ so that it fixes $c$. The preceding
lemma places the corrected element in $\widetilde C$.
Equivariance and uniqueness of Fong--Reynolds now force
it to fix $\theta$. Conversely an element of
$(\widetilde C)_\theta$ fixes $\Ind_C^N\theta$.
Thus the full, actual inertia equation is
\begin{equation}
                 \widetilde N_\psi
                     =N(\widetilde C)_\theta.           \label{u-two_colour_local_regular_extendibility-eq-5}
\end{equation}
Put $I=(\widetilde C)_\theta$ and choose the genuine
extension $\widehat\theta$ from \eqref{u-two_colour_local_regular_extendibility-eq-4}. By \eqref{u-two_colour_local_regular_extendibility-eq-3},
$I\cap N=C$. By \eqref{u-two_colour_local_regular_extendibility-eq-5}, there is one $(N,I)$ double
coset in $\widetilde N_\psi$. Mackey's formula gives
\begin{equation}
 \operatorname{Res}_N^{\widetilde N_\psi}
       \Ind_I^{\widetilde N_\psi}\widehat\theta
              =\Ind_C^N\theta=\psi.                    \label{u-two_colour_local_regular_extendibility-eq-6}
\end{equation}
The induced character is therefore irreducible and is
a genuine extension of $\psi$. Its matrices retain
the original common central scalars and every actual
regular toral power relation. This proves extension
through the whole colour-mixing group, rather than
asserting a descent of a coloured weak bijection.
\end{proof}

\paragraph{Use in the ambient assembly.}
Equation \eqref{u-two_colour_local_regular_extendibility-eq-6} supplies the independent local multiplicity-one
premise. The full regular source map can now match
constituent inertias by the exact selftwist formula
$e^2r$, with $e=1$ on both sides. It still requires
the same canonical source and all regular linear
translates, and the independent canonical source-pair
block induction. The latter is written in
Section~\ref{construction-canonical_source_regular_block_induction}.
This construction does not infer global graph--field extension
from source intertwiners. The actual cyclic good-origin
modules and their common field period remain the
separate input of the two-colour assembly.

\endgroup

\subsection{The moving normalizer contains no determinant-odd isometry}\label{construction-folded_positive_mixed_central_gluing}

\begingroup

\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname Br\endcsname
\renewcommand{\Br}{\operatorname{Br}}
\else
\newcommand{\Br}{\operatorname{Br}}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi

\paragraph{Hypotheses and inputs.}
Let $q=p^f$ be odd, $\ell\ne p$ odd, and
$d=\operatorname{ord}_\ell(q)$.  Put
\begin{equation}
 (\delta,\nu)=(d,1)\quad(d\text{ odd}),\qquad
 (\delta,\nu)=(d/2,-1)\quad(d\equiv2\pmod4).
                                                               \label{u-folded_positive_mixed_central_gluing-eq-1}
\end{equation}
Thus $\delta$ is odd and $\ell\mid q^\delta-\nu$.
Take $w\ge1$ original positive $2\delta$-cycles and a
nonempty residual zero-weight space $U$ of dimension $4r$.
The ambient ordinary group is
$G=\Spin_{4(r+\delta w)}^\epsilon(q)$ of rank at least five.
Write $V_A$ for the moving space, and
\begin{equation}
 \mathbf G_A=\Spin(V_A),\quad\mathbf G_O=\Spin(U),\quad
 \mathbf J=\mathbf G_A\mathbf G_O,
 \qquad J=\mathbf J^F.                                     \label{u-folded_positive_mixed_central_gluing-eq-2}
\end{equation}
The moving factor is split of rank $2\delta w$; the residual
factor carries the actual sign $\epsilon$.  Let $S$ be the
primitive moving $\Phi_d$ source and $Q=S^F_\ell$ its full
odd toral base.  The connected dual endoscopic group is
$D_{r+\delta w}^\epsilon(q^2)$, with effective cyclotomic
order $\delta$ and residual unipotent source of rank $r$.

The residual primal source $\rho_O\in\Irr(G_O)$ is assumed
to be the actual canonical defect-zero character.  Its
identity character-triple map is a full $\ge_b$ input.
The pure moving input is the genuine full frame--field source
module, strict regular extension map, and, when the finite
block-triple theorem is used below, full $\ge_b$ for the
\emph{folded positive} moving factor.  These are the
independently established constructions in
Section~\ref{construction-folded_positive_moving_source_extension},
Section~\ref{construction-folded_odd_cycle_source_extension}, and
Section~\ref{construction-folded_positive_pure_block_assembly}, with the
two small moving scopes supplied by the next paragraph.
In particular the longer odd cycles retain their actual
$SL_2(q^\delta)$ field periods and core loops.  No
quarter-turn $GL$ factor correspondence is an input.

For $\delta=1,w=1$, $G_A=SL_{2,\alpha}(q)\times
SL_{2,\beta}(q)$.  Its block is the tensor of the
exceptional defect-zero core block and the cyclic
rank-one block with canonical quadratic $\beta$-torus
source.  Tensor the identity on the first block with
the full decorated rank-one generic correspondence in
Section~\ref{construction-all_toral_d1_boundary} or
Section~\ref{construction-all_toral_d2_boundary}.  The rank-one map
retains both quadratic exceptional constituents,
all torus twists and relative labels, the $-I$
scalars, and the physical equation $n_\beta^2=-I$.
Restrict the direct-product and butterfly construction
to the actual common regular centre.  This supplies
all quotient-linear covariance.  The block upgrade of
this same decorated quadratic-source map is proved in
Section~\ref{construction-folded_rank_one_block_upgrade}: the regular
source-block equation, a nonzero odd-tag extension
certificate, full \cite[Lemma~2.3]{A19} at the regular
character inertia, and then \cite[Lemma~2.2]{Ruh20}
give full $\ge_b$.  An arbitrary cyclic-defect bijection
is not substituted.  Here an odd nondefining $\ell$ with $d=1,2$
forces $q\ge5$, so no $SL_2(3)$ abelianization occurs.
For $\delta=1,w=2$, the actual finite triality
transport in Section~\ref{construction-folded_positive_two_cycle_coverage_audit},
equations \eqref{u-folded_positive_two_cycle_coverage_audit-eq-3}--\eqref{u-folded_positive_two_cycle_coverage_audit-eq-6}, maps the two disjoint core roots
to the same-support $D_2$ packets.  Pull back the
construction of Section~\ref{construction-rank_four_two_factor_bridge} and
rank-four all-toral full block assembly by this
literal finite automorphism.  Transport also its
actual upper action and regular linear characters;
no enlargement to the abstract full triality group
is made.  These two inputs complete all $w\ge1$.

The residual integer is $r\ge1$, subject to the
existence of the stated actual defect-zero residual
canonical source.  Its primal group has rank $2r$:
for $r=1$ it is $D_2$, namely $SL_2(q)^2$ in split
type and $SL_2(q^2)$ in twisted type.  Its folded
dual residual $D_1^\epsilon(q^2)$ is a torus;
in particular the negative torus has order $q^2+1$
and is $\ell'$ in \eqref{u-folded_positive_mixed_central_gluing-eq-1}.  Sp\"ath II is used for
the primal rank $2r\ge4$, and the actual rank-one
product/folding construction is used for $r=1$.
No nonexistent residual defect-zero row is included.

\begin{lemma}[The moving normalizer contains no determinant-odd isometry]\label{result-folded_positive_mixed_central_gluing-df42cf725d}
Both $\N_{O(V_A)}(S)$ and $\N_{O(V_A)}(Q)$ lie in $SO(V_A)$.
Consequently
\begin{equation}
 \N_G(S)=\N_J(S),\qquad \N_G(Q)=\N_J(Q).                  \label{u-folded_positive_mixed_central_gluing-eq-3}
\end{equation}
There is no additional simultaneous odd-Pin coset in this domain.
\end{lemma}
\begin{proof}
In an original positive $2\delta$-cycle the source weights
satisfy $e_{j+\delta}|_S=\nu e_j|_S$.
The $\delta$ weights in the first half are distinct up to
sign: for odd $d$, $-1$ is not in the primitive $d$-cycle;
for $d=2\delta$, a difference of two indices in the first
half cannot be $\delta$ modulo $2\delta$.
Different cycles have independent source coordinates.
Every moving weight $\chi$ and its negative therefore have
multiplicity two.  The same assertion holds on $Q$, since
the order of $q$ modulo $\ell$ is exactly $d$; no two
first-half exponents become equal up to sign modulo $\ell$.

An orthogonal normalizer permutes the paired weight spaces
$V_\chi\oplus V_{-\chi}$, each of dimension four.
Their permutations have determinant one.  Exchanging the
two halves has determinant $(-1)^{\dim V_\chi}=1$.
On a fixed pair the centralizer is $GL(V_\chi)$ acting
as $(A,A^{-T})$, also of determinant one.  These exhaust
the isometries of a paired weight decomposition, proving
the first assertion for both $S$ and $Q$.
In the whole space, $U$ is precisely the zero-weight space.
It is preserved by each normalizer, and the residual
restriction of an ambient determinant-one isometry must
also have determinant one.  The inverse image of this
product of two special orthogonal groups is exactly
$\mathbf J$.  Taking actual rational points gives \eqref{u-folded_positive_mixed_central_gluing-eq-3}.
\end{proof}

\paragraph{The common vector character.}
Let $k_A,k_O$ be the vector covering kernels; they embed
as the same ambient element $k$.  The product map in \eqref{u-folded_positive_mixed_central_gluing-eq-2}
has kernel $\langle(k_A,k_O)\rangle$ and
\begin{equation}
 G_0=G_A G_O\lhd J,\qquad J/G_0\simeq C_2.                \label{u-folded_positive_mixed_central_gluing-eq-4}
\end{equation}
Here $F$ fixes both vector kernels, so \eqref{u-folded_positive_mixed_central_gluing-eq-4} is the actual
Lang exact sequence.  The folded canonical dual label
on either nonempty scope has an orthogonal lift with
$F(\widehat s)=-\widehat s$.  Rational central-isogeny
duality for $SO\to PSO$, whose dual primal kernel is the
vector kernel, therefore gives
\begin{equation}
                  \rho_A(k_A)=\rho_O(k_O)=-1.              \label{u-folded_positive_mixed_central_gluing-eq-5}
\end{equation}
This is an obstruction on rational lifts, rather than
an inference from algebraic eigenvalues alone.  In the
moving source \eqref{u-folded_positive_mixed_central_gluing-eq-5} also follows directly from \eqref{u-folded_positive_mixed_central_gluing-eq-7} below.
All retained odd central twists preserve it.

\paragraph{The entire source cover, before splitting its Lang tags.}
There are $m=\delta w$ geometric root pairs
\[
 \alpha_j=e_j-\nu e_{j+\delta},\quad
 \beta_j=e_j+\nu e_{j+\delta}
\]
inside each moving cycle.  Let $\mathbf K_\alpha$ be the
product of their $SL_2$ groups, and $\mathbf T_\beta$ the
full perpendicular torus.  Put
$\mathbf L=\C_{\mathbf G}(S)=\mathbf G_O\mathbf K_\alpha
\mathbf T_\beta$.  Its intrinsic supported cover is
\[
 \mathbf P_L=\mathbf G_O\times\mathbf K_\alpha
                  \times\mathbf T_\beta\longrightarrow\mathbf L.
\]
Writing $z_{\alpha,j},z_{\beta,j}$ for the root minus elements,
its exact kernel is
\begin{equation}
 K_L=\left\{
 \left(k_O^{\sum_j u_j},
        (z_{\alpha,j}^{u_j})_j,(z_{\beta,j}^{u_j})_j\right)
                   :u\in\mathbb F_2^{m}\right\}.          \label{u-folded_positive_mixed_central_gluing-eq-6}
\end{equation}
Each paired product $z_{\alpha,j}z_{\beta,j}$ equals the
moving vector kernel.  Formula \eqref{u-folded_positive_mixed_central_gluing-eq-6} consequently retains
the moving even-sign kernel and the additional common
residual vector tag together.

\begin{lemma}[The full $C_2^w$ Lang induction]\label{result-folded_positive_mixed_central_gluing-bb0240d78e}
The rational core is $\SL_2(q^\delta)^w$.  Put
\begin{equation}
 d_0=(q^\delta-\nu)/2,\quad
 \kappa=(-1)^{(q^\delta+\nu)/2},\quad
 a=(-1)^{(q^\delta-\nu)/2}=-\kappa.                         \label{u-folded_positive_mixed_central_gluing-eq-7}
\end{equation}
Use one exceptional core constituent of degree $d_0$ on
each rational factor, with minus scalar $\kappa$, and
the quadratic perpendicular torus character, with minus
scalar $a$.  Their tensor with $\rho_O$ kills $K_L^F$.
If $B=\operatorname{im}(\mathbf P_L^F)$, then
\begin{equation}
 L/B\simeq H^1(F,K_L)\simeq C_2^w.                       \label{u-folded_positive_mixed_central_gluing-eq-8}
\end{equation}
Its full Lang induction is irreducible, of degree
\begin{equation}
                 \lambda(1)=(q^\delta-\nu)^w\rho_O(1).    \label{u-folded_positive_mixed_central_gluing-eq-9}
\end{equation}
No assertion about the residual diagonal stabilizer is needed.
\end{lemma}
\begin{proof}
The Frobenius cycles the geometric core roots in $w$
cycles of length $\delta$; its last step is an inner
rank-one twist when $\nu=1$.  It fixes all root minus
elements.  Thus its action on \eqref{u-folded_positive_mixed_central_gluing-eq-6} is the corresponding
permutation action.  Its fixed space and coinvariant
space both have dimension $w$.  Since $\delta$ is odd,
a constant minus subset in one rational orbit has odd
geometric parity.  On its kernel generator the tensor
scalar is $(-1)\kappa a=1$.  This proves the descent
and \eqref{u-folded_positive_mixed_central_gluing-eq-8} by connected-group Lang.

A Lang tag indexed by $u\in\mathbb F_2^w$ performs the
nonsquare diagonal automorphism on precisely those
rational $SL_2$ factors indexed by $u$, and on the residual
factor performs its vector-diagonal action with parity
$\sum_i u_i$.  All $2^w$ exceptional core choices are
distinct.  Thus the inertia of the tensor is exactly
$B$, regardless of whether the residual vector tag fixes
$\rho_O$.  Clifford induction is irreducible and has
degree $2^w d_0^w\rho_O(1)$, proving \eqref{u-folded_positive_mixed_central_gluing-eq-9}.
Equivalently first retain the moving fibre $C_2^{w-1}$,
obtaining a parity source $\lambda_A$, and then induce
$\lambda_A\cdot\rho_O$ across the separate common fibre
in \eqref{u-folded_positive_mixed_central_gluing-eq-4}.  Both constructions are the same induction.
\end{proof}

\paragraph{Volumes and diagonal coinvariants.}
On the moving factor put
$c_\alpha=\prod_j z_{\alpha,j}$ and
$c_\beta=\prod_j z_{\beta,j}$.  They are the two volume
involutions and
\begin{equation}
 c_\alpha c_\beta=k_A^{\delta w}=k_A^w,
 \quad\lambda_A(c_\alpha)=\kappa^w,
 \quad\lambda_A(c_\beta)=a^w.                              \label{u-folded_positive_mixed_central_gluing-eq-10}
\end{equation}
Take discriminant-lattice tags $v=[e_1]$ and
$c=[(e_1+\cdots+e_{2\delta w})/2]$.  The actual tag of
$c_\beta$ is
\begin{equation}
       [c_\beta]=c\quad(\nu=1),\qquad
       [c_\beta]=c+(w\bmod2)v\quad(\nu=-1).               \label{u-folded_positive_mixed_central_gluing-eq-11}
\end{equation}
Define the half-volume maps $h_i:\Z(\mathbf G_i)\to C_2$
with kernel the vector subgroup.  Frobenius fixes their
quotients.  Put
\begin{equation}
 D_i=\Z(\mathbf G_i)/(F-1)\Z(\mathbf G_i),\quad
 S_D=\ker(\bar h_A+\bar h_O)\le D_A\times D_O,
 \quad k_D=([k_A],[k_O]).                                 \label{u-folded_positive_mixed_central_gluing-eq-12}
\end{equation}
Then $D_A=C_2^2$.  For the residual even rank $2r$,
$D_O=C_2^2$ in split type, while $D_O=C_2$ in twisted
type, with $[k_O]=0$ and the volume class still having
half bit one.  In particular
\begin{equation}
              \Delta_G\simeq S_D/\langle k_D\rangle       \label{u-folded_positive_mixed_central_gluing-eq-13}
\end{equation}
is the actual ambient effective diagonal group: $C_2^2$
in split type and $C_2$ in twisted type.

\begin{lemma}[The moving SOURCE stabilizer and the exact mixed orbit]\label{result-folded_positive_mixed_central_gluing-5987451428}
The stabilizer of the moving parity source is
\begin{equation}
           H_A=\langle[c_\beta]\rangle,\quad
 [k_A]\notin H_A,\quad\bar h_A(H_A)=C_2.                 \label{u-folded_positive_mixed_central_gluing-eq-14}
\end{equation}
Let $H_O\le D_O$ be the \emph{actual} stabilizer of
$\rho_O$, with no restriction on its size or on its
half-volume bit.  The combined source orbit under
$\Delta_G$ has size $|D_O:H_O|$.  Its exact stabilizer is
\begin{equation}
 H_\lambda=
 \left\{\bigl([c_\beta]^{\bar h_O(x)},x\bigr)
                    \bmod\langle k_D\rangle:x\in H_O\right\}.
                                                               \label{u-folded_positive_mixed_central_gluing-eq-15}
\end{equation}
This is isomorphic to $H_O$.  In particular it is not
automatically trivial, or automatically an order-two line.
\end{lemma}
\begin{proof}
A Lang lift with boundary $c_\beta$ can be chosen in
the connected perpendicular torus, which centralizes
the moving source Levi.  It fixes $\lambda_A$.
A Lang lift with boundary $k_A=z_{\alpha,j}z_{\beta,j}$
has one nonzero rational core tag, and flips moving
parity.  This proves \eqref{u-folded_positive_mixed_central_gluing-eq-14} directly, without using the
quarter-turn character stabilizer formula.

On the product of source orbits
$(D_A/H_A)\times(D_O/H_O)$, $S_D$ is transitive since
an element of $H_A$ has half bit one.  The inner Lang
element $k_D$ acts freely because its moving component
is outside $H_A$.  The actual source characters of $L$
are the unique inductions of these pair characters,
identified modulo this free common Lang action.
An element of $S_D$ fixes an induced source precisely
when, after multiplication by $k_D$ if needed, it lies
in $H_A\times H_O$.  Equality of half bits gives \eqref{u-folded_positive_mixed_central_gluing-eq-15}.
The displayed map is injective because no nonidentity
element of $H_A\times H_O$ equals $k_D$.
The quotient source orbit has size
$2|D_O:H_O|/2=|D_O:H_O|$.
\end{proof}

\begin{lemma}[Every diagonal and common tag is physically realized]\label{result-folded_positive_mixed_central_gluing-1992864644}
Every element of $S_D$ is induced on the factors by a
regular rational element centralizing $S$ and $Q$.
The common tag $k_D$ is realized by an element of $L$.
Consequently
\begin{equation}
 \widetilde N=\widetilde L N,\qquad
 \widetilde J=G_0\C_{\widetilde J}(Q).                    \label{u-folded_positive_mixed_central_gluing-eq-16}
\end{equation}
\end{lemma}
\begin{proof}
The inverse image of the ambient algebraic centre in
$\Z(\mathbf G_A)\times\Z(\mathbf G_O)$ is exactly
$K_Z=\ker(h_A+h_O)$: their natural images must be the
same scalar sign on the two scopes.  Every $(F-1)$
value has half bit zero, so its image on coinvariants
is precisely $S_D$.  Choose maximal $F$-stable factor
tori containing the source and every required central
element.  Toral Lang solves $t_i^{-1}F(t_i)=z_i$ for
any representative $(z_A,z_O)\in K_Z$.  Their product
has central ambient Lang value; multiplying by a Lang
solution with its inverse value in the connected
regular centre makes this product rational.  It
centralizes $S$ and $Q$ and realizes the specified tags.
For $(z_A,z_O)=(k_A,k_O)$ its ambient Lang value is
one, so the product is already rational and belongs
to $L$.  The same construction using \eqref{u-folded_positive_mixed_central_gluing-eq-6} realizes
all internal $C_2^w$ source tags.  This proves \eqref{u-folded_positive_mixed_central_gluing-eq-16}
and retains the disconnected volume part of $K_Z$;
one cannot replace it by a connected diagonal-centre
kernel or independent ambient-central enlargements.
\end{proof}

\paragraph{The actual companion scope.}
In split ambient type, a graph supported on $U$ sends
the rational ambient volume $\omega_A\omega_O$ to its
product with $k$.  By \eqref{u-folded_positive_mixed_central_gluing-eq-5} it changes the source central
character, so no graph--field element has source or
block inertia.  The remaining outer companion group
is cyclic field-only.  In twisted even-rank ambient
type the rational centre may be only $\langle k\rangle$;
that graph exclusion is not valid.  Instead the graph
is the $q$-field power modulo inner automorphisms, and
the actual graph--field outer group is cyclic of order
dividing $2f$.  The graph can be supported on $U$ and
acts trivially on the moving factor.

In these two cases the companions act trivially on
$D_A,D_O$ and on \eqref{u-folded_positive_mixed_central_gluing-eq-13}: fields fix the two-primary
tags, and in twisted type the graph's volume-vector
transvection vanishes on $D_O$ because $[k_O]=0$.
Sp\"ath's published condition $A(\infty)$ supplies a
good origin for the actual residual character orbit,
with split diagonal--companion stabilizer and genuine
extension to its pure companion inertia; see
\href{https://arxiv.org/html/2304.07373}{Sp\"ath II,
Theorem A}.  Every diagonal translate of that origin
has the same property since the companions commute
with $D_O$.  The small $D_2$ residual is the corresponding
$SL_2$ product or folded $SL_2(q^2)$; the same statement
follows from the rank-one construction.  This is an
input about \emph{actual characters}, not uniqueness
of a residual unipotent $\delta$-cuspidal label.

Choose the moving all-plus good source and the residual
good origin.  Equations \eqref{u-folded_positive_mixed_central_gluing-eq-14}--\eqref{u-folded_positive_mixed_central_gluing-eq-15} ensure a source
transversal in the actual regular source orbit, stable
under the companions.  Any companion stabilizing that
orbit fixes these chosen factor origins: good factor
transversals remove a compensating diagonal move.
For an odd moving central tag, its source-restoring
normalizer correction belongs to the determinant-one
moving frame, hence affects neither residual origin.
It is covered by the pure moving mixed frame--field
module input.  Regular diagonals are handled by the
regular extension map, not assumed to act genuinely
on a single ordinary source extension.

\begin{lemma}[A literal common-period tensor module]\label{result-folded_positive_mixed_central_gluing-30495dfd9b}
Put $L_0=L_A G_O$ and $N_0=\N_{G_A}(Q)G_O$.
Then $L/L_0=N/N_0=C_2$, $N=N_0L$, and the common
Lang element moves $\lambda_A$.  Let $u$ be an actual
generator of a chosen cyclic companion inertia after
the good choices above.  It stabilizes the inducing
factor pair, including its chosen moving frame
extension $\tau_A$, and the residual $\rho_O$.
There is a genuine extension of the mixed canonical
source to its full actual normalizer--companion inertia.
It retains the literal power relation of $u$.
\end{lemma}
\begin{proof}
The equality of the two quotients and $N=N_0L$ follow
from \eqref{u-folded_positive_mixed_central_gluing-eq-3}--\eqref{u-folded_positive_mixed_central_gluing-eq-4} and the toral realization of the common
tag.  Let $h$ be the actual order of $u$ modulo $N$.
Since the chosen inducing character is fixed by $u$
and moved by $N/N_0$, its power satisfies
\begin{equation}
                       u^h=n_A g_O\in N_0.               \label{u-folded_positive_mixed_central_gluing-eq-17}
\end{equation}
Choose a literal factorization with $n_A\in\N_{G_A}(Q)$,
$g_O\in G_O$.  Its only ambiguity is the pair
$(k_A,k_O)$.  Conjugation by $u$ acts on the two
injectively embedded factor groups and lifts uniquely
to their product.  Because $u$ commutes with \eqref{u-folded_positive_mixed_central_gluing-eq-17},
either it fixes $n_A,g_O$ separately or changes both
by their vector kernels.

Let $T_A,T_O$ be the intertwiners for $u$ on the
irreducible moving extension $\tau_A$ and residual
$\rho_O$.  Their actual conjugation equations give
\begin{equation}
  T_A^h=b_A\tau_A(n_A),\qquad
  T_O^h=b_O\rho_O(g_O).                                   \label{u-folded_positive_mixed_central_gluing-eq-18}
\end{equation}
The simultaneous-vector alternative is impossible:
each intertwiner commutes with its own $h$-th power,
whereas that alternative would change its right-hand
matrix by the scalar $-1$, by \eqref{u-folded_positive_mixed_central_gluing-eq-5}.  Thus the two
literal factors in \eqref{u-folded_positive_mixed_central_gluing-eq-17} are individually $u$-fixed.
Scale $T_A,T_O$ so that their $h$-th powers
equal these matrices.  Equivalently normalize their
product scalar $b_A b_O$ to one.  The normalized
operators have finite order: if the two literal
factors have orders $a_A,a_O$, then
$T_A^{ha_A}=T_O^{ha_O}=1$.  Thus the finite
field-tag period follows from the actual group
word, without an assumption on the initial
Schur scalars.

The tensor representation on
$\N_{G_A}(Q)\times G_O$ kills $(k_A,k_O)$ because
its scalar is $(-1)(-1)=1$.  Descend it to $N_0$ and
give $u$ the matrix $T_A\otimes T_O$.  Equations
\eqref{u-folded_positive_mixed_central_gluing-eq-17}--\eqref{u-folded_positive_mixed_central_gluing-eq-18}, together with its actual conjugation
on $N_0$, are the complete cyclic crossed-product
presentation.  Therefore this is a genuine module
of the actual $N_0\langle u\rangle$, with
\begin{equation}
        (T_A\otimes T_O)^h=\tau_A(n_A)\otimes\rho_O(g_O).
                                                               \label{u-folded_positive_mixed_central_gluing-eq-19}
\end{equation}
The common period is killed as an exact matrix word;
no separate raw-field period has been declared one.

Induce this module to $N\langle u\rangle$.  On $N$
it is irreducible, since the nontrivial Lang coset
already moves its unique moving source constituent.
Mackey's formula, using $N=N_0L$, gives its restriction
to $L$ as
$\operatorname{Ind}_{L_0}^L(\lambda_A\cdot\rho_O)=\lambda$.
Thus it is a genuine extension of the mixed source.
The construction restricts to every subgroup of this
cyclic companion inertia.  The pure moving module
supplies the needed frame equations for all restored
odd tags, so the same argument gives each retained
$\lambda\xi_t$.  One can equivalently induce once
across all $C_2^w$ tags in \eqref{u-folded_positive_mixed_central_gluing-eq-8}; induction in stages
identifies the two genuine modules.
\end{proof}

\paragraph{Full regular linear covariance.}
Regular restriction to $L$ is multiplicity free, so
$L\lhd\widetilde L$ has maximal extendibility.  With
$X=\widetilde L$, $A=\widetilde N$, $X_0=L$, $A_0=N$,
and the actual companion upper group $\widehat N$,
\eqref{u-folded_positive_mixed_central_gluing-eq-16} gives $A=XA_0$ and
$\widetilde L\cap\widehat N=L$ in the actual period
quotient.  The preceding genuine source modules give
the required stable-transversal extension map.
Apply the common-extension/induction construction of
\href{https://arxiv.org/html/2410.20392v2}{Cabanes--Sp\"ath,
Proposition 2.3}.  It produces a single strict regular
source extension map with the full
$\Lin(\widetilde N/N)\rtimes\widehat N$ covariance,
all quadratic and arbitrary regular central values
included.  The disconnected volume fibre \eqref{u-folded_positive_mixed_central_gluing-eq-12} has
already been realized, so this step does not factor
the regular embedding into two independent regular
embeddings of the scopes.

\begin{proposition}[All local relative characters and full finite block triples]\label{result-folded_positive_mixed_central_gluing-a9d48363c1}
Assume full pure moving $\ge_b$ for the actual factor
upper action.  Tensor it with the identity on the
residual defect-zero block.  The resulting finite
construction gives full $\ge_b$ between the appropriate
blocks of $J$ and $N=\N_G(Q)$, preserves every retained
local relative character $\eta$, and admits coherent
maps on the actual regular intermediate groups with
full quotient-linear covariance.
\end{proposition}
\begin{proof}
Use the actual cover $G_A\times G_O\to G_0$ with
kernel $K_0=\langle(k_A,k_O)\rangle$.  The tensor block
lies under the kernel-trivial idempotent by \eqref{u-folded_positive_mixed_central_gluing-eq-5}; the
same holds locally.  Product full block triples and
the butterfly theorem apply to the lifted actual
action in $(G_A\times G_O)\rtimes X$.  The kernel
intersects each factor trivially; centralizing the
quotient therefore means centralizing both factors,
since their intrinsic zero/nonzero scopes are preserved.
This checks the whole upper centralizer and its scalar
condition after descent.

For every intermediate upper group $U$ containing the
product, the central $\ell'$-kernel summand is
\[
 \mathcal OUe_{K_0}\simeq\mathcal O(U/K_0),\qquad
 \Br_D(e_{K_0})=e_{\C_{K_0}(D)}.
\]
Coprime complement conjugacy gives
$\C_{U/K_0}(DK_0/K_0)=\C_U(D)K_0/K_0$.
The Brauer maps commute with these quotient corners,
so all intermediate block-induction equations survive.
This is full $\ge_b$ descent, not just a central-triple
deflation.  The odd defect and its characteristic base
are the moving ones; the residual block contributes
none.  Write an actual defect group as
$D_0=Q\rtimes P$, where $P\in\operatorname{Syl}_\ell(S_w)$
acts by packet permutations.  The common Lang tag can
be chosen to centralize $D_0$, as follows.  Choose one
$P$-orbit of packets.  Its size is odd.  At corresponding
positions in these packets use identical toral Lang
solutions, with the $F$-compatible packet root pinnings.
Their product is $P$-fixed, and its boundary is $k_A$:
the packet length $\delta$ and the orbit size are both
odd.  The connected diagonal torus on this orbit contains
that boundary, so Lang's theorem gives the required
solution within its $P$-fixed torus.  Pair it with a
residual toral Lang solution of boundary $k_O$; $P$
acts trivially on the residual scope.  Their image is
rational under the quotient by $(k_A,k_O)$ and centralizes
both $Q$ and $P$.  It is the nontrivial common coset in
$J/G_0$.

This also checks the defect-group Frattini hypothesis
for block-inertia upper groups, without replacing it
by a statement about $Q$ alone.  Let $X$ be such an
actual upper group and $H=\N_X(Q)$, so
$M=G_0\cap H=N_0$.  An element of $H$ sends the inducing
tensor block either to itself or to its common-tag
conjugate.  In the second case multiply by the chosen
common representative centralizing $D_0$.  In the
first case it stabilizes the corresponding canonical
$N_0$-block by source-pair uniqueness.  Ordinary block
Frattini in $N_0$ then corrects it by an element of
$N_0$ to normalize $D_0$.  Therefore
\[
               H=M\N_X(D_0),\qquad X=G_0H.
\]
The latter equality follows from ordinary block
Frattini and the characteristic base $Q$, together
with $J=G_0\C_J(Q)$.  For regular intermediate groups
adjoin the central odd torus to $D_0$; the same
representatives already centralize it.  All these
statements are made in the actual block inertia,
not in an upper group assumed to fix every factor
block separately.
Apply the full normal-subgroup covering-block proposition
in Ruhstorfer, \href{https://arxiv.org/html/2010.04499v2}{
arXiv:2010.04499}, then Fong--Reynolds induction from
the inertia in \eqref{u-folded_positive_mixed_central_gluing-eq-4}.  No Sylow-only main theorem is used.

For any moving normalizer character $\tau_A$ over the
chosen source, including every $\eta$, the common Lang
coset moves its source parity.  Hence
\begin{equation}
 \operatorname{Ind}_{N_0}^N(\tau_A\cdot\rho_O)             \label{u-folded_positive_mixed_central_gluing-eq-20}
\end{equation}
is irreducible and is the unique character above that
pair.  Conversely every local character over this
mixed family arises this way, allowing the prescribed
factor orbits.  Thus none of the relative labels is
lost in the shared fibre.  Its source multiplicity
is $\eta(1)$, as expected; multiplicity one is not
asserted for arbitrary $\eta$.

Use the same associated projective representations
on all intermediate groups.  Their map
$\mathcal P|_U\otimes\mathcal Q\mapsto
\mathcal P'|_{U\cap H}\otimes\mathcal Q|_{U\cap H}$
commutes with every linear quotient twist, restriction
and induction.  Such regular quotient characters kill
both original factors, so this supplies all of
$\Lin(\widetilde G/G)$ and its full semiratios.
The strict ordinary source map above and all regular
source characters use this same construction.

The source stabilizer in \eqref{u-folded_positive_mixed_central_gluing-eq-14} must not be replaced by
the stabilizer of an arbitrary $\tau_A$.  The remaining
half-volume line can act on $\eta$ by its colour-sign
twist.  Its actual stabilizer can be smaller than
$H_A$, and the old single auxiliary-orbit proof from
the quarter-turn case does not apply.  The product
and normal-subgroup construction includes all these
orbits.  The genuine source module was constructed
directly before choosing $\eta$; it was not extracted
from an assumed unique auxiliary orbit.
\end{proof}

\begin{lemma}[The all-nonzero certificate retains the exact residual component action]\label{result-folded_positive_mixed_central_gluing-5800a38b9b}
Give all $w$ moving coordinates the same nonidentity
primitive order-$\ell$ label, with its required $q^2$
orbit of length $\delta$.  In the connected folded
group the resulting centralizer is
\begin{equation}
       D_r^\epsilon(q^2)\times GL_w(q^{2\delta}).          \label{u-folded_positive_mixed_central_gluing-eq-21}
\end{equation}
Keep the actual residual unipotent character and use
the trivial unipotent character of the general-linear
factor.  The resulting global retained character has
height zero.  Its exact component stabilizer equals
that of the canonical source, even if a component
exchanges residual $\delta$-cuspidal labels.
\end{lemma}
\begin{proof}
Let $t$ denote this odd moving label.  Every representative
in $\C_{\mathbf L^*}(s)$ commutes with $t$ because $t$
lies in the source-centre torus.  Conversely
$\C(st)\subseteq\C(s)$ by taking $\ell'$ parts.
The connected-factor centralizer of odd $t$ is connected:
its nonidentity reciprocal packets are general-linear,
and its residual eigenvalue-one packet is the displayed
special orthogonal factor; no eigenvalue-minus-one
packet occurs.  Thus its component map into $A(s)$
has trivial kernel.  With no zero moving label, every
possible odd orthogonal component is supported on the
residual zero space.  The following actual weight
calculation treats the other component for both signs.
For each original pair put
$\alpha=e_j-\nu e_{j+\delta}$.  Its Weyl reflection sends
$e_j\mapsto\nu e_{j+\delta}$ and
$e_{j+\delta}\mapsto\nu e_j$.  Since
$e_{j+\delta}|_S=\nu e_j|_S$, it fixes both source
weights pointwise.  The product over all $\delta$
positions of each packet is $F$-stable: $F$ permutes
these reflections, including the reflection in
$-\alpha$ at the last step.  Its moving action
exchanges the two orthogonal eigenpackets of the
folded projective label, while centralizing $S$.
This is the paired-core packet-exchange frame in
the source Levi, not an inversion of its torus.

For any representative in $\C(st)$, first remove
this frame on the moving scope if it exchanges the
two eigenpackets.  Preserve its actual residual
packet-exchange action on $U$.  The remaining moving
action belongs to the connected general-linear
centralizer of the nonidentity reciprocal packets.
Multiplying by its inverse there removes it without
changing the component.  The residual action
centralizes $S$, which is trivial on $U$.  Thus
each component has a representative in
$\C_{\mathbf L^*}(s)$, and all representatives
there commute with $t$.  This gives equality
equivariantly for the actual $F$-action, not just
an equality of the orders of geometric groups.
Therefore
\begin{equation}
                  A(st)=A_{L^*}(s).                      \label{u-folded_positive_mixed_central_gluing-eq-22}
\end{equation}
This holds rationally too: Lang in the connected
identity component realizes each $F$-fixed source
component.  Use the same representatives on both
sides of \eqref{u-folded_positive_mixed_central_gluing-eq-22}.  Their action on the residual character
is identical, and every induced action fixes the
trivial unipotent label of $GL_w$.  Hence, literally,
\begin{equation}
 A(st)_{\rho_{\rm res}\otimes1}=A_{L^*}(s)_\alpha.        \label{u-folded_positive_mixed_central_gluing-eq-23}
\end{equation}
No uniqueness of a residual unipotent cuspidal character
is used.  Enguehard's diagonal-component duality now
gives $H_\chi=J_B$, where $J_B$ is the actual canonical
block/source stabilizer \eqref{u-folded_positive_mixed_central_gluing-eq-15}.

The residual primal character is defect zero, so its
Jordan degree formula implies that the residual
unipotent degree has the full $\ell$-part of
$D_r^\epsilon(q^2)$.  LTE gives
\[
 |GL_w(q^{2\delta})|_\ell
       =(q^\delta-\nu)_\ell^w(w!)_\ell.
\]
This is the moving block-defect order.  The residual
order cancels its unipotent degree in the Jordan
degree formula, leaving exactly the height-zero
valuation.  Finite central and component indices
are two-primary and do not change this conclusion
at any odd prime, including three.
\end{proof}

\begin{lemma}[The actual characteristic base and its source Brauer pair]\label{result-folded_positive_mixed_central_gluing-52e98bc3a8}
Let $B=b_G(\mathbf L,\lambda)$, and let $b$ be its
canonical normalizer block.  A defect group is
$D_B=Q\rtimes P$, where $P$ is a permutation Sylow
$\ell$-subgroup on the $w$ full cyclic coordinates
of order $(q^\delta-\nu)_\ell$.  The residual source
contributes no defect.  The subgroup $Q$ is the
unique maximal normal abelian subgroup of $D_B$,
and $\C_{\mathbf G}(Q)=\mathbf L$.  In a connected-centre
regular embedding the source block $\widetilde c$
has central defect $\widetilde Q$ and determines a
unique normalizer block $\widetilde b$ above its
source orbit, with
\begin{equation}
                    \widetilde b^{\widetilde G}=\widetilde B .
                                                               \label{u-folded_positive_mixed_central_gluing-eq-24}
\end{equation}
\end{lemma}
\begin{proof}
Enguehard's ordinary-$D$ defect construction, applied
to the exact folded group $D_{r+\delta w}^\epsilon(q^2)$,
has no residual defect.  Its cyclic relative orders
divide $2\delta$, which is prime to $\ell$.  Its
moving odd coordinates survive the central-two
isogenies; the central support equality in
Section~\ref{sec:geometry} identifies them
with the original $Q$.  The core and residual
blocks are defect zero, and the perpendicular torus
is central in the source.  Thus the source block
has central defect, including the regular central
odd torus in $\widetilde Q$.

If an abelian normal subgroup of $Q\rtimes P$
contains a nontrivial permutation $v$, its
commutators with $Q$ force $(v-1)^2Q=0$.
On a nontrivial cycle a full coordinate gives
the three coefficients $1,-2,1$ in distinct
positions; these remain nonzero modulo every
odd $\ell$.  This contradiction proves
characteristicity.  The paired primitive-weight
proof preceding \eqref{u-folded_positive_mixed_central_gluing-eq-3} shows that precisely the
core roots vanish on $Q$, together with all
residual roots, and that its full algebraic
centralizer is $\mathbf L$.  Hence
$\N_G(D_B)\le N=\N_G(Q)<G$.

Enguehard Propositions 2.1.6--2.1.7 give the
actual source Brauer pair $(\widetilde Q,\widetilde c)$
of $\widetilde B$.  In $\widetilde N_{\widetilde c}$
the invariant primitive source idempotent is the
whole Brauer image at the normal subgroup
$\widetilde Q$ of any covering block.  Its image
is nonzero, since every defect group contains
that normal odd subgroup.  Orthogonality of Brauer
images therefore prohibits two covering blocks.
Fong--Reynolds induction across the actual source
orbit gives the unique $\widetilde b$ on
$\widetilde N$.  Its maximal pair contains the
same source pair and has defect $\widetilde D_B$
by the defect construction.  The source pair
need not itself be maximal when $w\ge\ell$.
Brauer correspondence gives \eqref{u-folded_positive_mixed_central_gluing-eq-24}.
\end{proof}

\begin{proposition}[The mixed ambient regular map]\label{result-folded_positive_mixed_central_gluing-f504ecc508}
For a retained regular source $\Sigma_t$ over
$\lambda\xi_t$, use its actual relative group
\[
 W_{\Sigma_t}=\N_{\widetilde G}(\mathbf L,\Sigma_t)/
                         \widetilde L.
\]
Let $I^{\widetilde G}_{(\widetilde L,\Sigma_t)}$
be Rossi's generic-series parametrization and
$\widetilde\Lambda$ the strict extension map
constructed above.  Define
\begin{equation}
 \widetilde\Omega\!
 \left(I^{\widetilde G}_{(\widetilde L,\Sigma_t)}(\eta)\right)
 =
 \operatorname{Ind}_{\widetilde N_{\Sigma_t}}^{\widetilde N}
              \bigl(\widetilde\Lambda(\Sigma_t)\eta\bigr).
                                                               \label{u-folded_positive_mixed_central_gluing-eq-25}
\end{equation}
On the full regular covers of the prescribed
height-zero block orbits this is a bijection.
It preserves heights and central characters,
is equivariant for all actual companions and
all $\Lin(\widetilde G/G)$, and satisfies
\begin{equation}
 \bl(\widetilde\Omega(\widetilde\chi))^{\widetilde G}
                         =\bl(\widetilde\chi).            \label{u-folded_positive_mixed_central_gluing-eq-26}
\end{equation}
\end{proposition}
\begin{proof}
Apply the exact height-zero retained-source union
in Section~\ref{sec:geometry}
to the folded centralizer
$D_{r+\delta w}^\epsilon(q^2)$ with its actual
residual unipotent $\delta$-cuspidal source.
The central-two Jordan bridge and central
cyclotomic support equality place every
height-zero label in
$\Z(\widetilde{\mathbf L}^*)^F_\ell$.
The residual torus, if present, has no
$\Phi_\delta$ moving support, by the stated
defect-zero hypothesis.  Thus every global
height-zero character has one of the retained
sources in \eqref{u-folded_positive_mixed_central_gluing-eq-25}, modulo actual source
normalizer conjugacy.

This union includes every nonprimitive odd tag.
If a nonzero coordinate has order $\ell^a$ dividing
$q^\delta-\nu$, then $q^\delta=\nu$ modulo $\ell^a$,
while reduction modulo $\ell$ has exact order $d$.
Consequently its order modulo $\ell^a$ is exactly $d$,
and its $\langle q,-1\rangle$ orbit has length
$2\delta$, including when its order is smaller than
the full cyclic defect coordinate.  Distinct orbits
and zero coordinates retain their actual stabilizers
in $W_{\Sigma_t}$; no component-stabilizer equality
for arbitrary $t$ is inferred from the all-nonzero
certificate \eqref{u-folded_positive_mixed_central_gluing-eq-21}--\eqref{u-folded_positive_mixed_central_gluing-eq-23}.

The connected-centre ambient group has simple
derived type $D$, satisfying Rossi Hypothesis 3.1.
Theorem 3.2, Corollary 3.3 and Lemmas 3.5--3.7
give its generic-series bijection, actual
relative group, degree valuation, automorphism
covariance and central-linear covariance.
These character lemmas have no $\ell\ge5$
restriction.  Lemma 3.13 and Theorem 3.19,
which do have that restriction, are not used.
The relative group in the local Clifford
parametrization is literally the same
$W_{\Sigma_t}$.  It is the actual source
stabilizer projection in the moving signed
cycle group, with the residual graph action
included.  In particular it is not replaced
by $G(2\delta,2,w)$ regardless of the residual
label's stabilizer.

Every ordinary source-block character is
$\lambda\xi_t$: quotient by its central odd
defect has the unique canonical defect-zero
character.  Here every character of that defect
extends to the source abelianization: the
intersection of the perpendicular torus with
the derived core and residual groups is
two-primary by \eqref{u-folded_positive_mixed_central_gluing-eq-6}.  The cores $SL_2(q^\delta)$
are perfect, since $q^\delta\ge5$ in \eqref{u-folded_positive_mixed_central_gluing-eq-1}.
Any small residual $SL_2(3)$ abelianization
is of order three, whereas its possible
$\delta>1$ prime has $\ell\ne3$; it contributes
no $\ell$-primary twist.  Thus the residual
defect-zero block adds no retained odd-primary
linear twist.  Clifford induction
with $\widetilde\Lambda$ therefore exhausts
the local characters above the regular source
block, including every actual $\eta$.
Rossi's degree formula and this Clifford
degree formula differ by
$|\widetilde G:\widetilde N|_\ell$.
Their block defects coincide by \eqref{u-folded_positive_mixed_central_gluing-eq-24}, giving
equal heights.  Regular restriction is
multiplicity free with two-primary indices.
Its extra central odd subgroup enlarges
group order and defect order equally, so
the same height equality holds below the
regular embedding.

The source Brauer pair places each local
character in the unique regular normalizer
block in \eqref{u-folded_positive_mixed_central_gluing-eq-24}.  Enguehard's retained-source
block membership places its global image
in the corresponding regular global block.
This proves \eqref{u-folded_positive_mixed_central_gluing-eq-26} separately on every
regular covering block before descending
constituents.  The strict covariance of
$\widetilde\Lambda$ and Rossi Lemma 3.7 keep
the same $\eta$ under every linear twist,
including the component of order two.
Both induction maps have the same source
central values.  This proves the claimed
full covariance and central agreement.
No character of $G$ has been described as
a tensor product of characters of $J$.
\end{proof}

\begin{theorem}[Full mixed folded block triples]\label{result-folded_positive_mixed_central_gluing-219b56affb}
For the folded order-two family in \eqref{u-folded_positive_mixed_central_gluing-eq-1}--\eqref{u-folded_positive_mixed_central_gluing-eq-2},
with an actual nonempty defect-zero residual
source, the height-zero correspondence can be
chosen on each block to satisfy the full
strong block character-triple relation
$\ge_b$ with local group $N=\N_G(Q)$.
This includes all odd nondefining primes,
all $w\ge1$, both ambient signs, all retained
relative labels, all regular quotient-linear
twists and every required intermediate
block-induction equation.
\end{theorem}
\begin{proof}
The all-nonzero certificate \eqref{u-folded_positive_mixed_central_gluing-eq-23} has exactly
the canonical block stabilizer $J_B=H_\lambda$
in $\Delta_G$.  Multiplicity-free regular
restriction gives maximal extendibility;
thus it extends to $\widetilde G_B$.
This proves the following covering uniqueness.
For each $G\le U\le\widetilde G_B$, every
$U$-block over $B$ contains an extension of
the certificate.  Indeed the abelian quotient
first has its unique covering block through
the odd-primary part, and its prime-to-$\ell$
linear twists act transitively on the
remaining covers.  Those linear characters
extend to $\widetilde G_B/G$.  Gallagher's
theorem shows that their twisted certificate
extensions, and hence their blocks, are
$\widetilde G_B$-invariant.  A regular block
therefore covers at most one such $U$-block
over the prescribed $B$: any conjugator of
two covers must stabilize their common $B$,
and then fixes both.

For each matched Clifford pair first work
at its full regular inertia
$T=\widetilde G_\chi=G\widetilde N_\psi$.
The prime-free Brough--Sp\"ath lemma
\cite[Lemma~2.3]{A19}, applied to the actual
regular-block stabilizers, makes the induced
local Clifford block cover $B$ and lie
below the same regular block as the global
Clifford block.  The just-proved uniqueness
gives
\begin{equation}
                \bl(\psi_0)^T=\bl(\chi_0).                \label{u-folded_positive_mixed_central_gluing-eq-27}
\end{equation}
The lemma is not applied assuming $B$
invariant under all of $\widetilde G$.
Its normalizer containments follow from
characteristicity of $Q$.  Ruhstorfer's
\cite[Lemma~2.2]{Ruh20} restricts these
extending Clifford characters and \eqref{u-folded_positive_mixed_central_gluing-eq-27} to
every $G\le U\le T$, yielding every lower
intermediate equation.

Global good origins are Sp\"ath II for
$G$ of rank at least five.  Local good
origins for all $\eta$ are the full finite
product, central-kernel and normal-subgroup
construction on $J\to N$ above, using the
pure folded maps of
Section~\ref{construction-folded_positive_pure_block_assembly}
and the actual residual identity map.  This step supplies
local good origins; it does not transfer a
block of $J$ to $G$.  The global transfer
is instead the ambient generic map \eqref{u-folded_positive_mixed_central_gluing-eq-25}.
The actual cyclic companion action commutes
with \eqref{u-folded_positive_mixed_central_gluing-eq-13}.  Every diagonal translate of a
global or local good origin remains good,
with the same pure companion stabilizer
and genuine extension.  Move the two
origins independently into the prescribed
matched $B,b$.  Equation \eqref{u-folded_positive_mixed_central_gluing-eq-25} with its
full linear covariance identifies their
diagonal stabilizers, orbit-inertia
projections and every Clifford semiratio.
Their split stabilizers therefore match.
The source/frame construction and \eqref{u-folded_positive_mixed_central_gluing-eq-17}--\eqref{u-folded_positive_mixed_central_gluing-eq-19}
retain the actual common finite period
when the local good origin is extended.

These are precisely Ruhstorfer Theorem 2.1,
clauses (i)--(iv), including central agreement.
Equation \eqref{u-folded_positive_mixed_central_gluing-eq-27} and \cite[Lemma~2.2]{Ruh20}
give clause (v).  Its conclusion is the
full $\ge_b$ relation after the common
central quotient $\ker\chi\cap\Z(G)$.
Equivariant extension of matched origin
choices along the equal diagonal and
companion orbits gives the block map;
actual diagonal transport gives every
block in the orbit.  Height-zero retention
exhausts both domains.  This theorem is
restricted to the folded order-two row.
It makes no assertion about an additional
simultaneous quarter-eigenpacket moving
scope in a folded order-four row.
\end{proof}

\paragraph{The other congruence class.}
If $4\mid d$, the effective order for the $q^2$
endoscopic group is $d/2$, which is even.  A negative
cycle there has length $d/4$ and lifts to an original
negative cycle of length $d/2$.  Its primitive
moving weights have multiplicity one, so there is
no paired $A_1$ core.  This belongs to the separate
all-toral construction; moving odd-determinant
inversions can occur there.  In particular the
present folded positive mechanism is not subsumed
by a blanket statement about all $d\ge3$.

\endgroup

\subsection{An exact algebraic colour transport}\label{construction-folded_order_four_two_colour_source}

\begingroup

\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi
\ifcsname SO\endcsname
\renewcommand{\SO}{\operatorname{SO}}
\else
\newcommand{\SO}{\operatorname{SO}}
\fi
\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\operatorname{C}}
\else
\newcommand{\C}{\operatorname{C}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\operatorname{N}}
\else
\newcommand{\N}{\operatorname{N}}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\operatorname{Z}}
\else
\newcommand{\Z}{\operatorname{Z}}
\fi

\paragraph{Exact scope.}
Put $q=p^f$ with $p$ odd and let $\ell\ne p$ be odd.
Assume $d=\operatorname{ord}_\ell(q)$ is $\delta$ or $2\delta$,
where $\delta$ is odd; put $\nu=1$ or $-1$, respectively.
The simultaneous-paired order-four row is
\begin{equation}
 q\equiv\nu\pmod4,\qquad
 C^\circ(s)^F\text{ of type }
 {}^{\eta_O}D_m(q^2)\,\GL_k^{-\nu}(q),\quad n=2m+k.       \label{u-folded_order_four_two_colour_source-eq-1}
\end{equation}
Here $\eta_O=\pm1$ is the actual sign of the folded orthogonal
factor.  Table 2 of Malle, \emph{Cuspidal characters and
automorphisms}, and Enguehard, \S3.2.4, are the primary inputs
for this rational row and its canonical $d$-cuspidal support.
They are used for the support, not as an extension theorem.
Take $w_O,w_A\ge1$ moving packets from the orthogonal and
quarter-eigenvalue factors, put $w=w_O+w_A$, and write
\begin{equation}
 m=r_O+\delta w_O,\quad k=r_A+2\delta w_A,
 \quad r=2r_O+r_A=n-2\delta w.                            \label{u-folded_order_four_two_colour_source-eq-2}
\end{equation}
The zero-weight space has dimension $2r$.  When $r>0$ its
actual canonical source character is denoted $\rho$; it is
assumed to have the stated defect-zero residual label.
This is the original character, not a decorated auxiliary
character.  The source construction below applies to every
such label.  Actual residual companion intertwiners, when
needed, are specified in the last part.

This construction proves the ordinary finite source construction and
its strict induction to the full local normalizer.  It does
not identify the two colours by a Jordan decomposition and
does not assert an ambient block-triple theorem.

\paragraph{The two actual root cycles.}
For an orthogonal packet use coordinates $e_0,\ldots,e_{2\delta-1}$
with positive cyclic Frobenius shift.  For a quarter packet use
the signed shift $e_a\mapsto-\nu e_{a+1}$, indices modulo
$2\delta$.  Their primitive source equations and vanishing roots are
\begin{equation}
\begin{array}{c|c|c|c}
 &\text{source equation}&\alpha_a&\beta_a\\\hline
 O&e_{a+\delta}|_S=\nu e_a|_S
   &e_a-\nu e_{a+\delta}&e_a+\nu e_{a+\delta}\\
 A&e_{a+\delta}|_S=-e_a|_S
   &e_a+e_{a+\delta}&e_a-e_{a+\delta}.
\end{array}                                                       \label{u-folded_order_four_two_colour_source-eq-3}
\end{equation}
There are no other vanishing roots on the moving coordinates.
Indeed the first-half weights are distinct up to sign already
on elements of order $\ell$, since $q$ has exact order $d$
modulo $\ell$.  Each moving weight and its negative has
multiplicity two.

On $O$ the first $\delta-1$ root steps are positive and the last
steps are $\alpha\mapsto-\nu\alpha$, $\beta\mapsto\nu\beta$.
On $A$ the $\alpha$ steps all have sign $-\nu$; the $\beta$
steps have sign $-\nu$ except the last, with sign $\nu$.
Replacing its two root orientations at position $a$ by
$(-\nu)^a$ gives exactly the $O$ last-step convention.
In particular
\begin{equation}
 [L,L]_{\rm mov}^F\cong\SL_2(q^\delta)^w,
 \qquad T_\beta^F\cong (C_{q^\delta-\nu})^w.              \label{u-folded_order_four_two_colour_source-eq-4}
\end{equation}
These are $w$ groups over $q^\delta$, not $\delta w$ groups
over $q$ and not orthogonal factors over $q^2$.

\begin{lemma}[An exact algebraic colour transport]\label{result-folded_order_four_two_colour_source-24956ba07e}
For $\nu=1$ let $t_A$ change the signs of the odd-indexed
coordinates of each quarter packet.  There are $\delta$
such changes, so $t_A$ has odd orthogonal determinant.
It induces an $F_p$-defined automorphism $\tau_A$ of the
packet Spin group.  It maps its signed negative shift to
the positive shift, and maps \eqref{u-folded_order_four_two_colour_source-eq-3} to the orthogonal root
model, with the indicated root orientations.  For $\nu=-1$
take $\tau_A=1$.
\end{lemma}
\begin{proof}
For $\nu=1$, the coordinate sign is $(-1)^a$; conjugating
the negative cyclic shift gives the positive cyclic shift,
including the last step because $2\delta$ is even.
The opposite-half signs differ because $\delta$ is odd.
Thus the quarter sum root maps to $(-1)^a$ times the
orthogonal difference root, and its difference root to
$(-1)^a$ times the orthogonal sum root.

For an actual lift use the product of the reflections in
the vectors $u_a=e_a+f_a$ in the odd hyperbolic planes,
normalized with $u_a^2=1$ in the Clifford algebra.  Its Pin
conjugation is defined over $\mathbb F_p$.  Its square is
central, so the induced automorphism has order two and
commutes with $F_p$.  Transport the root pinnings by this
automorphism; all parameter signs are then retained, not
discarded by a Weyl-group identification.
For $\nu=-1$ the two rows of \eqref{u-folded_order_four_two_colour_source-eq-3} already agree.
\end{proof}

The product $\tau$ of these packet automorphisms has outer
parity $w_A\bmod2$.  It need not be an inner automorphism
of the ambient Spin group.  It is an exact algebraic
coordinate change on that group, extended by the identity
on the residual space.  All actual groups, field words,
and modules below are pulled back by $\tau$.

\paragraph{The canonical two-colour label.}
An orthogonal lift of $s$ can be chosen with alternating
$1,-1$ labels on each original orthogonal cycle and constant
$i$ labels on each original quarter cycle.  Their actual
Frobenius actions give $F(\widehat s)=-\widehat s$.
Evaluating the roots in \eqref{u-folded_order_four_two_colour_source-eq-3} gives
\begin{equation}
 \alpha_a(\widehat s)=-1\text{ in both colours},\qquad
 \beta_a(\widehat s)=-1\ (O),\quad 1\ (A).                 \label{u-folded_order_four_two_colour_source-eq-5}
\end{equation}
Thus the perpendicular canonical torus characters are
\begin{equation}
 \theta_i=\theta_{\rm quad}\ (i\in O),\qquad
 \theta_i=1\ (i\in A).                                   \label{u-folded_order_four_two_colour_source-eq-6}
\end{equation}
Put $Q=q^\delta$.  Since $Q\equiv\nu\pmod4$, the actual
rank-one exceptional constituents have
\begin{equation}
 \chi_i(1)=(Q-\nu)/2,\quad \chi_i(-I)=\kappa=-1,
 \quad \theta_i(-I)=1\text{ in both colours}.              \label{u-folded_order_four_two_colour_source-eq-7}
\end{equation}
The quadratic torus label remains nontrivial: $4\mid Q-\nu$,
and its restriction to the $\ell'$-part is nontrivial.
Equations \eqref{u-folded_order_four_two_colour_source-eq-5}--\eqref{u-folded_order_four_two_colour_source-eq-7}, rather than a determinant of the two
geometric eigenvalues alone, fix the central label.

\paragraph{The complete algebraic supported cover.}
For a geometric root pair let $z_{\alpha,j},z_{\beta,j}$ be
its root minus elements.  Their product is the actual
ambient vector kernel $k$ of $\Spin\to\SO$.
There are $h=\delta w$ pairs.  If $r=0$, the supported cover is
\begin{equation}
 P_L=\prod_{j=1}^{h}\SL_{2,\alpha,j}\times
                 \prod_{j=1}^{h}T_{\beta,j}\longrightarrow L,
 \quad
 K_L=\{(z_{\alpha}^{u},z_{\beta}^{u}):
               u\in\mathbb F_2^h,\ \sum_j u_j=0\}.        \label{u-folded_order_four_two_colour_source-eq-8}
\end{equation}
If $r>0$, with $G_R=\Spin(U)$ and its vector kernel $k_R$,
it is instead
\begin{equation}
 P_L=G_R\times\prod_j\SL_{2,\alpha,j}\times\prod_jT_{\beta,j},
 \quad
 K_L=\{(k_R^{\sum_j u_j},z_{\alpha}^{u},z_{\beta}^{u}):
                         u\in\mathbb F_2^h\}.             \label{u-folded_order_four_two_colour_source-eq-9}
\end{equation}
In particular $K_L$ has trivial intersection with every
single factor.  Formula \eqref{u-folded_order_four_two_colour_source-eq-9} includes the shared residual
vector tag; it cannot be replaced by independent rational
central products.  For $r=1$, $G_R$ is the actual torus
$\Spin_2$, and its redundant order-two torus presentation
may be absorbed after \eqref{u-folded_order_four_two_colour_source-eq-9}, not before computing its kernel.

\begin{lemma}[Full finite Lang fibre and free exceptional choices]\label{result-folded_order_four_two_colour_source-1151625537}
Write $B=\operatorname{im}(P_L^F)\lhd L^F$.
For $r=0$,
\begin{equation}
 L^F/B=C_2^{w-1};
 \quad\lambda_+,\lambda_-\text{ have degree }(Q-\nu)^w/2. \label{u-folded_order_four_two_colour_source-eq-10}
\end{equation}
The two sources consist of the even and odd exceptional
choice tuples.  For $r>0$, the original residual label has
$\rho(k_R)=-1$, and
\begin{equation}
 L^F/B=C_2^w;\qquad
 \lambda=\operatorname{Ind}_{B}^{L^F}
   (\rho\otimes\chi_1\otimes\cdots\otimes\chi_w\otimes\theta)
 \text{ has degree }(Q-\nu)^w\rho(1).                     \label{u-folded_order_four_two_colour_source-eq-11}
\end{equation}
In either case every indicated induction is irreducible,
and the actual global vector scalar is $-1$.
\end{lemma}
\begin{proof}
Frobenius permutes the minus signs in $w$ cycles of odd
length $\delta$.  On the even subspace in \eqref{u-folded_order_four_two_colour_source-eq-8}, its image
under $F-1$ equals the image on the full sign space:
one can change the parity of a preimage by adding a fixed
all-one vector in any odd cycle.  Its coinvariants therefore
are the even packet-parity vectors, dimension $w-1$.
For \eqref{u-folded_order_four_two_colour_source-eq-9} the full sign space has coinvariants of dimension $w$.
Connected-group Lang and the central-isogeny exact sequence
give precisely \eqref{u-folded_order_four_two_colour_source-eq-10}--\eqref{u-folded_order_four_two_colour_source-eq-11}.

The fixed kernel in \eqref{u-folded_order_four_two_colour_source-eq-8} consists of even rational packet
minus products.  The tensor kills it by $\kappa=-1$ and
$\theta_i(-I)=1$.  In \eqref{u-folded_order_four_two_colour_source-eq-9} a rational packet minus generator
has scalar $\rho(k_R)\kappa\theta_i(-I)=1$.
The value $\rho(k_R)=-1$ follows from the residual rational
obstruction $F(\widehat s_R)=-\widehat s_R$ for the dual
$SO\to PSO$ isogeny.  It is also forced by this shared
central-character descent; one cannot substitute a residual
unipotent character with the wrong vector value.

A Lang tag flips the exceptional constituent on exactly
its indicated rational core factors.  In \eqref{u-folded_order_four_two_colour_source-eq-9} it also
performs the residual vector-diagonal action with their
total parity.  All exceptional tuples are distinct, so
the tensor inertia is exactly $B$, regardless of the
residual diagonal stabilizer.  Clifford induction proves
irreducibility and the degree formulas.  A rational packet
product of its $\delta$ vector kernels equals $k$, because
$\delta$ is odd; its scalar is $\kappa\theta_i(-I)=-1$.
\end{proof}

\paragraph{The literal common frame, before quotienting its field word.}
We describe the uniform model after applying $\tau$.
Let $s_i$ honestly permute its $\delta$ two-coordinate pairs.
Its determinant is one, so use the section $(s_i,1)$ in
the determinant-square Spin cover of $GL$; likewise for
whole-packet permutations.  Put
\begin{equation}
 r_i=n_{e_{i,\delta-1}-e_{i,2\delta-1}}s_i,
 \quad b_i=\prod_{a=0}^{\delta-1}n_{\beta_{i,a}},
 \quad R=\prod_i r_i,\quad F_{\rm mov}=\operatorname{Int}(R)F_q.
                                                               \label{u-folded_order_four_two_colour_source-eq-12}
\end{equation}
These actual elements, including their coherent pinnings,
are $F_p$-fixed.  In the original two-colour coordinates
they are the pullbacks $\tau^{-1}(r_i),\tau^{-1}(b_i)$;
this is an equality of group elements, not only of root actions.
All different packets commute, $[r_i,b_i]=1$, and
\begin{equation}
\begin{array}{c|c|c}
 &\nu=1&\nu=-1\\\hline
 r_i^\delta&v_{\alpha,i}=\prod_a n_{\alpha_{i,a}}&b_i\\
 r_i^{2\delta}&c_{\alpha,i}=\prod_a z_{\alpha,i,a}
              &c_{\beta,i}=\prod_a z_{\beta,i,a}\\
 b_i^2&c_{\beta,i}&c_{\beta,i}.
\end{array}                                                       \label{u-folded_order_four_two_colour_source-eq-13}
\end{equation}
For $\nu=1$, $r_i$ has relative order $\delta$ and $r_ib_i$
has relative order $2\delta$, with $(r_ib_i)^{2\delta}=k$.
For $\nu=-1$, $r_i$ already has relative order $2\delta$.
The defining Frobenius word is $R\mathsf t^f$, not the
product of arbitrary relative cyclic generators.

Let $Y_0=\langle r_i,b_i,\mathfrak S_w\rangle$.
Reducing a word with trivial relative action by \eqref{u-folded_order_four_two_colour_source-eq-13} and
the honest permutation equations leaves only core loops
$v_{\alpha,i}$ and torus minus elements.  Thus
\begin{equation}
 (B Y_0)\cap L^F=B,\qquad
 \N_{G^F}(S)/L^F\cong C_{2\delta}\wr\mathfrak S_w.         \label{u-folded_order_four_two_colour_source-eq-14}
\end{equation}
The same holds for $Q_\ell=S^F_\ell$: its weight coincidences
are already exactly those of $S$ on elements of order
$\ell$.  In particular $\C_G(Q_\ell)=L$ and
$\N_{G^F}(Q_\ell)=\N_{G^F}(S)$.
When a residual space is present, its determinant-one
isometries and the common Lang fibre are included in $B$
and $L^F$; the moving multiplicity-two normalizer itself
has determinant one.  There is no additional coupled odd
Pin coset from the full local normalizer inside $G^F$.

\begin{proposition}[Exact source and block colour inertia]\label{result-folded_order_four_two_colour_source-d6f3c4bb6d}
At the canonical source $\lambda$ (or either source in \eqref{u-folded_order_four_two_colour_source-eq-10}),
and its central-defect source block $c$,
\[
 N_\lambda=N_c=L^F Y_{O,A},\qquad
 Y_{O,A}=\langle r_i,b_i,
                 \mathfrak S_{w_O}\times\mathfrak S_{w_A}\rangle,
\]
\begin{equation}
 N_\lambda/L^F\cong
 (C_{2\delta}\wr\mathfrak S_{w_O})\times
 (C_{2\delta}\wr\mathfrak S_{w_A}).                       \label{u-folded_order_four_two_colour_source-eq-15}
\end{equation}
The full $N=\N_{G^F}(Q_\ell)$ has the uncoloured wreath
group in \eqref{u-folded_order_four_two_colour_source-eq-14} and can mix the two packet colours.
It need not lie in the product of the original two moving
Spin factors and the residual factor.
\end{proposition}
\begin{proof}
The connected central torus has distinct canonical
$\ell'$-characters, quadratic and trivial, on the two
colours.  All rotations, inversions and Lang tags preserve
these restrictions.  A permutation carrying an orthogonal
slot to a quarter slot changes this restriction, so fixes
neither $\lambda$ nor $c$.  This is a character-idempotent
obstruction in the connected central torus; it cannot be
cancelled by a central component of order two or an odd
toral tag.

Conversely \eqref{u-folded_order_four_two_colour_source-eq-12}--\eqref{u-folded_order_four_two_colour_source-eq-13} stabilize the chosen exceptional
constituents and both canonical toral labels.  The module
below proves this for the actual core action, including
the core loops.  Their Lang induction stabilizes each
source in \eqref{u-folded_order_four_two_colour_source-eq-10} or \eqref{u-folded_order_four_two_colour_source-eq-11}.  Hence every colour-preserving
frame element fixes $\lambda$ and $c$, proving equality.
\end{proof}

\paragraph{The different physical toral phases are retained.}
For one paired $\Spin_4$, with $\alpha=e_i+e_j$ and
$\beta=e_i-e_j$, the actual positive-coordinate swap has
the algebraic lift
\begin{equation}
 V=h_\alpha(i)h_\beta(-i)n_\beta,
 \quad V^2=k,\quad F_p(V)V^{-1}=k^{(p-1)/2}.               \label{u-folded_order_four_two_colour_source-eq-16}
\end{equation}
Thus its perpendicular scalar, when evaluated on the
rational packet torus, is
\begin{equation}
 \theta_O(h_\beta(-i))=(-1)^{(Q-\nu)/4},
 \qquad\theta_A(h_\beta(-i))=1.                           \label{u-folded_order_four_two_colour_source-eq-17}
\end{equation}
These phases have not been identified.  The $F_p$-fixed
Tits frame \eqref{u-folded_order_four_two_colour_source-eq-12} instead has toral phases one in this
congruence class, because both torus minus values are one.
Replacing \eqref{u-folded_order_four_two_colour_source-eq-12} by \eqref{u-folded_order_four_two_colour_source-eq-16} without its toral and field corrections
would lose \eqref{u-folded_order_four_two_colour_source-eq-17}, and is not part of this construction.
Any original rational coordinate model is transported to
\eqref{u-folded_order_four_two_colour_source-eq-12} by an actual algebraic Lang conjugator; its transported
field companion is consequently the actual crossed cocycle
of that conjugator, not a new abstract field operator.
More explicitly, in the pure moving scope choose
$x^{-1}F_q(x)=R$.  Then $F_q^{4\delta}(x)=x$, and
\begin{equation}
 g_j=x^{-1}F_p^j(x)\in G_A^F,\qquad
 g_{j+k}=g_jF_p^j(g_k),\qquad g_f=R.                       \label{u-folded_order_four_two_colour_source-eq-17a}
\end{equation}
The transported original field generator is $g_1\mathsf t$,
whose actual $f$th power is $R\mathsf t^f=1$.
It belongs to the source normalizer exactly when the
original field normalizes the transported source; then
$g_j$ is the actual restoring normalizer element.
Thus \eqref{u-folded_order_four_two_colour_source-eq-18}--\eqref{u-folded_order_four_two_colour_source-eq-22} act on the original finite field inertia,
including its period, rather than only on a raw field of
order $4\delta f$.  For a residual twisted scope the
global defining word includes its residual graph; \eqref{u-folded_order_four_two_colour_source-eq-28}
uses that actual combined word.

\begin{proposition}[Genuine canonical moving module and finite field word]\label{result-folded_order_four_two_colour_source-9842663d52}
Both parity sources in \eqref{u-folded_order_four_two_colour_source-eq-10} extend to their actual
colour-preserving normalizer--field inertia.  For an
$F_p$ tag $\mathsf t$ of free period $4\delta f$, the module
kills the actual word $R\mathsf t^f$ and has
\begin{equation}
 \mathsf t^{2\delta f}=(-1)^w\quad(\nu=1),
 \qquad\mathsf t^{2\delta f}=1\quad(\nu=-1).               \label{u-folded_order_four_two_colour_source-eq-18}
\end{equation}
It keeps \eqref{u-folded_order_four_two_colour_source-eq-13}, \eqref{u-folded_order_four_two_colour_source-eq-17}, and honest place permutations.
\end{proposition}
\begin{proof}
First use the all-plus exceptional tensor.  Its standard
$\SL_2(Q)$ trace Gelfand--Graev extension gives an ordinary
field matrix $C$ with $C^{\delta f}=1$; the rank-one
multiplicity-one extension, equivalently the rank-one
case of CS1305 Theorem 4.6, suffices here.  Use identical
copies on all packets.  No connected-centre factor map is
being substituted for the ordinary exceptional constituents.

For $\nu=-1$, the core Frobenius is
$F_0=\operatorname{Int}(S_0)F_q$, $S_0=\prod_i s_i$.
Represent $r_i$ on its core by $C_i^{-f}$, $b_i$ by one,
and the field tag by $\prod_i C_i$.  Give the toral frame
and field tag value one.  Its relation $r_i^\delta=b_i$
and all minus loops hold because $C_i^{\delta f}=1$ and
$\theta_i(-I)=1$.  Also $R\mathsf t^f$ has matrix one.

For $\nu=1$, write $R=V_\alpha S_0$ with
$V_\alpha=\prod_i n_{\alpha_{i,\delta-1}}$, and choose
identical core Lang solutions
$l^{-1}F_0(l)=V_\alpha$.  Write $\phi(x)=lxl^{-1}$ and
\begin{equation}
 c_j=lF_p^j(l)^{-1},\quad
 c_{j+k}=c_jF_p^j(c_k),\quad
 c_f=\phi(R^{-1})S_0,
 \quad c_{\delta f}=\phi((\prod_i v_{\alpha,i})^{-1}).      \label{u-folded_order_four_two_colour_source-eq-19}
\end{equation}
All $c_j$ belong to the actual $F_0$-fixed core.  Put
\begin{equation}
 A_i=\pi_i(c_{1,i})C_i,
 \quad U_i=(A_i^f)^{-1},
 \quad r_i\mapsto U_i,\quad b_i\mapsto1,
 \quad\mathsf t\mapsto\prod_i A_i.                        \label{u-folded_order_four_two_colour_source-eq-20}
\end{equation}
The cocycle equations give
$U_i^\delta=\pi_i(\phi(v_{\alpha,i}))$,
$U_i^{2\delta}=\kappa=-1$ and $[U_i,A_i]=1$.
The toral $b_i$ phase is one because its required square
is $\theta_i(-I)=1$; its field phase is also one.
Hence the matrix of $R\mathsf t^f$ is one and \eqref{u-folded_order_four_two_colour_source-eq-18} follows.
Identical packet modules give the honest place-permutation
operators on each colour.

The tensor kills \eqref{u-folded_order_four_two_colour_source-eq-8}.  Its induction through the entire
even Lang fibre gives an extension of $\lambda_+$;
its restriction to $L^F$ is the single irreducible source,
so this induced normalizer module has that same degree.
Formally work first with $\mathsf t$ of period $4\delta f$.
The word $R\mathsf t^f$ centralizes the rational normalizer
and has order $4\delta$; its cyclic subgroup meets the base
group trivially.  Quotienting by this word therefore keeps
the finite Spin base injective and gives its actual finite
field upper.  Equations \eqref{u-folded_order_four_two_colour_source-eq-19}--\eqref{u-folded_order_four_two_colour_source-eq-20} descend to this quotient.
The free period cannot be replaced by $2\delta f$ when
$\nu=1$ and $w$ is odd.

For the other parity, choose a toral Lang solution $a$
with $F(a)=ak$, where $k$ is the moving ambient vector
kernel.  It normalizes the finite source and normalizer,
and sends $\lambda_+$ to $\lambda_-$.  Since $F_p(k)=k$,
$aF_p(a)^{-1}\in L^F$.  Its conjugation on the finite
prequotient sends $R\mathsf t^f$ to $kR\mathsf t^f$.
Thus a transported module alone has value $-1$ on this
word.  Multiply its field matrix by $\zeta$, with
$\zeta^f=-1$ and $\zeta^{4\delta f}=1$.
The corrected transported module kills $R\mathsf t^f$.
Moreover $\zeta^{2\delta f}=1$, so \eqref{u-folded_order_four_two_colour_source-eq-18} is unchanged.
This is an explicit field-period normalization of the
original second source, not an auxiliary source character.
\end{proof}

\paragraph{All odd source tags and their actual simultaneous actions.}
Let $\xi=\prod_i\xi_i$ be an odd-order central toral
character.  It is trivial on every minus element in
\eqref{u-folded_order_four_two_colour_source-eq-8}--\eqref{u-folded_order_four_two_colour_source-eq-9}, so $\lambda\xi$ is an actual source to which
the extension construction below applies.  For membership
in the same central-defect source block retain only
$\ell$-primary twists; more generally the $\ell'$ part
must be trivial on the actual source.  A nontrivial
$\ell'$ twist would change its unique canonical
$Q_\ell$-killing character and hence its source block.
With the convention that
$r_i$ acts on rational torus points by $q^{-1}$, its tag
actions and the field action are
\begin{equation}
 r_i:\xi_i\mapsto\xi_i^{q^{-1}},\quad
 b_i:\xi_i\mapsto\xi_i^{-1},\quad
 \mathsf t:\xi_i\mapsto\xi_i^p,
 \quad\pi:(\xi_i)_i\mapsto(\xi_{\pi^{-1}i})_i.            \label{u-folded_order_four_two_colour_source-eq-21}
\end{equation}
All simultaneous corrections use these actions; separate
invariance of a rotation and a field is not assumed.
On this retained block family the $\ell'$-part \eqref{u-folded_order_four_two_colour_source-eq-6} still
forces the two Young colours.  Within each colour, a
nonzero $\ell$-power tag, including a nonprimitive one,
has free orbit of length $2\delta$ under
$\langle q,-1\rangle$, since its order-$\ell$ part
already has that orbit length.  This orbit-length
assertion is not made for a general odd-order tag.
After choosing one representative in each such orbit,
the inertia is the zero-tag wreath group times symmetric
groups on repeated nonzero tags, with restoring rotations
inserted before those place permutations.

For a combined frame--field stabilizer $Y_\xi$, define
the toral line on $B Y_\xi$ by
\begin{equation}
                 \widehat\xi(by)=\xi(b),\qquad y\in Y_\xi. \label{u-folded_order_four_two_colour_source-eq-22}
\end{equation}
This is well-defined: its intersection with $B$ consists
only of the core Tits loops and torus minus elements
from \eqref{u-folded_order_four_two_colour_source-eq-13}, and $\xi$ is trivial there.  Invariance under
the combined $Y_\xi$ proves multiplicativity, even if
the individual factors in a restoring word do not fix
$\xi$.  It kills $R\mathsf t^f$ and therefore descends to
the finite field upper.  Tensor \eqref{u-folded_order_four_two_colour_source-eq-22} with \eqref{u-folded_order_four_two_colour_source-eq-20} and induce
the full Lang orbit.  This gives actual extensions on
all tagged source inertias with the same field word.

\paragraph{Full centre and natural graph scope.}
On the moving group put $C_\beta=\prod_j z_{\beta,j}$ and
$C_\alpha=\prod_j z_{\alpha,j}$.  Choose the usual volume
$\omega_A$ using sum roots on all coordinate pairs.
In the original, untransported two-colour coordinates,
\begin{equation}
 C_\beta=k^{\eta}\omega_A,
 \quad\eta=w_A+\frac{1-\nu}{2}w_O\pmod2,
 \quad C_\alpha C_\beta=k^w,
 \quad\lambda_A(C_\beta)=1.                              \label{u-folded_order_four_two_colour_source-eq-23}
\end{equation}
Each difference root changes the lift of the plane
volume by $k$; there are $\delta w_A$ such quarter
roots and $\delta w_O$ additional ones when $\nu=-1$.
This proves \eqref{u-folded_order_four_two_colour_source-eq-23}, including its actual orientation.
For $r=0$ the effective regular diagonal group is $V_4$;
the ordinary source stabilizer is precisely the order-two
line $\langle[C_\beta]\rangle$.  A toral Lang lift of
$C_\beta$ centralizes $L$, while the vector tag supplies
the missing odd exceptional flip.  A regular source
therefore has two ordinary constituents, even when all
odd tag slots are nonzero.

For $r>0$, $\omega_G=\omega_A\omega_R$ in the shared Spin
product, and
\begin{equation}
              \lambda(\omega_G)=(-1)^\eta\rho(\omega_R),
 \qquad\lambda(k)=-1.                                   \label{u-folded_order_four_two_colour_source-eq-24}
\end{equation}
For $r\ge2$ one can record all actual diagonal tags by
$D_A=\Z(G_A)/(F-1)\Z(G_A)$ and
$D_R=\Z(G_R)/(F-1)\Z(G_R)$, with half-volume bits $h_A,h_R$.
The actual ambient diagonal group is
\begin{equation}
 \Delta_G=\ker(h_A+h_R)/\langle([k_A],[k_R])\rangle.       \label{u-folded_order_four_two_colour_source-eq-25}
\end{equation}
The moving source stabilizer is $\langle[C_\beta]\rangle$,
with half bit one and excluding $[k_A]$.  If $H_R\le D_R$
is the actual residual character stabilizer, the combined
stabilizer consists of
$([C_\beta]^{h_R(x)},x)$, $x\in H_R$, modulo the common
vector pair.  It is isomorphic to $H_R$; the source orbit
has size $|D_R:H_R|$.  No assumption on the size of $H_R$
is made.  For $r=1$ the residual torus has connected
centre; its toral Lang lifts centralize the source, so
the source is fixed by the whole actual ambient diagonal
group.  The finite-centre formula \eqref{u-folded_order_four_two_colour_source-eq-25} is not applied to
that connected torus.

The rational signs in \eqref{u-folded_order_four_two_colour_source-eq-1} satisfy
\begin{equation}
                 \epsilon_G=\eta_O(-\nu)^k.              \label{u-folded_order_four_two_colour_source-eq-26}
\end{equation}
In odd rank, the centre is $C_4$ exactly when
$\epsilon_G\equiv q\pmod4$, equivalently $\eta_O=-1$ in
this family.  Thus the literal split $D_m(q^2)$ row has
centre $C_2$ in odd rank; its $C_4$ companion is the
folded ${}^2D_m(q^2)$ row.  No residual forces even $n$.

In split even rank, a natural graph sends a volume to
its product with $k$, while all odd fields fix the
rational $V_4$ centre.  Hence no graph--field element
fixes this faithful-vector source.  In odd rank with
$C_4$ centre the allowed mixed action is instead exactly
\begin{equation}
          \gamma^gF_p^j\text{ can stabilize the source only if }
                         (-1)^g p^j\equiv1\pmod4.         \label{u-folded_order_four_two_colour_source-eq-27}
\end{equation}
Pure graph is excluded, but mixed graph--field can remain.
Its projection is cyclic; in twisted type the whole
graph--field group is already cyclic of order dividing
$2f$.  When $r>0$ a natural graph can be supported on
the residual zero-weight space, and acts trivially on
the moving packets.  The moving module then sees the
actual field exponent in \eqref{u-folded_order_four_two_colour_source-eq-21}, not an extra quarter graph.

\paragraph{The extra rank-four graph is a different transposition.}
The present two-colour family has a rank-four boundary only
at $\delta=w_O=w_A=1$, $r=0$.  A nontrivial $V_4$ central
character excludes triality of order three, also after a
field twist, but its diagram stabilizer can be a different
transposition from the excluded natural vector graph.
This extra upper is handled by the actual transport in
\eqref{u-folded_positive_two_cycle_coverage_audit-eq-4a}.
For $\nu=1$ take its $\tau_3^2$, and for $\nu=-1$ take
$\tau_3$.  Their literal source root images are
\begin{equation}
\begin{array}{c|c|c}
 &\text{core roots}&\text{perpendicular roots}\\\hline
 \nu=1&\{e_3+e_4,e_3-e_4\}&\{e_1+e_2,e_1-e_2\}\\
 \nu=-1&\{e_1+e_2,e_1-e_2\}&\{e_3-e_4,e_3+e_4\}.
\end{array}                                                       \label{u-folded_order_four_two_colour_source-eq-27a}
\end{equation}
The two core exceptional labels are identical, whereas the
two torus labels remain quadratic and trivial.  The new
vector kernel is the transported core product and has
scalar $\kappa^2=1$.  Thus the corresponding natural graph,
supported on the zero-weight $D_2$ core, has the genuine
tensor-place operator interchanging its two rank-one modules.
Use identical rank-one field and Lang matrices; it commutes
with their tensor field operator.  It also commutes with
the colour-preserving torus frame.  In the Tits model the
transported defining element is the product of the two
core $n$'s when $\nu=1$, and the product of the two toral
$n$'s when $\nu=-1$, with the transported root orientations.
With coherent orientations the graph fixes these products;
changing a transported orientation can introduce the new
vector kernel in this equality.  Its matrix is one, as
are the actual Pin square and field commutator below.
Thus the module preserves the actual defining field word
also with those retained central discrepancies.

Equivalently use the same actual two-factor source module
from Section~\ref{construction-rank_four_two_factor_bridge}.  Its coupled
Pin square and graph--field commutator have the new vector
scalar one, rather than being discarded as abstract
automorphism relations.  Pull this genuine module and
its literal field word back by \eqref{u-folded_order_four_two_colour_source-eq-27a}, then use the strict
induction \eqref{u-folded_order_four_two_colour_source-eq-30}.  This supplies the extra rank-four
transposition; the field-only statement preceding \eqref{u-folded_order_four_two_colour_source-eq-27}
was a statement about the natural vector graph and does
not silently cover all three $D_4$ transpositions.

\paragraph{Residual modules and the actual mixed period.}
Choose the actual residual good origin, with pure
companion stabilizer and genuine extension to that
stabilizer.  For residual rank at least four this is the
published $A(\infty)$ result of Sp\"ath II; the $D_3$ and
$D_2$ residuals use their actual type-$A$ and rank-one
good-origin inputs, and a residual torus uses its linear
character.  These are assumptions about the original
residual character; uniqueness of an abstract unipotent
core is not a substitute.  Equations \eqref{u-folded_order_four_two_colour_source-eq-24}--\eqref{u-folded_order_four_two_colour_source-eq-27} retain
the actual graph--field inertia, including its $C_4$ case.

Let $u$ be an actual generator of a cyclic companion
inertia fixing the chosen inducing pair
$\lambda_A\cdot\rho$.  Write its literal period as
\begin{equation}
 u^a=n_Ag_R,\qquad n_A\in(N_A)_{\lambda_A},\quad g_R\in G_R.
                                                               \label{u-folded_order_four_two_colour_source-eq-28}
\end{equation}
Its factorization is ambiguous only by $(k_A,k_R)$.
Moving frame--field intertwiners from \eqref{u-folded_order_four_two_colour_source-eq-20}, \eqref{u-folded_order_four_two_colour_source-eq-22}, and
the actual residual intertwiner give
\begin{equation}
 T_A^a=b_A\Lambda_A(n_A),\qquad T_R^a=b_R\rho(g_R).        \label{u-folded_order_four_two_colour_source-eq-29}
\end{equation}
Because $u$ commutes with its own period, it fixes the
two factors in \eqref{u-folded_order_four_two_colour_source-eq-28} separately or changes both by their
vector kernels.  The latter is impossible: each matrix
$T_i$ commutes with its own $a$th power, whereas its
intertwining equation would negate the right-hand matrix
in \eqref{u-folded_order_four_two_colour_source-eq-29}, since both vector values are $-1$.
Normalize $b_A$ and $b_R$ individually to one.  The tensor now satisfies the
literal period \eqref{u-folded_order_four_two_colour_source-eq-28}, kills $(k_A,k_R)$ and preserves every
frame relation.  Its operators have finite order because
their individually normalized $a$th powers are finite-group matrices.
Induce the additional common Lang coset, which moves
$\lambda_A$; together with the internal even Lang fibre
this is precisely the full $C_2^w$ of \eqref{u-folded_order_four_two_colour_source-eq-11}.
This constructs the actual residual two-colour source
extension, with no auxiliary residual or moving character.
It does not impose independent pure field and graph
periods on a mixed lift.

\begin{proposition}[Strict induction to the full uncoloured normalizer]\label{result-folded_order_four_two_colour_source-0e301d8dda}
Let $I=(N_c)_{\lambda\xi}$ and let $\Lambda(\lambda\xi)$
be the actual extension just constructed.  Every local
character above that source is
\begin{equation}
 \operatorname{Ind}_{I}^{N}
                (\Lambda(\lambda\xi)\,\zeta),
 \qquad \zeta\in\Irr(I/L^F).                             \label{u-folded_order_four_two_colour_source-eq-30}
\end{equation}
This induction is irreducible, retains every relative
label and the original source, and respects actual
colour permutations, odd-tag restorations, field words,
and tensoring by linear characters.
The defect permutation part is a Sylow $\ell$ subgroup
of $\mathfrak S_{w_O}\times\mathfrak S_{w_A}$, not of
$\mathfrak S_w$ merely because $N$ has the larger wreath group.
\end{proposition}
\begin{proof}
$L^F\lhd N$ and \eqref{u-folded_order_four_two_colour_source-eq-15}, \eqref{u-folded_order_four_two_colour_source-eq-21} give exactly its character
inertia $I$.  Clifford theory proves \eqref{u-folded_order_four_two_colour_source-eq-30} and exhausts
all its relative labels.  At block level, Fong--Reynolds
first identifies the $N$-block over the orbit of $c$ with
its covering block in the actual inertia $N_c$; no
colour-mixing element is put into that covering inertia.
There is only one covering block of $N_c$ over $c$:
$Q_\ell$ is normal in $N_c$ and central in $L^F$, and
$\C_{N_c}(Q_\ell)=L^F$.  Every covering block has nonzero
Brauer image at $Q_\ell$, supported on the one idempotent
$c$ of this centralizer.  Distinct such block images would
be orthogonal, which is impossible for two copies of $c$.
Its defect therefore has quotient a full Sylow $\ell$
subgroup of $N_c/L^F$, while $c$ has defect $Q_\ell$.

For a genuine source module $V$, the induced module
$\mathcal ON\otimes_{\mathcal OI}V$ has its literal coset
grading.  Each grade is the corresponding conjugate
source on $L^F$.  An actual normalizer--field companion
acts by transporting those grades and the given genuine
source operators.  Multiplication of companions uses
the same actual crossed cocycles and the periods
\eqref{u-folded_order_four_two_colour_source-eq-18}--\eqref{u-folded_order_four_two_colour_source-eq-22}, \eqref{u-folded_order_four_two_colour_source-eq-28}, so it is a genuine action.
For every permitted linear character $\alpha$ the
explicit isomorphism
\[
 g\otimes v\longmapsto\alpha(g)g\otimes v
\]
identifies induction of $V\otimes\alpha|_I$ with
$(\mathcal ON\otimes_{\mathcal OI}V)\otimes\alpha$.
Thus induction preserves an already specified full
linear decoration; no new independent extension map
or ratio normalization is introduced by \eqref{u-folded_order_four_two_colour_source-eq-30}.
The permutation defect is calculated in the source
block inertia \eqref{u-folded_order_four_two_colour_source-eq-15}, giving the asserted Young subgroup.
\end{proof}

\paragraph{Domain of the construction.}
Equations \eqref{u-folded_order_four_two_colour_source-eq-3}--\eqref{u-folded_order_four_two_colour_source-eq-30} provide the actual ordinary source
cover, canonical colour and centre labels, full Lang
induction, source normalizer extension, odd-tag actions,
and strict Clifford induction to the larger local
normalizer.  They correct the false containment of the
full normalizer in separate orthogonal and quarter
moving factors.  A regular connected-centre extension
map must use this same source module and its specified
linear decorations; \eqref{u-folded_order_four_two_colour_source-eq-30} preserves such decorations but
does not produce that regular map by itself.  The global
regular map, all intermediate covering-block equations,
and their ambient $\ge_b$ assembly remain separate inputs.
No full iAM assertion is inferred only from this source
construction.

\endgroup

\subsection{The characteristic odd base}\label{construction-folded_order_four_certificate_mechanism}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi

\paragraph{Hypotheses.}
The following certificate is used for the two-colour paired
domain. The source modules and their regular extension map are
constructed in
Section~\ref{construction-folded_order_four_two_colour_source};
the block comparison is completed in
Section~\ref{construction-folded_order_four_two_colour_block_assembly}.
Let $\delta$ be odd, $q_0=q^\delta$, and
\[
 d=\operatorname{ord}_\ell(q)\in\{\delta,2\delta\},\qquad
 \nu=\begin{cases}1&d=\delta,\\-1&d=2\delta,\end{cases}
 \qquad q\equiv\nu\pmod4.
\]
The canonical folded order-four connected dual centralizer is
$D_m^\eta(q^2)GL_k^{-\nu}(q)$, with
\[
 m=r+\delta w_O,\qquad k=k_0+2\delta w_A,
 \qquad R=2r+k_0,
 \qquad w_O,w_A>0.
\]
The orthogonal and quarter-turn moving colours have perpendicular
characters quadratic and trivial, respectively. Their actual
finite cores are $SL_2(q_0)$, with minus scalar $-1$.
Both perpendicular minus scalars are $1$.
The residual character $\rho_R$ is the actual central-defect
source on the zero-weight $D_R$ scope. Here its odd defect
is zero. $R=1$ means a torus; only its distinguished scalar
subcentre, rather than its whole connected centre, is used
in scalar gluing.

Write $v=w_O+w_A$, $L=\C_G(Q)$ and $N=\N_G(Q)$, where
$Q=\Z(\mathbf L)^F_\ell$. The group $N$ may permute colours;
its source inertia $N_c$ preserves them. Neither $N$ nor its
regular cover is assumed contained in the colour product group.

\begin{lemma}[The characteristic odd base]\label{result-folded_order_four_certificate_mechanism-566575d0f1}
For the prescribed block the defect group is
\[
 D_B=Q\rtimes P,\qquad
 P\in\operatorname{Syl}_\ell(S_{w_O}\times S_{w_A}),
 \qquad Q\simeq(C_{(q_0-\nu)_\ell})^{v}.
\]
It has unique maximal abelian normal subgroup $Q$.
The full source centralizer and normalizer have
\[
 [\mathbf L,\mathbf L]=D_R A_1^{\delta v},\qquad
 N/L=C_{2\delta}\wr S_v.
\]
Thus $\N_G(D_B)\leq N<G$.
\end{lemma}
\begin{proof}
The original orthogonal and general-linear packet defect
construction retains full cyclic coordinates. Its relative
cyclic signs have order dividing $2\delta$, prime to $\ell$;
only the displayed colour permutations contribute odd defect.
Central two-isogenies impose no odd relation on the base.
If an abelian normal subgroup contains an element with
permutation image $s\ne1$, its commutators with $Q$ imply
$(s-1)^2Q=0$. On a cycle of length at least $\ell$ a coordinate
gives three different positions with coefficients $1,-2,1$.
The resulting vector is nonzero at every odd prime, a
contradiction. Hence every such subgroup lies in $Q$.

The primitive weights $\{\pm q^a:0\leq a<\delta\}$ have
exact signed orbit length $2\delta$ modulo $\ell$.
Each has multiplicity two in both moving colours, and different
base coordinates are independent. Exactly the paired roots
vanish, together with the residual zero-weight roots. This
gives the asserted centralizer and its wreath normalizer.
It also explains why the full normalizer mixes colours.
The noncentral source torus gives properness.
\end{proof}

\begin{lemma}[Uniform Lang solutions centralize the defect]\label{result-folded_order_four_certificate_mechanism-963c0da3ab}
Every shared vector Lang tag needed in the rational colour
product can be represented by an element centralizing $D_B$.
Thus a normal-subgroup covering-block lift can use its required
defect Frattini equation, rather than a $Q$-only equation.
\end{lemma}
\begin{proof}
Every orbit of $P$ on either colour has odd cardinality.
Choose identical moving factor toral Lang solutions in
corresponding positions of one such orbit. Their vector
boundaries multiply to the vector involution because both
that cardinality and $\delta$ are odd. The solution is
fixed by the literal packet permutations, so it centralizes
$Q\rtimes P$. Pair it with the corresponding solution
in another moving colour or the residual factor, as the
shared kernel requires. These solutions generate the whole
even-vector common fibre. The packet permutation lifts have
an honest section on the $4\delta$-dimensional blocks;
the toral representatives commute with these lifts.
Block-inertia companions are corrected by ordinary block
Frattini inside the base product. This proves the required
whole-defect Frattini equation in the actual upper group.
\end{proof}

\begin{lemma}[All-nonzero tags leave only Young permutations]\label{result-folded_order_four_certificate_mechanism-f5f64be9a4}
Put a nonidentity order-$\ell$ label on every coordinate,
the same primitive signed $q$-orbit within each colour.
The source relative inertia on these tags is
\begin{equation}
                        S_{w_O}\times S_{w_A}.             \label{u-folded_order_four_certificate_mechanism-eq-1}
\end{equation}
The regular source has the same relative group. The
canonical relative label $1$ has height zero locally.
\end{lemma}
\begin{proof}
The canonical quadratic and trivial perpendicular labels
distinguish the two colours at their $\ell'$ parts.
An odd tag cannot absorb their difference. Thus colour
permutations outside the displayed Young subgroup do not
stabilize the retained source.
Within a colour, no nonidentity signed cyclic rotation
fixes a primitive odd tag: $q$ has exact signed orbit
length $2\delta$. The remaining stabilizers are exactly
permutations of identical packets. Their literal lifts
centralize the covering semisimple packet and retain the
source extension, so no regular/lower parity index remains
in \eqref{u-folded_order_four_certificate_mechanism-eq-1}. This is a calculation for these certificate tags;
zero tags can have larger and different relative groups.

The genuine canonical and twisted source modules have
already been constructed in
Propositions~\ref{result-folded_order_four_two_colour_source-9842663d52}
and \ref{result-folded_order_four_two_colour_source-0e301d8dda}.
The independent full-coordinate defect is that of
Lemma~\ref{result-folded_order_four_certificate_mechanism-566575d0f1}.
Apply the height calculation in
Lemma~\ref{lem:central-source-height-filter} with $I=N_c$.
The nonzero tag inertia still contains a full Sylow
$\ell$-subgroup of $N_c/L$, since only the cyclic frames of
$\ell'$ order have been removed. Thus its relative label $1$
has height zero. Induction to the full colour-mixing $N$
contributes $|N:N_c|_\ell=(v!/(w_O!w_A!))_\ell$.
The canonical central-defect source degree has
$\ell$-part $|L:Q|_\ell$, unchanged by an odd linear twist.
All additional cyclic frame indices have $\ell'$ order.
The induced local certificate therefore has degree valuation
\[
 \psi(1)_\ell
   =\left(\frac{v!}{w_O!w_A!}\right)_\ell |L:Q|_\ell
   =|N:D_B|_\ell,
\]
as required for height zero. Using a Sylow subgroup of
$S_v$ in place of the Young subgroup would give a wrong
defect and a wrong height.
\end{proof}

\paragraph{The diagonal stabilizer.}
The pure moving source stabilizers are the half-volume
lines $H_i=\langle c_{\beta,i}\rangle$ in their $C_2^2$
diagonal groups; their vector classes are outside $H_i$.
If $R>0$, let $D_R$ be the scalar-centre coinvariant group
and $H_R$ the actual stabilizer of $\rho_R$.
In the three-factor scalar fibre, impose equal half bits
and quotient by the even-vector kernel. The resulting
source inertia is
\begin{equation}
 H_\lambda=
 \left\{(c_{\beta,O}^{h_R(x)},
          c_{\beta,A}^{h_R(x)},x)
             \pmod{K_0}:x\in H_R\right\}\simeq H_R.      \label{u-folded_order_four_certificate_mechanism-eq-2}
\end{equation}
The source orbit has size $|D_R:H_R|$.
If $R=0$, the two-factor formula instead gives the
order-two diagonal source line
$\langle(c_{\beta,O},c_{\beta,A})\rangle$ modulo
the common vector kernel. These are source stabilizers,
not asserted stabilizers for arbitrary relative characters.

\begin{proposition}[Permutation certificate: precise conditional statement]\label{result-folded_order_four_certificate_mechanism-9ff2a7aee5}
Suppose the actual canonical source modules prove the
inertia description \eqref{u-folded_order_four_certificate_mechanism-eq-2}, source-block nonfusion gives
$H_\lambda=J_b$ on the chosen normalizer block, and the
regular global/local map has strict covariance for every
character of the full regular quotient. Then the
all-nonzero relative label $1$ has local character inertia
$J_b$ and the matched global character has inertia $J_B$.
In particular the global block has an extension certificate
to its full regular block stabilizer.
\end{proposition}
\begin{proof}
Represent a source-inertia tag by uniform perpendicular
toral Lang solutions on both moving colours, and a
residual source-restorer. The first solutions commute
with all Young permutations. Indeed, for each geometric
orbit position they are scalar on the relevant
positive-weight eigenspace. The inverse image of its
general-linear centralizer in Spin is the connected
determinant-square cover. Its commutator with the scalar
torus is central of order two and constant on that
connected group, hence trivial. This verifies commutation
of the actual Spin lifts, not just the orthogonal matrices.
The residual source-restorer acts on the residual module
and commutes with those permutations. Toral common Lang
representatives can be chosen commuting with these
uniform solutions; induction across the whole common
fibre retains that commutation.

Consequently the canonical extension on the relative
group \eqref{u-folded_order_four_certificate_mechanism-eq-1}, with relative label $1$, is fixed by every
tag in $H_\lambda$. Inducing from colour/source inertia
to $N$ preserves this fixed character. Its inertia cannot
exceed its block inertia $J_b$, proving equality.

For multiplicity-free regular restriction, the subgroup
of quotient-linear selftwists is the annihilator of the
ordinary constituent inertia. Strict covariance of the
regular map identifies these selftwist subgroups exactly.
It therefore identifies the two character-inertia
subgroups, rather than just their cardinalities.
Source/Brauer-pair transport identifies $J_b$ and $J_B$.
The matched global character thus has regular inertia
equal to its block stabilizer. Regular maximal
extendibility gives its claimed extension. Height zero
globally follows from the connected-centre generic
degree identity and the already proved local valuation.
\end{proof}

\paragraph{Conditions for the application.}
This mechanism still requires the independent two-colour
source construction with every finite field word, the
source-block nonfusion argument on the whole colour
orbit, and the regular extension map on that same
embedding. An arbitrary equivariant map, a map only
for trivial relative labels, or an orbit-size equality
does not meet these hypotheses. The certificate lemma
does not replace the all-relative local good-origin
proof. Once these inputs are verified, the usual
inertia-first covering-block argument and then
\cite[Lemma~2.2]{Ruh20} supply the intermediate block
equations; they are not claimed here before the inputs.

\endgroup

\subsection{Actual defect and the two different normalizers}\label{construction-folded_order_four_two_colour_block_assembly}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi
\ifcsname Br\endcsname
\renewcommand{\Br}{\operatorname{Br}}
\else
\newcommand{\Br}{\operatorname{Br}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi

\paragraph{Hypotheses and inputs.}
Let $G=\Spin_{2n}^{\epsilon_G}(q)$, $q$ odd, $n\ge5$,
and $\ell\ne p$ odd. Put $d=\operatorname{ord}_\ell(q)$.
Here $d=\delta$ or $2\delta$, $\delta$ odd, and $\nu=1$
or $-1$, respectively. Assume $q\equiv\nu\pmod4$.
The connected dual row and retained source are those of
Section~\ref{construction-folded_order_four_two_colour_source}:
\[
 \begin{gathered}
 D_m^{\eta_O}(q^2)GL_k^{-\nu}(q),\qquad
 m=r_O+\delta w_O,\quad k=r_A+2\delta w_A,
 \quad w_O,w_A>0,\\
 R=2r_O+r_A=n-2\delta(w_O+w_A).
 \end{gathered}
\]
Keep the residual core $\rho_R$ and its actual rational form.
Section~\ref{construction-folded_order_four_two_colour_source}
constructs the algebraic kernel, finite Lang fibre, ordinary
colour inertia, actual field words and simultaneous odd-tag
extensions, including the second parity field normalization.
The block relation is established below using these source
modules and the separate pure-factor block inputs.

The full pure orthogonal paired block input is
Section~\ref{construction-folded_positive_pure_block_assembly}, using
Section~\ref{construction-folded_rank_one_block_upgrade} in moving rank two
and the exact triality source transport in moving rank four.
The pure quarter paired block input, on the actual
anti-rational sign $-\nu$, is the full block upgrade in
Section~\ref{construction-folded_order_four_one_colour_central_gluing},
retaining the regular BR domain of
Section~\ref{construction-paired_moving_bridge_domain}.
Both maps keep their canonical generic labels and all
quotient-linear characters. The residual defect-zero
block uses identity. No unproved whole type-$A$ iAM
statement at three is used for that residual identity.
Natural factor automorphisms inherited from the ambient
orthogonal decomposition preserve the vector kernel;
the separate rank-four inputs are used with that actual
upper action and its transported field words.

Put
\[
 Q=\Z(\mathbf L)^F_\ell,\quad L=\C_G(Q),\quad
 N=\N_G(Q),\quad c=\bl_L(\lambda),\quad
 B=b_G(\mathbf L,\lambda),
 \quad N_c=N_\lambda.
\]
Use a single connected-centre regular embedding throughout.
Its groups and blocks are denoted by tildes. The regular
central odd torus is adjoined to $Q$ and every defect.
The case $n=4$ has its independently established finite triality
assembly and is not covered by the cyclic-companion argument
of this construction.

\begin{lemma}[Actual defect and the two different normalizers]\label{result-folded_order_four_two_colour_block_assembly-375ad6681d}
Write $v=w_O+w_A$ and $q_0=q^\delta$. Then
\[
 D_B=Q\rtimes P,\qquad
 Q=(C_{(q_0-\nu)_\ell})^v,
 \quad P\in\operatorname{Syl}_\ell(S_{w_O}\times S_{w_A}),
\]
and $Q$ is the unique maximal abelian normal subgroup of
$D_B$. The actual quotients are
\begin{equation}
 N/L=C_{2\delta}\wr S_v,
 \qquad N_c/L=(C_{2\delta}\wr S_{w_O})
                    \times(C_{2\delta}\wr S_{w_A}).       \label{u-folded_order_four_two_colour_block_assembly-eq-1}
\end{equation}
In particular $\N_G(D_B)\le N<G$.
\end{lemma}
\begin{proof}
Use the full-coordinate defect construction of the original
folded orthogonal and general-linear sources. Its cyclic
frames have $\ell'$ order. The central two-isogenies impose
no odd determinant relation.
Proposition~\ref{result-folded_order_four_two_colour_source-d6f3c4bb6d}
proves \eqref{u-folded_order_four_two_colour_block_assembly-eq-1}
on the primitive weights and canonical quadratic/trivial
perpendicular labels. The full-coordinate
$(s-1)^2$ argument in
Section~\ref{construction-folded_order_four_certificate_mechanism} proves
characteristicity, including at three. Its root calculation
gives $[\mathbf L,\mathbf L]=D_R A_1^{\delta v}$ and
properness. This uses the uncoloured $N$ for the iAM local
subgroup and the coloured inertia for its block defect;
neither group is replaced by the other.
\end{proof}

\begin{lemma}[Exact source/block diagonal nonfusion]\label{result-folded_order_four_two_colour_block_assembly-c99f85e225}
Let $\Delta$ be the effective regular diagonal group and
$H_\lambda$ its source stabilizer. Then
\begin{equation}
                         J_B=J_b=H_\lambda,              \label{u-folded_order_four_two_colour_block_assembly-eq-2}
\end{equation}
where $b$ is the unique normalizer block above the $N$-orbit
of $c$. For $R=0$, $H_\lambda$ is the half-volume line
of order two in $C_2^2$. For $R>0$ it is the graph of the
actual residual stabilizer $H_R$ in the scalar-centre fibre,
as in \eqref{u-folded_order_four_two_colour_source-eq-25}; it is isomorphic
to $H_R$. For $R=1$ use its distinguished scalar $\mu_4$.
\end{lemma}
\begin{proof}
A regular diagonal is represented by toral Lang solutions
centralizing $Q$. All its source conjugates have the same
quadratic/trivial $\ell'$ restrictions on the connected
perpendicular tori. Therefore any $n\in N$ fusing two
of these conjugates must preserve the two colours.
The moving frame in $N_c$ fixes each exceptional parity
source, as its genuine source extension proves. Its action
on the residual factor is inner: each moving weight has
even multiplicity, so its moving isometry normalizer has
determinant one; an odd residual isometry cannot be paired
with it inside the ambient special orthogonal group.
It cannot restore a distinct residual diagonal origin.
The intersection of an $N$ source orbit with the diagonal
source orbit is consequently a singleton.

The canonical central-defect source pair $(Q,c)$ extends
to the maximal $B$-Brauer pair with the defect in the
preceding lemma, by Enguehard's source and defect construction.
The same holds for its diagonal conjugates. If $B=B^a$,
conjugate their maximal Brauer pairs. Characteristicity
of $Q$ forces the conjugator to normalize $Q$, so it
belongs to $N$ and fuses $c,c^a$. Nonfusion forces
$\lambda=\lambda^a$. The reverse implication is canonical
source/Brauer-pair transport. This proves $J_B=H_\lambda$.
Normalizer covering uniqueness and Fong--Reynolds give the
same equivalence for $b$, proving \eqref{u-folded_order_four_two_colour_block_assembly-eq-2}.
The displayed stabilizers are the scalar-fibre calculations
in \eqref{u-folded_order_four_two_colour_source-eq-25};
they are the stabilizers of the prescribed source, rather
than of an arbitrary local relative character.
\end{proof}

\begin{lemma}[Full local good origins through the colour product]\label{result-folded_order_four_two_colour_block_assembly-f527871c2e}
Every height-zero local character over the prescribed source
has a good regular-diagonal origin with split actual
diagonal--companion stabilizer and a genuine extension to
its normalizer--companion inertia. Every retained ordinary
relative label is included in the local parameter map.
\end{lemma}
\begin{proof}
Let $G_O,G_A$ be the two pure paired moving Spin factors.
When present, include the residual $G_R$. Their product
maps to $G_0$ with kernel
\begin{equation}
 K_0=\{(k_i^{u_i})_i:\ \sum_i u_i=0\};
 \qquad K_0\cap G_i=1.                                  \label{u-folded_order_four_two_colour_block_assembly-eq-3}
\end{equation}
The rational connected colour product $J$ has
$J/G_0=H^1(F,K_0)$, of order two or four.
Apply the two pure-factor full block maps and residual
identity on this literal product. All kernel scalars are
one since each factor vector value is $-1$.
Product and wreath block triples apply to the lifted actual
factor action; the butterfly theorem retains the whole
centralizer. Centralizing the quotient centralizes every
injectively embedded factor, since \eqref{u-folded_order_four_two_colour_block_assembly-eq-3} intersects each
factor trivially. At every intermediate upper group $U$,
\[
 \mathcal OUe_{K_0}\simeq\mathcal O(U/K_0),\qquad
 \Br_D(e_{K_0})=e_{\C_{K_0}(D)},
\]
and the coprime-kernel centralizer equality makes Brauer
maps commute with these corners. Thus all intermediate
block equations survive the central quotient.

Every nontrivial common Lang coset flips the parity of
at least one moving block. Those vector actions are free
on both the moving source and the moving block orbit.
With a residual, the even-vector kernel is parameterized
by its two moving bits; hence this assertion does not
assume freeness on the residual character. Product-pair
inertia is exactly the base product. Induction across
the common fibre is unique and irreducible, globally
and locally. Use the full normal-subgroup covering-block
construction and Fong--Reynolds there. Its exact Frattini
equation is available for the whole defect: uniform toral
Lang solutions on an odd Sylow permutation orbit centralize
$Q\rtimes P$, as proved in the certificate mechanism note;
ordinary block Frattini corrects all other inertia companions.
The resulting local group inside $J$ is precisely $N_c$.
No containment of the full uncoloured $N$ in $J$ is claimed.

The factor good transversals are stable under the actual
companions. For $n\ge5$, the faithful vector character has
cyclic graph--field inertia acting trivially on the actual
scalar tag groups. In even split rank, fields fix the
$V_4$ tags and every natural graph--field word is excluded
by the faithful vector value. In the centre-two cases the scalar quotient is $C_2$,
so its companion action is trivial. The ordinary twisted
graph--field group is already cyclic. In odd rank with
$C_4$ centre the allowed words satisfy
$(-1)^g p^j\equiv1\pmod4$, and hence act trivially
on the order-four scalar tags; this is the central-inertia
calculation in
Section~\ref{construction-folded_order_four_one_colour_central_gluing}.
If a graph occurs and the residual scope is nonempty,
choose its supported representative there. When $R=0$,
the ambient rank is even and split, so only fields return;
use the actual moving frame--field operators
\eqref{u-folded_order_four_two_colour_source-eq-20}
and \eqref{u-folded_order_four_two_colour_source-eq-22},
with their transported defining word. More generally,
every restoring frame correction is an inner normalizer
operation and has trivial action on the scalar tag quotient.
These statements apply to every retained odd tag; they do
not require that a field and its restoring frame separately
fix that tag. Consequently all allowed diagonal translates
of the selected factor good origins remain good.
Here is the splitting argument on the actual common fibre.
If a diagonal--companion word fixes an induced character,
it sends its product pair to a shared-vector translate.
Correct by that common tag. The split stabilizer of each
chosen factor origin then forces its pure companion part
separately to fix that origin. It therefore fixes the
induced origin, while the remaining diagonal part belongs
to its diagonal inertia. The corrections are elements
of the actual normalizer. This proves splitting for the
product origins and their free common-fibre induction;
the full block triples transfer these to good $N_c$
origins for every height-zero character.

Genuine periods use the same finite lift for two or
three factors. Correct a cyclic inertia generator $u$
to fix the product pair and write its literal power as
$u^h=\prod_{i=1}^j n_i$, with $j=2$ or $3$.
Choose factor intertwiners $T_i$ satisfying
$T_i^h=b_i\tau_i(n_i)$. Commutation of $u$ with
$u^h$ can change the $n_i$ only by an even-vector
pattern in $K_0$. A nonzero bit would negate that
factor's power matrix, since $\tau_i(k_i)=-1$;
this contradicts commutation of $T_i$ with its own
power. Every bit is therefore zero. Normalize each
$b_i$ to one and tensor. The tensor kills $K_0$
and satisfies the literal common power word. This
argument uses the actual inertias and genuine extensions
of all height-zero factor characters, not only the
canonical source or relative label one.
The product's defect has the product of the independently
known factor orders. Height zero in this product and in its
$\ell'$ common fibre is therefore equivalent to height zero
in each factor. On each central-defect factor the already
constructed source extension gives the exact criterion
\eqref{eq:central-source-height-filter}: the source-inertia
index is prime to $\ell$ and the relative degree is prime to
$\ell$. The trivial relative label is available on precisely
these contributing tags. This is the only height restriction
on the good-origin conclusion; it does not restrict the earlier
all-relative source-module construction.

Finally induce from the colour block inertia to $N$.
Fong--Reynolds preserves heights; its literal colour
coset grading transports the genuine companion action.
Any restoring companion preserving the chosen colour/source
can be corrected by an inner normalizer element into $N_c$:
the unchanged quadratic and trivial perpendicular
restrictions force the restorer to preserve colours.
No colour-mixing translation is introduced in this step.
Its quotient-linear twists are retained by the same
associated projective representations. Thus this induction
retains both splitting and genuine extension.
It does not lose ordinary relative labels: formula
\eqref{u-folded_order_four_two_colour_source-eq-30} includes every such label with its
actual odd-tag stabilizer and colour grading.
\end{proof}

\begin{lemma}[One strict regular extension map and one block map]\label{result-folded_order_four_two_colour_block_assembly-0708b24ade}
The actual source modules determine a single extension map
$\widetilde\Lambda$ on the regular retained-source family
with full $\Lin(\widetilde N/N)$ covariance and actual
companion covariance. The map
\begin{equation}
 I^{\widetilde G}_{(\widetilde L,\Sigma_t)}(\eta)
  \longmapsto
 \operatorname{Ind}_{\widetilde N_{\Sigma_t}}^{\widetilde N}
       (\widetilde\Lambda(\Sigma_t)\eta)                   \label{u-folded_order_four_two_colour_block_assembly-eq-4}
\end{equation}
is a height-zero bijection on the complete regular covering
block families, preserving central characters, all regular
quotient-linear characters and the induced block.
\end{lemma}
\begin{proof}
The scalar-centre toral Lang solutions realize every
regular diagonal in the actual source centralizer; hence
$\widetilde N=\widetilde L N$.
Regular restriction to $L$ is multiplicity free, giving
maximal extendibility $L\lhd\widetilde L$.
The genuine canonical two-colour source modules, their
simultaneous odd twists and the residual good-origin
transversal are a companion-stable diagonal transversal
on the full $N$-stable retained family. Include all
colour conjugates in that family; source nonfusion
prevents duplicate representatives of a diagonal orbit.
Apply Cabanes--Sp\"ath Proposition 2.3 with
\[
 X=\widetilde L,\quad A=\widetilde N,\quad
 \widehat A=\widetilde L\widehat N,
 \quad X_0=L,\quad A_0=N,
 \quad\widehat A_0=\widehat N.
\]
The product and intersection equations hold in the actual
finite field-word quotient. Its common-extension proof
retains the whole regular linear group, including quadratic
characters and arbitrary regular central values. Strict
colour induction transports this same map to the full
normalizer; no separate map is chosen after that induction.

The complete regular height-zero domain is
Section~\ref{sec:geometry}, on the
original folded $D$ and full general-linear Jordan root
datum. The additional regular central torus occurs on
both sides of its central cyclotomic equality.
The connected-centre ambient derived group is simple
type $D$, so Rossi Hypothesis 3.1, Theorem 3.2,
Corollary 3.3 and Lemmas 3.5--3.7 give \eqref{u-folded_order_four_two_colour_block_assembly-eq-4}, its exact
relative group, degrees, automorphism covariance and
all central-linear twists. These character statements
have no $\ell\ge5$ hypothesis. The actual group
$\widetilde N_{\Sigma_t}/\widetilde L$ is used for each
$t$; it is not replaced by a guessed coloured parity group.
The generic degree identity and the shared defect give
equal heights. Central regular odd defect cancels the
regular group-index valuation, while restriction indices
are two-primary.

The regular source block has central defect $\widetilde Q$.
Inside its inertia its idempotent is primitive and
$\widetilde Q$ is normal. Every covering block has
nonzero Brauer image supported on that single idempotent,
so orthogonality makes the covering block unique.
Fong--Reynolds then gives the unique block of the full
regular normalizer above that source orbit. Its maximal
pair is the one extending the actual source pair;
canonical source transport gives
$\widetilde b^{\widetilde G}=\widetilde B$.
All local labels in \eqref{u-folded_order_four_two_colour_block_assembly-eq-4} lie in this block. This proves
the claimed block map for each actual regular cover,
before restriction to ordinary constituents.
\end{proof}

\begin{lemma}[The exact extension certificate]\label{result-folded_order_four_two_colour_block_assembly-2f583ad5d2}
Every prescribed block $B$ in this family contains a
height-zero character extending to $\widetilde G_B$.
\end{lemma}
\begin{proof}
Use the all-nonzero primitive odd tags and relative label
$1$ in Section~\ref{construction-folded_order_four_certificate_mechanism}.
The ordinary and regular relative groups are exactly
$S_{w_O}\times S_{w_A}$. Uniform perpendicular Lang
restorers commute with their literal permutation Spin
lifts; residual restorers commute by disjoint even
scopes. Induction across the whole common fibre and
then the colour grading preserves this commutation.
Thus the local certificate has diagonal inertia
$H_\lambda=J_b$, by \eqref{u-folded_order_four_two_colour_block_assembly-eq-2}. Its local height formula uses
the Young defect, including the colour induction index.
Strict full linear covariance of \eqref{u-folded_order_four_two_colour_block_assembly-eq-4} identifies the
ordinary constituent inertia with that of the matched
global character. The latter is therefore $J_B$.
The generic degree identity gives height zero, and
regular maximal extendibility gives its extension to
$\widetilde G_B$.
This argument is confined to the certificate tags.
It does not assert component equality or constant
character inertia for arbitrary zero or repeated tags.
\end{proof}

\begin{proposition}[Every intermediate block equation and the strong relation]\label{result-folded_order_four_two_colour_block_assembly-53b62c7a23}
The map \eqref{u-folded_order_four_two_colour_block_assembly-eq-4}, restricted by matched good origins to the
specified blocks $B,b$, gives the full strong iAM
block-character-triple relation for this simultaneous
paired folded order-four family at every odd
nondefining prime in its stated scope.
\end{proposition}
\begin{proof}
The certificate makes every block of
$G\le U\le\widetilde G_B$ over $B$ invariant under
$\widetilde G_B$. Indeed quotient-linear twists are
transitive on covering blocks for the abelian quotient.
One covering block contains an extension of the
certificate; every covering block contains a linear
twist of an extension. That linear character extends
to the full abelian regular quotient, so Gallagher
makes each character and its block invariant.
A fixed regular block therefore covers at most one
such $U$ block over $B$.

For a matched Clifford pair, strict inertia matching gives
\[
 T=\widetilde G_\chi=G\widetilde N_\psi,
 \qquad \N_T(Q)=\widetilde N_\psi.
\]
Take this complete inertia first. Apply the
prime-free Brough--Sp\"ath \cite[Lemma~2.3]{A19} lemma
with $X=G$, $\widetilde X=\widetilde G$, $M=N$,
$\widetilde M=\widetilde N$ and their actual blocks
(or restrict to their block stabilizers as required).
Its hypotheses include
$\widetilde M\ge M\N_{\widetilde X}(D_B)$, which follows
from characteristicity of $Q$. The local induced
Clifford block covers $B$ and lies under the same
regular block as the global Clifford block.
Uniqueness over $B$ gives
\begin{equation}
                         \bl(\psi_0)^T=\bl(\chi_0).       \label{u-folded_order_four_two_colour_block_assembly-eq-5}
\end{equation}
Only now use Ruhstorfer \cite[Lemma~2.2]{Ruh20} to
obtain all lower intermediate equations.

Sp\"ath II supplies global good origins for every
ordinary character; the colour-product proof above
supplies local ones. The cyclic actual companion
projection commutes with $\Delta$, so diagonal
translates of good origins remain good. Select the
two origins independently in $B,b$.
The exact full linear covariance of \eqref{u-folded_order_four_two_colour_block_assembly-eq-4} identifies
their diagonal stabilizers and their companion orbit
projections, hence their split actual stabilizers.
It also identifies every Clifford semiratio, since
the same source map was used before and after regular
and colour induction. Central characters agree.
Genuine inertia extensions retain the literal power
word supplied by the source and product constructions.
These are Ruhstorfer Theorem 2.1(i)--(iv); \eqref{u-folded_order_four_two_colour_block_assembly-eq-5} and
its lower consequences give (v). The theorem gives
the full strong $\ge_b$ relation, including the common
central-kernel quotient. Its local subgroup $N$ is
proper and contains $\N_G(D_B)$ as required.
\end{proof}

\paragraph{Other construction domains.}
For $q\equiv-\nu\pmod4$ the quarter moving scope is toral;
its construction is
Section~\ref{construction-folded_order_four_paired_toral_assembly}.
Rational triality at three is treated in
Section~\ref{sec:chapter-18}. The proper-Levi transfer uses
the returning equivalence in
Section~\ref{construction-journal_returning_BR_draft}.

\endgroup

\section{Opposite folded paired and toral families}\label{sec:chapter-16}

\subsection{The pointwise source components}\label{construction-folded_order_four_opposite_component_certificate}

\begingroup

\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi

\paragraph{Exact hypotheses.}
Let $G=\operatorname{Spin}_{2n}^{\epsilon_G}(q)$ with its ordinary
split or order-two-twisted Frobenius, $q$ odd and $n\ge4$.
This is a certificate about regular-diagonal block and character
inertia only; it makes no assertion about a triality source
transversal at rank four.
Let $\ell\ne p$ be odd, $d=\operatorname{ord}_\ell(q)$,
$d=\delta$ or $2\delta$ with $\delta$ odd, and put $\nu=1$
or $-1$, respectively. Assume $q\equiv-\nu\pmod4$.
Consider the actual folded order-four semisimple row in adjoint
type $D$, with connected rational centralizer
\begin{equation}
 H_0^F=\C^\circ(s)^F\text{ of type }
       D_m^{\eta}(q^2)GL_k^{\nu}(q).
                                                        \label{u-folded_order_four_opposite_component_certificate-eq-1}
\end{equation}
The notation denotes its actual central product, not an assertion
that the displayed finite groups are independent factors.
The actual unipotent $d$-cuspidal source $(\mathbf L_s,\alpha)$
has $w_O\ge0$ positive $F^2$-moving cycles of length $\delta$
in the orthogonal factor, and $w_A>0$ type-$A$ moving cycles.
Write $m=r_O+\delta w_O$, $k=r_A+\delta w_A$.
In particular $w_O=0$ is allowed: then the whole orthogonal
factor is residual, $r_O=m>0$. This is the one-active-colour
whole residual-plus-toral quarter row, not a separate abstract
cyclic-defect input.
The type-$A$ effective order is
\begin{equation}
           e_A=\operatorname{ord}_\ell(\nu q)=\delta,
                                                        \label{u-folded_order_four_opposite_component_certificate-eq-2}
\end{equation}
which is odd. Retain the actual residual orthogonal source
$\alpha_R$, including its rational negative form when $\eta=-1$.

Let $A=A(s)^F$ and use Enguehard's actual component conventions
in Section 3.2.4 and the rational rows of Malle's Table~2.
The simultaneous orthogonal graph component is $a$.
For full $V_4$ one has $A=\langle a,b\rangle$, where $b$
exchanges the orthogonal packets and graphs the type-$A$ packet.
For full $C_4$ one has $A=\langle b\rangle$, $b^2=a$, where
$b=\tau\delta_1\gamma$; here the residual $F^2$ diagram is
negative, as required by the actual full-$C_4$ row.
If $|A|=2$ its generator is $a$; the trivial rational component
case is allowed. Put
\begin{equation}
 \mathbf S=\Z^\circ(\mathbf L_s)_{\Phi_d},\qquad
 \mathbf L^*=\C_{\mathbf G^*}(\mathbf S),\qquad
 K=A_{\mathbf L^*}(s)^F_{\alpha}\le A.
                                                        \label{u-folded_order_four_opposite_component_certificate-eq-3}
\end{equation}
The retained-source block/Jordan results used below are Enguehard
Propositions 2.3.5 and 2.4.4 in a connected-centre regular
embedding. Their Assumption 2.2.3 includes all odd primes for
ordinary classical groups: Assumption 2.1.2 requires $\ell\ge5$
only for exceptional algebraic types and rational ${}^3D_4$;
the classical Mackey formula is stated before Assumption 2.2.3.
No ${}^3D_4$ rational group occurs here.

\begin{lemma}[The pointwise source components]\label{result-folded_order_four_opposite_component_certificate-b8bb16ffed}
Every element of $K$ belongs to $\langle a\rangle$.
If $a\in A$, then
\begin{equation}
 a\in K\quad\Longleftrightarrow\quad
 r_O>0\text{ and the actual residual orthogonal source }
              \alpha_R\text{ is graph-fixed}.
                                                        \label{u-folded_order_four_opposite_component_certificate-eq-4}
\end{equation}
For a residual torus ``graph'' means its actual inversion.
\end{lemma}
\begin{proof}
On a type-$A$ moving coordinate the connected multiplier group
on the primitive $\Phi_d$-lattice is generated by the signed
cycle $\rho$ of order $e_A=\delta$. Every exchange component
in $A\setminus\langle a\rangle$ acts by the type-$A$ graph,
namely $-1$ on this lattice, followed by a connected multiplier.
Since $\delta$ is odd, no power of $\rho$ equals $-1$ on its
primitive lattice. Packet permutations cannot fix independent
torus coordinates pointwise. Since $w_A>0$, such a component
cannot centralize $\mathbf S$ pointwise. This proves the first
assertion without assumptions on its orthogonal compensation.

The pointwise centralizer of the moving orthogonal torus on
each orthogonal eigenspace is a product of reciprocal
general-linear groups, each of orthogonal determinant one.
Thus an odd orthogonal isometry fixing $\mathbf S$ pointwise
must be supported on the residual zero-weight space.
The component $a$ requires one odd isometry in each exchanged
orthogonal packet. This exists exactly when the residual space
is nonzero. The induced action on the rational residual source
is its natural graph. Consequently it fixes the source exactly
in \eqref{u-folded_order_four_opposite_component_certificate-eq-4}. For a graph-fixed source the two residual representatives
are chosen in the actual pinned Frobenius packet positions.
Their component is $F$-fixed; Lang correction in the connected
pointwise centralizer of $\mathbf S$ gives an $F$-fixed
representative and does not change its action on the unipotent
source. This proves membership in the rational group in \eqref{u-folded_order_four_opposite_component_certificate-eq-3}.

When $\eta=-1$, the negative $F^2$ graph is carried by this
residual space in the positive-moving-cycle case. It is retained
throughout. In particular $r_O=0$ is impossible in that signed
decomposition. The argument never changes $D_{r_O}^{-}(q^2)$
into a split residual group, nor replaces the $C_4$ generator
$\tau\delta_1\gamma$ by the $V_4$ generator $\tau\gamma$.
\end{proof}

\begin{lemma}[An exact stabilizer in the retained connected series]\label{result-folded_order_four_opposite_component_certificate-951c12a2cf}
There is $t\in\mathbf S^F_\ell$ and a unipotent constituent
$\beta$ of the unchanged source series in
$\C_{H_0}(t)^F$ such that
\begin{equation}
                        A(st)^F_{\beta}=K
                   \quad\text{inside }A(s)^F.            \label{u-folded_order_four_opposite_component_certificate-eq-5}
\end{equation}
\end{lemma}
\begin{proof}
Give every orthogonal $F^2$ moving coordinate a nonidentity
order-$\ell$ label, in its actual norm coordinates; its exchanged
partner is determined by $F$. Give every type-$A$ moving
coordinate the same nonidentity label $z$ in a primitive signed
$\langle\nu q\rangle$ orbit. These points belong to the actual
$\Phi_d$ subtori and so define a rational $t\in\mathbf S^F_\ell$.

The type-$A$ eigenvalue orbit $\langle\nu q\rangle z$ is disjoint
from its inverse. Indeed, equality would put $-1$ in the cyclic
multiplier group of odd order $\delta$ acting on the nonidentity
order-$\ell$ label. Thus the type-$A$ graph cannot centralize
$t$ even after connected conjugation. Every exchange component
is excluded from $A(st)^F$, not merely from its character
stabilizer.

All moving orthogonal eigenvalues are different from $1,-1$.
The centralizer on them is a product of reciprocal
general-linear groups of determinant one. An odd orthogonal
centralizer element must therefore be supported on the residual
space. The original source is literally retained, since
\begin{equation}
          \C_{\C_{H_0}(t)}(\mathbf S)=\mathbf L_s.       \label{u-folded_order_four_opposite_component_certificate-eq-6}
\end{equation}
The rational residual orthogonal group is a direct root factor
of $\C_{H_0}(t)^F$, and its actual tensor label in every retained
constituent is $\alpha_R$. Hence if $a\notin K$, either no
odd residual representative exists or the actual residual label
is changed by its graph. In either case $a$ cannot stabilize
any retained constituent.

The connected centralizer of these nonzero moving tags has
rational moving factors $GL_{w_O}(q^{2\delta})$ and
$GL_{w_A}^{\nu}(q^\delta)$, in addition to the unchanged
residual groups. Their effective orders at $\ell$ are one.
The retained moving source is their actual torus source
with unipotent label one. For the relevant maximal torus
$T$, the identity $\langle R_T^{GL/GU}(1),1_{GL/GU}\rangle=\pm1$
puts the literal trivial character in its unchanged generalized
source series. For $\nu=-1$ this does not assert that
the $(GU_1)^{w_A}$ torus is an ordinary split-Harish--Chandra
torus. Thus choose $\beta$ to be the product of these two
trivial characters and the actual residual labels
$\alpha_R$ and $\alpha_A$. Unipotent central isotypic
identifications retain this product. A representative of $K$
can be supported on the residual spaces and fixes their labels;
trivial moving characters are fixed by every source
automorphism. Hence $K$ fixes this concrete $\beta$.
The exclusions just proved apply to every constituent and
give \eqref{u-folded_order_four_opposite_component_certificate-eq-5}. This selection need not have height zero; the
block-extension certificate below requires a character in the
block. Alternatively, the factorwise degree-distinguished
selection of Enguehard Proposition 5.2 gives the same needed
inclusion, but is unnecessary here.

Finally $A(st)$ injects into $A(s)$. The semisimple $\ell'$ part
of $st$ is $s$, so $\C(st)\le\C(s)$, and the kernel is the
connected odd-order centralizer of $t$ inside $H_0$. For these
ordinary orthogonal--general-linear root data its fundamental
groups are two-primary. The unique odd-order lift to a
simply-connected-derived two-cover has connected centralizer,
and its commutator with any lift is a two-element; it must be
trivial by preservation of odd order. This proves the stated
component injection, including the small orthogonal torus cases.
\end{proof}

\begin{proposition}[A global block-stabilizer extension certificate]\label{result-folded_order_four_opposite_component_certificate-924261b760}
Let $B=b_G(\mathbf L,\lambda)$ be either prescribed block
in this retained source orbit and $G\lhd\widetilde G$ an actual
connected-centre regular embedding. There exists
$\chi_*\in\Irr(B)$ whose inertia is $\widetilde G_B$ and
which extends to $\widetilde G_B$.
\end{proposition}
\begin{proof}
Lift the source and the selected central $\ell$-element to the
regular dual group. Equation \eqref{u-folded_order_four_opposite_component_certificate-eq-6} is the identical-source
condition (2.3.5.1) of Enguehard, so Proposition 2.3.5 places
the Jordan character with label $(st,\beta)$ in the prescribed
regular covering block. Proposition 2.4.4(b) identifies its
lower block inertia through \eqref{u-folded_order_four_opposite_component_certificate-eq-3}, while Enguehard formula
(1.3.6.2) identifies the constituent inertia through \eqref{u-folded_order_four_opposite_component_certificate-eq-5}.
The pairing is the one defined in Section 1.3.5. To compare
them, choose the unique same-order odd lift of $t$ in the
simply connected derived group
$[\widetilde{\mathbf G}^*,\widetilde{\mathbf G}^*]$,
whose kernel onto adjoint $PSO$ is two-primary. Every lift
of a centralizer element commutes with that odd lift:
its commutator would be a central two-element, impossible
by preservation of odd order. Therefore the pairing for
$st$ on $A(st)$ is exactly the restriction of the pairing
for $s$. An arbitrary lift through the full central torus
is not used in this comparison.
Choose its constituent in $B$; diagonal transport treats every
block in the orbit. Its inertia is exactly $\widetilde G_B$.
Maximal extendibility for the actual Spin regular embedding
then gives the asserted extension.

Nothing in the proof identifies the inertia of an arbitrary
relative character, or the inertia of a selected local source,
with the block stabilizer. Internal odd-Pin compensation in a
whole residual-plus-toral factor is permitted; it cannot
invalidate this direct global component calculation.
\end{proof}

\begin{proposition}[The even pure-quarter endpoint]\label{result-folded_order_four_opposite_component_certificate-6dbe325f52}
When the orthogonal factor is absent and $k$ is even, the
pure-quarter row $GL_k^\nu(q)$ with its actual graph component
has the same block-stabilizer extension certificate, provided
$w_A>0$ and $e_A=\delta$ is odd. Here the pointwise source
component is trivial and the regular block stabilizer is full.
\end{proposition}
\begin{proof}
The only nonidentity algebraic component is type-$A$ inversion;
it has orthogonal determinant $(-1)^k=1$. Its action on a
primitive moving orbit is $-1$ followed by a connected
multiplier of odd order $\delta$, so it cannot fix the
source torus pointwise. Thus $K=1$. Choose every moving
odd tag nonzero. Its signed type-$A$ orbit has odd length
and is disjoint from its inverse, so no inversion component
survives at $st$: $A(st)=1$. The connected pointwise source
is unchanged. Take the actual residual unipotent label and
the literal trivial character on every new moving $GL/GU$
factor, using the generalized source argument above.
Enguehard 2.3.5 places it in the prescribed block, and
2.4.4(b), 1.3.6.2 and the identical odd-lift pairing give
the same, now full, regular inertia for block and character.
The actual regular maximal-extendibility theorem gives its
extension. When $k$ is odd the determinant-one inversion
is absent; that connected proper-Levi endpoint is treated
by the determinant-cover lemma in the paired--toral note.
\end{proof}

\paragraph{Use and limitation.}
For an abelian regular quotient, this certificate makes every
block of every intermediate $G\le U\le\widetilde G_B$
covering $B$ invariant under $\widetilde G_B$: quotient-linear
twists are transitive on covering blocks, and each such block
contains a linear twist of an extension of $\chi_*$; those
linear twists extend across the abelian quotient. This is the
covering-block step used with the prime-free
Brough--Sp\"ath lemma \cite[Lemma~2.3]{A19} and Ruhstorfer's
\cite[Lemma~2.2]{Ruh20}. A full regular source map, local good
origins, the actual finite field words and all relative labels
are separate necessary inputs. In particular the folded
negative residual $D_1^-(q^2)$ with one quarter moving
coordinate has the rational four-cycle $\operatorname{Spin}_6$
source; it is not silently replaced by the unfolded two-cycle
source in Section~\ref{construction-decorated_low_rank_all_toral_bases}.
The present certificate is independent of that local source
construction, now supplied by
Section~\ref{construction-spin6_folded_four_cycle_cyclic_upgrade}.

\endgroup

\subsection{All-character toral input at moving rank one}\label{construction-opposite_folded_small_moving_augmentation}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi

\paragraph{Hypotheses.}
Put $\nu=1$ for $d=\delta$ and $\nu=-1$ for $d=2\delta$,
where $\delta$ is odd, and suppose $q\equiv-\nu\pmod4$.
The whole companion has ordinary type $D_l$ or ${}^2D_l$,
and canonical dual row
\begin{equation}
 D_{r_O}^{\eta}(q^2)GL_k^\nu(q),\qquad
 k=r_A+\delta w_A,\quad w_A>0.                         \label{u-opposite_folded_small_moving_augmentation-eq-1}
\end{equation}
Its moving rank is $h=\delta w_A$ and its residual rank is
$r=2r_O+r_A$, so $l=r+h$. This construction fills $h=1$ and
$h=3,\delta=3$ in the source and regular-map inputs of
Section~\ref{construction-folded_order_four_paired_toral_assembly}.
It supplies the whole companion, rather than replacing it
by its torus or declaring a cyclic-defect bijection decorated.
Every canonical source, odd source twist, relative label,
quotient-linear twist and actual companion word is retained.
The rank-three four-cycle is supplied separately by
Section~\ref{construction-spin6_folded_four_cycle_cyclic_upgrade}.
The exact finite substitutions and their inherited-upper
scope are independently checked in
Section~\ref{construction-opposite_folded_small_moving_augmentation}.

The primary finite reference is Cabanes--Sp\"ath,
arXiv:2410.20392v2, Sections 3.D, 5 and 6.A--6.B:
\url{https://arxiv.org/html/2410.20392v2}.
Its Notation 5.1 permits $l_1,l_2\ge1$ and defines a
rank-one factor to be a torus. Thus Theorem 5.20 literally
includes that factor at total rank $l\ge5$.
The bound $l_j\ge4$ in Assumption 6.1 is a separate
moving-map hypothesis. We supply its precise inputs below;
we do not apply that assumption at rank one or three.

The general rank-one finite input is
Lemma~\ref{u-all_toral_moving_factor_transfer-rankone-all-finite} in
Section~\ref{construction-all_toral_moving_factor_transfer}. It proves the source,
regular lift, canonical-family and literal operator statements for
both congruences $q\equiv\nu$ and $q\equiv-\nu\pmod4$,
and all moving characters. The rank-one lemmas below specialize it
to this construction's quarter scope. Their later whole ambient conclusion
is not an input to that primitive finite lemma.

\paragraph{The actual finite group and its physical generators.}
Let $U$ be the zero-weight residual space and $V$ the moving
space. The group $M$ is the Spin preimage of
$S(O(U)\times O(V))$. In the adapted rational frame use the
factor numbering, $v,n$ and $\widehat t_i$ of CS Table 5.1;
renumber the two factors when its sign/parity convention
requires it. Write $K_1=\Spin(V)^{\operatorname{Int}(v)F_q}$,
$K_2=\Spin(U)^{\operatorname{Int}(v)F_q}$, and $h_0$ for
their common vector involution. Then
\begin{equation}
 M_0=K_1.K_2\lhd M^\circ=M_0\langle d_0\rangle
       \lhd M=M^\circ\langle n\rangle,
 \qquad d_0=\widehat t_1\widehat t_2,
 \quad \widehat t_i^{-1}F(\widehat t_i)=h_0.            \label{u-opposite_folded_small_moving_augmentation-eq-2}
\end{equation}
Here $M^\circ/M_0=C_2$ and $M/M_0=V_4$ in odd
characteristic. These are rational Lang fibres, not
independent central signs.

The generators $n_i^\circ=\mathbf n_{e_j}(\varpi)$ in
the containing $B_l$ group obey
\begin{equation}
 [n_1^\circ,n_2^\circ]=h_0,\quad
 (n_1^\circ n_2^\circ)^2=h_0,\quad
 [n_i^\circ,F_p]=h_0^{(p-1)/2}.                       \label{u-opposite_folded_small_moving_augmentation-eq-3}
\end{equation}
In particular the product in \eqref{u-opposite_folded_small_moving_augmentation-eq-3} has cancelling field
phases, but an individual odd generator need not be
field-fixed. The actual rational generator is
$n=t\,n_1^\circ n_2^\circ$, with the exact $t$ in Table
5.1: $1$, $\widehat t_1$, $\widehat t_1\widehat t_2$,
or $\widehat t_j$ as its corresponding row prescribes.
Its represented square is the existing word
\begin{equation}
 n^2=t\,t^{(n_1^\circ n_2^\circ)^{-1}}h_0.           \label{u-opposite_folded_small_moving_augmentation-eq-4}
\end{equation}
The actual field and graph conjugates of $t$ are kept.
No claim that a coupled Spin reflection has square one
is made. On a vector-faithful source the uncorrected
coupled square in \eqref{u-opposite_folded_small_moving_augmentation-eq-3} has scalar $-1$; its intertwiner
therefore has square $-I$, not $I$.

Let $S$ be the canonical moving $d$-torus. A normalizer of
$S$, or of its full odd base $Q$, preserves $U$ as its
zero-weight space. Thus
\begin{equation}
 \N_G(Q)=\N_G(S)=\N_M(S),\qquad
 \C_G(Q)=\C_M(S)=\C_{M^\circ}(S).                    \label{u-opposite_folded_small_moving_augmentation-eq-5}
\end{equation}
The moving weights are distinct modulo every relevant odd
prime; in rank one they are the reciprocal nontrivial
pair, and in rank three a primitive three-cycle. An odd
moving isometry belongs to \eqref{u-opposite_folded_small_moving_augmentation-eq-5} together with its residual
odd compensation, represented by the same $n$ in \eqref{u-opposite_folded_small_moving_augmentation-eq-2}.
It is not deleted from the whole companion.

\begin{lemma}[All-character toral input at moving rank one]\label{result-opposite_folded_small_moving_augmentation-f129057584}
For $h=1$, $\delta=w_A=1$, put
$K_1=T_1=\Spin_2^\nu(q)\cong C_{q-\nu}$.
For every $\lambda\in\Irr(T_1)$ the strong moving
extension map and generic correspondence are
\begin{equation}
 C_1=N_1=T_1,\qquad \Lambda_1(\lambda)=\lambda,
 \qquad \Omega_1(\lambda)=\lambda.                   \label{u-opposite_folded_small_moving_augmentation-eq-6}
\end{equation}
They are actual upper-equivariant, preserve the vector
scalar, and commute with all linear characters of every
regular torus enlargement. Every moving character is a
good origin.
\end{lemma}
\begin{proof}
The rational torus has $x^{q-\nu}=1$. On it the field
acts by $x\mapsto x^p$ and the graph by $x\mapsto x^{-1}$.
For its actual automorphism group $E_1$, any invariant
linear character has the extension
$(x,e)\mapsto\lambda(x)$ on $T_1\rtimes(E_1)_\lambda$.
The diagonal Lang enlargement is abelian and acts trivially
on $T_1$, so stabilizers split and every diagonal orbit is
a singleton. This is also the explicit rank-one argument
in CS Theorem 3.16, proof \eqref{u-opposite_folded_small_moving_augmentation-eq-2}; its exceptional sets are
empty. Thus $\overline{\mathbb T}_1=\Irr(T_1)$.
The triple equality in \eqref{u-opposite_folded_small_moving_augmentation-eq-6} is an identity on exactly the
same upper groups, including their centralizer kernel.

The adapted moving word is $F_p^f$ in the positive form
and $\gamma_1F_p^f$ in the negative form. Each acts trivially
on $T_1$ and is killed by the preceding semidirect extension.
This statement concerns the factor automorphism model.
When it is realized by the physical odd elements of \eqref{u-opposite_folded_small_moving_augmentation-eq-2},
the central lifting and period equations are \eqref{u-opposite_folded_small_moving_augmentation-eq-3}--\eqref{u-opposite_folded_small_moving_augmentation-eq-4},
not the semidirect factor square. The finite normal-product
construction below performs that realization.
The canonical quarter character restricts to the quadratic
character of $C_{q-\nu}$; since $v_2(q-\nu)=1$ it is
vector-faithful. Formula \eqref{u-opposite_folded_small_moving_augmentation-eq-6} is on \emph{all} characters,
including all its odd twists, not only this quadratic one.
\end{proof}

\begin{lemma}[The rank-one whole-source construction]\label{result-opposite_folded_small_moving_augmentation-97b78c5a3d}
At $h=1$ and total rank $l\ge5$, the actual group \eqref{u-opposite_folded_small_moving_augmentation-eq-5} has
the stable regular-source transversal, full source extension
map, local good origins on every relative label and full
regular extension map required in the paired--toral assembly.
\end{lemma}
\begin{proof}
Here $S=\mathbf K_1$ algebraically. Both its inversion
and its residual centralizer normalize it, so
$N=\N_M(S)=M$ and $C=\C_M(S)=M^\circ$.
There is no moving Weyl quotient and no nontrivial map
to infer from generic cyclic iAM: \eqref{u-opposite_folded_small_moving_augmentation-eq-6} is the identity.
Theorem 5.20 gives the full local good-origin conclusion
directly on $\Irr(M)$, with total rank as in its statement.
The residual factor uses its actual CS Theorem 3.16
good transversal, which incorporates the Sp\"ath II
ordinary-core input and its low-rank definitions.

Here is the source construction in its finite groups.
Choose $\phi_2$ in that stable residual transversal and
$\lambda\in\Irr(T_1)$ with equal $h_0$ scalar. Their
tensor descends to
$\phi=\lambda.\phi_2\in\Irr(M_0)$ because it kills
the paired vector kernel. At the shared Lang coset in
\eqref{u-opposite_folded_small_moving_augmentation-eq-2}, a constituent of $C$ above $\phi$ is either the
irreducible $\phi^C$ or one of its two extensions.
Keep both extension signs when the latter case occurs.
The diagonal action on $T_1$ is trivial; the residual
stable transversal therefore gives the unique source
origin in each regular orbit, including these signs.
This is the exact $C$-isotypic Clifford construction of
CS Lemma 6.6 and Proposition 6.7, now with $N_1=C_1$.

The good-preimage input used there is literal:
$\Omega_1^{-1}(\Lambda_1(\lambda))=\lambda\in
\overline{\mathbb T}_1$. Thus the product belongs to
$\overline{\mathbb T}_1.\overline{\mathbb T}_2$;
CS Proposition 5.30(b) supplies the genuine extension
of its chosen $C$-constituent to the actual upper inertia.
The central lifting in CS Lemmas 5.23 and 5.29 uses the
equal vector scalars and \eqref{u-opposite_folded_small_moving_augmentation-eq-3}--\eqref{u-opposite_folded_small_moving_augmentation-eq-4}. It is precisely what
retains the odd-Pin square and the field commutator.
Restrict that extension to $N_\tau$ to define $\Lambda(\tau)$.
The $C$-isotypic space has multiplicity one in the selected
relative extension, so the upper action restricts to that
space. The second relative sign is retained by its
quotient-linear twist. Source invariance is asserted for
this same upper-equivariant map, not for an arbitrary
normalizer extension.

Equivalently, the finite proof of CS 6.3 is an identity
here since $N=M$; its central triple and extension transport
lose no characters. CS 6.7(a) and its proof produce the
source transversal just described. In CS 6.8, maximal
extendibility $C\lhd\widetilde C$ uses its SC derived
Levi and CE15.11 with CS2.2(b). The actual equalities
$\widetilde N=N\widetilde C$ and
$\widetilde C\cap\widehat N=C$ allow CS2.3 to give
\emph{all} $\Lin(\widetilde N/N)$ covariance. Thus its
two-primary source characters and both relative signs
are included.

For the original Frobenius, retain the same $v$ and the
literal word $vF_q$ in CS Lemma 6.11. Its isomorphism
branch transports the whole module. In its cyclic branch,
Lemma~\ref{u-all_toral_moving_factor_transfer-rankone-all-finite} constructs the local operator
$U^s=D(n_0)$ for the actual existing relation $u^s=n_0$.
Its canonical regular relative-$1$ family and all regular
linear translates form one ordinary local diagonal orbit.
The finite transferred stable good transversal proves
$A_\lambda\leq A_{\psi_0}$ before the
multiplicity-one source isotypic space is taken. This gives
the full ordinary source extension in its (R2); it neither
uses this construction's terminal ambient map nor identifies a free
field group with the original source inertia.
\end{proof}

\begin{lemma}[Moving rank three at odd effective order three]\label{result-opposite_folded_small_moving_augmentation-af1d562077}
Suppose $h=3$, $\delta=3$ and $w_A=1$. The moving
factor is $K_1=\Spin_6^\nu(q)=SL_4(q)$ or $SU_4(q)$.
Its actual source torus is the effective-order-three
torus of type $(3,1)$ in type $A_3$. It has the full
strong moving input on all torus and relative characters,
with all regular linear twists and actual companion words.
Consequently the whole finite bridge \eqref{u-opposite_folded_small_moving_augmentation-eq-5} has the same
decorated conclusions as in the preceding lemma for
total rank $l\ge5$.
\end{lemma}
\begin{proof}
The isomorphisms are the actual CS Definition 3.17 forms,
not an adjoint replacement. The signed effective order
is $\operatorname{ord}_\ell(\nu q)=3$, so
$3\mid\ell-1$ and $\ell\ge7$. The primitive signed
three-cycle and its determinant-correcting one-coordinate
axis give the $(3,1)$ torus. Its natural type-$D$ sign
is $\nu$, and its centralizer in $K_1$ is toral.

Use CS arXiv:1305.6407 Proposition 5.9 on all characters
of this actual $SL_4/SU_4$ torus. Its free-field extension
kills the existing defining word $v\widehat F_1$.
Proposition 5.13 gives the actual stable local good origin;
Corollary 5.14 supplies the full regular linear covariance.
\cite[Proposition~4.14]{CS26}
in type $A_3$ gives the full generic central-triple map,
including every relative character and the common $h_0$.
The global good-preimage property needs a further argument;
it is not a statement of type-$A$ Proposition 5.13 alone.
Use the same $\Lambda_1$ in this full regular map, and put
\begin{equation}
 \chi'=\operatorname{Ind}_{(N_1)_\lambda}^{N_1}
                          \Lambda_1(\lambda),\qquad
 \chi=\Omega_1^{-1}(\chi').                            \label{u-opposite_folded_small_moving_augmentation-eq-7}
\end{equation}
For the trivial relative label, the construction in the
proof of type-$A$ Proposition 5.13 takes its relative
auxiliary labels $\eta_0,\widetilde\eta,\eta'$ all trivial.
It gives the split stabilizer and genuine upper extension
of $\chi'$ itself. The finite argument of CS2410
Corollary 4.12(b) transfers exactly this conclusion:
with $A_1=\widetilde K_1E_1$, the full strong map and
Butterfly give
\begin{equation}
 (A_1)_\chi=K_1\N_{A_1}(S)_{\chi'},\qquad
 \chi\text{ extends to }K_1E_{1,\chi}
 \Longleftrightarrow
 \chi'\text{ extends to }\N_{K_1E_{1,\chi}}(S).        \label{u-opposite_folded_small_moving_augmentation-eq-8}
\end{equation}
The full regular linear covariance of this same map
matches the split regular-diagonal stabilizers. Thus \eqref{u-opposite_folded_small_moving_augmentation-eq-8}
and CS2.6(b) give
$\chi\in\overline{\mathbb T}_1$ as required in CS6.6.
There is no degree-domain issue: $N_1/C_1=C_3$ and
$\ell\ge7$, so every torus/relative label is in the
moving prime-to-$\ell$ domain.

On our retained canonical family this conclusion has an
additional direct check, independent of an extension-ratio
choice. Every canonical quarter label and every odd twist
has $h_0$ scalar $-1$. The central-triple equality for the
same $\Omega_1$ preserves that scalar in \eqref{u-opposite_folded_small_moving_augmentation-eq-7}. CS3.16(b),(c)
say that every character in its exceptional
$\mathbb E_1,\mathbb D_1$ sets kills $h_0$; since these
and $\overline{\mathbb T}_1$ partition all characters,
$\chi$ lies in $\overline{\mathbb T}_1$.
This is the exact global good input on all retained twists.
The numerical Assumption 6.1 is not used again in the
finite Clifford proofs once these inputs are supplied.

Apply them with the actual group \eqref{u-opposite_folded_small_moving_augmentation-eq-2}, its whole residual
factor, and its actual upper action. CS 5.20 still applies
literally to $M$; 6.3 transfers all local labels, 6.6--6.7
give the source extension and stable source transversal,
and 6.8/2.3 give full regular covariance. The common
vector and Lang fibre, odd-Pin component, strict induction
coset grading and original finite word are unchanged.
This is a type-$A$ all-domain input, not an abstract
cyclic-block substitute.
\end{proof}

\paragraph{The possible total-rank-four edge.}
For $\delta=1$ an effective-order-one unipotent type-$A$
core is empty, so $r_A=0$. Moving rank one in \eqref{u-opposite_folded_small_moving_augmentation-eq-1} therefore
has $l=2r_O+1$; its only smaller nontrivial whole edge is
the rank-three four-cycle already supplied above. At
$r_O=1$, its residual $D_1(q^2)$ must be negative:
a positive rank-one torus has nonzero $\Phi_d$-centre
and odd defect, so belongs to the extracted moving scope,
not to the zero-moving central-defect residual source.
The negative torus has order $q^2+1$, prime to this $\ell$,
and is exactly the four-cycle boundary.
For $\delta=3$, the total-rank-four edge has $r_O=0$,
$r_A=1$ and factor ranks $(3,1)$. This finite bridge can
be checked directly, without applying CS5.20 at $l=4$.
The root and torus equations \eqref{u-opposite_folded_small_moving_augmentation-eq-2}--\eqref{u-opposite_folded_small_moving_augmentation-eq-4} are in $B_4$ and
involve only the two nonempty coordinate sets, so remain
valid. CS3.16 explicitly supplies the actual $A_3$ factor
and torus factor inputs. Every retained character is
vector-faithful; CS3.16(b),(c) say that the exceptional
$\mathbb E_i,\mathbb D_i$ sets kill $h_0$. Hence only
the good product branch $\overline{\mathbb T}_1.
\overline{\mathbb T}_2$ occurs. The finite central lifting
of CS5.23/5.29 and the extension/induction of 5.30 give
the local good-origin and genuine extension directly.
The torus input of the last lemma and finite proofs of
6.3, 6.6--6.8 then give the source and regular map.
At this total-rank-four edge we require the upper group
\emph{inherited from the actual paired--toral ambient group
of rank at least five}. Its normalizer preserves the natural
quadratic scope $V_B$, so its automorphisms of $G_B$ arise
from $O(V_B)$ and fields. No triality automorphism of $G_B$
is induced by that ambient orthogonal action. In split
$D_4$ the natural vector-preserving graph changes the faithful
central character and is therefore excluded; the inherited
upper is field-cyclic. For the twisted form retain the actual
cyclic graph--field companion and its physical CS period.
The other transposition in $S_3$ stabilizing this central
character need not preserve the $(3,1)$ frame and is not
included. Thus this supplies the decorated \emph{lower-factor}
input required by the paired--toral assembly. It makes no
full-automorphism claim for a standalone rank-four block.

\begin{proposition}[Whole-companion full block upgrade]\label{result-opposite_folded_small_moving_augmentation-c423207e96}
For the remaining one-active-colour folded row \eqref{u-opposite_folded_small_moving_augmentation-eq-1} with
$r_O>0$ and total rank $l\ge5$, the preceding inputs, the regular Rossi map and
the component certificate give the full block character-
triple relation with respect to $\N_G(Q)$. This applies
also when its defect is cyclic. No source or relative
label is removed because of cyclicity.
\end{proposition}
\begin{proof}
Use Section~\ref{construction-folded_order_four_opposite_component_certificate}
with $w_O=0$. Then $r_O=m>0$, the orthogonal source is
entirely residual, and the odd effective type-$A$ moving
orbit still excludes every exchange component from the
\emph{pointwise} source component $K$. Its all-nonzero
quarter tag retains the literal source and matches exactly
the residual graph action. Thus that note's character
extends to the full regular block stabilizer.

The source maps above give the same stable extension map
and full regular Rossi parametrization used in
Section~\ref{construction-folded_order_four_paired_toral_assembly}, now
with just this whole companion. The central toral defect
base is a full cyclic coordinate when $w_A=1$, hence is
characteristic. With more coordinates its usual full-
coordinate second-commutator argument gives the same
characteristic base. Source central defect and the actual
Brauer pair give the regular block equation. This argument
uses the source and all its odd twists; it does not change
the torus block labels when defining the local map.

The global good-origin theorem and the local finite bridge
provide actual split stabilizers. On the faithful central
family the remaining companion group is cyclic and acts
trivially on the effective regular diagonal; in odd rank
it is the actual centre-fixing graph--field kernel, not
necessarily a pure field subgroup. Every diagonal translate
of a good origin therefore stays good, so move both origins
into their prescribed blocks. Full linear covariance
matches their complete diagonal semiratios and inertias.
Their genuine cyclic extensions retain the existing period.

Finally the component certificate makes every intermediate
covering block invariant under the regular block stabilizer.
For a matched pair use
$T=\widetilde G_\chi=G\widetilde N_\psi$ and
$\N_T(Q)=\widetilde N_\psi$. The prime-free
\cite[Lemma~2.3]{A19} at this whole $T$, followed by
\cite[Lemma~2.2]{Ruh20} at each smaller intermediate,
gives every full block-triple equation. The matched
projective matrices are the same ones supplying the
central relation and all linear twists. A bare
$\ge_c$ correspondence has not been upgraded by
assertion, and no double-Dade inference about arbitrary
character inertia is needed for this direct certificate.
\end{proof}

\paragraph{Remaining endpoints of the lower decomposition.}
When $r_O=0$, the odd pure-quarter whole factor is the
actual determinant-cover boundary proved in the paired--
toral note. For the even pure-quarter endpoint the direct
component certificate now supplies the regular cover-block
invariance, using $K=A(st)=1$ at all-nonzero moving tags;
the newly supplied source/regular/local inputs therefore
apply the same full block argument. At total rank four this
is a lower-factor statement under only the inherited upper
specified above. It is not supplied as an arbitrary triality-
equivariant auxiliary input by standalone cyclic-defect iAM.
Together with the independent rank-three four-cycle
construction and the existing moving-rank-two bases,
this supplies the small moving inputs absent from the
earlier moving-rank-at-least-four transfer. It is a
source and block augmentation for these specified rows,
not a theorem about every ordinary type-$D$ block.

\endgroup

\subsection{The odd pure-quarter boundary is an actual determinant cover}\label{construction-folded_order_four_paired_toral_assembly}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi

\paragraph{Hypotheses and factor maps.}
Let $G=\Spin_{2n}^{\epsilon_G}(q)$, $q=p^f$ odd, $n\ge5$,
$\ell\ne p$ odd, $d=\operatorname{ord}_\ell(q)$, and
$d=\delta$ or $2\delta$ with $\delta$ odd. Put $\nu=1$
or $-1$, respectively, and assume $q\equiv-\nu\pmod4$.
The actual canonical folded order-four row is
\begin{equation}
 \C^\circ(s)^F\text{ of type }D_m^{\eta_O}(q^2)GL_k^\nu(q),
 \quad m=r_O+\delta w_O,\quad k=r_A+\delta w_A,
 \quad w_O,w_A>0.                                      \label{u-folded_order_four_paired_toral_assembly-eq-1}
\end{equation}
Keep its actual central product and rational component action.
The orthogonal moving packets are paired; the quarter packets
are toral, since $\operatorname{ord}_\ell(\nu q)=\delta$.
This is the opposite congruence to the two-paired-colour note.

The proof below gives a full ambient block assembly with its
specified decorated whole lower factor. The existing all-toral
inputs apply in their exact scopes. The missing moving-rank-one
and moving-rank-three inputs, including arbitrary residual cores,
are supplied by
Section~\ref{construction-opposite_folded_small_moving_augmentation}.
Its finite substitutions are checked in
Section~\ref{construction-opposite_folded_small_moving_augmentation};
the rank-four lower edge uses only its actual inherited
vector-preserving upper, not arbitrary triality of that factor.
The rational four-cycle $\Spin_6$ boundary is supplied by
Section~\ref{construction-spin6_folded_four_cycle_cyclic_upgrade} and its
independent argument. It is not the unfolded two-cycle source in
Section~\ref{construction-decorated_low_rank_all_toral_bases}.
The source, common-period, regular-map and local-good-origin
hypotheses used below are independently checked in
Section~\ref{construction-folded_order_four_paired_toral_assembly}.

\paragraph{Primal decomposition and factor inputs.}
Put
\begin{equation}
 \begin{gathered}
 n_A=2\delta w_O,\qquad n_B=2r_O+k,\qquad V=V_A\perp V_B,\\
 G_A=\Spin(V_A)^F=\Spin_{4\delta w_O}^+(q),
 \qquad G_B=\Spin(V_B)^F.
 \end{gathered}                                        \label{u-folded_order_four_paired_toral_assembly-eq-2}
\end{equation}
$G_B$ is the \emph{whole} residual-plus-quarter-moving factor.
In particular it contains every possible coupled odd isometry
on its quarter toral moving and residual subspaces. Its residual
rank is $2r_O+r_A$ and its toral moving rank is $\delta w_A$.
Deleting the paired scope leaves the actual dual row
$D_{r_O}^{\eta_O}(q^2)GL_k^\nu(q)$, with the same rational
component restriction. The canonical lower parameter satisfies
$F(\widehat s_B)=-\widehat s_B$ in the orthogonal lift, so its
canonical source and block characters have vector value $-1$.

The paired factor uses
Section~\ref{construction-folded_positive_pure_block_assembly}, its actual
rank-one product boundary in
Section~\ref{construction-folded_rank_one_block_upgrade}, and the natural
vector-preserving upper action in the rank-four moving boundary.
The longer rotations are those of
Section~\ref{construction-folded_odd_cycle_source_extension}.
The whole lower factor uses the source, local good-origin,
regular-map and full block results of
Section~\ref{construction-all_toral_moving_factor_transfer},
Section~\ref{construction-all_toral_block_triple_assembly_audit},
their $d=1,2$ constructions, the moving augmentation just
cited and the physical small bases in
Lemma~\ref{lem:ordinary-strict-rank-edges}, each on its
stated canonical domain. Required decoration means the same source
extension, all odd source twists, \emph{all} height-zero relative
labels, the actual mixed companion periods, full quotient-linear
covariance, and the prescribed central scalars. A generic
character-triple map alone does not provide this decoration.

If $r_O>0$, the remaining full dual centralizer is
quasi-isolated: the residual simultaneous graph removes its
orthogonal scalar directions, and packet exchange inverts the
type-$A$ scalar direction. This includes residual $D_1$ tori
with their actual inversion action. If $r_O=0$ and $k$ is even,
the pure quarter centralizer has its rational graph component,
and is quasi-isolated. These are whole all-toral rows. The
case $r_O=0$, $k$ odd is different and is treated next.

\begin{lemma}[The odd pure-quarter boundary is an actual determinant cover]\label{result-folded_order_four_paired_toral_assembly-7c4d054f39}
Suppose $r_O=0$ and $t=k$ is odd. The lower full dual
centralizer is a proper connected Levi of type $GL_t^\nu$;
its scalar inversion has orthogonal determinant $(-1)^t=-1$
and is absent from the adjoint special orthogonal group.
Its primal finite Levi is
\begin{equation}
 R=\{(A,z):A\in Y=GL_t^\nu(q),\ z\in C_{q-\nu},\
                      \det A=z^2\},\quad k_R=(I,-1).     \label{u-folded_order_four_paired_toral_assembly-eq-3}
\end{equation}
There is an actual finite isomorphism $R\simeq Y$ commuting
with fields and contragredient, taking $k_R$ to $-I$.
Its natural regular cover $X=Y\times C_{q-\nu}$ satisfies
$X=R\Z(X)$; hence its effective regular diagonal is trivial.
The determinant-cover full block criterion and the actual
regular global/local BR maps give the decorated whole lower
block input at its characteristic source base.
\end{lemma}
\begin{proof}
Since $q\equiv-\nu\pmod4$, $v_2(q-\nu)=1$.
Let $H$ be the determinant-square subgroup of $Y$.
Every determinant in $H$ has odd order and a unique odd-order
square root. This gives the direct product decomposition
$R=H\times\langle k_R\rangle$. As $t$ is odd,
$\det(-I)=-1$ is nonsquare, so
$Y=H\times\langle-I\rangle$. Thus the isomorphism is
\begin{equation}
             (h,k_R^a)\longmapsto h(-I)^a.              \label{u-folded_order_four_paired_toral_assembly-eq-4}
\end{equation}
Odd square roots commute with field powers and inversion,
and $-I$ is fixed by both, proving the stated covariance.
The quotient $X/R$ is given by $\det A\,z^{-2}$.
On $\Z(X)$ it has values $u^t z^{-2}$; the odd exponent
$t$ supplies its order-two part and squares supply its odd
part. It is therefore onto and $X=R\Z(X)$.

Apply Section~\ref{construction-determinant_cover_block_assembly} on this
actual $R$, with the all-block regular map of
Section~\ref{construction-type_a_regular_block_map_prime_three} and the
actual Norm-root source modules. Odd subgroup lifting in \eqref{u-folded_order_four_paired_toral_assembly-eq-3}
identifies the defect and its characteristic base. The proper
Spin Levi lift and Ruhstorfer Theorem 2.12(i)--(iii), with this
source-preserving regular map, transfer to $G_B$ by the actual
global and local BR maps. Their Brauer-pair transport gives
every required intermediate block equation. This uses the
determinant-root group \eqref{u-folded_order_four_paired_toral_assembly-eq-3}, rather than quotienting an intrinsic
$SL_t\times$ torus cover by a possibly $\ell$-divisible
$\mu_t$. The central value $k_R=-1$ in the block becomes
the central value $-I=-1$ under \eqref{u-folded_order_four_paired_toral_assembly-eq-4}.
\end{proof}

\begin{lemma}[Full characteristic base and the actual normalizer]\label{result-folded_order_four_paired_toral_assembly-4594ca2e48}
Put $Q=\Z(\mathbf L)^F_\ell$, $L=\C_G(Q)$ and $N=\N_G(Q)$.
Writing $q_0=q^\delta$, the defect base and permutation part are
\begin{equation}
 Q\simeq(C_{(q_0-\nu)_\ell})^{w_O+w_A},\qquad
 D_B=Q\rtimes P,\quad
 P\in\operatorname{Syl}_\ell(S_{w_O}\times S_{w_A}).    \label{u-folded_order_four_paired_toral_assembly-eq-5}
\end{equation}
$Q$ is the unique maximal abelian normal subgroup of $D_B$.
For
\[
 J_0=G_A G_B,\qquad
 J=(\Spin(V_A)\Spin(V_B))^F
\]
one has $J/J_0=C_2$ and
\begin{equation}
                 N=\N_J(Q),\qquad \N_G(D_B)\le N<G.    \label{u-folded_order_four_paired_toral_assembly-eq-6}
\end{equation}
\end{lemma}
\begin{proof}
The positive $F^2$ cycles in the folded orthogonal packet
give full cyclic coordinates without an odd determinant
relation. The quarter packet has effective order $\delta$,
and also gives one full coordinate per moving cycle.
The residual sources have central defect already contained
in the displayed source centre; they contribute no additional
noncentral odd part. All relative cyclic factors divide
$2\delta$ and are $\ell'$; the odd permutation part is \eqref{u-folded_order_four_paired_toral_assembly-eq-5}.

If an abelian normal subgroup has an element of nontrivial
permutation image $v$, commutators with $Q$ and then
commutativity force $(v-1)^2Q=0$. On a nontrivial odd cycle
a full coordinate has coefficients $1,-2,1$ at three distinct
positions, a nonzero vector at every odd prime. Thus every
abelian normal subgroup lies in $Q$, proving characteristicity.

On order-$\ell$ elements of $Q$, the paired orthogonal weights
have multiplicity two, the quarter moving weights have
multiplicity one, and residual weights are zero. Their primitive
signed orbit lengths are exact. A normalizer must preserve
these three weight scopes, so preserves $V_A,V_B$. On $V_A$
the reciprocal general-linear centralizers have determinant
one; permutations of its $4\delta$-dimensional packets and
paired half switches also have determinant one. Therefore the
restriction to $V_B$ of an ambient determinant-one normalizer
has determinant one. This proves containment in $J$.
It does \emph{not} remove the coupled odd moving/residual
operations inside $G_B$. Conversely the normalizer in $J$
is the actual ambient normalizer, proving \eqref{u-folded_order_four_paired_toral_assembly-eq-6}.
The common vector kernel of the two algebraic Spin factors
has order two; its rational Lang quotient is $C_2$, represented
inside the source torus. Properness follows from the noncentral
source torus.
\end{proof}

\paragraph{Genuine paired source and its actual finite word.}
For an orthogonal paired packet use
$\alpha_{i,a}=e_{i,a}-\nu e_{i,a+\delta}$ and
$\beta_{i,a}=e_{i,a}+\nu e_{i,a+\delta}$.
The actual finite core is $SL_2(q_0)$ and the perpendicular
coordinate is $C_{q_0-\nu}$ with its canonical quadratic
character. In this congruence branch
\begin{equation}
 \chi_i(1)=(q_0-\nu)/2,\qquad
 \chi_i(-I)=\kappa=1,\qquad
 \theta_i(-I)=a=-1,\qquad \lambda_A(k_A)=-1.            \label{u-folded_order_four_paired_toral_assembly-eq-7}
\end{equation}
The rational even-vector Lang kernel has dimension $w_O-1$;
inducing an exceptional tensor across it gives both parity
sources. This is the full fibre, not a chosen single orbit.

Take the literal frame $r_i,b_i,R_A=\prod_i r_i$ and the
core Lang cocycle of
Section~\ref{construction-folded_odd_cycle_source_extension}.
Its equations
are retained exactly: at $\nu=1$, $r_i^\delta=v_{\alpha,i}$,
$r_i^{2\delta}=c_{\alpha,i}$, $b_i^2=c_{\beta,i}$;
at $\nu=-1$, $r_i^\delta=b_i$ and
$r_i^{2\delta}=b_i^2=c_{\beta,i}$. The honest packet
permutations are fixed by $F_p$. The defining word is
$R_A\widehat F_p^{\,f}$, not the word with $r_i b_i$
substituted for $r_i$.

At $\nu=1$ use the actual core operators $A_i$ and
$U_i=(A_i^f)^{-1}$, with $U_i^\delta=\pi(v_{\alpha,i})$,
$U_i^{2\delta}=1$. Give $b_i$ toral phase $z$ with
$z^2=-1$, $r_i$ toral phase one, and field toral phase one.
At $\nu=-1$ the actual core rotation is $C_i^{-f}$;
choose $\zeta^{2\delta}=-1$, give $r_i$ toral phase
$\zeta$, $b_i$ phase $\zeta^\delta$, and the field phase
$\mu$ with $\mu^f=\zeta^{-w_O}$. Then
\begin{equation}
 R_A\widehat F_p^{\,f}=1,
 \qquad \widehat F_p^{\,2\delta f}=
 \begin{cases}1,&\nu=1,\\(-1)^{w_O},&\nu=-1.
 \end{cases}                                           \label{u-folded_order_four_paired_toral_assembly-eq-8}
\end{equation}
Use a free field tag of order $4\delta f$ before imposing
these actual words. For the other parity source, transport
by the missing odd toral Lang solution. Its commutator changes
the word by the vector scalar $-1$; normalize its field
operator by a scalar $\zeta_0$ with $\zeta_0^f=-1$.
Since $\zeta_0^{2\delta f}=1$, \eqref{u-folded_order_four_paired_toral_assembly-eq-8} is unchanged. These are
operator normalizations of the same source, not auxiliary
characters with a substituted relative label.

The paired rotation-frame intersection with its source is a
two-group, generated by the actual core loops and perpendicular
minus elements. Every odd source twist kills it. The extension
of a twist is value one on its \emph{combined} frame--field
stabilizer; this is well defined even if neither factor of a
rotation--field word separately fixes the twist. Thus \eqref{u-folded_order_four_paired_toral_assembly-eq-8}
holds for every odd source label. The whole lower factor
supplies its own canonical extension with its actual finite
word, including its internal odd-Pin compensation.

\begin{lemma}[Common-period tensor and full Lang induction]\label{result-folded_order_four_paired_toral_assembly-813039d878}
The genuine canonical extensions of the two factors give a
genuine extension of the combined source to its actual
cyclic-companion inertia. This construction retains all odd
source twists and all normalizer relative labels.
\end{lemma}
\begin{proof}
On the normal product the algebraic kernel is
$\langle(k_A,k_B)\rangle$; both source scalars are $-1$,
so their tensor representation kills this kernel.
The nontrivial shared Lang coset moves the paired parity
source. Therefore inducing the tensor over that actual common
fibre is irreducible on $L$; its lower-factor choice is not
required to be moved or fixed by that same coset.

If a companion stabilizes this induced source, choose its
coset representative $u$ fixing an inducing pair, multiplying
by the common Lang coset when necessary. Its period cannot
lie in the nontrivial common Lang coset, since that coset
moves the paired parity source. If its actual outer period
is $h$, write the existing word as
$u^h=n_A n_B$. Factorization is unique up to simultaneous
multiplication by $k_A,k_B$. Conjugating by $u$ can only fix
the two factors or change both by these vector involutions.
The latter is impossible. Use the same actual-upper-equivariant
factor source extension maps, and let $\tau_i$ be their chosen
normalizer extensions. The source-fixed $u$ therefore fixes these
$\tau_i$; fixing a source alone would not fix an arbitrary
normalizer extension. Their factor intertwiners exist for exactly
these $\tau_i$. By Schur's lemma each $h$-th
power is a scalar times the existing operator for $n_i$.
It commutes with that power, whereas conjugating $n_i$ to
$k_i n_i$ would negate that invertible operator.
Hence both $n_i$ are fixed. Normalize each factor intertwiner
individually to have $h$-th power equal to its existing
representation of $n_i$. Their tensor then has $h$-th power
the representation of $u^h$. Each operator is of finite order,
since its normalized power is an actual finite-order matrix.
Tensor descent and common-fibre induction now give a genuine
extension with the actual period, including central words.

Apply this to the full combined twist stabilizer. The paired
twist construction following \eqref{u-folded_order_four_paired_toral_assembly-eq-8} and the whole lower source
extension have the same prescribed vector scalar. Thus the
tensor and induction apply to every twist. Clifford induction
then retains every relative character; it does not pick
$\eta=1$ to manufacture an extension for other labels.
\end{proof}

\paragraph{The finite covering-block lift used for local data.}
Use the normal product $J_0$ of \eqref{u-folded_order_four_paired_toral_assembly-eq-2} and the actual upper
block stabilizer, first fixing its covered product block $e$.
The paired and whole lower decorated full block inputs give
the product map with its actual permutation--semilinear upper
action. Tensor associated projective representations, including
the full upper centralizer kernel, with matched central values.
The shared vector kernel kills both representations and has
trivial intersection with each single factor. An upper element
centralizing the quotient cannot permute its distinct factor
images; its commutator with a factor lies in that trivial
intersection. Thus no new quotient centralizer occurs.
The specific descent in Section~\ref{construction-proper_spin_levi_block_lift}
applies to all intermediate block idempotents and Brauer maps.

Shared vector Lang representatives can be chosen uniform on
each odd permutation orbit in \eqref{u-folded_order_four_paired_toral_assembly-eq-5}. Their vector boundaries
multiply to one vector boundary because the orbit and
$\delta$ are odd; paired uniform representatives centralize
the whole defect $Q\rtimes P$. The corresponding lower toral
representatives do likewise, including its residual factor.
Thus the required block Frattini equation is for the defect,
not only for $Q$: with $X$ the actual $e$-stabilizer,
$X=J_0 H$ and $H=M\N_X(D_0)$, with $H=\N_X(Q)$, where
$M=\N_{J_0}(Q)$ and $D_0\le J_0$ is that defect.
Apply Ruhstorfer's full \cite[Proposition~1.12]{Ruh20} to the
covering block of $J_e$, and then Fong--Reynolds induction
to $J$. Equation \eqref{u-folded_order_four_paired_toral_assembly-eq-6} identifies its local group with $N$.
The same associated representations give the full regular,
centre, linear and conditional-extension data, rather than
only a central relation. This produces all local good origins
and relative data required for the ambient correspondence.
It does not identify a block of $J$ with the ambient block.

\paragraph{The actual stable regular-source transversal and CS2.3.}
Choose the decorated factor transversals $\mathcal T_A,\mathcal T_B$
on all retained odd-twist families, and fix the paired orientation.
Their common-kernel tensor and induction give
\begin{equation}
 \mathcal T=\{\operatorname{Ind}_{L_0}^{L}
                    (\lambda_A.\lambda_B):
                         \lambda_i\in\mathcal T_i\}.     \label{u-folded_order_four_paired_toral_assembly-eq-8a}
\end{equation}
This is a $\widehat N$-stable $\widetilde L$-transversal.
For precision, the common scalar fibre is the equal-half
subgroup of $D_A\times D_B$ modulo the common vector class.
In this scalar-fibre paragraph, $D_i$ denotes the finite
root-centre Lang-tag group
$\mathcal Z_i/(F-1)\mathcal Z_i$, where
$\mathcal Z_i=\langle\mathbf h_{J_i}(\varpi),h_0\rangle$
is the distinguished finite root centre in
\cite[Notation~5.1 and Lemma~5.3]{CS26}.
For a rank-one torus, $\mathcal Z_i$ is the distinguished
subgroup rather than the whole connected torus centre.
Its tags can act trivially on the torus characters.
The paired source stabilizer is its half-volume line
$H_A=\langle c_{\beta,A}\rangle$, with half bit one;
the vector class is outside it. For any $x\in D_B$, the
unique paired stabilizer representative with its half bit is
$c_{\beta,A}^{h_B(x)}$. Thus after fixing paired orientation
one mixed regular orbit is exactly the whole lower diagonal
orbit, and the common vector Lang tag is inner on the induced
$L$-character. This proves both completeness and uniqueness
in \eqref{u-folded_order_four_paired_toral_assembly-eq-8a}, using the lower \emph{source} inertia.

By \eqref{u-folded_order_four_paired_toral_assembly-eq-6}, $N$ acts through actual factor normalizers and the
inner shared Lang coset. They preserve \eqref{u-folded_order_four_paired_toral_assembly-eq-8a}. The actual
centre-fixing companions commute with $D_A,D_B$ and preserve
the chosen factor good origins, so \eqref{u-folded_order_four_paired_toral_assembly-eq-8a} is stable under their
normalizer. Its genuine upper extension is the preceding
common-period construction with the same extension maps.

After the actual period quotient, put
$X=\widetilde L$, $A=\widetilde N$,
$\widehat A=\widetilde N\widehat N$,
$\widehat A_0=\widehat N$, $X_0=L$, $A_0=N$ in CS2.3.
The actual regular embedding and source torus give
\begin{equation}
 \widetilde N=N\widetilde L,\qquad
 \widetilde L\cap\widehat N=L,\qquad
 \widetilde N\cap\widehat N=N.                          \label{u-folded_order_four_paired_toral_assembly-eq-8b}
\end{equation}
Thus the required Frattini and intersection equalities hold,
and $A/A_0\cong X/X_0$ is abelian. Maximal extendibility
$L\lhd\widetilde L$ follows from the SC derived Levi,
CE15.11 and CS2.2(b), as in CS6.8; it is not inferred just
from abelian quotient. The stable transversal \eqref{u-folded_order_four_paired_toral_assembly-eq-8a} and its
same equivariant source extension supply the remaining CS2.3
hypotheses. Its full regular map is therefore
$\Lin(\widetilde N/N)\rtimes\widehat N$-equivariant,
including every two-primary linear character. The independent
assembly argument proves these same hypotheses directly.

\paragraph{The rank-one whole lower torus in the scalar fibre.}
If $n_B=1$, the lower factor is the connected torus
$G_B=\operatorname{Spin}_2^\nu(q)$. In the scalar-fibre
description use the algebraic finite root-centres
\[
 \mathcal Z_A=\langle c_{\beta,A},k_A\rangle\cong C_2^2,
 \qquad \mathcal Z_B=\langle\omega_B\rangle\cong C_4,
 \qquad \omega_B^2=k_B,
 \qquad D_i=\mathcal Z_i/(F-1)\mathcal Z_i.
\]
These are the distinguished finite root-centres in
\cite[Notation~5.1 and Lemma~5.3]{CS26}. The whole connected
centre of the rank-one torus is larger. Since $n_A$ is even, $F$ fixes
$\mathcal Z_A$. On $\mathcal Z_B$ it acts by the exponent
$\nu q\equiv-1\pmod4$. Thus $D_A=C_2^2$, $D_B=C_2$,
the class of $k_B$ is trivial in $D_B$, and the class of
$\omega_B$ has half bit one.

This fibre is the actual effective ambient diagonal group.
Indeed the equal-half subgroup of
$\mathcal Z_A\times\mathcal Z_B$ maps onto
$Z(\mathbf G)$ by $(z_A,z_B)\mapsto z_Az_B$, with kernel
$\langle(k_A,k_B)\rangle$. This is an $F$-equivariant
map: the product of the two half-volume elements is an
ambient half-volume, whose square is the ambient vector
element. The image of $F-1$ on the equal-half subgroup
is exactly $\langle(1,k_B)\rangle$. Consequently
\[
 Z(\mathbf G)/(F-1)Z(\mathbf G)
 \cong
 \ker(h_A+h_B:D_A\times D_B\longrightarrow C_2)
       /\langle([k_A],0)\rangle
 \cong C_2.
\]
The equal-half group has order four before this last
quotient. For a connected-centre regular embedding this
coinvariant group is exactly
$\widetilde G/(GZ(\widetilde{\mathbf G})^F)$, by the
central-isogeny Lang sequence. Hence no effective regular
diagonal is omitted by the distinguished finite tags,
even though the lower torus has connected centre.

There is also a representative that centralizes the entire
source Levi. Choose $a_A$ in the connected perpendicular
torus with $a_A^{-1}F(a_A)=c_{\beta,A}$, and $a_B$ in
$\operatorname{Spin}_2$ with
$a_B^{-1}F(a_B)=\omega_B$. Their product belongs to
$Z^\circ(\mathbf L)$ and has Lang boundary the ambient
half-volume $c_{\beta,A}\omega_B$. A Lang correction in
the connected centre of $\widetilde{\mathbf G}$ therefore
makes $a_Aa_B$ rational in $\widetilde L$ while preserving
its conjugation action. It represents the nontrivial
effective diagonal and centralizes all of $L$, including
its rational common Lang fibre. Thus every combined
ordinary source is fixed by that diagonal. Every member
of $\widetilde L$ differs from such a representative by
an inner element of $L$ and a rational regular-central
element. Those extra central coordinates create no
additional ordinary source orbit. Their character values
are retained among the regular covering characters and
all the quotient-linear twists in CS2.3; maximal
extendibility is still the separate CE15.11/CS2.2(b)
input used below. The common-kernel descent requires only
the already specified equality
$\lambda_A(k_A)\lambda_B(k_B)=1$, which is preserved by
every retained odd twist. This proves completeness and
uniqueness of the source transversal in
\eqref{u-folded_order_four_paired_toral_assembly-eq-8a}
also at this torus boundary.

\begin{proposition}[Full regular ambient map and every relative label]\label{result-folded_order_four_paired_toral_assembly-e4942124e9}
Use the full regular extension map obtained from this same
ordinary source map by \cite[Proposition~2.3]{CS26}. For every
retained regular source $\Sigma_t$ and relative character
$\eta$, define
\begin{equation}
 \widetilde\Omega\bigl(I_{(\widetilde L,\Sigma_t)}^{\widetilde G}
                                      (\eta)\bigr)
   =\operatorname{Ind}_{\widetilde N_{\Sigma_t}}^{\widetilde N}
                       (\widetilde\Lambda(\Sigma_t)\eta).
                                                        \label{u-folded_order_four_paired_toral_assembly-eq-9}
\end{equation}
On the full height-zero covers this preserves central
characters, actual companion actions and every character of
$\widetilde G/G$. It preserves heights and has the full
regular block equation
\begin{equation}
 \bl(\widetilde\Omega(\widetilde\chi))^{\widetilde G}
                         =\bl(\widetilde\chi).          \label{u-folded_order_four_paired_toral_assembly-eq-10}
\end{equation}
\end{proposition}
\begin{proof}
The original connected Jordan source of \eqref{u-folded_order_four_paired_toral_assembly-eq-1}, not a proper
substituted $GL$ Levi, gives the complete height-zero retained
source union by
Section~\ref{sec:geometry}.
Its ordinary type-$D$/general-linear root datum has the actual
central two-cover; every full cyclic coordinate and residual
source is retained. Include the regular central odd torus in
the source and in the defect.

On the connected-centre regular ambient group, use Rossi
Theorem 3.2, Corollary 3.3 and Lemmas 3.5--3.7, which are
prime-free for this classical source. They supply the actual
generic labels, automorphism action, full linear covariance
and degree valuations. \cite[Proposition~2.3]{CS26} uses the same
ordinary source extension and its stable regular transversal.
Its coset induction is graded by the full regular quotient:
for every $\alpha\in\Lin(\widetilde G/G)$ the operator on
the coset of $g$ multiplies by $\alpha(g)$. This retains even
as well as odd linear twists and fixes the relative-label
normalization in \eqref{u-folded_order_four_paired_toral_assembly-eq-9}. No independent ratio is introduced.

Each source block has central defect $\widetilde Q$ in
$\widetilde L=\C_{\widetilde G}(\widetilde Q)$.
Its orbit has a unique covering block in $\widetilde N$:
normality of $\widetilde Q$ makes every covering block have
nonzero Brauer image; at that image the source block is the
primitive centralizer idempotent, and orthogonality prohibits
two such covers. Fong--Reynolds handles its source orbit.
The actual global Brauer pair contains this same source pair,
so every local label in \eqref{u-folded_order_four_paired_toral_assembly-eq-9} lies in its correspondent.
This proves \eqref{u-folded_order_four_paired_toral_assembly-eq-10} for each actual regular covering block.
The connected-centre degree identity is
$\widetilde\chi(1)_\ell=
 |\widetilde G:\widetilde N|_\ell
 \widetilde\Omega(\widetilde\chi)(1)_\ell$.
Shared central odd defects cancel in the height formula;
multiplicity-free restrictions have two-power degree indices.
This proves the height and centre assertions and the complete
height-zero domain, including all its relative labels.
\end{proof}

\paragraph{Companion stabilizers and good origins.}
All characters in the canonical block have vector value $-1$.
For even rank with $V_4$ centre, every natural graph--field
product changes this central character; the actual block
companions are fields and they commute with the diagonal
group. For odd rank with $C_4$ centre, a companion
$\gamma^gF_p^j$ preserves its faithful central character
exactly when $(-1)^g p^j=1\pmod4$. Projection to fields is
injective on this kernel, so it is cyclic and acts trivially
on the diagonal group. Centre-two and ordinary twisted forms
have the corresponding cyclic actual companion quotient.
These statements concern the whole ambient block; internal
odd-Pin operations in $G_B$ remain in its source normalizer.

Sp\"ath II supplies global good origins. The full decorated
factor/lift construction above supplies local good origins
for every relative label in the height-zero domain.
The paired canonical and strict lower whole-factor source
extensions were constructed before this transfer.
Lemma~\ref{lem:central-source-height-filter} identifies their
contributing tags and their $\ell'$-degree relative labels;
on every such tag the auxiliary label $1$ is height zero.
The independently known factor defects and the two-primary
common kernel and Lang fibre make heights add. This does
not infer the combined defect from its new upper extension.
More explicitly, start with arbitrary height-zero factor
local good modules $\psi_A,\psi_B$, not only source modules.
The preceding common-period source construction, independently
of this height filter, retains every relative irreducible. Their paired restriction has the fixed parity source,
so the common Lang coset changes their inducing product.
Strict induction to the actual $N$ is irreducible. After factor
good origins are fixed, a restoring companion cannot use that
nontrivial parity coset; it fixes the inducing pair. Their split
stabilizers therefore descend through the same scalar fibre.
The common-period proof applies to these arbitrary modules
as well: vector scalars are $-1$, and their genuine factor
upper extensions provide the intertwiners with the existing
word. This is the inherited local splitting and extension
argument of the independent assembly argument. Since the actual companion inertia
acts trivially on the diagonal group, every diagonal translate
of a pure-companion-fixed good origin remains fixed. Move
global and local origins independently into their prescribed
blocks. Full linear covariance in \eqref{u-folded_order_four_paired_toral_assembly-eq-9} identifies the exact
annihilators of constituent selftwists and hence their diagonal
stabilizers, as well as their companion projections and all
Clifford semiratios. It supplies matching split stabilizers.
Their cyclic actual companion inertia gives genuine extensions
by normalizing to the existing period word, as above.
Thus Ruhstorfer Theorem 2.1(i)--(iv) holds. This does not assert
$H_\lambda=J_B=H_\chi$; relative stabilizers can be proper
subgroups of block stabilizers.

\begin{theorem}[The ambient intermediate block equations]\label{result-folded_order_four_paired_toral_assembly-ba065d25b8}
With the specified decorated whole lower factor input, the
map above gives the full strong block character-triple
relation for this opposite-congruence folded order-four
family at all odd primes. It uses $N=\N_G(Q)$ and every
height-zero relative label.
\end{theorem}
\begin{proof}
The independent note
Section~\ref{construction-folded_order_four_opposite_component_certificate}
works on the original connected dual centralizer of \eqref{u-folded_order_four_paired_toral_assembly-eq-1}.
Its pointwise source component group is
$K=A_{\mathbf L^*}(s)^F_\alpha\le\langle a\rangle$,
since $e_A=\delta$ is odd and $w_A>0$. All-nonzero type-$A$
tags exclude every exchange component. All-nonzero
orthogonal tags force any remaining simultaneous graph to
act on the unchanged residual source, yielding exactly $K$.
Enguehard's actual retained-source membership and component
pairing therefore give a character $\chi_*\in\Irr(B)$
extending to the full regular block stabilizer
$\widetilde G_B$, even when the height-zero character under
consideration has smaller inertia. This certificate does not
come from an assumed single local relative orbit.

As $\widetilde G_B/G$ is abelian, its quotient-linear twists
are transitive on blocks of any intermediate
$G\le U\le\widetilde G_B$ covering $B$. Every such block
contains a twist of an extension of $\chi_*$, and each twist
extends to $\widetilde G_B/G$. Thus every such block is
$\widetilde G_B$-invariant. A fixed regular covering block
consequently covers at most one $U$ block over $B$.

For a matched pair state the full inertia equations
$T=\widetilde G_\chi=G\widetilde N_\psi$ and
$\N_T(Q)=\widetilde N_\psi$; the latter is the actual
normalizer intersection. For matched Clifford characters at
$U=T$ and $\N_T(Q)$, apply the prime-free
Brough--Sp\"ath lemma \cite[Lemma~2.3]{A19}, using \eqref{u-folded_order_four_paired_toral_assembly-eq-10} and
the actual block orbit. It places the local induced Clifford
block above $B$ and below the same regular covering block
as the global Clifford block. The uniqueness just proved
gives equality of those two $U$ blocks. The normalizer
containments required by the lemma follow from \eqref{u-folded_order_four_paired_toral_assembly-eq-5}, not from
an ambient Sylow-torus substitution. Ruhstorfer's
\cite[Lemma~2.2]{Ruh20} now gives this equation at every
lower intermediate. Combined with clauses (i)--(iv), this
is the full $\ge_b$ relation.

The proof keeps arbitrary character inertias below the block
stabilizer. In particular it does not transfer the two-colour
source nonfusion argument to a toral moving factor, and it
does not require $H_\chi=J_B$ for the characters in the map.
The direct global certificate supplies exactly the cover-block
invariance that the ambient block clause needs.
\end{proof}

\paragraph{The supplied small source input is exact.}
For $r_O=1$, $r_A=0$, $\delta=w_A=1$, $\eta_O=-1$,
the whole lower $G_B$ has rank three and form $-\nu$.
Its rational four-cycle source is
\begin{equation}
 C=\{A\in GL_2(q^2):\det A\in C_{q-\nu}\},
 \quad [GL_2(q^2):C]=q+\nu,\quad |\Z(C)|=2(q-\nu).
                                                        \label{u-folded_order_four_paired_toral_assembly-eq-11}
\end{equation}
The canonical cuspidal character has quadratic determinant
selftwist and restricts to two branches of degree
$(q^2-1)/2$, with disconnected source centre and relative
$C_2$. The cyclic defect does not authorize replacing its
canonical source extension, its full regular map or its
good relative values by those of another cyclic row.
The full source construction for \eqref{u-folded_order_four_paired_toral_assembly-eq-11} is now supplied by
Section~\ref{construction-spin6_folded_four_cycle_cyclic_upgrade} and checked in
Section~\ref{construction-spin6_folded_four_cycle_cyclic_upgrade}. It retains
both source branches, the quartic semiratio, both relative signs,
and the actual period. Thus the theorem includes this boundary
with the same ambient component certificate and block argument.
The ambient rank-four
prototype is separately transported to the exact source in
Section~\ref{construction-rank_four_A1_final_audit}; it is outside the
$n\ge5$ cyclic-companion argument stated here.

\endgroup

\chapter{Return from a proper Levi and rational triality}\label{mem:return}

\section{Proper Levi transfer and fixed-defect uniformity}\label{sec:chapter-17}

\subsection{Finite original-packet groups and the Lang quotient}\label{construction-proper_spin_levi_block_lift}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Bl\endcsname
\renewcommand{\Bl}{\operatorname{Bl}}
\else
\newcommand{\Bl}{\operatorname{Bl}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi
\ifcsname Br\endcsname
\renewcommand{\Br}{\operatorname{Br}}
\else
\newcommand{\Br}{\operatorname{Br}}
\fi
\ifcsname bigperp\endcsname
\renewcommand{\bigperp}{\mathop{\perp}}
\else
\newcommand{\bigperp}{\mathop{\perp}}
\fi

\paragraph{The product and its source data.}
Let $q$ be odd and $\ell\ne p$ be odd. This construction proves the
\emph{finite assembly step} for an actual proper Levi $\mathbf L$
of ordinary $D_n$ or $\,{}^2D_n$. The factor inputs are full block
character-triple correspondences, including all intermediate block
equations, for the actual lower-rank Spin factor and the original
Frobenius-packet determinant fibres. A central-triple correspondence
alone is not a factor input. In particular the specialized
$D_3=A_3$ construction in
Section~\ref{construction-decorated_low_rank_all_toral_bases} is not silently
treated as an all-block, full-$\ge_b$ theorem for $SL_4$ or $SU_4$
at three. That separate factor input is the strictly quasi-isolated
certificate in Section~\ref{construction-spin6_prime_three_block_certificate},
with the separately decorated cyclic and defect-zero rows.

The relation required of a determinant factor is ordinary
\emph{unquotiented} $\ge_b$ for its specified actual upper group.
No relation for that factor modulo an arbitrary
$\ker(\theta)\cap\Z(P_i)$ is assumed. Such a quotient can enlarge
centralizers when $P_i$ is not perfect. The only factor-kernel
descent used below is the specific shared vector kernel \eqref{u-proper_spin_levi_block_lift-eq-2},
with the independent centralizer check \eqref{u-proper_spin_levi_block_lift-eq-15}. The final Levi
output is a single coherent, companion-saturated family of
ordinary and regular maps, with the full covering-fibre,
conditional-extension and intermediate source-block equations.
The returning-subgroup BR argument in
Section~\ref{construction-proper_levi_saturated_BR_transfer_variant}
uses this family on the ambient perfect target and supplies its
strong central quotient. No strong factor iAM assertion is imported.

The lifting result used is Ruhstorfer,
\emph{Jordan decomposition for the Alperin--McKay conjecture},
\url{https://arxiv.org/abs/2010.04499}, \cite[Proposition~1.12]{Ruh20}.
It requires $\ge_b$ and lifts to covering blocks. Its use here is
distinct from Rossi's central-triple lift. The final regular-cover
verification supplies the source premises for that saturated-family
variant of Ruhstorfer's Theorem~2.12. A fixed covering block is
not asserted to be invariant under a companion that moves its
regular block orbit. The all-simple-subgraph hypothesis in his
Theorem~3.14 is not used.

\paragraph{The actual vector cover.}
In the natural orthogonal model the Levi has one possible
orthogonal zero-weight space $U$ and general-linear positive-weight
blocks. Group the latter into their \emph{original $F$-orbits},
before taking fixed points. Denote their orthogonal sums by
$V_1,\ldots,V_s$. Put
\begin{equation}
 \mathbf P_0=\Spin(U),\qquad
 \mathbf P_i=\{(A_{i,0},\ldots,A_{i,a_i-1},z_i):
                z_i^2=\prod_j\det A_{i,j}\}\quad (i>0).       \label{u-proper_spin_levi_block_lift-eq-1}
\end{equation}
The last group is the connected Spin preimage of the whole
positive-coordinate block product on $V_i$. Each $\mathbf P_i$
is an actual subgroup of $\Spin(U\perp\bigperp_i V_i)$, supported
on its displayed space. Write $k_i$ for its vector involution.
Zero-dimensional $U$ is omitted. A two-dimensional $U$ is a torus
and is included among the toral packets, so it is not distinguished
artificially from other rootless coordinates. For $\dim U\ge4$
the zero-weight scope of $\Z^\circ(\mathbf L)$ distinguishes it
from the nonzero general-linear scopes.

All factors in \eqref{u-proper_spin_levi_block_lift-eq-1} are $F$-stable. Multiplication in the even
Clifford algebra gives a central isogeny
\begin{equation}
 \mu:\mathbf P:=\prod_{i\in I}\mathbf P_i\longrightarrow\mathbf L,
 \qquad
 K=\ker\mu=
 \{(k_i^{u_i})_{i\in I}:u_i\in\mathbb F_2,
                                      \sum_i u_i=0\}.         \label{u-proper_spin_levi_block_lift-eq-2}
\end{equation}
Here $I$ includes the nonempty core, when present. Each factor
embedding is injective. Two distinct factor images intersect
precisely in the common vector involution. Thus
\begin{equation}
                         K\cap\mathbf P_i=1.                 \label{u-proper_spin_levi_block_lift-eq-3}
\end{equation}
Indeed the natural orthogonal images of two supported factors
intersect trivially; their Spin intersection is therefore the
kernel $\{1,k\}$ of the ambient Spin-to-$SO$ map. Multiplication
is onto the full Spin preimage of the orthogonal block Levi,
which proves \eqref{u-proper_spin_levi_block_lift-eq-2}. Formula \eqref{u-proper_spin_levi_block_lift-eq-2} concerns grouped packet preimages,
not a product of separate one-block square roots.

\begin{lemma}[Finite original-packet groups and the Lang quotient]\label{result-proper_spin_levi_block_lift-4e89728bfd}
Set $P_i=\mathbf P_i^F$, $P=\prod_iP_i$, and $N=\mu(P)$.
Then
\begin{equation}
 N\simeq P/K,\qquad N\lhd L:=\mathbf L^F,
 \qquad L/N\simeq H^1(F,K)=K/(F-1)K.                         \label{u-proper_spin_levi_block_lift-eq-4}
\end{equation}
For the grouped cover \eqref{u-proper_spin_levi_block_lift-eq-2}, $F$ fixes every $k_i$, so $F$ acts
trivially on $K$ and the last quotient is $K$ itself. In
particular $L/N$ is an abelian $2$-group.

For an original packet of length $a$, write $Q=p^h$,
$x=\epsilon Q$, $S_a(x)=1+x+\cdots+x^{a-1}$. In uniform signed
coordinates its factor is exactly
\begin{equation}
 P_i=\{(A,z): A\in GL_m^{\epsilon^a}(Q^a),\ z\in C_{Q-\epsilon},
                           z^2=(\det A)^{S_a(x)}\}.          \label{u-proper_spin_levi_block_lift-eq-5}
\end{equation}
For odd $a$ this is the determinant-root group
$R_{\rm big}=\{(A,u):u^2=\det A\}$ over $Q^a$, by
$z=u^{S_a(x)}$. For even $a$ it is
\begin{equation}
 H_i\times\langle k_i\rangle,\qquad
 H_i=\{A:\det A\text{ is square}\},
 \qquad (A,z)\mapsto(A,z(\det A)^{-S_a(x)/2}).              \label{u-proper_spin_levi_block_lift-eq-6}
\end{equation}
For a single negative wrap use instead the two simultaneous
equations $z^2=(\det A)^{S_a(Q)}$ and
$z^{Q-1}=(\det A)^{-1}$, with $A\in GU_m(Q^a)$.
The same odd isomorphism and even section apply.
\end{lemma}
\begin{proof}
Lang's theorem for connected $\mathbf P$ applied to \eqref{u-proper_spin_levi_block_lift-eq-2} gives
the exact sequence
\begin{equation}
 1\longrightarrow K^F\longrightarrow P
 \longrightarrow L\xrightarrow{\partial}H^1(F,K)
 \longrightarrow1,
 \qquad \partial(\mu(t))=[t^{-1}F(t)].                       \label{u-proper_spin_levi_block_lift-eq-7}
\end{equation}
The kernel is constant and $F$ fixes its vector generators,
so $K^F=K$. This proves \eqref{u-proper_spin_levi_block_lift-eq-4}, including normality, and gives the
actual rational correction rather than deleting it. Formulas
\eqref{u-proper_spin_levi_block_lift-eq-5}--\eqref{u-proper_spin_levi_block_lift-eq-6} are the signed-Norm calculation in
Section~\ref{construction-spin_norm_packet_fibres}. Their integer-power
maps commute with the specified field and inverse-transpose
operators. In a negative wrap the true period is
$F_p^{ah}(A,z)=(A^{-T},z^{-1})$, as in that note.

Taking fixed points of a product of geometric one-block covers
would be a different construction: in an even cycle its constant
tuple of vector involutions multiplies to $k^{a}=1$.
The grouped factor in \eqref{u-proper_spin_levi_block_lift-eq-1} instead contains the actual vector
involution $k_i$, which embeds as $k$. Thus the central $C_2$
in \eqref{u-proper_spin_levi_block_lift-eq-6} is retained, and \eqref{u-proper_spin_levi_block_lift-eq-3} remains true.
\end{proof}

\paragraph{Finite redundant factors.}
If a fixed factor $P_i$ consists only of $\{1,k_i\}$, its image
is already contained in every other nonempty factor. Omit these
redundant finite factors before applying the tensor argument.
The remaining product still maps onto the same $N$, has the
pairwise-vector kernel \eqref{u-proper_spin_levi_block_lift-eq-2}, and satisfies \eqref{u-proper_spin_levi_block_lift-eq-3}. The Lang quotient
continues to be computed with the \emph{original algebraic}
cover \eqref{u-proper_spin_levi_block_lift-eq-1}--\eqref{u-proper_spin_levi_block_lift-eq-2}; removing a finite factor does not remove an
algebraic torus from $\mathbf L$. If no larger factor remains,
$N$ and $L$ are $2$-groups and all odd-prime defects are zero.
That case needs no noncentral-defect lift.

\paragraph{The factor hypotheses.}
For each remaining $P_i$ and every block $e_i$ occurring below,
assume a chosen defect group $D_i$ has a unique maximal normal
abelian toral subgroup $Q_i$. Put $M_i=\N_{P_i}(Q_i)$ and let
$E_i$ be the unique block of $M_i$ with defect $D_i$ inducing
to $e_i$. Assume a height-zero map
\begin{equation}
 \varphi_i:\Irr_0(P_i,e_i)\longrightarrow\Irr_0(M_i,E_i)    \label{u-proper_spin_levi_block_lift-eq-8}
\end{equation}
preserving all central characters and satisfying full $\ge_b$
for the actual automorphisms of this factor induced by the
upper group. The maps are transported consistently between
isomorphic packets; their product is equivariant for every
actual allowed packet permutation. When $D_i$ is central,
the identity with $M_i=P_i$ is sufficient. The determinant-root
and even $H_i\times C_2$ input is the full criterion proved in
Section~\ref{construction-determinant_cover_block_assembly}, not a quotient
of a merely weak triple relation. The Spin-core input is a
separate lower-rank full-block statement.

Here ``full'' refers to the block equations at every intermediate
group in this ordinary character-triple relation. It does not add
the strong central-quotient clause for nonperfect factors. The
standalone finite theorem in
Section~\ref{construction-determinant_factor_finite_criterion_adversarial_audit}
establishes this unquotiented determinant-factor relation on its
actual groups. It uses a normalized associated cocycle and the
explicit common-defect ramification corner; it does not apply a
theorem whose standing hypotheses require a quasisimple universal
cover to a determinant fibre.

The upper group must preserve the displayed cover, meaning it
acts on $P$ by the actual restrictions to the injectively
embedded factor images, with consistent permutations. For the
natural orthogonal inner-diagonal, field and order-two graph
actions this follows from the weight scopes above. No raw field
generator is substituted for a Lang-transported companion.

\begin{lemma}[The characteristic base and the full normalizer]\label{result-proper_spin_levi_block_lift-d6ec840dbe}
Let $e\in\Bl(N)$ and lift it through $P\to N$ to a tensor block
$\widehat e=\bigotimes_i e_i$. Put
\[
 \widehat D_0=\prod_iD_i,\quad \widehat Q=\prod_iQ_i,\quad
 D_0=\mu(\widehat D_0),\quad Q=\mu(\widehat Q).
\]
Then $\mu$ is an isomorphism on these odd-order groups,
$D_0$ is a defect group of $e$, and $Q$ is the unique maximal
normal abelian subgroup of $D_0$. In particular $Q$ is
characteristic, and
\begin{equation}
 M:=\N_N(Q)=\mu\Bigl(\prod_iM_i\Bigr).                     \label{u-proper_spin_levi_block_lift-eq-9}
\end{equation}
For any actual upper group preserving \eqref{u-proper_spin_levi_block_lift-eq-2}, its full normalizer
of $Q$ is precisely the subgroup whose lifted action preserves
$\widehat Q$.
\end{lemma}
\begin{proof}
The kernel has order prime to $\ell$ and is central in $P$.
An odd subgroup of $N$ therefore has a unique odd lift: in its
central preimage the Sylow $\ell$-subgroup is unique. The tensor
block defects descend through the quotient block algebra.
If $A\lhd\prod_iD_i$ is abelian, its projection in each $D_i$
is normal abelian and is contained in $Q_i$. Thus
$A\le\prod_iQ_i$, proving uniqueness and characteristicity.
Conjugation preserves the unique odd lift, giving \eqref{u-proper_spin_levi_block_lift-eq-9} and the
assertion about the full upper normalizer. This does not replace
$Q$ by an ambient Sylow torus.
\end{proof}

\begin{lemma}[Every actual Lang tag centralizes the toral base]\label{result-proper_spin_levi_block_lift-b14f9960b7}
For these choices,
\begin{equation}
 L=N\C_L(Q).                                               \label{u-proper_spin_levi_block_lift-eq-10}
\end{equation}
For a regular embedding $\mathbf G\hookrightarrow
\widetilde{\mathbf G}$ and its corresponding regular Levi,
\begin{equation}
             \widetilde L=N\C_{\widetilde L}(Q).             \label{u-proper_spin_levi_block_lift-eq-11}
\end{equation}
\end{lemma}
\begin{proof}
Choose an $F$-stable maximal torus $\mathbf T_i$ of each factor
containing $Q_i$. Such a torus is part of the toral factor input;
it contains $k_i$. For any $\kappa=(\kappa_i)\in K$, Lang's
theorem in $\mathbf T_i$ supplies $t_i$ with
$t_i^{-1}F(t_i)=\kappa_i$. Then $l=\mu((t_i)_i)$ is rational,
centralizes $Q$, and has tag $\partial(l)=\kappa$ in \eqref{u-proper_spin_levi_block_lift-eq-7}.
This realizes every quotient tag in a source-centralizing
torus and proves \eqref{u-proper_spin_levi_block_lift-eq-10}.

The image $\mathbf T=\mu(\prod_i\mathbf T_i)$ is an
$F$-stable maximal torus of $\mathbf L$ containing $Q$.
Let $\widetilde{\mathbf T}=\mathbf T\Z(\widetilde{\mathbf G})$.
The connected torus $\mathbf T$ has trivial first Lang
cohomology; consequently $\widetilde T$ maps onto
$(\widetilde{\mathbf L}/\mathbf L)^F$, and
$\widetilde L=L\widetilde T$. Since $\widetilde T$ centralizes
$Q$, \eqref{u-proper_spin_levi_block_lift-eq-10} gives \eqref{u-proper_spin_levi_block_lift-eq-11}. All of these are actual subgroups and
actual finite elements; a representative's powers have not
been declared to be trivial.
\end{proof}

\begin{lemma}[The specific kernel descent, including blocks]\label{result-proper_spin_levi_block_lift-7635ad349c}
Let $X$ be a finite actual upper group containing $N$, preserving
the cover, and stabilizing $e$. Set $H=\N_X(Q)$.
The tensor of \eqref{u-proper_spin_levi_block_lift-eq-8} descends to an $H$-equivariant map
\begin{equation}
 \varphi:\Irr_0(N,e)\longrightarrow\Irr_0(M,E),             \label{u-proper_spin_levi_block_lift-eq-12}
\end{equation}
where $E$ is the unique $M$-block of defect $D_0$ with $E^N=e$,
and
\begin{equation}
             (X_\theta,N,\theta)\ge_b
                    (H_\theta,M,\varphi(\theta)).           \label{u-proper_spin_levi_block_lift-eq-13}
\end{equation}
This is descent for the particular kernel \eqref{u-proper_spin_levi_block_lift-eq-2}. It is not a
general weak-to-strong central-quotient assertion.
\end{lemma}
\begin{proof}
Since $k_i$ is central of $\ell'$-order, $e_i$ has one fixed
central label $\nu_i$ on $\langle k_i\rangle$. The tensor
block $\widehat e$ lies under the kernel-trivial idempotent
if and only if
\begin{equation}
                         \nu_i(k_i)=\nu_j(k_j)\quad(i,j).    \label{u-proper_spin_levi_block_lift-eq-14}
\end{equation}
The same holds for $\widehat E=\bigotimes_iE_i$, because \eqref{u-proper_spin_levi_block_lift-eq-8}
preserves these labels. Thus all tensor characters on both
sides kill $K$, and their quotient characters have unchanged
degrees and heights.

There is no need to assert an unconstructed central extension
of $X$. Its actual action lifts canonically to $P$ by the
injective factor embeddings. Work instead in the finite group
$\widehat X=P\rtimes X$, whose action on $P$ is that lift,
and put $\widehat H=\N_{\widehat X}(\widehat Q)$. The full
product and wreath character-triple construction applied to
\eqref{u-proper_spin_levi_block_lift-eq-8}, followed by the butterfly theorem for the induced action,
gives $\ge_b$ for $P\lhd\widehat X$ with local group
$\prod_iM_i$. The required product and wreath compatibility is
exactly LocalRep Proposition~2.18 and Theorems~2.21 and 4.6 as used in
Ruhstorfer's \cite[Proposition~3.8]{Ruh20}. These statements are
for arbitrary finite character triples; Theorem~2.21 requires only
that its base group be nontrivial, as every remaining factor is.
They impose no perfectness assumption on the determinant-root or
toral factors. The full block version of the Butterfly theorem is
included in Theorem~4.6. Its character-triple statement, Theorem~2.16,
requires equality of the induced automorphism groups and retains
the entire centralizer, rather than identifying that centralizer
with the centre of the base group. In particular the extra
centralizer kernel of $P\rtimes X$ is permitted. See the author's
\href{https://darstellungstheorie.uni-wuppertal.de/fileadmin/mathe/darstellungstheorie/LausanneBS_final.pdf}{original LocalRep manuscript},
Theorems~2.16 and 4.6, and the proof of the former. This construction
uses full factor $\ge_b$, not only a tensor of extension
characters. Restrict it to the actual subgroup and character
inertias in $\widehat X$.

The associated global and local projective representations
restrict on $P$ and $\prod_iM_i$ to the tensor representations.
By \eqref{u-proper_spin_levi_block_lift-eq-14} their matrices on $K$ are the identity. For an associated
representation $\mathcal P$, one has
$\mathcal P(gk)=\mathcal P(g)\mathcal P(k)=\mathcal P(g)$;
the analogous left identity also holds. Hence the projective
representations and their factor sets descend to the quotient.

The centralizer condition needs a separate check. First suppose
every remaining $P_i$ has a non-vector element. An element
of $\widehat X/K$ centralizing $P/K$ cannot permute two such
factor images: that non-vector element would belong to their
intersection $\langle k\rangle$. Once each factor is preserved,
$[g,P_i]\subseteq K\cap P_i=1$ by \eqref{u-proper_spin_levi_block_lift-eq-3}. In this case
\begin{equation}
 \C_{\widehat X/K}(P/K)=\C_{\widehat X}(P)K/K.              \label{u-proper_spin_levi_block_lift-eq-15}
\end{equation}

A finite toral or extra-vector factor can instead be only
$P_i=\langle k_i\rangle=C_2$. Its supported image is the
common vector subgroup, so quotient-centralizing elements
can permute several such factors invisibly. Formula \eqref{u-proper_spin_levi_block_lift-eq-15}
is not asserted for that presentation. Their maps are the
identity on their two linear characters, and \eqref{u-proper_spin_levi_block_lift-eq-14} makes all
their selected vector values the same $\varepsilon$.
The global and local tensor lines are therefore the identical
one-dimensional tensor of these characters. The canonical
place-permutation operator on that line is the identity on
both sides. In the product/wreath realization, remove this
invisible permutation from a quotient-centralizing element;
the remaining action fixes each supported factor and the
preceding $K\cap P_i=1$ argument applies. Thus both projective
matrices are the same scalar on every element of the full
quotient centralizer: their common factor set multiplies the
identity permutation operators by the already matched
centralizer scalar. Any actual central power word also has
the same $\varepsilon$ scalar. Restricting this construction
to the actual upper subgroup preserves that equality; a
pure place permutation need not belong to that subgroup.
This proves the scalar condition in this case too, without
discarding its connected algebraic scope or its Lang class.

Here is the block argument for \emph{every} intermediate group.
For $P\le U\le\widehat X_\theta$, the normal $\ell'$-kernel
idempotent
\begin{equation}
       e_K=|K|^{-1}\sum_{k\in K}k
       \quad\text{satisfies}\quad
                     \mathcal O U e_K\simeq\mathcal O(U/K). \label{u-proper_spin_levi_block_lift-eq-16}
\end{equation}
All characters under consideration lie in this summand.
Its primitive central idempotents are exactly the quotient
blocks, so block membership is preserved. To verify block
induction, let $T$ be any $\ell$-subgroup of $U$. Every element
centralizing $TK/K$ can be multiplied by a member of $K$ to
centralize $T$: $T$ and $T^u$ are Sylow complements in $KT$,
and after conjugating them together their induced automorphism
on $T$ is the identity since $T\cap K=1$. Consequently
\begin{equation}
       \C_{U/K}(TK/K)=\C_U(T)K/K.                            \label{u-proper_spin_levi_block_lift-eq-17}
\end{equation}
Moreover the orbit count for the $\ell$-group $T$ on $K$ gives
$|\C_K(T)|\equiv|K|\pmod\ell$. In residue characteristic
$\ell$, the Brauer image of $e_K$ is therefore
$e_{\C_K(T)}$. The quotient algebra isomorphisms of these
centralizer corners commute with Brauer maps: summing the
fixed representatives in each $K$-coset multiplies its
coefficient by $|\C_K(T)|/|K|=1$ in the residue field.
Thus corresponding quotient Brauer pairs and all their block
induction equations are precisely the images of those upstairs.
This proves the full intermediate condition for $\ge_b$.
Equation \eqref{u-proper_spin_levi_block_lift-eq-17} also transfers the defect-centralizer condition
$\C_{\widehat X_\theta}(T)\le\widehat H_\theta$.

Finally $\widehat X/K=(P/K)\rtimes X=N\rtimes X$.
The morphism $(n,x)\mapsto nx$ induces the same action on $N$
as the actual upper group $X$. Its inverse image of $\N_X(Q)$
is $\N_{N\rtimes X}(Q)$. The butterfly theorem now transfers
the descended full relation to \eqref{u-proper_spin_levi_block_lift-eq-13}. This also identifies the
local group as \eqref{u-proper_spin_levi_block_lift-eq-9}. Uniqueness of the correspondent block with
defect $D_0$ identifies the tensor-quotient block with $E$.
\end{proof}

\begin{lemma}[The precise Frattini hypotheses]\label{result-proper_spin_levi_block_lift-57cd2bea14}
With $X,e$ as above,
\begin{equation}
                X=NH,\qquad H=M\N_X(D_0).                  \label{u-proper_spin_levi_block_lift-eq-18}
\end{equation}
In addition $E$ is $H$-stable.
\end{lemma}
\begin{proof}
Since $e$ is $X$-stable, its defect groups are $N$-conjugate,
so $X=N\N_X(D_0)$. Characteristicity of $Q$ in $D_0$ gives
$\N_X(D_0)\le H$, proving the first equality. If $h\in H$,
choose $n\in N$ with $D_0^{hn}=D_0$. The unique characteristic
toral base of $D_0^h$ is $Q$, so $Q^n=Q$ and $n\in M$.
This proves the second equality. A member of $\N_X(D_0)$
stabilizes $E$ by uniqueness of the block with defect $D_0$
inducing to $e$; $M$ fixes its blocks by inner conjugation.
Thus $H$ fixes $E$ as claimed.
\end{proof}

\begin{theorem}[Actual covering-block lift on the inertia Levi]\label{result-proper_spin_levi_block_lift-04e0c5a9f6}
Let $c$ be a block of $L$, and choose $e\in\Bl(N)$ covered by
$c$. Let $A$ be an actual finite upper group stabilizing $c$
and preserving the factor cover. Put
\begin{equation}
 X=A_e,\qquad J=L_e=L\cap X,\qquad
 H=\N_X(Q),\qquad M_J=J\cap H=\N_J(Q).                     \label{u-proper_spin_levi_block_lift-eq-19}
\end{equation}
Let $c_J$ be the Fong--Reynolds block of $J$ corresponding
to $c$. A defect group can be chosen so that
\begin{equation}
                        D(c_J)=D(c)=D_0\le N.               \label{u-proper_spin_levi_block_lift-eq-20}
\end{equation}
Let $C_J\in\Bl(M_J\mid D_0)$ be the unique block with
$C_J^J=c_J$. There is a height-zero bijection
\begin{equation}
 \pi_J:\Irr_0(J,c_J)\longrightarrow\Irr_0(M_J,C_J),
 \qquad
 (X_\tau,J,\tau)\ge_b(H_\tau,M_J,\pi_J(\tau)).             \label{u-proper_spin_levi_block_lift-eq-21}
\end{equation}
It has the equivariance asserted in Proposition
\cite[Proposition~1.12]{Ruh20} and in particular under the actual
block/source normalizer relevant to this covering block.
\end{theorem}
\begin{proof}
$N\lhd X$, $J\lhd X$, and $N\le J$; normality of $J$ follows
from $L\lhd A$ and $J=L\cap X$. The block $e$ is $X$-stable
by definition. By \eqref{u-proper_spin_levi_block_lift-eq-4}, every $\ell$-subgroup of $L$ lies in
$N$. The normal-subgroup defect theorem permits the choice
$D(c_J)\cap N=D_0$; hence its defect group equals $D_0$.
Fong--Reynolds preserves the same defect group, proving \eqref{u-proper_spin_levi_block_lift-eq-20}.
The subgroup $M_J$ contains $\N_J(D_0)$ since $Q$ is
characteristic in $D_0$, so the block $C_J$ exists and is
unique by Brauer correspondence and block induction.

All hypotheses of the primary proposition are now verified:
$X=NH$ and $H=M\N_X(D_0)$ are \eqref{u-proper_spin_levi_block_lift-eq-18}, $E^N=e$ holds by
construction, \eqref{u-proper_spin_levi_block_lift-eq-12} is $\N_X(D_0,E)$-equivariant, and \eqref{u-proper_spin_levi_block_lift-eq-13} is
its required full block-triple relation. Use that proposition
with exactly $N,X,H,J,c_J,D_0,C_J$. It gives \eqref{u-proper_spin_levi_block_lift-eq-21}.
The $2$-group Lang quotient has not been dropped; it is the
actual intermediate quotient $J/N$ to which the proposition
has been applied.
\end{proof}

\begin{proposition}[Fong--Reynolds back to the actual Levi]\label{result-proper_spin_levi_block_lift-a647fe31c9}
Put $M_L=\N_L(Q)$, and let $C$ be the block of $M_L$ with
defect $D_0$ and $C^L=c$. Then
\begin{equation}
 \Omega_c\bigl(\operatorname{Ind}_J^L\tau\bigr)
       =\operatorname{Ind}_{M_J}^{M_L}\pi_J(\tau)            \label{u-proper_spin_levi_block_lift-eq-22}
\end{equation}
is a height-zero bijection for the actual blocks $c,C$.
It satisfies full block character-triple relations for the
actual upper group and $Q$-normalizer.
\end{proposition}
\begin{proof}
Equation \eqref{u-proper_spin_levi_block_lift-eq-10} implies $L=J M_L$. For $m\in M_L$,
$E^m=E$ if and only if $e^m=e$: one implication follows
from $E^N=e$, and the other from the uniqueness used in
\eqref{u-proper_spin_levi_block_lift-eq-18}. Hence the inertia group of $E$ in $M_L$ is precisely
$M_J$. Its Fong--Reynolds block corresponding to $C$ is $C_J$:
the defect is $D_0$, and the same Brauer pair induces to $c_J$.
Both inductions in \eqref{u-proper_spin_levi_block_lift-eq-22} are therefore the actual
Fong--Reynolds character bijections. Their indices are powers
of two, so heights are unchanged.

As $c$ covers the single $L$-orbit of $e$, $A=L X$.
Together with \eqref{u-proper_spin_levi_block_lift-eq-18}, this gives
$\N_A(Q)=M_L H$. For a character $\chi=\operatorname{Ind}_J^L
\tau$, its unique $e$-component is the Clifford/Fong--Reynolds
character $\tau$. Restoring that component shows
$A_\chi=L X_\tau$. The identical local argument gives
$\N_A(Q)_{\Omega_c(\chi)}=M_L H_{\pi_J(\tau)}$.
Thus the character-triple induction theorem applies to \eqref{u-proper_spin_levi_block_lift-eq-21},
with intersections $L\cap X_\tau=J$ and
$M_L\cap H_{\pi_J(\tau)}=M_J$. This is the full block
induction theorem cited as JEMS Theorem~3.14 in the primary
proof of Proposition \cite[Proposition~1.12]{Ruh20}.

One can also see explicitly why its block clause persists.
For any intermediate upper group, the sum of the conjugates
of $e$ cuts out its covering-block summand. The $e$ corner is
the group algebra of the inertia subgroup with idempotent $e$;
the full orbit summand is its matrix algebra, using coset
representatives. These are the Fong--Reynolds corners on both
sides. They identify corresponding primitive block idempotents
and their Brauer pairs. Consequently the intermediate block
equations in \eqref{u-proper_spin_levi_block_lift-eq-21} induce to the same equations after \eqref{u-proper_spin_levi_block_lift-eq-22}.
This proves $\ge_b$, not just the central-triple assertion.
\end{proof}

\paragraph{Coherent regular-cover maps.}
In using the lifting proposition choose its maps on all
intermediate groups from the \emph{same associated projective
representations}. For a source character $\theta$ their formula
on its inertia group is
\begin{equation}
       \mathcal P|_U\otimes\mathcal Q
          \longmapsto\mathcal P'|_{U\cap H}\otimes
                                      \mathcal Q|_{U\cap H}, \label{u-proper_spin_levi_block_lift-eq-23}
\end{equation}
followed by Clifford induction. These maps commute with
restriction and induction and satisfy
\begin{equation}
       \sigma_U(\alpha\nu)=\sigma_U(\alpha)\,
                                    \nu|_{U\cap H}
                         \quad(\nu\in\Lin(U/N)).            \label{u-proper_spin_levi_block_lift-eq-24}
\end{equation}
They retain the character of the actual centralizer of $N$.
These are the character-triple properties recorded in the
primary source before Proposition \cite[Proposition~1.12]{Ruh20}.
Choosing representatives of the $H$-orbits and transporting
them gives equivariance; stabilizer independence is the
conjugacy naturality of \eqref{u-proper_spin_levi_block_lift-eq-23}. Thus independently choosing a
new bijection for each regular covering block is unnecessary.

\begin{theorem}[The coherent source family for regular BR transfer]\label{result-proper_spin_levi_block_lift-26f6fe0f2e}
Assume the factor inputs \eqref{u-proper_spin_levi_block_lift-eq-8} for the actual upper action of
$\widetilde L\mathcal A$, and the equivariant cover hypothesis.
The construction above gives a single coherent family of maps
on all transported covering blocks, with the regular-fibre,
conditional-extension and intermediate block properties below,
at the same $Q$.
Consequently, if $c$ is the block in the proper minimal Levi
corresponding to an ambient block $B$ under the actual
Bonnaf\'e--Rouquier Morita equivalence, the saturated-family
transfer theorem in
Section~\ref{construction-proper_levi_saturated_BR_transfer_variant}
supplies the five ambient finite premises, subject to its separately
stated primary global regular-extension and good-origin inputs.
Its finite completion in Section~\ref{sec:schur-ending} gives a
strong blockwise correspondence in
Definition~\ref{def:strong-blockwise-correspondence} at
$M=\N_G(Q)$. Propositions~\ref{prop:ordinary-fixed-defect-map}
and \ref{prop:ordinary-original-lift} provide the whole fixed-defect
and original projective trace conclusion. In the source induction,
only the coherent family and its source, regular-fibre and inner
block equations are used before this finite completion.
\end{theorem}
\begin{proof}
For the regular construction take the full actual upper
group $U=\widetilde L\mathcal A$ and $X=U_e$, rather than
only $(U_c)_e$. Then both $J=L_e$ and
$\widetilde J=\widetilde L_e$ are normal in $X$, and
$\widetilde J\le X$. The normal-subgroup proposition does not
require a chosen covering block $c_J$ to be $X$-stable.
Construct its maps simultaneously for all covering blocks
and then restrict to the specified block $c$. This also
accommodates regular elements moving $c$ and defines the
orbit map on all regular characters covering $c$.

For the regular family, apply the same normal-subgroup construction to
$\widetilde J=\widetilde L_e$. It is normal in the actual
upper stabilizer of $e$, contains $N$, and \eqref{u-proper_spin_levi_block_lift-eq-11} gives the
same global/local Fong--Reynolds equations. The regular
covering-block defect may have an additional central
$\ell$-part; the proposition permits this, requiring only
$\widetilde D\cap N=D_0$. The normalizer calculation is
literal: normality of $N$ implies
that every element of $\N_{\widetilde L_e}(\widetilde D)$
normalizes $D_0$, and characteristic $Q$ in $D_0$ gives
$\N_{\widetilde L_e}(\widetilde D)\le
\N_{\widetilde L_e}(Q)$. Hence the required regular local
covering block exists in the displayed subgroup.
In a regular embedding the quotient
$\widetilde L/L\Z(\widetilde G)$ is two-primary. Its
$\ell$-part is therefore represented by the central scalar
group, and covering defect orders satisfy
$|\widetilde D|_\ell=|D_0|_\ell|\widetilde L:L|_\ell$.
The Clifford degree ratios are two-primary. The extra
central defect and extra group order cancel in the height
formula, so these are exactly the regular characters covering
the prescribed height-zero sets. Equations \eqref{u-proper_spin_levi_block_lift-eq-23}--\eqref{u-proper_spin_levi_block_lift-eq-24} give
\begin{equation}
 \widetilde\Omega_c:
 \Irr(\widetilde L\mid\Irr_0(c))
       \longrightarrow
 \Irr(\N_{\widetilde L}(Q)\mid\Irr_0(C)).                   \label{u-proper_spin_levi_block_lift-eq-25}
\end{equation}
Every character of $\widetilde L/L$ kills $N$, so \eqref{u-proper_spin_levi_block_lift-eq-24} gives
the \emph{full} quotient-linear covariance in (i).
Actual companion equivariance follows by the same transport.
This means equivariance of the whole transported family. For a
single regular fibre \eqref{u-proper_spin_levi_block_lift-eq-25}, the acting companion subgroup is
\[
 \mathcal A_C=\{a\in\mathcal A:c^a\in c^{\widetilde L}\}.
\]
The family gives the map at the conjugate block for other
companions; it does not make that fixed fibre a domain for the
whole $\mathcal A$. Equation \eqref{u-proper_spin_levi_block_lift-eq-11} gives
$\widetilde L=L\N_{\widetilde L}(Q)$, so each regular block
translate can be represented by an actual $Q$-normalizer,
with its local block translated by the same element.
The group $\Z(\widetilde G)$ centralizes $N$; its character
is retained by \eqref{u-proper_spin_levi_block_lift-eq-23}, giving the stated central-value condition.

For the ordinary/regular fibre property, use \eqref{u-proper_spin_levi_block_lift-eq-22}.
Restriction compatibility of \eqref{u-proper_spin_levi_block_lift-eq-23} gives
the exact covering-fibre equality
\begin{equation}
 \widetilde\Omega_c\bigl(\Irr(\widetilde L\mid\chi)\bigr)
       =\Irr(\N_{\widetilde L}(Q)\mid\Omega_c(\chi)).       \label{u-proper_spin_levi_block_lift-eq-26}
\end{equation}
The full relation for \eqref{u-proper_spin_levi_block_lift-eq-22} proves the conditional extension
assertion: if $\chi$ has a genuine extension to a specified
actual subgroup, the associated global multiplier is a
coboundary there. The identical local multiplier is the same
coboundary on its $Q$-normalizer, and gives a genuine local
extension. This retains all actual mixed diagonal--field
and defining-period relations.

For the intermediate source-block property, let $\widetilde\chi$ cover $\chi$ and let
$\chi_0$ be its Clifford correspondent in
$\widetilde L_\chi$. Induction/restriction compatibility of
\eqref{u-proper_spin_levi_block_lift-eq-23}, together with \eqref{u-proper_spin_levi_block_lift-eq-26}, identifies its image with the
Clifford correspondent $\psi_0$ of
$\widetilde\Omega_c(\widetilde\chi)$ in
$\N_{\widetilde L}(Q)_{\Omega_c(\chi)}$. The full block clause
of the relation for \eqref{u-proper_spin_levi_block_lift-eq-22}, applied to the intermediate group
$\widetilde L_\chi$, gives exactly
\begin{equation}
                         \bl(\psi_0)^{\widetilde L_\chi}
                                      =\bl(\chi_0).          \label{u-proper_spin_levi_block_lift-eq-27}
\end{equation}
This clause comes from \eqref{u-proper_spin_levi_block_lift-eq-16}--\eqref{u-proper_spin_levi_block_lift-eq-17}, the full normal-subgroup
proposition, and Fong--Reynolds corners. It is not inferred
from central characters or from $\ge_c$ alone. Equations
\eqref{u-proper_spin_levi_block_lift-eq-25}, \eqref{u-proper_spin_levi_block_lift-eq-26}, \eqref{u-proper_spin_levi_block_lift-eq-27}, with the coherent transport \eqref{u-proper_spin_levi_block_lift-eq-23}, are the
source-family premises of
Section~\ref{construction-proper_levi_saturated_BR_transfer_variant}.
Its diagonal-complex Mackey equation identifies the returning
regular source-block orbit with the ambient one. Its proof then
discharges all five finite iAM premises on the actual returning
subgroups, including local regular multiplicity one and every
intermediate ambient block equation. For the subsequent strong conclusion it first uses the actual
Schur realization in Section~\ref{sec:schur-ending}, transports
these inner equations by Lemma~\ref{schur-lem:diagonal}, and
verifies the additional central-Sylow hypothesis by
Lemma~\ref{schur-lem:sylow} when required.
Proposition~\ref{schur-prop:ending} then applies the complete
nonabelian block-lift argument of Section~\ref{sec:finite}.
Its outer quotient is cyclic in twisted type and a subgroup of
$S_3\times C_f$ in untwisted type; no such assertion about the
raw companion alone replaces the Schur-group hypotheses.
The source induction uses only the coherent family and the five
premises before this completion. Thus the conclusion does not
rely on claiming the printed fixed-domain equivariance in
Theorem~2.12(i) for a nonstable $c$.
\end{proof}

\paragraph{Exact scope of the ordinary type-$D$ upper action.}
For $n\ge5$, the natural orthogonal actions above include the
ordinary graph group, all field actions, all inner-diagonal
actions and the actual packet permutations. For $D_4$, an
order-three triality companion need not preserve the vector
cover \eqref{u-proper_spin_levi_block_lift-eq-2}: it can change the vector central direction or the
natural packet scopes. It is not covered merely by calling
it another field/graph operator.

The proof works equally for any \emph{equivariant connected
product cover with a two-primary kernel}, provided that
$K\cap P_i=1$, quotient-centralizing upper elements cannot
permute factor images with a non-kernel element, the identical
one-dimensional construction above handles any invisible
permutations of kernel-only identity factors, the toral Lang realization
is valid, and the full factor maps are available. For example
the triality-stable $A_1^3$ Levi can use the canonical cover
$SL_2^3\times\Z^\circ(\mathbf L)\to\mathbf L$; its kernel
is two-primary and triality permutes the three $A_1$ factors.
For such a cover \eqref{u-proper_spin_levi_block_lift-eq-14} is replaced by the literal condition
that the tensor central character kill $K$; the rest of the
proof is unchanged. The finite descent also works for an
$\ell'$ kernel of odd order: use $K^F$, retain the actual
Lang cokernel $H^1(F,K)$, and replace each two-primary index
argument by its coprime-index version. The finite verification and the intrinsic $D_4$ covers
are given in Section~\ref{construction-d4-coprime-cover}.
In particular an intrinsic $SL_3\times\Z^\circ(\mathbf L)$
cover has kernel of order three and is permitted at
$\ell\ge5$. At $\ell=3$ it cannot be substituted in this
coprime-kernel proof.

\paragraph{The small Spin core dependency.}
The remaining core of a proper Levi can have rank three.
Its adjoint dual is $PGL_4$. Up to a scalar, its noncentral
algebraically quasi-isolated semisimple lifts have either
\begin{equation}
  \tau\{1,-1\}\text{ with multiplicities }(2,2),\qquad
  \tau\{1,i,-1,-i\}\text{ with multiplicities }(1,1,1,1).   \label{u-proper_spin_levi_block_lift-eq-28}
\end{equation}
Indeed the projective-centralizer scalar multipliers form a
cyclic group of order dividing four. Its spectrum orbits
give invariant block decompositions; quasi-isolation forces
one orbit and equal multiplicities. The two nontrivial
possibilities are \eqref{u-proper_spin_levi_block_lift-eq-28}. Rational \emph{strict} quasi-isolation
and Frobenius affine permutations of these eigenvalues still
have to be checked; algebraic quasi-isolation does not supply
the full rational component group automatically.

Thus a proper-Levi proof requires the full-$\ge_b$ canonical
maps for the actual required rational rows in \eqref{u-proper_spin_levi_block_lift-eq-28}. The
decorated cyclic and literal-Sylow-toral cases are useful
parts of that input, but do not by themselves cover every
row. Once that separate input is supplied, nonquasi-isolated
$A_3$ rows may themselves use the present finite proper-Levi
lift and the direct regular BR criterion: their proper
Levis have lower orthogonal cores and determinant packets.
This avoids asserting an arbitrary type-$A$ iAM theorem
at three from a theorem stated only at primes at least five.

\endgroup

\subsection{The exact returning regular block family}\label{construction-proper_levi_saturated_BR_transfer_variant}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi

\paragraph{The quantifier being repaired.}
The printed Ruhstorfer Theorem~2.12(i) describes a map on
$\Irr(\widetilde L\mid\Irr_0(c))$ as equivariant for
$\hat M_L=\N_{L\mathcal A}(Q)$, without a block stabilizer.
That fixed domain need not be stable when a companion moves
$c$ outside its $\widetilde L$-orbit. The actual proper-Levi
construction supplies a simultaneous map on a saturated
family of blocks. The theorem below proves the required
ambient conclusion from that precise hypothesis. It does
not assert the stronger fixed-domain invariance.

The primary inputs are Ruhstorfer,
\href{https://arxiv.org/abs/2010.04499v2}
{\emph{Jordan decomposition for the Alperin--McKay conjecture}},
\cite[Theorem~2.1]{Ruh20}, the actual companion tests in
Sections~2.3--2.4, and the proof of Theorem~2.12, particularly
\cite[Lemma~2.14]{Ruh20}; and its companion paper
\href{https://arxiv.org/abs/2010.04468}
{\emph{Equivariant Bonnaf\'e--Rouquier equivalences}},
the regular/intermediate diagonal complexes and the global
and local equivalences. The rational-centralizer upper
comparisons needed here are proved in
Theorem~\ref{br-thm:HFupper} and
Lemma~\ref{br-lem:localHF}.
All extension comparisons below use the coefficient field
$K$ of characteristic zero. In particular an order-three
diagram operator is invertible at $\ell=3$. Integral
Brauer localization is used separately on the underlying
BR complexes; no integral triality extension is inferred.
For the final nonabelian finite correction we use the
quantified Hall--Murai outer lemma in
Section~\ref{sec:finite}, independently checked in
Section~\ref{sec:finite}.
It handles every actual companion inertia, cyclic in
twisted type and a subgroup of $S_3\times C_f$ in
untwisted type, including mixed graph--field quotients
at three. Thus no assertion that every such
quotient is the full direct product used in the printed
nonabelian part of Theorem~2.1 is needed.

\paragraph{Exact hypotheses.}
Let $G=\mathbf G^F$ be the simply connected ordinary
type-$D$ universal target, with regular embedding
$G\le\widetilde G$ and standard graph--field group $E$.
Let $B$ be a nonzero-defect block with canonical label $s$
and proper minimal rational Levi $\mathbf L^*$ containing
$H_F(s)=\C^\circ_{\mathbf G^*}(s)\C_{(\mathbf G^*)^{F^*}}(s)$.
Use the actual primal $L$, regular Levi $\widetilde L$,
and transported companion group $\mathcal A$ of the
primary construction. Let $c$ be its BR-corresponding
block. Let $D\le L$ be the common defect and let
$Q\le D$ be nontrivial and characteristic in $D$.
Write
\begin{equation}
 M_L=\N_L(Q),\quad \widetilde M_L=\N_{\widetilde L}(Q),
 \quad M=\N_G(Q),\quad \widetilde M=\N_{\widetilde G}(Q).
                                                               \label{u-proper_levi_saturated_BR_transfer_variant-eq-1}
\end{equation}
The proper finite gluing supplies
$\widetilde L=L\widetilde M_L$ and a full family of maps
$\varphi_{c'}$ on ordinary blocks, with a regular lift
$\widetilde\varphi$ on their $\widetilde L\mathcal A$-saturation.
Require the following actual family properties:

\begin{enumerate}
\item The ordinary maps are equivariant on block/source
normalizers and are transported to every conjugate block.
The regular map commutes with every returning companion
and every $\Lin(\widetilde L/L)$, preserves the character
of $\Z(\widetilde G)$, and satisfies the exact covering-fibre
equality above each ordinary character.
\item The maps come from the same associated projective
pairs at all intermediate groups. They preserve restriction
and induction multiplicities. If an ordinary character
extends to any actual subgroup of $L\mathcal A$, its image
extends to that subgroup's $Q$-normalizer.
\item For every regular Clifford correspondent $\theta_0$
at $\widetilde L_\theta$, its matching local correspondent
$\zeta_0$ satisfies
$\bl(\zeta_0)^{\widetilde L_\theta}=\bl(\theta_0)$.
\end{enumerate}

These are hypotheses about a \emph{single coherent family},
not independent choices of fixed-block bijections. They
are supplied, conditionally on the full factor maps, by
the product/kernel/normal-cover/Fong--Reynolds construction
in the finite source-family clauses of
Section~\ref{construction-proper_spin_levi_block_lift}. Their subsequent
ambient application is not a premise of the theorem below.
Global regular maximal extendibility and the global good
origin theorem for the target are independent primary
inputs, as in the proof of Ruhstorfer Theorem~2.12.

\begin{lemma}[The exact returning regular block family]\label{result-proper_levi_saturated_BR_transfer_variant-2ea59ade94}
Put
\begin{equation}
 \mathcal A_C=\{a\in\mathcal A:c^a\in c^{\widetilde L}\}.
                                                               \label{u-proper_levi_saturated_BR_transfer_variant-eq-2}
\end{equation}
It is a subgroup, the regular fibre above $c$ is stable
under $\N_{L\mathcal A_C}(Q)$, and
\begin{equation}
 B^a\in B^{\widetilde G}\quad\Longleftrightarrow\quad
 c^a\in c^{\widetilde L}\qquad(a\in\mathcal A).            \label{u-proper_levi_saturated_BR_transfer_variant-eq-3}
\end{equation}
In particular the projection of the full ambient
$B$-stabilizer, after removing inner-diagonal action,
is contained in $\mathcal A_C$. No returning outer
automorphism is omitted by \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-2}.
\end{lemma}
\begin{proof}
The group $\mathcal A$ normalizes $\widetilde L$, so
it acts on the set of $\widetilde L$-orbits of blocks;
\eqref{u-proper_levi_saturated_BR_transfer_variant-eq-2} is the stabilizer of one orbit. The regular fibre
above $c$ depends only on that orbit, by ordinary
Clifford theory for blocks. Quotient-linear twisting
kills $L$ and preserves the fibre.

For clarity, \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-3} follows from the actual regular BR
complex rather than from a formal series parameter.
Put
\[
 C=G\Gamma_c(Y_U^G,\mathcal O)^{\rm red}e_s^L.
\]
It has its actual diagonal $\widetilde L$ action, and
induction from $(G\times L^{\rm opp})\Delta\widetilde L$
gives the regular DL complex. Mackey restriction of
this induced diagonal module gives, on its ordinary
character family,
\begin{equation}
 \operatorname{Res}_G\,\widetilde R(\widetilde\theta)
    =R\bigl(\operatorname{Res}_L\widetilde\theta\bigr).
                                                               \label{u-proper_levi_saturated_BR_transfer_variant-eq-4}
\end{equation}
The common cohomological sign is removed by the actual
BR Morita normalization, so coefficients in \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-4} are
the same positive multiplicities. The support on the
right is one $\widetilde L$-orbit of ordinary characters;
the support on the left is its corresponding
$\widetilde G$-orbit. Choosing a regular character
over $c$ identifies the block orbits. Equivariance
of the base and regular BR maps under each actual
$a\in\mathcal A$ proves \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-3}. This is the regular
diagonal construction used in the primary proof of
\cite[Lemma~2.14]{Ruh20}, with its companion-paper
Lemma~1.9 and ordinary equivariance Lemma~2.23.
The local induced diagonal complex gives the identical
restriction equation for the $Q$-normalizers.

Finally every $\widetilde L$-translate of $c$ is realized
by $\widetilde M_L$: $\widetilde L=L\widetilde M_L$,
and inner $L$ fixes its blocks. The same representative
transports the local correspondent $C_Q$. Thus no
extra motion of $Q$ is introduced when restoring a
returning source block. If an actual ambient element
$\delta a$ fixes $B$, with $\delta\in\widetilde G$,
then $B^a\in B^{\widetilde G}$; \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-3} proves the final
assertion.
\end{proof}

\begin{theorem}[Saturated-family BR transfer]\label{result-proper_levi_saturated_BR_transfer_variant-c9fadb1883}
Under the stated hypotheses the map
\begin{equation}
 \Psi=R_{\rm loc}\circ\varphi_c\circ R^{-1}:
       \Irr_0(G,B)\longrightarrow\Irr_0(M,B_Q)             \label{u-proper_levi_saturated_BR_transfer_variant-eq-5}
\end{equation}
is a strong iAM-bijection. This conclusion uses only
saturated-family equivariance and the actual returning
inertias, and holds at every odd $\ell\ne p$, including
three. It does not require the domain over $c$ to be
stable under the larger $\N_{L\mathcal A}(Q)$.
\end{theorem}
\begin{proof}
The base and local BR Morita maps in \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-5} preserve heights.
The primary normalizer equation is
\begin{equation}
 \N_{\widetilde G\mathcal A}(Q,B_Q)
       =M\N_{\widetilde L\mathcal A}(Q,C_Q).               \label{u-proper_levi_saturated_BR_transfer_variant-eq-6}
\end{equation}
It and the ordinary family map prove full normalizer
equivariance of \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-5}. This equation identifies the
actual ambient upper image with the source upper;
it is not an assertion about a bare abstract
graph--field quotient. The standard $E$ and the
transported $\mathcal A$ models are compared by the
actual companion tests of primary Sections~2.3--2.4.
Equation \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-3} ensures that every element needed in
\eqref{u-proper_levi_saturated_BR_transfer_variant-eq-6} is in the returning family of \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-2}.

We verify all five premises of the finite
Ruhstorfer Theorem~2.1. Choose a global good origin
$\chi$ in its regular orbit; the family includes
all required diagonal translates of $B,c$.
Set $\psi=\Psi(\chi)$, $\theta=R^{-1}(\chi)$ and
$\zeta=\varphi_c(\theta)$.

\emph{First premise.} The independent global theorem
gives
\begin{equation}
 (\widetilde G E)_\chi=\widetilde G_\chi E_\chi,
 \qquad \chi\text{ extends to }(GE)_\chi.                 \label{u-proper_levi_saturated_BR_transfer_variant-eq-7}
\end{equation}
The actual companion comparison makes this equivalent
to the extension tests in the $\mathcal A$ model.
A returning companion fixes $\theta$, since the
ordinary BR map is equivariant; hence it fixes $c$
and belongs to \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-2}. There is no appeal to equivariance
on a nonstable fixed-block domain.

\emph{Second premise.} The rational-centralizer upper
comparison in Theorem~\ref{br-thm:HFupper} transports
the global extension in
\eqref{u-proper_levi_saturated_BR_transfer_variant-eq-7}
to the actual source inertia. The family hypothesis
then transports it to $\zeta$, and
Lemma~\ref{br-lem:localHF} transports that extension
to $\psi$. These functors are taken on the returning
family of \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-2}.
For split $D_4$, apply these characteristic-zero
comparisons to the commuting corrected Sylow tests
of Section~\ref{sec:commuting-sylow-tests}.
Proposition~\ref{syl-prop:full-returning-extension}
then gives the extension at the whole local inertia.
This includes the test of order three when $\ell=3$,
with its actual inner correction and finite power word.

Equivariance of \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-5} gives
\begin{equation}
 (\widetilde G E)_\chi
       =G(\widetilde M\N_{GE}(Q))_\psi.                   \label{u-proper_levi_saturated_BR_transfer_variant-eq-8}
\end{equation}
Indeed an upper element fixing $\chi$ fixes $B$;
block defect conjugacy and characteristicity of
$Q$ give a correction in $G$ into its $Q$-normalizer.
There \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-5} forces it to fix $\psi$. The converse is
the same equivariance. Now \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-7}--\eqref{u-proper_levi_saturated_BR_transfer_variant-eq-8} show that a
stabilizing product of a regular local element and
a graph--field local element stabilizes the two
parts separately: its graph projection fixes
$\chi$, and inner $G$ does not change $\chi$.
Applying \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-5} again shows that each corrected local
part fixes $\psi$. Thus
\begin{equation}
 (\widetilde M\N_{GE}(Q))_\psi
       =\widetilde M_\psi\N_{GE}(Q)_\psi,
 \quad \psi\text{ extends to }\N_{GE}(Q)_\psi.            \label{u-proper_levi_saturated_BR_transfer_variant-eq-9}
\end{equation}
This proves the second premise, and \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-8} is exactly
the third. No pure-field or pure-graph stabilizer
is substituted for an actual returning mixed word.

\emph{Fourth premise.} Compose the regular BR maps
with the same regular source family map to obtain
$\widetilde\Psi$. Equation \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-4}, its local analogue,
and the full source character-triple restriction
rule preserve the actual Clifford multiplicities.
Global regular maximal extendibility therefore
implies local regular multiplicity one on the whole
family: start with an extension of $\chi$ to
$T=\widetilde G_\chi$, transport its intermediate
BR correspondent to an extension of $\theta$,
use the source full relation to extend $\zeta$,
and use the local intermediate BR correspondence
to extend $\psi$ to $\widetilde M_\psi$.
Equivalently, the three restriction identities
preserve the common coefficient one. This argument
uses the actual functors and the full source
relation, not self-twist counts.

Choose these matched extensions $\widehat\chi$ and
$\widehat\psi$. For $m\in\N_{GE}(Q)_\psi$,
$\widehat\chi^m=\widehat\chi\nu_m$ for a linear
$\nu_m$ of $T/G$. Extend it to the finite abelian
$\widetilde G/G$. Full source linear covariance
and primary BR \cite[Lemma~2.9]{Ruh20} give, after
Clifford extraction,
\begin{equation}
 \widehat\psi^m=\widehat\psi\,
                  \nu_m|_{\widetilde M_\psi}.             \label{u-proper_levi_saturated_BR_transfer_variant-eq-10}
\end{equation}
Every returning $m$ acts on the saturated source
fibre by \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-3},\eqref{u-proper_levi_saturated_BR_transfer_variant-eq-6}, so this equality uses the same
map on both sides. The choice of extension of
$\nu_m$ changes neither restriction in \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-10}.
The source preserves $\Z(\widetilde G)$, and the
diagonal central action on the global and local
DL varieties is trivial. Primary
\cite[Lemma~2.10]{Ruh20} therefore gives the common
central character. This proves the fourth premise.

\emph{Fifth premise.} Let
$T_L=T\cap\widetilde L=\widetilde L_\theta$.
The actual quotient $\widetilde L/L\simeq
\widetilde G/G$, the fibre equalities and \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-8} give
\begin{equation}
 T=G\widetilde M_\psi,\qquad
 \N_T(Q)=\widetilde M_\psi,
 \quad T_L=L\N_{T_L}(Q).                                 \label{u-proper_levi_saturated_BR_transfer_variant-eq-11}
\end{equation}
At $T,T_L$ use the actual intermediate complex
\begin{equation}
 C_T=\operatorname{Ind}_{(G\times L^{\rm opp})\Delta T_L}
                    ^{T\times T_L^{\rm opp}}(C c).
                                                               \label{u-proper_levi_saturated_BR_transfer_variant-eq-12}
\end{equation}
The primary proof of \cite[Lemma~2.14]{Ruh20}
and companion Lemma~1.9 show that this is the
splendid Rickard equivalence on the orbit corners.
Its cohomology is concentrated in the BR degree;
companion Theorem~1.7 makes that cohomology a
Morita bimodule. Thus its character map $R_T$
takes the source Clifford correspondent
$\widehat\theta$ to $\widehat\chi$.

The local counterpart is induced from
$\operatorname{Br}_{\Delta Q}(C_T)$. Companion
Proposition~1.12, the ordinary lifted local
complex and Lemma~1.11/Corollary~1.6 in the
primary proof give its local Morita map
$R_{T,\rm loc}$. The actual induced diagonal
module has the local restriction and induction
identity \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-4}. Hence $R_{T,\rm loc}^{-1}
(\widehat\psi)$ is the \emph{same} source local
Clifford correspondent $\widehat\zeta$ as in
the family hypothesis, not another local lift.
That hypothesis gives
\begin{equation}
 \bl(\widehat\zeta)^{T_L}
                  =\bl(\widehat\theta).                  \label{u-proper_levi_saturated_BR_transfer_variant-eq-13}
\end{equation}
The integral Brauer localization of the same
complex \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-12} carries this Harris--Kn\"orr pair
to the ambient one, exactly as in companion
Remark~1.21 and the primary intermediate proof.
Consequently
\begin{equation}
 \bl(\widehat\psi)^T=\bl(\widehat\chi).                   \label{u-proper_levi_saturated_BR_transfer_variant-eq-14}
\end{equation}
This argument uses actual block corners and their
Brauer complexes; equal central characters would
not imply \eqref{u-proper_levi_saturated_BR_transfer_variant-eq-14}. No order-three integral companion
action was used to obtain this corner equation.
Since $T/G$ is abelian and both characters are
actual extensions, primary
\cite[Lemma~2.2]{Ruh20} now gives, for every
$G\le V\le T$,
\begin{equation}
 \bl(\operatorname{Res}_V\widehat\chi)
   =\bl(\operatorname{Res}_{\N_V(Q)}\widehat\psi)^V.
                                                               \label{u-proper_levi_saturated_BR_transfer_variant-eq-15}
\end{equation}
This is the entire fifth premise.

The five data just proved are the hypotheses of the
automorphism Schur construction in
Section~\ref{sec:schur-ending}. First form that
actual Schur group and its abstract perfect base.
Lemma~\ref{schur-lem:diagonal} transports the full
diagonal equation above, and
Lemma~\ref{schur-lem:sylow} proves the central-Sylow
assertion in its quotient when it is needed.
Proposition~\ref{schur-prop:ending} then performs
the full outer correction with both ramification
corners and every scalar-kernel intermediate.
Only after this full block relation is established
is the full block Butterfly theorem applied to
the actual returning upper. The common section
and original trace equation are those of
Proposition~\ref{schur-prop:trace}.
\end{proof}

\paragraph{Application and remaining independent hypotheses.}
The actual grouped vector cover, coprime-kernel
Brauer corner, full block Frattini normalizer,
normal-subgroup proposition and Fong--Reynolds
construction in Section~\ref{construction-proper_spin_levi_block_lift}
supply the family hypotheses from full unquotiented
factor maps. They do not supply those factor maps
from a source extension alone. At the native
$A_2$ row at three, the intrinsic full-$Q$ upgrade
supplies the same hypotheses separately, retaining
its central-three cokernel. The source input is
never replaced by a coprime-$\mu_3$ argument there.
The universal-cover and global-origin standing
hypotheses at the ambient target remain those
of the primary finite theorem. This lemma does
not reprove exceptional known targets, and the
uniform original fixed-defect subgroup is supplied
by the separate intrinsic-$Q$ argument.

\endgroup

\subsection{The lower core is strictly quasi-isolated}\label{construction-ordinary_type_d_proper_levi_ambient_instantiation}

\begingroup

\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname SL\endcsname
\renewcommand{\SL}{\operatorname{SL}}
\else
\newcommand{\SL}{\operatorname{SL}}
\fi
\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi
\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi
\ifcsname bigperp\endcsname
\renewcommand{\bigperp}{\mathop{\perp}}
\else
\newcommand{\bigperp}{\mathop{\perp}}
\fi

\paragraph{Conclusion and its precise dependency.}
Let $G=\Spin_{2n}^{\eta}(q)$, $n\ge4$, $q$ odd, and let
$\ell\ne p$ be odd. This construction verifies the proper-Levi part of
the strong blockwise iAM construction, including $\ell=3$.
Its only higher-rank Spin inputs are the actual strictly
quasi-isolated lower-rank blocks, at their characteristic toral
base and with full block character-triple correspondences for
the inherited upper action. It does not assume an arbitrary
all-block type-$A$ theorem at three. Once the lower-rank
quasi-isolated input domains in
Section~\ref{sec:geometry} have been established,
there is no additional proper-Levi theorem-strength obstruction.
The completed lower-rank maps are supplied by the simultaneous
source and finite-completion induction in
Sections~\ref{sec:source-induction} and
\ref{sec:final-assembly}.

The finite inputs established here are
Section~\ref{construction-proper_spin_levi_block_lift},
Section~\ref{construction-determinant_cover_block_assembly},
Section~\ref{construction-negative_wrap_internal_norm_frame},
Section~\ref{construction-spin6_prime_three_block_certificate},
Section~\ref{construction-d4_mixed_levi_class_cover}, and
Section~\ref{construction-d4_a2_intrinsic_Q_uniformity_upgrade}.
The transfer theorem is Ruhstorfer,
\href{https://arxiv.org/abs/2010.04499}{arXiv:2010.04499},
Theorem~2.12, applied through the fully quantified
saturated-family variant in
Section~\ref{construction-proper_levi_saturated_BR_transfer_variant}.
That proof retains actual returning source-block orbits,
independent global inputs and all five finite iAM premises.
Its all-simple-subgraph reduction and its prime restrictions
are not used.

\paragraph{The actual rational Levi and companions.}
For the canonical semisimple $\ell'$ label $s$, take
\begin{equation}
 H_F(s)=\C^\circ_{\mathbf G^*}(s)
             \C_{(\mathbf G^*)^{F^*}}(s),\qquad
 \mathbf L^*=\text{the minimal rational Levi containing }H_F(s).
                                                               \label{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-1}
\end{equation}
The connected algebraic centralizer in \eqref{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-1} is retained in full.
If $\mathbf L^*\ne\mathbf G^*$, the global integral BR
equivalence supplies the actual primal block $c$ of
$L=\mathbf L^F$, and a common defect group $D$ of $c$ and $B$
contained in $L$. The regular Levi is $\widetilde L$ inside the
fixed regular embedding $\widetilde G$.

For $n\ge5$, Ruhstorfer's stable-Levi construction in
\S2.3 uses actual transported companions
$\mathcal A=\langle\sigma,F_0\rangle$, including their inner
corrections. It generates the canonical series stabilizer
together with $\widetilde G$. Their restrictions preserve
the natural vector central direction, the zero-weight
orthogonal scope, and the original rational weight-packet
scopes. An original packet is grouped before fixed points.
The ordinary graph can reverse its polarization; transported
inverse transpose and field words act on the same connected
Spin preimage. A new independent square root for each
geometric coordinate is not inserted.

For split $D_4$, use instead the actual companion group of
Ruhstorfer's \S2.4. Its Sylow extension tests use the corrected
commuting pairs $\langle\sigma_r,F_r\rangle$ for $r=2,3$;
cyclic mixed companions and all their finite powers remain
part of the full Levi upper action. The intrinsic covers in
Section~\ref{construction-d4_mixed_levi_class_cover} are functorial under that
action. The global good origins are Ruhstorfer's
\cite[Theorem~2.11]{Ruh20}, using the type-$D$
automorphism theorem; the finite theorem
\cite[Theorem~2.1]{Ruh20} explicitly treats the nonabelian $D_4$ quotient.
The construction never assumes that a mixed triality-field
stabilizer splits into pure factors.

\begin{lemma}[The lower core is strictly quasi-isolated]
\label{result-ordinary_type_d_proper_levi_ambient_instantiation-40e07f705d}
Suppose that
\eqref{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-1}
is proper and $n\ge5$. Every block of the non-toral
orthogonal core covered by $c$ is strictly
quasi-isolated in that actual factor, and its
natural rank is strictly less than $n$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:minimal-HF-strict-core} to the
minimal rational Levi in
\eqref{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-1}.
The lemma uses precisely the rational component
image in $H_F(s)$ and the torus
$Z^\circ(\mathbf L^*)\widehat S_K$.
Restriction through the injectively embedded
derived orthogonal factor gives the claimed block
label. The proper positive-weight packets leave
an ordinary residual rank $r<n$. Native rank four
uses the intrinsic Levi classes and covers of
Section~\ref{construction-d4-intrinsic-coprime-cover}
and the separate derived-$A_2$ construction at three.
\end{proof}

This lemma rules out a misleading induction dependency.
The proper $D_4$ $A_2$ construction at three ends at $\N_G(D)$,
whereas the generic vector-cover construction asks for the
maximal normal abelian toral $Q$. A non-quasi-isolated
lower $D_4$ $A_2$ block is never the Spin-factor input in
the minimal Levi \eqref{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-1}. It therefore need not be lifted
backwards from $\N_G(D)$ to $\N_G(Q)$.

\paragraph{The factor inputs, including the small ranks.}
Rootless factors use the identity for central defect.
The rank-two core is
$\Spin_4^+(q)=\SL_2(q)^2$ or
$\Spin_4^-(q)=\SL_2(q^2)$. All odd nondefining-prime
rank-one blocks have cyclic defect, so the full cyclic
iAM correspondence, with its actual upper action, is
the factor input. At $q=3$ the nonperfect $\SL_2(3)$
boundary has no nonzero odd nondefining-prime defect.
The $\SL_2(9)$ occurring when the negative rank-two core has
$q=3$ is the physical $2.A_6$, not the universal $6.A_6$.
Its only odd nondefining prime dividing the order is five,
and its defects there are cyclic. Use the known full cyclic
input on $6.A_6$ and descend through its characteristic central
$C_3$, retaining the actual field/diagonal upper action.
The kernel is an $\ell'$-group, both groups are perfect,
and the matched central labels kill that kernel; therefore the
central block-idempotent/Brauer corner preserves every intermediate
block equality. Perfection also excludes new base centralizers
after this quotient. This is the explicit perfect-group descent
proved in
Section~\ref{construction-determinant_vector_original_strength_interface_audit}.
For characteristic two the direct source-only construction in
Section~\ref{construction-even_characteristic_proper_levi_transfer} is used instead:
it does not invoke a universal-cover cyclic theorem for either
$\SL_2(2)=S_3$ or the physical $\SL_2(4)=A_5$.

The rank-three core is the natural
$\Spin_6^\epsilon(q)=\SL_4^\epsilon(q)$.
At three its noncyclic quasi-isolated sources, completely
classified in Section~\ref{construction-spin6_prime_three_source_audit}, are
the literal effective tori in the central, two-packet and
four-packet rows and the single $(2,1,1)$ Levi
$S(\GL_2^\epsilon(q)\GL_1^\epsilon(q)^2)$.
The full regular map and every intermediate block equation
are proved in Section~\ref{construction-spin6_prime_three_block_certificate}.
Its cyclic rows use the full cyclic theorem, followed by
the coherent regular-cover construction from the same
associated projective representations. An arbitrary cyclic
bijection is not identified with a separately prescribed
decorated torus-label bijection. For $\ell\ge5$ the same
explicit Spin-six argument supplies the input, as follows.
Put $e=\operatorname{ord}_\ell(\epsilon q)$.
When $e=3,4$ there is at most one moving torus coordinate,
and the two-packet and four-packet centralizers have cyclic
defect or defect zero. For $e>4$ the defect is zero.
When $e=1,2$, a noncyclic quasi-isolated block has exactly
the same toral or $(2,1,1)$ sources used at three.
This follows by the two/four-packet spectrum calculation
and by the determinant norm, whose lengths $2,4$ are
prime to $\ell$. No degree-$\ell$ orbit fits in natural
dimension four, and $\ell\nmid|S_4|$, so all retained
height-zero characters and the intrinsic toral base are
the ones used in that proof. The local good-source
operators, full regular map, Clifford-block certificate
and finite triple theorem in that document are prime-free;
apply them to these same sources. The cyclic and
defect-zero alternatives use their full maps.
In particular the input does not appeal to an unrestricted
all-block type-$A$ theorem: Brough--Sp\"ath's
\href{https://arxiv.org/abs/1901.04591}{Theorem~1.1}
has additional prime and outer-stabilizer hypotheses.
The possible
exceptional universal cover of an auxiliary type-$A$ group
is not substituted for the physical Spin-six factor.

For $r\ge4$ use the established quasi-isolated row of the actual
lower $\Spin_{2r}^{\epsilon}(q)$, preserving its vector
central character. The inherited automorphisms are precisely
those induced by the ambient Levi upper action. When
$r=4$ inside $n\ge5$, these preserve the vector direction;
an extra independent order-three triality is not created.
For every such factor the source toral $Q_i$ is the unique
maximal normal abelian subgroup of its defect $D_i$,
as in Enguehard's ordinary-classical structure theorem.

Every type-$A$ packet uses the full original determinant
fibre input, including arbitrary original Frobenius length
$a_0$ and arbitrary inner canonical semisimple tag. These
are two different degrees. For uniform signed coordinates
put $x=\epsilon q$ and
$S_{a_0}(x)=1+x+\cdots+x^{a_0-1}$. The actual fibre is
\begin{equation}
 P_i=\{(A,z):A\in\GL_m^{\epsilon^{a_0}}(q^{a_0}),\quad
 z^2=(\det A)^{S_{a_0}(x)},\quad z\in C_{q-\epsilon}\}.   \label{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-2}
\end{equation}
For odd $a_0$ the exact big-field determinant-root isomorphism
is $(A,u)\mapsto(A,u^{S_{a_0}(x)})$.
For even $a_0$ it is
$H(\GL_m^{\epsilon^{a_0}}(q^{a_0}))\times C_2$,
with section $z(\det A)^{-S_{a_0}(x)/2}$; the independent
vector $C_2$ is retained. A single negative wrap instead
has $A\in\operatorname{GU}_m(q^{a_0})$ and the two
simultaneous equations
$z^2=(\det A)^{S_{a_0}(q)}$ and
$z^{q-1}=(\det A)^{-1}$. Its actual period is
$F_p^{a_0f}(A,z)=(A^{-T},z^{-1})$, where $q=p^f$.
An even negative wrap is not turned into a positive wrap.
The full maps for these groups, not just their maximal-defect
blocks, are proved in Section~\ref{construction-determinant_cover_block_assembly}.
The Whittaker norm-frame input allows original degrees
divisible by $\ell$. Neither dividing the degree by its
$\ell$-part nor changing polarization deletes the original
field period or common root.
Inside the actual matrix factor $Y_0=\GL_m^\rho(q^{a_0})$
let $a$ be an inner canonical semisimple signed degree,
$e=\operatorname{ord}_\ell(\rho q^{a_0})$ and
$e_a=e/\gcd(e,a)$. The cyclic defect depth is
$v_\ell((\rho q^{a_0})^e-1)+v_\ell(a)$; its minimal
degree over $q^{a_0}$ is $b=e\ell^{v_\ell(a)}$.
The full source rotation group is $C_b$, whereas the
canonical regular source inertia has order
$b/\gcd(a,b)=e_a$. The former's $\ell$-part remains in
the normalizer orbit index, not in the source inertia.

\paragraph{The exceptional proper-Levi choice in rank four.}
There are six proper root-system types:
$1,A_1,A_1^2,A_2,A_1^3,A_3$, with the empty type included.
The actual Weyl-class counts are respectively
$1,1,3,1,1,3$ for the six displayed types.
The three $A_3$ classes and three $A_1^2$ classes are
cycled by triality. Hence, if the actual inertia has an
element with order-three diagram projection, its invariant
minimal proper Levi has type $1,A_1,A_1^3$ or $A_2$.
This remains true for a mixed field-diagram element.
In the other two types the diagram projection lies in a
transposition subgroup. Transport the entire class,
central directions, Frobenius and upper action to the
vector class, where the preceding rank-three/rank-two
inputs apply. The twisted ${}^2D_4$ diagram action has
no order-three projection.

For the remaining types use the intrinsic cover
$[\mathbf L,\mathbf L]\times\Z^\circ(\mathbf L)\to\mathbf L$.
Its kernels in types $A_1,A_1^3,A_2$ have orders $2,2,3$,
respectively. Original $F$-cycles among the three $A_1$
components give the actual $\SL_2(q^a)$, $a=1,2,3$.
All are cyclic-defect inputs. At $\ell\ge5$ the
$\mu_3$ kernel is coprime and the $A_2$ factors have
abelian defect, using the full maximal/cyclic input.
Both $K^F$ and $H^1(F,K)$ are retained under the actual
field and graph action.

At $\ell=3$ in type $A_2$, the initial actual-derived
normal-subgroup proof is
Section~\ref{construction-proper_d4_a2_derived_block_lift}. It alone gives
a defect-normalizer map and is not the uniform local choice.
Use its intrinsic-base replacement
Section~\ref{construction-d4_a2_intrinsic_Q_uniformity_upgrade}.
For $e=\operatorname{ord}_3(\epsilon q)=1$, the full
vector-Levi defect has three independent active coordinates,
and a fourth in split ambient type. The three-cycle permutes
the first three full coordinates. Their unique maximal normal
abelian subgroup is the actual full toral $Q$, also at
$v_3(q-\epsilon)=1$. The torus-source map and retained-family
argument in that note give $\N_G(Q)$ with all actual mixed
companions and full regular block equations. They do not
identify $Q$ with the extraspecial derived defect in bare
$SL_3$. For $e=2$ the full Levi defect is abelian, or central
in the derived defect-zero alternative, so $Q=D$ there.
No coprime-kernel descent through $\mu_3$ at three is used.

\paragraph{The finite assembly is applied to the actual block inertia.}
For $n\ge5$ the grouped cover has
\begin{equation}
 K=\{(k_i^{u_i}):\sum_i u_i=0\},\qquad K\cap P_i=1,
 \quad N=(\prod_iP_i)/K\lhd L,\qquad L/N=H^1(F,K).       \label{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-3}
\end{equation}
Its kernel and Lang quotient are two-primary.
For a block $e$ of $N$ covered by $c$, the odd defect lifts
uniquely to $\prod_iD_i$. Thus
$D_0=\prod_iD_i/K$ is its defect and
$Q=\prod_iQ_i/K$ is the unique maximal normal abelian
subgroup. The tensor factor maps kill exactly $K$;
the central-kernel algebra corners and Brauer maps commute
at every intermediate upper subgroup. They give full
$\ge_b$ on $N$, not only a central-triple map.
Connected toral Lang representatives centralize $Q$, so
$L=N\C_L(Q)$ and $\widetilde L=N\C_{\widetilde L}(Q)$.

Take $X$ to be the \emph{covered-block inertia} of $e$ in
the actual regular-companion upper group, and
$H=\N_X(Q)$, $M=\N_N(Q)$.
The ordinary block Frattini argument gives
$X=N\N_X(D_0)$ and $H=M\N_X(D_0)$.
This is the full-defect hypothesis of Ruhstorfer's
Proposition~\cite[Proposition~1.12]{Ruh20}; centralization of $Q$
alone is not substituted for it. Its normal-cover lift
supplies the block in $L_e$, and Fong--Reynolds corners
then induce it to $c$ in the full $L$.
This last step retains all intermediate block equations.
The intrinsic $D_4$ coprime rows use the same argument
with $K^F,H^1(F,K)$; the $A_2$ row at three uses its
separate normal-subgroup proof above.

\paragraph{The coherent ambient source-family premises.}
Write $M_L=\N_L(Q)$ and $C_Q^{L}=c$.
The same associated projective representations give
\begin{equation}
 \varphi:\Irr_0(L,c)\longrightarrow\Irr_0(M_L,C_Q),
 \quad
 \widetilde\varphi:\Irr(\widetilde L\mid\Irr_0(c))
       \longrightarrow
       \Irr(\N_{\widetilde L}(Q)\mid\Irr_0(C_Q)).         \label{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-4}
\end{equation}
The character-triple rule is restriction of the same
auxiliary projective factor followed by the matching
Clifford induction. It consequently commutes with every
linear character of the full quotient, including its
two-part, with every actual companion on the transported
family of blocks, and with restriction
and induction on the regular fibres. Its centralizer
scalar clause preserves the character on $\Z(\widetilde G)$.
For a fixed regular fibre in \eqref{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-4}, companions are restricted to
$\mathcal A_C=\{a\in\mathcal A:c^a\in c^{\widetilde L}\}$;
the other companions transport \eqref{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-4} to its conjugate fibre.
The regular diagonal BR complex gives
\[
 B^a\in B^{\widetilde G}\quad\Longleftrightarrow\quad
 c^a\in c^{\widetilde L}.
\]
This identifies the full returning ambient subgroup without
asserting fixed-$c$ equivariance under a larger group. The exact
Mackey proof and the equality
$\widetilde L=L\N_{\widetilde L}(Q)$ are retained in
Section~\ref{construction-proper_levi_saturated_BR_transfer_variant}.
Thus \eqref{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-4} supplies its coherent regular-family and fibre premises.
If a character extends to an actual subgroup of
$L\mathcal A$, its associated multiplier is a coboundary
there. The matching multiplier on that subgroup's
$Q$-normalizer is the same coboundary. This proves the
conditional extension assertion for the actual finite
words, not only an abstract companion quotient.

For $\theta\in\Irr_0(c)$ and a regular cover
$\widetilde\theta$, let $\theta_0$ and $\theta'_0$
be the matching Clifford correspondents. The full
intermediate block clause at $\widetilde L_\theta$ is
\begin{equation}
              \bl(\theta_0')^{\widetilde L_\theta}
                             =\bl(\theta_0).              \label{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-5}
\end{equation}
This is the intermediate source-block premise of that variant.
It follows from the full tensor,
kernel-corner, normal-cover and Fong--Reynolds arguments;
it is not deduced from equal central values or from
block equality only at $L$. In the $A_2$ row at three,
the intrinsic-base torus-source upgrade provides
the same equation at the uniform $Q$.

\paragraph{The returning extension and block comparisons.}
Theorem~\ref{br-thm:HFupper} and
Lemma~\ref{br-lem:localHF} prove the actual upper
character comparisons under $H_F(s)$ containment.
At native split rank four,
Proposition~\ref{syl-prop:full-returning-extension}
combines the commuting corrected tests into the
full ordinary inertia extension. All these tests
are over the characteristic-zero splitting field,
so the Sylow-three test is valid also at $\ell=3$.
The integral regular-inertia block equations use
Proposition~\ref{br-prop:integral} separately,
together with
\eqref{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-5}.

Define the actual ambient map by
\begin{equation}
 \Psi=R_{\N_{\mathbf L}(Q)}^{\N_{\mathbf G}(Q)}
              \circ\varphi\circ(R_{\mathbf L}^{\mathbf G})^{-1}.
                                                               \label{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-6}
\end{equation}
The global and local BR character correspondences preserve
heights and their actual companion actions.
Equations \eqref{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-4}--\eqref{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-5} and their coherent transport supply the
source-family hypotheses of
Section~\ref{construction-proper_levi_saturated_BR_transfer_variant}.
That theorem first proves all five finite premises for
\eqref{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-6},
using the actual returning subgroups and intermediate regular BR
corners. Its subsequent finite completion is performed in the
actual automorphism Schur group of Section~\ref{sec:schur-ending},
with Lemma~\ref{schur-lem:sylow} supplying the additional Sylow
hypothesis where required and Proposition~\ref{schur-prop:ending}
applying the outer correction. Hence, in the finite part of the
simultaneous rank argument,
\eqref{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-6}
is a strong blockwise correspondence in
Definition~\ref{def:strong-blockwise-correspondence}, conditionally
on the stated full factor maps and independent global
regular-extension and good-origin inputs. Only its source family,
regular maps and inner block equations enter the current-rank
source induction.
The local subgroup is
$\N_G(Q)\ge\N_G(D)$; the modern blockwise condition
allows this subgroup. For nonzero defect it is proper
because $Q$ is a nontrivial characteristic subgroup
and the ambient quasi-simple group has two-primary
center. The $D_4$ $A_2$ row uses the intrinsic $Q$ of its
full vector-Levi defect as specified above.
Defect-zero blocks need no proper-normalizer assertion.

\begin{theorem}[Well-founded proper-source instantiation]\label{result-ordinary_type_d_proper_levi_ambient_instantiation-1d630e961e}
Assume the full intrinsic-$Q$ quasi-isolated inputs for
the actual lower Spin ranks appearing in \eqref{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-1}. Then every
non-quasi-isolated ordinary $D_n$ or ${}^2D_n$ block in
odd characteristic at every odd $\ell\ne p$, including
three, satisfies the strong blockwise iAM condition.
The rank-three base, rank-four proper sources and
determinant-fibre inputs required by this implication
are supplied by the established documents above.
\end{theorem}
\begin{proof}
Order the construction by natural Spin rank. Rootless
and rank-two cases are the central/cyclic bases.
Rank-three proper sources contain only those bases
and the original determinant fibres, so the Spin-six
proof has no higher-rank dependency. Rank-four proper
sources use rank at most three or the intrinsic
$A_1,A_1^3,A_2$ mechanisms. For $n\ge5$ the sole
Spin factor has rank $r<n$ and is strictly
quasi-isolated by the lemma; its exact intrinsic-$Q$
map is the factor input. Every other factor is already
the full determinant-fibre input. Apply \eqref{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-3}--\eqref{u-ordinary_type_d_proper_levi_ambient_instantiation-eq-6}.
There is no step assuming the desired all-block
theorem for a factor of the ambient rank.
\end{proof}

\paragraph{Even characteristic and exceptional covers.}
For even $q$ the separate direct-product proof
Section~\ref{construction-even_characteristic_proper_levi_transfer}
supplies the same coherent source-family premises for the
saturated transfer:
the only orthogonal packet is the $1$ eigenspace,
the original other packets are full $\GL/\mathrm{GU}$
groups, and the finite central two-isogenies are
isomorphisms. Its lower-core dependencies are the
unipotent inputs in even characteristic. The
exceptional universal cover $2^2.P\Omega_8^+(2)$
is handled in Section~\ref{construction-d4_2_exceptional_cover}; it
is not identified with the natural algebraic Spin
group. Neither ${}^2D_4(2)$ nor $D_4(3)$ has an
extra exceptional multiplier. The simultaneous source construction for every
quasi-isolated domain is ordered in
Section~\ref{sec:source-induction}.

\endgroup

\subsection{Full permutation bases, including valuation one}\label{construction-proper_levi_intrinsic_base_uniformity}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Bl\endcsname
\renewcommand{\Bl}{\operatorname{Bl}}
\else
\newcommand{\Bl}{\operatorname{Bl}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname Syl\endcsname
\renewcommand{\Syl}{\operatorname{Syl}}
\else
\newcommand{\Syl}{\operatorname{Syl}}
\fi

\paragraph{Conclusion and scope.}
Let $G=\Spin_{2n}^{\eta}(q)$, $n\ge5$, $q$ odd, and let
$\ell\ne p$ be odd. For every proper-minimal-Levi construction
covered by Section~\ref{construction-proper_spin_levi_block_lift}, its local
subgroup is the normalizer of the \emph{unique maximal normal
abelian subgroup of the full ambient defect group}. In particular
the construction supplies the same subgroup $\N_G(Q_D)$ for
every block with a fixed defect group $D$. Original type-$A$
packet degrees divisible by $\ell$, cyclic Spin-six factors,
central-defect factors, the shared vector kernel, and the rational
two-primary Lang quotient do not change this conclusion.

This statement concerns the physical ordinary Spin group and the
actual inherited upper actions in the cited factor constructions.
It does not replace an exceptional universal covering group by
this physical group. The proper $D_4$ $A_2$ case at three is also
outside this proposition: its older derived-group construction
used $\N_G(D)$, and needs the separate intrinsic-base upgrade.
Finally this construction verifies the \emph{uniform local subgroup and
uniform union of block maps}; it does not assert an equivalence
between a modern blockwise condition and the original 2013
definition, or independently verify that definition's additional
projective trace condition.

\paragraph{The original uniform requirement and the primary structure input.}
Sp\"ath, \emph{A reduction theorem for the Alperin--McKay
conjecture}, Definition~7.2(i)--(ii), in
the local primary TeX source,
chooses one $\operatorname{Aut}(G)_D$-stable $M_D$ for the union
$\Irr_0(G\mid D)$ of \emph{all} blocks with defect $D$.
It is therefore insufficient to choose an unrelated subgroup for
each block. The relevant primary structural assertion is
Enguehard, \emph{Towards a Jordan decomposition of blocks of
finite reductive groups},
\href{https://arxiv.org/abs/1312.0106}{arXiv:1312.0106},
Proposition~4.1.1 and formulas (4.1.1.2)--(4.1.1.3).
Its ordinary ambient $G_b$ assertion applies to arbitrary
canonical semisimple $\ell'$ labels, not just quasi-isolated
labels, and gives an intrinsic unique maximal normal abelian
subgroup of a defect group. Assumptions~2.1.2 and 2.2.3 allow
$\ell=3$ in ordinary classical types: their exceptional-type
and rational-triality exclusions do not apply, and the classical
Mackey hypothesis is recorded immediately before 2.2.3.
We use this assertion on ordinary $D$ factors or the ordinary
ambient group. We do not infer it for a bare determinant-one
$SL_3$ at three; that group's valuation-one extraspecial Sylow
group is precisely why the separate $D_4$ argument is necessary.

\begin{lemma}[Full permutation bases, including valuation one]\label{result-proper_levi_intrinsic_base_uniformity-b4d864fede}\label{u-proper_levi_intrinsic_base_uniformity-wreath}
Let $\ell$ be odd, $A\ge1$, $w\ge0$, and
\[
 D=B\rtimes P,\qquad B=(\mathbb Z/\ell^A\mathbb Z)^w,
 \qquad P\le S_w
\]
with $P$ an $\ell$-subgroup acting by the literal coordinate
permutations. Then every normal abelian subgroup of $D$ is
contained in $B$. Consequently $B$ is the unique maximal
normal abelian subgroup of $D$. The same assertion holds for
products of such groups and additional abelian factors.
\end{lemma}
\begin{proof}
Let $U\lhd D$ be abelian and let $x\in U$ have permutation
image $u$. For $b\in B$, normality gives $[b,x]\in U\cap B$,
and $x$ centralizes that commutator. In additive notation this
implies
\begin{equation}
                         (u-1)^2B=0.                    \label{u-proper_levi_intrinsic_base_uniformity-eq-1}
\end{equation}
If $u\ne1$, choose a moved coordinate $i$. Its cycle has odd
length at least three, so $i,u(i),u^2(i)$ are distinct. On its
coordinate vector the second difference has coefficients
$1,-2,1$ at these three positions. Its coefficient $1$ is
nonzero modulo $\ell^A$, even for $\ell=3,A=1$, contradicting
\eqref{u-proper_levi_intrinsic_base_uniformity-eq-1}. Thus $U\le B$. Conversely $B$ itself is normal abelian.
For a product, each projection of a normal abelian subgroup is
normal abelian and hence is contained in the corresponding base.
\end{proof}

\paragraph{The two packet degrees, kept distinct.}
First let $a_0$ be an original Spin-Levi Frobenius orbit length
and let $\rho\in\{1,-1\}$ be its wrap sign. Its actual matrix
factor is $Y_0=\GL_m^\rho(Q_0)$ with $Q_0=q^{a_0}$.
Transport its one signed-Norm square root to the big-field
determinant-root group when $a_0$ is odd, or to
$H(Y_0)\times C_2$ when $a_0$ is even, by the exact maps in
Section~\ref{construction-spin_norm_packet_fibres}. In a one-negative-wrap row
$F_p^{a_0 f}=\gamma_0$ on that factor, with $q=p^f$;
it is not replaced by a positive wrap when $a_0$ is even.

Now let $a$ denote the minimal \emph{canonical semisimple}
signed degree inside this actual $Y_0$, put $x=\rho Q_0$,
and use the original signed eigenpacket, without shortening it:
\begin{equation}
 e=\operatorname{ord}_\ell(x),\qquad
 e_a=e/\gcd(e,a),\qquad
 A_a=v_\ell(x^{ae_a}-1)
     =v_\ell(x^e-1)+v_\ell(a).                         \label{u-proper_levi_intrinsic_base_uniformity-eq-2}
\end{equation}
These are inner semisimple-packet parameters over $Q_0$,
not a second assignment of the original Spin-Levi length $a_0$.
Its connected-centralizer factor has actual field $Q_0^a$ and
sign $\rho^a$. The actual unipotent
factor block has weight $w_a$ and defect
\begin{equation}
 D_a=(C_{\ell^{A_a}})^{w_a}\rtimes
                  P_a,\qquad P_a\in\Syl_\ell(S_{w_a}).   \label{u-proper_levi_intrinsic_base_uniformity-eq-3}
\end{equation}
The residual core contributes defect zero. For a general regular
$\GL/GU$ block, its canonical semisimple centralizer factors
give the product of \eqref{u-proper_levi_intrinsic_base_uniformity-eq-3}, with their actual fields. This is the
ordinary type-$A$ defect description used in
Section~\ref{construction-type_a_regular_block_map_prime_three} and the actual
source calculation in Section~\ref{construction-determinant_cover_block_assembly}.
For clarity, a cyclic coordinate in \eqref{u-proper_levi_intrinsic_base_uniformity-eq-3} has minimal base-field
degree
\begin{equation}
 b=e\ell^{v_\ell(a)},\qquad
 c=\frac{ae_a}{b}
   =\frac{a}{\gcd(e,a)\ell^{v_\ell(a)}},\qquad \ell\nmid c.\label{u-proper_levi_intrinsic_base_uniformity-eq-4}
\end{equation}
Its source centralizer is $\GL_c^{\rho^b}(Q_0^b)$, and the
original $\ell'$ eigenvalue has degree $c$ in that group.
The construction in the determinant-cover note uses exactly
this centralizer and this depth. In particular it does not
substitute the base-field $\Phi_e$-torus for \eqref{u-proper_levi_intrinsic_base_uniformity-eq-3}. Lemma~\ref{u-proper_levi_intrinsic_base_uniformity-wreath}
shows that its chosen toral subgroup is intrinsic regardless
of $v_\ell(a)$. This directly resolves the degree-$\ell$
packet issue raised in the coverage atlas.
The full root-centralizer rotation group is $C_b$. The canonical
regular source character has rotation inertia of order
$b/\gcd(a,b)=e_a$, an $\ell'$ integer; central $\ell$ twists
can only reduce this inertia. The $\ell$-part of $C_b$ remains
in the full normalizer and its character-orbit index. It is not
added to the source block defect. These actual groups and the
single defining word are proved in
Section~\ref{construction-norm_packet_whittaker_normalizers}.

\begin{lemma}[Determinant-root and even packet factors]\label{result-proper_levi_intrinsic_base_uniformity-8ac747a349}\label{u-proper_levi_intrinsic_base_uniformity-packet}
Let $P_i$ be an original rational packet factor in the Spin
Levi cover. The local group used for a block $e_i$ is
$\N_{P_i}(Q_{D_i})$, where $D_i$ is its full defect group
and $Q_{D_i}$ is its unique maximal normal abelian subgroup.
This is independent of the chosen covering regular block.
\end{lemma}
\begin{proof}
For odd original packet length $a_0$ the exact group is
\[
 R=\{(A,u):A\in Y_0=\GL_m^\rho(q^{a_0}),\ u^2=\det A\}.
\]
Every odd-order determinant has a unique odd-order square
root, so matrix projection and this root give inverse
isomorphisms on every $\ell$-subgroup. Equivalently the
projection has image the determinant-square subgroup and
central kernel $C_2$, and its image has index two in the
full $\GL/GU$ group. Covering-block defects therefore give
the product of the inner packet groups \eqref{u-proper_levi_intrinsic_base_uniformity-eq-3}, with their actual
signed factor fields. The unique base from
Lemma~\ref{u-proper_levi_intrinsic_base_uniformity-wreath} lifts to the unique base in $D_i$.
The determinant-cover construction uses precisely that lift
and its full normalizer. For even original packet length the exact
group is $H(Y_0)\times C_2$, with $H$
the index-two determinant-square subgroup. Its blocks have
the same odd defects as their covering $\GL/GU$ blocks;
the displayed $C_2$ contributes no odd defect. The argument
is identical. The actual negative-wrap equations and field
periods affect the character operators, and are retained in
the cited construction, but do not change these odd-group
isomorphisms. Different compatible covers of a fixed $D_i$
must give the same subgroup by intrinsic uniqueness.
\end{proof}

\paragraph{The physical lower Spin factors, including cyclic rows.}
For a rank-$r\ge4$ ordinary core the chosen base in the
quasi-isolated input is the subgroup of Enguehard 4.1.1;
its uniqueness is a property of $D_i$, not its semisimple
label. Its source constructions retain the full moving
coordinates in that proposition. Minimality of the ambient
Levi makes this core input strictly quasi-isolated, by
Ruhstorfer's \cite[Lemma~3.7]{Ruh20}, as recorded in
Section~\ref{construction-ordinary_type_d_proper_levi_ambient_instantiation}.
Thus an unrelated non-quasi-isolated $D_4$ block with an
older local choice $\N(D_i)$ is not imported as a core input.
The inherited rank-four upper action preserves the vector
direction; an independent triality action is not added.

Rank two gives $SL_2(q)^2$ or $SL_2(q^2)$. Every odd
nondefining-prime rank-one defect is cyclic, and the product
defect is abelian. Hence its intrinsic base is the whole
defect. Rootless factors and any central-defect factor also
have $Q_{D_i}=D_i$, including $D_i=1$, and their identity
map uses the correct group $\N_{P_i}(D_i)=P_i$.

The noncentral cyclic Spin-six rows use the full cyclic
input at $\N_{P_i}(D_i)$, so again $Q_{D_i}=D_i$ exactly.
There is no conversion of a map at $\N(D_i)$ to a smaller
toral base in this case. The noncyclic rows at three in
Section~\ref{construction-spin6_prime_three_block_certificate} have abelian
defect except for the central canonical row with effective
signed order one. For the latter put $a=v_3(q-\epsilon)$;
its defect is
\begin{equation}
 D_i=B\rtimes\langle(123)\rangle,\qquad
 B=\{(z_1,z_2,z_3,z_4)\in C_{3^a}^4:
                                z_1z_2z_3z_4=1\}.       \label{u-proper_levi_intrinsic_base_uniformity-eq-5}
\end{equation}
In additive notation $f_j=e_j-e_4$, $1\le j\le3$, is a
basis of $B$. The three-cycle permutes the $f_j$ literally.
Thus \eqref{u-proper_levi_intrinsic_base_uniformity-eq-5} is a full three-coordinate base of the form in
Lemma~\ref{u-proper_levi_intrinsic_base_uniformity-wreath}; the fourth spare coordinate prevents the
bare $SL_3$ determinant-hyperplane exception. Its intrinsic
base is precisely the toral $Q_i$ used in that certificate,
also when $a=1$. At effective order two its defect is abelian.
For $\ell\ge5$ the quasi-isolated four-dimensional rows have
no odd permutation defect, since $\ell\nmid|S_4|$, and so
are likewise abelian or cyclic. The special rational
four-cycle source in
Section~\ref{construction-spin6_folded_four_cycle_cyclic_upgrade} also has
cyclic full defect, hence uses this same $Q_i=D_i$; its
additional source decoration creates no subgroup exception.

\begin{lemma}[The full Levi defect, not just its intersection]\label{result-proper_levi_intrinsic_base_uniformity-13558c7a8f}\label{u-proper_levi_intrinsic_base_uniformity-levi}
Let $c\in\Bl(L)$, where $L=\mathbf L^F$ is an actual proper
Spin Levi and the grouped cover is the one in
Section~\ref{construction-proper_spin_levi_block_lift}. If $D$ is its chosen
defect group, then for a compatible covered block of $N$
\begin{equation}
 D=D\cap N=\mu\Bigl(\prod_iD_i\Bigr),\qquad
 Q_D=\mu\Bigl(\prod_i Q_{D_i}\Bigr).                      \label{u-proper_levi_intrinsic_base_uniformity-eq-6}
\end{equation}
The second group is the unique maximal normal abelian subgroup
of the \emph{full} $D$, not just a characteristic subgroup
of a normal-product defect. The Levi map ends at
$\N_L(Q_D)$.
\end{lemma}
\begin{proof}
The actual cover is
\begin{equation}
 \prod_i\mathbf P_i\xrightarrow{\mu}\mathbf L,
 \quad K=\{(k_i^{u_i}):\textstyle\sum_i u_i=0\},\quad
 N=\mu\Bigl(\prod_i\mathbf P_i^F\Bigr),\quad
 L/N=H^1(F,K).                                           \label{u-proper_levi_intrinsic_base_uniformity-eq-7}
\end{equation}
Both $K$ and the last quotient are two-primary. The original
grouped packet cover has $F(k_i)=k_i$, and hence the exact
Lang computation retains every class of $K/(F-1)K$.
For present purposes its order, rather than a chosen section,
is what matters: every $\ell$-subgroup of $L$ lies in $N$.
In particular $D\le N$. The normal-subgroup block-defect
theorem chooses a block $e$ covered by $c$ for which $D\cap N$
is a defect group of $e$. The tensor block upstairs has
defect $\prod_iD_i$, which maps onto that same $D$ after
compatible conjugation. The odd lift is unique: its preimage
is a central two-extension of $D$, whose Sylow $\ell$-subgroup
is unique, since its Sylow complements are conjugate by a
central kernel. Thus $D$ is actually isomorphic to the product
$\prod_iD_i$.

Let $U\lhd D$ be abelian. Its unique lifted subgroup has
normal abelian projections in every $D_i$, each contained in
$Q_{D_i}$. Conversely $\prod_iQ_{D_i}$ is normal abelian.
This proves \eqref{u-proper_levi_intrinsic_base_uniformity-eq-6} and uniqueness. Removing a redundant finite
factor consisting only of its vector $C_2$ changes neither
$D$ nor this base; it does not delete the algebraic Lang
quotient. The quotient-kernel descent and covering-block
lift in the cited note give, with this very subgroup,
\begin{equation}
 \N_N(Q_D)=\mu\Bigl(\prod_i\N_{P_i}(Q_{D_i})\Bigr),
 \qquad M_L=\N_L(Q_D).                                   \label{u-proper_levi_intrinsic_base_uniformity-eq-8}
\end{equation}
The Fong--Reynolds induction there uses $M_L$, so it adds
all rational Lang classes allowed in the full normalizer.
It does not end at just the image of the factor normalizers.
\end{proof}

\begin{proposition}[Uniform ambient local subgroup]\label{result-proper_levi_intrinsic_base_uniformity-6438ee83d6}\label{u-proper_levi_intrinsic_base_uniformity-uniform}
Fix a defect group $D$ occurring in the stated physical $G$.
For every proper-minimal-Levi block $B$ with that defect,
the local group produced by the finite Levi lift and the
local BR transfer is
\begin{equation}
                         M_D=\N_G(Q_D),                  \label{u-proper_levi_intrinsic_base_uniformity-eq-9}
\end{equation}
where $Q_D$ is intrinsic in $D$. If $D$ is noncentral then
$M_D$ is proper and contains $\N_G(D)$; it is stable under
$\operatorname{Aut}(G)_D$. If the quasi-isolated maps for
the other blocks with defect $D$ use their established intrinsic
bases, these maps and the proper-Levi maps can be selected
as a single $\operatorname{Aut}(G)_D$-equivariant bijection
on $\Irr_0(G\mid D)$ with codomain $\Irr_0(M_D\mid D)$.
\end{proposition}
\begin{proof}
The integral BR equivalence supplies a common defect group
$D$ of $B$ and its proper Levi block $c$. Lemma~\ref{u-proper_levi_intrinsic_base_uniformity-levi}
identifies the subgroup used in the Levi construction with
the intrinsic subgroup of this full $D$. The local BR
transfer is applied at that characteristic subgroup, so
its target is the actual $\N_G(Q_D)$, irrespective of the
canonical semisimple label and the chosen minimal Levi.
Equivalently, Enguehard's ordinary ambient 4.1.1 identifies
the same unique subgroup directly from $D$. Any other
covered block or compatible conjugation giving the fixed
subgroup $D$ therefore has the same $Q_D$.

Intrinsic uniqueness gives
$Q_D\mathrel{\mathrm{char}}D$, hence the normalizer inclusion
and full $\operatorname{Aut}(G)_D$ stability. If \eqref{u-proper_levi_intrinsic_base_uniformity-eq-9} were
all of $G$, then $Q_D$ would be a normal $\ell$-subgroup of
the physical quasisimple Spin group, hence central. Its
centre has two-primary order. Thus $Q_D=1$, which is
impossible for nontrivial $D$, because a finite nontrivial
$\ell$-group has a nontrivial normal abelian centre.
Noncentral defects therefore give a proper subgroup.

For the union assertion, choose representatives for the
$\operatorname{Aut}(G)_D$-orbits of blocks with defect $D$.
Each established block map is equivariant for its actual
$\operatorname{Aut}(G)_{D,B}$ stabilizer, and hence transports
unambiguously to its entire block orbit. The Brauer-correspondent
block in $\N_G(D)$ determines a unique block with defect $D$
in the intermediate group $M_D$. Consequently the transported
codomain blocks are pairwise distinct and exhaust
$\Bl(M_D\mid D)$. Their disjoint union gives the stated
bijection. Central characters and the already proved
block-triple equations persist under this transport.
This is an orbit assembly using a fixed group \eqref{u-proper_levi_intrinsic_base_uniformity-eq-9}, rather
than an assertion that blockwise definitions are equivalent.
For central $D$ set $M_D=G$ and use the identity on the full
union, as required explicitly by Definition~7.2(iv).
\end{proof}

\paragraph{The exact remaining dependencies.}
The proposition removes the subgroup mismatch for all stated
proper Levis of rank $n\ge5$, including original degree-$\ell$
packets and every cyclic or defect-zero lower factor. Its
character-map assertion depends on the full factor maps already
specified in Section~\ref{construction-proper_spin_levi_block_lift}; it does not
prove a missing quasi-isolated factor correspondence merely from
the existence of $Q_D$. In rank four the separate $A_2$ upgrade
must compute the full Levi/ambient defect, rather than use the
rank-two determinant-one torus of $SL_3$. Exceptional universal
covers require their separately established maps and intrinsic bases.
To claim the literal original Definition~7.2, the common
projective representations and its finite-field trace condition
must also be verified or supplied by an exact primary implication.
No such implication is assumed in this uniformity note.
For a radical subgroup which is not a defect group, the remark
immediately following Definition~7.2 permits $M_D=\N_G(D)$
and the empty bijection. Such an empty family creates no
additional intrinsic-base obligation.

\endgroup

\subsection{The actual semisimple centralizer Levi}\label{construction-even_characteristic_proper_levi_transfer}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname Bl\endcsname
\renewcommand{\Bl}{\operatorname{Bl}}
\else
\newcommand{\Bl}{\operatorname{Bl}}
\fi

\paragraph{Scope and the exact transfer used.}
Let $G=\mathbf G^F$ be the ordinary universal covering realization
of a simple group of rational type $D_n$ or $\,{}^2D_n$, with $q$
even and $\ell\ne2$ odd. Exceptional multiplier realizations are
outside this statement. In characteristic two, the finite simply
connected, special orthogonal, and adjoint realizations are naturally
isomorphic through their central two-isogenies. We use the adjoint
primal realization when applying connected-center character results,
and transport through these finite isomorphisms when using the
simply connected root realization. Let $B$ be a block in
$\mathcal E_\ell(G,s)$, where $s$ is semisimple of $\ell'$-order
in the dual group. The result below uses Ruhstorfer,
\emph{Jordan decomposition for the Alperin--McKay conjecture},
arXiv:2010.04499, the proof of Theorem 2.12 through the
quantified saturated-family transfer in
Section~\ref{construction-proper_levi_saturated_BR_transfer_variant}.
It does not use the
all-simple-subgraph hypothesis of that paper's Theorem 3.14.

\begin{lemma}[The actual semisimple centralizer Levi]\label{result-even_characteristic_proper_levi_transfer-2f83b54353}\label{u-even_characteristic_proper_levi_transfer-levi}
Every semisimple element in characteristic two has odd order.
For the present type-$D$ group, $\mathbf K^*=\C_{\mathbf G^*}(s)$
is a connected $F$-stable Levi. If $s\ne1$ it is proper. Its dual
primal Levi $\mathbf K$ has a finite direct product realization
\begin{equation}
 K=\mathbf K^F\simeq
 K_D\times\prod_i\operatorname{GL}_{r_i}(q^{a_i})
          \times\prod_j\operatorname{GU}_{r_j}(q^{a_j}),       \label{u-even_characteristic_proper_levi_transfer-eq-1}
\end{equation}
where there is at most one ordinary $D$ factor, and zero- or
one-dimensional orthogonal factors are interpreted as trivial
groups or tori. The ambient automorphisms normalizing $\mathbf K$
act on these factors by the actual algebraic inner-diagonal,
field, graph, and consistent factor-permutation actions.
\end{lemma}
\begin{proof}
A semisimple finite-order element has order prime to the defining
characteristic, hence odd here. In an orthogonal torus its roots
are $\pm e_i\pm e_j$. Equal eigenvalues and reciprocal
eigenvalues form general linear root systems; the $1$ eigenspace
forms the sole orthogonal root system. There is no distinct $-1$
eigenspace. Thus the roots taking value one are the roots of an
ordinary Levi of $D_n$, not a full-rank non-Levi subsystem.
The simply connected dual centralizer is connected by Steinberg's
semisimple centralizer theorem. Central two-isogenies have trivial
geometric kernels in characteristic two, so they preserve this
connected centralizer and give finite isomorphisms. Frobenius
orbits on nonidentity reciprocal eigenvalue pairs give the
$\operatorname{GL}$ factors or, when Frobenius exchanges the
two members, the $\operatorname{GU}$ factors in \eqref{u-even_characteristic_proper_levi_transfer-eq-1}. The direct
orthogonal eigenspace decomposition gives a direct product in the
special orthogonal model; pulling back through the two-isogeny
does not add a finite central product correction.
The root-system centralizer is all of $\mathbf G^*$ only for a
central element, and the dual finite center is trivial here.
This proves properness when $s\ne1$. The asserted automorphism
actions follow by their action on the eigenspace root systems and
their Frobenius orbits; cycle isomorphisms are the ones induced by
the original algebraic action.
\end{proof}

Bonnaf\'e--Rouquier's published Theorem B applies with the full
algebraic centralizer in $\mathbf K^*$. It identifies $B$ with a
block $c$ of $K$ in $\mathcal E_\ell(K,s)$. Since $s\in\Z(\mathbf
K^*)^F$, the corresponding linear character $\xi_s$ of $K$ is
odd and of $\ell'$-order, and
\begin{equation}
 c=c_0\xi_s, \qquad c_0\text{ a unipotent block of }K.          \label{u-even_characteristic_proper_levi_transfer-eq-2}
\end{equation}
This is ordinary central-character twisting of the full block,
not a claim that an arbitrary Jordan decomposition is itself an
iAM transfer.

\begin{lemma}[The same characteristic subgroup for product defects]\label{result-even_characteristic_proper_levi_transfer-8cdd799f25}
\label{u-even_characteristic_proper_levi_transfer-cabanes}
Let $(\mathbf L,\lambda)$ be the product canonical unipotent
$d$-cuspidal source of $c_0$ in $\mathbf K$, with respect to the
ambient $q$-Frobenius and $d=\operatorname{ord}_\ell(q)$. There
is a defect group $D$ of $c_0$ whose unique maximal normal abelian
subgroup is
\begin{equation}
 Q=\Z(\mathbf L)^F_\ell,
 \quad \C_{\mathbf K}(Q)=\mathbf L.                            \label{u-even_characteristic_proper_levi_transfer-eq-3}
\end{equation}
In particular $Q$ is characteristic in $D$ and
$M_K=\N_K(Q)=\N_K(\mathbf L)$.
\end{lemma}
\begin{proof}
Apply Enguehard's published Proposition 4.1.1, under his ordinary
classical odd-prime Hypothesis 2.2.3, to $K$ and $s=1$.
The proof, displays (4.1.1.2)--(4.1.1.3), gives the unique maximal
normal abelian subgroup and its connected centralizer. On the
$G_b$ part the latter is the smallest $E$-split Levi containing
the source Levi; $\mathbf L$ is already $d$-split, hence $E$-split,
so this centralizer is $\mathbf L$. On the $G_a$ part (rational
type $A$ with $\ell\mid\varepsilon q^a-1$), the unipotent
cuspidal datum is the torus datum and the same equality holds.
The same displays identify the abelian subgroup with \eqref{u-even_characteristic_proper_levi_transfer-eq-3}.
Both $\mathbf K$ and $\mathbf K^*$ are Levis of the ambient
two-isogenous type-$D$ groups. Their fundamental-group obstructions
have order dividing a power of two. Enguehard's Proposition 1.2.6
therefore makes the centralizer of this abelian odd-primary group
connected, establishing the full equality in \eqref{u-even_characteristic_proper_levi_transfer-eq-3}.

An independent check of the possibly troublesome small-prime
type-$A$ step is as follows. Each moving type-$A$ packet gives a
defect factor $A\rtimes P$, where $A$ is a product of independent
equal nontrivial cyclic $\ell$-groups and $P$ is a Sylow
$\ell$-subgroup of the packet permutation group. If an abelian
normal subgroup contains $a\sigma$ with $\sigma\ne1$, its
normality forces $(\sigma-1)A$ into its intersection with $A$;
abelianness then forces $(\sigma-1)^2A=0$. A nontrivial
$\ell$-cycle has length at least three, and on a coordinate unit
$e_i$ the last expression is
$e_i-2e_{\sigma i}+e_{\sigma^2 i}\ne0$, also at $\ell=3$.
Hence every normal abelian subgroup is contained in $A$.
Projection to each factor proves the corresponding assertion for
the whole product in \eqref{u-even_characteristic_proper_levi_transfer-eq-1}. No iAM assertion about simple type-$A$
groups is used in this argument.
\end{proof}

\begin{lemma}[Product-source local extensions in the ambient group]\label{result-even_characteristic_proper_levi_transfer-617f9ec71c}
\label{u-even_characteristic_proper_levi_transfer-extensions}
Let $N=\N_K(\mathbf L)$ and let
$\widehat N=\N_{\N_{GE}(\mathbf K)}(\mathbf L)$.
For every central odd-order linear twist
$\theta=\lambda\xi_u$ of $L$, every character of $N$ over
$\theta$ has an extension to its inertia group in
$\widehat N$, provided that its $\ell'$-part is the prescribed
central parameter $s$ of $K$.
These choices give an equivariant extension map on the source
characters used by $c$.
\end{lemma}
\begin{proof}
The adjoint ambient realization allows a direct application of
Sp\"ath II, published Theorem 3.3, to the closed connected
$F$-stable reductive subgroup $\mathbf L$. It states maximal
extendibility for \emph{all} unipotent characters of $L$ to their
stabilizers in the ambient field--graph overgroup. Thus
$\lambda$ has an actual extension $\widehat\lambda$ to its
full ambient inertia group. This theorem includes products and
small nonsimple finite realizations: its Lemma 3.4 and the wreath
argument in its proof are explicit about them. The central
isogeny correspondence of unipotent characters identifies this
extension with the source used in the simply connected model.

Use the honest chamber-complement and actual-upper lemmas, and the
final unrestricted-unipotent-twist proposition, of
Section~\ref{construction-qeven_source_tits_wreath_extension}.
Their Levi-normalizer version is proved explicitly in
Section~\ref{construction-qeven_general_levi_source_and_block_audit}:
use the positive-system stabilizer in $N_W(\Phi_L)$ and
$N_{GE}(\mathbf L)$, rather than assuming
$\mathbf L=C_{\mathbf G}(\mathbf S)$ for a source which is only
$d$-split in $\mathbf K$. This proof allows arbitrary higher-rank
type-A root factors and does not use the source note's restricted
$D$-core/$A_1$ finite-product presentation. Its free
semilinear complement $R$ contains the defining $F$, has
$R\cap L=1$, and gives the actual finite semidirect product
$\widehat N=L\rtimes R/\langle F\rangle$ (restricted to the
present ambient proper-Levi stabilizer). Every defining-period
kernel word is a literal power of $F$, with no residual toral
scalar. It supplies
the genuine linear character
$\xi_u^\circ(lv)=\xi_u(l)$ on the stabilizer of $\xi_u$,
including all actual finite field--graph relations. Therefore
\begin{equation}
 \widehat\theta=\widehat\lambda|_{\widehat N_\theta}
                    \xi_u^\circ|_{\widehat N_\theta}          \label{u-even_characteristic_proper_levi_transfer-eq-4}
\end{equation}
extends $\theta$. Uniqueness of the central Lusztig parameter
and of the unipotent character obtained by removing it shows
that the inertia group of $\theta$ fixes both factors separately.

We check the additional relative-character extension, rather than
assuming that \eqref{u-even_characteristic_proper_levi_transfer-eq-4} is enough. Write $u=st$, where the two parts
have coprime $\ell'$ and $\ell$ orders. The pinned type-$D$
self-duality and the central two-isogeny give a unique odd-order
primal lift $u_0\in\Z(\mathbf L)^F$. More explicitly, if the
connected-center map was first formed in the adjoint primal model,
its dual label is transported by the dual isogeny
$\pi^*:\operatorname{Spin}_{2n}\to\operatorname{PSO}_{2n}$
when the character is pulled back by the primal $\pi$.
The pinned self-duality identifies this with the same central
two-isogeny; taking the unique odd-order primal lift gives $u_0$.
The finite isogenies are isomorphisms here and commute with all
root and field actions. This is an explicit change of algebraic
model, not an inference of an algebraically simply connected dual
from trivial finite center. The root centralizer
\begin{equation}
 \mathbf C=\C_{\mathbf K}(u_0)
    =\C_{\mathbf G}(s_0)\cap\C_{\mathbf G}(t_0)              \label{u-even_characteristic_proper_levi_transfer-eq-5}
\end{equation}
is an actual Levi. The second equality follows because $s_0$
and $t_0$ are powers of their product of coprime orders.
Here the dual and primal Levi identifications are the restrictions
of the fixed pinned ambient self-duality, not an asserted intrinsic
self-duality of an arbitrary general linear group.
If $\mathbf L=\C_{\mathbf K}(\mathbf S)$, then
$\mathbf L\le\mathbf C$ and
$\C_{\mathbf C}(\mathbf S)=\mathbf L$.
Pure source inertia is consequently
\begin{equation}
 N_\theta=\N_{\mathbf C^F}(\mathbf L)_\lambda.              \label{u-even_characteristic_proper_levi_transfer-eq-6}
\end{equation}
A mixed field companion fixing $u$ preserves its root centralizer,
as scalar powering preserves the roots with value one. It need
not centralize $u_0$; only normalization of $\mathbf C$ is used.
Since $s$ is the unique $\ell'$-part of $u$, it also preserves
the ambient Levi $\mathbf K$.

Pass to $\mathbf C_{\mathrm{ad}}$ and its image
$\mathbf L_{\mathrm{ad}}$. Lang's theorem on the connected
Levi gives the exact inertia-quotient isomorphism
\begin{equation}
 W_\theta=N_\theta/L
 \simeq\N_{\mathbf C_{\mathrm{ad}}^F}
       (\mathbf L_{\mathrm{ad}})_{\lambda_{\mathrm{ad}}}
                    /\mathbf L_{\mathrm{ad}}^F.             \label{u-even_characteristic_proper_levi_transfer-eq-7}
\end{equation}
The ambient inertia group acts on $\mathbf C_{\mathrm{ad}}^F$
through its actual algebraic inner-diagonal, field, graph and
factor-permutation companions. Its induced map on relative
quotients is an isomorphism on the base group \eqref{u-even_characteristic_proper_levi_transfer-eq-7}; an additional
kernel on the companion quotient may be inflated trivially.
This is precisely the central-quotient and actual-pullback argument
proved in Section~\ref{construction-qeven_relative_eta_extensions}.

The pair $(\mathbf L,\lambda)$ is unipotent $d$-cuspidal in
$\mathbf C$; its cuspidality is intrinsic to $\lambda$, and its
$d$-split condition follows from the displayed centralizer equality.
On an $F$-cycle of length $a$, the corresponding parameter is
$d_a=d/\gcd(d,a)=\operatorname{ord}_\ell(q^a)$. Projection of
the $\Phi_d$-torus and product Deligne--Lusztig restriction give
the actual $d_a$-cuspidal factor sources. Apply RSST Lemma 8.7
to each simple adjoint factor. It states that \emph{every}
relative Weyl character extends to its field--graph inertia, with
no character-degree restriction. Tensor-place permutation of
equal extensions gives a representation of the full allowed wreath
inertia group; different field forms are kept separate unless an
actual algebraic isomorphism with a consistent cycle action is
present. Thus every $\eta\in\Irr(W_\theta)$ extends to its
inertia in $\widehat N_\theta/L$.

Restrict \eqref{u-even_characteristic_proper_levi_transfer-eq-4} to $N_\theta$, multiply by $\eta$, and induce to
$N$. To extend the resulting character, multiply \eqref{u-even_characteristic_proper_levi_transfer-eq-4} by the
relative extension of $\eta$ and induce from its inertia in
$\widehat N_\theta$ to the full character inertia in
$\widehat N$. Mackey restriction gives the original irreducible
character on $N$, so this is an irreducible extension.
The fixed actual extension $\widehat\lambda$, the invariant
Tits formula, and the relative-label action make the source
extension map equivariant. The characteristic-two notes also
prove the full regular quotient-linear covariance: the finite
regular group is $G\times Z$, quotient-linear twists affect
only the scalar factor, and $W_{\widetilde\theta}=W_\theta$.
No assumption about genuine upper extensions of arbitrary
relative irreducibles has been inferred from the honest Weyl
section alone; the actual RSST pullback supplies that step.
\end{proof}

\begin{proposition}[The exact product bijection]\label{result-even_characteristic_proper_levi_transfer-22b343cffb}\label{u-even_characteristic_proper_levi_transfer-bijection}
Let $C_Q$ be the correspondent of $c$ in $M_K=\N_K(Q)$.
There is an ambient-source-stabilizer-equivariant bijection
\begin{equation}
 \varphi:\Irr_0(c)\longrightarrow\Irr_0(C_Q)                 \label{u-even_characteristic_proper_levi_transfer-eq-8}
\end{equation}
and every image character extends to its full inertia in the
ambient source normalizer. The bijection preserves the central
characters on $\Z(G)$.
\end{proposition}
\begin{proof}
Apply the primary RSF arXiv:2602.14902 Lemma 7.17 to the
unipotent block $c_0$, with disconnected quotient equal to one,
and multiply by $\xi_s$. Its Theorem 7.16 applies to this
actual Levi: its derived subgroup is simply connected, its
root factors are ordinary $A,D$, its center component is
two-primary, and its Frobenius has no triality component.
Thus every odd nondefining prime, including $3$, satisfies
Definition 7.7. The height-zero degree argument forces the
centralizer-block defect group to equal $D$. The characteristic
maximal normal abelian subgroup in \eqref{u-even_characteristic_proper_levi_transfer-eq-3} then forces the original
source $(\mathbf L,\lambda)$ to be retained. Consequently
$\Irr_0(c)$ is exactly the height-zero part of the disjoint
source-series union
$\theta_t=\lambda\xi_s|_L\xi_t$, up to $M_K$-conjugacy.
For each retained central twist, Enguehard's Proposition 2.3.6
gives membership of its entire series in $c_0$ before the
$\xi_s$ twist. It is not used to assert that all positive-height
characters retain the original source.

The source block has central defect $Q$. Its $|Q|$ ordinary
characters are exactly the distinct central dual $\ell$-twists
of $\lambda$, since these have the same block and number $|Q|$;
this is the final source-block argument in RSF Lemma 7.17,
using Cabanes--Enguehard Proposition 22.16. Equations \eqref{u-even_characteristic_proper_levi_transfer-eq-3}
imply $L=\C_K(Q)$, so Navarro Theorems
9.19--9.20 give a unique block of $M_K$ covering this source block.
The source pair makes it exactly $C_Q$. Clifford theory therefore
parametrizes all its characters as
\begin{equation}
 \psi_{t,\eta}=\operatorname{Ind}_{(M_K)_{\theta_t}}^{M_K}
             (\Lambda(\theta_t)\eta),\qquad
 \eta\in\Irr(W_{\theta_t}).                                \label{u-even_characteristic_proper_levi_transfer-eq-9}
\end{equation}
The choice of $\Lambda$ is Lemma \ref{u-even_characteristic_proper_levi_transfer-extensions}.

Rossi's published Lemmas 3.5 and 3.6 apply with $K$ as an
$F$-stable Levi of the \emph{simple connected-center ambient}
adjoint type-$D$ group. Their hypothesis is on this ambient group,
not that the derived group of $K$ itself be simple. They give
canonical equivariant global labels $\chi_{t,\eta}$ and the
exact formula
\begin{equation}
 \chi_{t,\eta}(1)_\ell
   =|K:(M_K)_{\theta_t}|_\ell\theta_t(1)_\ell\eta(1)_\ell
   =|K:M_K|_\ell\psi_{t,\eta}(1)_\ell.                     \label{u-even_characteristic_proper_levi_transfer-eq-10}
\end{equation}
Hence heights are equal. The height-zero source-retention
statement makes mapping these identical labels a bijection
of exactly the two height-zero sets in \eqref{u-even_characteristic_proper_levi_transfer-eq-8}.
Product and factor-permutation
actions are already part of these actual ambient label actions,
so the map is equivariant under the pair stabilizer. To obtain
the whole block-source stabilizer, use Enguehard's uniqueness of
the canonical unipotent $d$-cuspidal block source. A companion
fixing $Q$ and $c_0$ normalizes $\mathbf L$ and sends $\lambda$
into its $\N_K(\mathbf L)$-orbit. Choose a member of that
normalizer to return the source to $\lambda$; then both label maps
are equivariant under the resulting pair stabilizer. Two choices
differ by the source inertia, under which both maps are already
equivariant. Since conjugation by $M_K$ fixes its induced character,
the resulting map is independent of this correction and is
equivariant under precisely the ambient stabilizer required in
the transfer theorem. Lemma \ref{u-even_characteristic_proper_levi_transfer-extensions} gives
the stated inertia extensions for its images. The center of $G$
is trivial in the present realization, so its central-character
requirement is automatic; the extra regular center is treated below.
\end{proof}

\begin{theorem}[Direct transfer for the ordinary even-characteristic branch]\label{result-even_characteristic_proper_levi_transfer-81c67d7c97}
Under the ordinary universal-cover scope above, the actual
BR source-label map on $B$, with local group $M=\N_G(Q)$,
has the strong blockwise conclusion of
Definition~\ref{def:strong-blockwise-correspondence} in the finite
part of the simultaneous rank argument. Its source, regular and
inner block premises are proved below; its full fixed-defect map
and original projective trace clauses are completed by
Propositions~\ref{prop:ordinary-fixed-defect-map} and
\ref{prop:ordinary-original-lift}.
\end{theorem}
\begin{proof}
For $s=1$ use the construction in
Section~\ref{construction-even_characteristic_unipotent_assembly}.
For $s\ne1$, Lemma \ref{u-even_characteristic_proper_levi_transfer-levi} and Bonnaf\'e--Rouquier supply
the actual pair of blocks $(B,c)$ in Ruhstorfer's Theorem 2.12.
Their splendid equivalence identifies defect groups, so choose
the shared realization $D\le K$ and its characteristic subgroup
$Q$ from \eqref{u-even_characteristic_proper_levi_transfer-eq-3}, as in the theorem's local construction.

For a regular embedding of the global group, put
$Z=\Z(\widetilde{\mathbf G})^F$. The characteristic-two central
isogeny gives
\begin{equation}
 \widetilde G=G\times Z,\quad
 \widetilde K=K\times Z,\quad
 \widetilde M_K=M_K\times Z.                               \label{u-even_characteristic_proper_levi_transfer-eq-11}
\end{equation}
We check the coherent source-family premises of that transfer.
Transport the canonical source-label map under the actual
$K\mathcal A$ action to all conjugate blocks. Its definition
uses the same source extension and the same relative label,
so corrections by source-pair inertia fix the induced character,
as in Proposition~\ref{u-even_characteristic_proper_levi_transfer-bijection}. These transported maps
therefore form one coherent saturated family. For a fixed $c$
its returning subgroup is
\begin{equation}
 \mathcal A_C=\{a\in\mathcal A:c^a\in c^{\widetilde K}\}
             =\mathcal A_c,                             \label{u-even_characteristic_proper_levi_transfer-eq-12}
\end{equation}
where the last equality follows from the central direct product
\eqref{u-even_characteristic_proper_levi_transfer-eq-11}. The whole family is equivariant; its fixed-$c$ fibre is
equivariant for \eqref{u-even_characteristic_proper_levi_transfer-eq-12}. It is not asserted to be stable under a
companion moving $c$.

For (i), set
$\widetilde\varphi(\chi\otimes\nu)=\varphi(\chi)\otimes\nu$
for all $\nu\in\Irr(Z)$. The map is equivariant under quotient
linear twists and the returning ambient field--graph source
companions; every other companion carries it to the map on
the corresponding conjugate block.
It preserves the central character $\nu$ on the full regular center.

For (ii), use \eqref{u-even_characteristic_proper_levi_transfer-eq-8}. Its source-stabilizer equivariance is Proposition
\ref{u-even_characteristic_proper_levi_transfer-bijection}, and \eqref{u-even_characteristic_proper_levi_transfer-eq-11} proves the required covering-fiber equality.
If $\chi$ extends to a subgroup $H$ of the ambient $K\mathcal A$
in Ruhstorfer's notation, then $H$ fixes $\chi$ and its image
character. Lemma \ref{u-even_characteristic_proper_levi_transfer-extensions} extends that image to its
full ambient local inertia group, and restriction gives an extension
to $\N_H(Q)$. This proves the conditional extension requirement;
it does not assume a global all-character extension theorem for
general linear or unitary groups.

For (iii), every $\chi$ is invariant under the central factor in
\eqref{u-even_characteristic_proper_levi_transfer-eq-11}, and its covering characters and their Clifford correspondents
are $\chi\otimes\nu$. Their blocks are $c\otimes\Bl(\nu)$.
The matching local Clifford characters have blocks
$C_Q\otimes\Bl(\nu)$. Block induction respects the direct
central product and $C_Q^K=c$, giving exactly
\[
 (C_Q\otimes\Bl(\nu))^{K\times Z}
       =c\otimes\Bl(\nu).
\]
Thus the precise Clifford-correspondent block equation is proved.
There is no hidden stability assumption on other covering blocks.

At the regular intermediate groups all matched characters and
maps are the same tensor products in \eqref{u-even_characteristic_proper_levi_transfer-eq-11}; hence their actual
restriction and induction multiplicities are equal. If an
ordinary character extends to an actual source upper subgroup,
the local extension constructed above is defined on that
subgroup's $Q$-normalizer. Thus the coherent regular maps,
the conditional-extension clause, and the displayed source-block
equation supply the saturated transfer's complete source premises.
The induced diagonal BR complex gives
$\operatorname{Res}_G\widetilde R=R\operatorname{Res}_K$.
Consequently $B^a\in B^{\widetilde G}$ exactly when
$c^a\in c^{\widetilde K}$, so \eqref{u-even_characteristic_proper_levi_transfer-eq-12} includes every actual
returning ambient block stabilizer. Since $\widetilde K=K\times Z$,
such a companion stabilizes $c$. Let $(D,c_D)$ be the chosen
maximal $c$-Brauer pair. Conjugacy of maximal Brauer pairs in
$K$ gives $k\in K$ with
\[
                 (D,c_D)^{ak}=(D,c_D).
\]
The intrinsic subgroup $Q$ is characteristic in $D$, so $ak$
normalizes $Q$ and preserves the unique $c$-subpair $(Q,c_Q)$
contained in $(D,c_D)$. These actual corrected representatives
are used in the local returning equation. The source family
and upper modules are transported with the same correction;
its inner factor and every defining power word are retained.
Apply Section~\ref{construction-proper_levi_saturated_BR_transfer_variant}
to these actual families and the independent global inputs.
Its proof supplies all five finite iAM premises, local regular
multiplicity one, and the full intermediate integral BR corner.
For every actual companion inertia, cyclic in twisted type
and a subgroup of $S_3\times C_f$ in untwisted type,
including mixed quotients at three, first form the actual Schur
group in Section~\ref{sec:schur-ending}.
Lemmas~\ref{schur-lem:diagonal} and \ref{schur-lem:sylow}
provide its diagonal equations and the additional central-Sylow
hypothesis when needed; Proposition~\ref{schur-prop:ending} then
applies the complete finite outer block-lift proof of
Section~\ref{sec:finite}. The full block Butterfly theorem
\cite[Theorem~4.6]{Sp18} gives the strong relation after
quotienting by $\ker\chi\cap\Z(G)$. The original common-section
and trace clauses are Proposition~\ref{prop:ordinary-original-lift}.
No larger printed fixed-$c$ equivariance and no abelian replacement
of triality are used. Before this finite completion, the
current-rank source construction uses only the coherent family,
its conditional extension and its regular and inner block equations.
\end{proof}

\paragraph{Domain of the construction.}
This characteristic-two transfer uses the ordinary odd-prime
defect formulas, \cite[Theorem~3.3]{Sp25}, the actual
unipotent-source pullback and relative action of
\cite[Lemma~8.7]{RSST}, and the connected-centre degree and
block formulas of \cite{Eng13,Rossi25}.
Lemmas~\ref{lem:qeven-levi-chamber},
\ref{lem:qeven-levi-all-unipotent} and
\ref{lem:qeven-levi-all-relative} supply the physical
proper-Levi source modules and every relative character.
The characteristic base
\eqref{u-even_characteristic_proper_levi_transfer-eq-3},
the centralizers
\eqref{u-even_characteristic_proper_levi_transfer-eq-5}--\eqref{u-even_characteristic_proper_levi_transfer-eq-7},
and the returning family
\eqref{u-even_characteristic_proper_levi_transfer-eq-12}
are the literal inputs to the coherent BR transfer;
Theorem~\ref{br-thm:HFupper} retains its actual upper action.
This subsection is restricted to natural
characteristic-two realizations. The exceptional universal
$2^2$-cover of $D_4(2)$ is the separate cover case
of Section~\ref{sec:known-boundaries}; the natural $D_4(2)$
factor uses the source construction of
Proposition~\ref{u-natural_d4_2_intrinsic_Q_auxiliary-source}
and the full relation of
Theorem~\ref{u-natural_d4_2_intrinsic_Q_auxiliary-full}.

\endgroup

\subsection{Minimal proper Levi classes in native triality}\label{construction-d4_mixed_levi_class_cover}

\begingroup

\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Bl\endcsname
\renewcommand{\Bl}{\operatorname{Bl}}
\else
\newcommand{\Bl}{\operatorname{Bl}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi

\paragraph{The precise assertion.}
Let $\mathbf G$ be simply connected of type $D_4$ in
odd characteristic, $F=F_q$, and let $\mathbf G^*$
be its adjoint dual. Let $s\in(\mathbf G^*)^{F^*}$
be the canonical semisimple $\ell'$ parameter of a
block, $\ell\ne p$ odd. Suppose its rational class
is stable under an actual automorphism whose diagram
projection is a triality three-cycle, possibly
multiplied by any field power and corrected by an
inner-diagonal element. Then the proper minimal Levi
used in the rational Bonnaf\'e--Rouquier reduction
cannot have derived type $A_3$ or $A_1^2$.
Its remaining types are
\begin{equation}
                  1,\quad A_1,\quad A_1^3,\quad A_2.       \label{u-d4_mixed_levi_class_cover-eq-1}
\end{equation}
Each type in \eqref{u-d4_mixed_levi_class_cover-eq-1} has the full local regular-cover
input for any actual mixed upper action stabilizing
the chosen rational Levi. At three the $A_2$ input
uses its actual derived subgroup, as proved in
Section~\ref{construction-proper_d4_a2_derived_block_lift}.
This is a statement about the local premises of
Ruhstorfer's Theorem~2.12. It does not replace that
theorem's ambient equivariant equivalences or its
global good-origin premise.

\paragraph{Primary hypotheses.}
The canonical idempotent and rational parameter
are those of Brou\'e--Michel used in Ruhstorfer,
\emph{Jordan decomposition for the Alperin--McKay
conjecture}, \url{https://arxiv.org/abs/2010.04499}.
In particular a stabilizer of the block stabilizes
its canonical $e_s$ and hence the rational dual
class of $s$. We use the \emph{exact} minimal-Levi
definition in the primary introduction and
Section~2.5 of that source, namely containment of
\begin{equation}
 H_F(s):=\C_{\mathbf G^*}^{\circ}(s)
                            \C_{(\mathbf G^*)^{F^*}}(s).  \label{u-d4_mixed_levi_class_cover-eq-2}
\end{equation}
The connected algebraic centralizer in \eqref{u-d4_mixed_levi_class_cover-eq-2} is
retained in full; it is not replaced by its finite
fixed points. The actual rational Levi, regular
embedding and actual transported companions are
the ones appearing in the three premises of
Theorem~2.12. The local proof below works for every
finite upper group of such companions; it does not
require them to split into pure graph and field
generators. For ordinary twisted ${}^2D_4$, an
actual companion commuting with its defining
Frobenius has diagram projection in the centralizer
of the defining transposition, so there is no
triality-three case. The remaining ordinary
transposition case uses the vector-Levi input.

\paragraph{A functorial minimal Levi.}
Write $C=\C_{\mathbf G^*}(s)$, let
$A_F$ be the image of $C^{F^*}$ in $C/C^{\circ}$,
and define
\begin{equation}
 S_F(s)=\bigl(\Z^{\circ}(C^{\circ})^{A_F}\bigr)^{\circ},
 \qquad L_F^*(s)=\C_{\mathbf G^*}(S_F(s)).                \label{u-d4_mixed_levi_class_cover-eq-3}
\end{equation}
For comparison, define
\begin{equation}
 S_{\rm geom}(s)=
       \bigl(\Z^{\circ}(C^{\circ})^{C/C^{\circ}}\bigr)^{\circ},
 \qquad L_{\rm geom}^*(s)=\C_{\mathbf G^*}(S_{\rm geom}(s)).\label{u-d4_mixed_levi_class_cover-eq-4}
\end{equation}
These two Levis need not agree. Formula \eqref{u-d4_mixed_levi_class_cover-eq-3} uses
the rational component image, whereas \eqref{u-d4_mixed_levi_class_cover-eq-4} uses
every geometric component.

\begin{lemma}\label{result-d4_mixed_levi_class_cover-6a0ba3926c}\label{u-d4_mixed_levi_class_cover-minimal}
The group $L_F^*(s)$ is the unique smallest Levi
containing $H_F(s)$, is $F^*$-stable, and is
functorial under all actual automorphisms commuting
with $F^*$. The analogous assertion for the entire
geometric centralizer is \eqref{u-d4_mixed_levi_class_cover-eq-4}. In particular
$L_F^*(s)\le L_{\rm geom}^*(s)$.
\end{lemma}
\begin{proof}
The reductive connected centralizer $C^{\circ}$
contains a maximal torus of $\mathbf G^*$. Hence
the identity component of the ambient centralizer
of $C^{\circ}$ is $\Z^{\circ}(C^{\circ})$.
Taking the component action of \eqref{u-d4_mixed_levi_class_cover-eq-2} gives exactly
$S_F(s)=\C_{\mathbf G^*}(H_F(s))^{\circ}$.
This is a torus, centralized by $H_F(s)$.
Consequently its connected ambient centralizer
is a Levi containing $H_F(s)$.

If a Levi $M^*$ contains $H_F(s)$, then its
connected center lies in $S_F(s)$. Therefore
\[
 \C_{\mathbf G^*}(S_F(s))
       \le\C_{\mathbf G^*}(\Z^{\circ}(M^*))=M^*.
\]
This proves minimality and uniqueness. The group
$H_F(s)$ is $F^*$-stable, so both groups in \eqref{u-d4_mixed_levi_class_cover-eq-3}
are $F^*$-stable. An automorphism $\tau$ commuting
with $F^*$ takes \eqref{u-d4_mixed_levi_class_cover-eq-2} for $s$ to \eqref{u-d4_mixed_levi_class_cover-eq-2} for $\tau(s)$;
it consequently takes \eqref{u-d4_mixed_levi_class_cover-eq-3} to \eqref{u-d4_mixed_levi_class_cover-eq-3}. The same proof
with all components gives \eqref{u-d4_mixed_levi_class_cover-eq-4}. The inclusion follows
from $S_{\rm geom}(s)\le S_F(s)$.
\end{proof}

In particular, if $\tau(s)=gsg^{-1}$ with
$g\in(\mathbf G^*)^{F^*}$, then
\begin{equation}
 \tau(L_F^*(s))=gL_F^*(s)g^{-1}.                         \label{u-d4_mixed_levi_class_cover-eq-5}
\end{equation}
No connected-centralizer assumption or choice of
a simply connected lift of $s$ occurs here.

\paragraph{The three $A_3$ classes.}
Use the standard roots
\begin{equation}
 \alpha_1=e_1-e_2,\quad \alpha_2=e_2-e_3,
 \quad\alpha_3=e_3-e_4,\quad\alpha_4=e_3+e_4.
                                                               \label{u-d4_mixed_levi_class_cover-eq-6}
\end{equation}
The Weyl group consists of coordinate permutations
and sign changes with an even total number of minus
signs. Let $\gamma$ act by
$\alpha_1\mapsto\alpha_3\mapsto\alpha_4\mapsto\alpha_1$
and fix $\alpha_2$.

\begin{lemma}\label{result-d4_mixed_levi_class_cover-1be4990a7b}\label{u-d4_mixed_levi_class_cover-a3classes}
There are exactly three geometric Levi classes
with derived type $A_3$. Triality cyclically
permutes them.
\end{lemma}
\begin{proof}
A Levi is conjugate to a standard Levi. An $A_3$
standard Levi omits exactly one outer node of \eqref{u-d4_mixed_levi_class_cover-eq-6}.
The rational line of its connected-center
cocharacters is respectively one of
\begin{equation}
 \mathbb Q e_1,\qquad
 \mathbb Q\frac{e_1+e_2+e_3-e_4}{2},\qquad
 \mathbb Q\frac{e_1+e_2+e_3+e_4}{2}.                    \label{u-d4_mixed_levi_class_cover-eq-7}
\end{equation}
The first line has support of size one and the
other two have support of size four, so an even
signed permutation cannot exchange them. For a
four-support line the product of the four signs
is well-defined: replacing a generator by its
negative changes four signs. That product is
preserved by the Weyl group and distinguishes
the last two lines in \eqref{u-d4_mixed_levi_class_cover-eq-7}. Thus the three
standard possibilities are in three distinct
classes. Triality permutes their omitted nodes,
so its action on these classes is a three-cycle.
\end{proof}

\paragraph{The three $A_1^2$ classes.}
For completeness the elementary argument of
Section~\ref{construction-rank_four_source_root_class} applies to
all such Levis, without a toral-source restriction.
Two orthogonal roots have either equal supports
or disjoint supports. Equal-support pairs give
one Weyl class, represented by
$\{\pm\alpha_3,\pm\alpha_4\}$. For disjoint-support
pairs, multiply the four nonzero coefficients.
This product is invariant under root reversal
and even signed permutations and has two values.
Each value is one class. Representatives are
\begin{equation}
 \{\pm\alpha_3,\pm\alpha_4\},\quad
 \{\pm\alpha_1,\pm\alpha_3\},\quad
 \{\pm\alpha_1,\pm\alpha_4\}.                            \label{u-d4_mixed_levi_class_cover-eq-8}
\end{equation}
Their root spans contain precisely these four
roots, so they are the three $A_1^2$ Levi classes.
Triality sends the first pair to the third, then
to the second, then back to the first.

Conjugacy of Levis containing a common maximal
torus is detected by Weyl conjugacy: given an
algebraic conjugator, conjugate its transported
maximal torus back inside the connected target
Levi. The resulting conjugator normalizes the
ambient maximal torus and gives the Weyl
element. Thus \eqref{u-d4_mixed_levi_class_cover-eq-7}--\eqref{u-d4_mixed_levi_class_cover-eq-8} distinguish algebraic
group-conjugacy classes, not just chosen root
presentations. Inner-diagonal corrections in a
regular embedding are algebraically inner and
cannot merge these classes.

\paragraph{Fields and rational forms.}
Every standard Levi is stable under every pinned
field power $F_p^a$. If $L'=hL_Ih^{-1}$ is any
Levi, its field image is
$F_p^a(h)L_IF_p^a(h)^{-1}$. Thus a field power
acts trivially on the set of geometric Levi
classes. Changing a rational torus, an inner
Frobenius word, or a diagonal correcting element
also acts trivially on that set. A rational
conjugacy implies algebraic conjugacy; different
rational forms within a single geometric class
cannot enlarge the possible diagram projection.
Central cocycles of a lift of $s$ cannot help:
they project to the same adjoint $s$ and leave
the entire groups \eqref{u-d4_mixed_levi_class_cover-eq-2}--\eqref{u-d4_mixed_levi_class_cover-eq-4} unchanged.

\begin{proposition}\label{result-d4_mixed_levi_class_cover-632b3f48f9}\label{u-d4_mixed_levi_class_cover-mixedexclude}
Suppose the rational class of $s$ is stable
under an actual mixed automorphism with diagram
projection $\gamma$ or $\gamma^2$. If $L_F^*(s)$
is proper, its derived type belongs to \eqref{u-d4_mixed_levi_class_cover-eq-1}.
The same exclusion holds for a proper
$L_{\rm geom}^*(s)$.
\end{proposition}
\begin{proof}
By \eqref{u-d4_mixed_levi_class_cover-eq-5} the mixed automorphism fixes the
geometric class of $L_F^*(s)$. Its field and
inner-diagonal parts fix every geometric Levi
class, so its diagram part must do so as well.
Lemmas~\ref{u-d4_mixed_levi_class_cover-a3classes} and \eqref{u-d4_mixed_levi_class_cover-eq-8} exclude $A_3$
and $A_1^2$. The complete proper standard-Levi
list in $D_4$ is
$1,A_1,A_1^2,A_2,A_1^3,A_3$, proving the claim.
The argument for \eqref{u-d4_mixed_levi_class_cover-eq-4} is identical.
\end{proof}

The stabilizer of an individual class in either
three-class family is a diagram transposition
subgroup. Hence even an inertia with only a
\emph{mixed} triality--field generator is
excluded from these families. Pure triality
stability is unnecessary. When an $A_3$ or
$A_1^2$ source occurs, conjugate its class by a
diagram automorphism to the vector class. Its
entire allowed diagram projection then lies in
the standard transposition subgroup preserving
the vector central direction. The actual vector
cover and the proof in
Section~\ref{construction-proper_spin_levi_block_lift} apply
to those cases, with the full $\Spin_6$ input of
Section~\ref{construction-spin6_prime_three_block_certificate}
at three. This is transport of the whole map
and its central labels; it is not a claim that
one fixed vector cover is triality equivariant.

\paragraph{The intrinsic covers in the remaining classes.}
Let $\mathbf L$ be the actual primal Levi dual
to a row of \eqref{u-d4_mixed_levi_class_cover-eq-1}. Multiplication is the canonical
central isogeny
\begin{equation}
 \mu:\mathbf P=[\mathbf L,\mathbf L]
                       \times\Z^{\circ}(\mathbf L)
                    \longrightarrow\mathbf L.             \label{u-d4_mixed_levi_class_cover-eq-9}
\end{equation}
Both factors embed in $\mathbf L$. Every actual
algebraic automorphism stabilizing $\mathbf L$
lifts \emph{functorially} to \eqref{u-d4_mixed_levi_class_cover-eq-9}, by its
restrictions to the derived group and connected
center. It may permute geometric simple factors,
and its torus action is retained. This lifting
is a homomorphism of actual actions, so it
preserves all mixed power and commutator words.

Here is an explicit kernel calculation in the
simply connected cocharacter lattice
\[
 Y=\{(x_1,x_2,x_3,x_4)\in\mathbb Z^4:
                                      \textstyle\sum x_i\equiv0\pmod2\}.
\]
For $A_1$ take the derived basis $\alpha_1$ and
central basis
$(1,1,0,0),(0,0,1,1),(0,0,1,-1)$.
Their combined lattice has index two in $Y$.
For outer $A_1^3$, take
$\alpha_1,\alpha_3,\alpha_4$ and central basis
$\omega_2^{\vee}=e_1+e_2$; again the index is two.
In the latter case the relation
\[
 \tfrac12(\alpha_1+\alpha_3+\alpha_4+\omega_2^{\vee})
                                      =e_1+e_3\in Y
\]
shows that the kernel couples the three
derived minus signs with the toral minus sign.
For $A_2$ take $\alpha_1,\alpha_2$ and central
basis $(1,1,1,1),(1,1,1,-1)$; their combined
lattice has index three. Therefore
\begin{equation}
 \begin{array}{c|c|c}
 \text{derived type}&\text{intrinsic kernel}&
                         \text{derived finite factors}\\\hline
 1&1&1\\
 A_1&\mu_2&SL_2(q)\\
 A_1^3&\mu_2&\prod_{\mathcal O}SL_2(q^{|\mathcal O|})\\
 A_2&\mu_3&SL_3^\epsilon(q)
 \end{array}                                                \label{u-d4_mixed_levi_class_cover-eq-10}
\end{equation}
The product in \eqref{u-d4_mixed_levi_class_cover-eq-10} is over the \emph{actual}
Frobenius cycles of the three geometric $A_1$
factors. Inner Frobenius words are removed by
Lang transport, with their induced finite upper
actions transported at the same time. One may
obtain $SL_2(q^2)$ or $SL_2(q^3)$; no assertion
that all factors are $SL_2(q)$ is made. An actual
mixed companion commuting with Frobenius permutes
cycles of equal length and acts on each finite
factor by its actual semilinear action, including
cycle rotations and their inner power relations.

\paragraph{The finite rational kernel and Lang quotient.}
Let $K$ denote the kernel on algebraic points of
\eqref{u-d4_mixed_levi_class_cover-eq-9}, put $P=\mathbf P^F$, $K_0=K^F$, and
$N=\mu(P)$. Then
\begin{equation}
 N\triangleleft L,\quad N=P/K_0,\quad
 L/N=H^1(F,K)=K/(F-1)K.                                   \label{u-d4_mixed_levi_class_cover-eq-11}
\end{equation}
For both $A_1$ rows $K\cong C_2$, is fixed by
odd Frobenius and every actual upper action,
and gives a pure-two Lang quotient. For $A_2$
the finite kernel and quotient have order
dividing three; one must retain the actual
$F$ action on $\mu_3$. If $p=3$, the kernel
scheme $\mu_3$ has no nonidentity algebraic
points. The cover is bijective on algebraic
points, so its rational finite kernel and
Lang quotient are trivial. These observations
license the coprime finite lift at $\ell\ge5$,
but not the $A_2$ tensor-kernel descent at
$\ell=3$.

The kernel $K_0$ intersects each individual
\emph{finite} factor in \eqref{u-d4_mixed_levi_class_cover-eq-10}, and the torus
factor, trivially. The toral kernel projection
is nontrivial whenever $K_0$ is nontrivial;
in the $A_1^3$ row this remains so after any
Frobenius-cycle grouping. This is the required
specific central-product property.

\paragraph{Full block maps in the coprime rows.}
For each finite $A_1$ factor use the full
odd-prime cyclic-defect iAM input, with the
actual upper image in its automorphism group.
This is Koshitani--Sp\"ath,
\url{https://arxiv.org/abs/1310.5512}, Theorem~1.1,
also explicitly applied to $SL_2$ in
Cabanes--Sp\"ath,
\url{https://arxiv.org/abs/1403.4708}, \cite[Proposition~6.2]{CS15}. Defect-zero and small solvable
factors use their full finite identity or
solvable correspondence. On the central torus
use the identity map. Since the derived defects
are cyclic, their tensor defect is abelian;
the characteristic base is the entire defect
group $Q=D$.

At $\ell\ge5$ use the known full type-$A_2$
factor input. At this rank the alternatives are
particularly small: a rank-two toral defect is
Sylow, and all smaller nontrivial defects are
cyclic. The maximal-defect theorem of
Cabanes--Sp\"ath and the full cyclic-defect
theorem therefore suffice. The relative Weyl
group has order dividing six and has no
$\ell$-part, so the rank-two Sylow toral
normalizer is its actual defect normalizer.

The product/wreath statements in Sp\"ath's
\emph{Reduction theorems for some global-local
conjectures}, Proposition~2.18, Theorem~2.21,
and Theorem~4.6, apply to arbitrary finite
character triples. Thus they allow the torus
factor, the actual nonfaithful upper action,
and a permutation whose order is the block
prime. Their full block relation gives the
tensor map, not only a central-triple map.
Tensor central characters matched on $K_0$
make the associated projective representations
the identity on $K_0$.

The descent is specific to \eqref{u-d4_mixed_levi_class_cover-eq-9}. An actual
upper element centralizing $P/K_0$ cannot
permute distinct nontrivial derived factor
images: their intersections are central and
each image contains noncentral elements.
After each factor is preserved its commutator
lies in $K_0$ intersected with that factor,
which is one. The same argument applies to
the preserved torus factor. Thus the quotient
introduces no additional upper centralizer
scalars. For each intermediate group $U$,
\begin{equation}
 e_{K_0}=|K_0|^{-1}\sum_{k\in K_0}k,\qquad
 \mathcal O Ue_{K_0}\cong\mathcal O(U/K_0)                  \label{u-d4_mixed_levi_class_cover-eq-12}
\end{equation}
transfers the blocks. For an $\ell$-subgroup $D$
the centralizer quotient and Brauer corner
are
\begin{equation}
 \C_{U/K_0}(DK_0/K_0)=\C_U(D)K_0/K_0,
 \qquad\operatorname{Br}_D(e_{K_0})=e_{\C_{K_0}(D)}.        \label{u-d4_mixed_levi_class_cover-eq-13}
\end{equation}
Coprime complement conjugacy proves the first
equation, and the orbit congruence
$|\C_{K_0}(D)|\equiv|K_0|\pmod\ell$ makes the
quotient Brauer corners commute. Consequently
all intermediate block induction equations
survive \eqref{u-d4_mixed_levi_class_cover-eq-12}, as in the established specific
kernel proof in
Section~\ref{construction-proper_spin_levi_block_lift}.

Since the index in \eqref{u-d4_mixed_levi_class_cover-eq-11} is prime to $\ell$,
all covering-block defects lie in $N$.
Toral Lang solutions realizing the actual
classes in $H^1(F,K)$ centralize $Q$ and give
\begin{equation}
 L=N\C_L(Q),\qquad
 \widetilde L=N\C_{\widetilde L}(Q).                       \label{u-d4_mixed_levi_class_cover-eq-14}
\end{equation}
At the covered block inertia use the defect
Frattini argument and Ruhstorfer's primary
Proposition \cite[Proposition~1.12]{Ruh20}; then use
Fong--Reynolds induction to the actual Levi.
These are precisely the finite group and
covering-block hypotheses verified in the
proper-Spin lift. Central Lang cocycles are
retained in this construction; they are not
discarded by imposing separate pure periods
on graph and field operators.

\paragraph{The $A_2$ row at three.}
For this row the actual normal subgroup
$L_0=[\mathbf L,\mathbf L]^F$ is used instead.
The minimality in \eqref{u-d4_mixed_levi_class_cover-eq-3} makes its covered block
strictly quasi-isolated by Ruhstorfer's
\cite[Lemma~3.7]{Ruh20}. The proof in
Section~\ref{construction-proper_d4_a2_derived_block_lift}
establishes the full map at $\N_{L_0}(D_0)$:
its generic torus-normalizer map is genuinely
refined using Navarro--Sp\"ath Theorem~7.1
for the solvable torus normalizer. That proof
then applies the normal-subgroup full block
lift in the actual $L_0\triangleleft L$,
and refines the solvable $\N_L(D_0)$ to
$\N_L(D)$. Its derived defect-zero alternative
has central Levi defect and uses the identity.
Thus the row supplies the full local map
with $Q=D$ under every actual mixed upper
group. No coprime $\mu_3$ descent is asserted.

\paragraph{Full regular covariance.}
Use the same associated projective representations
on every intermediate regular upper group.
For $L\le J$ the character-triple formula is
\begin{equation}
 \mathcal P|_J\otimes\mathcal Q
       \longmapsto
 \mathcal P'|_{J\cap\N_X(Q)}
                  \otimes\mathcal Q|_{J\cap\N_X(Q)},       \label{u-d4_mixed_levi_class_cover-eq-15}
\end{equation}
followed by the actual Clifford induction.
Formula \eqref{u-d4_mixed_levi_class_cover-eq-15} commutes with every quotient
linear twist, including the full two-part,
and with every actual upper companion. Its
centralizer scalar clause matches the values
on $\Z(\widetilde G)$. A trivial multiplier
on an actual global subgroup is the same
trivial multiplier on its $Q$-normalizer;
this is conditional extension for that exact
subgroup, with its actual mixed relations.
The intermediate block clause at
$\widetilde L_\chi$ gives exactly the block
equality for the two Clifford correspondents.
These are the three premises of Ruhstorfer's
Theorem~2.12, as in its proof of \cite[Lemma~3.13]{Ruh20}. Pure-triality stability is
not an additional premise of any of these
local constructions.

\begin{theorem}[The mixed-inertia proper-Levi input]\label{result-d4_mixed_levi_class_cover-4d3fd796e3}
Under the canonical rational-parameter and
actual Levi/regular-upper hypotheses above,
every proper minimal $D_4$ Levi source admits
the full local regular map required by
Ruhstorfer's Theorem~2.12(i), and the matching
conditional extension and Clifford block
properties (ii)--(iii). If its actual inertia
contains a mixed companion with triality-three
diagram projection, its derived type is one
of \eqref{u-d4_mixed_levi_class_cover-eq-1}, handled by the intrinsic covers or
the actual derived $A_2$ proof at three.
If its type is $A_3$ or $A_1^2$, its diagram
projection lies in a transposition subgroup,
and the existing vector input applies after
transport of the entire source. This closes
the mixed-only proper-Levi \emph{local map}
boundary; it does not assert the ambient
good-origin or equivalence hypotheses anew.
\end{theorem}

\paragraph{Root calculation.}
An independent enumeration of the $192$ even
signed permutations, on the root systems of
all proper subsets of \eqref{u-d4_mixed_levi_class_cover-eq-6}, gives the following
class counts:
\[
\begin{array}{c|rrrrrr}
\text{type}&1&A_1&A_1^2&A_2&A_1^3&A_3\\\hline
\text{Weyl classes}&1&1&3&1&1&3.
\end{array}
\]
Triality acts by a three-cycle on each of the
two three-class rows and fixes the unique
class in each remaining row. The elementary
proofs above, rather than the enumeration,
establish the assertions.

\endgroup

\subsection{\texorpdfstring{The intrinsic local subgroup for a proper $A_2$ Levi}{The intrinsic local subgroup for a proper A2 Levi}}\label{construction-proper_d4_a2_derived_block_lift}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Bl\endcsname
\renewcommand{\Bl}{\operatorname{Bl}}
\else
\newcommand{\Bl}{\operatorname{Bl}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi

\paragraph{Hypotheses.}
Let $q$ be odd, $3\nmid q$, and let $\mathbf G$ be simply
connected of ordinary type $D_4$. Let $\mathbf L$ be an actual
$F$-stable proper Levi with derived root system $A_2$, and put
\begin{equation}
 L=\mathbf L^F,\qquad L_0=[\mathbf L,\mathbf L]^F
       \cong SL_3^\epsilon(q),\qquad \epsilon\in\{1,-1\}.
                                                               \label{u-proper_d4_a2_derived_block_lift-eq-1}
\end{equation}
The parameter in \eqref{u-proper_d4_a2_derived_block_lift-eq-1} is the parameter of the actual derived
Frobenius; the argument also applies with this parameter replaced
by any original Frobenius-cycle parameter. Assume that $\mathbf
L^*$ is the minimal rational Levi in the Bonnaf\'e--Rouquier
reduction, and let $c$ be the corresponding block of $L$.
Let $\widetilde L$ be its actual regular cover and let $\mathcal A$
be any finite group of the actual algebraic automorphisms
normalizing this Levi and commuting with the defining Frobenius.
All upper groups below are the actual subgroups of
$X=\widetilde L\mathcal A$. In particular no pure-graph or
pure-field splitting of a mixed triality--field element is
assumed.

This construction proves the three local premises of Ruhstorfer's
Theorem~2.12, with $Q=D$, for this Levi. It uses the actual normal
subgroup $L_0\triangleleft L$. It does not descend a tensor
correspondence through the intrinsic central $\mu_3$ cover.
That kernel has order equal to the block prime and would not
satisfy the coprime descent hypotheses of
Section~\ref{construction-proper_spin_levi_block_lift}.

\paragraph{Primary finite-group inputs.}
We use Cabanes--Sp\"ath,
\emph{On the inductive Alperin--McKay condition for simple groups
of type $A$}, \url{https://arxiv.org/abs/1403.4708}, including
Definition~2.1, Theorem~1.1 and its proof in Section~6,
including the explicit exceptional $SL_3$ proposition
with primary label \cite[Proposition~6.3]{CS15}.
Its generic local group is a Sylow-torus normalizer; it is not
silently identified with a defect normalizer.
We use Navarro--Sp\"ath,
\emph{On Brauer's Height Zero Conjecture}, JEMS 16 (2014),
\url{https://ems.press/content/serial-article-files/31954},
Theorem~7.1, Lemma~3.8(a), and the block-isomorphism properties
of Section~3. Theorem~7.1 applies unconditionally when its
normal group is solvable, and applies under any finite upper
group containing that solvable group as a normal subgroup.
Finally we use the proofs of Ruhstorfer,
\emph{Jordan decomposition for the Alperin--McKay conjecture},
\url{https://arxiv.org/abs/2010.04499}, Proposition
\cite[Proposition~1.12]{Ruh20}, \cite[Lemma~3.9]{Ruh20},
and \cite[Lemma~3.13]{Ruh20}. We use their local proofs with the
single known factor \eqref{u-proper_d4_a2_derived_block_lift-eq-1}; we do not assume the full
all-simple-subgraph hypothesis for $D_4$.

\paragraph{The canonical derived block.}
Ruhstorfer's \cite[Lemma~3.7]{Ruh20} shows that every block
$c_0$ of $L_0$ covered by $c$ is strictly quasi-isolated.
Here is the elementary $A_2$ check at three. A noncentral
semisimple class of $PGL_3$ with multiplicity pattern $(2,1)$
has no nontrivial projective scalar permutation of its distinct
eigenspaces, since their dimensions differ. Its entire
centralizer lies in the proper $(2,1)$ Levi. For pattern
$(1,1,1)$ the connected centralizer is a torus. Its projective
component group consists of scalar multiplications preserving
the three eigenvalues. To escape a proper Levi it must be
transitive on the three eigenlines. A nontrivial scalar
permutation then has order three and the eigenvalue multiset
is $a\{1,\zeta,\zeta^2\}$, $\zeta^3=1$. The projective class
has order three. These are the only noncentral quasi-isolated
possibilities, and they cannot be canonical $3'$ labels.
Thus the canonical label of $c_0$ is $1$.

Put $e=\operatorname{ord}_3(\epsilon q)$. The type-$A$
core description now gives:
\begin{itemize}
\item If $e=1$, the unipotent block of $L_0$ is its principal
block, of maximal defect.
\item If $e=2$, the principal block has maximal, cyclic
defect; the other unipotent block is the defect-zero block
with staircase $2$-core $(2,1)$.
\end{itemize}
For clarity, the corresponding statement first holds in
$GL_3^\epsilon(q)$ by its core labels. Every central $3'$
regular label is a determinant-linear twist, whose
restriction to $SL_3^\epsilon(q)$ is trivial. A regular
principal block covers the lower principal block, and covers
only its regular conjugacy orbit. The principal lower block
is already regular invariant. The defect-zero $e=2$ core
likewise restricts without a diagonal $3$-part, since
$3\nmid q-\epsilon$. This verifies the stated lower block
alternatives. In particular the assertion ``all derived
unipotent blocks have maximal defect'' would be incorrect.

\paragraph{The toral subgroup when $e=1$.}
Write $a=v_3(q-\epsilon)$ and $n=3^a$. In a monomial model
of $H=SL_3^\epsilon(q)$ set
\begin{equation}
 Q=\{(x_1,x_2,x_3)\in(\mathbb Z/n\mathbb Z)^3:
                         x_1+x_2+x_3=0\},\qquad
 D_0=Q\rtimes\langle u\rangle,                         \label{u-proper_d4_a2_derived_block_lift-eq-2}
\end{equation}
where $u$ cyclically permutes the coordinates and is the
literal determinant-one permutation matrix of a $3$-cycle.
The order formula and the lifting-the-exponent identity give
\begin{equation}
 |H|_3=3^{2a+1}=|D_0|,
 \qquad Q\cong C_{3^a}^2.                               \label{u-proper_d4_a2_derived_block_lift-eq-3}
\end{equation}
The same model is unitary with diagonal entries in the
norm-one scalar group of order $q+1$.

\begin{lemma}\label{result-proper_d4_a2_derived_block_lift-8a9b6a11c0}\label{u-proper_d4_a2_derived_block_lift-uniqueQ}
If $a\ge2$, every abelian normal subgroup of $D_0$ is
contained in $Q$. Consequently $Q$ is the unique maximal
abelian normal subgroup of $D_0$ and is characteristic.
\end{lemma}
\begin{proof}
Let $A\triangleleft D_0$ be abelian, and suppose
$x\in A\setminus Q$. The action of $x$ on $Q$ is
$u^i$, $i\in\{1,2\}$. Normality implies
$[x,Q]\le A\cap Q$, whereas abelianness implies
$[x,[x,Q]]=1$. Hence $(u^i-1)^2Q=0$.
For the vector $v=(1,-1,0)$ and the convention
$u(x_1,x_2,x_3)=(x_3,x_1,x_2)$ we have
\begin{equation}
 (u-1)^2v=(0,-3,3),\qquad
 (u^2-1)^2v=(3,0,-3).                                  \label{u-proper_d4_a2_derived_block_lift-eq-4}
\end{equation}
Both are nonzero modulo $3^a$ for $a\ge2$, a contradiction.
Thus $A\le Q$. Since $Q$ itself is abelian and normal,
the maximality and uniqueness claims follow, and uniqueness
is invariant under every automorphism of $D_0$.
\end{proof}

Let $T$ be the diagonal torus of $H$. The three natural
weight characters of $Q$ are pairwise distinct, so
$\C_H(Q)=T$ and
\begin{equation}
 M:=\N_H(Q)=T\rtimes S_3.                              \label{u-proper_d4_a2_derived_block_lift-eq-5}
\end{equation}
A literal section of $S_3$ in $SL_3^\epsilon(q)$ is
$\pi\mapsto (-1)^{\operatorname{sgn}(\pi)}P_\pi$,
where $\operatorname{sgn}(\pi)\in\{0,1\}$ denotes parity.
It also works in the unitary model. Thus $M$ is solvable.
By Lemma~\ref{u-proper_d4_a2_derived_block_lift-uniqueQ}, $\N_H(D_0)\le M$. However in
general $M$ is strictly larger: a diagonal $3'$ element
conjugates $u$ by its $3'$ coordinate differences.
Writing $T=Q\times T_{3'}$, it normalizes $D_0$ precisely
when its $T_{3'}$ part centralizes $u$. Such a part must
be scalar of determinant one, and a $3'$ scalar with cube
one is trivial. Consequently
\begin{equation}
 \N_H(D_0)=Q\rtimes S_3,\qquad M=\N_H(D_0)T_{3'}.        \label{u-proper_d4_a2_derived_block_lift-eq-6}
\end{equation}
For odd $q$, the diagonal $(-1,-1,1)$ belongs to
$T_{3'}$ and fails to normalize $D_0$. A normal $C_3$
in the relative $S_3$ therefore does not make $D_0$
normal in the full torus normalizer.

\paragraph{Refining the maximal-defect map to $\N_H(D_0)$.}
For $e=1,a\ge2$, Cabanes--Sp\"ath's generic map is a
full iAM-bijection
\begin{equation}
 \Omega:\Irr_0(H,B_0)\longrightarrow\Irr_0(M,b_M),        \label{u-proper_d4_a2_derived_block_lift-eq-7}
\end{equation}
where $b_M$ is the block of $M$ inducing the principal
block of $H$, and the actual local group is \eqref{u-proper_d4_a2_derived_block_lift-eq-5}.
Let $\Gamma=\N_{\operatorname{Aut}(H)}(D_0,B_0)$.
Lemma~\ref{u-proper_d4_a2_derived_block_lift-uniqueQ} makes $M$ $\Gamma$-stable.
Apply Navarro--Sp\"ath Theorem~7.1 with normal group
$M$ and upper group $M\rtimes\Gamma$. There is no
non-abelian simple group involved in $M$, so its hypothesis
is empty. We obtain
\begin{equation}
 \Pi:\Irr_0(M\mid D_0)
       \longrightarrow\Irr_0(\N_M(D_0)\mid D_0),          \label{u-proper_d4_a2_derived_block_lift-eq-8}
\end{equation}
and for every $\psi$ the full block isomorphism
\begin{equation}
 ((M\rtimes\Gamma)_\psi,M,\psi)
 \ge_b
 ((\N_M(D_0)\rtimes\Gamma)_{\Pi(\psi)},
                         \N_M(D_0),\Pi(\psi)).           \label{u-proper_d4_a2_derived_block_lift-eq-9}
\end{equation}
Its base block equation restricts \eqref{u-proper_d4_a2_derived_block_lift-eq-8} to the Brauer
correspondent $b_{D_0}$ of $b_M$. The $\Gamma$-equivariance
and bijectivity give the same $\Gamma$-stabilizers.
The middle upper group in \eqref{u-proper_d4_a2_derived_block_lift-eq-9} is consequently the middle
upper group for \eqref{u-proper_d4_a2_derived_block_lift-eq-7}, character by character. Transitivity
of full block isomorphisms yields an iAM-bijection
\begin{equation}
 \varphi_0=\Pi\Omega:
 \Irr_0(H,B_0)\longrightarrow
                       \Irr_0(\N_H(D_0),b_{D_0}).        \label{u-proper_d4_a2_derived_block_lift-eq-10}
\end{equation}
Both factors preserve the central-character labels, and
the composition retains all intermediate block equations.
This is a genuine refinement of \eqref{u-proper_d4_a2_derived_block_lift-eq-7}, rather than an
unjustified replacement of its target.

If $e=1,a=1$, the signed parameter satisfies
$\epsilon q\equiv4$ or $7\pmod9$. The explicit primary
\cite[Proposition~6.3]{CS15} proves the full criterion with
$M=\N_H(D_0)$ itself; it supplies \eqref{u-proper_d4_a2_derived_block_lift-eq-10} directly.
If $e=2$ and $c_0$ has nonzero defect, then $D_0$ is
cyclic. In the generic Sylow-torus normalizer its torus
has index two, so its Sylow $3$-subgroup is normal.
The generic inclusion $\N_H(D_0)\le M$ now implies
$M=\N_H(D_0)$. Thus \eqref{u-proper_d4_a2_derived_block_lift-eq-10} follows from the same
maximal-defect result, or from the full cyclic-defect
iAM theorem. No claim that the whole type-$A$ theorem
uses $\N_H(D_0)$ in every rank is needed.

\paragraph{Lifting through the actual derived subgroup.}
Assume first that $c_0$ has nonzero defect, so it is the
principal block and $D_0$ is Sylow in $L_0$. Choose a
defect group $D$ of $c$ with
$D\cap L_0=D_0$. Put
\begin{equation}
 H_X=\N_X(D_0),\qquad M_L=\N_L(D_0).                    \label{u-proper_d4_a2_derived_block_lift-eq-11}
\end{equation}
The actual group $L_0$ is characteristic in $L$ and
normal in $X$. Sylow conjugacy gives $X=L_0H_X$ and
$L=L_0M_L$. Formula \eqref{u-proper_d4_a2_derived_block_lift-eq-10}, restricted to the exact image
of the actual upper action on $L_0$, transfers by the
Butterfly theorem. Its kernel $\C_X(L_0)$ centralizes
$D_0$ and is contained in $H_X$; its scalar matrices
are retained by the central part of the theorem.
Thus the factor correspondence is valid for the
actual character triples in $X$, including a mixed
triality--field upper element whenever it stabilizes
this Levi. No faithful action or perfect upper group
is required.

In Ruhstorfer's Proposition \cite[Proposition~1.12]{Ruh20}
take $N=L_0$, $H=H_X$, and $J=L$. Then
$N\cap H=\N_{L_0}(D_0)$ and
$H=(N\cap H)\N_X(D_0)$, as required. The proposition
gives the actual covering-block correspondence
\begin{equation}
 \widehat\varphi:\Irr_0(L,c)
         \longrightarrow\Irr_0(M_L,C_{D_0}),\qquad
 (X_\chi,L,\chi)\ge_b
 ((H_X)_{\widehat\varphi(\chi)},M_L,
                                \widehat\varphi(\chi)). \label{u-proper_d4_a2_derived_block_lift-eq-12}
\end{equation}
The construction uses the same factor projective
representations for the full covering-block family.
It does not make independent choices at separate
regular intermediate groups.

There is an especially direct way to finish the
normalizer comparison in this $A_2$ case. The subgroup
$M_L$ is solvable. For $a\ge2$ this follows from
\eqref{u-proper_d4_a2_derived_block_lift-eq-6}, and in the cyclic case it follows from the
index-two torus normalizer. For $a=1$, \eqref{u-proper_d4_a2_derived_block_lift-eq-2} is the
extraspecial group of order $27$ and exponent $3$.
Its natural centralizer in $SL_3^\epsilon(q)$ is
the scalar group of order $3$: the diagonal
subgroup has three distinct weights and the
$3$-cycle permutes them transitively. Conjugation
therefore embeds the normalizer modulo this
centralizer into $\operatorname{Aut}(D_0)$, which
is solvable (its quotient on $D_0/\Z(D_0)$ is a
subgroup of the solvable group $GL_2(3)$).
Thus $\N_{L_0}(D_0)$ is solvable in this case as
well. Finally
\[
 M_L/\N_{L_0}(D_0)\hookrightarrow L/L_0
\]
is abelian. It is normal in $H_X$. Apply
Navarro--Sp\"ath Theorem~7.1 again, now with normal
group $M_L$, upper group $H_X$, and defect group $D$.
Since an element normalizing $D$ also normalizes
$D\cap L_0=D_0$, we have
\begin{equation}
 \N_{M_L}(D)=\N_L(D),\qquad
 \N_{H_X}(D)=\N_X(D).                                  \label{u-proper_d4_a2_derived_block_lift-eq-13}
\end{equation}
The theorem supplies a full $\ge_b$ correspondence
$\sigma$ from $C_{D_0}$ to its Brauer correspondent
$C_D$ in $\N_L(D)$. This is an unconditional solvable
verification of the local comparison carried out
by the Dade--Nagao--Glauberman step in Ruhstorfer's
proof of \cite[Lemma~3.11]{Ruh20}.
Transitivity with \eqref{u-proper_d4_a2_derived_block_lift-eq-12} gives
\begin{equation}
 \varphi=\sigma\widehat\varphi:
 \Irr_0(L,c)\longrightarrow\Irr_0(\N_L(D),C_D),
 \qquad
 (X_\chi,L,\chi)\ge_b
 (\N_X(D)_{\varphi(\chi)},\N_L(D),\varphi(\chi)).        \label{u-proper_d4_a2_derived_block_lift-eq-14}
\end{equation}
In particular this proof needs neither $D=D_0$ nor
a coprime order for the intrinsic $\mu_3$ kernel.

\paragraph{The derived defect-zero alternative.}
This alternative occurs only for signed $e=2$.
The intrinsic multiplication cover
$[\mathbf L,\mathbf L]\times\Z^\circ(\mathbf L)
\to\mathbf L$ has kernel a subgroup of $\mu_3$.
On that subgroup the defining Frobenius acts by
$\epsilon q\equiv-1\pmod3$, so its rational
Lang cokernel is trivial. Consequently
\begin{equation}
 L=L_0\Z^\circ(\mathbf L)^F,
 \qquad L_0\cap\Z^\circ(\mathbf L)^F
                              \text{ has order prime to }3. \label{u-proper_d4_a2_derived_block_lift-eq-15}
\end{equation}
A block covering the defect-zero $c_0$ therefore
has defect group the central Sylow $3$-subgroup
of $\Z^\circ(\mathbf L)^F$. This subgroup is
characteristic in the actual center and is
centralized by the regular Levi. Set $Q=D$.
Then $\N_L(D)=L$, $\N_{\widetilde L}(D)=\widetilde L$,
and the identity maps verify all three local
premises. This case must not be forced into the
noncentral-defect hypothesis of the direct-product
proposition.

\paragraph{The regular map and the three premises.}
In the case of \eqref{u-proper_d4_a2_derived_block_lift-eq-14}, set $Q=D$, which is automatically
characteristic in its defect group. The proof of
Ruhstorfer's \cite[Lemma~3.13]{Ruh20} now applies to \eqref{u-proper_d4_a2_derived_block_lift-eq-14}.
For each regular-conjugacy orbit choose one lower
character $\chi$ and use its associated full block
isomorphism to define
\begin{equation}
 \sigma_{\widetilde L_\chi}^{(\chi)}:
 \Irr(\widetilde L_\chi\mid\chi)
 \longrightarrow
 \Irr(\N_{\widetilde L}(D)_{\varphi(\chi)}
                                      \mid\varphi(\chi)). \label{u-proper_d4_a2_derived_block_lift-eq-16}
\end{equation}
Induce both sides by Clifford correspondence and
propagate using the actual upper action. This gives
\begin{equation}
 \widetilde\varphi:
 \Irr(\widetilde L\mid\Irr_0(c))
 \longrightarrow
 \Irr(\N_{\widetilde L}(D)\mid\Irr_0(C_D)).             \label{u-proper_d4_a2_derived_block_lift-eq-17}
\end{equation}
Here every rational centralizer element in the
actual upper groups retains its prescribed scalar;
the construction does not replace the actual
upper by its image in $\operatorname{Aut}(L_0)$.
The ordinary character-triple construction has the
following consequences.
\begin{enumerate}
\item Multiplying a regular correspondent by any
linear character of $\widetilde L/L$ multiplies
the local correspondent by its restriction.
Equivariance is for the full group
$\Lin(\N_{\widetilde L}(D)/\N_L(D))
\rtimes\N_{L\mathcal A}(D)$, and the values on
$\Z(\widetilde G)$ match. These are premise (i).
\item The regular fibres above $\chi$ and
$\varphi(\chi)$ correspond under \eqref{u-proper_d4_a2_derived_block_lift-eq-17}. If $\chi$
extends to any actual subgroup $L\le J\le
L\mathcal A$, its factor set there is trivial;
the same associated factor set on $\N_J(D)$
is trivial. Thus $\varphi(\chi)$ extends to
$\N_J(D)$. These are both parts of premise (ii).
\item The full block-isomorphism equation at the
actual intermediate group $\widetilde L_\chi$
is
\begin{equation}
 \bl(\chi_0)=
     \bl\bigl(\sigma_{\widetilde L_\chi}^{(\chi)}
                         (\chi_0)\bigr)^{\widetilde L_\chi}.
                                                               \label{u-proper_d4_a2_derived_block_lift-eq-18}
\end{equation}
The two characters here are exactly the Clifford
correspondents of the characters in \eqref{u-proper_d4_a2_derived_block_lift-eq-17}.
This proves premise (iii), and the same full
relation retains the equations at every smaller
intermediate group as well.
\end{enumerate}

\begin{theorem}\label{result-proper_d4_a2_derived_block_lift-2a00b5588b}
For a proper minimal rational Levi of ordinary
$D_4$ whose actual derived group has type $A_2$,
at the prime three and odd nondefining characteristic,
the local maps required by Ruhstorfer's
Theorem~2.12 exist at $Q=D$. They satisfy the full
linear-character and actual upper-group equivariance,
the conditional extension requirement, and the full
Clifford block equality. This conclusion remains
valid for any actual mixed graph--field upper
action stabilizing that Levi. Its proof uses only
the known maximal-defect type-$A_2$ input and
unconditional solvable full block correspondences.
\end{theorem}

\paragraph{Boundary of the assertion.}
The ambient equivariant Bonnaf\'e--Rouquier
equivalence, a suitable actual stable proper Levi,
and the global good-origin hypothesis are the
separate premises of the ambient reduction.
This construction supplies its $A_2$ local part. It neither
asserts an unproved triality-stable vector
decomposition nor invokes the main theorem under
an all-$D_4$ quasi-isolated hypothesis.

\endgroup

\subsection{The ambient Sylow base, without a determinant hyperplane}\label{construction-d4_a2_intrinsic_Q_uniformity_upgrade}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi

\paragraph{Hypotheses.}
The full correspondence in
Section~\ref{construction-proper_d4_a2_derived_block_lift} ends at a defect
normalizer. That is an allowed blockwise iAM subgroup, but it
does not by itself put this block in the same local subgroup
as all other blocks with its defect group. This construction supplies
the missing intrinsic-$Q$ version. Let
$G=\operatorname{Spin}_8^{\eta}(q)$, $q$ odd, $3\nmid q$,
and let the minimal rational BR Levi $L$ have derived group
$SL_3^{\epsilon}(q)$. Its canonical covered derived block is
unipotent, as proved in that note. All automorphism groups
below are the actual inherited groups, including transported
mixed triality--field elements in split type.

Put $\nu\in\{1,-1\}$ with $q\equiv\nu\pmod3$, and
$a=v_3(q-\nu)$. For signed effective order
$e=\operatorname{ord}_3(\epsilon q)=2$, the derived principal
defect is cyclic and $3\nmid\Z(SL_3^{\epsilon}(q))$.
The full Levi defect is consequently abelian. The derived
defect-zero alternative has central Levi defect. In both
alternatives the intrinsic maximal normal abelian subgroup
is $Q=D$, so the already established map to $\N_G(D)$ is
already a map to $\N_G(Q)$. Only $e=1$, hence
$\epsilon=\nu$, needs a new local choice.

\begin{lemma}[The ambient Sylow base, without a determinant hyperplane]\label{result-d4_a2_intrinsic_Q_uniformity_upgrade-679fa476dd}
For $e=1$ a defect group $D$ of the proper block is a Sylow
$3$-subgroup of $G$. In an actual vector-Levi presentation,
its maximal normal abelian subgroup is
\begin{equation}
 Q\cong (C_{3^a})^b,\qquad
 D=Q\rtimes\langle u\rangle,\qquad u=(123),\qquad
 b=\begin{cases}4&\eta=+,\\3&\eta=-.\end{cases}       \label{u-d4_a2_intrinsic_Q_uniformity_upgrade-eq-1}
\end{equation}
Here the fourth natural axis has sign $\eta\nu$ and is
active exactly in split ambient type. The subgroup $Q$ is
the full odd base of a Sylow $\Phi_d$ torus, where
$d=1$ for $\nu=1$ and $d=2$ for $\nu=-1$.
It is characteristic even when $a=1$.
\end{lemma}
\begin{proof}
The actual multiplication cover of the vector Levi has only
a central two-kernel. Its positive packet is the full
$GL_3^{\nu}(q)$ determinant fibre, together with the
one-coordinate orthogonal torus. Therefore its odd-primary
coordinates are three independent coordinates, and possibly
the fourth, rather than the rank-two determinant-one
hyperplane in $SL_3$. The intrinsic central $\mu_3$ cover
of derived group times connected center is not used to
compute these coordinates. The group-order formula and LTE
give
\[
 v_3(|G|)=ba+1=v_3(|L|).
\]
The central semisimple label in $L^*$ places its principal
derived block in full Levi defect, proving \eqref{u-d4_a2_intrinsic_Q_uniformity_upgrade-eq-1}.

If $A\lhd D$ is abelian and contains $x\notin Q$, then
normality and abelianness imply $(u^i-1)^2Q=0$ for
$i=1$ or $2$. On a full coordinate vector $e_1$ the vector
$(u^i-1)^2e_1$ has a coefficient $1$. It remains nonzero
modulo $3^a$, also at $a=1$. Thus every abelian normal
subgroup lies in $Q$, proving intrinsic uniqueness.
The full-coordinate root test gives
$\C_G(Q)=T$ and $\N_G(Q)=\N_G(\mathbf T_{\Phi_d})$.
The torus has one inactive axis in twisted type; its root
centralizer is still toral. These are the physical torus
normalizers used in \eqref{u-d4_a2_intrinsic_Q_uniformity_upgrade-eq-1}.
\end{proof}

\begin{lemma}[The exact height-zero source family]\label{result-d4_a2_intrinsic_Q_uniformity_upgrade-1a570b8596}
The canonical source is $(\mathbf T,\theta)$, with
$\theta$ trivial on $T\cap[L,L]$. Every height-zero source
twist $\theta\xi$ is also trivial on that derived torus.
The source-relative group is $S_3$, and all three of its
irreducible labels are retained. The stable family used
below is the union of all $N$-conjugates of these sources
and of all their regular quotient-linear translates.
The three canonical coordinates are not fixed in this
union: in split rank four an element of $N$ can permute
an active fourth coordinate with one of them.
\end{lemma}
\begin{proof}
Signed effective order one gives the trivial unipotent
torus source of the principal $GL_3^{\nu}(q)$ block.
The canonical semisimple label is central in $L^*$, so
its linear source is trivial on the derived torus.
Its relative Weyl group is the permutations of the three
equal canonical coordinates.

Here is a direct ambient retention argument, without
extending a quasi-isolated-only retention statement.
The block has ambient Sylow defect, so height zero means
degree prime to three. In the Jordan degree formula for
$st$, this forces the dual centralizer to contain a
Sylow $3$-subgroup. Conjugate that subgroup to the
standard $P^*$. Its characteristic full-coordinate
base $Q^*$ has centralizer $T^*$ by the same root test
as \eqref{u-d4_a2_intrinsic_Q_uniformity_upgrade-eq-1}. Thus $st\in\C_{G^*}(Q^*)=T^*$, and recovering
its prime-to-three part puts $s$ in the same torus.
Consequently every ambient height-zero character has
the stated Sylow-torus source after actual conjugacy.

For a twist on that full base, its three active coordinates
must be equal if its permutation orbit has index prime to
three. A nonconstant pattern has $S_3$-orbit size three or
six, hence positive height. An original degree-three
odd semisimple orbit also has positive height: its toral
centralizer has $3$-part $3^{a+1}$ instead of
$3^{3a+1}$, so the degree formula loses $3^{2a}$.
These are all additional field orbits that fit in this
packet. Thus the height-zero twists are exactly the
constant-coordinate twists. They kill every $A_2$ coroot.
All irreducible $S_3$ degrees, $1,1,2$, are prime to three.
The fourth active coordinate, when present, is independent.
This calculation is valid in the actual regular determinant
fibre: its central two-kernel and Lang quotient do not alter
the three-adic degree calculation.
\end{proof}

\paragraph{Actual extension and regular map.}
An invariant $\theta\xi$ in this family factors through
$T/(T\cap[L,L])$. This quotient maps onto the actual
abelian quotient $L/[L,L]^F$, so the character extends
to $L$ by that quotient and then restricts to
$\N_L(T)$. This construction retains the original
central-three determinant cokernel. In particular it does
not divide out the intrinsic $\mu_3$ and then infer a
coprime descent. Root normalizer words in the derived
torus have scalar one on this character.

For the ambient source, use the strong Sylow-$d$ torus
map of Malle--Sp\"ath, \emph{Characters of odd degree},
\href{https://arxiv.org/abs/1506.07690}{arXiv:1506.07690},
Corollary~3.13 and Proposition~3.20, with its actual
$v\widehat F$ word. Proposition~3.10 and Lemma~3.12
include both $D_4$ diagram generators. Restricting this
map to the stable family in the preceding lemma is
legitimate: its proof constructs the upper extension
member by member. The relative $S_3$ characters extend
under their actual inner permutation action. The same
matrices and the torus module retain the full mixed
triality--field period. No assertion that its projection
splits into separate pure operators is made.
Here the source extension is to the full actual stabilizer
of the torus character in the finite torus normalizer with
the inherited diagram and field companions. It is not
inferred from an extension for the abstract relative
$S_3$. Corollary~3.13 treats every character of the actual
torus, and Proposition~3.20 retains the full regular-linear
action; the $v\widehat F$ relation is part of that upper
group. These are local extension-map statements, not a
global McKay correspondence for the proper block.

All regular linear twists preserve the condition of killing
the derived torus. The actual regular map is the common
extension construction of \cite[Proposition~2.3]{CS26} on this
family; its quotient is the full regular quotient, including
the central torus. This gives full
$\Lin(\widetilde N/N)$ covariance and the actual companion
action. Rossi's Theorem~3.2 and Lemmas~3.5--3.7 apply
to this torus source with the ordinary classical Mackey
hypothesis. No use of his $\ell\ge5$ Lemma~3.13 or
Theorem~3.19 is made. Enguehard's ordinary classical
canonical-source-pair block theorem gives membership
of these parameters in the prescribed global block.
The preceding direct Sylow-centralizer and degree
calculation exhausts its height-zero characters; a
quasi-isolated-only retention assertion is not used
for this proper row.

\begin{lemma}[Full regular block equation and cover certificate]\label{result-d4_a2_intrinsic_Q_uniformity_upgrade-6b0995789d}
The same source extension map supplies the regular block
equation at every actual regular character inertia group.
The global and local blocks are fully diagonal stable, and
all intermediate covering blocks are invariant under the
full regular block stabilizer.
\end{lemma}
\begin{proof}
Here $\C^\circ_{\mathbf G^*}(s)=\mathbf L^*$: the
covered derived canonical $3'$ label is central, so
every actual $A_2$ root of the chosen Levi centralizes
$s$. The Levi contains a full ambient maximal torus.
Its containment in the minimal rational centralizer
Levi then forces equality of these connected groups.
This uses the central derived label and the actual
Levi root datum, not minimality alone.
By the definition of the minimal rational Levi its full
finite centralizer also lies in $\mathbf L^*$. Therefore
\begin{equation}
 \C_{(\mathbf G^*)^{F^*}}(s)=(\mathbf L^*)^{F^*},
 \qquad A(s)^{F^*}=1.                                \label{u-d4_a2_intrinsic_Q_uniformity_upgrade-eq-2}
\end{equation}
The connected unipotent trivial label at $s$ gives a
height-zero semisimple character: \eqref{u-d4_a2_intrinsic_Q_uniformity_upgrade-eq-1} makes its
semisimple index prime to three. By \eqref{u-d4_a2_intrinsic_Q_uniformity_upgrade-eq-2} a regular cover
restricts irreducibly, giving an extension to the full
regular block stabilizer. The standard covering-block
lemma then gives invariance of every intermediate block
above the global block. This certificate needs no new
odd tag and no component-action hypothesis.

The source torus block has central defect $Q$, and its
canonical Brauer pair is contained in the global maximal
pair with defect \eqref{u-d4_a2_intrinsic_Q_uniformity_upgrade-eq-1}. Since $Q\lhd N$ and
$\C_N(Q)=T$, the central-defect normal-source covering
theorem supplies its prescribed normalizer block. The
same canonical pair gives its induction to the global
block by Enguehard's ordinary classical block theorem.
Consequently every regular Rossi parameter belongs to
the common regular block. Full linear covariance
identifies the entire regular character inertia:
\begin{equation}
 T_\chi=\widetilde G_\chi=G\widetilde N_\psi,
 \qquad \N_{T_\chi}(Q)=\widetilde N_\psi.              \label{u-d4_a2_intrinsic_Q_uniformity_upgrade-eq-3}
\end{equation}
Apply the full character-inertia covering-block
correspondence \cite[Lemma~2.3]{A19} at \eqref{u-d4_a2_intrinsic_Q_uniformity_upgrade-eq-3}, not merely
at a source or block inertia group. It gives
$\bl(\psi_0)^{T_\chi}=\bl(\chi_0)$ for the actual
regular Clifford correspondents. Ruhstorfer's \cite[Lemma~2.2]{Ruh20} lowers it to every intermediate
group, using the cover invariance just proved.
\end{proof}

\begin{proposition}[The uniform local choice in this domain]\label{result-d4_a2_intrinsic_Q_uniformity_upgrade-1ecf948105}
The proper $A_2$ block at three has a full strong blockwise
iAM correspondence with local subgroup $\N_G(Q)$, for
the intrinsic $Q$ of its ambient defect group. Its actual
regular-cover map has all quotient-linear twists and
every intermediate block equation. Thus it can be united
with the other maps having the same defect group and
local subgroup.
\end{proposition}
\begin{proof}
The actual global good origins are supplied by Sp\"ath II;
the local good origins and maximal regular extendibility
are those of the Sylow-torus theorem just used. Both
prescribed blocks are diagonal stable, so their selected
origins lie in the prescribed blocks. The common full
regular map gives the central-triple comparison. The
preceding lemma supplies the full block clause of
Ruhstorfer's Theorem~2.1, including its nonabelian
$D_4$ companion correction and the central-kernel
quotient. Finally $Q$ is intrinsic by \eqref{u-d4_a2_intrinsic_Q_uniformity_upgrade-eq-1}, so its
normalizer is $\operatorname{Aut}(G)_D$-stable and
contains $\N_G(D)$. It is proper as a positive-rank
torus normalizer. This proves the asserted correspondence
without an inverse passage from $\N_G(D)$.
\end{proof}

\endgroup

\subsection{Full coordinates are an indispensable hypothesis}\label{construction-fixed_defect_uniform_local_subgroup_adversarial_audit}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Bl\endcsname
\renewcommand{\Bl}{\operatorname{Bl}}
\else
\newcommand{\Bl}{\operatorname{Bl}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname Syl\endcsname
\renewcommand{\Syl}{\operatorname{Syl}}
\else
\newcommand{\Syl}{\operatorname{Syl}}
\fi

\paragraph{Hypotheses.}
The intrinsic local-subgroup calculation passes for the physical
ordinary groups $G=\Spin_{2n}^{\eta}(q)$, $n\ge4$, at odd
$\ell\ne p$, including proper minimal Levis, original rational
$\GL/GU$ packet lengths divisible by $\ell$, the proper $D_4$
$A_2$ row at three, and the natural $D_4(2)$ factor. For each
nontrivial defect group $D$ the same actual subgroup is
\begin{equation}
 Q_D=\text{the unique maximal normal abelian subgroup of }D,
 \qquad M_D=\N_G(Q_D).                                      \label{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-1}
\end{equation}
Its uniqueness is established on the full defect, not merely on
its intersection with a normal product. This argument also proves
the precise orbit-transport implication from full stabilizer-equivariant
block maps to a single map on all fixed-$D$ blocks. The latter
implication retains its full-map hypotheses; existence of \eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-1}
does not supply them.

The exceptional finite universal cover $2^2.\Omega_8^+(2)$ is a
different group. Its fixed-defect correspondence is the central-character construction
in Section~\ref{construction-d4_2_exceptional_cover}. The local subgroup
on that cover is not inferred from the calculation on the natural group.

\paragraph{What the original definition requires.}
Sp\"ath, \emph{A reduction theorem for the Alperin--McKay
conjecture}, Definition~7.2(i)--(ii), chooses one
$\operatorname{Aut}(G)_D$-stable subgroup for
$\Irr_0(G\mid D)$, the union of \emph{all} blocks with that
exact defect group. It also matches their blocks by their common
Brauer correspondent in $\N_G(D)$. A block-dependent choice
of minimal Levi or of $\N_G(D)$ versus $\N_G(Q_D)$ does not
meet that statement. Definition~7.2(iii), including its outer
projective-trace congruence, is an additional condition and is
not proved by uniqueness of $Q_D$.

\paragraph{Primary structural hypotheses, with the actual $G_b$.}
The primary source is Enguehard,
\href{https://arxiv.org/abs/1312.0106}{\emph{Towards a Jordan
decomposition of blocks of finite reductive groups}},
Definitions~1.1.5.2, Assumptions~2.1.2 and 2.2.3,
Propositions~2.1.7 and 4.1.1. Assumption~2.1.2 permits three
in ordinary classical types; its extra lower bounds concern
exceptional types and rational ${}^3D_4$. The paragraph before
2.2.3 records classical Mackey for every $q$, inside the needed
closed $F$-stable subgroups. Proposition~2.1.7 parametrizes
\emph{all} blocks by the indicated $d$-cuspidal data in
semisimple $\ell'$ series. Proposition~4.1.1 therefore is not
restricted to quasi-isolated semisimple labels.

Crucially, $\mathbf G_a$ in Definition~1.1.5.2 consists of
$\Z^\circ(\mathbf G)$ and the rational type-$A$ root
\emph{components of the ambient group} for which
$\ell\mid r-1$. It is not assigned by the types of the
components of $\C^\circ_{\mathbf G^*}(s)$. A semisimple
ordinary type-$D_n$ ambient group, $n\ge4$, consequently has
$\mathbf G_b=\mathbf G$ for every $s$, also non-quasi-isolated
$s$. This applies to the simply connected and natural ordinary
root data: their center and fundamental-group obstructions are
two-primary, and an odd prime is good. Enguehard 4.1.1,
(4.1.1.2)--(4.1.1.3), then identifies the base $Z$ by
\begin{equation}
 \mathbf M=\C^\circ_{\mathbf G}(Z),\qquad
 Z=\Z(\mathbf M)^F_\ell,
 \quad
 \mathbf M^*=\C^\circ_{\mathbf G^*}
                    (\Z(\mathbf L_s^*)^F_\ell).             \label{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-2}
\end{equation}
Here $\mathbf M^*$ is the smallest $E$-split Levi containing
the connected Jordan source. Proposition~1.2.5(b) gives the
full rational centralizer equality when its hypotheses hold;
Proposition~1.2.6(e) excludes an extra component of the
centralizer of an abelian odd subgroup in these root data.
Thus the algebraic connected-centralizer description cannot
silently lose a rational normalizer component.

A proper Levi can have $\mathbf L_a\ne\Z^\circ(\mathbf L)$.
Also $D_3=A_3$ is a type-$A$ root component. We do \emph{not}
replace their actual coordinates by a blanket assertion
$\mathbf L_b=\mathbf L$, nor infer intrinsic uniqueness for
bare $SL_3$ at three from the ambient type-$D$ assertion.
The following native calculation handles precisely those steps.

\begin{lemma}[Full coordinates are an indispensable hypothesis]\label{result-fixed_defect_uniform_local_subgroup_adversarial_audit-ca048589d2}\label{u-fixed_defect_uniform_local_subgroup_adversarial_audit-coordinates}
Let $B=\prod_j(C_{\ell^{A_j}})^{w_j}$, with every $A_j>0$,
and let an $\ell$-subgroup $P\le\prod_j S_{w_j}$ act by
literal permutations of the full coordinates. For $\ell$ odd,
$B$ is the unique maximal normal abelian subgroup of
$B\rtimes P$. The assertion persists under products with
additional abelian factors.
\end{lemma}
\begin{proof}
If $U\lhd B\rtimes P$ is abelian and $x\in U$ has permutation
image $u$, normality gives $[B,x]\le U\cap B$ and abelianness
forces $(u-1)^2B=0$. A nonidentity odd permutation has a moved
cycle of length at least three. On its coordinate unit $e_i$,
\begin{equation}
 (u-1)^2e_i=e_{u^2i}-2e_{ui}+e_i\ne0.                       \label{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-3}
\end{equation}
The coefficient $1$ remains nonzero at $\ell=3,A_j=1$.
Thus $U\le B$; the converse is immediate. Every projection
of a normal abelian subgroup of a product is normal abelian,
which proves the product assertion.
\end{proof}

The full-coordinate hypothesis cannot be replaced by a
determinant-one hyperplane. At three and valuation one, on
$\{(z_1,z_2,z_3)\in\mathbb F_3^3:\sum z_i=0\}$ the square
of $u-1$, for $u=(123)$, vanishes: its full-coordinate image
is the all-ones vector times the coordinate sum. This is the
structural small-prime Cabanes exception. In contrast, the
rank-four determinant-one base has the independent basis
$f_i=e_i-e_4$, $1\le i\le3$, on which $u$ literally permutes
three full coordinates. Formula \eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-3} applies to this base.
No determinant-hyperplane substitution is made below.

\paragraph{Original rational packets and inner canonical degrees.}
Let $a_0$ be an original Spin-Levi $F$-orbit length, $\rho$ its
wrap sign, $Q_0=q^{a_0}$, and $Y_0=\GL_m^\rho(Q_0)$ its actual
matrix factor. This is a factor group before choosing a block.
Odd $a_0$ transports to the single big-field determinant root
\begin{equation}
 R=\{(A,z):A\in Y_0,\ z^2=\det A\},                         \label{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-4}
\end{equation}
and even $a_0$ transports to $H(Y_0)\times C_2$, with $H$ the
determinant-square subgroup. These are the exact maps in
Section~\ref{construction-spin_norm_packet_fibres} and
Section~\ref{construction-proper_spin_levi_block_lift}. Projection \eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-4} has
central two-kernel and image of index two in $Y_0$. Every odd
subgroup of $Y_0$ is contained in that image and has a unique
odd lift. The even factor likewise retains every odd subgroup.
Normal-subgroup covering-block defects therefore retain the
full matrix-factor defects. These factors are not $SL_m$.

Let $a$ now denote an inner canonical semisimple signed degree
inside $Y_0$. Put $x=\rho Q_0$, $e=\operatorname{ord}_\ell(x)$.
On its actual connected-centralizer factor the signed effective
order, depth, and unipotent weight defect are
\begin{equation}
 e_a=\frac e{\gcd(e,a)},\quad
 A_a=v_\ell(x^{ae_a}-1)=v_\ell(x^e-1)+v_\ell(a),\quad
 D_a=(C_{\ell^{A_a}})^{w_a}\rtimes\Syl_\ell(S_{w_a}).        \label{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-5}
\end{equation}
The core block contributes defect zero. Products of all inner
canonical packets give the full defect of an arbitrary regular
$\GL/GU$ block. Formula \eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-5}, the actual type-$A$ defect input
of Section~\ref{construction-type_a_regular_block_map_prime_three}, uses the
field $Q_0^a$ and sign $\rho^a$. It is valid even if
$\ell\mid a_0$ or $\ell\mid a$; neither is shortened.

For clarity, the minimal signed degree of a generator of one
cyclic coordinate and the regular source rank are
\begin{equation}
 b=e\ell^{v_\ell(a)},\qquad
 c=\frac{a}{\gcd(e,a)\ell^{v_\ell(a)}},\qquad\ell\nmid c.
                                                               \label{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-6}
\end{equation}
Thus its actual source centralizer is
$\GL_c^{\rho^b}(Q_0^b)$; the original canonical eigenvalue
is regular of degree $c$ there. The full rational rotation
group has order $b$, while canonical source inertia has order
$b/\gcd(a,b)=e_a$, prime to $\ell$. Central odd twists can
reduce this inertia. The $\ell$-part outside it is a
normalizer/source orbit index, not an extra source-block
defect. One must not compute the block defect as a Sylow
subgroup of the full normalizer. Nor need this centralizer
be ambient $d$-split when $\ell\mid a$.

The actual periods are independent further data, retained in
Section~\ref{construction-norm_packet_whittaker_normalizers} and
Section~\ref{construction-negative_wrap_internal_norm_frame}: a negative original
wrap has $F_p^{a_0f}=\gamma_0$ on its factor. Formula \eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-5}
does not convert that word into a positive wrap or replace a
shared root by independent geometric roots. For uniqueness
alone, \eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-3}--\eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-5} show that the factor map uses the intrinsic
base of the entire factor defect, for every covering block.

\paragraph{The lower orthogonal and Spin-six factors.}
For an ordinary rank at least four core, \eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-2} and its actual
source coordinates give the intrinsic base independently of
the canonical label. The quasi-isolated source-center
identification is proved in
Section~\ref{sec:geometry}; it is not used to
declare every proper source $d$-split. Minimality of the rational $H_F$ Levi makes the residual
core strictly quasi-isolated by
Lemma~\ref{lem:minimal-HF-strict-core}.
The inherited rank-four core action preserves its vector
direction; an independent full triality action is not inserted.

Rank-two $SL_2$ products have abelian odd defect. Every cyclic
or central-defect input, including the decorated Spin-six
four-cycle source, has intrinsic base $Q_i=D_i$ and therefore
already uses $\N_{P_i}(Q_i)$; defect-zero uses the identity.
For the central effective-order-one Spin-six row at three,
Section~\ref{construction-spin6_prime_three_block_certificate} uses
\begin{equation}
 D_i=B_4\rtimes\langle(123)\rangle,
 \quad B_4=\{(z_1,z_2,z_3,z_4)\in C_{3^A}^4:
                                      z_1z_2z_3z_4=1\}.     \label{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-7}
\end{equation}
The spare-coordinate basis above proves uniqueness at every
$A\ge1$. Its effective-order-two defect is abelian; the
other strictly quasi-isolated rows at $\ell\ge5$ have no
odd permutation defect in $S_4$. These actual facts, rather
than a general assertion about simple type $A$ at three,
cover the required lower sources.

\begin{lemma}[All finite Lang classes and the full Levi defect]\label{result-fixed_defect_uniform_local_subgroup_adversarial_audit-dd4790b1ca}\label{u-fixed_defect_uniform_local_subgroup_adversarial_audit-lang}
For the actual odd-characteristic Spin-Levi cover, write
\begin{equation}
 P=\prod_i P_i,\quad N=P/K\lhd L,\quad
 K=\{(k_i^{u_i}):\sum_i u_i=0\},\quad
 L/N\simeq H^1(F,K)=K/(F-1)K.                               \label{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-8}
\end{equation}
Then for a block of $L$ and compatible covered tensor block
one has, as actual subgroups after compatible conjugacy,
\begin{equation}
 D=\mu(\prod_iD_i),\qquad
 Q_D=\mu(\prod_iQ_i),\qquad
 \N_N(Q_D)=\mu(\prod_i\N_{P_i}(Q_i)).                        \label{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-9}
\end{equation}
The displayed $Q_D$ is intrinsic in the \emph{full} $D$.
The full local group is $\N_L(Q_D)$, including its rational
Lang cosets. In characteristic two the central two-isogeny
is an isomorphism on rational points and on odd subgroups;
the analogous product statement has no lost finite two-tags.
\end{lemma}
\begin{proof}
The grouped original packet preimages are connected. Their
vector involutions are fixed by $F$, so Lang applied to this
exact algebraic cover gives \eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-8}, without selecting only the
trivial class. Both $K$ and $L/N$ are two-primary. Hence
every odd subgroup of $L$, in particular the whole defect
$D$, lies in $N$. The normal-subgroup block-defect theorem
identifies $D=D\cap N$ with a defect of a covered block.
Tensor-block defects above the coprime central quotient give
$\prod_iD_i$. The preimage of an odd subgroup under $\mu$
has a unique odd Sylow complement: Schur--Zassenhaus
conjugates the complements by the central two-kernel, which
acts trivially. Thus the lifted $D$ is this actual product,
not a product modulo an odd determinant relation.

Its normal abelian subgroups project into each intrinsic
$Q_i$; their product is normal abelian. This proves the
second assertion of \eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-9}. Uniqueness of the odd lift also
proves the normalizer equality: a lift normalizes the product
base precisely when all its factors do. The local covering
and Fong--Reynolds step must end at $\N_L(Q_D)$, as it does
in Section~\ref{construction-proper_spin_levi_block_lift}. Removing a redundant
finite vector-only factor changes no odd defect and does not
delete the algebraic Lang classes in \eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-8}.
\end{proof}

In even characteristic the actual $\GL/GU$ factors retain
full determinant coordinates; the residual type-$D$ group
uses \eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-2}. The $\mathbf K_a$ type-$A$ step in
Section~\ref{construction-even_characteristic_proper_levi_transfer} is justified
by \eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-3}, not by substituting a physical $SL_3$ or assuming a
whole natural $SL_4(2)/SU_4(2)$ iAM input. This structural
step is independent of that note's source-only upper-module
construction.

\paragraph{The proper $D_4$ $A_2$ row at three.}
The intrinsic upgrade in
Section~\ref{construction-d4_a2_intrinsic_Q_uniformity_upgrade} is necessary;
the older derived-group map at $\N_G(D)$ alone does not
settle the common subgroup \eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-1}. Here $q$ is odd,
$q\equiv\nu\pmod3$, and $A=v_3(q-\nu)$. At effective order
two the full Levi defect is abelian, and the derived
defect-zero alternative has central Levi defect. Thus
$Q_D=D$ in both cases.

At effective order one the actual vector-Levi cover is the
full $\GL_3^{\nu}(q)$ determinant fibre and one orthogonal
axis, with only a two-kernel. Its odd defect is
\begin{equation}
 D=Q\rtimes\langle(123)\rangle,\quad
 Q=(C_{3^A})^b,\qquad b=4\ (\eta=+),\quad b=3\ (\eta=-).
                                                               \label{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-10}
\end{equation}
Indeed the fourth-axis sign is $\eta\nu$, active exactly
when $\eta=+$, and the native group-order calculation is
$v_3(|G|)=bA+1=v_3(|L|)$. The principal derived block has
full Levi defect, so $D$ is ambient Sylow. Formula \eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-3} on
the first three independent coordinates proves uniqueness,
including $A=1$. Every root $e_i\pm e_j$ restricts
nontrivially to this $Q$, also when the fourth axis is
inactive; hence $\C_G(Q)=T$ and $\N_G(Q)$ is the actual
Sylow-$\Phi_1$ or Sylow-$\Phi_2$ torus normalizer.

The structural identification is uniform over every block
whose exact defect is this $D$: no canonical label is used
in \eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-3} or \eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-10}. For the upgraded proper-block map, its stable
source family must include all $\N_G(Q)$-conjugates and
regular-linear translates. In split rank four it must allow
permuting the fourth active coordinate with the original
three. Fixing the original $A_2$ coordinate subset would
not give the required actual stabilizer-equivariant map.

The separate upgrade verifies retention at this full Sylow
defect by the Jordan degree formula: height zero requires
the dual centralizer to contain a Sylow three-subgroup;
its intrinsic full base has toral centralizer. Nonconstant
three-coordinate tags have orbit index three or six, and
degree-three field packets lose $3^{2A}$ in the centralizer
order, so they have positive height. The retained equal
tags kill the actual $A_2$ coroot torus. Its source extension
is the actual Sylow-torus construction of Malle--Sp\"ath,
\href{https://arxiv.org/abs/1506.07690}{\emph{Characters of odd degree}},
Corollary~3.13 and Proposition~3.20, with both $D_4$ diagram
generators and the original $v\widehat F$ word. It is not
inferred from an abstract $S_3$ extension. The upgrade's
full regular map, connected-canonical-centralizer certificate,
and every intermediate block equation remain explicit
character-theoretic inputs to the union result below.

\paragraph{Local BR at the characteristic subgroup.}
The common defect supplied by the integral BR equivalence
is the full $D$ of the Levi block. Lemma~\ref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-lang} therefore
identifies its factor-chosen base with $Q_D$ as an actual
subgroup of $G$. The local equivalence is taken at this
characteristic subgroup, not at a shortened primitive
ambient torus. Ruhstorfer,
\href{https://arxiv.org/abs/2010.04499}{\emph{Jordan decomposition
for the Alperin--McKay conjecture}}, Theorem~2.12, uses the
global/local BR bijections from its companion paper's
Theorem~3.10 and has target exactly $\N_G(Q_D)$. Its proof
records
\begin{equation}
 \N_G(Q_D)\N_{\widetilde L\mathcal A}(Q_D,C_{Q_D})
       =\N_{\widetilde G\mathcal A}(Q_D,B_{Q_D}).           \label{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-11}
\end{equation}
This is the source of actual ambient equivariance; numerical
defect calculations alone do not imply it. The theorem's
three premises must all hold: the full regular quotient-linear
map with central characters, extension transfer for any
subgroup together with full covering fibres, and block
equality for actual regular Clifford correspondents. The
owning proofs are Section~\ref{construction-proper_spin_levi_block_lift},
Section~\ref{construction-determinant_cover_block_assembly}, its nonperfect
finite criterion and independent second argument, and the
even-characteristic source-only construction. The finite
criterion is not replaced by genuine source extension alone.
For split $D_4$ the actual companions of Ruhstorfer's
\S2.4 are retained; cyclic mixed triality--field inertia
does not eliminate the regular-map premise.

\begin{proposition}[Uniform fixed-defect block assembly]\label{result-fixed_defect_uniform_local_subgroup_adversarial_audit-eb9468a2fc}\label{u-fixed_defect_uniform_local_subgroup_adversarial_audit-uniform}
Suppose every block $B$ with exact defect $D$ has an
$\operatorname{Aut}(G)_{D,B}$-equivariant height-zero map
to its Brauer block in the \emph{same} $M_D$ from \eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-1},
preserving central characters and the full block character
triple relation at its actual character upper group. Then
one can choose a single $\operatorname{Aut}(G)_D$-equivariant
bijection
\begin{equation}
 \Omega_D:\Irr_0(G\mid D)\longrightarrow\Irr_0(M_D\mid D)
                                                               \label{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-12}
\end{equation}
with those properties and the block matching required in
Definition~7.2(ii). The subgroup \eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-1} contains $\N_G(D)$,
is $\operatorname{Aut}(G)_D$-stable, and is proper for
nontrivial odd defect in these physical groups.
\end{proposition}
\begin{proof}
Intrinsic uniqueness gives $Q_D\mathrel{\mathrm{char}}D$,
so every automorphism stabilizing $D$ stabilizes $Q_D$ and
$M_D$, including full split-$D_4$ triality. This does not
require the automorphism to stabilize a chosen packet
presentation or minimal Levi. Also $\N_G(D)\le M_D$ and
$\N_{M_D}(D)=\N_G(D)$. Brauer's first main theorem in
the intermediate group $\N_G(D)\le M_D\le G$ identifies
the blocks of exact defect $D$ on both sides through their
common block in $\N_G(D)$; in particular no local block
with that defect is omitted.

Let $\mathcal U=\operatorname{Aut}(G)_D$. Choose one seed
$B$ in each $\mathcal U$-orbit of fixed-$D$ blocks and one
of its full $\mathcal U_B$-equivariant maps $\Omega_B$.
For $u\in\mathcal U$ and $\chi\in\Irr_0(B^u)$ set
$\Omega_{B^u}(\chi)=\Omega_B(\chi^{u^{-1}})^u$.
If $B^u=B^v$, their quotient belongs to $\mathcal U_B$;
seed equivariance proves independence of the representative.
Brauer correspondence commutes with $u$, so these maps
have disjoint, exhaustive codomain blocks. Their union is
\eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-12} and is $\mathcal U$-equivariant. Conjugating the same
projective realizations and intermediate groups preserves
every scalar, factor-set, central-character, and block equation.
Since a character determines its block, this passage to
block inertia loses no automorphism fixing that character.

If $M_D=G$, then $Q_D$ is a normal odd subgroup of the
physical quasisimple ordinary group and is central. Its
center is two-primary, so $Q_D=1$. But a nontrivial finite
$\ell$-group has nontrivial normal abelian center, which
lies in $Q_D$, a contradiction. At central defect use
$M_D=G$ and the identity, exactly as Definition~7.2(iv)
requires. For a radical subgroup that occurs as no defect,
Remark~7.3 supplies $M_D=\N_G(D)$ and the empty map; no
intrinsic-base choice is needed for that empty family.
\end{proof}

\paragraph{Natural versus exceptional $D_4(2)$.}
For the natural physical $S=\Omega_8^+(2)$, the actual
characteristic-two Tits section and the diagram-fixed $G_2$
Lang conjugator in Section~\ref{construction-natural_d4_2_intrinsic_Q_auxiliary}
give
$Q=C_3^4$, $\N_S(Q)=Q\rtimes W(D_4)$ with full actual
diagram $S_3$, and Sylow $P=Q\rtimes\langle(123)\rangle$.
Formula \eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-3} proves its unique base, and
$\C_S(P)=Q^{(123)}=C_3^2=\Z(P)$ makes its principal
block the unique full-Sylow-defect block. Table~\ref{tab:natural-d4-2-block-distribution} gives cyclic
or zero defect for every other block at three. The full
five-defect subgroup is abelian $C_5^2$, and the
seven-defect subgroup is cyclic. Thus its native structural
clauses use \eqref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-eq-1}. The separate source, retained global
family, and finite $S_3$ all-intermediate block proof at
$\N_S(Q)$ cannot be replaced by a map at $\N_S(P)$.

The universal cover $2^2.S$ is not an algebraic group of
ordinary simply connected rational points. Section~\ref{construction-d4_2_exceptional_cover} gives the
fixed-defect map there, citing the separate central-character calculations.
For the natural factor in a proper Levi the preceding argument supplies
the comparison at $\N_S(Q)$, the target required for transfer.

\paragraph{Hypotheses of the uniform fixed-defect assembly.}
The structural uniformity statement uses the full-coordinate
defect model of
Lemma~\ref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-coordinates}
and every finite Lang class of
Lemma~\ref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-lang}.
It applies to the two-primary original-packet covers and
the actual ambient $\mathbf G_b$, with the proper $D_4$
$A_2$ intrinsic-base construction. Determinant-one $SL_3$,
shortened signed degrees or source-inertia normalizers do
not provide these full-coordinate hypotheses.

The full-map hypotheses of
Proposition~\ref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-uniform}
are supplied at their literal source domains by
Lemma~\ref{lem:ordinary-source-data} and the strict-rank
proper-Levi constructions of
Lemma~\ref{lem:ordinary-strict-rank-edges}.
The proper $D_4$ $A_2$ construction supplies its actual
torus-map upgrade. The natural $D_4(2)$ factor uses
Theorem~\ref{u-natural_d4_2_intrinsic_Q_auxiliary-full};
its exceptional universal cover uses the distinct established
boundary in Section~\ref{sec:known-boundaries}.
The fixed-defect union is formed in
Proposition~\ref{prop:ordinary-fixed-defect-map}.
These applications retain the full regular linear grading,
local diagonal maximal extendibility, every intermediate
block equation and the actual diagram and field image;
the structural uniformity proposition does not construct
these character-theoretic data by itself.

The original projective-trace clause additionally requires the
full relation after the central-character kernel quotient,
matching scalars on the actual centralizer and all
intermediate block equations. The finite transfer uses
\cite[Definition~2.1, Proposition~2.2 and Lemma~2.3]{CS15},
as established in Section~\ref{sec:finite}.
Proposition~\ref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-uniform}
preserves this relation on block orbits. The final actual
Schur construction, outer block ending and normalized
trace equation are proved in
Propositions~\ref{schur-prop:schur},
\ref{schur-prop:ending} and~\ref{schur-prop:trace}, and applied
in Proposition~\ref{prop:ordinary-original-lift}.
Neither genuine extendibility nor uniqueness of the
intrinsic subgroup alone supplies the trace clause.

\endgroup

\subsection{Determinant packets on proper Levi factors}\label{construction-proper_levi_factor_domain_binding_and_induction_closure}

\begingroup

\ifcsname Irr\endcsname
\renewcommand{\Irr}{\operatorname{Irr}}
\else
\newcommand{\Irr}{\operatorname{Irr}}
\fi
\ifcsname Lin\endcsname
\renewcommand{\Lin}{\operatorname{Lin}}
\else
\newcommand{\Lin}{\operatorname{Lin}}
\fi
\ifcsname Spin\endcsname
\renewcommand{\Spin}{\operatorname{Spin}}
\else
\newcommand{\Spin}{\operatorname{Spin}}
\fi
\ifcsname GL\endcsname
\renewcommand{\GL}{\operatorname{GL}}
\else
\newcommand{\GL}{\operatorname{GL}}
\fi
\ifcsname N\endcsname
\renewcommand{\N}{\mathrm N}
\else
\newcommand{\N}{\mathrm N}
\fi
\ifcsname C\endcsname
\renewcommand{\C}{\mathrm C}
\else
\newcommand{\C}{\mathrm C}
\fi
\ifcsname Z\endcsname
\renewcommand{\Z}{\mathrm Z}
\else
\newcommand{\Z}{\mathrm Z}
\fi
\ifcsname bl\endcsname
\renewcommand{\bl}{\operatorname{bl}}
\else
\newcommand{\bl}{\operatorname{bl}}
\fi

\paragraph{Logical force.}
This construction binds the factor premise
\eqref{u-proper_levi_factor_domain_binding_and_induction_closure-eq-2}
to the actual inherited upper groups. The factor input consists
of the native source modules, height-zero retention, regular
block corners, good origins and full finite triples proved in
the corresponding constructions. The induction order is
Lemma~\ref{lem:ordinary-strict-rank-edges}; the fixed-defect
subgroup and original projective-trace requirements are applied
in Propositions~\ref{prop:ordinary-fixed-defect-map}
and~\ref{prop:ordinary-original-lift}. No statement about an
arbitrary factor map with weaker source decoration is used.

The ambient targets are ordinary $D_n,{}^2D_n$, $n\ge4$,
at odd $\ell\ne p$. For the physical ordinary realization,
the universal cover is the natural Spin group except for
$D_4(2)$. The exceptional universal target is a known original-iAM
input, not the natural factor used below. Rational ${}^3D_4$
is outside this statement.

\paragraph{The factor assertion that must actually hold.}
Let $q$ be odd. In a proper rational Levi group the grouped
connected product cover has injective factors $P_i$ and kernel
\[
 K_v=\{(k_i^{u_i}):\textstyle\sum_i u_i=0\},\qquad
 K_v\cap P_i=1.
\]
For every block $e_i$ of each \emph{actual finite} factor the
required map is
\begin{equation}
 \varphi_i:\Irr_0(P_i,e_i)\longrightarrow
 \Irr_0(M_i,E_i),\qquad M_i=\N_{P_i}(Q_i),             \label{u-proper_levi_factor_domain_binding_and_induction_closure-eq-1}
\end{equation}
where $Q_i$ is the unique maximal normal abelian subgroup
of the full defect. It preserves all central scalars and has
ordinary unquotiented $\ge_b$ for the full inherited upper.
The latter includes every intermediate block equation and
the kernel of the action on $P_i$. No arbitrary quotient of
a nonperfect factor is allowed. Coherent transport between
equal factors is part of \eqref{u-proper_levi_factor_domain_binding_and_induction_closure-eq-1}.

\begin{lemma}[The original determinant packets discharge \eqref{u-proper_levi_factor_domain_binding_and_induction_closure-eq-1}]\label{result-proper_levi_factor_domain_binding_and_induction_closure-a2daf9069b}
For every original rational packet $Y_0=\GL_m^\rho(Q_0)$,
$Q_0=q^{a_0}$, both determinant-root and determinant-square
factor realizations have \eqref{u-proper_levi_factor_domain_binding_and_induction_closure-eq-1}, including $\ell=3$ and
$\ell\mid a_0$. No all-block simple type-$A$ iAM input at
three is required.
\end{lemma}
\begin{proof}
For odd $a_0$, the exact signed-Norm fibre is the full group
$R=\{(A,z):z^2=\det A\}$ over $Y_0$. For even $a_0$ it is
$H(Y_0)\times\langle k\rangle$, with $H$ the determinant-square
subgroup. These are the actual isomorphisms in
Section~\ref{construction-spin_norm_packet_fibres}, and the single-original-packet
proposition of Section~\ref{construction-determinant_cover_block_assembly}.
They retain the negative wrap and the actual graph--field action.

For an inner canonical semisimple signed degree $a$, put
$x=\rho Q_0$, $e=\operatorname{ord}_\ell(x)$. The full rotation,
canonical rotation inertia and toral depth are
\begin{equation}
 b=e\ell^{v_\ell(a)},\qquad
 b/\gcd(a,b)=e/\gcd(e,a),\qquad
 A_a=v_\ell(x^e-1)+v_\ell(a).                            \label{u-proper_levi_factor_domain_binding_and_induction_closure-eq-2}
\end{equation}
All defect coordinates are the full copies of
$C_{\ell^{A_a}}$; no $SL_m$ determinant hyperplane replaces
them. The canonical residual factor is retained on the
original field $Q_0^a$ and with sign $\rho^a$.
The regular type-$A$ block map, its full height-zero retention
and its canonical source pair are the direct construction in
Section~\ref{construction-type_a_regular_block_map_prime_three}.
The raw finite GGGR module is supplied by
Section~\ref{construction-pinned_raw_type_a_finite_module_transport}, then
Section~\ref{construction-norm_packet_whittaker_normalizers} (in particular \eqref{u-norm_packet_whittaker_normalizers-eq-6a}),
and Section~\ref{construction-negative_wrap_internal_norm_frame}.
Their actual normalizer periods are $b$, and their field period
is the original one; the common free tag has order divisible
by $2h\operatorname{ord}(v)$ before its single scalar word is
killed. All source characters, all relative labels and all
regular linear translates are included.

Most decisively, the terminal finite theorem in
Section~\ref{construction-determinant_factor_finite_criterion_adversarial_audit}
is a theorem for the nonperfect group $R$ (or $H$), with its
actual centralizer retained. The five hypotheses are supplied
by the source maps and the regular block-corner proof of
Section~\ref{construction-determinant_cover_block_assembly}. That theorem
gives ordinary full $\ge_b$, on the unquotiented factor,
at every outer intermediate. It retains every cocycle kernel,
including an $\ell$-part, and uses the exact common corner
$H_{\rm loc}=M\N_A(D)$. The single-packet proposition transports
this conclusion to the full original Norm fibre. Products with
a central vector $C_2$ use the identity on every central
character. Thus \eqref{u-proper_levi_factor_domain_binding_and_induction_closure-eq-1}, rather than merely a GGGR extension or
$\ge_c$, is obtained for every original packet.
\end{proof}

\paragraph{The actual lower orthogonal factor.}
The minimal rational Levi is taken to contain
$C^\circ(s)C(s)^F$, not only its connected centralizer.
Ruhstorfer's primary commutator lemma implies that its
zero-weight Spin label is strictly quasi-isolated. Its rank
$r$ is strictly smaller than the ambient $n$. For $n\ge5$
its upper preserves the natural quadratic space and vector
direction; it does not acquire an additional triality.
The following table binds all its possibilities at three.
Here $\nu=1$ for $d=1$ and $-1$ for $d=2$, and
$\epsilon=q\pmod4$. All entries mean full block triples
at \eqref{u-proper_levi_factor_domain_binding_and_induction_closure-eq-1}, with all tags and relative labels, not just a
nonzero-tag certificate.

\small
\begin{longtable}{@{}p{.19\textwidth}p{.72\textwidth}@{}}
\toprule Actual lower row & Exact mathematical input\\\midrule
\endfirsthead
\toprule Actual lower row & Exact mathematical input\\\midrule
\endhead
$r=0,1$ & Empty factors are omitted. A rank-one Spin torus
has $Q_i=D_i$ central and $M_i=P_i$; the identity gives the
full triple for every actual upper, central character and
regular scalar translate.\\
$r=2$ & $\Spin_4^+(q)=SL_2(q)^2$ and
$\Spin_4^-(q)=SL_2(q^2)$. Each positive-defect rank-one block
has cyclic defect, so $Q_i=D_i$ and the full cyclic-defect
input has the required local group. Tensor/wreath full triples
give the split factor and the literal exchanged-factor field
gives the twisted factor. $SL_2(3)$ has no positive defect at
an odd nondefining prime. Factor kernels and central signs
are retained by full Butterfly.\\
$r=3$, $q$ odd & The actual factor is $SL_4^\eta(q)$.
At three its noncyclic strictly quasi-isolated sources are
exactly the tori and $(2,1,1)$ row in
Section~\ref{construction-spin6_prime_three_block_certificate}, theorem
\emph{The quasi-isolated Spin-six input at three}.
Equations \eqref{u-spin6_prime_three_block_certificate-eq-5}--\eqref{u-spin6_prime_three_block_certificate-eq-10} give the full regular map and
full-inertia block equation. The other rows are defect zero
or cyclic and have $Q_i=D_i$. For a decorated lower moving
call, rather than \eqref{u-proper_levi_factor_domain_binding_and_induction_closure-eq-1}, the explicit unfolded cyclic source
and folded four-cycle maps are used separately.\\
$r=4$, $q$ odd & At three only $d=1,2$ occurs. The actual
source classification leaves toral, $A_1T_3$, and
$A_1^2T_2=D_2T_2$ types. Full torus maps include both diagram
generators. The $A_1$ common-Lang module and its full block
assembly are Section~\ref{construction-rank_four_A1_local_assembly} and the
twisted addendum. The $A_1^2$ cases are actual $\tau,\tau^2$
transports of the $D_2T_2$ row; the exact component and
all-relative-label regular extension are in
Section~\ref{construction-native_rank_four_D2_toral_regular_extendibility_audit}.
The inherited upper is transported with the source and field
cocycle. Cyclic and defect-zero rows are separate full inputs.\\
$r\ge5$, central label &
Section~\ref{construction-ordinary_unipotent_assembly}, including its
same-source regular Mackey lemma and actual regular block
corner before the finite outer lift. Every central source
twist and relative label is retained.\\
Unfolded orthogonal or order-four, all moving roots toral &
The finite $d=1,2$ substitutions and general rank-one
Lemma~\ref{u-all_toral_moving_factor_transfer-rankone-all-finite}, with \eqref{u-all_toral_moving_factor_transfer-eq-R1}--\eqref{u-all_toral_moving_factor_transfer-eq-R6}, supply the source inputs to the
whole all-toral ambient proof. Full-torus cases use
Section~\ref{construction-all_torus_source_assembly}. No rank bound of the
printed $d\ge3$ sufficient theorem is imported at three.\\
Unfolded quarter paired & The pure moving component/inverse
lemmas and source module give its full map. Its graph exclusion
is the nonvector component line, not a faithful-$h_0$ assumption.
With residual or toral orthogonal scope, the two normal-product
transfers of Section~\ref{construction-combined_full_triple_transfer} and the
explicit $d=1,2$ substitutions in
Section~\ref{construction-combined_d_ge_3_block_triple_assembly} supply the
whole map. The lower toral rank strictly decreases.\\
Folded order two & For $\delta=1$, the pure native map at
$w_O\ge3$ is Section~\ref{construction-folded_positive_pure_block_assembly};
$w_O=1,2$ have the rank-two and actual rank-four inputs above.
With residual, Section~\ref{construction-folded_positive_mixed_central_gluing}
uses full $C_2^{w_O}$ Lang induction, the full rank-one upgrade
and residual defect-zero identity, for either residual sign.\\
Folded order four, $\epsilon=\nu$ & Two active paired colours
use Section~\ref{construction-folded_order_four_two_colour_block_assembly},
with the coloured-source full normal cover and Fong--Reynolds
into the uncoloured normalizer. One active colour uses its
literal orthogonal or quarter arbitrary-residual theorem.
Their lower one-quarter call decreases rank; the canonical
small-rank exclusion is the one proved in the two-colour
local regular-extension note.\\
Folded order four, $\epsilon=-\nu$ & With both colours,
Section~\ref{construction-folded_order_four_paired_toral_assembly} uses the
paired O input and the whole residual-plus-toral A input.
With only O it uses the orthogonal arbitrary-residual map;
with only A it uses the direct whole-companion augmentation,
including its rank-one, Spin-six and inherited rank-four
inputs. With neither colour the defect is zero.\\
\bottomrule
\end{longtable}
\normalsize

\paragraph{Other effective orders and a distinct decorated boundary.}
For primes at least five the same root families remain, with
their actual larger cycle lengths. The folded positive paired
orthogonal families have $\delta=d$ or $d/2$ odd, and use
the genuine odd-cycle source and their native full maps.
When $4\mid d$ the orthogonal moving roots are toral and
the quarter moving roots are paired; this is the combined
domain. The small moving substitutions are the literal
$d=3,4,6$ torus modules, not a claim about every cyclic block.
These cases are bound in the full rational table and the
actual lower-factor recursion proof, separately from the
prime-three table above.

Two additional source-family bindings must be distinguished
from the mere domain table. The general pure moving primitive
in Section~\ref{construction-pure_paired_uniform_morita_source_primitive} constructs
the retained family for arbitrary $\delta$, both effective
signs and both central sectors when moving rank is at least
six. Its unique finite source proof, rather than a graph-line
calculation, supplies the all-congruence map.

For $m=4,e=4,w=1,\delta=2$, cyclic iAM alone supplies only
the factor premise \eqref{u-proper_levi_factor_domain_binding_and_induction_closure-eq-1}. The additional canonical decoration
is the independently reviewable construction in
Section~\ref{construction-paired_rank_four_effective_four_decorated_source}:
its finite/source clauses give the actual central fibre,
literal zero phase, all odd tags, all relative labels,
strict regular linear covariance and full inherited-field
block triples. Its ambient conclusion is obtained after
the same-map regular source and block construction, and
is not an extrapolation of the noncyclic native theorem.
These two independent mathematical bodies supply the stated
source-family premises of the closure theorem below on their
literal parameters and inherited uppers. Their scope does not
enlarge the endpoint to arbitrary native triality. The separate
literal rational-row and strict-induction proof is
Section~\ref{sec:geometry};
the complete original-strength ending is a further mathematical
assembly, not a consequence of a source-review verdict.

The root transport for this boundary is nevertheless exact.
Number the simple roots as $e_1-e_2,e_2-e_3,e_3-e_4,e_3+e_4$.
For the pinned node cycle $1\mapsto3\mapsto4\mapsto1$,
the coordinate matrix and positive four-cycle are
\[
 T=\frac12\begin{pmatrix}
 1&1&1&1\\1&1&-1&-1\\1&-1&1&-1\\-1&1&1&-1
 \end{pmatrix},\qquad w:e_1\mapsto e_2\mapsto e_3
                                      \mapsto e_4\mapsto e_1.
\]
Direct multiplication gives
\begin{equation}
 TwT^{-1}=\begin{pmatrix}
 1&0&0&0\\0&0&0&-1\\0&0&-1&0\\0&1&0&0
 \end{pmatrix}.                                       \label{u-proper_levi_factor_domain_binding_and_induction_closure-eq-2a}
\end{equation}
It sends the paired cores $e_1+e_3,e_2+e_4$ to
$e_1+e_3,e_1-e_3$ and the perpendicular roots
$e_1-e_3,e_2-e_4$ to $e_2-e_4,e_2+e_4$.
Thus the residual coordinates $(1,3)$ carry the graph
interchanging the two $A_1$ factors, while $(2,4)$ carry
the negative two-cycle $e_2\mapsto e_4\mapsto-e_2$.
Both actual finite Spin-four factors are $SL_2(q^2)$;
the moving torus has order $q^2+1$.

The common Lang class must not be inferred from the
$\delta=1$ free-core calculation. Let $c_1,c_2$ be the
two algebraic Spin-four volumes and $k_1,k_2$ their vector
involutions. Both graph-swapping Frobenius actions give
$F(c_i)=k_i c_i$. Hence $c_1c_2$ is rational and central
after quotient by the shared vector kernel, and represents
the nontrivial rational Lang class. It centralizes the core
and does not exchange its two exceptional constituents.
Its actual central extension signs must both be retained.
On the perpendicular rank-one model $F^2$ is the nonsplit
inner twist, so the adapted field word retains its torus
reflection. The literal normalizer lift is $\tau(n_w)$;
replacing it by an independently selected lift of \eqref{u-proper_levi_factor_domain_binding_and_induction_closure-eq-2a}
can lose a two-primary toral coefficient. These equations
specify the finite-word premise for the decorated upgrade.
For the displayed positive four-cycle the literal lift in
the positive-coordinate $A_3$ subgroup is $v=n_1n_2n_3$.
There $v^4=-I_{SL_4}=h_{\alpha_1}(-1)h_{\alpha_3}(-1)$.
The pinned triality sends it to
$h_{\alpha_3}(-1)h_{\alpha_4}(-1)=h_0$ in the transported
frame. The canonical split-quadratic $SL_2(q^2)$ core and
trivial perpendicular source both kill this vector involution.
Its represented fourth word is therefore $+1$ in both
independent common-Lang sectors. The original volume word
is transported literally; it is distinct from the transported
common-Lang $\Omega$, so no canonical fourth-word scalar
$-1$ sector is introduced in this endpoint. The long
free-field construction retains this algebraic word before
quotienting the defining Frobenius.

\paragraph{Small covers and factor induction, not universal-cover substitution.}
The low-rank full cyclic or maximal-defect input is transported
to the actual physical factor, not to an artificially larger
universal group. For $SL_2(9)$ the extra universal central
three is coprime to every odd nondefining prime. For $SU_4(3)$
the extra universal central three-part is likewise coprime
to its odd nondefining primes $5,7$; those Sylow groups are
cyclic. Kernel-trivial blocks descend through the normal
coprime kernel corner, and perfection gives the actual
centralizer equality before full Butterfly. $SL_4(3)$ has
only cyclic odd nondefining Sylow groups. At $r=3$, $\ell\ge5$,
the Sylow groups are abelian, so every block defect is abelian
and its intrinsic subgroup is already $D_i$; the known full
type-$A$ input is at the required normalizer. Decorated maps
are needed for source recursion, but are not manufactured
from these arbitrary cyclic bijections.

For a native $D_4$ proper Levi stabilized by mixed triality,
the actual minimal classes are the intrinsic torus,
$A_1$, $A_1^3$, $A_2$, and order-two $A_3$ classes.
The first three use their intrinsic two-primary product cover.
The $A_2$ cover has a three-kernel: it is used coprimely
only for $\ell\ge5$. At three, the full vector $GL_3$
coordinate base and its Sylow permutation are retained by
Section~\ref{construction-d4_a2_intrinsic_Q_uniformity_upgrade}; no $\mu_3$
kernel is deleted. The $A_3$ factor uses the actual Spin-six
input above. The class and finite companion action are
Section~\ref{construction-d4_mixed_levi_class_cover}. Thus no full triality
action is asserted on a vector cover that it does not preserve.

\paragraph{Characteristic two is a different finite arrow.}
For $q$ even, a noncentral semisimple centralizer is the
actual connected proper Levi. Its blocks are central odd
linear twists of unipotent product blocks. The proof in
Section~\ref{construction-even_characteristic_proper_levi_transfer} constructs
the canonical source map directly in that closed Levi,
with the honest Tits section, all odd source twists,
all relative labels and the full induced upper.
It does not call \eqref{u-proper_levi_factor_domain_binding_and_induction_closure-eq-1} as a new all-block iAM assertion on
every physical type-$A$ factor. Its regular Levi is
$\widetilde L=L\times Z$; the coherent saturated family,
conditional extensions and intermediate source block equations
are literal central tensor products. The saturated BR variant
therefore applies also here.

The natural rank-one $SL_2(2)=S_3$ endpoint is harmless:
at $\ell=3$ its $C_3$ normalizer is the whole group, so
its factor map is the identity. The split rank-two product
and $SL_2(q^2)$ folding have the same literal source modules.
The rank-three physical $SL_4(2)$ and $SU_4(2)$ endpoints
use adjoint-centralizer unipotent modules in that closed
Levi, rather than an exceptional universal cover of their
simple quotient. If a natural $D_4(2)$ whole factor map is
needed, Section~\ref{construction-natural_d4_2_intrinsic_Q_auxiliary} supplies
the full map at $Q=C_3^4$ for its principal three-block,
all $81$ source characters and every relative label, with
the full block-triple construction of
Theorem~\ref{result-natural_d4_2_intrinsic_Q_auxiliary-f09028303a}. For other odd primes, the proper-Levi argument instead uses
the direct source construction of
Lemmas~\ref{lem:qeven-levi-chamber},
\ref{lem:qeven-levi-all-unipotent} and
\ref{lem:qeven-levi-all-relative} in the actual closed Levi,
together with the matched block map of
Proposition~\ref{u-even_characteristic_proper_levi_transfer-bijection}.
Its full regular and inner-intermediate block equations are the
central tensor equations~\eqref{qeven-levi-eq-6}; the returning
BR transfer is applied to the ambient finite universal target.
This route requires no completed whole-group map for the
physical $D_4(2)$ factor, including its principal five-block.
The principal-three auxiliary above and this direct source
construction are independent of the known exceptional
universal target.

In the unipotent characteristic-two ambient proof, there is
no omitted regular corner: at $\widetilde G=G\times Z$,
\[
 \bl(\chi\otimes\zeta)=B\otimes\bl(\zeta),\qquad
 \bl(\psi\otimes\zeta)=b\otimes\bl(\zeta).
\]
The canonical source Brauer pair gives $b^G=B$ before
these equations. They prove the full regular and every
inner-intermediate block equation directly, before V is
applied. In odd characteristic the corresponding actual
corner is the new regular-corner lemma of
Section~\ref{construction-ordinary_unipotent_assembly}, using Enguehard
and Section~\ref{construction-canonical_source_regular_block_induction},
then \cite[Lemma~2.3]{A19} at full $T=\widetilde G$.
Gallagher invariance alone is not its proof.

\paragraph{Zero factors retain their original rational fibre.}
A central-defect toral factor uses identity on every
central character, even when its finite group is only
the vector subgroup. A finite vector-only factor may be
removed from the injective finite tensor centralizer test;
its original connected algebraic scope and Lang class are
still present. The source-cover equations are
\begin{equation}
 N=(\prod_iP_i)/K_v\lhd L,\qquad
 L/N=H^1(F,K_v),\qquad
 L=N\C_L(Q),\quad \widetilde L=N\C_{\widetilde L}(Q).
                                                               \label{u-proper_levi_factor_domain_binding_and_induction_closure-eq-3}
\end{equation}
All actual tags are realized in the full source torus.
Because the kernel and rational quotient are two-primary,
the full odd defect is the product defect, with the full
permutation bases in \eqref{u-proper_levi_factor_domain_binding_and_induction_closure-eq-2}. Its intrinsic $Q$ is their
product. There is no replacement by a derived determinant
hyperplane, even at three and valuation one.

\begin{theorem}[Concrete proper-Levi induction closure]\label{result-proper_levi_factor_domain_binding_and_induction_closure-832daf55d3}
Suppose the native mathematical constructions bound above
give their stated full maps on their literal canonical
domains, with the independent full source and origin inputs.
Then they and the explicit determinant-packet maps imply full
strong blockwise iAM for every remaining non-quasi-isolated
ordinary block, at the intrinsic $N_G(Q_D)$, including three.
There is no additional uninstantiated factor-iAM premise.
With the separate original-strength and intrinsic fixed-defect
lemmas this gives the original uniform and trace clauses.
\end{theorem}
\begin{proof}
Order the construction by $(n,j)$, where $j=0$ consists of
root/source geometry and independent finite factor modules,
$j=1$ of genuine source and local-inertia maps, $j=2$ of
retention, same-map regular labels and block/origin corners,
and $j=3$ of the full whole-block theorem.
The determinant maps use no Spin induction. The small
physical ranks are the explicit bases above.

For a native quasi-isolated row of rank $n$, each completed
whole lower Spin call in the combined, opposite or two-colour
construction deletes a positive moving scope, hence has rank
less than $n$. The one-active and whole toral-A-only endpoints
instead use their finite source modules and residual
defect-zero identity before their ambient theorem, at smaller
stage $j$. The general rank-one finite primitive precedes the whole
all-toral map;
it is not a reference to the completed opposite ambient map.
The precise deletions and low-rank substitutions are the
root/cocharacter and finite constructions in
Section~\ref{sec:source-induction}.
Thus these native constructions have no edge to a completed
whole theorem at the same $(n,j)$.

Now take a non-quasi-isolated ambient block of rank $n$.
Its proper minimal rational Levi has only the determinant
packets above and a strictly quasi-isolated Spin factor
of rank $r<n$. The table therefore discharges \eqref{u-proper_levi_factor_domain_binding_and_induction_closure-eq-1} for
every factor. The full finite product/wreath theorem,
the specific coprime vector-kernel corner, and the
normal-cover/Fong--Reynolds construction in
Section~\ref{construction-proper_spin_levi_block_lift} then supply one
coherent saturated family at \eqref{u-proper_levi_factor_domain_binding_and_induction_closure-eq-3}, with every inherited
upper and intermediate source-block equation. This is
finite gluing, not a whole-source iAM assumption.
The native mixed-triality $A_2$ case at three uses its
separate intrinsic full-coordinate map in the same place.

Apply Section~\ref{construction-proper_levi_saturated_BR_transfer_variant}.
Its actual diagonal-complex Mackey equation matches source
and ambient regular block orbits. Its returning upper includes
all ambient block stabilizers. It proves local regular
multiplicity by the actual intermediate BR restriction
functors and the same source relation; it proves the full
integral BR corner before lowering to every intermediate.
The ordinary triality extension test is over $K$ of
characteristic zero, separate from that integral corner.
Finally form the actual automorphism Schur group of
Section~\ref{sec:schur-ending} from these five finite premises.
Lemma~\ref{schur-lem:diagonal} transports the inner equations,
and Lemma~\ref{schur-lem:sylow} verifies the additional
central-Sylow hypothesis when required. Only then does
Proposition~\ref{schur-prop:ending} apply the finite outer
block-lift proposition, with every represented cocycle kernel
and every scalar-kernel intermediate retained.
This is the finite completion of the current natural rank and
gives the strong blockwise map for the ambient block in
Definition~\ref{def:strong-blockwise-correspondence}. The source
proof at that rank uses the coherent family and its five premises,
not this subsequent strong conclusion.
For characteristic two the same application uses its direct
closed-Levi family above, rather than the odd-$q$ product
factor hypothesis. All induction arrows are now strict.

The full-coordinate defect calculation in \eqref{u-proper_levi_factor_domain_binding_and_induction_closure-eq-2},\eqref{u-proper_levi_factor_domain_binding_and_induction_closure-eq-3}, and the
native $A_2$ repair identify the local subgroup with
$M_D=N_G(Q_D)$, where $Q_D$ is intrinsic to the whole $D$.
For noncentral positive defect $M_D$ is proper: otherwise
$Q_D$ is an odd normal abelian subgroup of the quasisimple
ambient group, hence central, contradicting its two-primary
centre. The group $\operatorname{Aut}(G)_D$ preserves this
unique $Q_D$ and hence $M_D$.

Choose representatives of its orbits on the blocks with
the prescribed $D$. The full stabilizer-equivariant maps
just obtained are transported on each orbit. They all have
this same $M_D$. Their target blocks have the common
Brauer correspondents in $N_G(D)$; block induction is
defined because $C_G(D)\le M_D$, and the first main
correspondence makes these target blocks disjoint and
exhaustive. The resulting union is the required uniform
equivariant bijection on $\Irr_0(G\mid D)$.

The perfect-target coprime central-kernel descent and
the original-strength bridge in
Section~\ref{construction-determinant_vector_original_strength_interface_audit}
use the associated full block triples, not merely factor-set
equality. The primary CS Definition 2.1, Proposition 2.2
and Lemma~2.3 turn them into the original Definition~7.2
projective and trace condition; their actual defect-centralizer
and full centralizer-scalar clauses are preserved at every
step above. The orbit union does not change those matrices
or congruences. This proves the claimed original clauses.
The exceptional universal $D_4(2)$ target retains its known
original uniform/trace input, distinct from the natural
auxiliary construction. No further factor assumption is
introduced by this closure implication.
\end{proof}

\endgroup

\begingroup
\providecommand{\Br}{\operatorname{Br}}
\providecommand{\opp}{\mathrm{opp}}
\subsection{Returning Bonnaf\'e--Rouquier transfer}\label{construction-journal_returning_BR_draft}
Let $\mathbf G$ be simply connected of ordinary type $D_n$, $n\ge4$,
with an $F$-equivariant regular embedding in $\widetilde{\mathbf G}$.
Fix an odd prime $\ell\ne p$ and a sufficiently large splitting
$\ell$-modular system $(K,\mathcal O,k)$.  Let $s$ be a semisimple
$\ell'$-element of $\mathbf G^{*F^*}$ and put
\[
 H_F(s)=\C^\circ_{\mathbf G^*}(s)
              \C_{\mathbf G^{*F^*}}(s).
\]
Let $\mathbf L^*$ be an $F^*$-stable Levi containing $H_F(s)$,
and let $\mathbf L$ be a dual Levi.  Write
$G=\mathbf G^F$, $L=\mathbf L^F$,
$\widetilde G=\widetilde{\mathbf G}^F$, and
$\widetilde L=(\mathbf L\Z(\widetilde{\mathbf G}))^F$.
Thus $\widetilde G=G\widetilde L$ and
$\widetilde L/L\simeq\widetilde G/G$.
Put $Z_0=Z(\widetilde{\mathbf G})^F$.
Choose a parabolic $\mathbf P=\mathbf L\mathbf U$.
The two central series idempotents are denoted $e_s^G,e_s^L$.

The distinction between the three centralizers is exact.  Put
$\mathsf A(s)=\C_{\mathbf G^*}(s)/\C^\circ_{\mathbf G^*}(s)$.
Lang's theorem for the connected centralizer gives a surjection
$\C_{\mathbf G^{*F^*}}(s)\twoheadrightarrow\mathsf A(s)^{F^*}$.
Consequently
\[
 H_F(s)/\C^\circ_{\mathbf G^*}(s)=\mathsf A(s)^{F^*},
 \qquad
 \C_{\mathbf G^*}(s)/\C^\circ_{\mathbf G^*}(s)=\mathsf A(s).
\]
Thus $H_F(s)$ is the union of the Frobenius-fixed components,
and equals the full algebraic centralizer precisely when Frobenius
fixes every component.  Ordinary type $D$ has two-primary component
groups, but that fact alone does not make their Frobenius action
trivial.  The containment of $H_F(s)$ used here therefore does not
silently imply containment of the full algebraic centralizer.

Assume that an actual positive-field Steinberg root $F_0$ and a bijective morphism $\sigma$ of
$\widetilde{\mathbf G}$ preserve $\mathbf G$ and $\mathbf L$,
commute with each other, and satisfy $F_0^r=F$ for a positive
integer $r$.  Assume that their restrictions stabilize $e_s^L$.
The corresponding restrictions stabilize $e_s^G$.
Let
\[
 A=\langle F_0|_{\widetilde G},\sigma|_{\widetilde G}\rangle
       \le\operatorname{Aut}(\widetilde G).
\]
Here $A$ is its literal finite image.  All relations of the chosen
words are retained: it is not a free product of independently chosen
field and diagram symbols.  The groups below are finite semidirect
products with this image.

Passing from one of these represented groups to its image under an
automorphism homomorphism requires a separate kernel check.  A linear
module descends through a quotient if and only if the entire quotient
kernel acts as the identity on that module.  Agreement of scalar
actions on corresponding modules is insufficient to assert descent
when the common scalar is nontrivial.  In that event we retain the
actual finite cover, or factor only its genuine representation kernel;
the retained scalar image is central in the represented cover and is
kept in the associated character triples.  All extension statements
below concern the actual groups just defined until this check is made.

\begin{lemma}[A diagonal kernel, not a quotient of the two factors]
\label{br-repair-lem:diagonal}
Let $V\leq\widetilde L$ contain $LZ_0$, and let
\[
 H=G\times L^{\opp},\qquad D=H\Delta V.
\]
The diagonal subgroup $\Delta Z_0$ acts identically on
$Y_{\mathbf U}^{\mathbf G}$.  The geometric Godement complex can
therefore be chosen as a complex for $D_0=D/\Delta Z_0$ and inflated
to $D$.  Write $H_0=H/(H\cap\Delta Z_0)$.  Then
\begin{equation}
 H_0\lhd D_0,\qquad D_0/H_0\simeq V/(LZ_0).
 \label{br-repair-eq-C}
\end{equation}
In ordinary type $D$, the last group is two-primary.  Both original
factors $G\times1$ and $1\times L^{\opp}$ inject into $H_0$.
No individual central scalar character of either factor is killed.
\end{lemma}
\begin{proof}
The diagonal element $(z,z^{-1})$ acts on a point $g\mathbf U$ as
$zgz^{-1}\mathbf U=g\mathbf U$.  This is a literal identity of
the variety, and the functorial geometric complex can be built for
the finite quotient by this kernel.  Moreover
$H\cap\Delta Z_0=\Delta(Z_0\cap L)$, proving \eqref{br-repair-eq-C}.
The standard regular-embedding quotient is
\begin{equation}
 \widetilde G/(GZ_0)\simeq H^1(F,\Z(\mathbf G)),
 \qquad
 \widetilde L/(LZ_0)\simeq\widetilde G/(GZ_0).
 \label{br-repair-eq-D}
\end{equation}
For ordinary simply connected type $D$, $\Z(\mathbf G)$ has
two-primary order.  Its Frobenius coinvariant group, and hence
every subgroup $V/(LZ_0)$, has two-primary order.  When $p=2$ the
corresponding rational diagonal quotient is trivial.
Finally a diagonal element lies in $G\times1$ only when it is the
identity; the same holds for $1\times L^{\opp}$.
On a matching characteristic-zero sector, a central $z\in Z_0\cap L$
may act by a nontrivial scalar on each individual module.  Their
product in the diagonal action is nevertheless $\lambda(z)
\lambda(z)^{-1}=1$.  Factoring $\Delta Z_0$ therefore retains that
scalar sector.  Factoring $z$ in either individual group would not.
\end{proof}

\begin{lemma}[An actual equivariant reduced representative]
\label{br-repair-lem:reduced}
Let $H_0\lhd D_0$ be finite groups with $|D_0/H_0|$ invertible in
$\mathcal O$.  Let $C$ be a bounded complex of finitely generated
$\mathcal O D_0$-lattices.  A reduced representative $C^{\dagger}$
chosen in the $D_0$ category restricts to a reduced representative
in the $H_0$ category.  It has a $D_0$-equivariant homotopy
equivalence with $C$.  If the terms of $C$ are
$\ell$-permutation lattices, those of $C^{\dagger}$ are also.
\end{lemma}
\begin{proof}
The category of bounded lattice complexes has the
Krull--Schmidt property: every endomorphism algebra is finite over
the complete local ring $\mathcal O$, hence semiperfect, and
idempotents split degree by degree.  Remove the contractible
indecomposable summands in that category to obtain
$C=C^{\dagger}\oplus T$ with $T$ contractible over $D_0$.

We prove that restriction introduces no contractible summand.
Put $E=D_0/H_0$.  The multiplication map
\[
 \varepsilon:\mathcal O D_0\otimes_{\mathcal O H_0}
          \Res_{H_0}^{D_0}C^{\dagger}\longrightarrow C^{\dagger}
\]
has the $D_0$-linear chain section
\begin{equation}
 \iota(c)=|E|^{-1}\sum_{t\in D_0/H_0}t\otimes t^{-1}c.
 \label{br-repair-eq-E}
\end{equation}
The sum is independent of the chosen representatives because
the tensor product is over $\mathcal O H_0$.
Decompose the restricted complex as $X\oplus T_0$, with $X$
reduced and $T_0$ contractible over $H_0$.  Induction preserves
the contraction of $T_0$.  Since $C^{\dagger}$ is a direct
summand of $\Ind_{H_0}^{D_0}X\oplus\Ind_{H_0}^{D_0}T_0$, none
of its indecomposable summands can come solely from the
contractible second term.  Krull--Schmidt therefore makes
$C^{\dagger}$ a direct summand of $\Ind_{H_0}^{D_0}X$.
By normality,
\begin{equation}
 \Res_{H_0}^{D_0}\Ind_{H_0}^{D_0}X
       \simeq\bigoplus_{t\in D_0/H_0}{}^tX.
 \label{br-repair-eq-F}
\end{equation}
Each conjugate is reduced; their direct sum and each of its
direct summands are reduced.  This proves the assertion.

One can also exhibit the equivariant contraction whenever a
stable summand is known to be contractible only after restriction.
If $h$ is an $H_0$-linear contraction of such a summand, set
\begin{equation}
 h_{D_0}=|E|^{-1}\sum_{t\in D_0/H_0}t h t^{-1}.
 \label{br-repair-eq-G}
\end{equation}
It is $D_0$-linear and $d h_{D_0}+h_{D_0}d=1$.
Thus the removal of stable contractible summands is an actual
equivariant homotopy operation, not a choice made in a smaller
category and then asserted to be invariant.
Finally every reduced term is a direct summand of an original
term, so the $\ell$-permutation property is retained.
\end{proof}

\begin{proposition}[Vertices and local functors in the integral repair]
\label{br-repair-prop:vertices}
Use Lemmas~\ref{br-repair-lem:diagonal} and \ref{br-repair-lem:reduced} for the
actual geometric complex and $V=\widetilde L_c$.  Its reduced
representative retains the $D$-action and is a genuine base
reduced BR complex.  It remains relatively diagonal and
biprojective.  The corresponding diagonal inductions and
restrictions at every $G\leq J\leq G V$ preserve these properties
and their actual local Brauer constructions.
\end{proposition}
\begin{proof}
The base reduced geometric terms have vertices contained in
$\Delta L$; this is the geometric vertex assertion following
Ruhstorfer \cite[Lemma 2.9]{RuhDerived}, using BDR \cite[Corollary 3.8]{BDR17}.  Passing to $H_0$
sends these vertices into the image of $\Delta L$.
The proof of Lemma~\ref{br-repair-lem:reduced} shows that the reduced
$D_0$-complex is a direct summand of the induction of its reduced
restriction.  Inflation and induction now show that its actual
$D$-terms are relatively
\begin{equation}
       \Delta(LZ_0)\text{-projective}.
 \label{br-repair-eq-H}
\end{equation}
Indeed the inverse image in $H\Delta Z_0$ of the image of
$\Delta L$ is exactly $\Delta(LZ_0)$.
Thus the extra odd-order vertices introduced by inflation are
central diagonal vertices.  No vertex coming from an independent
diagram automorphism is introduced.

For $J_L=J\cap V$, restriction and the Mackey formula intersect
the vertices in \eqref{br-repair-eq-H} with the actual diagonal acting subgroup.
The resulting vertices lie in $\Delta J_L$ after induction to
$J\times J_L^{\opp}$.  Such a diagonal vertex meets
$J\times1$ and $1\times J_L^{\opp}$ trivially; this gives
projectivity on either side.  All lattice terms remain
$\ell$-permutation by restriction, induction, and direct summands.

Inflate the $D_0$-equivariant homotopies of
Lemma~\ref{br-repair-lem:reduced} to $D$.  They are homotopies for every
actual $\Delta Q$ and its normalizer, not merely for the image
of $\Delta Q$ in a quotient.  The Brauer functor on the
$\ell$-permutation category is additive and preserves the
homotopy equations.  Applying it therefore preserves the
deformation retracts and all contracting homotopies.
The geometric Brauer identity can be applied to the original
Godement complex and then carried through this homotopy
equivalence.  This retains its finite normalizer action.
Brauer--induction compatibility is precisely \cite[Remark 1.14]{RuhDerived} and
\cite[Lemma 1.20]{RuhDerived}.  In particular, a nontrivial scalar sector of either
individual factor does not obstruct averaging: only the genuinely
trivial diagonal kernel was removed, and the remaining averaging
index is a two-power, a unit of $\mathcal O$.
\end{proof}

\begin{lemma}[The returning local stabilizer equation]
\label{br-repair-lem:returning}
Let $A$ be a group of actual morphisms preserving $\mathbf L$
and $e_s^L$, with the usual regular diagonal action.  It need not
be commutative.  Suppose $b,c$ are corresponding base BR blocks,
$D\leq L$ is a common defect group and $Q$ is characteristic in
$D$.  Let $B_Q,C_Q$ be the blocks of $\N_G(Q),\N_L(Q)$ obtained
from the corresponding Brauer pairs.  Then
\begin{equation}
 (\widetilde G A)_b=G(\widetilde L A)_c,
 \label{br-repair-eq-I}
\end{equation}
and
\begin{equation}
 \N_{\widetilde G A}(Q,B_Q)
       =\N_G(Q)\N_{\widetilde L A}(Q,C_Q).
 \label{br-repair-eq-J}
\end{equation}
These are equalities of actual finite subgroups, including all
inner corrections in the returning words.
\end{lemma}
\begin{proof}
The base BR block map is equivariant for morphisms preserving
the Levi and the central series.  This follows from the geometric
transport of \cite[Lemma 2.23]{RuhDerived} and the cohomological parabolic independence
of \cite[Theorem 2.27]{RuhDerived}.  It also holds for the regular diagonal action
through the actual $\Delta\widetilde L$-action.  Write an element
of $\widetilde G A=G\widetilde L A$ as $g h$, with
$g\in G$, $h\in\widetilde L A$.  Inner conjugation by $g$ fixes
the block $b$, and equivariance gives $b^h=R(c^h)$.
The base Morita block map is injective, so $b^h=b$ if and only
if $c^h=c$.  This proves \eqref{br-repair-eq-I}.

Let $S=(\widetilde L A)_c$.  Conjugacy of maximal $c$-Brauer
pairs and characteristicity of $Q$ give the block Frattini
equation
\begin{equation}
 S=L\N_S(Q,C_Q).
 \label{br-repair-eq-K}
\end{equation}
For completeness, adjust any element of $S$ by an element of
$L$ to fix a chosen maximal pair $(D,c_D)$.  The adjusted
element fixes $Q$ and its subpair, hence fixes its orbit-trace
block $C_Q$.  This proves \eqref{br-repair-eq-K}.
Conversely the characteristic-subgroup Harris--Kn\"orr
correspondence gives $C_Q^L=c$, so an element normalizing
$Q,C_Q$ belongs to $S$.  Thus
$\N_S(Q,C_Q)=\N_{\widetilde L A}(Q,C_Q)$.

Similarly $B_Q^G=b$, so
\begin{equation}
 \N_{\widetilde G A}(Q,B_Q)
     =\N_{(\widetilde G A)_b}(Q).
 \label{br-repair-eq-L}
\end{equation}
The reverse inclusion here is Ruhstorfer \cite[Lemma 1.19]{RuhDerived}, applied
to the $b$-stabilizer; its proof is again conjugacy of maximal
pairs.  Substituting \eqref{br-repair-eq-K} into \eqref{br-repair-eq-I} gives
$(\widetilde G A)_b=G\N_{\widetilde L A}(Q,C_Q)$.
Intersecting this equation with $\N_{\widetilde G A}(Q)$
proves \eqref{br-repair-eq-J}: if $g y$ normalizes $Q$ and $y$ normalizes $Q$,
then $g\in\N_G(Q)$.  No independent field or diagram symbol
has been substituted for the actual element $y$.
\end{proof}

\begin{lemma}[The field-root finite period in ordinary type $D$]
\label{br-repair-lem:period}
Suppose $\mathbf G$ is simply connected of ordinary type $D_n$,
$n\geq4$, and $F_0$ is a Steinberg morphism with positive field
exponent $p^a$.  Inner corrections are allowed.  Let $F=F_0^r$
and suppose $\mathbf G^F$ has ordinary type $D_n$ or ${}^2D_n$.
Then
\begin{equation}
        \operatorname{ord}(F_0|_{\mathbf G^F})=r.
 \label{br-period-eq-M0}
\end{equation}
The same equality holds on an $F_0$-stable regular embedding.
\end{lemma}
\begin{proof}
The order divides $r$.  If a power $F_0^k$, $0<k<r$, were
the identity on $\mathbf G^F$, then
\begin{equation}
        \mathbf G^F\subseteq\mathbf G^{F_0^k}.
 \label{br-period-eq-M1}
\end{equation}
Put $q=p^{ar}$ and $Q=p^{ak}$, so $q\geq2Q$.
An inner correction of a Steinberg morphism can be removed by
Lang's theorem, and does not alter the order of its fixed-point
group.  The orders of the simply connected ordinary groups are
\begin{equation}
 |D_n^\epsilon(t)|=t^{n(n-1)}(t^n-\epsilon)
                   \prod_{i=1}^{n-1}(t^{2i}-1),
 \qquad \epsilon\in\{1,-1\}.
 \label{br-period-eq-M2}
\end{equation}
These are the orders of the simply connected rational groups;
there is no division by the centre or multiplication by a
rational diagonal index.  Every even-degree factor at $q$ is
strictly larger than its counterpart at $Q$, and
\begin{equation}
       q^n-1>Q^n+1
 \label{br-period-eq-M3}
\end{equation}
because $(2^n-1)Q^n>2$ for $n\geq4$.  Consequently every
ordinary group in \eqref{br-period-eq-M2} at $q$ has larger order than either
ordinary form at $Q$.

For $D_4$, a power of the graph part of $F_0$ may instead have
order three.  Its fixed-point group has order
\begin{equation}
 |{}^3D_4(Q)|=Q^{12}(Q^8+Q^4+1)(Q^6-1)(Q^2-1).
 \label{br-period-eq-M4}
\end{equation}
The smaller of the two ordinary $D_4$ orders at $q$ is the split
one,
$q^{12}(q^4-1)^2(q^6-1)(q^2-1)$.  For $Q\geq2$,
\begin{equation}
 (q^4-1)^2\geq(16Q^4-1)^2
       >Q^8+Q^4+1.
 \label{br-period-eq-M5}
\end{equation}
Indeed the difference on the right of the weak inequality is
$255Q^8-33Q^4=Q^4(255Q^4-33)>0$.
The remaining factors are also strictly larger.  Thus the
ordinary $D_4$ group at $q$ has larger order than the triality
group at $Q$.  The diagram group has no other possible
fixed-point forms.

All possibilities contradict \eqref{br-period-eq-M1}.  This proves \eqref{br-period-eq-M0}, including
the graph and inner corrections.  On a regular embedding, the
order is at least its order on the invariant subgroup
$\mathbf G^F$ and at most $r$, because $F_0^r=F$ on the
regular group as well.  It is therefore exactly $r$ there too.
\end{proof}

\begin{lemma}[Cyclic extension with the prescribed finite words]
\label{br-repair-lem:cyclic}
Let $N\lhd T$ be finite groups with $T/N$ cyclic, and let $K$
be a sufficiently large splitting field of characteristic zero.
Every $T$-invariant finite-dimensional $KN$-module extends to a
$KT$-module.  The extension respects the power relation of an
actual generator of $T/N$, including its prescribed element in
$N$.
\end{lemma}
\begin{proof}
First let $P$ be an irreducible $KN$-representation invariant
under $T$, and choose $x\in T$ such that $xN$ has order $u$
and generates $T/N$.  Choose an intertwiner $J$ satisfying
$JP(n)J^{-1}=P(xnx^{-1})$.  It commutes with $P(x^u)$ and
$J^uP(x^u)^{-1}=cI$ for some $c\in K^\times$ by Schur's
lemma.  After adjoining a $u$th root if needed, replace $J$ by
$c^{-1/u}J$.  Now $J^u=P(x^u)$ literally.  Sending the unique
normal form $n x^i$, $0\leq i<u$, to $P(n)J^i$ defines a
representation of $T$: conjugation and the actual power word
are precisely the two relations needed in multiplying normal
forms.

For a general invariant module, its irreducible $N$-constituents
are unions of $T$-orbits with constant multiplicity on each
orbit.  For an orbit of length $v$, the inertia group of a
representative constituent is $N\langle x^v\rangle$.  Its
quotient by $N$ is cyclic.  The preceding construction extends
that irreducible constituent to its inertia group.  Inducing
this extension to $T$ gives one copy of each constituent of
the orbit on restriction to $N$.  Take the required number of
copies and sum over the finitely many orbits.  This produces
the required extension and retains every actual finite relation.
Only a finite field extension is needed, which is permissible
in the choice of the splitting modular system.
\end{proof}

\begin{lemma}[The local concentration and Morita step]
\label{br-lem:localHF}
Let $b,c$ be corresponding blocks in the base integral equivalence
under $H_F(s)\le\mathbf L^*$, and let $(Q,c_Q)$ and $(Q,b_Q)$
be corresponding Brauer pairs.  Here $C$ denotes the integral
Godement complex with right idempotent $e_s^L$ in \cite[Theorem 2.28]{RuhDerived}.
Put
$\mathbf H_G=\C_{\mathbf G}(Q)$,
$\mathbf H_L=\C_{\mathbf L}(Q)$ and
$\mathbf V=\C_{\mathbf U}(Q)$.
The integral complex
\[
 D_Q=G\Gamma_c(Y_{\mathbf V}^{\mathbf H_G},\mathcal O)^{\rm red}c_Q
\]
lifts $\Br_{\Delta Q}(Cc)c_Q$.  It is a splendid Rickard
equivalence between the corresponding centralizer blocks.
Its cohomology is concentrated in
$d_Q=\dim Y_{\mathbf V}^{\mathbf H_G}$, and $H^{d_Q}(D_Q)$
is an integral Morita bimodule.  The natural diagonal normalizer
action and normalizer induction give the Morita bimodule of
\cite[Theorem 3.10]{RuhDerived} at $Q$.
\end{lemma}
\begin{proof}
Write $\mathcal X$ for the rational series of $L$ determined by $s$.
It is almost $(\mathbf G,\mathbf L)$-superregular in the exact sense
of \cite[Definition 2.21]{RuhDerived}: its required containment is $H_F(s)$, not the
full algebraic centralizer.  By the Brauer-series decomposition,
\begin{equation}
 \operatorname{br}_Q(e_s^L)
   =\sum_{\mathcal X'\in(i_Q^L)^{-1}(\mathcal X)}e_{\mathcal X'}.
 \label{br-eq-L1}
\end{equation}
The block $c_Q$ lies in one of these rational-series idempotents.
\cite[Remark 2.22]{RuhDerived}, with \cite[Lemmas 2.19 and 2.20]{RuhDerived}, propagates the almost
superregular condition to every connected rational series inside
$\mathcal X'$ for
$(\mathbf H_G^\circ,\mathbf H_L^\circ)$.
This verifies the local rational-centralizer hypothesis; it is
not inferred from the existence of a Brauer equivalence alone.

For concentration, Bonnaf\'e--Dat--Rouquier \cite[Proposition 4.11]{BDR17} makes
the local series in \eqref{br-eq-L1} regular.  Bonnaf\'e--Rouquier
\cite[Theorem 11.7]{BR03} then makes the connected local cohomology vanish
outside degree $d_Q$.  The disconnected variety is induced from
its connected components, which have the same dimension, so the
same vanishing holds for the complex $D_Q$, over
$\mathcal O,k$ and $K$.  This is the concentration argument in
Step~1 of the proof of Bonnaf\'e--Dat--Rouquier \cite[Theorem 7.6]{BDR17};
\cite[Lemma 2.19 and Remark 2.22]{RuhDerived} supplies regularity, rather than asserting
concentration by itself.

The base splendid complex gives the centralizer Rickard complex
$\Br_{\Delta Q}(Cc)c_Q$ by \cite[Proposition 1.4]{RuhDerived}.  The geometric
Brauer isomorphism of \cite[Lemma 2.9]{RuhDerived} identifies it with $kD_Q$.
The integral Godement complex is its splendid lift.  Rickard's
lifting argument, as used in \cite[Proposition 3.9]{RuhDerived}, gives the integral
centralizer equivalence, and \cite[Proposition 3.7]{RuhDerived} makes its
one-degree cohomology a Morita bimodule.  Equivalently this is
\cite[Proposition 3.9]{RuhDerived} itself, with its Section~3.3 almost-superregular
hypothesis now checked.  Its normalizer equality is automatic
for the connected base $\mathbf G$:
\begin{equation}
 \N_L(e_s^L)G=G=\N_G(e_s^G).
 \label{br-eq-L2}
\end{equation}

Finally \cite[Corollary 1.6]{RuhDerived} identifies
\begin{equation}
 \N_L(Q,c_Q)/\C_L(Q)
   \simeq\N_G(Q,b_Q)/\C_G(Q).
 \label{br-eq-L3}
\end{equation}
The centralizer variety has its natural action of the group
$\{(x,y):x\C_G(Q)=y^{-1}\C_G(Q)\}$.
\cite[Corollary 2.8]{RuhDerived} identifies its induction with the local normalizer
variety.  \cite[Lemma 1.11]{RuhDerived} applies to the one-degree centralizer Morita
bimodule and its orbit traces; no prime-to-$\ell$ order of the
quotient in \eqref{br-eq-L3} is required in this one-degree case.  This proves
the asserted local normalizer Morita step.
\end{proof}

\begin{theorem}[Upper bimodules under the $H_F$ hypothesis]
\label{br-thm:HFupper}
Put $d=\dim Y_{\mathbf U}^{\mathbf G}$.  Under the preceding
hypotheses the characteristic-zero BR bimodule
\[
 M=H_c^d(Y_{\mathbf U}^{\mathbf G},K)e_s^L
\]
extends to
\[
 \mathscr D=(G\times L^{\opp})\Delta(\widetilde L A).
\]
Its induced bimodule is a Morita equivalence between
$K(\widetilde G\rtimes A)e_s^G$ and
$K(\widetilde L\rtimes A)e_s^L$.  It yields compatible restriction
and induction correspondences, hence preserves ordinary Clifford
fibres, their multiplicities, and extendibility at each actual
subgroup of these upper groups.

If $b,c$ are corresponding ordinary blocks, $D\le L$ is their
common defect group, and $Q$ is characteristic in $D$, write
$B_Q,C_Q$ for their normalizer blocks.  Put
\[
 X=\N_{\widetilde G\rtimes A}(Q),\quad
 Y=\N_{\widetilde L\rtimes A}(Q),\quad
 B'_Q=\operatorname{Tr}_{X_{B_Q}}^X(B_Q),\quad
 C'_Q=\operatorname{Tr}_{Y_{C_Q}}^Y(C_Q).
\]
The ordinary local BR bimodule extends to
\[
 (\N_G(Q)\times\N_L(Q)^{\opp})\Delta(Y_{C_Q}).
\]
Induction of that extension gives a Morita equivalence between
$KX B'_Q$ and $KY C'_Q$, with the same Clifford compatibility.
No assertion about an integral $\Delta A$-action is made when
$\ell$ divides the order of a diagram word.
\end{theorem}

\begin{proof}
The hypothesis $H_F(s)\le\mathbf L^*$ is exactly the hypothesis
of primary \cite[Theorem 2.28]{RuhDerived}.  Therefore the integral complex
\begin{equation}
 C=G\Gamma_c(Y_{\mathbf U}^{\mathbf G},\mathcal O)^{\rm red}e_s^L
                                                               \label{br-eq-1}
\end{equation}
is a splendid Rickard equivalence, its cohomology is in degree $d$,
and $H^d(C)$ is a Morita bimodule.  After extension of scalars this
proves the required base Morita statement for $M$.  Full algebraic
containment $\C_{\mathbf G^*}(s)\le\mathbf L^*$ has not been used.

Choose the reduced representative with its actual diagonal action by
\ref{br-repair-lem:diagonal} and \ref{br-repair-lem:reduced}.
These reductions retain all individual central scalar sectors.

We describe precisely the upper action.  In the restriction-of-scalars
construction use the $r$-fold product and the cyclic permutation
$\tau$, with Frobenius $\tau F_0$.  Projection onto the first
coordinate identifies its fixed points with $G$, and $\tau$ with
$F_0^{-1}$ on $G$.  The product parabolic with radical
$\mathbf U^r$ is $\tau$-stable.  The diagonal $\tau$-action on its
cohomology therefore satisfies $\tau^r=1$ literally.
Lemma~\ref{br-repair-lem:period} proves that the finite action of
$F_0$ has order exactly $r$, so this transport introduces no
collapsed permutation-kernel word.  Primary
\cite[Lemma 3.1]{RuhDerived} compares its cohomology to the original parabolic while
preserving the diagonal action of the enlarged Levi.  This is the
construction of \cite[Proposition 5.7]{RuhDerived}: it gives $M$ an action of
\begin{equation}
 \mathscr D_0=(G\times L^{\opp})
                       \Delta(\widetilde L\langle F_0\rangle)
                                                               \label{br-eq-2}
\end{equation}
for which conjugation by $(\sigma,\sigma^{-1})$ preserves its
isomorphism class.  The assumptions for this construction are
$\C^\circ_{\mathbf G^*}(s)\le\mathbf L^*$ and stability of
$\mathbf L,e_s^L$ under the actual commuting morphisms.  They hold
here.  The construction does not require all components of the
algebraic centralizer to belong to the Levi.

The quotient $\mathscr D/\mathscr D_0$ is cyclic, being a quotient
of $A/\langle F_0\rangle$ generated by the image of $\sigma$.
It has invertible order in $K$.  Apply Lemma~\ref{br-repair-lem:cyclic} to the actual finite diagonal
groups. It extends \eqref{br-eq-2} to
$\mathscr D$.  This extends the representation of the finite group
with its existing relations; no separately imposed order for an
intertwining operator is substituted.  Marcus' \cite[Theorem 1.7]{RuhDerived} applied
to this one-degree Morita bimodule gives the upper Morita equivalence.
Its Mackey restriction calculation is
\begin{equation}
 \Res_G^{\widetilde G\rtimes A}
      (\widetilde M\otimes_{K(\widetilde L\rtimes A)} V)
 \simeq M\otimes_{KL}
             \Res_L^{\widetilde L\rtimes A}V.             \label{br-eq-3}
\end{equation}
Adjunction gives the induction identity.  Restrict the diagonal
action to any actual intermediate subgroup containing the base group
and apply the same
identity.  A base irreducible has an extension exactly when its
restriction fibre has coefficient one; \eqref{br-eq-3} proves the assertion
about Clifford multiplicities and extendibility.  Equivalently,
this is \cite[Remark 1.8]{RuhDerived}(b), whose proof is Clifford theory for the
actual induced bimodule.

For the local statement first use Lemma~\ref{br-lem:localHF} on
\eqref{br-eq-1} and the corresponding Brauer pairs.  Its almost-superregular
and concentration checks give the centralizer Morita bimodule;
\cite[Corollary 1.6]{RuhDerived} and \cite[Lemma 1.11]{RuhDerived} then give the normalizer Morita
bimodule, namely
\begin{equation}
 M_Q=H_c^{d_Q}
       (Y_{\C_{\mathbf U}(Q)}^{\N_{\mathbf G}(Q)},K)C_Q.
                                                               \label{br-eq-4}
\end{equation}
The equality \eqref{br-eq-L2} and the local almost-superregular containment
verify the hypotheses inherited by \cite[Theorem 3.10]{RuhDerived} from Section~3.3;
the nonconnected local group is handled by that theorem's proof.
This uses the splendid base equivalence given by $H_F(s)$ and
does not require a splendid upper equivalence.

Primary \cite[Proposition 5.10]{RuhDerived}, whose construction uses the same
restriction of scalars, equips \eqref{br-eq-4} with the action of
\begin{equation}
 (\N_G(Q)\times\N_L(Q)^{\opp})
   \Delta(Y_0),\qquad
 Y_0=\N_{\widetilde L\langle F_0\rangle}(Q,C_Q).
                                                               \label{br-eq-5}
\end{equation}
Here $Y_0\lhd Y_{C_Q}$ and $Y_{C_Q}/Y_0$ is cyclic.  To check
invariance with its exact returning word, choose a generator
$x\phi_0$ of that quotient, where $x\in\widetilde L$ and
$\phi_0$ is an actual power-word in $F_0,\sigma$.  In the product
realization put
\[
 \bar x=(x,F_0^{r-1}(x),\ldots,F_0(x)),\qquad
 \bar\phi=\operatorname{Int}(\bar x)
                         (\phi_0\times\cdots\times\phi_0).
\]
The element $\bar x$ is $\tau F_0$-fixed.  Thus $\bar\phi$
commutes with $\tau F_0$ and preserves the enlarged Levi
$\widetilde{\mathbf L}^{\,r}\langle\tau\rangle$.
The chosen word normalizes $(Q,C_Q)$ by its definition.
\cite[Lemma 2.23]{RuhDerived} and \cite[Theorem 5.2]{RuhDerived} consequently compare the two local
parabolics as modules with the full action \eqref{br-eq-5}.  This proves
invariance under the literal generator $x\phi_0$, including its
inner factor, rather than only invariance as a base bimodule.
Apply the cyclic extension lemma over $K$ to obtain the asserted
local diagonal action.

Lemma~\ref{br-repair-lem:returning} gives the exact returning normalizer equation
\begin{equation}
 \N_{\widetilde G\rtimes A}(Q,B_Q)
       =\N_G(Q)\,\N_{\widetilde L\rtimes A}(Q,C_Q).
                                                               \label{br-eq-6}
\end{equation}
It is also the normalizer equation in the proof of local
\cite[Theorem 5.11]{RuhDerived}, obtained from \cite[Lemma 1.19]{RuhDerived} and the corresponding
Brauer categories.  Blocks outside the indicated inertia orbit
have zero bimodule corner.  Apply \cite[Lemma 1.11]{RuhDerived} to the one-degree
bimodule \eqref{br-eq-4}, then Fong--Reynolds to its orbit traces.  This gives
the equivalence on $B'_Q,C'_Q$.  The same Mackey calculation as
\eqref{br-eq-3}, locally, gives all stated restriction, induction and
extension comparisons.
\end{proof}

\begin{lemma}[Regular restriction and returning block orbits]
\label{br-lem:returning}
Suppose $\mathcal A$ is a group of actual morphisms preserving
$\mathbf L$ and $e_s^L$.  It need not be a commuting group.
Let $R,\widetilde R$ be the base and regular BR character maps,
with their cohomological signs removed.  Then
\begin{equation}
 \Res_G^{\widetilde G}\widetilde R(\widetilde\theta)
       =R(\Res_L^{\widetilde L}\widetilde\theta).         \label{br-eq-7}
\end{equation}
For corresponding ordinary blocks $b,c$ and every $a\in\mathcal A$,
\begin{equation}
 b^a\in b^{\widetilde G}
          \quad\Longleftrightarrow\quad
 c^a\in c^{\widetilde L}.                                \label{br-eq-8}
\end{equation}
The same assertions hold for their normalizer maps at $Q$, on the
corresponding block families.  Consequently the fixed regular fibre
over $c$ has the precise returning group
$\mathcal A_C=\{a:c^a\in c^{\widetilde L}\}$.
\end{lemma}
\begin{proof}
The complex \eqref{br-eq-1} has its geometric diagonal $\widetilde L$-action.
Inducing that action to $\widetilde G\times\widetilde L^{\opp}$
gives the regular Deligne--Lusztig complex.  There is one double
coset in the Mackey restriction to $G\times\widetilde L^{\opp}$;
the result is $C\otimes_{\mathcal O L}\mathcal O\widetilde L$.
Taking characteristic-zero cohomology and tensoring proves \eqref{br-eq-7}.
Its coefficients are positive because both cohomologies are in
their BR Morita degree.  The constituents below a regular
irreducible form one $\widetilde L$-orbit, and their images form
the corresponding $\widetilde G$-orbit.  Each constituent belongs
to exactly one ordinary block, and the base Morita equivalence is
injective on blocks.  Hence \eqref{br-eq-7} identifies the block orbits in both
directions.  Ordinary equivariance under $a$ follows from
\cite[Lemma 2.23]{RuhDerived} and parabolic independence; it concerns the simultaneous
family, so does not assume that $c$ itself is $a$-fixed.  This proves
\eqref{br-eq-8}.  For the local calculation use \cite[Proposition 1.12]{RuhDerived} and the
induced local complex, with the Brauer--induction Mackey identity
of \cite[Remark 1.14]{RuhDerived} and \cite[Lemma 1.20]{RuhDerived}.  Finally $\mathcal A_C$ is the
stabilizer of a $\widetilde L$-orbit of blocks, so is a subgroup.
\end{proof}

\begin{proposition}[Integral corners at regular intermediate groups]
\label{br-prop:integral}
Assume ordinary type $D$, odd $\ell$, and $H_F(s)\le\mathbf L^*$.
Let $G\le J\le\widetilde G$ and $J_L=J\cap\widetilde L$.
Let $c$ be a $J_L$-stable ordinary block and $b$ its BR correspondent.
The actual integral diagonal complex
\begin{equation}
 C_J=\Ind_{(G\times L^{\opp})\Delta J_L}^{J\times J_L^{\opp}}(Cc)
                                                               \label{br-eq-9}
\end{equation}
is a splendid Rickard equivalence on $\mathcal O Jb$ and
$\mathcal O J_Lc$, with cohomology in the BR degree and a Morita
bimodule there.  Its local integral complex is the lifted local
Deligne--Lusztig complex whose reduction is the normalizer induction
of $\Br_{\Delta Q}(C_J)$, truncated to the corresponding local
block corners.  Its cohomology gives the local Morita map.  If
$\hat\theta,\hat\zeta$ are corresponding source global/local
Clifford correspondents and satisfy
\begin{equation}
             \bl(\hat\zeta)^{J_L}=\bl(\hat\theta),       \label{br-eq-10}
\end{equation}
then their ambient images satisfy
\begin{equation}
             \bl(R_{J,\mathrm{loc}}\hat\zeta)^J
                       =\bl(R_J\hat\theta).              \label{br-eq-11}
\end{equation}
All constructions in this proposition use $\Delta\widetilde L$;
they do not use an integral extension to $\Delta\mathcal A$.
\end{proposition}
\begin{proof}
Equation \eqref{br-eq-7} makes $b$ $J$-stable, since $J=GJ_L$ and $c$ is
$J_L$-stable.  The diagonal action in \eqref{br-eq-9} is the actual geometric
one.  Its cohomology is the induction of $H^d(C)c$, hence is
concentrated in degree $d$.  Marcus' one-degree theorem gives a
Morita equivalence for that cohomology, without a restriction on
$[J_L:L]$.

For the complex itself use the regular-group integral realization:
\begin{equation}
 \Ind_{(G\times L^{\opp})\Delta\widetilde L}
          ^{\widetilde G\times\widetilde L^{\opp}} C
   \simeq G\Gamma_c(Y_{\mathbf U}^{\widetilde{\mathbf G}},
                     \mathcal O)e_s^L.                    \label{br-eq-12}
\end{equation}
We now establish that \eqref{br-eq-12} is splendid Rickard, sector by sector.
Let
$\pi:\widetilde{\mathbf G}^*\twoheadrightarrow\mathbf G^*$
be the regular dual morphism and let $\mathcal T$ be a set of
representatives of the rational conjugacy classes of
semisimple $\ell'$-lifts $\widetilde t$ of $s$.
Such lifts exist: the kernel of $\pi$ is a connected central torus,
so Lang's theorem gives a rational lift, and its $\ell'$-part
still maps to $s$.  The lifted Levi satisfies
$\widetilde{\mathbf L}^*=\pi^{-1}(\mathbf L^*)$.
The derived subgroup of $\widetilde{\mathbf G}^*$ is simply
connected, since $\Z(\widetilde{\mathbf G})$ is connected.
Its full semisimple centralizer is therefore connected.  Its
image under $\pi$ is a connected subgroup of
$\C_{\mathbf G^*}(s)$, whence
\begin{equation}
 \C_{\widetilde{\mathbf G}^*}(\widetilde t)
  \subseteq\pi^{-1}(\C^\circ_{\mathbf G^*}(s))
  \subseteq\widetilde{\mathbf L}^*.
                                                               \label{br-eq-12a}
\end{equation}
Thus the literal full-centralizer hypothesis holds on each
regular lift sector, even if it fails in the ordinary group.
\cite[Theorem 2.28]{RuhDerived} applied in $\widetilde{\mathbf G}$ to
$\widetilde t$ gives the splendid complex
\[
 \widetilde C_{\widetilde t}
  =G\Gamma_c(Y_{\mathbf U}^{\widetilde{\mathbf G}},
                  \mathcal O)^{\rm red}e_{\widetilde t}^{\widetilde L}
\]
between $\mathcal O\widetilde G e_{\widetilde t}^{\widetilde G}$
and $\mathcal O\widetilde L e_{\widetilde t}^{\widetilde L}$.
This is the specialization of Bonnaf\'e--Dat--Rouquier
\cite[Theorem 7.7]{BDR17} with no extra right normalizer.

Their \cite[Lemma 7.4]{BDR17} supplies the separate idempotent calculation.
The normalizer $\mathbf N$ used there has $\mathbf N^F=L$ under
$H_F(s)\le\mathbf L^*$, by the definition in Section~2.10 of
Ruhstorfer.  Hence the lemma's $\mathbf N^F/L$ sum has one term,
and in the regular group algebras
\begin{equation}
 e_s^G=\sum_{\widetilde t\in\mathcal T}
                       e_{\widetilde t}^{\widetilde G},\qquad
 e_s^L=\sum_{\widetilde t\in\mathcal T}
                       e_{\widetilde t}^{\widetilde L}.
                                                               \label{br-eq-12b}
\end{equation}
The two families in \eqref{br-eq-12b} are orthogonal on their respective
sides.  There is consequently no repeated sector or unmatched
sector in this direct sum.  Summing the individual equivalences
$\widetilde C_{\widetilde t}$ proves that the right side of
\eqref{br-eq-12}, with its reduced representative, is a splendid Rickard
equivalence.  \cite[Lemma 7.4]{BDR17} alone would not prove that assertion.
One must retain orbit corners if $c$ is moved by $\widetilde L$.
Put $V=\widetilde L_c$ and $U=GV=\widetilde G_b$, the last
equality following from \eqref{br-eq-7}.  Fong--Reynolds cornering of \eqref{br-eq-12}
at the $\widetilde L$-orbit of $c$ and $\widetilde G$-orbit of
$b$ yields precisely $\Ind_{(G\times L^{\opp})\Delta V}
^{U\times V^{\opp}}(Cc)$.  There are no additional orbit
corners in the homotopy category.  For completeness, let
$X=b_iCc_j$ be an unmatched base block corner, $i\ne j$,
where matching is defined by $H^d(C)$.
Its cohomology vanishes, but that alone does not make a bimodule
complex contractible.  The regular-series endomorphism calculation
of \cite[Proposition 3.6]{RuhDerived}, proved by the concentration argument in
Step~1 of Bonnaf\'e--Dat--Rouquier \cite[Theorem 7.6]{BDR17}, gives
\begin{equation}
 (kX)^\vee\otimes_{kG}kX
  \simeq\operatorname{End}^{\bullet}_{kG}(kX)
  \simeq\operatorname{End}_{kG}(H^d(kX))=0
                                                               \label{br-eq-12c}
\end{equation}
in the homotopy category.  The split evaluation used in the
proof of \cite[Corollary 3.8]{RuhDerived} makes $kX$ a direct summand of
$kX\otimes_{kL}(kX)^\vee\otimes_{kG}kX$, so $kX\simeq0$.
This vanishing lifts to $\mathcal O$: homomorphisms between
permutation-lattice summands reduce surjectively, so a contracting
homotopy lifts.  Its contraction equation differs from the
identity by a chain endomorphism in the maximal ideal; correcting
by its inverse gives an integral contraction.  This proves
$X\simeq0$ and is the unmatched-corner argument of
\cite[Corollary 3.8]{RuhDerived}, rather than merely the zero-corner statement for
$H^d(C)$.
If diagonal companions permute the unmatched corners, perform this
removal on their full stable orbit. After factoring only the trivial
diagonal kernel of Lemma~\ref{br-repair-lem:diagonal}, average the
contraction over the remaining two-power diagonal quotient as in
Lemma~\ref{br-repair-lem:reduced}. This is an actual equivariant
homotopy removal and retains every local Brauer construction.

The diagonal Mackey calculation can now discard these contractible
corners.  Fong--Reynolds cornering of \eqref{br-eq-12} therefore supplies a
Rickard equivalence on
$\mathcal O Ub,\mathcal O Vc$.
In this type-$D$ application $L\Z(\widetilde G)\le V$ and
$G\Z(\widetilde G)\le U$, because inner and central actions fix
ordinary blocks.  Thus both orbit indices are two-primary.
In particular these corner induction and restriction bimodules
have prime-to-$\ell$ orbit index and preserve the
$\ell$-permutation terms of \eqref{br-eq-12}.

Since $\widetilde G/G$ is abelian, $J\lhd U$ and $J_L\lhd V$.
The complex \eqref{br-eq-9} extends to
$(J\times J_L^{\opp})\Delta V$, and its induction to
$U\times V^{\opp}$ is the preceding regular orbit complex.
Its cohomology has already been shown to be a Morita bimodule.
The descent argument of \cite[Lemma 1.9]{RuhDerived} now proves the Rickard assertion
for \eqref{br-eq-9}.  Splendour descends in the same geometric realization:
Mackey restriction makes \eqref{br-eq-9} a direct summand of the restriction
of the orbit complex, so its reduced terms are $\ell$-permutation.
Their diagonal relative projectivity is retained by the induced
diagonal construction.  More explicitly in ordinary type $D$,
$\widetilde G/G\Z(\widetilde G)$ is two-primary.  Every odd
$\ell$-part of $J/G$ is represented by central scalars, which act
trivially diagonally on $C$.  Thus enlarging a diagonal vertex
from $L$ at that odd part enlarges it inside $\Delta J_L$; the
remaining index is prime to $\ell$.  The vertices required for
splendour are therefore diagonal vertices in $J_L$, not vertices
coming from an upper diagram group.

Apply \cite[Proposition 1.12]{RuhDerived} to \eqref{br-eq-9}.  Its local Brauer complex gives a
derived equivalence on the normalizer corners.  The integral lift
is obtained from $G\Gamma_c(Y_{\C_{\mathbf U}(Q)}^{\C_{\mathbf G}(Q)},
\mathcal O)$ with the same diagonal induction.  Its reduction is
the indicated Brauer complex by \cite[Remark 1.14]{RuhDerived} and \cite[Lemma 1.20]{RuhDerived}.
Lemma~\ref{br-lem:localHF} gives concentration in the local BR
degree and the centralizer Morita bimodule: local regularity is
the input of Bonnaf\'e--Dat--Rouquier \cite[Proposition 4.11]{BDR17}, and
concentration follows from Bonnaf\'e--Rouquier \cite[Theorem 11.7]{BR03}.
\cite[Corollary 1.6]{RuhDerived} identifies the inertia quotients; \cite[Lemma 1.11]{RuhDerived},
applied to that one-degree cohomology, gives the normalizer
Morita equivalence.  This verifies the local lift rather than
deducing it from a characteristic-zero extension module.

The same induction identity \eqref{br-eq-7} identifies the local lift of a
regular character with its actual Clifford correspondent.  Finally
\cite[Remark 1.21]{RuhDerived} applies to \eqref{br-eq-9} and its Brauer complex: it identifies
the Harris--Kn\"orr correspondences on their covering block
corners.  It carries \eqref{br-eq-10} to \eqref{br-eq-11}.  This use is at the same
integral complex and the same corner; a comparison of central
characters alone would not establish the equation.
\end{proof}

\begin{lemma}[Component identity in the noncyclic split tests]
\label{br-lem:split-test-component-identity}
For an untwisted ordinary $D_n$ group, a noncyclic companion
image modulo inner and diagonal automorphisms has the following
component property. At $n\ge5$ its field exponent $f$ is even,
and $F$ fixes every element of $A(s)$. In native split $D_4$,
$F$ fixes every element of $A(s)$ for every $f$.
Consequently $H_F(s)=\C_{\mathbf G^*}(s)$, and the minimal
$H_F$ Levi satisfies
$\C_{\mathbf L^*}(s)=\C_{\mathbf G^*}(s)$ and
$A_{\mathbf L^*}(s)=A_{\mathbf G^*}(s)$ literally.
In the stable-Levi construction of primary
\cite[Lemma~4.6]{RuhDerived}, the map on $H^1(F^*,A)$ is therefore
an actual equivariant identity; no general norm or fixed-component
cardinality assertion from its Lemma~4.4 is needed.
\end{lemma}
\begin{proof}
Lift $s$ to the simply connected central cover of $\mathbf G^*$.
The commutator with a lift of an element centralizing $s$ gives
an $F$-equivariant injection $A(s)\hookrightarrow Z(\Spin_{2n})$;
its kernel is the connected centralizer, since semisimple
centralizers in the simply connected cover are connected.
The untwisted field action on this center is the $q$th-power
map. On algebraic points the center is trivial at $p=2$, is
$C_2\times C_2$ for even $n$ and odd $p$, and is $C_4$ for
odd $n$ and odd $p$. For $n\ge5$ the companion image is a
subgroup of $C_2\times C_f$; if $f$ is odd this product is
cyclic. Thus a noncyclic image forces even $f$, so
$q=p^f\equiv1\pmod4$ at odd $p$. This proves that $F$ fixes
$A(s)$. The native $D_4$ center has exponent two, proving
its assertion too. Lang on the connected centralizer then
makes every component occur in the rational centralizer.
Hence $H_F(s)$ is the full centralizer, which lies in the
minimal Levi, and the two component groups coincide.

For the actual stable-Levi choice, let $F_0^r=F$ be the
positive pure-field root used in the split test. The
$F_0^*$-stable geometric class of $s$ has an $F_0^*$-fixed
representative $t$ by Lang. The unique minimal full-centralizer
Levi at $t$ is $F_0^*$-stable and has exactly the same
centralizer and component group as the ambient group.
The map between its $F^*$-rational classes and the ambient
ones is therefore the identity on $H^1(F^*,A(t))$ under
primary \cite[Lemma~4.3]{RuhDerived}, and is $F_0^*$-equivariant
by the explicit cocycle formula of its Corollary~4.5.
The prescribed ambient $F_0^*$-stable rational class consequently
has an $F_0^*$-stable rational class in that Levi. This retains
the prescribed rational parameter; it does not require the new
representative itself to be $F_0^*$-fixed. Primary
\cite[Remark~4.7]{RuhDerived} supplies the corresponding stable primal
Levi. Thus its Lemma~4.6 is valid in these actual test domains
by a literal component identity, independent of the general
norm argument.
\end{proof}

\paragraph{Use in the proper-Levi transfer.}
For a cyclic returning companion image, including ordinary twisted
type with every field exponent $f$, take $F_0=F$ and $r=1$ in
Theorem~\ref{br-thm:HFupper}. Let $\phi$ be the actual cyclic
field--graph generator stabilizing $e_s^G$. The unique minimal
$H_F(s)$ Levi has a $\phi$-stable rational conjugacy class.
Rational Levi duality restores its primal Levi by an element of
$G$; the actual relative-Weyl duality then restores $e_s^L$ by
an element of $\N_G(\mathbf L)$. Thus there is $y\in G$ such
that $\sigma=\operatorname{Int}(y)\phi$ preserves $\mathbf L$
and $e_s^L$, exactly the correction in the proof of
\cite[Proposition~4.8]{RuhDerived} with $F_0=F$. It commutes with
$F$ because $y\in\mathbf G^F$. No smaller field-root realization
of $\phi$ is asserted.

Here the restriction-of-scalars product has one factor and
$\tau=1$. Primary \cite[Lemma~5.1]{RuhDerived}, from
\cite[Lemmas~3.1 and~2.23]{RuhDerived}, proves invariance of the
existing full $\Delta\widetilde L$ bimodule under this bijective
morphism $\sigma$. Primary \cite[Theorem~5.2]{RuhDerived} proves the
same local invariance, including
$\Delta\N_{\widetilde L}(Q,C_Q)$, under each actual returning
word $x\sigma^j$. Lemma~\ref{br-repair-lem:cyclic} therefore
extends these modules over their actual finite cyclic quotients.
Its intertwiner power is the prescribed base-group power of
that word. In twisted type the raw relation
$F_p^f=\gamma$ and the corrected inner power are retained;
the actual corrected companion image and its scalar kernels
are used throughout.

For noncyclic companion images, Lemma~\ref{br-lem:split-test-component-identity}
verifies the component and rational-class hypotheses of the stable-Levi
construction. Use Theorem~\ref{br-thm:HFupper} on its actual commuting tests.
In split $D_4$ these are the corrected commuting Sylow-two and
Sylow-three tests, including their inner corrections.  At $\ell=3$ the latter test is
over $K$.  A simultaneous full source character-triple family must
still supply the source ordinary maps, their regular fibres, all
quotient-linear twists and equation \eqref{br-eq-10}.  These are not conclusions
of the upper-module theorem.  Lemma~\ref{br-lem:returning} identifies
its returning fibre with the ambient returning block orbit.
Proposition~\ref{br-prop:integral}, independently, supplies the regular
inertia block corner.  The finite all-intermediate block theorem
then applies to the actual full upper inertia.
\endgroup

\subsection{The strictly quasi-isolated core of the rational minimal Levi}
\label{construction-minimal-HF-core}

The transfer of Theorem~\ref{br-thm:HFupper} uses $H_F(s)$.
Its minimal Levi is determined by the rational component image.
An element is strictly quasi-isolated when $H_F(s)$ is contained
in no proper Levi.  This implies usual quasi-isolation, which asks
the same question for the full algebraic centralizer.  The converse
is not needed here.

\begin{lemma}\label{lem:minimal-HF-strict-core}
Let $\mathbf G$ be simply connected of ordinary type $D_n$,
$n\ge5$, and let $s\in\mathbf G^{*F^*}$ be semisimple.
Let $\mathbf L^*$ be the smallest Levi containing
\[
 H_F(s)=\C^\circ_{\mathbf G^*}(s)
                         \C_{\mathbf G^{*F^*}}(s).
\]
Suppose $\mathbf L^*<\mathbf G^*$ and let $\mathbf L$ be
its dual Levi.  If the derived group of $\mathbf L$ has a
non-toral zero-weight orthogonal factor $\mathbf K$, then
the canonical label on $\mathbf K^F$ covered by the
$s$-series of $\mathbf L^F$ is strictly quasi-isolated
in its actual dual $\mathbf K^*$.  The natural rank $r$
of this core satisfies $r<n$.  Its Frobenius is ordinary
$D_r$ or ${}^2D_r$, including the exchanged $A_1$ factors
when $r=2$.
\end{lemma}
\begin{proof}
First, the smallest Levi in the statement is well defined.
Write $\mathbf C=\C_{\mathbf G^*}(s)$ and let
$A_F$ be the image of $\mathbf C^{F^*}$ in
$\mathbf C/\mathbf C^\circ$.  Since $\mathbf C^\circ$
contains a maximal torus of $\mathbf G^*$,
\[
 \mathbf S_F=
    \bigl(\Z^\circ(\mathbf C^\circ)^{A_F}\bigr)^\circ
       =\C_{\mathbf G^*}(H_F(s))^\circ
\]
is a torus.  Its centralizer is a Levi containing $H_F(s)$.
If a Levi $\mathbf M^*$ contains $H_F(s)$, then
$\Z^\circ(\mathbf M^*)\le\mathbf S_F$; consequently
\[
 \C_{\mathbf G^*}(\mathbf S_F)
       \le\C_{\mathbf G^*}(\Z^\circ(\mathbf M^*))
       =\mathbf M^*.
\]
Thus $\mathbf L^*=\C_{\mathbf G^*}(\mathbf S_F)$ is
the unique smallest Levi.  All groups in its definition
are $F^*$-stable, so it is rational.

The derived group of the simply connected Levi
$\mathbf L$ is simply connected.  The inclusion
$[\mathbf L,\mathbf L]\hookrightarrow\mathbf L$
induces an $F^*$-equivariant dual morphism with central
kernel
\[
 \pi:\mathbf L^*\longrightarrow
                         [\mathbf L,\mathbf L]^*.
\]
Let $\bar s=\pi(s)$ and let $s_K$ be its projection to
the $F^*$-stable dual orthogonal factor $\mathbf K^*$.
Restriction of the canonical rational series to
$[\mathbf L,\mathbf L]^F$ has label $\bar s$ and
restriction to $\mathbf K^F$ has label $s_K$;
this is the central dual morphism used in
\cite[Lemma 3.7 and its proof]{Ruh20}.
No choice of an independent label on a geometric
orthogonal coordinate is involved.

Suppose $s_K$ were not strictly quasi-isolated. Put
\[
 \mathbf C_K=\C_{\mathbf K^*}(s_K),\qquad
 A_{K,F}=\operatorname{im}\bigl(
      \mathbf C_K^{F^*}\longrightarrow
                     \mathbf C_K/\mathbf C_K^\circ\bigr),
 \qquad
 \mathbf S_K=
       \bigl(\Z^\circ(\mathbf C_K^\circ)^{A_{K,F}}\bigr)^\circ.
\]
The preceding minimal-Levi argument, now in $\mathbf K^*$,
shows that $\mathbf S_K$ is an $F^*$-stable torus of
positive dimension.  It is centralized by
$\mathbf C_K^\circ\mathbf C_K^{F^*}$.
The component group here is the rational component
image $A_{K,F}$.  Replacing it by the full geometric
component group would test only usual quasi-isolation.

There is an $F^*$-stable semisimple core
$\mathbf J\le[\mathbf L^*,\mathbf L^*]$ such that
the restriction of $\pi$ followed by the core projection
is a finite central isogeny
$f:\mathbf J\to\mathbf K^*$.
Indeed the central dual morphism is an isogeny on
derived groups, and its factor decomposition matches
the unique zero-weight orthogonal ideal and the
remaining type-$A$ ideals.  This statement includes
the rank-two exchanged ideals as one $F^*$-stable
orthogonal core.  Define
\[
          \widehat{\mathbf S}_K=f^{-1}(\mathbf S_K)^\circ.
\]
It is an $F^*$-stable torus, maps onto $\mathbf S_K$
with finite kernel, and has positive dimension.

Every element of $H_F(s)$ belongs to $\mathbf L^*$
and normalizes its derived core $\mathbf J$.
The image of $\C^\circ_{\mathbf G^*}(s)$ in
$\mathbf K^*$ belongs to $\mathbf C_K^\circ$, because
the image is connected.  The image of an actual
element of $\C_{\mathbf G^{*F^*}}(s)$ belongs to
$\mathbf C_K^{F^*}$, because the morphisms are
$F^*$-equivariant.  In particular this assertion
retains every coupled rational component arising
from the determinant packets and their finite
central identification.  Both images centralize
$\mathbf S_K$.
For $h\in H_F(s)$ and
$x\in\widehat{\mathbf S}_K$, the commutator
$hxh^{-1}x^{-1}$ therefore belongs to $\ker f$.
It varies morphically with $x$ on a connected torus
and has values in a finite group.  Its value at the
identity is one, so it is identically one.
Hence $H_F(s)$ centralizes
$\widehat{\mathbf S}_K$ itself.

Now form the larger torus
\[
       \mathbf T=\Z^\circ(\mathbf L^*)
                               \widehat{\mathbf S}_K.
\]
It is $F^*$-stable and centralized by $H_F(s)$.
The intersection of its two factors is finite:
the first is central in $\mathbf L^*$ and the second
lies in the semisimple core, whose center is finite.
Since $\widehat{\mathbf S}_K$ has positive dimension,
it is not central in $\mathbf J$.  Thus
\[
 \C_{\mathbf G^*}(\mathbf T)
    =\C_{\mathbf L^*}(\widehat{\mathbf S}_K)
          <\mathbf L^*.
\]
This is a proper rational Levi containing $H_F(s)$,
contradicting minimality.  The inclusion of
$\Z^\circ(\mathbf L^*)$ in $\mathbf T$ is what forces
the smaller centralizer to lie inside the chosen
Levi. Thus the minimality hypothesis for $H_F(s)$
implies strict quasi-isolation of $s_K$.

Finally, a proper ordinary vector Levi has the
natural decomposition
\[
 U\perp\mathop{\perp}\limits_i(V_i\oplus V_i^*),\qquad
                         \dim U=2r<2n.
\]
There is at least one positive-weight packet.
The unique orthogonal core is defined on $U$,
and its defining Frobenius is the restriction of
the ordinary vector Frobenius.  It has the stated
ordinary rational forms and rank $r<n$.
When $r\ge4$, the nineteen usual quasi-isolated
rational templates may therefore be used for this
strict label as a subset of their domain.  Ranks
two and three use their literal lower-rank source
classifications.
\end{proof}

\subsection{Intrinsic coprime central covers of native rank-four Levis}
\label{construction-d4-intrinsic-coprime-cover}
\label{construction-d4-coprime-cover}

The intrinsic $A_2$ product cover has kernel $\mu_3$.
Descent of its full block relation at $\ell\ge5$ follows
from the integral block-corner calculation below. The
$A_2$ row at $\ell=3$ requires its separate derived-subgroup
construction.

\begin{lemma}\label{lem:coprime-kernel-block-corners}
Let $K\lhd U$ be an abelian $\ell'$-subgroup and put
$\bar U=U/K$.  For every intermediate subgroup $V$ containing
$K$, the blocks of $V$ acting trivially on $K$ identify with
the blocks of $V/K$.  These identifications preserve defect
groups, Brauer pairs, heights, and every defined block-induction
equation between such intermediate groups.
Suppose additionally that $P\lhd U$ is a product
$P_0\times\prod_{i=1}^tP_i$, where $P_0$ is a torus factor
and the $P_i$ are nonabelian derived factors; $K\le Z(P)$
intersects each factor trivially.  Suppose the actual upper
action preserves $P_0$ and permutes the derived factors.
Then
\[
       \C_{U/K}(P/K)=\C_U(P)K/K.
\]
Consequently a full block character-triple relation on these
groups, whose associated projective representations are the
identity on $K$, descends with its complete centralizer
scalar clause and all intermediate block equations.
\end{lemma}
\begin{proof}
For $K\le V\le U$, the central idempotent
\[
 e_K=|K|^{-1}\sum_{k\in K}k
\]
is defined over $\mathcal O$, and the quotient homomorphism
induces
\begin{equation}\label{eq:coprime-kernel-integral-corner}
       \mathcal OVe_K\simeq\mathcal O(V/K),
                       \qquad ve_K\longmapsto vK.
\end{equation}
This proves the block and ordinary-character identifications.
For an $\ell$-subgroup $D\le V$, one has
\begin{equation}\label{eq:coprime-kernel-brauer-corner}
 \C_{V/K}(DK/K)=\C_V(D)K/K,\qquad
 \operatorname{Br}_D(e_K)=e_{\C_K(D)}.
\end{equation}
Indeed, if the image of $x\in V$ centralizes $DK/K$, then
$D$ and $D^x$ are complements to $K$ in $KD$.
Coprime complement conjugacy gives $k\in K$ such that
$xk$ normalizes $D$.  It induces identity on $DK/K$;
as $D\cap K=1$, it therefore centralizes $D$ itself.
This proves the first equation.  For the second, Brauer
erases the terms of the averaging sum not centralized by
$D$.  The orbit congruence
$|K|\equiv|\C_K(D)|\pmod\ell$ equates the two
averaging coefficients in $k$.

Equations \eqref{eq:coprime-kernel-integral-corner} and
\eqref{eq:coprime-kernel-brauer-corner} identify each block
corner and its Brauer corner.  The inclusions of centralizer
corners for nested Brauer subpairs commute with the quotient
maps, so maximal Brauer pairs and every subpair correspond.
Defect groups map isomorphically to their images: their
preimages have an $\ell'$ normal kernel and conjugate Sylow
$\ell$ complements.  This also proves that the block-induction
relation, characterized by the corresponding Brauer corners,
commutes with quotient.  Character degrees and the $\ell$-parts
of group and defect orders are unchanged, giving height
preservation.

To prove the additional centralizer statement, suppose
$uK$ centralizes $P/K$.  Distinct derived factor images have
central intersection.  If $u$ carried one derived factor
to a different one, all elements of its nonabelian image
would lie in that central intersection, a contradiction.
Thus $u$ preserves each derived factor.  For $x\in P_i$,
the commutator $uxu^{-1}x^{-1}$ belongs both to $P_i$
and $K$, hence is one.  The same argument works for
the preserved torus factor $P_0$.  Therefore $u$ centralizes
$P$, proving the formula.  Finally projective
representations associated to the original triples have
trivial matrices on $K$.  Their mixed multiplication
identities with the base group make their matrices and
factor sets constant on $K$-cosets.  They descend literally;
the centralizer formula preserves their scalar values,
and the Brauer-corner calculation preserves all their
intermediate block equations.
\end{proof}

\begin{proposition}\label{prop:d4-intrinsic-coprime-cover-input}
Let $\mathbf L$ be a proper ordinary rank-four Levi whose
derived type is $1$, $A_1$, $A_1^3$, or $A_2$, with its
actual rational Frobenius and every actual algebraic companion
stabilizing this Levi.  Let $\mathbf T=Z^\circ(\mathbf L)$.
The intrinsic multiplication map
\[
 \mu:\mathbf P=[\mathbf L,\mathbf L]\times\mathbf T
                      \longrightarrow\mathbf L
\]
has kernel of exponent two in the $A_1$ and $A_1^3$ rows,
and kernel $\mu_3$ in the $A_2$ row.  If this kernel is
prime to $\ell$ on algebraic points, the full factor
block-triple maps give the full local regular-cover map
on $L=\mathbf L^F$, with conditional extension on the
actual companion subgroups and every intermediate block
equation.  In particular this applies to the first three
types at every odd $\ell$, and to $A_2$ at $\ell\ge5$.
The $A_2$ row at three uses its separate derived-subgroup
construction and is not a coprime descent.
\end{proposition}
\begin{proof}
Both displayed algebraic factors embed in $\mathbf L$.
The kernel is their finite central intersection.  The
cocharacter lattice is
\[
 Y=\{(x_1,x_2,x_3,x_4)\in\mathbb Z^4:
                                    \textstyle\sum_i x_i\equiv0\pmod2\}.
\]
For $A_1$, use derived basis $\alpha_1$ and central
basis $(1,1,0,0),(0,0,1,1),(0,0,1,-1)$; their sum
lattice has index two in $Y$.  For $A_1^3$, use
$\alpha_1,\alpha_3,\alpha_4$ and the central vector
$e_1+e_2$; the index is again two.  The relation
\[
 \tfrac12(\alpha_1+\alpha_3+\alpha_4+e_1+e_2)
                                      =e_1+e_3\in Y
\]
shows that its kernel couples all three derived
minus signs with the toral minus sign.  For $A_2$,
use $\alpha_1,\alpha_2$ and central basis
$(1,1,1,1),(1,1,1,-1)$; the index is three.
The quotient lattices are cyclic of the indicated
orders, giving precisely $\mu_2,\mu_2,\mu_3$.
Frobenius and every companion
lift by restriction to the characteristic derived
group and connected center.  Group geometric simple
factors into Frobenius orbits before taking fixed points.
Put $P=\mathbf P^F$, $K_0=(\ker\mu)^F$, and $N=\mu(P)$.
The rational exact sequence is
\[
 1\longrightarrow K_0\longrightarrow P\longrightarrow L
             \longrightarrow H^1(F,\ker\mu)\longrightarrow1.
\]
Thus $N\lhd L$, $N=P/K_0$, and $L/N$ is abelian of
order prime to $\ell$.  This uses the actual Frobenius
action on $\mu_3$, not a constant order-three kernel:
the fixed kernel and the Lang quotient may have order
one.  In characteristic three $\mu_3$ has no nonidentity
algebraic points and both finite groups are trivial.

The finite derived $A_1$ factors have the full
cyclic-defect input of \cite[Theorem 1.1]{KS16}; defect-zero factors
use identity.  At $\ell\ge5$ the $A_2$ factor has
rank-two toral Sylow defect or cyclic defect, since
its relative Weyl group has no $\ell$-part.  The known
maximal-defect input of \cite{CS15} and the
cyclic-defect input of \cite{KS16} give its full
block-triple map.  The torus uses identity.  Apply the
product and wreath statements with the actual upper
action, including a permutation whose order is $\ell$,
as in \cite[Proposition 2.18, Theorem 2.21 and
Theorem 4.6]{Sp18}.  Matching central characters
kill $K_0$ on both tensor representations.
Lemma~\ref{lem:coprime-kernel-block-corners} now descends
the entire block relation to $N$, including upper
centralizer scalars.  The fact that each finite factor
injects in the cover verifies the lemma's intersection
hypothesis.

Choose factor maximal tori containing their defect
bases and the projections of the kernel.  Toral Lang
solutions representing each existing class of
$H^1(F,\ker\mu)$ centralize their product base $Q$.
The additional regular central torus does the same.
Consequently
\[
       L=N\C_L(Q),\qquad
       \widetilde L=N\C_{\widetilde L}(Q).
\]
The coprime index leaves all covering-block defects
inside $N$.  Here the factor defects and their product
are abelian, so $Q$ is the whole defect group.
At the covered-block inertia use the actual block
Frattini identities and the normal-subgroup full
block-triple lift, \cite[Proposition 1.12]{Ruh20}; its
finite hypotheses are those of
Lemma~\ref{result-proper_spin_levi_block_lift-57cd2bea14}.
Fong--Reynolds induction then returns the map to $L$.
The coprime induction indices preserve heights, and
Lemma~\ref{lem:coprime-kernel-block-corners} preserves
every required intermediate block equation.

Use these same associated projective representations
on each regular intermediate group.  Tensoring by a
character of its quotient and taking Clifford induction
commute with the map.  This gives full regular linear
covariance, its two-primary part included.  A genuine
global extension on an actual upper subgroup means
that its multiplier is a coboundary; the identical
local multiplier is that same coboundary.  This is
conditional extension on precisely that subgroup,
including its mixed finite word.  The corresponding
intermediate block equation gives the Clifford block
clause.  These are the local premises of the returning
transfer, with no coprime claim for the $A_2$ kernel
at $\ell=3$.
\end{proof}

\subsection{Characteristic-two sources in an arbitrary proper Levi}\label{construction-qeven_general_levi_source_and_block_audit}
Let $\mathbf G$ be simply connected ordinary type $D_n$,
$n\ge4$, in characteristic two, with ordinary split or order-two
twisted Frobenius $F$, and let $\ell\ne2$ be odd. Let
$\mathbf K=\C_{\mathbf G}(s_0)$ be the proper Levi attached to
an odd-order canonical $\ell'$ parameter through the pinned
ambient self-duality and its central two-isogeny. Let
$(\mathbf L,\lambda)$ be the actual unipotent $d$-cuspidal block
source in $\mathbf K$, $d=\operatorname{ord}_\ell(q)$.
Write $K=\mathbf K^F$, $L=\mathbf L^F$ and
\[
 Q=\Z(\mathbf L)^F_\ell,\quad
 \C_K(Q)=L,\quad N=\N_K(Q)=\N_K(\mathbf L),\quad
 \widehat N=\N_{\N_{GE}(\mathbf K)}(\mathbf L).       \label{qeven-levi-eq-1}
\]
The intrinsic-defect lemma supplies \eqref{qeven-levi-eq-1}. The needed conclusion is
for every retained source character
$\theta=\lambda\xi_s|_L\xi_t$, every relative irreducible, every
actual mixed ambient companion and every regular linear twist.
It is not a whole-group iAM assertion about the simple quotients
of the factors of $K$.

The source need only satisfy $\mathbf L=\C_{\mathbf K}(\mathbf S)$
for its $d$-torus $\mathbf S$. It need not satisfy
$\mathbf L=\C_{\mathbf G}(\mathbf S)$. All ambient complements
below are therefore defined using the actual Levi normalizer.
This distinguishes a proper-Levi source from an ambient $d$-split
source and removes an unnecessary hypothesis from the Tits argument.

\begin{lemma}[Honest chamber complement for an arbitrary Levi]\label{lem:qeven-levi-chamber}
For any $F$-stable Levi $\mathbf L$ of $\mathbf G$, with no
restriction on its type-$A$ root ranks, there is a transported
chamber model in which its full actual ambient finite field--graph
normalizer has the form
\[
 \N_{GE}(\mathbf L)=L\rtimes\overline R,
 \qquad\overline R=R/\langle F\rangle.               \label{qeven-levi-eq-2}
\]
Every actual subgroup used in \eqref{qeven-levi-eq-1} contains $L$ and is obtained by
restricting this complement. Its defining-period word is literally
$F=1$, with no additional toral factor. A kernel of the complement's
action on $L$ is retained as an actual upper-group kernel.
\end{lemma}
\begin{proof}
Choose a maximal torus in $\mathbf L$, and write $W_L$ for its
root Weyl group. In characteristic two the pinned Tits generators
satisfy $n_i^2=1$ and the braid relations. They give an honest,
field-fixed, diagram-equivariant section $n:W(D_n)\to N(\mathbf T)$.
For a chosen positive system $\Phi_L^+$ put
\[
 P_L=\{w\in N_W(\Phi_L):w\Phi_L^+=\Phi_L^+\}.
\]
Weyl chambers give $N_W(\Phi_L)=W_L\rtimes P_L$, and restoration
of a maximal torus inside the connected Levi gives
$N_{\mathbf G}(\mathbf L)=\mathbf L\rtimes n(P_L)$.
There is no use of a finite product $SL_r\times T$ here; such a
product could be false when its intrinsic scalar kernel has odd order.

In a torus model write $F=t n(w)\tau F_q$. Lang on the torus
removes $t$. A correction $n(u)$ with $u\in W_L$ makes the root
action preserve $\Phi_L^+$; Lang in the connected $\mathbf L$
transports to that corrected Frobenius, retaining the actual upper
groups by the same conjugation. Work in
$\mathbf G(\overline{\mathbb F}_2)\rtimes
(\Gamma\times\langle F_2\rangle)$, with the field generator
infinite, and put
\[
 \mathfrak P_L=\{n(v)\gamma F_2^j:
             v\gamma(\Phi_L^+)=\Phi_L^+\},\qquad
 R=C_{\mathfrak P_L}(F).
\]
This is a subgroup by the honest extended-Weyl section. Its
intersection with $\mathbf L$ is trivial, and $F\in R$.

An element normalizing $\mathbf L$ and commuting with $F$ sends
the rational Borel--torus pair of $\mathbf L$ to another such
pair. Rational pair conjugacy restores it by $l\in L$. The
remaining element has the form $tr$, with $t\in\mathbf T$ and
$r\in\mathfrak P_L$. Its root and external tags commute with
those of $F$. The honest section then makes $rF=Fr$ exactly.
Consequently $tr$ commutes with $F$ precisely when $F(t)=t$,
and $t\in L$. This proves the free-semilinear equality
$N_{C(F)}(\mathbf L)=L\rtimes R$.

Lang transport to the original standard Frobenius identifies
the ambient centralizer quotient by $\langle F\rangle$ with
the actual finite graph--field group. In split type the external
group is $\Gamma\times C_f$; in ordinary twisted type it is
$C_{2f}$, with the graph represented by the $f$th field power.
Thus its kernel word is the existing $F$, not an independently
imposed raw field period. Since $F$ centralizes $R$ and acts as
one on $L$, \eqref{qeven-levi-eq-2} follows. If a complement element centralizes $L$
while acting nontrivially on the ambient group, it is still retained
in \eqref{qeven-levi-eq-2}; no faithful-action assumption on the small source was made.
\end{proof}

\begin{lemma}[Every unipotent source and every central odd twist]\label{lem:qeven-levi-all-unipotent}
Each retained $\theta$ extends genuinely to $\widehat N_\theta$.
The resulting extension map on $L\lhd N$ can be chosen
$\widehat N$-equivariant and retains every actual period in \eqref{qeven-levi-eq-2}.
\end{lemma}
\begin{proof}
The exact primary \cite[Theorem 3.3]{Sp25} assumes a simple adjoint
ambient algebraic group with its ordinary Frobenius and a closed,
connected, $F$-stable reductive subgroup. It proves maximal
extendibility for all unipotent characters of that subgroup to
its ambient finite inner/field/graph stabilizer. Apply it to the
image of the actual $\mathbf L$ in $\mathbf G_{\rm ad}$.
The characteristic-two central two-isogeny is a finite-point
isomorphism, with the same pinned companion action. It therefore
supplies a genuine extension $\widehat\lambda$ to the actual
source inertia. The theorem's Lemma 3.4 and proof cover small
nonsimple finite root factors and products; it has no requirement
that physical $SL_4(2)$ or $SU_4(2)$ be their finite universal covers.
Nor does it require all irreducibles of a higher-$A$ factor to extend.

Distinct central dual semisimple labels give disjoint Lusztig
series, and removing that label gives a unique unipotent character.
Thus a companion fixing $\theta=\lambda\xi$ fixes $\lambda$ and
$\xi$ separately. In \eqref{qeven-levi-eq-2}, on the actual $\xi$ inertia, define
\[
 \xi^\circ(lr)=\xi(l).
\]
This is a homomorphism because $r$ fixes $\xi$. Multiplication
by $\widehat\lambda$ on the common inertia extends $\theta$.
The defining $F$ word is already one in $\overline R$; hence
the product has no residual source scalar on that word.
Choosing one upper-orbit representative, restricting its genuine
extension to $N_\theta$ and transporting gives a well-defined
equivariant map. Its restriction is invariant under the full source
inertia because it comes from a genuine character of that group.

\end{proof}

\begin{lemma}[All relative irreducibles and their actual upper words]\label{lem:qeven-levi-all-relative}
Every $\eta\in\Irr(N_\theta/L)$ extends to its inertia in
$\widehat N_\theta/L$. Consequently every character
\[
 \psi_{\theta,\eta}=\operatorname{Ind}_{N_\theta}^{N}
                     (\Lambda(\theta)\eta)           \label{qeven-levi-eq-3}
\]
extends to its actual inertia in $\widehat N$.
\end{lemma}
\begin{proof}
Let $u=st\in Z(\mathbf L^*)^F$ be the full odd central label.
The pinned ambient central two-isogeny is bijective on algebraic
points. Its inverse gives the unique rational primal element $u_0$;
it centralizes $\mathbf L$. Put $\mathbf C=\C_{\mathbf G}(u_0)$.
The coprime parts of $u_0$ are powers of $u_0$, so
\[
 \mathbf C=\mathbf K\cap\C_{\mathbf G}(t_0),\quad
 \mathbf L\le\mathbf C\le\mathbf K,\quad
 \C_{\mathbf C}(\mathbf S)=\mathbf L.                \label{qeven-levi-eq-4}
\]
Steinberg and the odd eigenvalue-packet decomposition make $\mathbf C$
a connected ordinary Levi. For pure inner companions the self-dual
root action fixes $u$ exactly when it fixes $u_0$. Thus
$N_\theta=N_{\mathbf C^F}(\mathbf L)_\lambda$.
A mixed field stabilizer need not centralize $u_0$, but its root
action carries it to a power with the same roots of value one;
it normalizes $\mathbf C$. This is sufficient.

Pass to $\mathbf C_{\rm ad}=\mathbf C/Z(\mathbf C)$ and the
image $\mathbf L_{\rm ad}$. Unipotent central-quotient transport
preserves $\lambda$ and intrinsic $d$-cuspidality. The central
kernel lies in $\mathbf L$, so the algebraic normalizer quotients
are isomorphic; Lang on the connected Levi gives an isomorphism
on the connected finite relative base. The actual companion action
therefore gives a homomorphism
\[
 f:\widehat N_\theta/L\longrightarrow
   N_U(\mathbf L_{\rm ad})_{\lambda_{\rm ad}}
                        /\mathbf L_{\rm ad}^F       \label{qeven-levi-eq-5}
\]
which is an isomorphism on $N_\theta/L$. Here $U$ contains the
actual rational inner-diagonal, pinned field--graph and allowed
factor-permutation actions on $\mathbf C_{\rm ad}^F$.
Indeed an algebraic companion commuting with $F$ has, after standard
factor pinning, form $\operatorname{Int}(c)e$. The pinned outer
part commutes with the standard $F$; the adjoint center is trivial,
so $F(c)=c$. This proves its asserted rational inner part. A kernel
of \eqref{qeven-levi-eq-5} outside the connected base is retained on the source module
and can act as one only on the relative module.

On a Frobenius factor cycle of length $a$ use the actual factor
field and $d_a=d/\gcd(d,a)=\operatorname{ord}_\ell(q^a)$.
Projection of the primitive torus and the product Deligne--Lusztig
restriction identify a unipotent $d_a$-cuspidal pair. Apply the
primary \cite[Lemma 8.7]{RSST}
to each simple adjoint factor. Section 7.B/8.A assumes the adjoint
finite reductive realization, an ordinary Frobenius, an odd
nondefining prime and a unipotent $d_a$-cuspidal pair. The conclusion
is for every relative irreducible, not only prime-to-$\ell$ degree
labels. Its proof explicitly includes the full ordinary $D_4$
diagram group and the finite field relation
$F_0^{r_0\delta}=w_0^{-1}$; only genuine complex extension is
needed here, not the stronger rationality statement.

For equal factors choose extensions on the same character-orbit
representatives, tensor them, and use literal tensor-place
permutations. Their wreath inertia representations are genuine.
Restrict to the actual companion image in \eqref{qeven-levi-eq-5} and inflate. Since
\eqref{qeven-levi-eq-5} is an isomorphism on the relative base, its restriction is
exactly $\eta$. The existing finite field and diagram words are
preserved by this homomorphism. For a torus factor the relative
base is trivial. These operations include the physical small
$A_3(2)$ factors without invoking their whole-group iAM property.

Multiply this relative extension by the genuine $\widehat\theta$
and induce to $N(\widehat N_\theta)_\eta$. The equivariant source
map makes its relative action ordinary conjugation, without an
unmatched extension-ratio twist. Clifford theory and Mackey give
restriction precisely \eqref{qeven-levi-eq-3}. Thus the induced character is an
irreducible genuine extension to the full actual $\psi$ inertia.
All labels, including positive-degree relative labels later discarded
by height, were allowed in this extension argument.
\end{proof}

\paragraph{Every regular linear twist and every intermediate block.}
For an ambient ordinary-$D$ regular embedding in characteristic two,
the infinitesimal central two-kernel gives the actual finite products
\[
 \widetilde G=G\times Z_0,\quad
 \widetilde K=K\times Z_0,\quad
 \widetilde L=L\times Z_0,\quad
 \widetilde N=N\times Z_0.                            \label{qeven-levi-eq-6}
\]
No odd center of an intrinsic $SL_r$ factor is removed in proving \eqref{qeven-levi-eq-6}.
For all $\zeta\in\Irr(Z_0)$ define
$\widetilde\Lambda(\theta\otimes\zeta)=\Lambda(\theta)\otimes\zeta$.
All quotient-linear twists affect just $\zeta$, leave the relative
group unchanged, and commute with this formula. The actual companion
action transports $\zeta$ and the source extension simultaneously.
This proves full regular linear covariance, rather than covariance
only on an effective two-primary diagonal group.

The remaining character/block data are those explicitly proved in
Section~\ref{construction-even_characteristic_proper_levi_transfer}: canonical
height-zero source retention; membership of every retained source
series by Enguehard; the source's central-defect covering block in
$N$; and Rossi's matched labels/degrees in the connected-center
ambient adjoint group. These give $\varphi$ and $\widetilde\varphi$
with $C_Q^K=c$. The lemmas above supply all their actual source and
local upper extensions. In particular, for \emph{any} subgroup $H$
in Ruhstorfer's proper-Levi criterion to which a global character
extends, restrict the constructed local full-inertia extension to
$\N_H(Q)$. This is its conditional-extension premise, not an
assumption about global extension of every irreducible type-A factor.

Every regular Clifford character is $\chi\otimes\zeta$ and its
image is $\varphi(\chi)\otimes\zeta$. Their blocks are
$c\otimes\bl(\zeta)$ and $C_Q\otimes\bl(\zeta)$, and block
induction along \eqref{qeven-levi-eq-6} gives the literal Clifford block equation.
For every intermediate $K\le J\le\widetilde K$, one has
$J=K\times Z_J$, and restriction gives the same equation with
$\zeta|_{Z_J}$. Thus all inner intermediate equations are explicit.
For an ambient finite universal-cover realization satisfying its
standing hypotheses, \cite[Theorem 2.12]{Ruh20} now transfers to the
ambient target and its proof applies the five-premise Theorem 2.1,
including the ordinary
$D_4$ Sylow companion tests and Lemma 1.14/Remark 1.15 repair.
It supplies the outer intermediate equations and the strong central
quotient relation; \eqref{qeven-levi-eq-6} alone is not claimed to prove them.
The physical factor $D_4(2)$ is not such a finite universal cover.
Its principal-$3$ auxiliary instead has the separate direct finite
construction in Section~\ref{construction-natural_d4_2_intrinsic_Q_auxiliary}; no
blind application of Theorem 2.12 to that factor is made here.

\subsection{Commuting Sylow tests and the full returning inertia}
\label{sec:commuting-sylow-tests}

The upper equivalences for commuting companions in
Theorem~\ref{br-thm:HFupper} imply the ordinary extension clause
also when a split $D_4$ inertia group has full diagram projection
$S_3$. This follows by testing the extension obstruction on
the literal preimages of its Sylow subgroups.
All extensions in this subsection are ordinary character extensions
over a sufficiently large characteristic-zero splitting field.

\begin{lemma}[Extension obstruction and Sylow preimages]
\label{syl-lem:obstruction}
Let $N\lhd U$ be finite groups and let
$\theta\in\operatorname{Irr}(N)$ be $U$-invariant.  The character
$\theta$ extends to $U$ if and only if it extends to the preimage
in $U$ of a Sylow $r$-subgroup of $U/N$ for every prime $r$.
It suffices to test primes with noncyclic Sylow subgroups.
\end{lemma}
\begin{proof}
Fix a representation $\rho$ of $N$ affording $\theta$, a section
$s:U/N\to U$ with $s(1)=1$, and intertwiners $J_a$ for the
action of $s(a)$ on $\rho$.  Normalize $J_1=1$.
Writing $s(a)s(b)=n(a,b)s(ab)$, Schur's lemma gives
\[
 J_aJ_b=\alpha(a,b)\rho(n(a,b))J_{ab}
\]
for a normalized scalar cocycle.  Its class
$[\alpha]\in H^2(U/N,K^\times)$ is independent of the choices.
The formulas $\rho(n)J_a$ give a representation of $U$ exactly
when the intertwiners can be rephased to make this class zero.
Thus zero obstruction is equivalent to an extension.  The
restriction of this class to a subgroup of $U/N$ is exactly
the obstruction on its preimage.

For a Sylow $r$-subgroup $P_r$ of $U/N$, restriction followed
by corestriction multiplies cohomology with these trivial
coefficients by $[U/N:P_r]$.  If every restriction is zero,
each such index kills $[\alpha]$.  The gcd of these indices,
as $r$ runs over the prime divisors of $|U/N|$, is one.
An integral linear combination of the indices is therefore
one, and $[\alpha]=0$.  Necessity follows by restriction of
a genuine extension.

A cyclic quotient has zero extension obstruction.
If $U/N=\langle uN\rangle$ has actual order $m$, choose
an intertwiner $J$ for $u$.  The matrix
$J^m\rho(u^m)^{-1}$ is scalar and $J$ commutes with
$\rho(u^m)$.  Rescale $J$ by an $m$th root of the inverse
scalar.  Then $J^m=\rho(u^m)$, and the matrices
$\rho(n)J^i$, $0\leq i<m$, give an extension.
This retains the actual element $u^m\in N$.
\end{proof}

\begin{lemma}[The actual Sylow tests inside a diagram--field group]
\label{syl-lem:actual-tests}
Let $C\leq S_3\times C_f$, let $N\lhd U$, and suppose
the quotient $W=U/N$ is a specified subgroup of $C$.
For $R\leq C$ let $U_R$ be the preimage of $W\cap R$.
An invariant character of $N$ extends to $U$ if and only
if it extends to $U_R$ for every Sylow $r$-subgroup $R$
of $C$ at each $r\in\{2,3\}$ for which a Sylow
$r$-subgroup of $C$ is noncyclic.

Every noncyclic such $R$ has the literal form
\[
 R=\langle\gamma\rangle\times\langle F_r\rangle,
 \qquad |\gamma|=r,\qquad |F_r|=r^a>1,
 \label{syl-eq:product}\tag{S1}
\]
where $\gamma$ is a pure diagram element and $F_r$ is
a pure field element.  Other prime Sylow subgroups are
cyclic.  A cyclic subgroup generated by a mixed
diagram--field element is covered by the cyclic
construction in Lemma~\ref{syl-lem:obstruction}.
\end{lemma}
\begin{proof}
An $r$-subgroup of $S_3$ is cyclic of order at most $r$
for $r=2,3$, and is trivial otherwise.  Consequently
an $r$-subgroup of $C$ lies, after a diagram conjugacy,
in $C_r\times C_{r^v}$.  If its intersection with
$C_r\times1$ is trivial, projection to the cyclic
field factor is injective, so the subgroup is cyclic.
If it is noncyclic, it contains the whole pure $C_r$.
Multiplying any element by the inverse of its diagram
component then puts its field component in the subgroup.
This proves (S1), including the pure field factor.

For any Sylow $r$-subgroup $P$ of $W$, choose a Sylow
$r$-subgroup $R$ of $C$ containing $P$.  Then
$P\leq W\cap R$, and the latter is an $r$-subgroup
of $W$, hence equals $P$.  Thus at least one of the
groups $U_R$ is the actual Sylow preimage required by
Lemma~\ref{syl-lem:obstruction}.  Requiring all the
displayed $R$ is sufficient and also necessary by
restriction.  It is not asserted that $W\cap R$ is
Sylow in $W$ for every choice of $R$.
\end{proof}

In the split group $G=\mathbf G^F$ of type $D_4$, with
$F=F_p^f$, the finite group generated by the pinned diagram
and field restrictions is $S_3\times C_f$.
If $M=\mathrm N_G(Q)$ and
\[
 U=\mathrm N_{G\rtimes C}(Q,B_Q)_\psi,
 \qquad \psi\in\operatorname{Irr}(M,B_Q),
\]
then $U\cap G=M$ and the companion projection identifies
$U/M$ with a subgroup $W\leq C$.  Thus
$U_R=\mathrm N_{G\rtimes R}(Q,B_Q)_\psi$ in the
preceding lemma.  This is the actual local inertia
quotient, rather than the ambient block companion group
being declared to be that quotient.  It proves the
Sylow reduction of \cite[Lemma 2.7]{Ruh20} directly.

\begin{lemma}[A common positive field root and fixed inner corrections]
\label{syl-lem:field-correction}
Assume that the companion group $C$ in
Lemma~\ref{syl-lem:actual-tests} stabilizes the canonical
rational idempotent $e_s^G$ of the proper $H_F$ reduction.
For the noncyclic groups (S1), write the pure field
restriction as $F_r=F_p^{i_r}|_G$, with $i_r\mid f$.
Put $i=\gcd\{i_r:r\text{ has a noncyclic test}\}$ and
$F_0=F_p^i$.  If there are no such tests, no field-root
construction is needed.  Otherwise
\[
 F_0^{f/i}=F,\qquad F_r=F_0^{i_r/i}.
 \label{syl-eq:field-root}\tag{S2}
\]
Choose the $F_0$-stable rational Levi and rational
idempotent realization for the $H_F$ reduction.
For each diagram generator $\gamma$ in (S1) there is
$x\in\mathbf G^{F_0}$ such that
\[
 \sigma=\operatorname{Int}(x)\gamma
\]
preserves that Levi and its idempotent, and $\sigma$
commutes with $F_r$ as a morphism.  The finite field
restriction has its exact period $f/i_r$.
\end{lemma}
\begin{proof}
All $i_r$ divide $f$, so (S2) holds for the actual
positive-field morphisms.  The pure field element
$F_0|_G$ is generated by the $F_r|_G$, by Bezout's
identity.  Their common stable rational series is
therefore $F_0$-stable. In native split $D_4$,
Lemma~\ref{br-lem:split-test-component-identity} gives
$H_F(s)=\C_{\mathbf G^*}(s)$ and the literal identity
$A_{\mathbf L^*}(s)=A_{\mathbf G^*}(s)$ for the minimal Levi.
Its proof supplies the $F_0^*$-equivariant identity on
$H^1(F^*,A)$, hence the prescribed stable rational Levi
and rational idempotent choice by the method of
\cite[Lemma 4.6 and Remark 4.7]{RuhDerived}. No general
norm assertion from its Lemma 4.4 is used, and no
non-$D_4$ conclusion of \cite[Proposition 4.9]{RuhDerived}
is invoked.

The inner correction of
\cite[Proposition 4.8]{RuhDerived} can be chosen with
the required finite fixed-point condition. Choose
$y\in G$ so that $\operatorname{Int}(y)\gamma$
preserves the selected Levi $\mathbf L$ and its
idempotent.  Rational Levi duality and the rational
class of the canonical parameter give this choice.
Both $\gamma$ and the selected pair commute with or
are fixed by $F_0$, respectively.  Hence
\[
 d=F_0(y)y^{-1}\in
 \mathrm N_G(\mathbf L,e_s^L)=\mathbf L^F.
\]
The final equality is the superregular normalizer
statement for $H_F(s)$, the form of
\cite[Lemma 2.20 and Remark 2.22]{RuhDerived}.
Lang's theorem on the connected group $\mathbf L$
gives $l\in\mathbf L$ with $F_0(l)l^{-1}=d$.
Then $x=l^{-1}y$ satisfies $F_0(x)=x$.
Since $F$ is a power of $F_0$, also $x\in G$;
therefore $l=yx^{-1}\in\mathbf L^F$.
Consequently $\operatorname{Int}(x)\gamma$
preserves the same finite idempotent and Levi.
As $F_r$ is a power of $F_0$, it fixes $x$.
The pinned $\gamma$ commutes with every pure field
morphism, so $F_r\sigma=\sigma F_r$ literally.
The exact finite period follows from
Lemma~\ref{br-repair-lem:period}, with $F_r^{f/i_r}=F$.
\end{proof}

\begin{lemma}[Inner correction preserves the extension test]
\label{syl-lem:correction-equivalence}
Let $x\in G$ be fixed by the field morphism $F_r$,
let $\gamma$ be a pinned diagram morphism commuting
with $F_r$, and put $\sigma=\operatorname{Int}(x)\gamma$.
Replacing $\gamma$ by $\sigma$ preserves both the global
extension test on $G$ and its local extension test on
$M=\mathrm N_G(Q)$, with the actual normalizer and
character inertia groups in the respective semidirect
products.  The statement compares extension existence;
it does not identify the two companion groups or
impose a formal diagram period on $\sigma$.
\end{lemma}
\begin{proof}
Consider first a global invariant character.  In a
noncyclic test its inertia is generated by $G$, a
field subgroup $\langle F_r^j\rangle$, and the diagram
generator.  Put $V=G\rtimes\langle F_r^j\rangle$,
identified in the two finite semidirect products.
Both larger groups have cyclic quotient over $V$.
An extension of the base character exists in the
larger group if and only if some extension to $V$
is invariant under its additional generator:
necessity is restriction, and sufficiency is the
cyclic construction of
Lemma~\ref{syl-lem:obstruction}, applied with base $V$.
On $V$ the action of $\sigma$ is conjugation by $x$
followed by the action of $\gamma$, because
$F_r^j(x)=x$.  Conjugation by $x\in V$ fixes every
character of $V$.  The two invariance requirements
are therefore identical.

For the local version, write the noncyclic raw
inertia in the actual normalizer as
\[
 M\langle yx\gamma,zF_r^j\rangle
\]
for suitable $y,z\in G$.  Its field inertia
$V_Q=M\langle zF_r^j\rangle$ has cyclic quotient
over $M$ and is normal in that group.  The corrected
inertia is
\[
 M\langle y\sigma,zF_r^j\rangle.
\]
These presentations include all the elements of the
respective character inertias: the companion images
have a pure cyclic field kernel and cyclic diagram
quotient, and their lifts differ only by elements
of $M$.  Inner powers of $\sigma$ remain powers of
the displayed corrected generator and are not deleted.
More explicitly, every word $\sigma^aF_r^b$ acts on
$G$ as an inner automorphism followed by
$\gamma^aF_r^b$, since $x\in G$ is field-fixed.
The raw diagram--field group injects into the outer
group, so sending $\sigma$ to $\gamma$ and $F_r$
to $F_r$ defines the map from the corrected companion
group to the raw one, with kernel consisting of
its inner automorphisms.  Membership of a corrected
returning word in the character inertia is therefore
equivalent to membership of its raw image in the
raw inertia quotient.  In the noncyclic case that
quotient is the pure product
$\langle\gamma\rangle\times\langle F_r^j\rangle$,
by Lemma~\ref{syl-lem:actual-tests}.  Thus $b$ is a
multiple of $j$ modulo the actual field period.
The corresponding product of the displayed graph
and field lifts has the identical external
companion $\sigma^aF_r^b$.  Its ratio with the
original word is in $G$ and normalizes $Q$, hence
lies in $M$.  This proves the corrected presentation,
also for powers with $r\mid a$; the raw presentation
is proved in the same way.
The two additional generators act identically on
$V_Q$.  They induce the same action on $M$; on the
field lift their conjugation coefficients are,
respectively,
\[
 yx\gamma(z)F_r^j((yx)^{-1})
   =yx\gamma(z)x^{-1}F_r^j(y^{-1})
   =y\sigma(z)F_r^j(y^{-1}).
\]
This proves identical actions on the common field
inertia, including its actual field-return word.
Thus an extension of $\psi$ to $V_Q$ is invariant
under one additional generator exactly when it is
invariant under the other.  Both remaining quotients
are cyclic, so the preceding invariant-extension
argument proves the equivalence locally as well.
This is the explicit argument in
\cite[Lemmas 2.4 and 2.8]{Ruh20}.

To make the retained periods transparent, in the
raw cover the word $\widehat\sigma=x\gamma$ obeys
\[
 \widehat\sigma^{\,r}
    =x\gamma(x)\cdots\gamma^{r-1}(x)\in G,
 \qquad
 \sigma^r=\operatorname{Int}
       (x\gamma(x)\cdots\gamma^{r-1}(x)).
\]
These are actual equalities, and the right-hand side
need not be one.  If $u$ is a graph-return lift in
either local group, use its actual quotient order
$m$ and normalize its intertwiner by
$J^m=\rho_{V_Q}(u^m)$.  The cyclic extension step
therefore respects every retained inner or scalar
power relation, even if the corrected finite
companion has a different order from the raw diagram
generator.
\end{proof}

\begin{proposition}[Full ordinary extension from the commuting tests]
\label{syl-prop:full-returning-extension}
In the proper $D_4$ reduction, let the global and
proper-Levi local source correspondences be the same
simultaneous family used in the regular comparison.
Assume its established conditional-extension clause:
on any actual upper subgroup, a genuine extension
of a source character is carried to a genuine
extension of its corresponding local character.
Then the commuting equivalences of
Theorem~\ref{br-thm:HFupper}, together with this
source clause, give a genuine extension at the
entire local returning inertia whenever the global
good character has its genuine full companion
extension.  This includes inertia projecting onto
the whole $S_3$.
\end{proposition}
\begin{proof}
Restriction of the global genuine extension gives
an extension at every actual Sylow test.  Cyclic
tests are already automatic.  For each noncyclic
test, Lemma~\ref{syl-lem:field-correction} supplies
the commuting pair $F_r,\sigma$.  The global part
of Lemma~\ref{syl-lem:correction-equivalence} gives
the extension for its corrected upper group.

Apply Theorem~\ref{br-thm:HFupper} over $K$ to that
pair, with its literal local return group.  Its
ordinary Morita functor preserves Clifford
multiplicity and extendibility.  Thus the matched
proper-Levi character has a genuine extension to
the corresponding corrected inertia.  The full
conditional-extension source clause gives the
same assertion for the matched proper-Levi local
character.  The local ordinary Morita functor of
the same theorem then gives a genuine extension
for the corresponding ambient local character
in the corrected test group.  These operations
are on one ordinary source family; arbitrary
independent extension maps are not substituted.

The local part of
Lemma~\ref{syl-lem:correction-equivalence} returns
that extension to the raw Sylow test. This gives
an extension on every Sylow preimage in
Lemma~\ref{syl-lem:actual-tests}. That lemma and
Lemma~\ref{syl-lem:obstruction} annihilate the
ordinary obstruction on the whole returning
inertia.  The resulting genuine character
restricts irreducibly to the specified local base.
This proves the full extension assertion, even
though no commuting pair contains all of $S_3$.

All uses of upper bimodules in this argument are
in characteristic zero, including the Sylow-three
test when $\ell=3$.  The integral regular-inertia
block equations are supplied independently by
Proposition~\ref{br-prop:integral}.  The argument
does not infer an integral action of the whole
diagram group from its commuting subgroups.
\end{proof}

\section{Rational triality at the prime three}
\label{sec:chapter-18}
\label{construction-triality3_candidate}
\label{construction-triality_three_final_audit}

Let $G={}^3D_4(q)$, where $q=p^f$ and $p\ne3$. We construct a blockwise correspondence of ordinary height-zero characters and verify its original inductive lift.

\begingroup
\providecommand{\Irrz}{\operatorname{Irr}_0}
\providecommand{\E}{\mathcal E}
\providecommand{\Br}{\operatorname{Br}}
Put
\[
 \epsilon\in\{1,-1\},\quad q\equiv\epsilon\pmod3,
 \quad a=v_3(q-\epsilon),\quad n=q-\epsilon,
 \quad m=q^2+\epsilon q+1,\quad m_0=m/3.
\]
Then $a\ge1$, $v_3(m)=1$, $\gcd(3,m_0)=1$,
$\gcd(n,m_0)=1$, and $|G|_3=3^{2a+2}$.
For automorphisms the convention throughout is
$\chi^\sigma(g)=\chi(\sigma^{-1}(g))$, where $\sigma=F_p$.

\paragraph{Published input and scope.}
The ordinary results of Schulte~\cite[Sect.~5]{Sch} give the two toral
possibilities for a noncyclic abelian three-defect, the corresponding
canonical torus block, and the relevant relative Weyl stabilizers.
They also classify weights of nonprincipal nonabelian three-blocks.
Kessar--Malle~\cite[Lemma~6.13, Table~9]{KM13} identify the involution
series as one block and supply its toral maximal pair.
The other block identifications below use the published
Bonnaf\'e--Rouquier equivalence~\cite[Theorem~11.8]{BR03} and the
toral Brauer-pair criterion~\cite[Propositions~2.12, 2.13, 2.16]{KM13}.
The universal covering group is $G$, its centre is trivial, and its
outer automorphism group is cyclic of order $3f$.
None of these statements identifies an ordinary height-zero set with a
set of weights or of Brauer characters.

\paragraph{Algebraic models.}
Use the adjoint algebraic primal model for Jordan decomposition and BR;
its dual is simply connected, so full semisimple centralizers are
connected.  The central map from the simply connected primal group has
kernel $Z$ of order four.  Triality cycles its three nonidentity elements,
so $Z^F=1$ and $H^1(F,Z)=1$.  It therefore induces an isomorphism on
rational points, on rational points of every maximal torus, and on
rational points of every Levi containing $Z$.  In characteristic two the
map is a universal homeomorphism with the same rational-point
conclusion.  This actual finite-group isomorphism transports group
algebras and Brauer maps.  Compatibility with Deligne--Lusztig induction
follows by lifting its variety and uniquely removing the Lang discrepancy
in $Z$; the fibre is $Z^F=1$.  All maps commute with field automorphisms.
When applying \cite[Theorem~7.12]{KM13}, use the simply connected primal
realization or the pulled-back Levi, to retain that theorem's derived
simply connected hypothesis, and then transport the finite block.

\subsection{Local matrices and the original cyclic parameter}

The simple roots are
$\alpha_1=e_1-e_2$, $\alpha_2=e_2-e_3$,
$\alpha_3=e_3-e_4$, $\alpha_4=e_3+e_4$;
triality $\tau$ cycles $1,3,4$.
Write $a_w=s_1s_3s_4$, $b_w=s_2$, $r=(a_wb_w)^2$.
The pinned folded-$G_2$ Coxeter lift has sixth power one:
its Tits square formula is $(2\rho^\vee)(-1)=1$, since
the coefficients of $2\rho^\vee$ are $6,10$.
Consequently its square $\widehat r$ has order three and is field-fixed.
The plus Frobenius is $\tau F_q$ and the minus Frobenius is
$\operatorname{Int}(\widehat w_0)\tau F_q$, with
$\widehat w_0$ the third power of that Coxeter lift.
Lang conjugacy identifies the latter rational group with $G$.

Their chosen rational torus is
\[
 T=C_{mn}\times C_n,
 \qquad (x,y)\in\mathbb Z/(mn)\times\mathbb Z/n,
\]
The rational torus has the simple-coroot description
\[T^F=\{h_1(z)h_3(z^{\epsilon q})h_4(z^{q^2})h_2(v):z^{q^3-\epsilon}=1,\ v^{q-\epsilon}=1\}.\]
Choose a generator $\gamma$ of the first cyclic factor and $\gamma^m$ of the second. The coordinates $(x,y)$ represent $z=\gamma^x$, $v=\gamma^{my}$. The root pairings give the following literal Weyl matrices.

Thus
\begin{equation}
 a_w(x,y)=(-x+my,y),\quad b_w(x,y)=(x,x-y),
 \quad r(x,y)=(x-my,x-2y),\quad w_0=-I.
 \label{trial-eq-1}
\end{equation}
Here $m\equiv3\pmod n$ and $mn$ divides $m(m-3)$.
\begin{lemma}[Compatible three-primary generators]
\label{trial-primary-generators}
Let $n'=n_{3'}$, and choose $\lambda$ with
$n'\lambda\equiv1\pmod{3^{a+1}}$. The generators
\[
 t_1=(\gamma^{m_0n'\lambda},1),\qquad
 t_2=(1,\gamma^{mn'\lambda})
\]
have orders $3^{a+1}$ and $3^a$. Writing their coordinates as
$(X,Y)$ gives
\[
 a_w(X,Y)=(-X+3Y,Y),\qquad b_w(X,Y)=(X,X-Y),
 \qquad r(X,Y)=(X-3Y,X-2Y).
\]
Moreover the original coordinate $x\bmod3$ is literally $X\bmod3$,
and the field map acts as $(X,Y)\mapsto(pX,pY)$.
\end{lemma}
\begin{proof}
Before the common rescaling by $\lambda$, the generator exponents
are $m_0n'$ and $mn'$. Substitution in the original coordinates
gives
$r(X,Y)=(X-3Y,m_0X-2Y)$ and
$b_w(X,Y)=(X,m_0X-Y)$. Since
$m_0\equiv1\pmod n$, these reduce to the asserted matrices
on the second cyclic factor. The same rescaling of both
generators preserves all matrices. Finally
$x=m_0n'\lambda X\equiv X\pmod3$, and raising torus points
to their $p$th powers gives the displayed field scalar.
\end{proof}
For $A=T_3$, Lemma~\ref{trial-primary-generators} gives
\begin{equation}
 A=C_{3^{a+1}}\times C_{3^a},\qquad
 R=\begin{pmatrix}1&-3\\1&-2\end{pmatrix},
 \qquad (R-I)^2=-3R.\label{trial-eq-2}
\end{equation}
Thus $P=A\rtimes\langle\widehat r\rangle$ is Sylow.
If a normal abelian subgroup of $P$ meets $P\setminus A$, normality
forces $(R-I)A$ into it and abelianness forces $(R-I)^2A=0$.
This contradicts $3A\ne0$, including when $a=1$.
The argument for $r^2$ is identical, since $R+I$ is invertible at three.
Hence $A$ is characteristic.

For an absolute root with simple-coroot pairings $c_i$, its torus
restriction has exponent $c_1+\epsilon q c_3+q^2c_4$ in the first
coordinate and $c_2$ in the second.  A nonzero $c_2$ is $\pm1$ or
$\pm2$.  The six roots with $c_2=0$ have first exponents, up to sign,
\[
 1-\epsilon q+q^2,\quad1+\epsilon q-q^2,
 \quad-1+\epsilon q+q^2,
\]
all prime to three.  No root centralizes $A$.  Its connected algebraic
centralizer is the torus; \eqref{trial-eq-1} acts faithfully on $A$, so the full finite
centralizer is $T$ as well.  In particular
$\N_G(P)\le\N_G(T)$.

Put $N=\N_G(P)$ and $C=\C_T(r)_{3'}$.  Directly from \eqref{trial-eq-1},
\[
 \C_T(r)=\{(nz,0):z\bmod m\}=C_m,
 \quad C=C_{m_0},\quad N\cap T=A\times C.
\]
Every rational Weyl lift can be modified by $T_{3'}$ to normalize $P$:
its order-three complement modulo $A$ is conjugate to the chosen
complement by Schur--Zassenhaus.  Thus $N/(A\times C)=D_{12}$.
Moreover
\[
 P'=(r-I)A,\quad P/P'=C_3(d)\times C_3(t),
 \qquad d=x\bmod3,\quad t=\widehat r,
\]
\begin{equation}
 N/P'=(C_3(d)\times C_3(t)\times C_{m_0})\rtimes V_4.\label{trial-eq-3}
\end{equation}
The generators $b_w,w_0$ act respectively as
$(d,t,c)\mapsto(d,-t,c)$ and $(d,t,c)\mapsto(-d,t,c^{-1})$.
To exclude a three-primary correction on $t$, choose Weyl lifts in the
pinned Tits normalizer enlarged by two-primary torus torsion.  Lang
equations with a two-primary right side have solutions in that torsion:
Smith normal form reduces this to multiplication by nonzero integers on
the divisible Pr\"ufer two-group.  Conjugacy of the resulting
order-three complements uses only two-primary torus elements.  A lift
normalizing $P$ therefore sends $\widehat r$ exactly to
$\widehat r^{\pm1}$, since a correction would be both two-primary and
three-primary.  All other lifts differ by $A\times C$, which acts
trivially on $P/P'$.

The field action on the abelian kernel in \eqref{trial-eq-3} is
$(d,t,c)\mapsto(pd,t,c^p)$ and fixes its quotient $V_4$.
Schur--Zassenhaus conjugacy allows an inner correction by the abelian
kernel making a chosen $V_4$ complement pointwise fixed; this changes
neither its kernel action nor its ordinary-character action.
For the minus realization $F_p^{3f}=\operatorname{Int}(\widehat w_0)$.
Thus the action on ordinary characters has the correct outer period.

\begin{lemma}[Dual parameter and its prime-to-three lift]\label{trial-dual}
The invariant characters of $T$ are
$\theta_k(x,y)=\exp(2\pi i kx/m)$, $k\in\mathbb Z/m$.
Their dual geometric exponents differ from $k$ by the unit
$(2\epsilon)^{-1}$.  For $k_0\in\mathbb Z/m_0$ let
\begin{equation}
 \kappa(k_0)\equiv k_0\pmod{m_0},\qquad
 \kappa(k_0)\equiv0\pmod3.\label{trial-eq-4}
\end{equation}
Then every full parameter is uniquely
\begin{equation}
 k=\kappa(k_0)+m_0u,\qquad u\in\mathbb Z/3.\label{trial-eq-5}
\end{equation}
The prime-to-three part of $\theta_k$ restricted to $C$ has exponent
$nk_0$, while its three-primary factor is the literal local character
$\zeta_3^{ud}$.  Equations \eqref{trial-eq-4}--\eqref{trial-eq-5} commute with inversion and every
field scalar, without an affine carry.
\end{lemma}
\begin{proof}
Equation \eqref{trial-eq-1} gives $T/(r-I)T=C_m$ by $(x,y)\mapsto x\bmod m$.
For completeness the root-datum normalization is computable.
Set $v=(1,0,\epsilon q,q^2)$ in primal simple-coroot coordinates,
and set $v^\vee=(1,0,q^2,\epsilon q)$ in the dual coordinates.
The dual Frobenius is the transpose-dual map
$F^\vee=\epsilon q\tau^{-1}$ on these coordinates.
If $\mathcal C$ is the $D_4$ Cartan matrix, then
$(F-I)v=(F^\vee-I)v^\vee=\epsilon mn e_1$ and
$\mathcal C e_1=2e_1-e_2$. The primal torus point is
$xv/(mn)+ye_2/n$; the dual geometric point $jv^\vee/m$
pairs with it as
\[
 \exp\left(2\pi i\left\langle
 \mathcal C(F^\vee-I)jv^\vee/m,xv/(mn)+ye_2/n\right\rangle\right)
 =\exp(2\pi i\,2\epsilon jx/m).
\]
The omitted term $-\epsilon jy$ is integral.
The unit change is therefore $k=2\epsilon j$.
The Chinese remainder theorem proves that $\kappa$ is a homomorphism
and is the unique prime-to-three lift.  A generator of $C$ is
$(3n,0)$, giving exponent $nk_0\bmod m_0$ on restriction.
Finally $\theta_{m_0u}(x,y)=\zeta_3^{ux}$, proving the assertion.
\end{proof}

\subsection{Actual Sylow blocks and their nine labels}

In the simply connected dual, Jordan degrees give
\begin{equation}
 \chi(1)_3=|G^*:C_{G^*}(s)^F|_3\rho(1)_3.\label{trial-eq-6}
\end{equation}
For $\chi(1)_3=1$, the rational centralizer contains a Sylow subgroup,
so after conjugation $s\in\C_{G^*}(P^*)=C_m$.
Write $u_0=\epsilon q$.  On $C_m$ the root exponents are
$(c_1-c_4)+u_0(c_3-c_4)$.  All twenty-four roots give zero six
times and each of $\pm2,\pm2u_0,\pm2(1+u_0)$ three times.
The nonzero exponents are units modulo $m=u_0^2+u_0+1$.
Every nonidentity parameter, including order three, therefore has
precisely the $A_2$ roots
$\pm\alpha_2$, $\pm(e_1+e_2)$, $\pm(e_1+e_3)$.
The centralizer is connected, of rational derived type
$A_2^\epsilon(q)$ and rational centre $C_m$.
Its three unipotent degrees are $1,q(q+\epsilon),q^3$, all prime to
three and pairwise different.

Fusion in $C_m$ is exactly inversion.  A conjugator between two
parameters takes their Sylow subgroups into the second parameter's
centralizer.  Conjugacy of Sylow subgroups there modifies it into
$\N_{G^*}(P^*)$, whose action on $C_m$ is identity or inversion by \eqref{trial-eq-3}.
Consequently the nonunipotent three-prime-degree characters have labels
$k\in(\mathbb Z/m\setminus\{0\})/\{\pm1\}$ and the three
$A_2^\epsilon$ unipotent labels.

The eight unipotent degrees are
\begin{equation}
 1,\ q\Phi_{12},\ \tfrac12q^3(q+1)^2\Phi_{12},
 \ \tfrac12q^3(q^3+1)^2,\ \tfrac12q^3(q^3-1)^2,
 \ \tfrac12q^3(q-1)^2\Phi_{12},\ q^7\Phi_{12},\ q^{12}.
 \label{trial-eq-7}
\end{equation}
The complete unipotent classification and these eight degrees are
\cite[Section~13.9, p.~478]{Carter}; its six principal-series
characters and two cuspidal characters include every prime power
$q\ge2$. The same degree polynomials occur in
\cite[Table~4.4]{DM} and in the generic table data~\cite{Generic3D4}.
Here is an independent calculation of the principal-series degrees.

The endomorphism algebra of the Borel permutation module is the
$I_2(6)$ Hecke algebra with parameters $u=q^3$ and $v=q$.
Write $T_s,T_t$ for its generators, so
\[
 (T_s-u)(T_s+1)=(T_t-v)(T_t+1)=0,
 \qquad (T_sT_t)^3=(T_tT_s)^3.
\]
Its weighted Poincar\'e polynomial, equal to $|G:B|$, is
\[
 \mathcal P=(1+u)(1+v)(1+uv+u^2v^2).
\]
The canonical trace has $\tau(T_w)=\delta_{w,1}$ and dual
basis $q_w^{-1}T_{w^{-1}}$. For an irreducible Hecke character
$\xi$, its Schur element is
\[
 s_\xi=\frac1{\xi(1)}\sum_{w\in I_2(6)}
              q_w^{-1}\xi(T_w)\xi(T_{w^{-1}}).
\]
The canonical trace is the normalized trace on the permutation
module. Comparing its irreducible matrix traces therefore gives
ordinary principal-series degree $\mathcal P/s_\xi$.
The four one-dimensional Hecke characters have generator values
$(u,v),(u,-1),(-1,v),(-1,-1)$. Their Schur elements are obtained
by replacing the corresponding parameter by its inverse in
$\mathcal P$, giving degrees
\[
                 1,\quad q\Phi_{12},\quad
                 q^7\Phi_{12},\quad q^{12}.
\]

For either two-dimensional character let
$t_\sigma=\xi(T_sT_t)$, with $\sigma\in\{1,-1\}$.
The longest word $(T_sT_t)^3$ is central. The determinant of
$T_sT_t$ is $uv$, and this product is not scalar in an
irreducible two-dimensional representation. Cayley--Hamilton
thus gives $t_\sigma^2=uv$ and $t_\sigma=\sigma q^2$.
For alternating words beginning with $s$ or $t$, their traces
and weights are, respectively,
\[
\begin{array}{c|c|c|c}
 \text{length}&\text{$s$-initial trace}&\text{$t$-initial trace}
       &\text{weights}\\\hline
 0&2& &1\\
 1&u-1&v-1&u,\ v\\
 2&t_\sigma&t_\sigma&uv,\ uv\\
 3&(u-1)t_\sigma+u(v-1)&(v-1)t_\sigma+v(u-1)&u^2v,\ uv^2\\
 4&-uv&-uv&u^2v^2,\ u^2v^2\\
 5&u(v-1)t_\sigma&v(u-1)t_\sigma&u^3v^2,\ u^2v^3\\
 6&-2uvt_\sigma& &u^3v^3.
\end{array}
\]
Rows zero and six have one word each; the other rows have
one of each initial letter. A reverse word has the same trace.
Substitution into the Schur-element formula gives
\[
 s_\sigma=6+2\left(\frac{(u-1)^2}{u}+
                       \frac{(v-1)^2}{v}\right)
                 +\frac{2(u-1)(v-1)t_\sigma}{uv}.
\]
Consequently
\[
 s_+=2q^{-3}\Phi_3\Phi_{12},\qquad
 s_-=2q^{-3}\Phi_3\Phi_6^2,
\]
and the remaining principal-series degrees are
\[
 \frac{\mathcal P}{s_+}=\tfrac12q^3(q^3+1)^2,
 \qquad
 \frac{\mathcal P}{s_-}=\tfrac12q^3(q+1)^2\Phi_{12}.
\]
Finally the two cuspidal degree formulas in
\cite[p.~460]{Carter} simplify, using
$q^8+q^4+1=\Phi_3\Phi_6\Phi_{12}$, to
$\tfrac12q^3(q^3-1)^2$ and
$\tfrac12q^3(q-1)^2\Phi_{12}$.
This gives all eight entries in \eqref{trial-eq-7}.  Six have three-part one: omit the fifth
and sixth for $\epsilon=1$, and the third and fourth for $\epsilon=-1$.
They are individually field-fixed because all eight degrees are distinct.
Indeed their strict order is
$d_1<d_2<d_6<d_5<d_4<d_3<d_7<d_8$ for $q\ge2$;
the two central comparisons use
\[
 \Phi_{12}-\Phi_6^2=2q(q-1)^2,
 \qquad\Phi_3^2-\Phi_{12}=2q(q+1)^2,
\]
and the outer comparisons use
$q^2(q-1)^2>2$, $2q^4>(q+1)^2$, $q^5>\Phi_{12}$.
This also proves that no choice of Jordan decomposition affects a
field action on an internal label.

\begin{lemma}[Identification by a toral Brauer pair]\label{trial-toral}
For either torus $U$ occurring in the abelian-defect classification,
with $D=U_3$ and $\C_G(D)=U$, every constituent of
$R_U^G(\theta)$, $\theta\in\Irr(U)_{3'}$, lies in one block
containing $(D,b_U(\theta))$ as a Brauer pair.
For a nonzero $k_0$, the actual Sylow block with maximal-pair
parameter $nk_0$ contains precisely the nine height-zero characters
\begin{equation}
 \bigl(\kappa(k_0)+m_0u,\rho\bigr),\qquad
 u\in\mathbb Z/3,\quad \rho\in\{1,\rho_{(2,1)},\St\}.
 \label{trial-eq-8}
\end{equation}
The remaining Sylow block is principal and has the six three-prime
unipotents and the three labels at the unique order-three class.
\end{lemma}
\begin{proof}
For the first assertion apply KM Proposition~2.12 to successive
centralizers of generators of $D$.  Its first hypothesis is
KM Proposition~2.16(1); this proposition has no triality-at-three
exclusion.  Its second hypothesis follows from KM Proposition~2.13(1)
at the final centralizer $U$.  The full final finite centralizer is $U$.

For the Sylow assertion first align the actual pair.
In characteristic three the torus-block idempotent is
\[
 e_\theta=|T_{3'}|^{-1}\sum_{t\in T_{3'}}\theta(t^{-1})t.
\]
For $\theta=\theta_{\kappa(k_0)}$ it is $P$-invariant, and
$\Br_P$ retains exactly the terms in $C$.
The nonfixed $r$-orbits have length three, so
$|T_{3'}|\equiv |C|\pmod3$ and
\begin{equation}
 \Br_P(e_\theta)=e_{\theta|_C}.\label{trial-eq-9}
\end{equation}
The toral pair gives $\Br_A(e_B)e_\theta=e_\theta$.
Brauer transitivity for $A\lhd P$ now gives
$\Br_P(e_B)e_{\theta|_C}=e_{\theta|_C}$.
Hence the global maximal pair has the parameter $nk_0$, as claimed.

For $k_0\ne0$ the corresponding three-prime semisimple element has
odd order.  Its full centralizer is the proper $A_2$ Levi described
above, so BR applies to the dual Levi $M$.
The three unipotents of $M^F$ belong to its principal three-block:
the corresponding $\mathrm{GL}_3^\epsilon(q)$ unipotents all have
empty $e_3(\epsilon q)=1$ core, and their irreducible restrictions to
$\mathrm{SL}_3^\epsilon(q)$ belong to the principal block.
The map $[M,M]^F\times Z^\circ(M)^F\to M^F$ has central
three-kernel and three-cokernel.  Unipotents kill the connected centre;
central three-quotients and normal three-index extensions preserve the
unique principal block covering these unipotents.
Twist that block by the central three-prime character dual to the base
element.  The three central three-lifts give three-power linear twists,
which reduce to one and preserve this block.
BR puts all nine characters \eqref{trial-eq-8} in one block; the toral pair and \eqref{trial-eq-9}
identify it with the prescribed Sylow block.

Every block of $N$ has defect $P$, since $P$ is normal Sylow.
Its maximal pairs are the inversion orbits of $\Irr(C)$, as
$\C_N(P)=Z(P)\times C$.
Brauer's first main theorem gives the same parametrization of global
Sylow blocks.  Nonzero orbits have all been identified.  Equation \eqref{trial-eq-6}
and \eqref{trial-eq-7} exhaust the characters of degree prime to three, each of which
has Sylow defect by the nonnegative-height equation.
The remaining six plus three characters therefore lie in the sole
remaining Sylow block; it contains $1_G$ and is principal.
This proves membership and exhaustion without numerical AM.
\end{proof}

Height-zero characters of $N$ factor through $N/P'$: their constituents
on the normal three-subgroup $P$ are linear by Clifford theory and
three-prime degree.  Conversely all irreducibles of \eqref{trial-eq-3} have
three-prime degree.  For the trivial $C$ parameter their nine labels
are those of $S_3\times S_3$; all are field-fixed.
For $nk_0\ne0$ the inertia complement is $\langle b_w\rangle$.
The nine labels are $(u,\eta)$, $u\in\mathbb Z/3$,
$\eta\in\{+,-,*\}$, where $+,-$ are the two extensions at
$t=0$ and $*$ comes from the pair of nonzero $t$ characters.
Choose a fixed matching of these three internal labels with the three
$A_2^\epsilon$ labels in \eqref{trial-eq-8}.
For a stabilizing field power let
\[
 p^{-j}k_0=\delta k_0\pmod{m_0},\qquad \delta\in\{1,-1\}.
\]
Equations \eqref{trial-eq-4}--\eqref{trial-eq-5} show that the Weyl return by $\delta$ acts globally
as $u\mapsto\delta p^{-j}u$.  The very same formula acts on the local
$d$ character; $\eta$ is fixed by the actual complement calculation
following \eqref{trial-eq-3}.  Thus \eqref{trial-eq-8} gives an equivariant bijection of the actual
nonprincipal blocks.  Any fixed matching works for the two principal
nine-element sets, since their field actions are trivial.

\subsection{Abelian defects, including the non-Levi involution}

The two toral defects are $D=U_3$, with
\[
 U=T_\epsilon=C_{mn}\times C_n
 \quad\hbox{or}\quad U=T_{2,\epsilon}=C_m\times C_m.
\]
Here $\C_G(D)=U$, $\N_G(D)=\N_G(U)$, and a prescribed global
block is induced by a canonical three-prime torus character $\theta$.
Let $Q=\N_G(U)_\theta/U$.
Maximality of the abelian pair forces $|Q|_3=1$.

\paragraph{Actual representatives of the two toral classes.}
The root-datum representatives used below can be bound without
an abstract-torus inference.  Let $W=W(D_4)$, let
$\varphi=r\tau$ and put $\psi=s_1s_2\tau$.
The rational torus classes for the pinned Frobenius $\tau F_q$
are the $W$-conjugacy classes in $W\tau$.
Indeed an $F$-stable torus $gT_0g^{-1}$ has
$g^{-1}F(g)\in N(T_0)$; its Weyl image gives that class.
Conversely Lang's theorem in the connected ambient group
realizes any chosen normalizer lift as $g^{-1}F(g)$.
Changing the representative in its Weyl class and correcting
the residual discrepancy by Lang in the torus gives the same
rational torus class.

Here is the full finite root-lattice calculation:
\[
\begin{array}{c|c|r|r}
 M&\det(XI-M)&|C_W(M)|&|M^W|\\\hline
 \tau&(X-1)^2\Phi_3(X)&12&16\\
 -\tau&(X+1)^2\Phi_6(X)&12&16\\
 b_w\tau&(X-1)(X+1)\Phi_3(X)&4&48\\
 -b_w\tau&(X-1)(X+1)\Phi_6(X)&4&48\\
 \psi&\Phi_{12}(X)&4&48\\
 \varphi&\Phi_3(X)^2&24&8\\
 -\varphi&\Phi_6(X)^2&24&8
\end{array}
\]
All centralizer counts are computed inside the group of even
signed permutations on the displayed $e_i$ lattice.
For $\tau$, restriction to its fixed
plane is faithful: fixing $e_1+e_2$ and $e_2-e_3$ forces a
signed permutation to fix all four coordinates.
That plane's six fixed roots form a hexagon, so its orthogonal
symmetry group has order $12$; $a_w,b_w$ already generate
that full order.  The count $|C_W(\varphi)|=24$ is proved
below by explicit quaternion operators and a faithful root orbit;
that calculation assumes no rational torus-class identification.

For the two remaining counts, direct multiplication in
natural coordinates gives
\[
 2b_w\tau=
 \begin{pmatrix}1&1&1&1\\1&-1&1&-1\\1&1&-1&-1\\-1&1&1&-1\end{pmatrix},
 \qquad
 2\psi=
 \begin{pmatrix}1&-1&1&-1\\1&1&1&1\\1&1&-1&-1\\-1&1&1&-1\end{pmatrix}.
\]
For $w(e_i)=\delta_i e_{\pi(i)}$, the exact commutation equations are
\[
 H_{\pi(i),\pi(j)}=\delta_i\delta_jH_{i,j},\qquad
 \prod_i\delta_i=1.
\]
For the first matrix the diagonal fixes coordinate $1$,
the first row makes all signs equal and the first column fixes
coordinate $4$; only the identity or $(23)$ remains.
Its full centralizer is $\{\pm I,\pm b_w\}$.
For the second matrix the diagonal preserves
$\{1,2\}$ and $\{3,4\}$; entries $(1,2),(1,3),(2,3)$
exclude a single transposition.  The identity has all signs equal;
$(12)(34)$ has signs $(t,-t,t,-t)$, $t=\pm1$.
Thus this centralizer also has exactly four elements.
The characteristic polynomials in the table follow by determinants.
They distinguish its seven classes, and their sizes sum to $192$,
so the table exhausts $W\tau$.

The finite torus order of class $M$ is $|\det(qM-I)|$.
For $q\ge3$ the seven resulting orders are strictly increasing
in the order $-\varphi,\tau,-b_w\tau,\psi,b_w\tau,-\tau,\varphi$,
as expansion of the displayed determinants shows.
At $q=2$ their only coincidence is the order-nine classes
$-b_w\tau$ and $-\varphi$; their Smith groups are respectively
$C_9$ and $C_3^2$.
For the first of these, the simple-coroot matrix
$-2[b_w\tau]_{\rm coroot}-I$ has determinant $-9$ and its
upper-left three-by-three minor is one.
Consequently $T_\epsilon$ has the actual class
$\epsilon\tau$, and $T_{2,\epsilon}$ has the actual class
$\epsilon\varphi$.  Their Smith structures are verified below.
Under the transpose-dual convention the normalized root operators
are the inverse $\tau^{-1}$ and $\varphi^{-1}$.
All the subsequent centralizer and orbit arguments retain this
inverse convention explicitly.
\begin{lemma}[Exhaustion of the abelian triality root sources]
\label{lem:triality-abelian-root-exhaustion}
Let $s$ be the canonical three-prime dual parameter of $\theta$.
For $U=T_\epsilon$, the only root systems of $C_{G^*}(s)$ compatible
with $|Q|_3=1$ are
\[
 \varnothing,\qquad A_1,\qquad A_1^3,\qquad A_1^4.
\]
Their actual rational Weyl stabilizers are respectively
$1,C_2,C_2,V_4$.  In $A_1^3$ Frobenius cycles all three components;
in $A_1^4$ its component orbits have sizes one and three.
The corresponding rational rank-one factors have field sizes $q$
and $q^3$.  The last case is precisely the nonzero rational
two-torsion class, so occurs only for odd $q$.
For $U=T_{2,\epsilon}$, necessarily $Q=1$ and the root system is empty.
These statements concern parameters that exist; at $q=2$ neither
torus has a three-prime parameter satisfying $|Q|_3=1$.
\end{lemma}
\begin{proof}
We use the actual $D_4$ root lattice, rather than a list of possible
abstract centralizers.  Put $u=\epsilon q$ and
$\varphi=r\tau$, where $r=(a_wb_w)^2$.
The two rational torus classes have normalized Frobenius
$\epsilon\tau$ and $\epsilon\varphi$ on the roots, respectively.
Transpose-dual conventions replace these operators by their inverses
and give the same argument.  In the simple-coroot basis the second
operator before multiplication by $\epsilon$ is
\[
 C_\varphi=
 \begin{pmatrix}
 0&-1&0&1\\1&-2&1&1\\1&-1&0&0\\0&-1&1&0
 \end{pmatrix},\qquad C_\varphi^3=I.
\]
The Smith factors of $uC_\varphi-I$ are $1,1,m,m$:
there is a two-by-two minor equal to one, every three-by-three
minor is $m$ times $0$, $\pm u$ or $\pm(u+1)$ or $\pm(u-1)$,
and the determinant is $m^2$.  This is literally the torus
$C_m^2$.  For $\tau$, the outer coroot three-cycle and the fixed
central coroot similarly give $C_{mn}\times C_n$.

For completeness the full $T_{2,\epsilon}$ Weyl group can also be
checked on these roots.  In natural coordinates put
\[
 i=\begin{pmatrix}0&1&0&0\\-1&0&0&0\\0&0&0&-1\\0&0&1&0\end{pmatrix},
 \qquad
 j=\begin{pmatrix}0&0&-1&0\\0&0&0&-1\\1&0&0&0\\0&1&0&0\end{pmatrix}.
\]
They commute with $\varphi$ and satisfy
$i^2=j^2=(ij)^2=-I$; $r$ cycles $i,j,-ij$ by conjugation.
They generate $Q_8\rtimes C_3$ of order $24$.
Conversely a signed permutation commuting with $\varphi$ and
fixing $e_1-e_2$ also fixes
$\varphi(e_1-e_2)=e_2-e_4$.
The shared coordinate forces it to fix $e_2$, then $e_1,e_4$;
even sign parity forces it to fix $e_3$.  The centralizer thus
injects into the set of $24$ roots, and has order at most $24$.
Hence its full group is $Q_8\rtimes C_3\simeq\mathrm{SL}_2(3)$,
with unique involution $-I$.

For $T_{2,\epsilon}$, $v_3(m)=1$ gives $D=U_3=U[3]$.
Fix a primitive cube root $\zeta_3$ and identify a vector
$c$ in the simple-coroot lattice modulo three with $h_c(\zeta_3)$.
In these coordinates the rational three-torsion is exactly
\[
 D=\{K(a,b)^{\mathsf t}:a,b\in\mathbb F_3\},\qquad
 K=\begin{pmatrix}1&0\\0&1\\1&-1\\1&1\end{pmatrix},
\]
since $u\equiv1\pmod3$ and $(C_\varphi-I)K=0$ modulo three,
with a two-dimensional kernel.  If $B$ has columns
$\alpha_1,\ldots,\alpha_4$ in natural coordinates, then
$BK(a,b)^{\mathsf t}=(a,-a+b,-a-b,-b)^{\mathsf t}$ modulo three.
The four coordinate forms are pairwise neither equal nor opposite;
therefore every root $\pm e_i\pm e_j$ restricts nontrivially to $D$.
In particular its connected algebraic centralizer is the torus.
Direct multiplication gives $B^{-1}wBK=K\bar w$ modulo three, for
$w=i,j,r$, with
\[
 \bar i=\begin{pmatrix}2&1\\1&1\end{pmatrix},\qquad
 \bar j=\begin{pmatrix}1&1\\1&2\end{pmatrix},\qquad
 \bar r=\begin{pmatrix}1&2\\0&1\end{pmatrix}.
\]
Here $\bar i,\bar j$ generate a quaternion group of order eight,
and $\bar r$ has order three and normalizes it.  Thus the full
$24$-element rational Weyl group acts faithfully on $D$.
An element centralizing $D$ normalizes its connected algebraic
centralizer, hence has trivial rational Weyl image and lies in $U$.
An element normalizing $D$ normalizes that same algebraic torus;
and an element normalizing the finite torus $U$ normalizes its
characteristic subgroup $D$.  This proves the literal identities
$\C_G(D)=U$ and $\N_G(D)=\N_G(U)$, even at $q=2$.
The $T_\epsilon$ identities were proved above on its compatible
three-primary generators.  Perfect torus duality transfers these
faithful actions between the primal and dual models.

Set $\Phi_s=\{\alpha:\alpha(s)=1\}$ and $W_s=W(\Phi_s)$.
The dual group is simply connected, so its semisimple centralizer
is connected.  Consequently torus duality and the toral Lang
equation identify the actual stabilizer, not just its order, as
\[
 Q=W_s^{\sigma},\qquad
 \sigma=\tau\ \hbox{or}\ \varphi,
 \qquad \sigma^3=1.
\]
Indeed a stabilizing Weyl lift centralizes $s$; conversely a
$\sigma$-fixed Weyl element in this connected centralizer has a
rational lift after correction in its connected torus.
The sign $\epsilon$ has no effect on conjugation of reflections.
The $\sigma$-orbits on the finite set $W_s$ have sizes one or three,
so
\[
 |Q|=|W_s^\sigma|\equiv |W_s|\pmod3.
\]
If $\Phi_s$ contains two nonproportional, nonorthogonal roots,
their reflections generate an $A_2$ Weyl subgroup of order six.
Thus $3$ divides $|W_s|$ and also $|Q|$, contrary to maximality.
All distinct surviving root lines are
therefore pairwise orthogonal, and $\Phi_s=A_1^k$ with $k\le4$.

For $T_\epsilon$ the positive-root $\tau$-orbits are
\[
\begin{gathered}
 \{e_1+e_2\},\quad\{e_1+e_3\},\quad\{e_2-e_3\},\\
 \{e_1-e_2,e_3-e_4,e_3+e_4\},\\
 \{e_1-e_3,e_2-e_4,e_2+e_4\},\\
 \{e_1-e_4,e_2+e_3,e_1+e_4\}.
\end{gathered}
\]
No two roots in the first line are orthogonal; each other line
consists of three orthogonal roots.  A stable orthogonal subsystem
therefore contains at most one singleton and at most one
three-orbit.  This proves $k=0,1,3,4$.  Its Weyl group is $C_2^k$,
and its fixed subgroup has one independent involution for each
component orbit, giving exactly the stated $Q$.
The two $C_2$ cases are the rational conjugates of
$\langle b_w\rangle$ and $\langle a_w\rangle$.
The displayed root orbits also identify their rational field sizes.
Root negation only inserts an inner rank-one Weyl twist, so the
minus convention changes the torus orientation, not these field sizes.

The torus $C_m^2$ has odd order.  The involution $-I$ acts by
inversion and fixes only its identity.  A nonidentity parameter
therefore has a stabilizer of odd order, hence $1$ or $C_3$;
the latter is excluded
by $|Q|_3=1$.  If an orthogonal root subsystem were nonempty,
the product of the reflections in any component orbit would be
a nonidentity element of $W_s^\varphi$.  Therefore $Q=1$ also
forces $\Phi_s=\varnothing$.

In the $A_1^4$ case, if $P(D_4)$ is the character lattice and
$\mathbb Z\Phi_s$ the orthogonal-root lattice, then
$2P(D_4)\subseteq\mathbb Z\Phi_s$.
For the frame $\{e_2-e_3,e_2+e_3,e_1-e_4,e_1+e_4\}$ this follows from the two
conditions that the coordinates on each of its disjoint pairs
have equal parity; every orthogonal frame is Weyl-conjugate to it.
Thus $s^2=1$.  In odd characteristic the three nonzero torus
two-torsion points are rational-Weyl conjugate by
\eqref{trial-eq-1}, and direct substitution of $h_2(-1)$ gives
exactly $A_1^4$.  In characteristic two there is no nonidentity
semisimple two-torsion.  Finally $q=2$ gives $n=m=3$;
$T_\epsilon=C_9\times C_3$ and $T_{2,\epsilon}=C_3^2$ have
only the identity three-prime point, whose stabilizer has order
divisible by three.  This proves the stated small-field exclusion.
\end{proof}

For $T_{2,\epsilon}$ the relative Weyl group is $\mathrm{SL}_2(3)$;
its nonidentity semisimple stabilizers are $1$ or $C_3$, so $Q=1$.
The dual centralizer is a torus, giving a BR source consisting of
$\theta\Irr(D)$.  Every three-lift remains regular: a nontrivial
three-prime root value cannot be cancelled by a three-power value.
Thus the global and local labels are respectively
\begin{equation}
 \pm R_U^G(\theta\eta_t),\qquad
 \operatorname{Ind}_U^{\N_G(U)}(\theta\eta_t),
 \qquad t\in D^*.
 \label{trial-eq-10}
\end{equation}
There are nine of each.  BR and Lemma~\ref{trial-toral} identify the actual
block.  The local degree has three-valuation $v_3(24)=1$, which equals
$v_3(|\N_G(U)|)-v_3(|D|)$; Jordan degrees give the corresponding
global height zero.  Canonical torus duality proves the common scalar
$p^{-1}$ action, including any Weyl return to the base parameter.

For $T_\epsilon$ the possible $Q$ are $1,C_2,V_4$.
Here is a literal root verification of their centralizers.
Write $\theta(x,y)=\exp(2\pi i(ix/(mn)+jy/n))$.
The transpose-dual pairing used in Lemma~\ref{trial-dual} gives
\[
 i\equiv\epsilon(2X-mY)\pmod{mn},\qquad
 j\equiv\epsilon(-X+2Y)\pmod n
\]
for the dual point $Xv^\vee/(mn)+Ye_2/n$.
Consequently its simple-root values satisfy
\[
 \alpha_1(s)=z:=\exp(2\pi i\epsilon i/(mn)),\quad
 \alpha_3(s)=z^{q^2},\quad\alpha_4(s)=z^{\epsilon q},\quad
 \alpha_2(s)=\exp(2\pi i\epsilon j/n).
\]
Up to rational Weyl conjugacy, a noncentral order-two stabilizer
is generated by $b_w$ or $a_w$.
For $Q=\langle b_w\rangle$, invariance gives $j=0$.
Apart from $\alpha_2$, the positive-root values have exponents
\[
 1,q^2,\epsilon q\quad\text{(each twice)},\qquad
 1+q^2,\ 1+\epsilon q,\ q^2+\epsilon q,\qquad
 m\quad\text{(twice)}
\]
in $z$. The first three exponents are units modulo $mn$, and
each middle exponent has greatest common divisor at most two
with $mn=q^3-\epsilon$. Extra roots therefore force either
$z^2=1$ or $z^m=1$. The first nontrivial case is the involution
with root system $A_1^4$ and stabilizer $V_4$; the second nonidentity
case gives $A_2$ and a returning order-three Weyl element. Neither occurs
when $Q=C_2$, so the root system is exactly $A_1$.
For $Q=\langle a_w\rangle$, invariance gives
$i\equiv0\pmod n$, $2i\equiv0\pmod{mn}$, hence $i=0$
because $m$ is odd. The three outer roots then have value one.
All other positive roots have coefficient one on $\alpha_2$,
except the highest root, whose coefficient is two.
Thus the root system is exactly $A_1^3$ unless $s=1$ or $s$
is the involution; those have stabilizer divisible by three or
$V_4$, respectively.
A stabilizer generated only by $w_0$ cannot occur: $w_0$ fixes
$\theta$ only when $\theta^2=1$, and on nonzero torus two-torsion
the displayed matrices act through $\mathrm{SL}_2(2)$, with
stabilizer preimage $V_4$ in $D_{12}$.
Finally, if $Q=1$ the root system is empty. Otherwise triality
preserves its inherited positive system, whose nonidentity
longest Weyl element is rational and lies in $Q$.
This exhausts the allowed stabilizers, including characteristic two.
The torus, $A_1$, and $A_1^3$ centralizers are proper Levis;
their rational nontrivial factors are $A_1(q)$ and $A_1(q^3)$.
The full-rank $A_1^4$ involution centralizer is handled separately
below by KM, rather than BR.
After a three-lift the label set is
\begin{equation}
 \{(t,\rho):t\in D^*/Q,\quad\rho\in\Irr(Q_t)\}.\label{trial-eq-11}
\end{equation}
Each surviving order-two factor contributes the two global rank-one
unipotents $1,\St$, matched in degree order with trivial and sign.
At a nonzero three-primary rank-one parameter only the toral label
survives.

The BR source for $Q=1,C_2$ is exactly one block, the central
three-prime twist of the principal block in $\E_3(M,1)$.
Here is a certificate for the uniqueness claim.
Pull $M$ back to the simply connected primal model and apply
KM Theorem~7.12(a); three is good for its type-$A_1$ factors and no
triality component occurs.  Every block in $\E_3(M,1)$ has an
$e$-cuspidal good pair with unipotent inducing character, since
Lusztig induction preserves the three-prime semisimple label.
The only $e$-cuspidal unipotent pair in each rational rank-one factor
is the appropriate torus with its trivial character: both $1$ and
$\St$ have nonzero restriction to that torus.
For the $F$-cycled $A_1^3$ there is no proper nonempty
$F$-stable subcollection of components.
Every such block therefore contains the same pair
$(U_3,b_U(1))$, so all are the same principal block.
BR and Lemma~\ref{trial-toral} prove membership and exhaustion in \eqref{trial-eq-11}.
Every centralizer of a three-lift retains the same torus three-part;
its unipotent degrees are powers of $q$.  Equation \eqref{trial-eq-6} therefore
proves height zero for every label in \eqref{trial-eq-11}.

For $Q=V_4$ the parameter is an involution and $q$ is odd.
There is one such conjugacy class, because inversion fixes it and
$D_{12}$ is transitive on the three nonzero torus two-torsion points.
The root system $A_1^4$ is full rank and is not a proper Levi.
BR is not applied to it.
KM Lemma~6.13 and Table~9 instead prove that $\E_3(G,s)$ is one
block, with toral maximal pair and relative group $A_1\times A_1$.
The rational factors have field sizes $q,q^3$, so tensor rank-one
Jordan decomposition proves exactly \eqref{trial-eq-11}, with the four unipotent
degree products $1,q,q^3,q^4$.

The local construction needs an invariant extension, not just an
existence assertion.  Write
$\theta(x,y)=\exp(2\pi i(ix/(mn)+jy/n))$.
For $Q=\langle b_w\rangle$, invariance gives $j=0$;
the character kills the $\alpha_2$ coroot torus and has a canonical
extension to the rank-one Levi trivial on its derived subgroup.
For $Q=\langle a_w\rangle$, invariance gives
$i\equiv0\pmod n$, $2i\equiv0\pmod{mn}$ and hence $i=0$,
since $m$ is odd.  The character similarly extends trivially on the
rational $A_1(q^3)$ derived subgroup.
These extensions kill the corresponding Tits-lift squares and are
preserved by field maps and the $V_4$ normalizer of the reflection.

For the involution extension take the four orthogonal roots
\[
 \alpha_2,\quad e_1+e_4,\quad e_1-e_4,\quad e_2+e_3.
\]
Their coroot inclusion has determinant two and diagonal $\mu_2$
kernel in the simply connected primal model.
The rational covering image is
$\mathrm{SL}_2(q^3)\circ\mathrm{SL}_2(q)$ and has quotient $C_2$.
On its torus the map is
\begin{equation}
 (u,v)\longmapsto (z,y)=(u^{1+\epsilon q},u^mv).\label{trial-eq-12}
\end{equation}
Since $\gcd(q^3-\epsilon,q+\epsilon)=2$, its image has index two,
with kernel $(-1,-1)$.
The quadratic character of the first coordinate is trivial on the
image, so extends as the unique nontrivial character of that $C_2$
quotient.  It is field-fixed and restricts to the actual local inertia
group $\N_G(T)_\theta=\N_{\mathbf H^F}(T)$.

The dual simply connected centralizer has the diagonal two-kernel;
the corresponding adjoint primal subsystem has the even-sign kernel
of order eight.  Their rational kernels and cokernels are two-groups,
so their maps give isomorphisms of three-primary tori only; no block
invariance under arbitrary central isogenies is inferred.
The rational factors of these tori are $C_{3^{a+1}}$ and $C_{3^a}$.
On these factors the two Weyl signs are independent and the field
acts by scalar multiplication.  Any chosen isomorphism between
corresponding cyclic three-factors commutes with these actions.
For this sole field-fixed involution block this suffices to match
the global and local parameter sets \eqref{trial-eq-11}.

For all $Q$, twist away the canonical extension just constructed.
The local inertia quotient by $U_{3'}$ is $D\rtimes Q$ by
Schur--Zassenhaus.  Its Clifford labels are \eqref{trial-eq-11}.
$Q$ acts faithfully on $D$, so $\C_{D\rtimes Q}(D)=D$;
Brauer's first main theorem gives one three-block.
Fong--Reynolds therefore places all these characters in the
prescribed local block.  Their heights are zero, since their
inertia degrees are prime to three and the global local induction
index has exactly the three-part of $\N_G(U)/D$.
For $Q=C_2$ its $D_{12}$ normalizer is $V_4$ and centralizes $Q$,
so every Weyl return fixes its two internal labels.
For the involution an inner correction by $D$ makes a chosen
complement field-fixed without changing characters.
Hence the literal field action on \eqref{trial-eq-11} is $t\mapsto p^{-1}t$,
with every internal $1,\St$ and trivial/sign label fixed, on both
sides.  This proves ordinary blockwise equivariance.

One can also read the sizes and the two distinct rank-one cases
directly from \eqref{trial-eq-2}.  On $D=C_{3^{a+1}}\times C_{3^a}$, the
$+1$ and $-1$ eigensubgroups of $b_w$ have orders $3^{a+1}$
and $3^a$, respectively: the first is given by $y=x/2$ modulo
$3^a$ and the second by $x=0$.
For $a_w$ these orders are reversed: its positive eigensubgroup is
$x=3y/2$ and its negative eigensubgroup is $y=0$.
Accordingly the numbers of labels in \eqref{trial-eq-11} are
\begin{equation}
 \begin{array}{c|c}
 Q & |\Irrz(B)|=|\Irrz(b)|\\ \hline
 1 & 3^{2a+1}\\
 \langle b_w\rangle & 3^{a+1}(3^a+3)/2\\
 \langle a_w\rangle & 3^a(3^{a+1}+3)/2\\
 V_4 & (3^{a+1}+3)(3^a+3)/4 .
 \end{array}\label{trial-eq-17}
\end{equation}
These equations are consequences of the block membership proof,
not a substitute for it.  They distinguish the $A_1(q)$ and
$A_1(q^3)$ factors and remain valid for $a=1$.

\subsection{Exhaustion, a fixed normalizer, and the original iAM clauses}

For a nonprincipal nonabelian three-block, the ordinary weight
classification has three conjugacy classes of weights.
Its extraspecial radical case contributes exactly one class;
all remaining possibilities are Sylow radicals.
There is consequently a Sylow weight.
Its canonical block in $P\C_G(P)$ has defect $P$. Ordinary Brauer block induction gives Sylow defect for the global block, as in \cite[proof of Proposition~5.25]{Sch}.
The principal block already has Sylow defect.
Thus every noncyclic defect occurs in the preceding sections.
Cyclic-defect blocks are covered by the published odd-prime cyclic
block theorem~\cite{KS16}; their known proof is not repeated here.

Fix a defect group $D$ and use one subgroup $M_D=\N_G(D)$ for all
blocks with that defect.  The explicit matches above commute with
each block stabilizer.  On each orbit of blocks under $\Aut(G)_D$
choose one such match and transport it to the orbit.
Block-stabilizer equivariance makes this well-defined, giving
\begin{equation}
 \Omega_D:\coprod_{B\in\Bl(G\mid D)}\Irrz(B)
 \longrightarrow
 \coprod_{b\in\Bl(M_D\mid D)}\Irrz(b),\label{trial-eq-13}
\end{equation}
which is $\Aut(G)_D$-equivariant and respects every actual Brauer
correspondence.  This is a union with one fixed normalizer; a
block-dependent choice of local subgroup is not used.
For radical subgroups which are not block defects use the empty correspondence;
for $D=1$ use $M_D=G$ and the identity.

We finish by checking the original formulation, including its trace
clause, rather than relying on an asserted bridge between formulations.
Fix $\chi\in\Irrz(B)$, set $\psi=\Omega_D(\chi)$ and
\[
 \mathcal A=\Aut(G)_\chi,
 \qquad\mathcal H=\N_{\mathcal A}(D).
\]
Frattini gives $\mathcal A=G\mathcal H$,
$\mathcal H\cap G=M_D$, and
$\mathcal H/M_D=\mathcal A/G$ cyclic.
Both characters extend across this quotient.  Explicitly, if $x$ lifts
its generator of order $r$ and $T$ implements $x$ on an irreducible
representation $\rho$, Schur's lemma gives
$T^r=c\rho(x^r)$; rescale $T$ to make $c=1$.
Then $\widehat\rho(gx^i)=\rho(g)T^i$ is a genuine representation.

The covering-block induction bijection for an abelian normal quotient
matches blocks above $b$ in $\mathcal H$ with blocks above $B$ in
$\mathcal A$; its intermediate compatibility is
\cite[Lemma~2.3]{A19}, using \cite[Theorem~9.28]{Nav98}.
All linear quotient characters act transitively on covering blocks.
Choose an extension $\widehat\chi$ and twist an extension of $\psi$
by a quotient-linear character so its block induces
$\operatorname{bl}(\widehat\chi)$.
For every $G\le J\le\mathcal A$, put
$\mathcal H_J=\mathcal H\cap J=\N_J(D)$.
The restrictions of both extensions are irreducible.
Intermediate covering-block compatibility shows that the block of
$\widehat\psi|_{\mathcal H_J}$ induces a block covered by
$\operatorname{bl}(\widehat\chi)$.
Both this block and $\operatorname{bl}(\widehat\chi|_J)$ are
$\mathcal A$-invariant, since $J\lhd\mathcal A$ and
$\mathcal A=G\mathcal H$.  A covering block covers one orbit of
blocks, so
\begin{equation}
 \operatorname{bl}(\widehat\chi|_J)
 =\operatorname{bl}(\widehat\psi|_{\mathcal H_J})^J
 \qquad(G\le J\le\mathcal A).\label{trial-eq-14}
\end{equation}
Every character above $\chi$ in $J$ is this restriction times a
linear character of $J/G$.  Such twists commute with block induction
on class sums.  Thus \eqref{trial-eq-14} holds for every intermediate character,
not only the two chosen extensions.

Finally let $x\in\mathcal H$ be three-regular and suppose
$D\in\operatorname{Syl}_3(\C_G(x))$, as in
\cite[Definition~7.2]{Sp13}.  Set $J=\langle G,x\rangle$.
Its quotient $J/G$ has three-prime order.  The blocks in \eqref{trial-eq-14} have
defect $D$, and $\widehat\chi|_J$, $\widehat\psi|_{\mathcal H_J}$
have height zero.  Since $x$ centralizes $D$, it is still a Sylow
subgroup of $\C_J(x)$; moreover
\[
 \N_{\C_J(x)}(D)=\C_{\mathcal H_J}(x),\qquad
 |\C_J(x)|_{3'}\equiv|\C_{\mathcal H_J}(x)|_{3'}\pmod3.
\]
Put $L=\mathcal H_J$ and
$r=\operatorname{bl}(\widehat\psi|_L)$, and work over an
algebraically closed residue field $\mathbb F$ of characteristic three.
Since $D\lhd L$ is a defect group of $r$, choose a block $c$ of
$\C_L(D)$ occurring in $\Br_D(e_r)$. The restriction
$\Br_D:Z(\mathbb F L)\to Z(\mathbb F\C_L(D))$ is an algebra
homomorphism and $\lambda_c(\Br_D(e_r))=1$.
The centre of each block algebra has a unique residue-field character,
so on $Z(\mathbb F L)$ one has
$\lambda_r=\lambda_c\circ\Br_D$.
The terms of a local class sum whose elements do not centralize $D$
therefore contribute zero to $\lambda_r$.
Moreover Sylow conjugacy in $\C_J(x)$ gives
\[
 \operatorname{Cl}_J(x)\cap\C_J(D)=\operatorname{Cl}_L(x):
\]
if $x^u$ centralizes $D$, then $D^{u^{-1}}$ and $D$ are Sylow
subgroups of $\C_J(x)$, so correcting $u$ by an element of that
centralizer makes it normalize $D$ and hence belong to $L$.
Consequently
\[
 \lambda_r\bigl((\operatorname{Cl}_J(x)\cap L)^+\bigr)
 =\lambda_r(\operatorname{Cl}_L(x)^+).
\]
The block-induction class-sum formula in \eqref{trial-eq-14} thus gives
equality of the global central character and this local value.
Cancelling their three-parts, using height zero and
$|\C_J(x)|_3=|\C_L(x)|_3=|D|$, yields
\begin{equation}
 \left(\frac{|J|_{3'}\widehat\chi(x)}
 {|\C_J(x)|_{3'}\chi(1)_{3'}}\right)^*
 =\left(\frac{|\mathcal H_J|_{3'}\widehat\psi(x)}
 {|\C_{\mathcal H_J}(x)|_{3'}\psi(1)_{3'}}\right)^*.
 \label{trial-eq-15}
\end{equation}
Here star denotes reduction at a fixed prime above three.
Because $[J:\mathcal H_J]=[G:M_D]$, \eqref{trial-eq-15} is precisely
\begin{equation}
 \epsilon_\chi^*\widehat\chi(x)^*=
 \widehat\psi(x)^*,\qquad
 \epsilon_\chi\chi(1)_{3'}\equiv
 [G:M_D]_{3'}\psi(1)_{3'}\pmod3,
 \quad\epsilon_\chi\in\{1,2\}.\label{trial-eq-16}
\end{equation}
The genuine extension matrices have factor sets one on the full actual
finite groups.  They obey the multiplication identities for every
inner transversal, since they are representations.
The central section is the identity because $Z(G)=1$;
$\C_{\mathcal A}(G)=1$ and
$\C_{\mathcal A}(D)\le\mathcal H$.
Equations \eqref{trial-eq-13}--\eqref{trial-eq-16}, together with these genuine matrices, verify
the original iAM clauses for every three-block of rational triality.

\endgroup

\chapter{Character extensions and the fixed-defect correspondence}\label{mem:ending}

\section{The actual automorphism Schur group and the original trace condition}
\label{sec:schur-ending}

We now pass from the common global and local source representations to the character stabilizer in the actual automorphism group. The obstruction is treated on this entire group, including its inner subgroup.

\subsection{The finite source data}
Let $G$ be perfect and quasisimple with two-primary centre, and let
$\chi\in\Irr_0(B_0)$, $\psi\in\Irr_0(b_0)$, where
$B_0\in\operatorname{Bl}(G)$ and $b_0\in\operatorname{Bl}(M)$
have the same odd defect group $D$ and $b_0^G=B_0$.
Require the same central character $\omega$ on $Z=\Z(G)\leq M$.
Put $K=\ker\omega$, $N=G/K$, $M_0=M/K$ and
$B=\Aut(G)_\chi$.  The good-character stabilizer decomposition
is assumed in its actual form
\begin{equation}
 B/\Inn(G)=D_\chi\rtimes E_\chi,
 \qquad D_\chi\leq C_4\text{ or }V_4,
 \qquad E_\chi\leq
 \begin{cases}
 S_3\times C_f,&G=D_n(p^f),\\
 C_{2f},&G={}^2D_n(p^f).
 \end{cases}
 \label{schur-eq-1}
\end{equation}
Here $E_\chi$ is an actual complement modulo inner automorphisms,
and $\chi$ has a genuine extension to $GE_\chi$.
In untwisted rank greater than four the diagram projection lies
in $C_2$. In twisted type the defining Frobenius is
$F=F_p^f\gamma$. The restriction kernel in
\cite[Section~2.2]{Sp25} is $\langle F\rangle$; the algebraic
field--diagram centralizer is
$\langle F_p\rangle\times\langle\gamma\rangle$.
Thus the actual companion group is cyclic of order $2f$,
with $F_p^f=\gamma$ and $F_p^{2f}=1$. This calculation applies
in both characteristics. It retains the defining-period
word, including when $f$ is even.
Let $\widetilde G$ be a regular overgroup and
$T=\widetilde G_\chi$, with genuine diagonal extensions
$\chi_T$, $\psi_{T_0}$, where
$T_0=\N_T(Q)$, $M=\N_G(Q)$ and $Q$ is characteristic in their
common odd defect group $D$.
The complete diagonal equations are part of the input:
\begin{equation}
 \bl_U(\chi_T|_U)
       =\bl_{\N_U(Q)}(\psi_{T_0}|_{\N_U(Q)})^U
                   \qquad(G\leq U\leq T).
 \label{schur-eq-2}
\end{equation}
All named groups are the actual finite groups.  In particular
$\C_T(G)=\Z(\widetilde G)$ and the diagonal quotient induced by
$T$ in $B$ is $D_\chi$.

The full source comparison supplies associated projective
representations on $X=\widetilde G_\chi GE_\chi$ and its actual
local group, with the same factor set and the same scalar action
on $\C_X(G)=\Z(\widetilde G)$.  Their restrictions to $T,T_0$
are the prescribed genuine diagonal extensions.  Their restrictions
to the companion inertias are genuine.  This is the common-factor
construction proved in Section~\ref{sec:finite}, rather than equality of
cohomology classes alone.  Its quotient-linear covariance is
required for all linear characters of $\widetilde G/G$.
Denote the common scalar on $z\in\Z(\widetilde G)$ by $v(z)$.
Use the standard relative-diagonal normalization of that
construction:
\begin{equation}
 P_X(t x)=D_T(t)P_X(x),\qquad
 P'_X(t_0h)=D'_{T_0}(t_0)P'_X(h)
            \quad(t\in T,\ t_0\in T_0).
 \label{schur-eq-2a}
\end{equation}
It follows from the actual product formula $P_X(te)=D_T(t)U(e)$
and its local Frattini-companion formula.  Mere genuineness
of the restrictions to $T,T_0$ would not replace \eqref{schur-eq-2a}.
Let $B_Q=\N_B(Q)$; the local image is this whole group.
The fixed-defect correspondence is assumed equivariant under
$\Aut(G)_D$, with $\psi=\Omega_D(\chi)$.  These facts give
\begin{equation}
 B=\Inn(G)B_Q,
 \qquad B_Q=(M/Z)\Aut(G)_{D,\chi}.
 \label{schur-eq-3}
\end{equation}

\begin{lemma}[Perfect central quotients]
\label{schur-lem:perfect}
The subgroup $K$ is $B$-invariant, $N$ is perfect,
$\Z(N)=Z/K$, and $B$ acts faithfully on $N$.  Its action on
$\Z(N)$ is trivial.  An odd subgroup of $G$ is identified
uniquely with its image in $N$ whenever its full preimage is its
product with $K$.
\end{lemma}
\begin{proof}
Stability of $\chi$ preserves $\omega$ and hence $K$.
If an automorphism fixes $G/K$, then
$g\mapsto a(g)g^{-1}\in K$ is a homomorphism, because $K$
is central.  Perfectness makes it trivial.  The same argument
with conjugation by a lift of a central element of $N$ gives
$\Z(N)=Z/K$.  The descended central character is faithful on
this centre; its stability forces $B$ to fix each central
element individually.  Finally the preimage of an odd subgroup
is a direct product with the central two-group $K$.  Its odd
Hall subgroup is unique.  This proves the last statement and
the literal compatibility of the $Q,D$ normalizers with the
central quotient.
\end{proof}

\begin{lemma}[The local image from fixed-defect equivariance]
\label{schur-lem:local-image}
Equation \eqref{schur-eq-3} holds and $\psi$ is invariant under the entire
$B_Q$.  In particular no proper companion image replaces
$B_Q$ in the Schur construction.
\end{lemma}
\begin{proof}
Every element of $B$ fixes the block of $\chi$.  Its defect
groups are $G$-conjugate, so block Frattini gives
$B=\Inn(G)\Aut(G)_{D,\chi}$.  Since $Q$ is characteristic
in $D$, this proves $B=\Inn(G)B_Q$.
If $h\in B_Q$, choose $g\in G$ so that
$e=\operatorname{Int}(g)h$ normalizes $D$.  It fixes $\chi$
because inner automorphisms do.  It also normalizes $Q$,
as does $h$, hence $g\in\N_G(Q)=M$.  This gives
$B_Q=(M/Z)\Aut(G)_{D,\chi}$ literally.
Equivariance of the fixed-defect correspondence shows that
$\psi^e=\psi$.  Its invariance under inner elements of $M$
then gives $\psi^h=\psi$.  This proves the full local inertia
assertion using block Frattini and the specified equivariance.
\end{proof}

\begin{lemma}[The obstruction is two-primary on the actual automorphism group]
\label{schur-lem:two}
The common projective pair descends to $B$ and $B_Q$, with a
common finite factor set $\beta$ on $B$.  Its class is killed
by $|Z|\,|D_\chi|$.  There is a simultaneously rephased pair
with a common cocycle $\alpha$ taking values in a finite group
$\mu_{2^e}$, and with $\alpha|_{E_\chi\times E_\chi}=1$.
\end{lemma}
\begin{proof}
Choose a section of $X\to B$ whose entries on the induced
diagonal group lie in $T$, whose local entries lie in the
actual local upper, and whose entries on $E_\chi$ are the
chosen actual companion elements.  The kernel is
$\Z(\widetilde G)$ and both projective models have the same
scalar $v$ on this kernel.  Composing with the section gives
projective matrices $P,P'$ on $B,B_Q$.
If the multiplication word of two section entries has central
factor $z$, the quotient cocycle is the original common factor
times $v(z)$.  The local expression is identical.  All these
values are roots of unity: the original common factor consists
of linear characters of finite quotients, and $v$ is a central
character of a finite representation.  Thus $\beta$ is finite.

Set $U=\Inn(G)E_\chi\leq B$.  The genuine extension to
$GE_\chi$ kills $K$ and therefore factors through
$(G/K)E_\chi$.  The action of $E_\chi$ on $Z/K$ is trivial
by Lemma~\ref{schur-lem:perfect}.  Thus $\beta|_U$ is the pushout,
by the faithful descended central character $\bar\omega$,
of the central extension
\begin{equation}
            1\longrightarrow Z/K\longrightarrow
                 (G/K)E_\chi\longrightarrow U\longrightarrow1.
 \label{schur-eq-4}
\end{equation}
The unquotiented kernel $Z$ need not be central in $GE_\chi$;
the quotient by $K$ is essential here.  Its class is killed
by $|Z/K|$, and hence by $|Z|$.  Restriction followed by
corestriction on $H^2(B,\mathbb C^\times)$ is multiplication
by $[B:U]=|D_\chi|$.  Hence $|Z|\,|D_\chi|[\beta]=0$.
This assertion is on $B$, including its inner subgroup.  When
$\omega\ne1$, \eqref{schur-eq-4} need not be an inflated outer cocycle.

Let $\mu_{2^\infty}$ be the two-primary roots of unity and
$A_0=\mathbb C^\times/\mu_{2^\infty}$.
Multiplication by two is an automorphism of $A_0$ and of its
cohomology.  The two-primary class $[\beta]$ therefore has
zero image in $H^2(B,A_0)$ and lifts to
$H^2(B,\mu_{2^\infty})$.  On $E_\chi$ its image in
$H^2(E_\chi,\mathbb C^\times)$ is zero, because the companion
extension is genuine.  The possible kernel here is the image
of $H^1(E_\chi,A_0)$.  That group has odd exponent: it consists
of finite homomorphisms into $A_0$, whose torsion is odd-primary.
But $H^2(E_\chi,\mu_{2^\infty})$ is two-primary.  Its
connecting image is consequently zero.
Thus the lifted class restricts to zero already with
$\mu_{2^\infty}$ coefficients.  Trivialize that restriction,
extend its cochain to $B$, and rephase both matrices by the
same extended cochain.  The finite set of resulting cocycle
values lies in some $\mu_{2^e}$.

All rephasing scalars can be chosen to be roots of unity.
Indeed if two finite cocycles differ by the coboundary of $u$,
then the finite-order relation of every $a\in B$ implies that
$u(a)^{\operatorname{ord}(a)}$ is a root of unity, after
$u(1)=1$ is imposed.  Therefore $u(a)$ itself is a root of
unity.  This also shows that the rephased matrices are realized
over a sufficiently large splitting field.
\end{proof}

\begin{proposition}[A Schur group with its abstract perfect base]
\label{schur-prop:schur}
After enlarging $\mu_{2^e}$ by finitely many two-primary roots,
write $C=\mu_{2^e}$ and put
\begin{equation}
 A=B\times C,
 \qquad (a,c)(b,d)=(ab,cd\alpha(a,b)).
 \label{schur-eq-5}
\end{equation}
This finite group contains $N=G/K$ as a normal subgroup and
$H=\pi^{-1}(B_Q)$ contains $M_0$ as its actual intersection
with $N$.  The genuine representations
\begin{equation}
 \Pi(a,c)=cP(a),\qquad \Pi'(h,c)=cP'(h)
 \label{schur-eq-6}
\end{equation}
extend $\chi$ and $\psi$ on those embedded bases.
Moreover
\begin{equation}
 \C_A(N)=\Z(A)=C,
 \qquad A/\Z(A)=B,
 \qquad H=\N_A(Q_0)=M_0\N_A(D_0),
 \label{schur-eq-7}
\end{equation}
where $Q_0,D_0$ are the images of $Q,D$.
The centre character of both representations is
$\nu(1,c)=c$.
\end{proposition}
\begin{proof}
Let $\rho$ afford $\chi$.  For every $g\in G$, there is a
scalar $\lambda_g$ such that
\begin{equation}
                 \rho(g)=\lambda_g P(\operatorname{Int}(g)).
 \label{schur-eq-8}
\end{equation}
The initial quotient section has this property; simultaneous
rephasing preserves it.  Multiplying \eqref{schur-eq-8} gives
\begin{equation}
 \lambda_{gh}=\lambda_g\lambda_h
       \alpha(\operatorname{Int}(g),\operatorname{Int}(h)).
 \label{schur-eq-9}
\end{equation}
Modulo $\mu_{2^\infty}$ this is a homomorphism from the
perfect group $G$ to an abelian group.  It is trivial.
Consequently every $\lambda_g$ is two-primary, and the
finitely many such scalars can be included in $C$.
Equation \eqref{schur-eq-9} makes
\begin{equation}
                  i(gK)=(\operatorname{Int}(g),\lambda_g)
 \label{schur-eq-10}
\end{equation}
a homomorphism.  Its kernel is exactly $K$: if its first
coordinate is one, then $g\in Z$ and its second coordinate
is $\omega(g)$.  This embeds the abstract perfect group $N$,
whether or not its affording representation is faithful.
The simultaneous local construction and the common central
scalar give the same $\lambda_m$ for $m\in M$, so \eqref{schur-eq-6}
restricts to $\rho$ and to a representation affording $\psi$
on the respective embedded bases.

The preimage of $\Inn(G)$ under $\pi:A\to B$ is $C i(N)$.
Its derived subgroup is $i(N)$, since $N$ is perfect and $C$
is central.  Hence $i(N)$ is normal in $A$.
Conjugation by a lift of $a\in B$ induces $a$ on $N/\Z(N)$.
Its difference from the prescribed automorphism of $N$ is a
central homomorphism $N\to\Z(N)$, which is trivial by
perfectness.  Its action on $N$ is therefore exactly $a$.
Lemma~\ref{schur-lem:perfect} gives faithfulness of this action.
An element centralizing $N$ thus has first coordinate one,
so it lies in $C$.  Conversely $C$ is central.  This proves
the first two equations in \eqref{schur-eq-7}, without embedding $N$ into
the character's matrix group when $\chi=1$.

The exact action on $N$ and Lemma~\ref{schur-lem:perfect} identify
the preimage of $B_Q$ with $\N_A(Q_0)$.  Its intersection
with $N$ is precisely $M_0$, and \eqref{schur-eq-3} gives $A=NH$.
The local character is $H$-invariant.  Its block has defect
$D_0$, and defect conjugacy inside $M_0$ gives
$H=M_0\N_H(D_0)$.  Since $Q_0$ is characteristic in $D_0$,
$\N_A(D_0)\leq H$.  Thus the last equation of \eqref{schur-eq-7} follows.
The scalar statement is immediate from \eqref{schur-eq-6}.
\end{proof}

\begin{lemma}[The central Sylow subgroup is in the actual Schur quotient]
\label{schur-lem:sylow}
For $\ell\geq5$, the Sylow $\ell$-subgroup of $A/N$ is
central and cyclic.  Every normal subgroup of $A/N$ has a
unique characteristic Hall $\ell'$-subgroup.  This remains
true, with centrality sufficient and cyclicity possibly lost,
after any further finite central scalar extension.
\end{lemma}
\begin{proof}
We have the exact central extension
\begin{equation}
 1\longrightarrow C/i(\Z(N))\longrightarrow A/N
       \longrightarrow D_\chi\rtimes E_\chi\longrightarrow1.
 \label{schur-eq-11}
\end{equation}
Its kernel is a two-group. In untwisted type, a Sylow
$\ell$-subgroup of $E_\chi\leq S_3\times C_f$ has trivial
diagram projection and is central and cyclic. In twisted
type $E_\chi\leq C_{2f}$ is cyclic, so its Sylow
$\ell$-subgroup is likewise central and cyclic.
In both cases its action on $D_\chi$
is trivial: the automorphism groups of subgroups of $C_4,V_4$
have order divisible only by two and three.  Thus a Sylow
$\ell$-subgroup of $D_\chi\rtimes E_\chi$ is central cyclic.

In a central extension by a two-group, an $\ell$-element $x$
above this Sylow subgroup satisfies $[x,y]\in C$ for all
$y$.  The commutator is central and
$[x,y]^{|x|}=1$.  Its order divides both a two-power and an
$\ell$-power, so it is one.  The Sylow subgroup upstairs is
central, and is isomorphic to the cyclic Sylow subgroup
downstairs.

More generally, in a central extension of any group having
central cyclic Sylow $P$, the preimage of $P$ is generated by
the central kernel and one generator lift and is abelian.
For an $\ell$-element $x$ there and any $y$, write $y$ as
commuting $\ell$ and $\ell'$ parts.  Its $\ell$ part belongs
to that abelian preimage.  The remaining central commutator
has order dividing both $|x|$ and $|y_{\ell'}|$, so is one.
Hence the lifted Sylow subgroup is central even if the new
scalar kernel has an $\ell$-part.

A finite group with central Sylow $\ell$-subgroup is a direct
product of it with a Hall $\ell'$-subgroup by
Schur--Zassenhaus.  The complement is unique, since an
$\ell'$-group has no nontrivial homomorphism into the central
$\ell$-group.  The same statement inside each normal subgroup
gives its characteristic Hall subgroup.
\end{proof}

The central Sylow assertion concerns the quotient $A/N$. We first transfer the diagonal block equations to this group and then apply the outer block correction.

\begin{lemma}[Diagonal class-sum transfer, including every smaller subgroup]
\label{schur-lem:diagonal}
Let $J$ be the preimage in $A$ of the induced diagonal group
$\Aut_T(G)\leq B$.  The two extensions in \eqref{schur-eq-6} satisfy
\begin{equation}
 \bl_V(\Pi|_V)=\bl_{\N_V(Q_0)}(\Pi'|_{\N_V(Q_0)})^V
                         \qquad(N\leq V\leq J).
 \label{schur-eq-12}
\end{equation}
This statement does not require $J/N$ to be abelian.
\end{lemma}
\begin{proof}
The subgroup $K$ is central in $T$ and is killed by both
diagonal extensions.  First take their central-quotient
representations on $T/K,T_0/K$.  Their equations \eqref{schur-eq-2} descend
to these groups.  The quotient is by a central $\ell'$-group;
the corresponding group algebras are the kernel-trivial
idempotent corners.  Brauer maps and block induction commute
with this corner because the central averaging factor is an
$\ell$-adic unit.

Fix $x\in J$ and let $a=\pi(x)$.  Choose $t\in T/K$ with
the same action $a$ on $N$.  Form the actual finite subgroup
\begin{equation}
 F_x=\langle\{(n,i(n)):n\in N\},(t,x)\rangle
       \leq (T/K)\times A.
 \label{schur-eq-13}
\end{equation}
The two projections are onto $\langle N,t\rangle$ and
$\langle N,x\rangle$, are injective on the displayed normal
copy of $N$, and have central kernels.  Indeed a kernel
element in the second factor centralizes $N$ and lies in $C$;
a kernel element in the first factor lies in the centralizer
$\Z(\widetilde G)/K$.  Their normalizers of the displayed
$Q_0$ are corresponding projection preimages, since the two
actions on $N$ coincide.

The pullbacks of the two global genuine representations to
$F_x$ restrict identically and irreducibly to $N$.  Their
ratio is consequently a linear scalar character $\delta_x$
trivial on $N$.  Its local ratio is the identical character.
Here is the pointwise verification of the last assertion,
rather than a cohomological inference.  For a local element
$(u,y)\in F_x$, write $y=(b,c)$ and choose its quotient
section entry $s(b)\in T_0$.  If $u=z s(b)$, the diagonal
source models give $v(z)P_0(b)$ on both sides, whereas the
Schur models give $c f(b)P_0(b)$ on both sides; $f$ is the
single simultaneous rephasing cochain from
Lemma~\ref{schur-lem:two}.  Both ratios are exactly
$c f(b)/v(z)$.  Thus $\delta_x$ is common locally as well.

For \emph{every} $w\in F_x$, its conjugacy class maps
bijectively to the conjugacy classes of both projections.
Surjectivity follows by lifting conjugators.  For injectivity,
$F_x/N$ is cyclic, so every commutator belongs to the embedded
$N$.  A commutator killed by either projection is consequently
one, because that projection is injective on $N$.  Thus the
two centralizers of each projection have the same full
preimage in $F_x$; their class sizes agree.  The local
normalizers are also full preimages, so these same bijections
identify each class intersection with the local normalizer
and its decomposition into local classes.  This argument
applies also when the image of $w$ does not generate $F_x/N$.

On each such class the scalar ratio is the single unit
$\delta_x(w)$.  The degrees stay equal to the base degrees.
For a union of local classes the central-function expression
is $\bigl(\sum_y\theta(y)/\theta(1)\bigr)^*$, with the
sum over that union.  Multiplication by the same unit
$\delta_x(w)$ therefore transports both sides of the
source induced-central-function identity supplied by \eqref{schur-eq-2}.
It proves the \emph{whole} block equation at
$\langle N,x\rangle$, rather than only its equation on
the generating class.

Now fix $N\leq V\leq J$ and put $H_V=V\cap H$.
We have $V=NH_V$ and $N\cap H_V=M_0$, because $A=NH$.
Restrictions of $\Pi$ and $\Pi'$ are genuine extensions
of their irreducible bases: any submodule invariant under
these intermediate groups is invariant under the base and
hence is either zero or the whole module.  Their restriction
multiplicities are exactly one.  The base blocks satisfy
$\bl_{M_0}(\psi)^N=\bl_N(\chi)$, and
$\C_V(D_0)\leq\N_V(Q_0)=H_V$ since $Q_0$ is
characteristic in $D_0$.  For every $\ell$-regular
$x\in H_V$ the preceding argument supplies the equation at
$\langle N,x\rangle$, with local group
$H\cap\langle N,x\rangle=\langle M_0,x\rangle$.
These are precisely all hypotheses of the ordinary-character
criterion \cite[Lemma~2.5(b)]{KS13}, so it gives \eqref{schur-eq-12}
at this $V$.  No assumption that $|V/N|$ is prime to $\ell$
is made or needed in that lemma.
This is the classwise proof underlying \cite[Proposition~4.2]{CS15}, and uses no abelian hypothesis on $J/N$.
\end{proof}

\paragraph{Scope of the independent global extension input.}
Sp\"ath II, Theorem~A and Condition~2.1, supply an
$E(G)$-stable $\widetilde G$-orbit transversal in
\emph{all} of $\Irr(G)$, with genuine extensions to
$GE(G)_\chi$.  No prime, central-character or degree
restriction occurs in that input.  If a union $Y$ of
retained character families is $\widetilde G E(G)$-stable,
intersecting this transversal with $Y$ is legitimate:
an orbit contained in $Y$ has its representative in $Y$.
For that representative, $te$ fixes $\chi$ only if
$\chi^e$ and $\chi$ are the same transversal point;
hence both $t$ and $e$ fix it.  Thus the actual
stabilizer is $\widetilde G_\chi E(G)_\chi$, and its
image modulo inner automorphisms is \eqref{schur-eq-1}.  This proves
the complement assertion as well as the genuine
$GE_\chi$ extension for the good representative.

For a diagonally unstable block orbit, Proposition
\ref{result-good_origin_block_fibre_second_independent_audit-08b2515462}
aligns the selected seed fibres for all retained labels
in its stated scope. Lemma~\ref{lem:seed-family-finite-transport}
carries the complete normalized source family to the
other prescribed fibres and conjugates its actual
companion complement;
Lemma~\ref{result-global_good_origins_semiratios_adversarial_audit-e3e07ee066}
proves equality of the ratios for the same regular map; and
Proposition~\ref{result-dade_graph_cover_field_extensions-a84b054045}
proves the actual noncyclic graph--field extension.
At native $D_4$ proper order-two block inertia,
Lemma~\ref{result-good_origin_block_fibre_second_independent_audit-e1d4bffa03}
restricts the diagram image to that line's transposition
stabilizer. For the full-torus $d=4$ family use
\cite[Theorem~4.1(a)]{CS26}, with its full pinned diagram
action. In characteristic two the natural diagonal quotient
is trivial, so the global transversal contains every character.
The exceptional universal covers are the separate boundary
of Section~\ref{sec:known-boundaries}.

There is no simultaneous nontrivial central label and
full-$S_3$ inertia in the ordinary split $D_4(q)$ group:
for odd $q$, its centre is $V_4$ and the pinned diagram
group permutes its three nonzero elements faithfully.
The field group fixes these elements.  Invariance under
a subgroup projecting onto $S_3$ thus forces $\omega=1$.
For even $q$ the natural centre is trivial.  The trivial
character is itself a good representative and has its
trivial genuine extension to every $GE_\chi$.

\begin{proposition}[Full outer correction and the scalar-kernel intermediates]
\label{schur-prop:ending}
After a quotient-linear correction of the global extension,
trivial on $J$, the genuine extensions $\widehat\chi$,
$\widehat\psi$ on $A,H$ have identical scalar $\nu$ on all
of $\C_A(N)$ and satisfy
\begin{equation}
 \bl(\widehat\chi|_V)=
 \bl(\widehat\psi|_{M_0\N_V(D_0)})^V
                      \qquad(N\leq V\leq A).
 \label{schur-eq-14}
\end{equation}
Their character-triple correspondence includes every character
above $\chi$ at every such group, with every quotient
irreducible.  No scalar-kernel intermediate is omitted.
\end{proposition}
\begin{proof}
Apply Proposition~\ref{prop:full-outer-block-lift}
directly, with normal base $N$, local group $H$, and diagonal
subgroup $J$.  Its literal normalizer equations are \eqref{schur-eq-7}, and
$\C_A(D_0)\leq H$ because $Q_0$ is characteristic in $D_0$.
The common base block and its local block have common defect
$D_0$.  The quotient $A/N$ is solvable by \eqref{schur-eq-1} and \eqref{schur-eq-11},
$A/J\simeq E_\chi$, and $C\leq J$.  Equation \eqref{schur-eq-12} supplies
every inner intermediate. In twisted type the quotient
$A/J\simeq E_\chi$ is cyclic, so the abelian branch applies
at every odd prime. In untwisted type its derived subgroup
is contained in $C_3\times1$; hence at $\ell=3$ the
commutator obstruction is a three-group. For the remaining
nonabelian case $\ell\geq5$,
Lemma~\ref{schur-lem:sylow} supplies the central Sylow and
characteristic Hall subgroup of the actual $A/N$.
These are exactly the hypotheses of that finite proposition.
No assertion that $J/N$ is abelian is made or needed.

Its linear correction kills $J$, so retains the entire centre
character $\nu$.  For each $V$, $H\cap V=M_0\N_V(D_0)$ by
the same defect-conjugacy identity.  The finite proposition
gives \eqref{schur-eq-14} and its all-character form by
Lemma~\ref{lem:all-quotient-block-matrix}: characters above the invariant base are
the extension times $\eta\in\Irr(V/N)$, including those
whose degree is divisible by $\ell$.

The proof checks every $V$ containing $N$; it never assumes
$C\leq V$.  For the auxiliary normalized product scalar
cover used before the Schur step, its inner intermediates
are handled literally as follows.  If $N\leq V\leq T\times C'$,
put $U=\pi(V)$ and $W=VC'=U\times C'$.  Then
\begin{equation}
 \N_W(Q)=\N_V(Q)C',\quad
 \N_W(Q)\cap V=\N_V(Q),\quad V=N\N_V(Q).
 \label{schur-eq-15}
\end{equation}
Conjugation by $W=VC'$ gives exactly the same class of
$v\in V$ as conjugation by $V$, with exactly the same local
intersection.  Tensoring the source equation at $U$ with
the common scalar character of $C'$ gives the equation at
$W$.  Its central-function values restrict literally to $V$,
because values and degrees of the two irreducible restrictions
are unchanged.  This argument allows $C'_\ell\ne1$.
It proves partial-kernel block induction without declaring
that a representation with nontrivial scalar action descends.
\end{proof}

\begin{lemma}[The trivial character retains the perfect base]
\label{schur-lem:trivial}
If $\chi=1_G$, then $N=G/Z$ is still the embedded perfect
base of Proposition~\ref{schur-prop:schur}.  After harmless joint
linear rephasing and enlargement by two-primary scalars, its
Schur group has an isomorphism
\begin{equation}
 (a,c)\longmapsto(a,cP(a)):
               A_\alpha\longrightarrow B\times C.
 \label{schur-eq-16}
\end{equation}
It fixes the embedded $N$, transports every intermediate
equation, and turns the global extension into the common
scalar character of $C$ times the trivial character of $B$.
The local extension is the same scalar character times a
genuine representation of its actual $B$-local subgroup.
\end{lemma}
\begin{proof}
Here $P$ is one-dimensional.  On the embedded inner group,
\eqref{schur-eq-8} says $\lambda_gP(\operatorname{Int}(g))=1$; it need not
say that $P$ on an arbitrary automorphism section is one.
Its cocycle is
$\alpha(a,b)=P(a)P(b)/P(ab)$.  Every value $P(a)$ is a root
of unity by its finite-order power relation.  If some values
have odd order, their odd parts form a genuine linear
character $u$ of $B$, because $\alpha$ is two-primary.
This character kills the perfect inner subgroup.
Replace both projective models by $P/u,P'/u$.  The factor
set is unchanged, their inner restrictions are unchanged,
and their common character-triple map is unchanged: the
inverse quotient projective module is rephased by $u$ on
both sides.  Equivalently the all-character statement of
Proposition~\ref{schur-prop:ending} includes this common linear
twist.  Now all $P(a)$ are two-primary.  Include them in $C$;
the construction and Proposition~\ref{schur-prop:ending} apply with
that enlarged two-primary scalar group.

Equation \eqref{schur-eq-16} respects multiplication by the displayed
coboundary formula, is bijective, and sends
$i(gZ)=(\operatorname{Int}(g),\lambda_g)$ to
$(\operatorname{Int}(g),1)$.  It therefore preserves the
abstract embedded base under its natural inner-group
identification.  Under it the
representations become $cI$ and $c(P'/P)(a)$.  The latter
ratio is genuine because their cocycles were equal.
All intermediate subgroups and their local groups are
carried by the isomorphism, so all block equations are
retained.  No embedding of the simple group in
$\mathrm{GL}_1$ was used: its embedding is the abstract
inner subgroup of $B\times C$.
\end{proof}

\begin{proposition}[A common section and the original factor and trace equations]
\label{schur-prop:trace}
Choose a section $\tau:B=A/C\to A$ with $\tau(1)=1$, whose
entries on $\Inn(G)$ lie in $N$ and whose entries on
$M/Z$ lie in $M_0$.  Choose their lifts to $G$ consistently.
Let $r:G/Z\to G$ be the resulting common central section.
Put
\begin{equation}
 \mathcal P(a)=\widehat\Pi(\tau(a)),\qquad
 \mathcal P'(a)=\widehat\Pi'(\tau(a))\quad(a\in B_Q),
 \label{schur-eq-17}
\end{equation}
where the genuine representations afford the corrected
extensions in Proposition~\ref{schur-prop:ending}.  Their
restrictions to the inner groups are obtained from $\chi,
\psi$ using that same $r$.  For the single section defect
\begin{equation}
 c(a,b)=\tau(a)\tau(b)\tau(ab)^{-1}\in C,
 \label{schur-eq-18}
\end{equation}
their factor sets satisfy literally
\begin{equation}
        \alpha_\tau(a,b)=\nu(c(a,b))
                    =\alpha'_\tau(a,b)\quad(a,b\in B_Q).
 \label{schur-eq-19}
\end{equation}
For every $\ell'$-element $x\in B_Q$ with
$D Z/Z\in\operatorname{Syl}_\ell(\C_{G/Z}(x))$,
\begin{equation}
 \epsilon_\chi^*\operatorname{tr}(\mathcal P(x))^*
                 =\operatorname{tr}(\mathcal P'(x))^*,
 \qquad
 \epsilon_\chi\chi(1)_{\ell'}
       \equiv|G:M|_{\ell'}\psi(1)_{\ell'}\pmod\ell.
 \label{schur-eq-20}
\end{equation}
\end{proposition}
\begin{proof}
The required section exists because $\pi^{-1}(\Inn(G))=CN$,
$\pi^{-1}(M/Z)=CM_0$, and $C\cap N=\Z(N)$.
Choose representatives in $M_0$ first, extend to $N$, and
then extend to $A$.  Lifting them to $M$, then to $G$,
gives one $Z$-section.  Formula \eqref{schur-eq-19} follows by multiplying
the two genuine representations and using their identical
scalar character on $C$.

Choose an $\ell'$-lift $x'$ of $x$ in the central coset
$\tau(x)C$, using the $\ell'$-part if a retained scalar
kernel has an $\ell$-part.  In the two-primary Schur group
every lift already has $\ell'$-order.  The hypothesis on
the central quotient says that $x$ fixes $D_0$ modulo the
central two-group $\Z(N)$.  The commutator map from $D_0$
to that two-group is a homomorphism and is trivial because
$D_0$ has odd order.  Thus $x'$ centralizes $D_0$.
Moreover $D_0$ is Sylow in $\C_N(x')$: its image embeds in
the stated centralizer in $G/Z$, which has exactly that
$\ell$-part, and the remaining kernel is two-primary.

Set $V=\langle N,x'\rangle$.  Its actual local group is
$M_0\langle x'\rangle$, because $x'$ centralizes $D_0$
and hence $Q_0$, and an element $nx'^j$ normalizes $Q_0$
exactly when $n\in M_0$.  Equation \eqref{schur-eq-14} applies here.
Both quotients $V/N$ and $(M_0\langle x'\rangle)/M_0$
are cyclic $\ell'$-groups.  The restricted global and local
blocks therefore still have defect group $D_0$.
Put $H_V=M_0\langle x'\rangle$ and $L=\N_V(D_0)$.
The two restricted blocks have a common Brauer correspondent
$r$ in $L$: their block-induction equation is
\eqref{schur-eq-14}, they both have defect group $D_0$, and
\[
 \N_{H_V}(D_0)=L,
\]
because $\N_N(D_0)\leq M_0$.  Write $e_r$ for its block
idempotent.  Since $D_0\lhd L$, the Brauer map restricts to
an algebra homomorphism
\[
 \operatorname{Br}_{D_0}:Z(kL)\longrightarrow Z(k\C_L(D_0)).
\]
Choose a block $c$ of $\C_L(D_0)$ with
$e_c\operatorname{Br}_{D_0}(e_r)=e_c$; such a block exists
because $D_0$ is a defect group of $r$.
The algebra homomorphism
$\lambda_c\circ\operatorname{Br}_{D_0}$ takes $e_r$ to one.
Uniqueness of the residue character of the centre of the block
$r$ therefore gives
\[
 \lambda_r=\lambda_c\circ\operatorname{Br}_{D_0}
                                      \quad\text{on }Z(kL).
\]
If an $L$-class consists of elements not centralizing $D_0$,
its class sum is killed by this Brauer map.  Normality of
$D_0$ in $L$ ensures that centralizing $D_0$ is constant on
an $L$-class.  Thus such classes contribute zero to
$\lambda_r$.

The Sylow condition gives the precise class identity
\[
 \Cl_V(x')\cap\C_V(D_0)=\Cl_L(x').
\]
Indeed, if $y=x'^g$ centralizes $D_0$, then $D_0$ and
$D_0^g$ are Sylow subgroups of $\C_V(y)$.  Conjugating the
latter to the former inside $\C_V(y)$ changes $g$ into a
member of $L$ without changing $y$.  Conversely every
$L$-conjugate of $x'$ centralizes $D_0$.
The same argument in $H_V$ gives
$\Cl_{H_V}(x')\cap\C_{H_V}(D_0)=\Cl_L(x')$.
Each intersection with $L$ is a union of $L$-classes; its
classes outside $\C_L(D_0)$ have zero central-function
value by the preceding paragraph.  Evaluating through the
common Brauer correspondent therefore gives
\[
 \lambda_{\bl_V(\widehat\chi|_V)}(\Cl_V(x')^+)
   =\lambda_r(\Cl_L(x')^+)
   =\lambda_{\bl_{H_V}(\widehat\psi|_{H_V})}
                                      (\Cl_{H_V}(x')^+).
\]
Since conjugation by $V=N\langle x'\rangle$ on $x'$ is
already conjugation by $N$, and similarly for $H_V$, this
equality is

\begin{equation}
 \left(\frac{|N:\C_N(x')|\widehat\chi(x')}{\chi(1)}\right)^*
 =
 \left(\frac{|M_0:\C_{M_0}(x')|\widehat\psi(x')}{\psi(1)}\right)^*.
 \label{schur-eq-21}
\end{equation}
Both restrictions are irreducible and keep their base
degrees.  Height zero cancels the $\ell$-parts of both
class-size ratios against these degrees, since both
centralizers have Sylow subgroup $D_0$.
Also $\N_{\C_N(x')}(D_0)\leq M_0$.  Sylow's theorem in
the two centralizers gives
\begin{equation}
 |\C_N(x'):\C_{M_0}(x')|
       =\frac{n_\ell(\C_N(x'))}{n_\ell(\C_{M_0}(x'))}
       \equiv1\pmod\ell.
 \label{schur-eq-22}
\end{equation}
The ratio is prime to $\ell$.  Dividing the prime-to-$\ell$
factors in \eqref{schur-eq-21} and using \eqref{schur-eq-22} now gives
$\epsilon_\chi^*\widehat\chi(x')^*
=\widehat\psi(x')^*$, with the uniquely determined nonzero
$\epsilon_\chi$ in \eqref{schur-eq-20}.  The indices for $N,M_0$ are the
same as those for $G,M$ because $K\leq M$.

Finally write $x'=c\tau(x)$, $c\in C$.  The two trace
values in \eqref{schur-eq-17} are respectively
$\nu(c)^{-1}\widehat\chi(x')$ and
$\nu(c)^{-1}\widehat\psi(x')$.  This common scalar is an
$\ell$-adic unit and cancels.  This proves \eqref{schur-eq-20}, including
the outer trace condition, rather than only its restriction
to the inner group.  It is the full calculation of
\cite[Lemma~2.3]{CS15} under its checked hypotheses.
\end{proof}

\section{Exhaustion and induction on the ordinary source data}
\label{sec:chapter-19}
\label{sec:source-induction}

The source, origin, regular-covariance and inner block data
are constructed by simultaneous induction on natural rank.
The finite character-triple arguments of Sections
\ref{sec:schur-ending} and \ref{sec:final-assembly} turn
these five data at each rank into the full factor maps
used at larger ranks. A whole-factor input below denotes
that full lower-rank map, including all intermediate
block equations. At a fixed rank the construction order
is finite source modules, regular maps, and block
certificates. Thus product and normal-cover gluing
use full block relations on their lower-rank factors.

\subsection{The literal rational templates}
\label{subsec:ordinary-nineteen-templates}

Write $D_a^\eta(Q)$ for the indicated ordinary orthogonal
factor, with $D_1^\eta(Q)$ its torus of order $Q-\eta$,
and $A_k^\eta(q)$ for the full general linear or unitary
factor, including its scalar torus.  Put
$\epsilon=1$ or $-1$ according as $q\equiv1$ or
$-1\pmod4$.  In unequal rows $1\le m<n/2$; in
order-four rows $k=n-2m>0$.  Superscript $[2]$ records
two rational classes of the entire row.

\begin{lemma}\label{lem:ordinary-nineteen-templates}
For odd $q$ the central row and the following nineteen
noncentral rational templates exhaust the ordinary
quasi-isolated semisimple domain.  Every permitted
$\eta$ and every class of multiplicity $[2]$ is included.
For even $q$ the only natural quasi-isolated label is
central, and every other semisimple centralizer is a
connected proper Levi.
\end{lemma}
\small
\begin{longtable}{@{}p{.045\textwidth}p{.19\textwidth}p{.60\textwidth}@{}}
\toprule Row&Ambient and constraint&Connected rational centralizer\\\midrule
\endfirsthead
\toprule Row&Ambient and constraint&Connected rational centralizer\\\midrule\endhead
1&$D_n$, unequal&$D_m^\eta(q)D_{n-m}^\eta(q)$\\
2&$D_n$, $n$ even&$D_{n/2}^\eta(q)^2$\\
3&$D_n$, $n$ even&$D_{n/2}^+(q^2)^{[2]}$\\
4&$D_n$, $n$ even&$A_n^\eta(q)^{[2]}$\\
5&${}^2D_n$, unequal&$D_m^\eta(q)D_{n-m}^{-\eta}(q)$\\
6&${}^2D_n$, $n$ even&$D_{n/2}^+(q)D_{n/2}^-(q)$\\
7&${}^2D_n$, $n$ even&$D_{n/2}^-(q^2)$\\\midrule
8&$D_n$, $n$ even&$D_m^\eta(q)^2A_k^\epsilon(q)$\\
9&$D_n$, $n$ even&$D_m^+(q^2)A_k^{-\epsilon}(q)^{[2]}$\\
10&$D_n$, $n$ odd, $\epsilon=1$&$D_m^\eta(q)^2A_k^+(q)$\\
11&$D_n$, $n$ odd, $\epsilon=1$&$D_m^-(q^2)A_k^-(q)^{[2]}$\\
12&$D_n$, $n$ odd, $\epsilon=-1$&$D_m^+(q)D_m^-(q)A_k^-(q)$\\
13&$D_n$, $n$ odd, $\epsilon=-1$&$D_m^+(q^2)A_k^+(q)$\\
14&${}^2D_n$, $n$ even&$D_m^+(q)D_m^-(q)A_k^\epsilon(q)$\\
15&${}^2D_n$, $n$ even&$D_m^-(q^2)A_k^{-\epsilon}(q)$\\
16&${}^2D_n$, $n$ odd, $\epsilon=1$&$D_m^+(q)D_m^-(q)A_k^+(q)$\\
17&${}^2D_n$, $n$ odd, $\epsilon=1$&$D_m^+(q^2)A_k^-(q)$\\
18&${}^2D_n$, $n$ odd, $\epsilon=-1$&$D_m^\eta(q)^2A_k^-(q)$\\
19&${}^2D_n$, $n$ odd, $\epsilon=-1$&$D_m^-(q^2)A_k^+(q)^{[2]}$\\
\bottomrule
\end{longtable}\normalsize
\begin{proof}
The geometric ordinary quasi-isolated spectra are
$\{1,-1\}$, $\{i,-i\}$, and $\{1,-1,i,-i\}$,
with connected types $D_mD_{n-m}$, $A_{n-1}T_1$
for even $n$, and $D_mA_{k-1}D_m$.
Frobenius either preserves or exchanges the two
orthogonal packets; exchange gives the actual
restriction-of-scalars factor over $q^2$.
Its action on the quarter spectrum gives the displayed
split or unitary sign.  These are exactly the rational
forms and multiplicities of \cite[Table 2]{Mal17},
with the geometric description in
\cite[Section 3.2.4]{Eng13}.  An ordinary cuspidal-character
existence condition is not imposed on these unipotent
block sources.  There is no odd-rank equal-half
involution, no twisted pure-quarter involution, and
no separate order-four row at $k=0$.
The boundary $m=1$ is retained with its scalar directions.

In characteristic two a semisimple element has odd
order.  Its nonidentity reciprocal eigenspaces give
type-$A$ Levi packets, and its unique $1$-eigenspace
gives the residual orthogonal factor.  There is no
second self-reciprocal eigenvalue.  Its full
centralizer is therefore a connected Levi, proper
unless the element is central.  The natural finite
dual center is trivial.  Exceptional universal
$D_4(2)$ central sectors are separate finite boundary
groups and are not extra natural dual rows.
\end{proof}

\subsection{Source roots and the complete activity decision}

Put $d=\ord_\ell(q)$ and $\delta=d/\gcd(d,2)$.
For a full type-$A$ packet set
$e_A=\ord_\ell(\eta_Aq)$ and write
$k=k_0+e_Aw_A$ with its actual $e_A$-core size $k_0$.
The order table is
\begin{equation}\label{eq:induction-effective-order}
\begin{array}{c|ccc}
 &d\text{ odd}&d\equiv2\pmod4&4\mid d\\\hline
 \eta_A=1&d&d&d\\
 \eta_A=-1&2d&d/2&d.
\end{array}
\end{equation}
The source-root equations and primal residual ranks are
\begin{equation}\label{eq:induction-source-ranks}
\begin{array}{c|c|c}
 \text{rational packet}&\text{rank equation}&\text{moving roots}\\\hline
 D_a^\eta(q)&a=r+\delta w&\varnothing\\
 D_m^\zeta(q^2),\ \delta\text{ odd}&m=r+\delta w_O&A_1^{\delta w_O}\\
 D_m^\zeta(q^2),\ 4\mid d&m=r+(d/4)w_O&\varnothing\\
 A_k^{\eta_A}(q),\ e_A\text{ odd}&k=k_0+e_Aw_A&\varnothing\\
 A_k^{\eta_A}(q),\ e_A=2\delta_A&k=k_0+2\delta_Aw_A&A_1^{\delta_Aw_A}.
\end{array}
\end{equation}
Here $\varnothing$ means toral moving roots.  In a
folded paired packet the equations are
$e_{j+\delta}|_S=\nu e_j|_S$, with $\nu=1$ for odd
$d$ and $\nu=-1$ for $d\equiv2\pmod4$.
Its finite physical root factor is $\SL_2(q^\delta)$,
not a rational product of $\delta$ copies of $\SL_2(q)$.
Whenever $e_A$ is even, $\delta_A=\delta$; it may be
even. Apply Lemma~\ref{lem:rootless-source-activity} to
all rootless Jordan factors before reading residual
ranks or activity bits. The zero-weight rank is then
respectively
\[
 R=r_1+r_2+k_0,\qquad R=2r+k_0,\qquad R=k_0,
\]
with those normalized ranks. Unfolded residual signs
acquire $(-1)^w$ for even $d$; folded toral residual
signs acquire $(-1)^{w_O}$. A negative folded
$D_1^-(q^2)$ has primal rank two, and is a toral moving
packet at $d=4$, rather than a defect-zero residual.
A positive folded $D_1^+(q^2)$ is paired moving at
$d=1,2$. These assignments use the full actual source
torus and do not change the canonical source character.

\begin{lemma}\label{lem:ordinary-source-decision}
Every source in Lemma~\ref{lem:ordinary-nineteen-templates}
has one of the following literal construction domains.
All inactive quarter cores and all rational residual
signs are retained.
\end{lemma}
\begin{proof}
Rows 1, 2, 5, 6 have toral moving roots only.  Rows
3 and 7 have a pure or residual folded paired scope
when $\delta$ is odd and are toral when $4\mid d$.
Row 4 is toral for odd $e_A$; for even $e_A$ it is
pure paired if $R=0$, and otherwise paired-quarter
with its defect-zero residual complement.

In unfolded order-four rows 8, 10, 12, 14, 16, 18,
an active even-order quarter is the only paired
scope; the orthogonal moving complement is toral.
An active odd-order quarter and an inactive quarter
are toral.  The complement includes the actual
inactive quarter core.  In folded order-four rows
9, 11, 13, 15, 17, 19 with $4\mid d$, the orthogonal
moving scope is toral and the active quarter scope
is paired, with even $\delta_A$.  The same combined
construction applies.

For those six folded rows with odd $\delta$,
$q\equiv\nu\pmod4$ forces quarter sign $-\nu$
and $e_A=2\delta$.  Their two activity bits give
\[
\begin{array}{c|c|l}
 w_O>0&w_A>0&\text{construction}\\\hline
 1&1&\text{two paired colours}\\
 1&0&\text{one orthogonal paired colour with actual residual}\\
 0&1&\text{one quarter paired colour with actual residual}\\
 0&0&\text{defect zero}.
\end{array}
\]
For $q\equiv-\nu\pmod4$, the quarter sign is $\nu$
and $e_A=\delta$.  The corresponding four branches
are paired orthogonal plus toral quarter, one paired
orthogonal colour, the independent toral-quarter-only
augmentation, and defect zero.  These sign conclusions
follow from \eqref{eq:induction-effective-order} in
every folded row, including odd ambient rank and
negative folded residual.

If all moving roots are toral and $R\le1$, the source
is a whole maximal torus and its Sylow-$d$ hypothesis
is Lemma~\ref{result-all_torus_source_assembly-fe1aa33b59}.
Otherwise use the residual toral construction.
At $\ell=3$ the same decisions specialize to
$d=1,2$, $\delta=1$, $e_A=1,2$.
In particular an active rootless orthogonal source
coordinate is included even if an initial residual
notation had recorded it as $D_1$. The folded positive
coordinate then contributes a paired orthogonal
packet; together with an active quarter it belongs
to the two-active paired or opposite branch above.
The folded negative coordinate at $d=4$ contributes
a toral orthogonal packet, so together with a paired
quarter it belongs to the combined branch with an
active toral complement. Its complement is not
replaced by defect-zero identity.
The full retained source center, rather than the
order of one chosen tag, defines these root equations.
Consequently zero and nonprimitive tags are included.
\end{proof}

\subsection{Finite construction stages and the small bases}
\label{subsec:ordinary-independent-stages}

The construction order at a fixed ordinary rank is:
actual finite modules and characteristic-zero Morita
sectors; ordinary source extension and local relative
modules; the same regular map and compatible origins;
the complete inner and diagonal block-corner equations.
A whole-factor input includes these data on
the factor's canonical normalizer, with every inherited
companion, central scalar and regular linear translate.
A correspondence from the CS matrix product subgroup
alone is not such a call.

For the whole toral family the independent source
inputs are
Proposition~\ref{u-all_toral_moving_factor_transfer-transfer}
and Lemma~\ref{u-all_toral_moving_factor_transfer-regular}.
Their direct CS invocation has total rank at least
five, $d\ge3$, moving rank at least four and the
verified doubly regular moving torus.  At $d=1,2$
use the actual strong maps of
Lemma~\ref{result-all_toral_d1_boundary-9b4c4d1cf0}
and Lemma~\ref{result-all_toral_d2_boundary-4ef5222e06},
then the same finite two-scope construction.
Moving rank one is
Lemma~\ref{u-all_toral_moving_factor_transfer-rankone-all-finite}
on all its torus characters.  Moving ranks two and
three are the literal rank-one product and type-$A$
maps of
Proposition~\ref{result-decorated_cyclic_moving_bases-519da794aa}.
At $d=4$ the small moving group is
$D_2^-(q)=\SL_2(q^2)$ with effective order two
over $q^2$; it is the listed rank-one-over-$q^2$
input.  A whole $A_3$ factor at effective order
four has the separate literal construction of
Lemma~\ref{lem:literal-cyclic-type-a-whole-bases}.
The residual character is retained by this finite
normal-product construction; residual iAM is not an
input.  Its source extension precedes the regular
formula and the block proof of
Theorem~\ref{result-all_toral_block_triple_assembly_audit-7ce028fa74}.
At $d=1,2$ this means the same displayed block-assembly proof
with the full-source boundary propositions substituted for
its initially $d\ge3$ moving input.  The regular degree,
all-linear covariance, selected-source Dade alignment and
covering-certificate arguments use that full-source input,
not the numerical inequality $d\ge3$.  No whole-factor block
conclusion is inferred from a proper matrix-product map alone.

For pure paired moving rank at least six,
Theorem~\ref{u-pure_paired_uniform_morita_source_primitive-uniform}
starts with an individual genuine regular Morita sector
and the actual type-$A$ torus map.  It extracts the
ordinary source from the coefficient-one trivial-relative
module and proves that the adapted regular map is the
initial map.  Proposition
\ref{prop:pure-paired-all-sector-diagonal-data} gives
the all-sector origin and diagonal block data.
This order includes even $\delta$ and both vector
central sectors.  A selected-source theorem whose
proof already uses a combined full factor cannot be
used to construct this initial pure source.

Whole ranks zero and one use identity for central
defect.  Whole rank two uses the literal
$\SL_2(q)^2$ or $\SL_2(q^2)$ map with its full
source decoration and same-map block ending of
Lemma~\ref{lem:literal-cyclic-type-a-whole-bases}.
This also handles a moving paired factor of natural
rank two: its actual rank-one blocks are treated
individually, and identity retains a defect-zero
factor and its central character.  The rank-two
product is formed before the later common central
Lang gluing. These bases include the rootless
activity assignments of
Lemma~\ref{lem:rootless-source-activity}. An unfolded
rank-one torus uses its whole identity map and the
actual normalizer phases of
Lemma~\ref{u-all_toral_moving_factor_transfer-rankone-all-finite}
in that lemma's two-scope domain. For a folded
positive rank-two packet at $d=1,2$, the actual
exceptional defect-zero core is retained and the
quadratic perpendicular rank-one block uses
Proposition~\ref{result-folded_rank_one_block_upgrade-eaa2f084e4},
with its original field and central word. For the
folded negative rank-two toral packet at $d=4$,
use $D_2^-(q)=\SL_2(q^2)$ at effective order two
and Lemma~\ref{lem:literal-cyclic-type-a-whole-bases}.
If a rootless folded-positive packet and a paired
quarter have total natural rank four, their literal
perpendicular labels are $(\varepsilon_2,1)$.
They are the native paired order-four entry of
Proposition~\ref{result-native_rank_four_D2_toral_regular_extendibility_audit-4bcc52e50e},
whose triality carries the entire source, maximal
Brauer pair and finite word to its native $D_2T_2$
construction. No same-rank whole-factor call is
introduced by these activity assignments.
Whole rank three has the
unfolded two-packet source of
Proposition~\ref{result-decorated_low_rank_all_toral_bases-99a6584dc2},
the sources at three of
Theorem~\ref{result-spin6_prime_three_block_certificate-294a8325de},
and the distinct folded four-cycle source constructed in
Proposition~\ref{result-spin6_folded_four_cycle_cyclic_upgrade-f1b366c210}
and extended to the full block relation, with every intermediate block equation,
by Theorem~\ref{result-spin6_folded_four_cycle_cyclic_upgrade-d1d1913ff2}.
That folded source is determinant-constrained
$\GL_2(q^2)$ and retains its quartic regular ratio.
These source maps retain the determinant and quartic
regular ratios required by the factor construction.
The following lemma supplies the unfolded source's
full block relation, including its intermediate
block equations.

\begin{lemma}\label{lem:spin6-unfolded-decorated-block-ending}
In the two exact cyclic rows
\eqref{u-decorated_low_rank_all_toral_bases-eq-1}, the regular
and ordinary maps of
Proposition~\ref{result-decorated_low_rank_all_toral_bases-99a6584dc2}
have the full block character-triple relation for their
actual inherited ordinary upper.  They retain the chosen
source extension, both zero relative signs, all nonzero
odd central tags, all regular quotient-linear characters,
and every intermediate Clifford-block equation.
\end{lemma}
\begin{proof}
Write $G=\SL_4^\epsilon(q)$ and
$\widetilde G=\GL_4^\epsilon(q)$ in those rows.
There $x=\epsilon q\equiv-1\pmod4$,
$\ell\mid q-\epsilon$, and
\[
 \widetilde C=\GL_2^\epsilon(q)^2,
 \quad C=\widetilde C\cap G,
 \quad Q=Z(C)_\ell,
 \quad N=C\langle w\rangle.
\]
The packet construction preceding the proposition fixes
one source $\lambda$ from the regular source
$\Sigma=\rho\otimes\rho'$, with
$\rho'=\rho\eta_{\det}$ and
$\Sigma^w=\Sigma\eta_{\rm tot}$.
No total determinant twist fixes $\Sigma$ itself.
Thus $\lambda$ is invariant under $\widetilde C$,
and the canonical block $B$ and its Brauer block $b$
are invariant under the full regular diagonal group.
Their effective diagonal block inertia is
$\Delta=C_2$, since $\gcd(4,q-\epsilon)=2$.

Choose a nonidentity tag $u$ of order $\ell$ in
the cyclic dual of $Q$.  Its reciprocal packet
coordinates may be represented by $(u,u^{-1})$:
the odd-primary rank-one quotient of the two scalar
coordinates is parameterized by their ratio, and
squaring is invertible on it.  This is a permissible
choice of regular lift, not a determinant-one restriction
on all dual semisimple lifts.  The regular
semisimple spectrum consists of $u\mathcal A$ and
$u^{-1}(-\mathcal A)$, where
$\mathcal A$ is the first signed-$x$ orbit in
\eqref{u-decorated_low_rank_all_toral_bases-eq-2}.
The only possible rational scalar component is $-1$:
the determinant restricts a scalar multiplier to
$\mu_4$, and signed Frobenius acts on this group
by $z\mapsto z^x=z^{-1}$.
The multiplier $-1$ restores the two packets only
if $u=u^{-1}$.  This cannot hold for a nonidentity
odd-order tag.  Thus the rational component group
of this tagged label is trivial.  The component
pairing gives a retained height-zero character
$\chi_*$ whose character inertia equals the full
regular block inertia.  Height zero follows from
the already proved same-source height-zero
parametrization; no unspecified cyclic-block map
is being chosen here.  Regular restriction is
coefficient one, so its existing regular Clifford
correspondent is a genuine extension of $\chi_*$
to that full inertia.  The same source map and
linear covariance give the matching local certificate.
This can also be checked directly.  Write
\[
 \mu_u=(\rho\xi_u)\otimes(\rho'\xi_{u^{-1}}),
\]
where the determinant characters $\xi_u$ represent the
chosen odd scalar tags.  A total determinant character
$\nu$ satisfying $\mu_u^w=\mu_u\nu$ would have to be
$\eta_{\det}\xi_{u^{-2}}$ on the first packet and
$\eta_{\det}\xi_{u^2}$ on the second.  Equality forces
$u^4=1$, which is impossible.  Each ordered cuspidal
packet has trivial scalar selftwist as well.
Thus the regular local induction has trivial selftwist.
Clifford's equality $a^2r=1$ gives local restriction
coefficient one and one ordinary constituent.  Its
ordinary character inertia is therefore the whole
regular local block inertia, and its existing Clifford
correspondent is the required genuine local extension.

Proposition~\ref{prop:cover-certificate} and
Corollary~\ref{cor:unique-lower-cover} now show that
every intermediate block above $B$, and likewise
above $b$, is invariant in the full regular block
inertia, and that a fixed regular block covers at
most one such block above the prescribed ordinary
block.  For an arbitrary matched pair $\chi,\psi$,
use the same regular map to match its Clifford
correspondents $\chi_T,\psi_{T_0}$.
Full linear covariance identifies
\[
 T=\widetilde G_\chi=GT_0,
 \quad T_0=\widetilde N_\psi=\N_T(Q),
 \qquad\widetilde N=\N_{\widetilde G}(Q).
\]
The last equality is intersection with the literal
source normalizer, using $G\cap\widetilde N=N$.
At $T$, the covering-Brauer correspondence of
\cite[Lemma~2.3]{A19} puts the two Clifford blocks
under the same prescribed regular block.  They
cover $B$, so the preceding uniqueness gives
\[
             \bl(\psi_{T_0})^T=\bl(\chi_T).
\]
The block restriction theorem
\cite[Lemma~2.2]{Ruh20} gives this equation at
every $G\le U\le T$.

The genuine global and local companion extensions
and full linear covariance were constructed from
the same $\Sigma$ and source extension in the cited
proposition.  Lemmas~\ref{lem:linear-covariance-ratios}
and \ref{lem:common-factor-set} therefore preserve
their mixed diagonal--field ratios and central scalars.
The returning companion quotient is cyclic in these
rows: in the split row $q\equiv3\pmod4$ forces
$f$ odd, so $C_2\times C_f$ is cyclic; in the
unitary row it is the actual cyclic group $C_{2f}$.
The finite criterion
Theorem~\ref{thm:actual-finite-criterion} consequently
has abelian outer quotient and applies without an
additional central-Sylow hypothesis.  It gives the
full block relation, agreeing with every prescribed
regular intermediate equation.  The two zero relative
signs and the nonzero inverse pairs are precisely
the original source labels, so the finite ending
changes none of the required decoration.
\end{proof}

\begin{lemma}\label{lem:spin6-prime-free-noncyclic-input}
Let $q$ be odd, $\ell\ge5$, $\ell\ne p$, and
$e=\ord_\ell(\epsilon q)\in\{1,2\}$.
Every noncyclic quasi-isolated block of the physical
$\Spin_6^\epsilon(q)=\SL_4^\epsilon(q)$ has the
five source data and full block-triple map obtained
by the source and regular constructions in
Theorem~\ref{result-spin6_prime_three_block_certificate-294a8325de},
with the prime and the height-zero filter replaced
by $\ell$.  This includes all its $\ell$-height-zero
relative labels, its actual determinant-linear
action and defining companion words.
\end{lemma}
\begin{proof}
The scalar-packet classification is geometric:
the noncentral spectra are $(2,2)$ and $\mu_4$,
with their actual affine signed-Frobenius cycles.
It is independent of the prime.  At $e=1,2$,
the noncyclic rows have exactly the source Levis
listed in
\eqref{u-spin6_prime_three_block_certificate-eq-1},
with $Q=Z(C)_\ell$.  The split-Levi theorems are
applied with $d=\ord_\ell(q)$; $e$ records the
signed type-$A$ packet length and is not substituted
for $d$ in a unitary cyclotomic hypothesis.
A nontrivial $\ell$-orbit
of length at least $\ell$ cannot fit in dimension
four.  The determinant norm lengths two and four
are prime to $\ell$.  Thus an odd source tag has
the same full torus and determinant quotient;
there is no extra source obtained from such an orbit.
The folded $(2,2),e=1$ row and the rank-one
four-spectrum rows are cyclic, and are kept
outside this noncyclic assertion.

Apply the source and relative module construction
to \emph{all} $\eta$ before taking height zero.
The normalizer theorem
\cite[Theorem~1.2]{A19}, its equivariant source
extension and relative-label constructions, and
the global type-$A$ origin theorem
\cite[Theorem~4.1]{CS13A} are all-character
statements.  The regular Rossi/source formula
\eqref{u-spin6_prime_three_block_certificate-eq-5}
therefore supplies actual source, companion and
regular matrices also for an $S_4$ relative label
of degree three.  A filter using degree prime
to three would incorrectly discard that label here.

Put $a=v_\ell(q-\epsilon)$ when $e=1$.
For the central row
\[
 v_\ell(|\GL_4^\epsilon(q)|)=4a,
 \qquad v_\ell(|\SL_4^\epsilon(q)|)=3a,
 \qquad D=Q.
\]
There is no $\ell$-part in $S_4$.  Its relative
degrees $1,2,3$ are all prime to $\ell$.
When $e=2$, put $a=v_\ell(q^2-1)$.
The central group exponents are both $2a$,
the determinant quotient is $\ell'$,
and the relative group $C_2\wr S_2$ has
degrees at most two.  Again $D=Q$.
For each noncentral row the same source-degree
calculation gives
\[
 \widetilde\chi(1)_\ell
 =|\widetilde G:\widetilde C|_\ell\,
                \Sigma_t(1)_\ell\eta(1)_\ell.
\]
The source has central defect, so height zero
is exactly the updated $\ell$-height-zero relative
condition.  The toral sources have relative groups
subgroups of $S_4$ or $C_2\wr S_2$; the
$(2,1,1)$ source has its rank-one relative group.
All these groups and modules are the ones already
constructed, with no omitted degree-three label.

The five noncentral tag choices in
Lemma~\ref{result-spin6_prime_three_block_certificate-368778ab7f}
remain the covering certificates after replacing
their primitive odd root by one of order $\ell$.
Their scalar-packet checks use only
$z\ne z^{-1}$ and the support of a $\mu_4$
multiplier.  The central row uses $1_G$.
Consequently their full-inertia extensions and
the covering uniqueness argument of
Lemma~\ref{result-spin6_prime_three_block_certificate-1471862787}
give every regular intermediate block equation.
All finite kernels in that proof have order
dividing four, hence remain coprime.  The
connected-center regular maps, full linear
covariance, common central values and actual
companion period words are unchanged.  The
same finite criterion now yields the full
block relation.  Its outer graph--field quotient
is abelian, so no additional central-Sylow
premise enters this prime replacement.
\end{proof}

\begin{lemma}\label{lem:literal-cyclic-type-a-whole-bases}
The following toral bases admit full block character-triple
maps with their prescribed source decoration:
\begin{enumerate}
\item $\SL_2(Q)$, for odd $Q$ and odd nondefining
$\ell\mid Q-\nu$, with its actual split or nonsplit
torus, $\nu\in\{1,-1\}$;
\item $\Spin_6^\epsilon(q)=\SL_4^\epsilon(q)$, for odd
$q$, $\ell\ge5$ and $e=\ord_\ell(\epsilon q)=3,4$,
with the actual signed cycle $(3,1)$ or $(4)$.
\end{enumerate}
They retain every toral tag, relative label, regular
quotient-linear translate, central scalar and finite
companion word.  The trivial-relative family has a
matched good preimage.  The two rank-one maps tensor
to the full $\Spin_4^+$ base; the $\Spin_4^-$ base is
the physical rank-one group over $q^2$.
\end{lemma}
\begin{proof}
Use the literal map in the proof of
\cite[Theorem~6.1]{CS13A}:
the torus $S_0$ is the Sylow $\Phi_d$-torus for
$d=\ord_\ell(q)$ (or $\ord_\ell(Q)$ in rank one).
The cycle lengths in the statement are the signed
packet lengths; in particular unitary $e=3$ uses
$d=6$, whereas $e=4$ uses $d=4$ for either sign.
\[
 \widetilde\Omega\bigl(
       \psi^{(\widetilde G)}(S_0^*,s,\lambda,\eta)\bigr)
       =\psi^{(\widetilde N)}(s,\lambda,\eta).
\]
Its source is the extension map of
\cite[Proposition~5.9]{CS13A}; its regular extension
is Corollary~5.14 there.  This regular extension
restricts to the same ordinary source extension,
rather than being independently normalized.
The end of that theorem's proof verifies all regular
quotient-linear twists using these same parameters.
Proposition~5.9 retains the actual word
$v\widehat F_1$ after Lang transport, and
Proposition~5.13 gives genuine local companion
extensions.  In its relative-label proof the trivial
character satisfies all three conditions of
Proposition~5.12: it is fixed by every relevant
relative normalizer and has its trivial extension.
Hence the prescribed trivial-relative value itself
is an allowed good local origin.  The global
Theorem~4.1 and the same regular map give its matched
good global preimage.  Inherited root permutations
and fields are the literal transported type-$A$
operators, so their finite relations are retained.

The relative torus quotients have orders two,
three and four, respectively.  They are prime to
the stated $\ell$, and every local irreducible
character belongs to the ordinary McKay domain.
Every positive-defect block in these cases has
Sylow defect: in rank one its centralizer torus
contains the entire odd Sylow factor; in dimension
four at $e=3,4$ only one moving cyclotomic packet
fits, with weight one.  The regular determinant
quotient in the latter two cases is $\ell'$.
Thus their nonzero block families are exactly the
maximal-defect families of
\cite[Theorem~6.1]{CS15}.
In its generic dimension-four branch that theorem's
proof explicitly uses the map from Section~6 of
\cite{CS13A}.  The rank-one branch below uses
the direct same-map certificate and finite criterion;
it is not identified with the separate cyclic-defect
map used for $n=2$ in that theorem's final proof.
For both physical dimensions,
\cite[Proposition~5.1]{CS15} proves that the two
characters with these same parameters have the
same Brauer correspondent, and Proposition~5.4
proves invariance of every required intermediate
covering block.  These are block statements for
the prescribed map, not only existence of an
unrelated cyclic-defect bijection.

The full-inertia covering certificate can also be
seen directly.  For a principal block use $1_G$.
Otherwise take a primitive nonzero $\ell$-tag $u$
on the moving torus.  In rank one the two regular
eigenvalues may be written $a u,b u^{-1}$ with
$a,b$ of $\ell'$ order, retaining the actual
rational regular lift.  A scalar swap has scalar
$-1$ and requires $(a/b)u^2=-1$, which is
impossible because its
$\ell$-part would give $u^2=1$.  In the $(3,1)$
case the moving tags are $u,u^x,u^{x^2}$ and
the remaining tag is one.  A scalar multiplier
has order dividing four, so it cannot move that
untagged coordinate into the moving support;
it fixes that eigenvalue and is one.  In the
$(4)$ case the tags are $u^{x^j}$ for $0\le j<4$.
Their $\ell$-parts are pairwise distinct because
$x$ has order four modulo $\ell$; a scalar
multiplier of order dividing four must fix each
coordinate, and is again one.  Thus the chosen
regular character has trivial determinant selftwist,
coefficient-one restriction and a genuine extension
to the full regular block inertia.  The toral source
is diagonal-stable since its regular centralizer
is abelian and its determinant or norm quotient
is onto.  The same map and full linear covariance
give the identical local certificate.

Covering uniqueness and the full covering-Brauer
correspondence of \cite[Lemma~2.3]{A19} give the
block equation at the complete character inertia
first; \cite[Lemma~2.2]{Ruh20} gives every smaller
regular intermediate.  The matched source and
companion matrices and their common linear ratios
then satisfy Theorem~\ref{thm:actual-finite-criterion}.
Its outer companion quotient is abelian.  It gives
the full block relation on exactly the prescribed map.

In particular, the unitary auxiliary at $q=3$ is the
physical matrix group $G=\SU_4(3)$, with regular
group $\widetilde G=\GU_4(3)$. Its order is
\[
 |G|=3^6(3^2-1)(3^3+1)(3^4-1)=2^9\,3^6\,5\,7,
 \qquad \widetilde G/G\simeq C_4.
\]
Its odd nondefining prime divisors are therefore precisely
$5$ and $7$. They give signed effective orders
$\ord_5(-3)=4$ and $\ord_7(-3)=3$, respectively;
the actual Sylow-torus parameters are $d=4$ and
$d=6$. In the order-four row the regular torus
is $C_{80}$, and its determinant is
$t\mapsto t^{1-3+9-27}=t^{-20}$, with image
$C_4$. For a primitive $5$-tag its four coordinates
are $u,u^2,u^4,u^3$; their distinct $5$-parts
exclude every nontrivial scalar selftwist. The
actual external companion is $C_2$, so its quotient
modulo the regular-diagonal group is cyclic.
Thus both primes are among the literal cyclic
rows just proved. The source results in
\cite[Sections~3.1--3.2, Theorem~4.1,
Propositions~5.9 and~5.13, and Corollary~5.14]{CS13A}
are stated for these physical matrix groups.
Likewise the hypotheses of
\cite[Section~5, Propositions~5.1 and~5.4]{CS15}
are $n\ge2$, $G=\SL_n(\epsilon q)$,
$\widetilde G=\GL_n(\epsilon q)$, and $\ell\ne p$;
they impose no universal-cover assumption.
Hence the same-parameter Brauer equation and
all intermediate covering-block invariance used
above hold directly on $\SU_4(3)$ and $\GU_4(3)$.
The exceptional factor $C_3^2$ in the universal
multiplier of $\operatorname{PSU}_4(3)$, recorded in
\cite[Table~7.1]{CS13A}, is not part of this
matrix-group auxiliary. Its full block relation
is obtained by the finite criterion above on
the physical groups, with the inherited actual
companion words. No use of a universal-cover
criterion for $\SU_4(3)$ is made.

For $\Spin_4^+(q)$ tensor the two actual finite
rank-one maps; its root-swap operator is the
literal tensor permutation.  For $\Spin_4^-(q)$
first group the two algebraic $A_1$ roots into
their Frobenius orbit.  The actual finite group
is $\SL_2(q^2)$ by restriction of scalars.
Apply the rank-one assertion directly at $Q=q^2$;
the root swap acts as its $q$-field.
The original rank-one central word,
including $n^2=-I$, is retained, together with
all tensor central scalars.  The product block
relation and its actual permutation extension
are the full product and wreath statements of
\cite[Proposition~2.18 and Theorem~2.21]{Sp18}.
\end{proof}

Thus the $e=3,4$ whole-factor input has its
literal toral decoration from the preceding lemma;
it is not inferred from the smaller moving-factor
list in Proposition
\ref{result-decorated_cyclic_moving_bases-519da794aa}.
For $e>4$ the rank-three defect is zero.
An $e=3,4$ source is never interpreted as a
source row of the at-three calculation.

Native rank four is a separate base.  Its noncyclic
source classes are the whole torus, $D_2T_2$,
$A_1T_3$, and the paired $A_1^2T_2$ class.
The whole-torus split $d=4$ base includes the full
actual diagram group; the non-toral classes have
their literal transposition stabilizers.
For $D_2T_2$ first use the pinned matrix and
finite-word Lemma~\ref{lem:d4-independent-triality-transport},
then the actual component and cyclic-inertia
Lemmas~\ref{result-native_rank_four_D2_toral_regular_extendibility_audit-e47d2d3ded}
and \ref{result-native_rank_four_D2_toral_regular_extendibility_audit-5d3afe2027},
and Proposition
\ref{result-native_rank_four_D2_toral_regular_extendibility_audit-5bed7e2c47}.
Only afterwards transport this finite/source/regular
construction to the paired entries by
Proposition~\ref{result-native_rank_four_D2_toral_regular_extendibility_audit-4bcc52e50e}.
The $A_1T_3$ family uses its full four-root common-Lang
source map and the twisted relative-label addendum,
Propositions~\ref{result-rank_four_A1_local_assembly-7bd5a8c350}
and \ref{result-rank_four_A1_twisted_local_addendum-10a15e9581}.
The order of these rank-four constructions is root
and finite-word transport, native-$D_2$ source and
regular map, then transport to the paired classes.
The first step has no character-extension input.

For a pure paired rank-four factor at effective
order two the preceding native-$D_2$ construction
is transported in both effective signs.  At effective
order four use instead
Theorem~\ref{u-paired_rank_four_effective_four_decorated_source-ambient}.
Its source map is
Lemma~\ref{u-paired_rank_four_effective_four_decorated_source-source}
and is transported to the regular map before forming
relative labels.  The finite factor construction is
the identity on the defect-zero core tensor the
canonical principal rank-one torus map.  The same
central common-Lang $\Omega$ line is used on both
sides.  Its coupled word has square equal to the
existing local rank-one element and fourth power
equal to the new vector kernel; it is not assigned
an independent order-two relation.

At zero, each of the two rank-one labels and each
of the two coupled inertia signs gives the four
actual relative labels.  The field operators and
their source normalization are the same in the
global and local modules.  At a nonzero tag the
relative group is trivial and its returning field
is restored by the same power of the coupled
word on both sides.  Thus the extension map fixes
the zero reference convention for every relative
label.  The regular relative $C_2$ phase is formed
from that source extension and those finite pairs;
tensoring by any regular linear character preserves
this equality.  In particular it includes the
two common-Lang signs and the order-two and
order-four regular translates.  The endpoint's
pointwise and global character components both
equal $C_2$ for every tag and relative label.
The full-defect torus certificate and covering
uniqueness then give its complete inner corner,
as proved in the cited theorem.  This proves the
all-label, all-linear decorated endpoint rather
than substituting a generic cyclic iAM map.
Its upper is the inherited vector-preserving
upper; a full native triality upper is not added.

\subsection{Every whole-factor induction input lowers rank}
\label{subsec:ordinary-strict-rank-edges}

\begin{lemma}\label{lem:ordinary-strict-rank-edges}
The whole-factor inputs in the source construction
have the following ranks. At a fixed rank, the
finite modules, source extensions and regular maps
are constructed before the full block relation.
\end{lemma}
\begin{proof}
For a combined source delete the paired quarter
scope of rank $2\delta_Aw_A>0$.  The complement
has rank
\[
                   n_O=n-2\delta_Aw_A<n.
\]
Its whole source is toral and retains the inactive
quarter core.  When no orthogonal moving scope
remains, its actual character has defect zero and
identity applies.  Otherwise use the whole lower
toral map.  The two successive normal-product
transfers are
Proposition~\ref{result-combined_full_triple_transfer-0b4dcb1341}.
Their common Lang tags are actual source-centralizing
elements, and their linear covariance is the
normal-subgroup lift on the same projective pairs.
The full source, regular map and diagonal block
corners are respectively
Proposition~\ref{result-combined_d_ge_3_block_triple_assembly-a576df6a6f},
Lemma~\ref{result-combined_d_ge_3_block_triple_assembly-9fab0c905f},
and Theorem~\ref{result-combined_d_ge_3_block_triple_assembly-5899bd201d},
with the explicit finite $d=1,2$ replacements above.

In the opposite two-active source, delete the paired
orthogonal scope of rank $2\delta w_O>0$.  The
whole lower factor has rank
\[
 n_B=2r_O+k_0+\delta w_A=n-2\delta w_O<n
\]
and actual dual row
$D_{r_O}^{\eta_O}(q^2)A_{k_0+\delta w_A}^{\nu}(q)$.
It retains every coupled odd residual/toral operation.
For $r_O=0$ and odd quarter size, use the actual
determinant cover of
Lemma~\ref{result-folded_order_four_paired_toral_assembly-7c4d054f39}
and the independent proper type-$A$ packet/returning
transfer.  For even size use
Proposition~\ref{result-folded_order_four_opposite_component_certificate-6dbe325f52}.
With positive residual use the whole lower toral
factor.  The common-period source, all-label regular
map and complete diagonal block equations are
Lemma~\ref{result-folded_order_four_paired_toral_assembly-813039d878},
Proposition~\ref{result-folded_order_four_paired_toral_assembly-e4942124e9},
and Theorem~\ref{result-folded_order_four_paired_toral_assembly-ba065d25b8}.
The toral-quarter-only boundary $w_O=0$ instead
uses its independent finite source construction
and whole regular upgrade,
Proposition~\ref{result-opposite_folded_small_moving_augmentation-c423207e96}.
Its finite source precedes the two-active block
relation at that rank.

For two paired colours, deleting the orthogonal
paired scope leaves
\[
                    n'=R+2\delta w_A<n.
\]
The remaining factor is the whole one-quarter
paired scope with its actual defect-zero residual.
The whole lower call for local diagonal extension
is needed only in the split-even full-$V_4$ case.
Lemma~\ref{result-two_colour_local_regular_extendibility-ee4fefd625}
proves $n'\ge5$ there: $n'<5$ would force
$R=2$, $\delta=w_A=1$, whose actual residual
Jordan group is $D_1^+(q^2)$ or $\GL_2^{-\nu}(q)$;
neither has the required defect-zero unipotent
residual label.  Larger $\delta$ with $R=2$ is
allowed.  The other diagonal cases have independent
cyclic or proper-block-orbit extensions.
The full colour-mixing local extension is
Proposition~\ref{result-two_colour_local_regular_extendibility-fb634f857d};
the genuine moving module, exact colour inertia
and induction to the uncoloured normalizer are
Propositions~\ref{result-folded_order_four_two_colour_source-9842663d52},
\ref{result-folded_order_four_two_colour_source-d6f3c4bb6d},
and \ref{result-folded_order_four_two_colour_source-0e301d8dda}.
The all-label regular map and inner certificate
equations are
Lemma~\ref{result-folded_order_four_two_colour_block_assembly-0708b24ade}
and Proposition
\ref{result-folded_order_four_two_colour_block_assembly-53b62c7a23}.

For either one-active paired colour, the pure
moving full data have rank $m<n$ whenever
the residual rank $R$ is positive; tensor its
actual defect-zero residual character by identity.
The orthogonal-colour finite source and full
relative modules are
Lemma~\ref{result-folded_one_paired_colour_arbitrary_residual-c217f45c70}
and Proposition
\ref{result-folded_one_paired_colour_arbitrary_residual-e071e30e95}.
Its certificate and block data are
Lemma~\ref{result-folded_one_paired_colour_arbitrary_residual-28616d8853}
and Theorem
\ref{result-folded_one_paired_colour_arbitrary_residual-9805947d93}.
For the quarter colour the exact common-Lang
nonfusion and nonzero certificate are
Lemmas~\ref{u-folded_one_quarter_paired_residual_upgrade-nonfusion}
and \ref{result-folded_one_quarter_paired_residual_upgrade-8bdfd02755},
which give the retained source and complete
regular inner corner of
Proposition~\ref{result-folded_one_quarter_colour_arbitrary_residual-beaf459759}.
Neither uses the two-colour theorem to construct
its pure moving source.  With empty residual,
the pure source is an independent base construction
at the same rank.

The folded order-two pure source and arbitrary
residual mixed source have the same order.
Their finite moving modules precede the pure
regular map and certificate,
Proposition~\ref{result-folded_positive_pure_block_assembly-ebcb9e4017}
and Lemma~\ref{result-folded_positive_pure_block_assembly-16292259f3}.
For residual rank positive the pure moving call
has smaller rank and identity retains the residual.
The common-Lang mixed source, full relative modules,
regular map and block corners are
Lemma~\ref{result-folded_positive_mixed_central_gluing-bb0240d78e},
Propositions~\ref{result-folded_positive_mixed_central_gluing-a9d48363c1}
and \ref{result-folded_positive_mixed_central_gluing-f504ecc508},
and Theorem~\ref{result-folded_positive_mixed_central_gluing-219b56affb}.

Thus each ordinary whole-factor input
has strictly smaller natural rank.  Within a
fixed rank the finite source modules are built
before regular maps and block certificates.
The finite origin implications use these modules
as hypotheses; their later applications are not
inputs constructing those modules.
\end{proof}

\subsection{Proper labels and the characteristic-two branch}

For a proper label in odd characteristic and natural rank $n\ge5$,
choose the actual minimal dual Levi containing $H_F(s)$.
Lemma~\ref{lem:minimal-HF-strict-core} proves that
its non-toral orthogonal core is strictly
quasi-isolated and has natural rank $r<n$.
It uses the rational component image and the
torus $Z^\circ(\mathbf L^*)\widehat S_K$;
full algebraic-centralizer containment is not
substituted for $H_F(s)$.
All other factors are original determinant
packets over their actual packet fields.
Their independent finite Norm/source modules
and regular block maps are those of Section
\ref{sec:chapter-5}.  Their finite kernels,
central scalar conditions and actual Lang
classes are retained by
Lemma~\ref{result-proper_spin_levi_block_lift-7635ad349c}
and Lemma~\ref{result-proper_spin_levi_block_lift-b14f9960b7}.
The coherent regular family is
Theorem~\ref{result-proper_spin_levi_block_lift-26f6fe0f2e}.
The only orthogonal whole-factor input
therefore has smaller rank.  The returning transfer
uses the $H_F$ upper and local bimodules of
Theorem~\ref{br-thm:HFupper} and
Lemma~\ref{br-lem:localHF}; its actual inner
block equations are
Proposition~\ref{br-prop:integral}.

Native rank four is kept separate.  If a returning
diagram has three-cycle projection, the minimal
Levi classes are $1,A_1,A_1^3,A_2$ by
Proposition~\ref{u-d4_mixed_levi_class_cover-mixedexclude},
even for a mixed-only returning word.
Proposition~\ref{prop:d4-intrinsic-coprime-cover-input}
handles the intrinsic coprime covers; it permits
the $\mu_3$ kernel only at $\ell\ge5$.
At three, the actual derived-$A_2$ construction
is Theorem~\ref{result-proper_d4_a2_derived_block_lift-2a00b5588b}.
Its intrinsic ambient base and all-label source
upgrade are
Lemmas~\ref{result-d4_a2_intrinsic_Q_uniformity_upgrade-679fa476dd}
and \ref{result-d4_a2_intrinsic_Q_uniformity_upgrade-1a570b8596}.
Its regular block corner is
Lemma~\ref{result-d4_a2_intrinsic_Q_uniformity_upgrade-6b0995789d}.
A proper $A_3$ or $A_1^2$ class has only its
transposition diagram stabilizer; transport it
to the vector class and use the corresponding
actual source input.  Pure triality stability
does not need to be inferred from a mixed word.

For even characteristic the proper semisimple
centralizer is connected.  The honest chamber,
all unipotent sources, and all relative upper
modules are
Lemmas~\ref{lem:qeven-levi-chamber},
\ref{lem:qeven-levi-all-unipotent}, and
\ref{lem:qeven-levi-all-relative}.
These direct finite modules precede the proper
returning transfer and do not assume arbitrary
type-$A$ target iAM.  The central unipotent
branch is
Theorem~\ref{u-even_characteristic_unipotent_assembly-unip}.
The natural $D_4(2)$ auxiliary uses its actual
$C_3^4$ base and source modules,
Proposition~\ref{u-natural_d4_2_intrinsic_Q_auxiliary-source}
and Theorem~\ref{u-natural_d4_2_intrinsic_Q_auxiliary-full}.
The exceptional universal cover is the established
separate boundary.  The ordinary rank induction
does not introduce rational ${}^3D_4$ as a source
factor.

\subsection{Equivariant seed fibres and transport of the actual upper}
\label{subsec:seed-origin-transport}

\begin{lemma}[The actual regular quotient at the toral source]
\label{lem:seed-regular-torus-quotient}
Let $\mathbf G\le\mathbf X$ be the ordinary regular embedding,
and suppose $Q\le\mathbf T^F$ for an $F$-stable maximal
torus $\mathbf T$ of $\mathbf G$. Put $G=\mathbf G^F$,
$X=\mathbf X^F$, $M=\N_G(Q)$ and $\widetilde M=\N_X(Q)$.
Then $X=G\widetilde M$ and restriction identifies
\[
 \widetilde M/M\simeq X/G,\qquad
 \Lin(X/G)\simeq\Lin(\widetilde M/M).
\]
This concerns the actual finite quotients, including every
represented central scalar.
\end{lemma}
\begin{proof}
The subgroup
$\widetilde{\mathbf T}=\mathbf T\Z(\mathbf X)$
is a connected $F$-stable maximal torus of $\mathbf X$.
Writing $\overline{\mathbf Z}=\mathbf X/\mathbf G$, the
two exact sequences have connected kernels:
\[
 1\longrightarrow\mathbf T\longrightarrow
 \widetilde{\mathbf T}\longrightarrow\overline{\mathbf Z}
 \longrightarrow1,\qquad
 1\longrightarrow\mathbf G\longrightarrow\mathbf X
 \longrightarrow\overline{\mathbf Z}\longrightarrow1.
\]
Lang's theorem makes both maps on fixed points onto
$\overline{\mathbf Z}^{F}$, with kernels $\mathbf T^F$ and
$G$, respectively. Thus $X=G\widetilde{\mathbf T}^{F}$.
The latter torus centralizes $Q$, so lies in $\widetilde M$.
Finally $\widetilde M\cap G=M$ gives the quotient isomorphism
and its full character-dual isomorphism. No quotient by an
inner, central or scalar kernel was inserted into this argument.
\end{proof}

The quasi-isolated equality
$Q=\Z(\mathbf L)^F_\ell$ in
Proposition~\ref{prop:intrinsic-quasi-base} is one sufficient
instance: an $F$-stable maximal torus of $\mathbf L$ is maximal
in $\mathbf G$ and contains its centre.
For proper labels in odd characteristic,
Lemma~\ref{result-proper_spin_levi_block_lift-b14f9960b7}
constructs the actual algebraic product torus
$\mathbf T=\mu(\prod_i\mathbf T_i)$, with
$Q_i\le\mathbf T_i^F$ and $Q=\mu(\prod_iQ_i)$.
The original packet fields, coordinate depths, full algebraic
torus factors and two-primary Lang classes are retained in
Lemmas~\ref{u-proper_levi_intrinsic_base_uniformity-packet}
and \ref{u-fixed_defect_uniform_local_subgroup_adversarial_audit-lang}.
For proper labels in characteristic two,
\eqref{qeven-levi-eq-1} and
Lemma~\ref{u-even_characteristic_proper_levi_transfer-cabanes}
identify the actual intrinsic base as
$Q=\Z(\mathbf L)^F_\ell$ for the unipotent source
inside the proper Levi $\mathbf K$.
Choose an $F$-stable maximal torus of that $\mathbf L$;
it contains $Q$ and is maximal in $\mathbf K$ and hence
in $\mathbf G$. Here $\mathbf L$ need be $d$-split only
inside $\mathbf K$.
Thus each proper branch supplies the actual torality required
by the Lang lemma, independently of an ambient $d$-split
source-centre calculation. In characteristic two the small
physical factors use the ambient adjoint source-extension
theorem and the actual relative pullback, rather than the
odd-characteristic determinant-faithfulness argument.

\begin{lemma}[The ordinary regular cells use all quotient linears]
\label{lem:seed-all-linear-cells}
Let $R\lhd X$ be finite, with $X/R$ abelian, and suppose
restriction from $X$ to $R$ is multiplicity-free and maximal
extendibility holds. Two characters of $\Irr(X)$ have the
same ordinary constituent orbit if and only if they differ
by multiplication by a character of $\Lin(X/R)$.
Consequently an actual bijective regular map covariant for
all identified regular quotient linears induces a bijection
of the ordinary regular cells. These cells are formed from
actual irreducible characters modulo the full linear action,
before any source/relative-label presentation is used.
\end{lemma}
\begin{proof}
If $\widetilde\chi'=\widetilde\chi\rho$ with
$\rho\in\Lin(X/R)$, their restrictions to $R$ are equal.
Conversely suppose they share $\chi\in\Irr(R)$ and let
$I=X_\chi$. Fix an extension $\widehat\chi$ to $I$.
Clifford correspondence gives
\[
 \widetilde\chi=\Ind_I^X(\widehat\chi\tau),\qquad
 \widetilde\chi'=\Ind_I^X(\widehat\chi\tau'),
                    \quad \tau,\tau'\in\Lin(I/R).
\]
The character $\tau'\tau^{-1}$ extends from $I/R$ to
the finite abelian group $X/R$; let $\rho$ be such an
extension. Tensor compatibility with ordinary induction
gives $\widetilde\chi'=\widetilde\chi\rho$.
Clifford restriction is transitive on its ordinary
constituents, so sharing a constituent is equivalent to
sharing the full constituent orbit. Applying this proof
independently to the actual global and local regular
groups, and using covariance for the full linear actions,
proves the assertion about the quotient cells. In the actual
toral-source regular embedding, the preceding lemma proves
that restriction identifies the full global and local quotient
linear groups. A finite source cover retains this quotient
identification together with its represented scalar kernel;
the argument does not replace it by its odd-order quotient.

More precisely, Clifford correspondence also gives
\[
 \{\rho\in\Lin(X/R):\widetilde\chi\rho=\widetilde\chi\}
      =\operatorname{Ann}_{\Lin(X/R)}(I/R).
\]
Indeed an induced twist is equal to the original character
if and only if its $\chi$-Clifford correspondent is unchanged,
which is equivalent to $\rho|_I=1$. A bijective full-linear
covariant regular map has identical full selftwist subgroups
on its two sides. Character duality of the actual finite
abelian quotient therefore identifies the inertia subgroups
$I/R$ themselves, and hence their images after factoring out
the common central conjugation kernel. This proves the
all-label equality of $H_p$, independently of an existential
component certificate.

Any repeated source/relative-label presentations of the same
regular character first give that same actual character.
If they give distinct regular characters with the same
ordinary orbit, the displayed formula identifies precisely
the full quotient-linear equivalence. Thus passing to the
cells creates neither a hidden duplication nor an additional
identification based on a relative degree or a shorter tag
orbit. In particular replacing all linears by only their
odd-order subgroup would not prove this equivalence.
\end{proof}

\begin{lemma}[One quasi-isolated seed pair for every retained cell]
\label{lem:quasi-uniform-seed-fibres}
Fix one quasi-isolated canonical source family and its already
constructed actual upper-stable source transversal. Choose its
canonical $Q$-killing representative $\lambda_0$ once, and put
$c_0=\bl_L(\lambda_0)$, where $L=\C_G(Q)$ and $N=\N_G(Q)$.
Let $B_0$ be the canonical global block attached to
$(\mathbf L,\lambda_0)$ by \cite[Proposition~2.1.7]{Eng13}.
The canonical source inclusion of
\cite[Proposition~2.1.6]{Eng13}, using $L=\C_G(Q)$,
puts $(Q,c_0)$ in this block. Select the maximal Brauer
pair supplied by the independent canonical source-defect
construction, in the actual packet realization of
Proposition~\ref{prop:intrinsic-quasi-base} and
\cite[Proposition~4.1.1 and its proof]{Eng13}. Its defect is
$D_0=Q\rtimes P_{\mathrm{def}}$, where
$P_{\mathrm{def}}$ consists of the odd-order lifts of
packet permutations in the actual source-block inertia.
This specific maximal pair lies above $(Q,c_0)$.
No arbitrary conjugate maximal pair above that subpair is
selected. Let $b_0$ be the canonical
local block in $N$ with that same Brauer correspondent in
$\N_G(D_0)$; equivalently it is the unique block covering the
$N$-orbit of $c_0$ in the canonical source construction.
Thus $b_0^G=B_0$ is defined through the full defect normalizer.
No block induction from $L$ to $G$ is asserted solely from
the nonmaximal subpair $(Q,c_0)$.

Use the already constructed genuine full source upper module
of $\lambda_0$, its same-map regular lift, the independent
regular block membership and the actual global and local
good-origin decompositions. On this entire retained family,
every matched full-linear regular cell has compatible good
origins in this one pair $B_0,b_0$, fixed by its common full
returning companion image. The selection retains every
height-zero tag and relative label and every regular linear
translate. It does not choose a new block for each cell.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:regular-height-zero-source-union}
and the actual source restriction, every retained ordinary
source has the form
\begin{equation}
 \lambda_t=\lambda_0^{n\widetilde l}\,\xi_t|_L,
 \qquad \bl_L(\lambda_t)=c_0^{n\widetilde l},
 \qquad \kappa(\lambda_t)=\lambda_0^{n\widetilde l},
 \label{eq:uniform-seed-source-blocks}
\end{equation}
with actual $n\in N$, $\widetilde l\in\widetilde L$ and an
$\ell$-power-order linear twist $\xi_t|_L$. Such a twist
reduces to one in characteristic $\ell$, proving the block
equality. Canonical uniqueness proves the last equality.
Regular quotient linears restrict trivially to the ordinary
groups, so their complete translates preserve this same
ordinary source-block orbit.

The canonical induction-membership statement of
\cite[Proposition~2.3.5]{Eng13} puts each global retained
regular series in a regular block covering the diagonal
block orbit of this $B_0$. Unique centralizer covering puts
the matched local series in a regular block covering the
orbit of this $b_0$. Here the global block is fixed by the actual source
classification and membership statements of
\cite[Propositions~2.1.7 and 2.3.5]{Eng13}; membership of a
common small subpair alone is not used to identify it.
For this fixed $B_0$, characteristic $Q$ gives
$\N_G(D_0)\le N$. Its established canonical full-normalizer
correspondence and the unique local cover identify precisely
the $b_0$ stated above, with the same full Brauer correspondent. Consequently every
matched regular cell meets $B_0,b_0$, by
Lemma~\ref{result-good_origin_block_fibre_second_independent_audit-6bcb0e8b75}.
Writing $\Delta$ for the effective diagonal group and $J$
for the common block inertia, this is the same surjection
$\Delta/H_p\to\Delta/J$ on each cell $p$. It is block
restriction before any ordinary bijection.

A returning companion on any cell has the same-actual-normalizer
erasure of
Lemma~\ref{result-good_origin_block_fibre_second_independent_audit-7bd91eb664}
and Proposition~\ref{u-good_origin_returning_tag_erasure-seed}.
The upper-stable transversal therefore restores the one chosen
$\lambda_0$ by an inner-$N$ correction. Its one full upper
module fixes the trivial-relative seed after induction.
Thus $b_0$ is stable under every returning image, and its
common Brauer correspondent and canonical global block make
$B_0$ stable under that same image. This proves stability
simultaneously on the entire family, without asserting
individual tagged-source fixedity.

If $J=\Delta$, all independently supplied good points
already lie in $B_0,b_0$. In the cyclic trivial-action
branches, Lemma~\ref{result-global_good_origins_semiratios_adversarial_audit-a5036b340a}
makes every point of each cell fixed and genuinely extendible
to its actual returning inertia. Choose a point in each
selected fibre. This includes the faithful-vector branches
and the pure-paired field-only branches on their stated
companion domains.

In a graph-sensitive branch choose the supported actual
source graph $g$ once, as in
Lemma~\ref{lem:supported-actual-graph} and its native
rank-four source-class transport. For this pure supported reflection, the individual
$\widetilde L$-restriction orbit is stable, not merely its
$N\widetilde L$ orbit. Indeed its dual natural reflection
acts inside one separately rational orthogonal eigenspace,
so fixes the projective semisimple source parameter $s_L$
and exchanges no parameter packet. It acts on the connected
unipotent source by $\delta_1$ alone. The retained condition
$\alpha^{\delta_1\delta_2}=\alpha$, through the injective
central-two unipotent tensor pullback, gives
$\alpha_1^{\delta_1}=\alpha_1$ separately; it is the identity
on the whole quarter core, including an odd inactive core.
The rational isotypic restriction-orbit correspondence of
\cite[Sections~1.3.6--1.3.7]{Eng13} therefore gives
\begin{equation}
              \Irr(L\mid\Sigma_0)^g=\Irr(L\mid\Sigma_0)
 \label{eq:uniform-seed-individual-source-orbit}
\end{equation}
for a regular source $\Sigma_0$ above $\lambda_0$.
A central tag in its regular lift changes a quotient-linear
cover and does not change this ordinary restriction orbit.
Both $\lambda_0$ and $\lambda_0^g$ belong to the upper-stable
$\widetilde L$-transversal in this same individual orbit,
so $\lambda_0^g=\lambda_0$. This needs no inner-$N$
correction of $g$. The native $D_2T_2/A_1^2T_2$ cases
transport this whole source tuple, regular cover and actual
graph by Lemma~\ref{lem:d4-independent-triality-transport};
the equality is preserved by that finite-group isomorphism.
The boundary two-scope constructions use the same literal
reflection and connected label calculation, without importing
CS6.7 outside its stated domain.
In the selected packet realization, $g$ fixes $Q$
pointwise and is the identity on every moving packet and
its permutation lift. It is also the identity on the
whole quarter core; an inactive odd quarter core contributes
no additional noncentral odd defect. Hence it centralizes
$D_0=Q\rtimes P_{\mathrm{def}}$ pointwise. This conclusion
is about the selected canonical maximal pair, not every
maximal pair containing $(Q,c_0)$. On passing through the
central two-cover, a possible commutator with an odd-order
permutation lift belongs to the central two-kernel and is
trivial: such commutators define a homomorphism from the
odd defect group to that kernel. In the native source-class
transport, carry the entire maximal pair, $D_0$, $Q$,
$\lambda_0$ and $g$ through the same pinned triality
isomorphism; pointwise centralization and the source
transversal are then transported together. The one full
source module restricts to its two canonical graph
extensions.
Propositions~\ref{result-dade_canonical_source_extension-cf332e88ac}
and \ref{result-good_origin_block_fibre_second_independent_audit-08b2515462}
apply their two Harris--Kn\"orr comparisons at the actual
common full defect normalizer. They make every character
of $B_0$ and every character of $b_0$ graph-fixed, with
one extension in each of their two graph-cover blocks.
The same $\lambda_0,c_0,g$ are used for every tag and
relative label in this conclusion.

For $H_p=1$ and $|J|=2$, each selected block fibre has
two points, all fixed by $g$. The full fixed-point coset
in the free cell also has two points, since
$\ker(g-1)=J$ for its $V_4$ transvection or $C_4$ inversion.
Hence
\begin{equation}
 \operatorname{Fix}(g)\cap\Irr(G\mid\widetilde\chi_p)
       =\Irr(B_0)\cap\Irr(G\mid\widetilde\chi_p),
 \label{eq:uniform-seed-fixed-fibre}
\end{equation}
and the identical equality holds locally with $b_0$ and
$\widetilde\psi_p$. In particular $g$ returns every such
cell, because it fixes a constituent in that cell. The full
returning good-origin projection therefore contains its
actual graph image. Every good origin fixed by that full
image lies in precisely this same selected seed fibre.
The entire represented \cite[Lemma~6.11]{CS26} transport,
including its exceptional diagonal correction and field
word, is used on both sides.

For $H_p=J$ the selected fibre is a singleton. The preceding
same-normalizer erasure makes it fixed by every returning
image. Cyclic projections give genuine extensions with
their existing finite period. If the projection is noncyclic,
its pure graph is the supported one above. For every
returning field the actual Brauer-pair correction fixes
$\lambda_0$ and belongs to its full source inertia.
Therefore it fixes the very same restriction of the one
source module to $L\langle g\rangle$. It also fixes the
other graph-source extension, which differs by the unique
nontrivial $C_2$ linear. Naturality of the two common
Harris--Kn\"orr comparisons makes the same two global and
local graph-cover blocks stable under all such fields
simultaneously. Lemma~\ref{result-dade_graph_cover_field_extensions-3c1c821609}
and Proposition~\ref{result-dade_graph_cover_field_extensions-a84b054045}
then extend each singleton to its full returning inertia,
retaining the commutator and the finite power words.
No cover block or companion period is chosen independently
for a new cell.

These are the stable-block, trivial-action, free graph-line
and singleton graph--field branches of the effective ordinary
diagonal group. A native proper $J$ line has only its actual
line-stabilizing transposition, by
Proposition~\ref{prop:d4-two-two-source-projection} and the
pointwise native component calculation; its full source-class
transport was included above. Thus the same selection works
once per returning parameter orbit throughout the retained
quasi-isolated family. The source and regular map were fixed
before it. This selection neither infers an ordinary map from
covariance uniqueness nor assumes good points for a prescribed
raw companion in every other block fibre.
\end{proof}

\begin{lemma}[An equivariant map on the selected seed fibres]
\label{lem:seed-fibre-affine-map}
Let $B_0,b_0$, $D_0$ and $Q_0$ be the selected canonical
seed data above, and put $M_0=\N_G(Q_0)$. Use the actual
block Frattini action group
\begin{equation}
 A_0=\Aut(G)_{B_0}/\Inn(G)
       \simeq\Aut(G)_{Q_0,B_0}/\Inn(M_0).
 \label{eq:seed-actor}
\end{equation}
Let $J$ be its normal diagonal block-inertia subgroup.
Suppose the strict regular map and full linear covariance
identify the $A_0$-sets of ordinary regular-orbit parameters.
For a matched parameter $p$, suppose its selected global
and local block fibres are transitive $J$-sets with the same
point stabilizer $H_p\le J$. Suppose the independently
proved actual global and local good-origin decompositions
give points $x_p\in\Irr_0(B_0)$, $y_p\in\Irr_0(b_0)$,
fixed by the same full returning companion image $E_p$,
with identical central characters on $\Z(G)$, and
$A_{0,p}=J E_p$.
Then, after choosing one such pair for each $A_0$-orbit of
parameters, there is an $A_0$-equivariant bijection on the
whole seed block family determined by
\begin{equation}
                     a x_p\longmapsto a y_p.
 \label{eq:seed-orbit-map}
\end{equation}
On the selected fibres it is the literal coset map
$dH_p\mapsto dH_p$, and it transports one common
source/origin normalization. It has no relative-degree
restriction.
\end{lemma}
\begin{proof}
The equality in \eqref{eq:seed-actor} follows by restoring
the chosen defect inside the invariant block. An automorphism
fixing $B_0$ sends $D_0$ to a $G$-conjugate. An inner
correction restores $D_0$ and hence its characteristic $Q_0$.
The intersection of $\Inn(G)$ with the $Q_0$-normalizer is
$\Inn(M_0)$, since $\Z(G)\le M_0$. A $Q_0$-normalizing
block automorphism fixes $b_0$: restore its defect using an
inner element that normalizes $Q_0$, use the common Brauer
correspondent, and induce back to $M_0$. Thus the right-hand
quotient really acts on $\Irr(b_0)$. Different lifts of the
same element differ by an inner automorphism of $M_0$ and
have the same character action. In particular local companion
actions use the actual group $\N_{G\mathcal E_p}(Q_0)$,
where $\mathcal E_p$ is the full represented returning
companion upper with character-action image $E_p$; they are
not stipulated actions of formal pure symbols.

The regular map descends to the parameter sets because
two regular characters over the same ordinary regular orbit
differ by a full regular quotient-linear character, and the
bijective regular map commutes with every such character.
Its actual upper equivariance identifies the parameter action.
The equality of $H_p$ uses independently multiplicity-free
restrictions on both sides and their full linear selftwists.
These facts identify the parameters and their diagonal inertia;
they do not yet choose an ordinary fibre map.

The common returning image $E_p$ is obtained before the
ordinary bijection. It is the full regular-cell stabilizer
projection of
Lemma~\ref{result-global_good_origins_semiratios_adversarial_audit-e3e07ee066}.
A returning global projection is the
projection stabilizing the actual full-linear regular cell;
strict regular upper equivariance gives the same local cell
return. Block/maximal-pair Frattini correction in $G$ restores
its defect and hence $Q_0$. Its local action is then defined
by that actual $Q_0$-normalizing lift. Restriction to the source
gives $\lambda_t^u=\lambda_t^{n\widetilde l}$; the unique
$Q_0$-killing canonical character gives
$\kappa(\lambda_t)^u=\kappa(\lambda_t)^{n\widetilde l}$
with the same $n,\widetilde l$. The upper-stable source
transversal removes this actual inner-$M_0$ correction.
The full source extension and its restricted-family
\cite[Proposition~2.3]{CS26} lift therefore use this same
returning companion on the ordinary local source. These are
the independent source-actor inputs of
Lemma~\ref{result-good_origin_block_fibre_second_independent_audit-7bd91eb664}
and Proposition~\ref{u-good_origin_returning_tag_erasure-seed}.
Use the whole represented \cite[Lemma~6.11]{CS26} transport,
including its diagonal correction, for an inherited upper.
All products and periods are those of these actual lifts.
The global and local good-origin decompositions then give
the same image $E_p$ in $A_0/J$, represented as an actual
subgroup of $A_{0,p}$; no fixed-defect bijection or its
consequent local-image lemma has been used.

For a proper-Levi parameter cell, first fix the selected
source block $c_0$, an actual maximal $c_0$-Brauer pair
$(D_0,c_{D_0})$, and its corresponding maximal ambient
$B_0$-pair under the same splendid BR equivalence. Put
$Q_0=Q_{D_0}$ and let $b_0$ be the block of
$\N_G(Q_0)$ with the prescribed common Brauer correspondent.
These pair choices are made once for the seed block.

The full-linear regular cell $p$ is one ordinary regular
orbit, by Lemma~\ref{lem:seed-all-linear-cells}. Choose a
Sp\"ath-II good point $\chi'_p$ in this orbit, lying in a
block $B'_p$ of its saturated diagonal block family. Choose
its source block $c'_p$ and maximal source pair, and the
corresponding ambient pair, in the already coherent family.
Every such orbit meets $B_0$. Since
$\widetilde G=G\widetilde L$ and inner $G$ fixes ordinary
global characters, a diagonal $\delta_p\in\widetilde L$
can take $B'_p$ into $B_0$. The actual diagonal BR covariance
and injectivity give $(c'_p)^{\delta_p}=c_0$.
Choose $g_p\in L$ carrying the resulting maximal source
$c_0$-pair to the chosen $(D_0,c_{D_0})$. Equivariance of
the BR Brauer-pair correspondence carries its ambient
maximal pair by this same $g_p$.
Let $k_p$ be the actual automorphism given by this complete
diagonal and inner pair transport, and put
\[
 x_p=(k_p)_*\chi'_p,\qquad
 E_p=k_pE_{\chi'_p}k_p^{-1}.
\]
Then $k_p(Q'_p)=Q_0$ by intrinsic uniqueness of the maximal
normal abelian base $Q_D$, and
$k_p$ takes the matched local block $b'_p$ to $b_0$:
the transported maximal pairs have the same Brauer
correspondent in $\N_G(D_0)$, and
$\N_G(D_0)\le\N_G(Q_0)$ gives its unique corresponding
block there. This is not an independently chosen local
translation. The point $x_p$ stays in the same full-linear
regular cell: its diagonal step is inner in
$\widetilde G$, and its $G$ step fixes its ordinary
character. The same $k_p$ conjugates the full global and
local source normalizers. On the actual regular quotient
$\kappa$ one has
$\kappa(k_pmk_p^{-1})=\kappa(m)$, since that quotient is
abelian. Thus the same rational quotient linears and
full-linear cells transport; motion of $Q'_p$ creates
no further parameter identification. If the source family is realized at an already
fixed $Q$, one may take $\delta_p$ in
$\N_{\widetilde L}(Q)$ using
$\widetilde L=L\N_{\widetilde L}(Q)$ from the actual
Lang equation \eqref{u-proper_spin_levi_block_lift-eq-11},
or the characteristic-two product \eqref{qeven-levi-eq-6}.
The native intrinsic-$A_2$ endpoint uses its separate
full-coordinate torus for this equality. Intrinsic uniqueness
then makes the restoring $g_p$ normalize this $Q$ too.
The argument otherwise transports its actual pair and $Q$
together.

Use the ordinary saturated-family map, before its finite
conclusion,
\[
 \Psi_{B'}=R_{{\rm loc},B'}\circ\varphi_{c'}\circ R_{B'}^{-1}.
\]
Its coherent source covariance
\eqref{u-proper_spin_levi_block_lift-eq-23}--
\eqref{u-proper_spin_levi_block_lift-eq-24}, the actual
BR groupoid covariance, and the returning equation
\eqref{u-proper_levi_saturated_BR_transfer_variant-eq-6}
give the literal ordinary equality
\[
 y_p=\Psi_{B_0}(x_p)
       =(k_p)_*\Psi_{B'_p}(\chi'_p),\qquad
 \theta_p=R_{B_0}^{-1}(x_p).
\]
Thus this is the same pair selected by
\eqref{u-proper_levi_saturated_BR_transfer_variant-eq-5},
now in the fixed $B_0,b_0$. Transport its source matrices
and associated projective pair by $k_p$ on both sides.
Every represented kernel, central scalar, relative module,
quotient-linear comparison and actual power or commutator
word is transported with them. For example $u^a=v$ becomes
$(k_puk_p^{-1})^a=k_p(v)$. The full returning complement is
this conjugated $E_p$; it need not be the old pinned one.
These equalities use the independently constructed ordinary
source family and BR maps, not a final fixed-defect map or
its projective/trace conclusion. Regular covariance alone
would not determine the displayed ordinary equality.
The returning-normalizer identity
\eqref{u-proper_levi_saturated_BR_transfer_variant-eq-6} and
ordinary source-family equivariance give equivariance of $\Psi$
before its finite iAM conclusion. Equations
\eqref{u-proper_levi_saturated_BR_transfer_variant-eq-7}--
\eqref{u-proper_levi_saturated_BR_transfer_variant-eq-9} prove that
this exact image of the global good point is a good local point
with the common returning decomposition; equation
\eqref{u-proper_levi_saturated_BR_transfer_variant-eq-10} gives its
common ratios. Thus these points retain the same source pair
$\theta_p,\varphi_c(\theta_p)$ and its associated projective
representations. No arbitrary translation of $y_p$ inside its
regular cell is made. On this proper orbit the coset construction
below agrees with $\Psi$ by its initial pair and equivariance,
so it retains the same source Clifford correspondents.

Use these pairs on proper cells. On the remaining,
quasi-isolated cells use
Lemma~\ref{lem:quasi-uniform-seed-fibres}: its one
$\lambda_0,c_0$ and canonical maximal pair fix the same
$B_0,b_0$ for every cell, and its all-character graph-cover
and same-normalizer erasure arguments select compatible
good points there for the full returning image.
Choose $x_p,y_p$ once per parameter orbit in these seed
fibres. Their good-origin decompositions give the common
full returning image $E_p$. To obtain the
whole parameter stabilizer, take $a\in A_{0,p}$ and its
returning companion projection $e\in E_p$. The global
good-origin decomposition makes $e$ fix $x_p$, hence also
$B_0$. Thus $e\in A_{0,p}$. Removing this actual projected
return from $a$ leaves a diagonal actor fixing $B_0$, hence
an element of $J$. Conversely $J$ fixes the regular parameter
and every $e\in E_p$ returns it. This proves
$A_{0,p}=J E_p$, rather than merely equality of its order
with the order of that product. The local source-actor
construction above realizes precisely these same $e$ by
$Q_0$-normalizing Frattini lifts.
For $d\in J$, $e\in E_p$, the element $de$ fixes $x_p$
exactly when $d\in H_p$, and it fixes $y_p$ under precisely
the same condition. Consequently
\[
                  A_{0,x_p}=H_p E_p=A_{0,y_p}.
\]
If $a x_p=a' x_p$, then $a'^{-1}a$ lies in this common
stabilizer, so $a y_p=a' y_p$. This proves well-definedness
of \eqref{eq:seed-orbit-map}; the converse gives injectivity,
and transitivity gives surjectivity on the full matched orbit.
Equivariance follows by multiplying $a$ by any further actor.
Choosing once per parameter orbit makes these maps disjoint
and gives the whole seed-family bijection. For $d\in J$,
the formula reduces exactly to $dH_p\mapsto dH_p$.
Every actor induces the same automorphism of $\Z(G)$ on
the two sides; the local Frattini correction is inner and
fixes $\Z(G)$ pointwise. The equality of the seed central
characters therefore holds on every transported matched pair.

Fix an actual regular lift $\widetilde x$ of $x_p$ and
its prescribed regular image $\widetilde y$. Its restriction
contains $y_p$, because the image cell is the whole ordinary
orbit of $y_p$. Multiplicity one gives the unique Clifford
correspondents $\widehat x,\widehat y$ on their actual regular
inertias. They are genuine extensions. This fixes the
inertia-extension correspondence from the same regular map.
Changing $\widetilde x$ by a full quotient linear changes
both correspondents by the same restricted linear. For an
actual returning $e$ fixing the two origins, write
$\widehat x^e=\widehat x\nu_e$. Extend $\nu_e$ to a full
regular quotient linear $\rho_e$. Induction, strict upper
equivariance and full linear covariance give
\[
 \widetilde x^e=\widetilde x\rho_e,
 \qquad \widetilde y^e=\widetilde y\rho_e,
 \qquad \widehat y^e=\widehat y\nu_e
\]
under the actual quotient identification. Two choices of
$\rho_e$ differ by the common full selftwist group, so their
restrictions to both inertias agree. Thus the common ratios
are literal and independent of that extension choice. The
local correspondent is the one from the already fixed source
map $\Lambda$ and its strict restricted-family lift. Selecting
one origin pair and these correspondents per parameter orbit,
then transporting them, therefore fixes the whole source
normalization rather than changing a $J/H_p$ translation
for each character.

The acting group in this proof is the seed block stabilizer
and its actual local quotient, with diagonal group $J$.
The regular-embedding surjection is the toral-source result
proved above. Companion actions instead use the actual block
Frattini lifts, not a surjection asserted for a general
returning upper. Source-cover identifications are used only
in the families where the cited source constructions prove them.
Other block fibres and local subgroups are handled by the
whole-family transport lemma, rather than a fictitious common
full-$\Delta$ normalizer action. Genuine source modules, their
restricted-family lift and their common ratios are selected once
on each representative parameter cell and then transported on
its whole orbit. All scalar and Pin words stay in these modules;
quotienting inner actions here is only a character-set calculation.
\end{proof}

For the applications, the selected-pair premises are the
trivial-action and stable-block branches of
Lemma~\ref{result-global_good_origins_semiratios_adversarial_audit-a5036b340a},
or the graph-sensitive seed alignment of
Proposition~\ref{result-good_origin_block_fibre_second_independent_audit-08b2515462}
and Proposition~\ref{result-global_good_origins_semiratios_adversarial_audit-c408e2dffb}.
In native rank four, $J=\Delta$ uses its independent full
diagram source modules; a proper $|J|=2$ uses only the
actual line-stabilizing transposition, with the other diagrams
transporting the complete source-class family. The faithful-vector
branches use their actual cyclic, trivial-diagonal-action
inputs. In every branch $E_p$ is the image of the full
represented returning regular-cell upper in the cited result.
The finite word kernel of that represented upper remains in
its source modules, even when it is trivial in the character
action quotient. These premises do not follow from a
graph-only extension or from equality of the sizes of
$H_p$ and $J$.

There can be more than one ordinary constituent correspondence
under the same regular bijection: a translation in $J/H$ can
remain. Full quotient-linear covariance alone does not remove it.
Equation \eqref{eq:seed-orbit-map}, with the chosen actual source/origin normalization,
specifies the map. Other block fibres must use its transported
normalization, not an independently selected point for each
character. The common semiratios are those from this same
$\Lambda$ and its strict regular lift. Gallagher comparison
under full linear covariance applies after the origins have
been fixed; transport preserves the resulting literal ratios.

For transport, write
$h_*\theta=\theta\circ h^{-1}$ and $h_*$ on groups means
their image under the actual automorphism $h$.

\begin{lemma}[Whole-family transport of the seed block and its actual upper]
\label{lem:seed-family-finite-transport}
Let $G$ be perfect with two-primary centre, and let $B_0$
have odd defect $D_0$ with intrinsic base $Q_0$, its unique
maximal normal abelian subgroup.
Put $M_0=\N_G(Q_0)$, and let $b_0$ have the same Brauer
correspondent as $B_0$ in $\N_G(D_0)$. Suppose a whole source
family gives an $\Aut(G)_{D_0,B_0}$-equivariant bijection
$\Omega_0:\Irr_0(B_0)\to\Irr_0(b_0)$, with one fixed
source/origin normalization, full relative labels, strict
regular covariance and all regular quotient-linear translates.
Suppose this seed map preserves the common central character
on $\Z(G)$.
Suppose its matched good origins satisfy the five finite
source data. These hypotheses concern source modules,
extensions and diagonal inner-corner equations only.

Let $B=h_*(B_0)$ have prescribed defect $D=h_*(D_0)$.
Then $Q=h_*(Q_0)$, $M=\N_G(Q)=h_*(M_0)$, and
\begin{equation}
 \Omega_B(\theta)=
          h_*\Omega_0(h_*^{-1}\theta)
 \qquad(\theta\in\Irr_0(B_0^h))
 \label{eq:seed-family-map}
\end{equation}
is an $\Aut(G)_{D,B}$-equivariant bijection preserving central
characters and Brauer blocks. It retains the transported whole
source normalization and all regular restrictions and ratios.
For every matched pair in $B,b=h_*(b_0)$ the five source data
follow by transport from the matched good pair in its seed
regular orbit. Its actual
companion is the conjugated complement, with its original finite
words transported; it need not be the original pinned complement.
The construction is independent of $h$ among transports from
the same normalized seed pair sending both $B_0,D_0$ to $B,D$.
If, in addition, the original common projective and trace
clauses have been established for the matched good origins,
then those clauses hold for every transported matched pair.
This additional conclusion is applied only after the finite
Schur and trace arguments, not to obtain the source data.
\end{lemma}
\begin{proof}
Uniqueness of the maximal normal abelian base gives
$h(Q_0)=Q_D$ and hence the equality
of the normalizers. Brauer correspondence and induction commute
with group isomorphisms, so $b=h_*(b_0)$ is the required target
block. For $u\in\Aut(G)_{D,B}$ the conjugate
$h^{-1}uh$ belongs to $\Aut(G)_{D_0,B_0}$. Applying the seed
equivariance inside \eqref{eq:seed-family-map} proves equivariance under $u$.
If $h'$ is another such transport, $h^{-1}h'$ is in the seed
block-and-defect stabilizer, and the same equality proves that
\eqref{eq:seed-family-map} is unchanged. No fixed-defect union map was used here.

Transport the source matrices themselves:
\begin{equation}
 D^h(h(l))=D(l),\qquad
 \Lambda^h(h(\lambda))(h(u))=\Lambda(\lambda)(u),\qquad
 \eta^h(h(w))=\eta(w).
 \label{eq:seed-source-matrix-transport}
\end{equation}
The last formula uses the induced isomorphism of the actual
relative quotients. It is a genuine arbitrary-dimensional
module identity. Restriction, induction and tensor product
commute with $h$; for example
\begin{equation}
 h_*\Ind_{N_\lambda}^{N}(\Lambda(\lambda)\eta)
 =\Ind_{h(N_\lambda)}^{h(N)}
                     (\Lambda^h(h\lambda)\eta^h).
 \label{eq:seed-source-induction-transport}
\end{equation}
Transport the prescribed finite regular character map by
$\widetilde\Omega^h(h_*\widetilde\chi)
 =h_*\widetilde\Omega(\widetilde\chi)$, and quotient
linears by composition with $h^{-1}$. Together with \eqref{eq:seed-source-matrix-transport}--\eqref{eq:seed-source-induction-transport}
this transports its complete source/relative presentation and
ordinary restricted correspondence. In the Lie-family
application, $h$ is lifted to the actual regular and
diagram--field upper, and the already proved strict upper
covariance identifies this transported regular map with the
same prescribed regular construction on the target family.
This is an application of the cited upper covariance, not a
claim that an arbitrary finite group isomorphism acts on a
Lusztig induction variety. It proves agreement with the
transported normalized ordinary map by convention \eqref{eq:seed-source-matrix-transport};
it does not assert uniqueness of a separately chosen ordinary
constituent map from covariance alone.
Every source kernel, common-vector Lang fibre and period word
is carried by this group isomorphism. If $e^r=n_0$, then
$(heh^{-1})^r=h(n_0)$, and likewise for every commutator.
The abstract companion shape is unchanged under conjugation.

Now let $\chi\in\Irr_0(B)$ be arbitrary. Choose the matched
good origin $\chi_0\in\Irr_0(B_0)$ in the seed regular cell
of $h_*^{-1}\chi$, and put $\psi_0=\Omega_0(\chi_0)$.
An actual regular diagonal automorphism $d$ sends $\chi_0$
to $h_*^{-1}\chi$. Since both characters belong to $B_0$,
$d$ fixes $B_0$. Set $a=h\circ d$; this actual automorphism
sends $(B_0,\chi_0)$ to $(B,\chi)$. It is not asserted
to be diagonal when $h$ has a graph or field part. If necessary
restore $a(D_0)$ to $D$ by an inner automorphism $g$ of $G$.
Both are defect groups of the target block $B$, so defect
conjugacy supplies this $g$. Inner conjugation fixes the target
character $\chi$. Set $k=g\circ h\circ d$; it sends
$(B_0,D_0,Q_0,\chi_0)$ to $(B,D,Q,\chi)$.
Using \eqref{eq:seed-family-map} with $k$ is legitimate and yields
$\Omega_B(\chi)=k_*\psi_0$ by the independence just proved.
Thus the local character is transported simultaneously;
there is no appeal to $\Omega_D$ before defects are restored.

Here is the full common-section calculation. Let $\mathcal P_0$
and $\mathcal P'_0$ be the matched projective models on the
seed character stabilizer and its whole local subgroup,
with common factor $\alpha_0$, and let
$r_0:G/\Z(G)\to G$ be their common central section. Define
\begin{equation}
 \mathcal P_k(u)=\mathcal P_0(k^{-1}uk),\quad
 \mathcal P'_k(u)=\mathcal P'_0(k^{-1}uk),\qquad
 \alpha_k(u,v)=\alpha_0(k^{-1}uk,k^{-1}vk),
 \label{eq:seed-pair-transport}
\end{equation}
and
\begin{equation}
 r_k(\bar x)=k\bigl(r_0(\bar k^{-1}(\bar x))\bigr).
 \label{eq:seed-section-transport}
\end{equation}
These are the representations associated to $k_*\chi_0$ and
$k_*\psi_0$, with the same section on both inner groups and
literal equal factors on the whole target local subgroup.
The Schur groups with factors $\alpha_0,\alpha_k$ are
isomorphic by $(u,c)\mapsto(kuk^{-1},c)$; this carries the
abstract perfect base, every partial scalar-kernel subgroup,
its central scalar and every intermediate block equation.

The centralizer-Sylow trace domain is transported by the
isomorphism $\bar k$ on $G/\Z(G)$; character degrees and
$|G:M|$ are unchanged. Equations \eqref{eq:seed-pair-transport}--\eqref{eq:seed-section-transport} therefore carry
the common factor-set and the original trace identity to the
target pair. No good-origin property relative to the old raw
pinned symbols was required.
\end{proof}

\subsection{The five inputs to the finite assembly}

\begin{lemma}\label{lem:ordinary-source-data}
Let $G$ be an ordinary type-$D$ universal-cover
group in the preceding natural scope, $\ell\ne p$
odd, and $B$ a block with noncentral defect group
$D$.  Put $Q=Q_D$, $M=\N_G(Q)$ and let $b$ be
its Brauer block. For one normalized seed block in each
relevant block orbit, select the compatible global and local
good origins in its canonical seed fibres, once per orbit of
the actual regular parameters. Write $\chi,\psi$ for a selected
matched global and local pair. The independent source
constructions give the following five data for these pairs.
For every other prescribed block and every remaining pair,
the same data hold relative to the transported actual
companion, by the source part of
Lemma~\ref{lem:seed-family-finite-transport} after inner
defect restoration. Every represented scalar kernel and
finite defining word is retained.
\begin{enumerate}
\item The global good-origin inertia decomposes into
its regular inertia and its actual ordinary companion
inertia, and $\chi$ has a genuine extension to the
latter, with its original finite word.
\item The local good-origin inertia has the matching
decomposition, and $\psi$ has a genuine extension
to the same source-normalizing companion inertia.
The global and local centralizer scalars agree.
\item With $T=\widetilde G_\chi$ and
$T_0=\widetilde N_\psi$, one has
\[
 T=GT_0,\qquad \N_T(Q)=T_0,
       \qquad\N_T(D)=\N_{T_0}(D).
\]
Write $\chi_T$ and $\psi_T$ for the genuine extensions on
$T$ and $T_0$ matched by the prescribed regular map.
\item The regular maps are equivariant for all
quotient-linear characters and actual companions,
and preserve every represented central character.
The chosen good-origin extensions have the common
ratios of Lemma~\ref{lem:linear-covariance-ratios}.
\item At every $G\le U\le T$, the prescribed
extensions satisfy
\begin{equation}\label{eq:ordinary-source-inner-corner}
 \bl_U(\chi_T|_U)
        =\bl_{\N_U(Q)}(\psi_T|_{\N_U(Q)})^U.
\end{equation}
\end{enumerate}
The maps retain the whole source family and every
height-zero relative label.  The subgroup $Q_D$
and hence $M$ are the same throughout the
fixed-defect block union.
\end{lemma}
\begin{proof}
For quasi-isolated blocks, including the central row, the retained
height-zero family is the same-tag source union of
Proposition~\ref{prop:regular-height-zero-source-union}.
For proper labels in odd characteristic, use the actual packet
height-zero and regular maps of
Section~\ref{construction-type_a_regular_block_map_prime_three}
and Section~\ref{construction-determinant_cover_block_assembly},
followed by the coherent full rational Spin-Levi lift of
Theorem~\ref{result-proper_spin_levi_block_lift-26f6fe0f2e}.
For proper labels in characteristic two, use instead
Lemmas~\ref{lem:qeven-levi-chamber},
\ref{lem:qeven-levi-all-unipotent} and
\ref{lem:qeven-levi-all-relative}, and the retained height-zero
source map of
Proposition~\ref{u-even_characteristic_proper_levi_transfer-bijection}.
Its regular family is the literal central-product lift in
\eqref{u-even_characteristic_proper_levi_transfer-eq-11}.
In both proper branches the global and local returning BR maps of
Theorem~\ref{br-thm:HFupper}, Lemma~\ref{br-lem:returning}
and Proposition~\ref{br-prop:integral} preserve the original
source modules, relative labels and common full defect.
The intrinsic full base is the one proved in
Section~\ref{construction-fixed_defect_uniform_local_subgroup_adversarial_audit}.
No proper packet is declared ambient $d$-split by the
quasi-isolated source-centre calculation.

Lemma~\ref{lem:ordinary-source-decision} binds every
one of the nineteen templates to the independent
source constructions above.  The central unipotent
row has its genuine source/relative modules and
same-map regular parametrization from Section
\ref{sec:chapter-4}.  The small bases in
Subsection~\ref{subsec:ordinary-independent-stages}
are independent constructions; Lemma
\ref{lem:ordinary-strict-rank-edges} puts every
other whole-factor input at smaller natural rank.
For a proper label the only orthogonal call is
the smaller strictly quasi-isolated core, and
the determinant and native mixed-$D_4$ inputs
are provided by their actual finite modules.
This is induction on the natural rank,
with lower-rank full character-triple maps supplied
by Sections~\ref{sec:schur-ending} and
\ref{sec:final-assembly},
and then on the indicated finite/source/regular/block stage.

These source modules supply the hypotheses of
the finite origin implications.  The global
ordinary type-$D$ good origins, the full-upper
source extraction and the local relative
modules give statements (1) and (2).  In the
graph-sensitive toral and combined cases, use
the actual source alignment of
Proposition~\ref{result-global_good_origins_semiratios_adversarial_audit-c408e2dffb}
and the supported reflection of
Lemma~\ref{lem:supported-actual-graph}.
The latter proves source-orbit stability in its
literal rational decomposition and invokes the
CS transversal only in its stated doubly regular
$d\ge3$ domain.  The $d=1,2$ source maps and the
native rank-four source-class transport have
their separate inputs above.  Thus no arbitrary
matrix-product decomposition is being treated
as a block stabilizer.  Pure paired and inherited
effective-four rank-four factors have their
field-only compatible origins; the two-colour
family has its full coloured inertia modules
before induction to the uncoloured normalizer.

The regular maps in each family use the already
fixed finite $\Lambda$. In the quasi-isolated families,
the existential component certificates supply their
block-cover inputs; proper families use the independent
odd- and even-characteristic source families and returning
BR certificates below. For every
retained label, the independently multiplicity-free
restrictions and the full quotient-linear covariance of
this same regular map identify its full selftwist groups.
Lemma~\ref{lem:seed-all-linear-cells} identifies these groups
as the annihilators of the actual constituent inertias;
Lemma~\ref{lem:seed-regular-torus-quotient} identifies the
full global and local regular quotients. Thus the
constituent inertia equality, after compatible seed-origin
selection, is $\widetilde G_\chi=G\widetilde N_\psi$.
Since $G\cap\widetilde N=M$, intersecting with
the source normalizer gives $\N_T(Q)=T_0$.
Characteristicity of $Q$ in $D$ gives the last
normalizer equation in (3); it does not assert
that every element of $T_0$ normalizes $D$.
The central-kernel matching in the physical
source tensors and the same-map regular lifts
prove (4), including order-two and order-four
linear characters.  Applying
Lemma~\ref{lem:linear-covariance-ratios} proves
the equality of the actual extension ratios.

For (5), the ordinary component certificates
are Proposition~\ref{prop:component-certificates}.
The toral family uses its full-inertia covering
certificate in
Theorem~\ref{result-all_toral_block_triple_assembly_audit-7ce028fa74}.
The combined family uses
Lemma~\ref{result-combined_d_ge_3_block_triple_assembly-9fab0c905f}
and its complete inner-corner proof.
Pure paired moving rank at least six uses
Proposition~\ref{prop:pure-paired-all-sector-diagonal-data};
the effective-four rank-four endpoint uses
Theorem~\ref{u-paired_rank_four_effective_four_decorated_source-ambient}.
The pure and mixed folded families use their
source-Brauer-pair certificates and full
regular corners listed in
Lemma~\ref{lem:ordinary-strict-rank-edges}.
The one-colour, two-colour and opposite families
use the nonzero retained certificates and
complete regular inertia equations in their
respective cited block constructions.  Native
$D_2T_2$ uses the actual cyclic-inertia equation;
its paired transports use the same central
and field words.  The unfolded rank-three cyclic
whole factor uses Lemma
\ref{lem:spin6-unfolded-decorated-block-ending}, and
the folded four-cycle uses Theorem
\ref{result-spin6_folded_four_cycle_cyclic_upgrade-d1d1913ff2}.
The noncyclic rank-three sources at $\ell\ge5$
use Lemma~\ref{lem:spin6-prime-free-noncyclic-input};
rank-one and effective-order-three/four whole
toral sources use
Lemma~\ref{lem:literal-cyclic-type-a-whole-bases}.
Native $A_1T_3$ uses its
all-relative-label common-Lang map.  The proper
labels use Proposition~\ref{br-prop:integral},
and the intrinsic mixed-$A_2$ row at three
uses its separate regular cover certificate.

For the ordinary quasi-isolated and direct small/native
certificate routes, the certificate belongs to the prescribed
block $B$ and extends to its full regular block stabilizer
$\widetilde G_B$. It need not have height zero or the inertia
of an arbitrary relative label. The actual regular source
Brauer pair and retained-source membership give the literal
block equation $\widetilde b^{\widetilde G}=\widetilde B$
on each specified regular cover before the inner corner.
Proposition~\ref{prop:cover-certificate} and
Corollary~\ref{cor:unique-lower-cover} give invariance of
every intermediate cover over $B$ and uniqueness below that
fixed regular block. Apply
Lemma~\ref{lem:certificate-every-inner-corner} separately
at each $G\le U\le T$ with the full local overgroup
$\widetilde M=\N_{\widetilde G}(Q)$ and its intermediate
$\widehat M=\N_U(Q)$. Input (3) gives
$U=G\widehat M$ and
$\widehat M\le T_0\le\widetilde M_b$; characteristicity
of $Q$ gives
$\widetilde M\ge M\N_{\widetilde G}(D)$.
These are exactly the full-group and intermediate hypotheses
of the prime-free \cite[Lemma~2.3(a)]{A19}. It places the
induced local restricted block above $B$ and below the same
$\widetilde B$ as the global restricted block. Covering
uniqueness gives \eqref{eq:ordinary-source-inner-corner}
for every retained relative label and every $U$.

For general proper labels no new ambient block-stabilizer
extension certificate is asserted. In odd characteristic,
the original determinant-packet block corners and the full
normal-cover/Fong--Reynolds relation give the coherent
source Clifford equation
\eqref{u-proper_spin_levi_block_lift-eq-27} and its smaller
intermediate equations, with the same associated projective
representations in
\eqref{u-proper_spin_levi_block_lift-eq-23}.
In characteristic two, the actual source regular cover is the
central product
\eqref{u-even_characteristic_proper_levi_transfer-eq-11};
its source equations are the literal matched tensor blocks
$c\otimes\bl(\zeta)$ and $C_Q\otimes\bl(\zeta)$,
including every central character and each lower central
subgroup. These source equations precede the ambient transfer.
For each $G\le U\le T$, take $J=U$ and
$J_L=U\cap\widetilde L$ in
Proposition~\ref{br-prop:integral}. The positive BR character map is $J_L$-equivariant and
injective on the fixed sector. Since the ambient character
is fixed by $U$, the selected source character and its block
are $J_L$-stable. The diagonal integral complex carries the
source equation \eqref{br-eq-10} to the ambient equation
\eqref{br-eq-11} for these same Clifford restrictions.
This proves \eqref{eq:ordinary-source-inner-corner} in the
proper odd/even branches. The separate native proper-$A_2$
at-three construction uses instead its separate intrinsic-$Q$
regular corner and direct covering certificate; no intrinsic
central-three kernel is removed. All these arguments establish the five inputs
on the selected seed families independently of the original
projective and trace clauses.
Lemma~\ref{lem:seed-fibre-affine-map} now fixes one
ordinary seed correspondence, with identical actual point
stabilizers and its common source/inertia normalization,
equivariant under the entire seed block stabilizer.
Apply only the source conclusion of
Lemma~\ref{lem:seed-family-finite-transport} to transport
this whole family and its five inputs to the other blocks
and pairs; restore the prescribed defect by inner
conjugation. The intrinsic-base theorem and proper-Levi
uniformity give the same characteristic $Q_D$ on every
block with defect $D$. Passage to the original projective
and trace clauses takes place later, in Sections
\ref{sec:schur-ending} and \ref{sec:final-assembly}.
\end{proof}

\section{The fixed-defect correspondence and the original inductive condition}
\label{sec:final-assembly}

The source induction gives the diagonal equations before the
automorphism Schur group is formed. This order matters: the
outer block correction is applied in that Schur group, where
its central-Sylow hypothesis has been proved.
The source-data and finite-completion assertions are proved
simultaneously by natural rank. At rank $n$, the source
construction uses only completed whole-factor maps of ranks
strictly less than $n$, by
Lemma~\ref{lem:ordinary-strict-rank-edges}. The finite
argument below then completes the maps at rank $n$.
After \eqref{eq:final-all-outer-blocks} has been proved,
the full block Butterfly theorem \cite[Theorem~4.6]{Sp18}
transports that relation to inherited upper groups.

\subsection{One local subgroup for the whole defect family}

\begin{proposition}\label{prop:ordinary-fixed-defect-map}
Let $G$ be the natural universal covering group of an ordinary
simple group of type $D_n$ or ${}^2D_n$, and let $\ell\ne p$
be odd. Exclude the exceptional universal cover at $D_4(2)$,
which is the cover case of
Section~\ref{sec:known-boundaries}. If $D$ is a noncentral
defect group of a block of $G$, put
\[
                   Q=Q_D,\qquad M_D=\N_G(Q).
\]
There is an $\Aut(G)_D$-equivariant bijection
\begin{equation}\label{eq:ordinary-fixed-defect-map}
 \Omega_D:\Irr_0(G\mid D)\longrightarrow\Irr_0(M_D\mid D)
\end{equation}
preserving central characters and the Brauer-correspondent
block partition. One has
$\N_G(D)\le M_D<G$, and every matched good-origin pair
has the source data of Lemma~\ref{lem:ordinary-source-data}.
\end{proposition}
\begin{proof}
The full-coordinate calculation in
Lemma~\ref{lem:full-permutation-base}, its original-packet
realizations, and the finite Lang-class gluing identify
$Q_D$ as the unique maximal normal abelian subgroup of the
\emph{whole} defect group. The identification for the
ordinary source centers is proved in
Section~\ref{sec:geometry}; the original-packet and proper
Levi identifications are proved in
Section~\ref{construction-fixed_defect_uniform_local_subgroup_adversarial_audit}.
In particular $Q_D$ is characteristic in $D$, does not depend
on a block label, and is nontrivial when $D\ne1$.
Therefore $\N_G(D)\le\N_G(Q_D)$, and the latter group is
$\Aut(G)_D$-stable. If it were $G$, then $Q_D$ would be
an abelian normal subgroup of the quasisimple group $G$.
It would be central. The natural center is two-primary,
whereas $Q_D$ has odd order and is nontrivial. This
contradiction proves properness.

For every $B\in\Bl_\ell(G\mid D)$ let $b_B$ be the
block of $M_D$ with the same Brauer correspondent in
$\N_G(D)$. Brauer correspondence identifies these two
block sets bijectively. The seed source construction of
Lemma~\ref{lem:ordinary-source-data}, with the explicit
orbit formula of Lemma~\ref{lem:seed-fibre-affine-map},
fixes one full seed map $\Omega_0$ per relevant block orbit.
Its action is the actual block Frattini quotient, and
its point stabilizers are literally $H_pE_p$ on both sides.
The full returning source actors are supplied before any
fixed-defect union map; proper reductions use
Lemma~\ref{br-lem:returning}, and native rank four uses
its entire source-class orbit under the pinned diagrams.

Choose one representative block $B$ from each
$\Aut(G)_D$-orbit. Transport its normalized seed block
$B_0$ to $B$, then restore the transported seed defect
$D_0$ to $D$ by inner conjugation. For this complete
transport $h$, define
\[
 \Omega_B=h_*\Omega_0h_*^{-1}:
         \Irr_0(B)\longrightarrow\Irr_0(b_B).
\]
Lemma~\ref{lem:seed-family-finite-transport} proves
equivariance under the entire $\Aut(G)_{D,B}$ by
conjugating stabilizers, and proves independence of
the chosen block-and-defect transport. It carries one
whole source/origin normalization, its actual companion,
and all of its finite words. Quasi-isolated families retain the same Jordan tag and every
height-zero relative label by
Proposition~\ref{prop:regular-height-zero-source-union}.
Proper families in odd characteristic retain their actual packet
fields and source modules through
Sections~\ref{construction-type_a_regular_block_map_prime_three}
and \ref{construction-determinant_cover_block_assembly},
then the coherent full Spin-Levi lift of
Theorem~\ref{result-proper_spin_levi_block_lift-26f6fe0f2e}.
Proper families in characteristic two use the honest chamber
and genuine source and relative modules of
Lemmas~\ref{lem:qeven-levi-chamber},
\ref{lem:qeven-levi-all-unipotent} and
\ref{lem:qeven-levi-all-relative}, the height-zero source map of
Proposition~\ref{u-even_characteristic_proper_levi_transfer-bijection},
and its direct central-product regular lift.
Both branches then use the returning BR transfer of
Theorem~\ref{br-thm:HFupper} and Lemma~\ref{br-lem:returning}.
They retain the intrinsic base of the full defect, including
packet fields divisible by $\ell$, without asserting that the
proper packet centralizer is ambient $d$-split.
The finite source matrices retain the common character
on $\Z(G)$. Thus no new constituent translation is
chosen separately for a character inside $B$.
On the representative's $\Aut(G)_D$-orbit define
\[
                    \Omega_{B^a}(\chi^a)=\Omega_B(\chi)^a
                         \qquad(a\in\Aut(G)_D).
\]
This definition is independent of the representative:
if $B^a=B^{a'}$, then $aa'^{-1}$ belongs to the block
stabilizer, and the constructed source map is equivariant
for that stabilizer. Brauer correspondence is equivariant,
so the target block is $b_{B^a}$. The disjoint union of
these bijections gives \eqref{eq:ordinary-fixed-defect-map}.
The local subgroup is the same $M_D$ on every block.
The source induction includes all central sectors and
every relative label, so it supplies its five data on
every matched good-origin pair in this union.
\end{proof}

\subsection{From the source data to the actual automorphism group}

\begin{proposition}\label{prop:ordinary-original-lift}
Every pair $\chi,\psi=\Omega_D(\chi)$ in
\eqref{eq:ordinary-fixed-defect-map} satisfies the
projective factor-set and trace clauses in
\cite[Definition~7.2]{Sp13}, with this same $M_D$.
\end{proposition}
\begin{proof}
First use a matched good seed pair furnished by
Lemma~\ref{lem:ordinary-source-data}, or its complete
source transport from Lemma~\ref{lem:seed-family-finite-transport}.
Use its actual transported companion complement. Write
$T=\widetilde G_\chi$ and $T_0=\widetilde N_\psi$.
They have prescribed genuine diagonal extensions
$\chi_T,\psi_{T_0}$, and
\begin{equation}\label{eq:final-actual-diagonal-inertia}
 T=GT_0,\qquad T_0=\N_T(Q),\qquad
 \N_T(D)=\N_{T_0}(D).
\end{equation}
The global seed companion decomposition and genuine
extension are \cite[Theorem~A and Condition~2.1]{Sp25}.
Proposition~\ref{result-good_origin_block_fibre_second_independent_audit-08b2515462}
aligns the selected seed fibres in its stated graph-sensitive
scope; the other branches have their independent origin
inputs. Lemma~\ref{lem:seed-family-finite-transport}
carries the complete source data to the prescribed block
with its conjugated actual companion.
The local companion assertion is the source extension
in Lemma~\ref{lem:ordinary-source-data}; for proper
native rank four it uses
Proposition~\ref{syl-prop:full-returning-extension}.
Write $H_0=\N_{GE_\chi}(Q)$. Block Frattini and
characteristicity of $Q$ give $GE_\chi=GH_0$.
The fixed-defect map makes $\psi$ invariant under
this entire $H_0$, by the proof of
Lemma~\ref{schur-lem:local-image}. The full extension
assertion of Lemma~\ref{lem:ordinary-source-data}(2)
applies to this $H_0$; in proper native rank four this
is Proposition~\ref{syl-prop:full-returning-extension}.
It supplies a genuine extension of $\psi$ to $H_0$.
The regular map commutes with every quotient-linear
twist. Lemma~\ref{lem:linear-covariance-ratios} makes
the diagonal extension ratios equal on the global and
local sides. Apply Lemma~\ref{lem:common-factor-set}
with $R=G$, $A_0=GE_\chi$, and this $H_0$.
It gives one associated projective
pair on $X=TGE_\chi$ and $\N_X(Q)$, with the prescribed
diagonal restrictions and their common central scalars.
In particular it gives the relative-diagonal
normalization \eqref{schur-eq-2a}.
All the inner block equations required in
\eqref{schur-eq-2} are already supplied by
\eqref{eq:ordinary-source-inner-corner}.

Put $\omega=\chi|_{\Z(G)}/\chi(1)$ and
$K_\omega=\ker\omega$. This is also the kernel of
the matched local central character. We now use the
actual group $B=\Aut(G)_\chi$. The full local image is
$B_Q=\N_B(Q)$, not merely an image chosen from a source
companion subgroup: Lemma~\ref{schur-lem:local-image}
derives this assertion from the fixed-defect
equivariance just proved and block Frattini.
Lemma~\ref{schur-lem:two} gives a common two-primary
cocycle on $B$ and $B_Q$. Proposition
\ref{schur-prop:schur} constructs the finite Schur
group $A$, containing the abstract perfect group
$N=G/K_\omega$ normally, with
\[
 \C_A(N)=\Z(A),\qquad A/\Z(A)=B,
 \qquad H=\N_A(Q_0)=M_0\N_A(D_0),
\]
where $M_0=M_D/K_\omega$ and $Q_0,D_0$ are the
images of $Q,D$. Its genuine representations extend
the specified $\chi,\psi$ and have identical central
scalar character. This embeds the abstract base
also when $\chi=1_G$, as checked in
Lemma~\ref{schur-lem:trivial}.

The diagonal class-sum transfer of
Lemma~\ref{schur-lem:diagonal} transports
\eqref{eq:ordinary-source-inner-corner} to every
intermediate group between $N$ and the diagonal
inverse image $J$ in $A$. At $\ell\ge5$ the Sylow
$\ell$-subgroup of the \emph{Schur quotient} $A/N$
is central, by Lemma~\ref{schur-lem:sylow}.
In twisted type $A/J\simeq E_\chi$ is cyclic and the
abelian outer-correction branch applies at every odd prime.
In untwisted type $A/J\le S_3\times C_f$, whose derived
subgroup is a three-group, so the correction applies at three.
Consequently Proposition~\ref{schur-prop:ending}
applies the outer block correction to these groups.
Its resulting genuine extensions satisfy
\begin{equation}\label{eq:final-all-outer-blocks}
 \bl_V(\widehat\chi|_V)=
 \bl_{M_0\N_V(D_0)}
       (\widehat\psi|_{M_0\N_V(D_0)})^V
                    \qquad(N\le V\le A).
\end{equation}
The correction is trivial on $J$, so the matched
central character is unchanged. The equation and
the character-triple correspondence apply to every
intermediate $V$ and every quotient irreducible,
including scalar-kernel subgroups and quotient
characters whose degrees are divisible by three.
The complete block relation is established before
any subsequent change of upper group.

For clarity, it gives the strong quotient relation in
Definition~\ref{def:strong-blockwise-correspondence} on its
literal semidirect groups. Put
$\Gamma=\Aut(G)_{D,\bl_G(\chi)}$, so that
$\Gamma_\chi=\Aut(G)_{D,\chi}$. The action map
\[
 \varepsilon:N\rtimes\Gamma_\chi\longrightarrow\Aut(N),
 \qquad (n,\gamma)\longmapsto\operatorname{Int}(n)\gamma
\]
has image $B=\Aut(G)_\chi$, identified with its faithful
action on $N$ by Lemma~\ref{schur-lem:perfect}. Indeed, an
automorphism acting trivially modulo $K_\omega$ gives a central
homomorphism $G\to K_\omega$, which is trivial by perfectness.
Block Frattini gives $B=\Inn(G)\Gamma_\chi$.
Every $\gamma\in\Gamma_\chi$ normalizes $Q_0$, and hence
\[
 \varepsilon^{-1}(B_Q)=M_0\rtimes\Gamma_\chi.
\]
Indeed $(n,\gamma)$ normalizes $Q_0$ exactly when
$n\in\N_N(Q_0)=M_0$. For the latter equality, a lift to $G$
normalizing $Q_0$ normalizes $QK_\omega$ and its unique
Sylow $\ell$-subgroup $Q$, since $K_\omega$ is a central two-group.
These are the same global and local
automorphism images as those of $A,H$ in
\eqref{schur-eq-7}. The full block Butterfly theorem
\cite[Theorem~4.6]{Sp18} therefore yields
\begin{equation}\label{eq:final-strong-central-quotient}
 (N\rtimes\Gamma_\chi,N,\bar\chi)
       \ge_b
 (M_0\rtimes\Gamma_\chi,M_0,\bar\psi).
\end{equation}
Here $K_\omega=\ker\chi\cap\Z(G)$, and the bars denote
these central-quotient characters. Thus the strong assertion
uses the same matched pair and includes every intermediate
character; no ordinary correspondence is reselected by this
change of upper group.

Because $K_\omega$ is a normal two-group in
$G\rtimes\Gamma_\chi$, Lemma
\ref{lem:normal-prime-to-ell-block-inflation} inflates
\eqref{eq:final-strong-central-quotient} to the unquotiented
full relation on $G\rtimes\Gamma_\chi$ and
$M_D\rtimes\Gamma_\chi$. It uses these same prescribed
models and retains every intermediate quotient module and
centralizer scalar. The block Butterfly theorem can therefore
restrict and transport this completed relation to the actual
inherited upper groups of the strictly larger-rank source
constructions. No centrality of $K_\omega$ in the full upper
is required.

Choose the common section of
Proposition~\ref{schur-prop:trace}. It gives
projective representations on $B$ and $B_Q$ whose
inner restrictions are obtained from $\chi,\psi$
using the same central section $r:G/\Z(G)\to G$.
The two factor sets are the literal common
section defect \eqref{schur-eq-19}, and the trace
identity is \eqref{schur-eq-20}. Moreover
\eqref{schur-eq-3} identifies
\[
 B_Q=(M_D/\Z(G))\Aut(G)_{D,\chi},
\]
which is precisely the local group in the original
condition. The isomorphism
$\Aut(G)\simeq\Aut(G/\Z(G))$ identifies the stated
automorphism groups for the universal cover.
Thus these are all the original projective clauses.

Finally let $\chi\in\Irr_0(B)$ be arbitrary. Fix the
whole-block transport $h$ used to define $\Omega_B$.
In the seed regular cell of $h_*^{-1}\chi$, choose its
compatible good pair $\chi_0\in\Irr_0(B_0)$ and
$\psi_0=\Omega_0(\chi_0)$. A regular diagonal
automorphism $d$ sends $\chi_0$ to $h_*^{-1}\chi$,
and therefore fixes $B_0$. Put $a=h\circ d$.
The subgroup $a(D_0)$ is a defect group of the target
block $B$. Choose an inner automorphism $g$ restoring
it to the prescribed $D$; it leaves $\chi$ unchanged.
Then $k=g\circ h\circ d$ sends $(B_0,D_0)$ to $(B,D)$.
The independence of the complete block-and-defect
transport in \eqref{eq:seed-family-map} gives
$\Omega_B(\chi)=k_*\psi_0$. This uses seed stabilizer
equivariance and does not invoke a fixed-$D$ map while
the seed defect differs from $D$.

The actual companion is $kE_{\chi_0}k^{-1}$, with its
scalar kernels and every power and commutator word
transported. The original projective and trace clauses
have now been proved at the good seed pair. Apply the
additional conclusion of
Lemma~\ref{lem:seed-family-finite-transport}: transport
both projective representations and the same inner
section by \eqref{eq:seed-pair-transport} and
\eqref{eq:seed-section-transport}. The common factor
equality, centralizer-Sylow trace domain, both degrees
and $|G:M_D|$ are preserved. Hence the original clauses
hold for this arbitrary matched pair. Conjugating the same
groups and associated representations also transports
\eqref{eq:final-strong-central-quotient}, with $K_\omega$
and $\Gamma_\chi$ conjugated. Thus the strong quotient relation
holds for every pair in the prescribed correspondence.
\end{proof}

\subsection{Completion of the original condition}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For an ordinary natural universal cover and a radical
$\ell$-subgroup that occurs as a noncentral block defect,
Propositions~\ref{prop:ordinary-fixed-defect-map} and
\ref{prop:ordinary-original-lift} give all clauses
of \cite[Definition~7.2]{Sp13}.
When the defect is central, take $M_D=G$, the
identity correspondence, and identical projective
representations, as the definition prescribes.
When a radical subgroup occurs as no block defect,
use $M_D=\N_G(D)$ and the empty correspondence;
\cite[Remark~7.3]{Sp13} applies. The exceptional
universal cover at $D_4(2)$ is the known case
recorded in Section~\ref{sec:known-boundaries}.

For rational ${}^3D_4(q)$ at three, with $3\nmid q$,
Section~\ref{sec:chapter-18} supplies the ordinary
blockwise maps for all defect types, their union
at $M_D=\N_G(D)$, the cyclic actual outer extensions,
and the original factor and trace equations.
The established rational-triality cases at
$\ell\ge5$ are precisely the cyclic and maximal-defect
cases identified in Section~\ref{sec:known-boundaries}.
These verifications cover every odd nondefining
prime in each of the three asserted families.
\end{proof}

\chapter{Classical sections of bounded degree}\label{mem:bounded}

\section{Independent higher-prime section inputs}
\label{c3:higher-inventory}
The higher-prime input below is separate from the prime-three
proof.  It is used before any assertion about symplectic groups
of rank four through seven in characteristic two.

\begin{lemma}[The independent degree-seven inventory]
\label{c3:seven-higher}
Let \(k_0\) be algebraically closed of characteristic two, let
\(H\) have a soluble normal subgroup \(C\) with
\(H/C\leq\GL_7(k_0)\), and let \(\ell\geq5\).
Every nonabelian simple subgroup section of \(H\) satisfies
original iAM at \(\ell\), on its actual universal cover.
Consequently \(H\), in any finite normal ambient, has the
full-normalizer block-triple map and all associated regular
families of Theorem~\ref{common:finite-reduction}.
\end{lemma}
\begin{proof}
Lemma~\ref{common:section-degree} gives projective degree at
most seven in characteristic two for each section.  The defining
and cross-characteristic degree bounds \cite{Luebeck01,HM01}
exclude \(F_4,E_6,{}^2E_6,E_7,E_8\), independently of their
iAM status.  They also exclude defining-characteristic
symplectic rank at least four: its minimum degree is at least
\(2r\geq8\).  Thus no characteristic-two symplectic theorem
in those ranks is used here.  The remaining section families
and their exact inputs are as follows.
\begin{center}
\begin{tabular}{p{.29\textwidth}p{.62\textwidth}}
\toprule Family & Input on the actual universal cover\\
\midrule
Nondefining type A & The all-block higher-prime theorem
\cite[Corollary 12.4]{Ruh21}, using the unipotent inputs
\cite{CS15,A19}; exceptional multiplier entries at
\(L_3(4),U_6(2)\) have cyclic higher-prime Sylows and use
\cite{KS16}; the other small entries use \cite{CS15,SF14,Breuer}.\\
Odd-characteristic B,C & The all-block theorem \cite[Theorem~C]{BC23}
at \(\ell\geq5\), with the exceptional small covers supplied
by \cite{SF14}, or their cyclic higher-prime defects.\\
Even-characteristic C of rank at most three & The exact
all-cover theorem \cite{SF14}; rank one is cyclic type A.
The exceptional rank-two graph-field operator is included
in that published input.\\
Type D and triality & Theorem~\ref{thm:main}, with its original local subgroup.\\
\(G_2\) & The maximal theorem
\cite[Corollary 7.3]{CS13} for \(q\geq5\), the cyclic
nonmaximal blocks \cite{KS16}, and the exact small-cover
computations at \(q=3,4\) in \cite{Breuer}.\\
Suzuki, Ree and Tits & The corresponding original conditions
in \cite{Malle14} and the all-cover finite input
\cite{Breuer}.\\
Alternating and sporadic & For $A_n$ with $n\ge8$, \cite[Corollary~8.3(a)]{Sp13};
for $A_5,A_6,A_7$ and sporadic groups, the actual-cover table in \cite{Breuer}.\\
Defining prime \(\ell\geq5\) &
\cite[Theorem 8.4]{Sp13}, with its stated prime hypothesis.\\
\bottomrule
\end{tabular}
\end{center}
For the \(G_2\) row, the higher-prime Sylow group is
abelian: its order polynomial has indices \(1,2,3,6\),
and none of their \(\ell\)-multiples occurs for
\(\ell\geq5\).  The canonical defects in
\cite[Theorem 2.6]{Malle14} therefore have toral rank at most
two.  A rank-two defect comes from the full torus and is
Sylow; every nonmaximal positive defect has rank one and is
cyclic.  Thus the cited maximal and cyclic inputs suffice,
independently of the degree-fourteen reduction.  At \(q=2\)
the simple derived group is \(\operatorname{PSU}_3(3)\),
whose higher-prime Sylow is cyclic of order seven.

This is a family inventory after a projective-degree filter;
it is quantified over every subgroup section, not just the
composition factors.  The lists \cite[Chapter 5, Table 1]{HHM15}
and \cite{HM01} supply the small identifications.  For the two
potentially troublesome exceptional type-A covers, the simple
orders have three-prime factors \(5\cdot7\) at \(L_3(4)\)
and \(5\cdot7\cdot11\) at \(U_6(2)\), each to exponent one.
Their multiplier kernels have primes two and three.  All
higher-prime defects on the actual covers are therefore cyclic
or zero, so \cite{KS16} applies without a cover quotient
assumption.  The same check handles the additional multiplier
at \(U_4(3)\): the order of $\PSU_4(3)$ is $2^7 3^6\cdot5\cdot7$, and its
multiplier is a $\{2,3\}$-group. Both higher-prime Sylow subgroups
of the universal cover therefore have prime order.
The rank-two/three symplectic small covers are explicitly
within \cite{SF14}.  This verifies every actual-cover boundary
in the table.

Apply \cite[Theorem 7.1]{NS14} to the normal base \(H\) in
its specified ambient.  The statement imposes no section
condition on that ambient.  Its target is the actual
\(\N_H(D)\), and its associated block comparison retains
all the families of Lemma~\ref{common:all-regular}.
\end{proof}

\section{The one- and two-split higher-prime symplectic inputs}
\label{beo:section}
Fix \(G=\Sp_{2n}(2^f)\), \(4\leq n\leq7\), and
\(\ell\geq5\), with \(d=\operatorname{ord}_\ell(q)=1\)
or \(2\).  Put \(\epsilon=(-1)^{d+1}\) and
\(a=v_\ell(q-\epsilon)\).  This section proves the second
map without using the degree-fourteen inventory that it will
eventually help establish.

\begin{lemma}[Sections of the bounded signed quotient]
\label{beo:sections}
Every nonabelian simple subgroup section of
\[
 H=(C_{\ell^a}\rtimes C_2)\wr S_w,\qquad w\leq7,
\]
is \(A_5,A_6,A_7\), or \(\operatorname{PSL}_3(2)\).
Each has its independently verified original iAM condition
at \(\ell\geq5\), on the actual universal cover.
\end{lemma}
\begin{proof}
The kernel of \(H\to S_w\) is soluble, so every nonabelian
simple section is a section of \(S_w\), hence of \(S_7\).
For clarity, the exact finite subgroup-and-normal-quotient check
is included in Appendix~\ref{c3:computations}.  Enumerate the
conjugacy classes of subgroups \(J\leq S_7\), then every
normal \(K\unlhd J\), retaining the quotients \(J/K\) which
are nonabelian simple.  The complete set of their orders is
\(\{60,168,360,2520\}\); these identify respectively
\(A_5,\operatorname{PSL}_3(2),A_6,A_7\).
Conjugacy of subgroups does not omit any quotient, since it
transports their entire normal-subgroup lattices.  Thus the
algorithm tests every subgroup section, not merely the factors
of \(S_7\).
The table of \cite{Breuer} verifies the original condition on the
Schur covers of $A_5,A_6,A_7$ and $\operatorname{PSL}_3(2)$. For
the last group the only higher prime is seven and the Sylow subgroup
is cyclic, so \cite[Theorem~1.1]{KS16} gives the same conclusion.

\end{proof}

\begin{proposition}[One/two-split actual-normalizer construction]
\label{beo:blockmap}
Every unipotent \(\ell\)-block of the stated bounded groups
has a complete geometric block-triple map at its actual defect
normalizer, with every conformal regular fiber.
\end{proposition}
\begin{proof}
If the block has defect zero, use the identity comparison:
\(D=1\), \(\N_G(D)=G\), and both associated representations
and all their auxiliary tensor families are identical.  Its
regular scalar factors are retained by the same identity.
In the canonical notation below this is the case \(w=0\),
\(Q=1\), \(R=G\); no residual quotient or second map is
performed.  We henceforth assume \(w>0\).
The classical canonical pair and hook/cohook description give
\[
 L=(C_{q-\epsilon})^w\times R,\qquad
 R=\Sp_{2m}(q),\qquad w+m=n,
\]
with unipotent residual \(\lambda_R\) of
\(\ell\)-defect zero.  Put \(Q=(C_{\ell^a})^w\).
The actual defect is
\(D=Q\rtimes\Syl_\ell(S_w)\); these are the good-prime
canonical-pair statements of \cite{Eng13}.
The orthogonal-plane matrices used in
Proposition~\ref{c3:even-first-thm} give, at this prime as
well, the actual splitting
\[
 M=\N_G(Q)=R\times\bigl((C_{q-\epsilon})^w
                                      \rtimes(C_2\wr S_w)\bigr).
\]
Their square and braid relations have no toral two-kernel in
characteristic two.  In the negative-plane model the retained
field relation is \(F_2^f=\ad(v^{-1})\), with \(v\) the total
plane inversion.  The representation
\(\lambda_R(r)\alpha(t)\), trivial on the signed inertia of
\(\alpha\), is a genuine extension of every canonical
\(\lambda_R\otimes\alpha\),
\(\alpha\in\Irr(Q)\).  Fields commute with the section and
transport this formula.  The unipotent residual field operator
is the one in \cite[Theorem 3.3 and Lemmas 3.4--3.5]{Sp25}.
Thus this construction includes the nonordinary two-cuspidal
residuals and the actual inner field norm.

The global first map is the same actual tuple map as the local
formula: in each central semisimple \(\ell\)-twist use
connected-centre Jordan decomposition and the arbitrary-pair
unipotent parametrization \cite[Theorem 3.4]{Rossi25}; on the
normalizer induce the displayed extension times the relative
character \(\eta\).  Canonical central-twist pairs and the
height-zero support theorem \cite[Theorem 5.2]{A19} give its
whole domain.  If \(W=C_2\wr S_w\), its exact height formula
on both sides is
\[
 h= v_\ell|W|-v_\ell|W_\alpha|+v_\ell\eta(1).
\]
Consequently it retains precisely the pairs with
\(W_\alpha\) containing a Sylow \(\ell\)-subgroup of \(W\)
and \(\eta\) of \(\ell'\)-degree.  The selected \(M\)-block
is individual.  Indeed, after averaging its normal toral
\(\ell'\)-kernel and selecting the fixed defect-zero residual
block, its algebra is the block algebra of \(H=Q\rtimes W\).
Here \(\C_H(Q)=Q\).  The normal-\(Q\) Brauer-idempotent
argument in the proof of Proposition~\ref{bec:blockmap}
therefore gives one block, with full Sylow defect \(D\).
The canonical maximal pair of the global block restricts at
\(Q\) to this selected Levi block.  Its toral averaging
idempotent has Brauer image equal to the averaging idempotent
of the \(D\)-centralizer: the two kernel orders are congruent
modulo \(\ell\).  Its residual idempotent is \(D\)-fixed.
Hence the actual correspondent \(c_D\) in \(\N_G(D)\) has
exactly this residual/toral color.  The same uniqueness argument
on \(\N_H(D)\) gives its unique block in that color.
Thus the selected \(M\)-block is \(c_D^M\), also the block
reached by the tuple map.  The local
extension formula and the published Jordan/Harish--Chandra
equivariance have identical pure and compensated field action.
The conformal group is the actual direct product
\(G\times C_{q-1}\), so every regular character is a scalar
tensor and base and regular relative Weyl groups are equal.
At this stage only the equivariant height-zero bijection to
the selected \(M\)-block is used.  In particular the
actual-normalizer hypothesis of
Proposition~\ref{common:cyclic-outer} has not yet been met,
and that proposition is not applied to the larger target \(M\).
The preceding representation and degree proof invokes no
odd-characteristic normalizer theorem at \(p=2\).

We now refine its target.  The full permutation-base argument
in Lemma~\ref{c3:fullbase}, valid at every odd prime, makes
\(Q\) characteristic in \(D\), hence
\(\N_G(D)\leq M\).  Divide \(M\) by its residual \(R\)
and then by the normal \(\ell'\)-torus.  The result is
\(H=(C_{\ell^a}\rtimes C_2)\wr S_w\), with quotient
defect a full Sylow subgroup.  Lemma~\ref{beo:sections}
checks exactly the simple-section hypothesis of
\cite[Theorem 7.1]{NS14} for this \(H\), in every actual
field ambient.  Thus we already obtain a \(\geq_b\)
comparison to \(\N_H(DR/R)\); no central-McKay theorem
at primes above three is being assumed.

Inflate through the normal \(\ell'\)-torus by
Proposition~\ref{c3:trace-inflation}, whose statement and
proof use an arbitrary prime.  Its source and target kernels
are different: \(T_{\ell'}^w\) and
\(\C_{T_{\ell'}^w}(D)\).  Sylow conjugacy gives the onto
normalizer map, and their orders are congruent modulo
\(\ell\) by the \(D\)-orbits on the torus.  The normalized
trace identities therefore survive with the complete
associated families.

Tensor both witnesses with the same genuine residual
representation.  The chosen kernel block is the defect-zero
block of \(\lambda_R\), not an arbitrary block over that
residual character.  Its degree has \(\ell\)-part \(|R|_\ell\).
Both normalized traces acquire the same factor
\[
 |R|_{\ell'}\,
       \tr\widehat\lambda_R(x)/\lambda_R(1)_{\ell'}.
\]
This equality does not require that the numerator be nonzero.
Theorem 4.4 of \cite{NS14} gives every intermediate induced-
block equation.  The actual quotient normalizer is the desired
one: since \([D,R]=1\) and \(\Z(R)=1\), the group
\(\C_{DR}(R)=D\) identifies \(D\) intrinsically inside
\(DR\).  Thus
\[
 \N_A(DR)=\N_A(D),\qquad
 \N_{A/R}(DR/R)=\N_A(D)/R
\]
in the actual residual-preserving ambient.  This proves that
the composed target is \(\N_M(D)=\N_G(D)\).
The second map is equivariant in the full actual field ambient
and sends the selected \(M\)-block to its Brauer correspondent.
Transitivity of the canonical maximal Brauer pair therefore
identifies its image with the actual correspondent of \(b\)
in \(\N_G(D)\).  Compose the two equivariant bijections.
Now the target is the actual normalizer, so
Proposition~\ref{common:cyclic-outer} supplies every original
intermediate block equation: \(G\) is centreless with cyclic
outer field group.  Its cyclic lift retains the actual
compensated automorphism and its inner power relation.
The associated-family construction of
Lemma~\ref{common:all-regular} is applied after this refinement.
All conformal fibers tensor the same scalar representation on
both sides, and action-image pullback gives the actual geometric
ambient.  They retain the original inner field relation,
the complete central color and all intermediate equations.
\end{proof}

\section{Bounded symplectic groups in characteristic two at higher primes}
\label{bec:section}

This section supplies a separate higher-prime input.  In particular,
the four-split pair with a residual symplectic factor is included;
an ordinary-cuspidal extension theorem is not substituted for its
four-cuspidal source.

Fix \(q=2^f\), a prime \(\ell\geq5\), and
\(d=\operatorname{ord}_{\ell}(q)>2\).  Put
\(k=d/\gcd(d,2)\), and let \(G=\Sp_{2n}(q)\), where
\(4\leq n\leq7\).  Assume \(\ell\mid|G|\); when
\(\ell\nmid|G|\), every block has defect zero and the identity
comparison is sufficient.  Only the geometric field action is needed
on factors in higher-rank symplectic groups.  There is no
rank-two exceptional graph action in this section.

\begin{lemma}[Cyclotomic range and canonical defects]
\label{bec:range}
The prime \(\ell\) satisfies property \((*)\) of
\cite[Section 2.1]{Malle14}: exactly one cyclotomic factor in the
order polynomial of \(G\) is divisible by \(\ell\).
Every unipotent \(\ell\)-block \(b\) has a canonical pair
\((\mathbf L,\lambda)\) with
\[
 L=\mathbf L^F=T^w\times R,\qquad
 R=\Sp_{2m}(q),\quad m+kw=n,
 \qquad
 |T|=\begin{cases}q^k-1&d\text{ odd},\\q^k+1&d\text{ even}.
 \end{cases}
\]
Here \(0\leq w\leq3\),
\(\lambda=1_{T^w}\otimes\lambda_R\), and
\(\lambda_R\) is a unipotent \(d\)-cuspidal character of
\(R\) of \(\ell\)-defect zero.  The actual defect is
\[
 D=Q=(T_\ell)^w=\Z(L)_\ell.
\]
In particular \(\C_G(Q)=L\) and
\(\N_G(Q)=\N_G(\mathbf L)\).
\end{lemma}
\begin{proof}
The order polynomial is \(q^{n^2}\prod_{i=1}^n(q^{2i}-1)\).
Its \(\Phi_d\)-multiplicity is \(\lfloor n/k\rfloor\leq3\).
Any further cyclotomic factor divisible by \(\ell\) has index
\(d\ell^j\), \(j>0\), and requires \(k\ell^j\leq n\).
If \(\ell=5\), then \(d>2\) forces \(d=4\), so
\(k\ell=10>7\); if \(\ell\geq7\), then
\(k\ell\geq14>7\).  Hence property \((*)\) holds.
The converse and forward statements of
\cite[Proposition 2.2]{Malle14} show that the Sylow
\(\ell\)-subgroups are abelian.

The classical hook/cohook description of the canonical
\(d\)-split pair gives the displayed Levi: each removed
\(d\)-hook, or \(d/2\)-cohook when \(d\) is even, contributes
one active packet of rank \(k\).  Equivalently this is the
standard rational Levi construction in the classical canonical-pair
theorem; see \cite[Theorem 2.6]{Malle14} and
\cite[Appendix A]{Eng13}.  Its residual source is
\(d\)-cuspidal; no assertion of ordinary cuspidality is made.
The same theorem gives central \(\ell\)-defect for \(\lambda\)
and a maximal pair \((Q,\bl_L(\lambda))\) for \(b\).
Since \(\Z(R)=1\), central defect says precisely
\(\lambda_R(1)_\ell=|R|_\ell\).
The defect is \(Q\) by part (5) of that theorem.
Finally \cite[Propositions 2.3(b) and 2.4(a)]{Malle14}
give the asserted centralizer and normalizer equalities.
\end{proof}

\begin{lemma}[Actual packet and field operators]
\label{bec:operators}
On the active packets the rational normalizer is a split group
\begin{equation}
 \N_G(Q)=R\times(T^w\rtimes W),
 \qquad W=C_{2k}\wr S_w.
 \label{bec:normalizer}
\end{equation}
In a Lang-transported model its defining-prime field operator
\(P\) commutes with the chosen packet and permutation lifts and
retains its inner power relation \(P^f=\ad(v^{-1})\).
For a negative packet the corresponding natural-space operator
satisfies \(P^f=\tau\), where \(\tau\) has order \(2k\).
\end{lemma}
\begin{proof}
For \(d=2k\), use the \(2k\)-dimensional space
\(E=\mathbb F_{q^{2k}}\) over \(\mathbb F_q\), with form
\[
 B(x,y)=\operatorname{Tr}_{\mathbb F_{q^{2k}}/\mathbb F_q}
                  (x y^{q^k}).
\]
This is alternating: \(x^{q^k+1}\in\mathbb F_{q^k}\), whose
trace from the quadratic extension is zero.  It is nondegenerate
because the trace pairing is nondegenerate.  Multiplication by
\(a\), \(a^{q^k+1}=1\), preserves \(B\).  The map
\(\tau:x\mapsto x^q\) preserves \(B\), has order \(2k\),
and conjugates this torus by \(a\mapsto a^q\).
Thus \(T\rtimes\langle\tau\rangle\) is the actual packet
normalizer.  The semilinear map \(P:x\mapsto x^2\) preserves
the form up to the defining-prime field map, commutes with
\(\tau\), and has \(P^f=\tau\), not an independent order-\(f\)
relation.  In particular it has order \(2kf\) on this model.

If \(d=k\) is odd, use
\(E=\mathbb F_{q^k}\oplus\mathbb F_{q^k}\) with
\[
 B((x,y),(x',y'))=\operatorname{Tr}_{\mathbb F_{q^k}/\mathbb F_q}
                       (xy'+x'y).
\]
The torus acts by \((x,y)\mapsto(ax,a^{-1}y)\).
The simultaneous \(q\)-power map has order \(k\); the swap
\((x,y)\mapsto(y,x)\) has order two and commutes with it.
Since \(k\) is odd their product group is \(C_{2k}\).
The simultaneous squaring operator commutes with both and
has \(f\)-th power equal to the \(q\)-power map.

Whole-packet permutations use identical copies of these models;
their matrices satisfy the permutation relations literally.
The residual symplectic space is orthogonal to every packet and
is fixed by the packet lifts.  A normalizer of \(Q\) permutes
the irreducible \(\mathbb F_q Q\)-packet summands.  A nontrivial
coordinate of \(Q\) has Frobenius orbit of length \(d\), since
\(\operatorname{ord}_\ell(q)=d\).  The centralizer on a packet
is therefore its indicated torus, and its automorphisms in the
symplectic group are exactly its Frobenius powers and, in the
positive case, the displayed dual swap.  These account for all
elements of the normalizer.  They prove
\eqref{bec:normalizer}, not merely an abstract Weyl-group
isomorphism.

In algebraic coordinates the same operators are the
characteristic-two Tits section for a product \(v\) of signed
packet cycles, with Frobenius \(vF_q\).  Its toral two-kernel
is trivial.  The prime-field map fixes the section and
\(F_2^f=\ad(v^{-1})\) on the fixed points.  Lang transport
to the standard group transports this relation as well.
\end{proof}

\begin{lemma}[The whole local source and its regular lift]
\label{bec:source}
Set \(K=T_{\ell'}^w\times R\), so \(L=Q\times K\), and
\(c=\bl_L(\lambda)\).  Its entire character set is
\[
 \Irr(c)=\{\theta_\alpha=\alpha\otimes\lambda_R:
                              \alpha\in\Irr(Q)\}.
\]
There is a normalizer/field-equivariant extension map on this
entire set.  Its full conformal lift is simultaneously compatible
with every quotient linear character, has identical base and
regular relative Weyl groups, and retains the true inner field
power in Lemma~\ref{bec:operators}.
\end{lemma}
\begin{proof}
The chosen \(K\)-block is the defect-zero block of
\(1_{T_{\ell'}^w}\otimes\lambda_R\).  Therefore its product
with the unique block of \(Q\) has exactly the stated characters;
this is also \cite[Proposition 2.7(a)]{Malle14}.
Inflate \(\alpha\) trivially over \(T_{\ell'}^w\) and put
\begin{equation}
 \Lambda(\theta_\alpha)(rtw)=\lambda_R(r)\alpha(t),
                 \qquad w\in W_\alpha.
 \label{bec:extension}
\end{equation}
The right side is the character of a genuine representation:
the active complement centralizes \(R\), and its inertia fixes
the one-dimensional character \(\alpha\).  An inner toral
conjugation changes a lift by a commutator with \(\alpha\)-value
one.  Conjugation by packet lifts transports the same formula
over the whole orbit.  Fields commute with those lifts and
raise \(\alpha\) by the defining-prime power.  All unipotent
characters of the residual group are field-fixed, with genuine
operators in their field inertia; this is
\cite[Theorem 3.3 and Lemmas 3.4--3.5]{Sp25}.
Consequently \eqref{bec:extension} has field covariance, also
for compensated elements, without assuming that a pure field
fixes the selected \(\alpha\).

The actual conformal group is
\(\wt G=G\times C_{q-1}\): squaring is bijective in
\(\mathbb F_q^\times\), so every similitude is uniquely a scalar
times an isometry.  Its Levi and normalizer have the same product
description.  For every scalar character \(\beta\), use
\(\Lambda(\theta_\alpha)\otimes\beta\).  This retains every
regular covering character, and multiplication by a quotient
linear character multiplies precisely \(\beta\) on both sides.
Every restriction to the special group is irreducible, and
\(W_{\wt G}(\wt\theta)=W_G(\theta)\).  The stable
multiplicity-one relative constituent is thus the constituent
itself.  Scalar elements give no extra action on \(\theta\).
Finally the actual field quotient over the local normalizer is
cyclic.  Every invariant local irreducible extends across its
actual cyclic inertia quotient; this assertion uses its genuine
inner power relation and does not replace \(P\) by a pure
order-\(f\) operator in the transported model.
\end{proof}

\begin{proposition}[Complete equivariant block map]
\label{bec:blockmap}
For every unipotent block \(b\) in Lemma~\ref{bec:range} there
is an \(\Aut(G)_{b,Q}\)-equivariant bijection
\[
 \Omega_b:\Irrzero(b)\longrightarrow
                  \Irrzero(b_Q),\qquad b_Q\in\Bl(\N_G(Q)),
\]
where \(b_Q\) is its actual Brauer correspondent.  The map has
the complete intermediate block-triple families in its geometric
field ambient and every conformal regular fiber.
\end{proposition}
\begin{proof}
If \(Q=1\), then \(w=0\), \(L=R=G\), and the canonical
block is the defect-zero singleton of \(\lambda_R\).  The
identity comparison has target \(\N_G(1)=G\) and identical
associated families, also after every regular scalar tensor.
We may therefore assume \(w>0\) below.
The hypotheses of \cite[Theorems 2.6--2.9]{Malle14} hold:
the derived group is simply connected, property \((*)\) holds,
the dual centralizers are connected, and every character of
the canonical Levi block extends by Lemma~\ref{bec:source}.
Here connectedness can either be read in the regular embedding,
whose algebraic centre is connected, or follows directly because
the classical fundamental group is two-primary whereas every
semisimple \(\ell\)-element has odd order.

We make the equivariant version of that bijection explicit.
Let \(t\) run over \(W\)-orbits in the dual group of \(Q\),
let \(\alpha_t\) be its toral character, and let
\(\eta\in\Irr(W_{\alpha_t})\).  Write \(H_t=\C_{G^*}(t)\).
The canonical pair of the unipotent block of \(H_t\) is
\((\C_{L^*}(t),\lambda_R^*)\); its residual derived source
is unchanged.  The central-twist canonical-pair construction
and Jordan decomposition in \cite{Eng13} identify its relative
Weyl group with \(W_{\alpha_t}\).  Use the unipotent
\(d\)-Harish--Chandra bijection in
\cite[Theorem 3.4]{Rossi25} on this actual pair, then the
connected-centre Jordan decomposition of
\cite[Theorem 3.1 and Corollary 3.3]{CS13}.  Denote the resulting
global character by \(\chi_{t,\eta}\).  The map is
\begin{equation}
 \chi_{t,\eta}\longmapsto
 \ind_{L W_{\alpha_t}}^{\N_G(Q)}
                     \bigl(\Lambda(\theta_{\alpha_t})\eta\bigr).
 \label{bec:map}
\end{equation}
The canonical-pair theorem, including its subpair clause, and
\cite[Proposition 2.7 and Theorem 2.9]{Malle14} identify the
domain and the local covering family.  This local family is one
individual block, as follows.  Averaging the normal prime-to-
\(\ell\) torus \(T_{\ell'}^w\), and selecting the fixed
defect-zero block of \(R\), reduces its block algebra to that of
\(H=Q\rtimes W\).  The action of \(W\) on \(Q\) is faithful:
the Frobenius powers are distinct modulo \(\ell\), and in the
positive, odd-\(d\) case inversion is not a Frobenius power.
Thus \(\C_H(Q)=Q\).  The Brauer map at a normal \(\ell\)-group
is injective on central idempotents: modulo the nilpotent
\(Q\)-augmentation ideal, nonfixed conjugation orbits vanish,
so the quotient image of a central idempotent equals the image
of its Brauer image.  A zero Brauer image would make that
idempotent nilpotent.  But \(kQ\) has only the idempotents zero
and one.  Orthogonality of distinct block idempotents therefore
allows only one block of \(H\).  When \(Q=1\), \(W=1\) and
the same assertion is immediate.  Consequently the local family
is a single block; the canonical maximal subpair identifies it
with the actual Brauer correspondent \(b_Q\).  A union of
covering blocks has not been substituted for \(b_Q\).

All characters in these abelian-defect blocks have height zero;
equivalently the exact degree formula in
\cite[Theorem 3.4]{Rossi25}, followed by Jordan decomposition,
gives
\[
 \chi_{t,\eta}(1)_\ell=\lambda_R(1)_\ell=|R|_\ell,
 \qquad
 \Omega_b(\chi_{t,\eta})(1)_\ell=|R|_\ell.
\]
Indeed \(|W|\) and \(|W_{\alpha_t}|\) are prime to \(\ell\)
because \(2k\mid2(\ell-1)\) and \(w\leq3<\ell\).
Thus the displayed map includes all central \(\ell\)-twists,
not just the unipotent characters \(t=1\).

The equivariant Jordan decomposition and the arbitrary-pair
equivariance in \cite[Theorem 3.4]{Rossi25} transport
\((t,\eta)\) by exactly the action on the actual relative
group.  Formula \eqref{bec:extension} has that same action.
Consequently \eqref{bec:map} is equivariant under pure and
compensated fields.  This use of Rossi's theorem is necessary:
\cite[Theorem 3.4]{CS13} alone is stated only for a minimal
\(d\)-split Levi and would not cover a residual four-cusp.

The standard group in these ranks is centreless, is the actual
universal cover, and has cyclic outer group generated by fields.
Apply Proposition~\ref{common:cyclic-outer} to the specified map
and actual Brauer correspondent.  Its ramification-group block
adjustment supplies every intermediate block equation for the
specified paired characters.  The associated representations
then supply the full families of
Lemma~\ref{common:all-regular}.  Pullback through an actual
geometric ambient uses the action-image comparison of
Lemma~\ref{common:butterfly}.  The product scalar factor in
Lemma~\ref{bec:source} tensors the same scalar representation
on both sides, retaining all regular covering characters and
all quotient twists.  Here no central \(\ell\)-kernel is
removed from a noncentral witness ambient.
\end{proof}

\begin{corollary}[The nonfull four-split case]
\label{bec:four}
Suppose \(d=4\), \(n=6\) or \(7\), and the canonical
unipotent pair has two active packets.  Then
\[
 L=(C_{q^2+1})^2\times\Sp_{2(n-4)}(q),\qquad
 \N_G(D)=\Sp_{2(n-4)}(q)\times
                  \bigl((C_{q^2+1})^2\rtimes(C_4\wr S_2)\bigr).
\]
Every such block has the complete map of
Proposition~\ref{bec:blockmap}, including every residual
four-cuspidal label.  Its target is already the full defect
normalizer; no solvability or simple-section hypothesis is
needed for a second descent.
\end{corollary}
\begin{proof}
Apply the preceding results with \(k=2\), \(w=2\), and
\(m=n-4\).  The torus realization is
\(\mathbb F_{q^4}\) with form
\(\operatorname{Tr}_{q^4/q}(xy^{q^2})\), and the true field
carry is \(P^f=\tau\), \(\tau:x\mapsto x^q\), of order four.
The residual character has defect zero by the central-defect
canonical-pair theorem even when the residual group itself
has nontrivial \(\ell\)-part.  These are exactly the hypotheses
used above.
\end{proof}

\begin{theorem}[The bounded even-characteristic higher-prime result]
\label{c3:bounded-even-higher}
Let \(q=2^f\), \(4\leq n\leq7\), and \(\ell\geq5\).
Every \(\ell\)-block of \(\Sp_{2n}(q)\) satisfies original
iAM on the actual universal cover.  In the geometric ambient
it has a complete block-triple map at the actual defect
normalizer, including all regular and intermediate fibers.
\end{theorem}
\begin{proof}
If \(\ell\nmid|G|\), every block has defect zero and its
identity comparison has actual target \(G=\N_G(1)\) and
identical associated families.  Assume \(\ell\mid|G|\).
In characteristic two the only quasi-isolated semisimple
parameter in the dual classical group is the identity.
Indeed the nonidentity quasi-isolated classes in type B/C
have two-power order, whereas every semisimple element in
characteristic two has odd order; equivalently a nonidentity
odd-order natural semisimple element has a proper general
linear type Levi containing its connected centralizer.
Hence the quasi-isolated inputs are exactly the unipotent
blocks.  Proposition~\ref{beo:blockmap} proves the
\(d=1,2\) inputs; Proposition~\ref{bec:blockmap} proves all
\(d>2\) inputs.

Induct on the rank from the published rank-at-most-three
input \cite{SF14}.  Every actual proper rational Levi has
derived factors of type A of natural dimension at most seven,
or symplectic factors of smaller rank.  Rational cycles replace
\(q\) by an extension-field power and retain their induced
field and inner-diagonal actions.  Theorem~\ref{c3:seven-higher}
provides the type-A actual-normalizer maps independently;
induction provides the smaller symplectic maps.  A rank-two
factor has the geometric action induced by a higher-rank
symplectic group, which preserves root lengths and does not
induce its exceptional graph automorphism.  The stronger
published full-automorphism input is available nevertheless.

Apply the localized equivariant Jordan reduction, using
\cite[Theorem 9.2 and Remark 9.5]{Ruh21}.  Its raw
normal-extension, direct-product and DGN steps are prime
independent.  The actual defect is used throughout, and
\cite[Lemma 3.13]{Ruh20} supplies all regular covering
characters and the Clifford-inertia induced-block identities.
This is the same explicitly printed finite interface used
above for the classical reduction; no later prime-restricted
conclusion is extrapolated.  It constructs the full geometric
map for each non-quasi-isolated block.

Finally these standard groups are the actual universal covers.
Their centre is trivial, and the complete exceptional-multiplier
list \cite[Chapter 5, Table 1]{HHM15} has only ranks two and
three among characteristic-two symplectic groups.  The whole
abstract outer image in rank at least four is the cyclic field
group.  The preceding complete families therefore give the
original condition on the stated groups.
\end{proof}

\chapter{Quasi-isolated blocks of exceptional groups}\label{mem:exc}

\section{Exceptional families and their local groups}

\paragraph{The outstanding compatibility conditions.}\label{mem:exceptional-input}
The hypotheses below refer to the specified character labels, not merely
to the existence of some bijection of the same cardinality. Fix a block
and its rational ambient. Impose the relevant conditions also on the
proper factors actually used to reach that block.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item\label{mem:input-diagonal} In a regular embedding of prime
effective diagonal index, match representatives of the two diagonal
orbits over the proposed regular labels. The matching of orbit sets must
commute with the graph and field action. For each representative pair,
require the stabilizer factorizations and the two extensions in
\cite[Theorem~2.1(i),(ii)]{Ruh20}, and equality of the images of the two
character stabilizers in $X/G$, as in part (iii) of that theorem.
Choose a pair on each orbit for the combined action and transport it;
equality of these stabilizers makes the transport well defined.
For singleton orbits the assignment of regular extensions must commute
with the action of the common external stabilizer and the quotient-linear
twists, and the two extensions must have Brauer-corresponding blocks at
their character inertias. In both lengths use the same full central
character and all regular characters above the base height-zero sets.
Proposition~\ref{prop:prime-diagonal} then gives the intermediate block
identities. Lemma~\ref{mem:torsor-test} gives a generator test when the
actions on a moving orbit are available.
\item\label{mem:input-toral} In a toral application outside the domain of
\cite[Theorem~7.1]{CS13}, identify the individual global and local
blocks for the prescribed regular labels. Concretely, for a torus
character $\theta$ and maximal Brauer pair $(P,w)$ the local label must
lie over the image of $b_T(\theta)$ under $\Br_P$, and the block of the
matched global label must have that same maximal pair up to conjugacy.
Use the same extension of each torus character in both parametrizations,
equivariantly for the specified automorphisms. If block induction at a
regular character inertia is needed, this identification is required at
that inertia. An equality of degrees in the ambient group does not make
this identification. A separate proof for the block in question
discharges the corresponding requirement.
\end{enumerate}

These are standing hypotheses in the exceptional construction whenever
the corresponding passage is used, including its applications inside
a proper Levi. The principal three-block of opposite-sign $E_6$ has a
direct proof (Proposition~\ref{mem:opposite-principal}); it does not
require either hypothesis. For the nonprincipal and regular families
the calculations below give lattice actions, candidate labels and many
individual block identifications. They do not verify
\ref{mem:input-diagonal} and \ref{mem:input-toral} across the full
$E$-series.

\begin{center}\small
\begin{tabular}{p{.22\linewidth}p{.68\linewidth}}
\toprule Family & Where the hypotheses enter\\
\midrule
$E_6^\tau(q)$ & When $3\mid q-\tau$, the effective diagonal group has
order three. At $\ell=3$ a regular character above a moving height-zero
constituent can have positive height. The unipotent $D_4$ supports in
Section~\ref{sec:bad-three} are one place where these fibers are needed.\\
$E_7(q)$ & At odd $q$ the effective diagonal group has order two.
Both the nonprincipal three-blocks and the one- and two-split supports
in Section~\ref{sec:higher} require the actual action on constituents.
At even $q$ this diagonal test disappears, but a nonfull toral block
still needs its own block identification.\\
$E_8(q)$ & The effective diagonal group is trivial. The good-prime
toral theorem does not apply at three or five. For a non-quasi-isolated
block the comparison on a proper $E_6$ or $E_7$ factor must already be
available in the induced ambient.\\
\bottomrule
\end{tabular}
\end{center}

\begin{theorem}[Exceptional families, with the scope of the reduction]
\label{thm:exceptional-main}
Let $\ell$ be an odd nondefining prime. For $G_2$ and $F_4$, the
original condition on the universal cover is the existence result
stated in \cite[Theorem~1.1]{TangTrial} and
\cite[Theorem~1.1]{TangFurther}, respectively, with the small cases
specified below. For $E_6,{}^2E_6,E_7,E_8$ the construction implies
the original condition if \ref{mem:input-diagonal} and
\ref{mem:input-toral} hold in its applications. In the latter statement
all blocks with a fixed defect are taken together on the actual cover.
\end{theorem}

For $G_2(2)'\simeq\PSU_3(3)$ the finite table in \cite{Breuer} applies;
for $F_4(2)$ see \cite[Proposition~4]{Sambale17}. Neither a general
existence result with a permitted local subgroup nor a count on a
standard central quotient specifies the map needed for transfer in a
given ambient group.

The proof first treats quasi-isolated blocks and then passes to an actual proper rational Levi.
The ambient action in the second step determines which extension data are needed in the first.
We write $a=v_\ell(\Phi_d(q))$ for the valuation supplying the defect torus;
for $d=1,2$ put $\epsilon=1,-1$, respectively, and $m=(q-\epsilon)_\ell$.
The notation $\sim_b$ denotes the block comparison of Section~\ref{common:finite}.

\section{Block membership and regular covering characters}
\label{sec:reductive-toolkit}

\subsection{The precise use of Harish--Chandra theory}
Let $\bfL$ be an $F$-stable $d$-split Levi of $\bfG$. Write
$R_L^G$ for Lusztig induction and ${}^*R_L^G$ for its
adjoint. We shall say that $(\bfL,\lambda)$ has full
$d$-Harish--Chandra theory when its irreducible constituents
are parametrized by the relative group and, for every such
constituent $\chi$, the restriction formula is
\begin{equation}\label{eq:full-star}
 {}^*R_L^G\chi
  =c_\chi\sum_{g\in N_G(\bfL)/N_G(\bfL,\lambda)}{}^g\lambda,
 \qquad c_\chi\ne0.
\end{equation}
A parametrization with the correct cardinality is insufficient
for the following argument. For unipotent pairs the unsigned
equivariant parametrization and degree formula are
\cite[Theorem 3.4]{Rossi25}. The full restriction formula
is \cite[Theorem 3.2(2)(a)--(c)]{BMM93}, by adjunction;
the discussion preceding \cite[Theorem 3.8]{Rossi25}
identifies these same labels up to their induction signs.
For nonunipotent pairs we use the corresponding theorems
only in their stated types. In exceptional ambient types $E_6,E_7,E_8$, we instead
use the explicit minimal series in the connected centralizer,
the Jordan induction formula, and the uniqueness statements
specified in each application. This distinction will be
maintained throughout the proof.

\begin{lemma}[Prime-power twists]\label{lem:central-twist}
Suppose every irreducible constituent of $R_L^G\lambda$
lies in one $\ell$-block $B$. Let $\zeta$ be a linear
character of $L$ of $\ell$-power order. If
$(\bfL,\lambda\zeta)$ has full $d$-Harish--Chandra theory,
then every constituent of $R_L^G(\lambda\zeta)$ lies in $B$.
\end{lemma}
\begin{proof}
Let $d^{1,H}$ be restriction of a class function of $H$ to
the $\ell$-regular elements, extended by zero elsewhere.
Put $N=N_G(\bfL)$, $I=N_G(\bfL,\lambda\zeta)$, and
$f=d^{1,L}\lambda$. Since $\zeta$ is trivial on the
$\ell$-regular elements, $d^{1,L}(\lambda\zeta)=f$,
and $I$ fixes $f$. Applying decomposition to
\eqref{eq:full-star} gives
\[
 d^{1,L}{}^*R_L^G\chi=c_\chi[N:I]\Av_N(f).
\]
Here $\Av_N$ is the orthogonal projection obtained by
averaging the conjugation action on class functions of $L$.
Thus
\[
 \langle d^{1,L}{}^*R_L^G\chi,\lambda\rangle
 =c_\chi[N:I]\|\Av_N(f)\|^2\ne0.
\]
The norm is nonzero because $\Av_N(f)(1)=\lambda(1)>0$.
Lusztig induction and restriction commute with generalized
decomposition at the identity; see
\cite[Theorem 21.4]{CE04}. Adjunction gives
$\langle d^{1,G}\chi,R_L^G\lambda\rangle\ne0$.
The spaces spanned by Brauer characters of distinct blocks
are orthogonal for the ordinary inner product on
$\ell$-regular classes: their Gram matrices are the inverse
Cartan matrices, block by block. Hence $\chi$ belongs to $B$.
\end{proof}

No central-defect or uniqueness assumption on $\lambda$ is
part of Lemma~\ref{lem:central-twist}. Such assumptions are
used later only to identify the defect and the local block.

\begin{lemma}[Generic degree valuation]\label{lem:generic-valuation}
Let $(\bfL,\lambda)$ be one of the unipotent $d$-cuspidal
pairs to which \cite[Theorem 4.2]{Malle07} applies. Let $W$ be
its relative group and let $\chi_\eta$ have label
$\eta\in\Irr(W)$. After cancelling the common powers of
$\Phi_d$, suppose the remaining cyclotomic factors are
prime to $\ell$ at $q$. Then
\begin{equation}\label{eq:generic-valuation}
 v_\ell(\chi_\eta(1))
 =v_\ell(|G|_{p'}/|L|_{p'})+v_\ell(\lambda(1))
   +v_\ell(\eta(1))-v_\ell(|W|).
\end{equation}
The same formula holds in the Jordan centralizer of a
semisimple parameter whenever the corresponding pair has
these properties.
\end{lemma}
\begin{proof}
The generic degree formula is
\[
 \operatorname{Deg}\chi_\eta(X)
 =\pm\frac{|\bfG|_{X'}}{|\bfL|_{X'}}
       \operatorname{Deg}\lambda(X)D_\eta(X),
 \qquad D_\eta(\zeta_d)=\frac{\eta(1)}{|W|}.
\]
This is an established formula for each classical and
exceptional pair used here, rather than an assumption on a
general cyclotomic Hecke algebra. After the stated
cancellation, \cite[Corollary 6.3]{Malle07} says that the
cyclotomic norm of the specialization ratio is a unit at
$\ell$. The specialized ratio is rational, so its
$\ell$-valuation is zero. Taking valuations yields
\eqref{eq:generic-valuation}.
\end{proof}

For completeness, the exhaustion theorem we use is
\cite[Corollary 6.6]{Malle07}: in a connected or disconnected
reductive group, a unipotent character of $\ell'$-degree
belongs to a minimal Sylow-$\Phi_d$ series, with both its
cuspidal and relative labels of $\ell'$-degree. The proof
includes the bad-prime cusps through Proposition 6.5 of
that paper. It must be applied in the centralizer of the
actual semisimple parameter, not by replacing a
positive-degree global fiber by $\Irr_{\ell'}(G)$.

\subsection{Connected dual centralizers and coherent covers}
\begin{lemma}\label{lem:odd-centralizer}
Let $\bfC$ be connected reductive, with derived fundamental
group of order prime to $\ell$, and let $t\in\bfC$ have
$\ell$-power order. Then $C_{\bfC}(t)$ is connected.
\end{lemma}
\begin{proof}
The exponent of $C_{\bfC}(t)/C_{\bfC}^\circ(t)$ divides
the order of $t$, and this component group embeds in the
derived fundamental group; see \cite[1.2.4(a)]{Eng13}.
Its order is consequently both an $\ell$-power and prime
to $\ell$.
\end{proof}

The connectedness in this lemma is used to prove
irreducibility of restriction from a regular embedding.
Connectedness of $C(s)$ alone would not suffice to handle
the entire union $\E_\ell(G,s)$.

\begin{lemma}[Common extension]\label{lem:common-extension}
Let $I=\wt N J$, with $\wt N\lhd I$ and
$\wt N\cap J=N$. Suppose $\wt\lambda\in\Irr(\wt N)$
is $J$-invariant, $\wt\lambda|_N=\lambda$ is irreducible,
and $\theta\in\Irr(J)$ extends $\lambda$. There is a
unique extension $\Theta$ of $\wt\lambda$ to $I$
restricting to $\theta$ on $J$.
\end{lemma}
\begin{proof}
Realize both representations on the same irreducible
$N$-module. An intertwiner for $\wt\lambda$ under $j\in J$
differs from $\theta(j)$ by a scalar on this $N$-module.
Thus $\theta(j)$ itself intertwines the full
$\wt N$-representation. The formula
$\Theta(\wt n j)=\wt\lambda(\wt n)\theta(j)$ is
well defined and multiplicative. Its restrictions specify
its values on generators, proving uniqueness.
\end{proof}

If a compensated field sends $\wt\lambda$ to
$\wt\lambda\delta$, where the quotient-linear character
$\delta$ is trivial on $J$, and fixes $\theta$, it sends
$\Theta$ to exactly $\Theta\delta$. This follows from the
two restrictions in Lemma~\ref{lem:common-extension}; there
is no unspecified linear phase on the relative group.

\begin{lemma}[Cover inertia]\label{lem:cover-inertia}
Let the dual centralizer $C_{\bfG^*}(st)$ be connected.
After correcting a relative normalizer representative by
a Levi element to centralize $st$, that representative
fixes every finite-order lift of $st$ under the dual
regular map. Consequently it fixes every corresponding
regular covering source having the same uniform label.
\end{lemma}
\begin{proof}
The preimage of $C_{\bfG^*}(st)$ under the dual regular
map is connected: its kernel is a connected central
torus. The commutator with a finite-order lift of $st$
is a homomorphism from this connected group to a finite
torsion subgroup of that torus. It is trivial. Thus the
corrected representative fixes the lift. Classical
uniform-projection uniqueness then fixes the label. In
the exceptional situations where that uniqueness has
two theta colors, those colors are treated explicitly
in the application and are not inferred from this lemma.
\end{proof}

\subsection{Prime diagonal index}
We record the character-wise criterion used here. Let
$E$ be the specified graph-field group, put
$X=\wt G E$ and
$X'=\wt M N_{GE}(Q)$, and suppose the standard group
is the universal cover as required in
\cite[Theorem 2.1]{Ruh20}. For a paired $\chi,\psi$,
the five hypotheses are
\begin{enumerate}[label=\textup{(\roman*)}]
\item $X_\chi=\wt G_\chi E_\chi$ and $\chi$ extends
to $(GE)_\chi$;
\item $X'_\psi=\wt M_\psi N_{GE}(Q)_\psi$ and $\psi$
extends to $N_{GE}(Q)_\psi$;
\item $X_\chi=G X'_\psi$;
\item extensions $\widehat\chi$ on $\wt G_\chi$ and
$\widehat\psi$ on $\wt M_\psi$ have the same full
central character, and every $e\in N_{GE}(Q)_\psi$
changes them by the same quotient-linear character;
\item for every $G\le J\le\wt G_\chi$,
\begin{equation}\label{eq:criterion-inertia-blocks}
 \operatorname{bl}(\widehat\chi|_J)
   =\operatorname{bl}(\widehat\psi|_{N_J(Q)})^J.
\end{equation}
\end{enumerate}
The conclusion is the block comparison for the two full
stabilizer triples, after their common central kernel
is factored. In particular the last equality concerns
the Clifford-correspondent inertia blocks. Equality
of the top regular blocks alone must be connected to
it by an additional argument.

\begin{proposition}[Prime diagonal index]\label{prop:prime-diagonal}
Work in the regular-embedding setting of \cite[Theorem~2.1]{Ruh20}
and use $X,X',E$ as above. Let $Q$ be characteristic in the defect
group, $M=\N_G(Q)$ and $\widetilde M=\N_{\widetilde G}(Q)$.
Write $Z=\Z(\widetilde G)$ and
assume that $\widetilde M/M\to\widetilde G/G$ is an isomorphism of
cyclic groups and $[\widetilde G:GZ]=[\widetilde M:MZ]=r$ is prime.
Fix a height-zero pair $(\chi,\psi)$ in Brauer-corresponding blocks at
$G,M$. Assume (i)--(iii) above for these particular characters. Let
$\widetilde\chi,\widetilde\psi$ be paired regular characters over them
with the same central character on $Z$ and equal base orbit lengths.
For the length-one case assume that the regular correspondence commutes
with quotient-linear twists and with the action of
$\N_{GE}(Q)_\psi$, and that the regular blocks of this pair correspond
by induction. Then $(\chi,\psi)$ has the central-kernel block
comparison of \cite[Theorem~2.1]{Ruh20}. The assertion also holds
when $r=\ell$; regular characters over the base sets are not
restricted to height zero.
\end{proposition}
\begin{proof}
There are two possible orbit lengths. If it is one, the regular
characters themselves extend the base characters: the quotient is
cyclic, so all its irreducibles are linear and there is no Clifford
multiplicity. For each $e\in\N_{GE}(Q)_\psi$, condition (iii) gives
$e\in X_\chi$. By Gallagher's theorem there is a unique quotient
character $\mu_e$ with $\widetilde\chi^e=\widetilde\chi\mu_e$.
Applying the regular correspondence to both sides gives
$\widetilde\psi^e=\widetilde\psi\,\mu_e|_{\widetilde M}$.
This is the twist identity in (iv). Its central-character clause is
assumed. The assumed induced-block identity is at the full character
inertia in this case, so \cite[Lemma~2.2]{Ruh20} gives
\eqref{eq:criterion-inertia-blocks} for every intermediate group.

If the orbit length is $r$, the two regular inertias are exactly
$GZ$ and $MZ$. Let $\nu$ be the common character of $Z$. Extend
$\chi$ to $GZ$ by $gz\mapsto\chi(g)\nu(z)$ and extend $\psi$ to
$MZ$ by the same formula. These are well defined on the respective
central products because the restrictions have the prescribed scalar
on the overlaps. For $e$ as above their common ratio is $\nu^e/\nu$;
it is trivial on $G\cap Z$ since $e$ fixes $\chi$. Each intermediate
$J$ is $GZ_0$ with $Z_0=J\cap Z$, and $\N_J(Q)=MZ_0$. A class
through $gz$ in $J$ is $g^G z$; its intersection with $MZ_0$ is
$(g^G\cap M)z$, since $G\cap Z\subseteq M$. Thus multiplication of
both class-sum central functions by the same scalar $\nu(z)$ carries
the base block identity to $J$. This proves (v) without any division
by an index divisible by $\ell$. Applying \cite[Theorem~2.1]{Ruh20}
now proves the assertion in both cases.
\end{proof}

\begin{remark}[Orbit lengths do not identify stabilizers]\label{mem:orbit-obstruction}
The need for (iii) can be seen in a finite character model. Take
$V=\mathbb F_3^2$, $T=V\rtimes\langle-1\rangle$, and let a group
$E=C_3$ act on $V$ by a nonidentity unipotent matrix, commuting with
inversion. Use the identical base and local pair $V\lhd T$ on both
sides. Here $\Z(T)=1$ and the effective index is two. For a nonzero
covector $u$ write $\lambda_u$ for the corresponding linear character
of $V$. The regular character $\Ind_V^T\lambda_u$ depends exactly
on the line $\{0,u,-u\}$, and each such character is fixed by the
quotient sign twist. There is a single three-block of $T$: $V$ is
normal and $\C_T(V)=V$, so the Brauer image at $V$ separates blocks
and $kV$ has only one block (Section~\ref{c3:normalbase}).

On the four lines, $E$ fixes one and cycles the other three. It is
possible to choose an $E$-stable set of representatives of the pairs
$\{u,-u\}$: lift a representative around the three-cycle and choose
either vector on the fixed line. The base characters extend to their
stabilizers in $VE$ by letting the stabilizing subgroup of $E$ act
trivially. Now interchange the two induced characters belonging to
the fixed line and to one moving line, leaving all other characters
alone. This preserves blocks, characters of the regular center, base orbit lengths
and all quotient twists. It does not preserve the $E$-stabilizer;
in particular it cannot give (iii) for that prescribed matching.
The example concerns the inference from these finite data, not the
existence of a different equivariant matching.

One can also make both centers trivial. Replace the regular group by
$T\times S_3$ and take as base the kernel of the product of the two sign
maps. This base is $(V\times C_3)\rtimes\langle(-1,-1)\rangle$;
it and the regular group have trivial center and one three-block,
since $V\times C_3$ is self-centralizing in both. Tensor each of the
two interchanged regular characters with the character of degree two
of $S_3$. Each product is fixed by the quotient sign, so its restriction
to the index-two base has two constituents. Let $E$ act trivially on
$S_3$. It fixes one product and moves the other. Thus even requiring
preservation of both centers does not remedy the obstruction.
\end{remark}

\begin{lemma}[Testing the external action on a moving orbit]\label{mem:torsor-test}
Let $L=C_r$ act freely and transitively on each of two sets. Suppose
a group $H$ acts on both sets, with the same conjugation action
$\alpha:H\to\Aut(L)$ on translations. Fix origins $v,w$ and write
$hv=v+d_v(h)$ and $hw=w+d_w(h)$ in additive notation. The assignment
$v\mapsto w+u$ extends to an $(L\rtimes H)$-equivariant bijection if
and only if
\[
 d_v(h)-d_w(h)=(\alpha(h)-1)u
 \qquad(h\in H).
\]
It suffices to check this equation on generators of $H$.
\end{lemma}
\begin{proof}
Translation forces $v+t\mapsto w+u+t$. Intertwining $h$ at $v$ gives
the displayed equation; at $v+t$ it adds $\alpha(h)t$ to both sides.
The elements of $H$ for which the two actions are intertwined form a
subgroup, giving the last assertion.
\end{proof}

In a diagonal orbit of length $r$, $L$ is the effective diagonal
group. To use the test one must first match the orbits as external
sets, identify their orbit stabilizer $H$, and compute its action on
both fibers for the same operators. If a matching of constituents is
prescribed, its value determines $u$. Equal orbit lengths give none
of the displacements $d_v(h),d_w(h)$. More generally, with
$\pi:X\to X/G$, condition (iii) is exactly
$\pi(X_\chi)=\pi(X'_\psi)$, since $G\le X_\chi$; this version also
applies when the adapted operators are given by lifts rather than a
chosen semidirect product.

\subsection{Normalization and individual blocks}
Here is the precise convention for the correspondences
used below. For an actual parameter $st$, put
$C=C_{\mathbf G^*}(st)$ and $K=C_{\mathbf L^*}(st)$,
and let $\rho$ be the prescribed unipotent source in $K$.
Choose the unipotent parametrization $I_{K,\rho}^{C}$
in this centralizer, using the equivariant natural
choice of CS13 when $K$ is minimal, and the unipotent
arbitrary-pair choice of Rossi25 otherwise. Independently
choose the extension $\theta_t$ of the primal source
$\lambda_t$ on its \emph{whole standard typed inertia}
$M_t$, by the explicit functional or toral construction.
The actual root representatives give the isomorphism
\[
 i_t:M_t/L\longrightarrow W_C(K,\rho)^F.
\]
The correspondence is defined, not inferred from an
unspecified Harish--Chandra normalization, by
\begin{equation}\label{eq:chosen-source-correspondence}
 \begin{aligned}
 \chi_{t,\eta}&=J_{G,st}^{-1}
                   \bigl(I_{K,\rho}^{C}(\eta)\bigr),\\
 \psi_{t,\eta}&=\Ind_{M_t}^{M}
                   \bigl(\theta_t(\eta\circ i_t)\bigr).
 \end{aligned}
\end{equation}
For disconnected centralizers the component extension
is retained, with the same actual root representative;
the connected minimal-series choice is made first.
The membership and exhaustion arguments in each
application prove that these are exactly its global
and local height-zero sets. Clifford theory proves the
local bijectivity, and the Jordan and unipotent
parametrizations prove the global bijectivity.

We spell out the compatibilities of this convention.
CS13's unipotent naturality, or its arbitrary-pair
unipotent version in Rossi25, transports $I$ through
the same $i_t$. On the local side the chosen genuine
extension on the full compensated field inertia
transports $\theta_t$ with its actual scalar and
field-power relations. Thus the two lines of
\eqref{eq:chosen-source-correspondence} have the same
field action. A regular covering source is formed by
Lemma~\ref{lem:common-extension}; a quotient-linear
twist of its full central color changes that common
extension by exactly the same twist, with no extra
relative phase. On the global side the corresponding
change is central multiplication of the dual
semisimple lift. Relative-group naturality gives the
same $i_t$. Finally, \cite[Section 1.3.7]{Eng13}
compares the actual isotypic Jordan restrictions.
With the computed central commutator $\kappa$ and
the action of the same corrected root representative
on the relative subgroup, it gives the component
Clifford fibers and their restriction lengths. These
are checked in each disconnected application; they
are not consequences of equivariance or cardinality
alone.

If a different genuine source extension
$\theta_t'=\theta_t\beta$ on that same whole
standard inertia is desired, their ratio is a linear
character of $M_t/L$. Replace the local label by
$\beta^{-1}(\eta\circ i_t)$; the represented local
character is then unchanged. This is the only
linear normalization comparison used here. For a
moving regular-cover inertia $J$, uniqueness in
Lemma~\ref{lem:common-extension} gives its restriction
$\beta|_J$. A linear character of the whole typed
relative group restricts invariantly under its
component action, so this simultaneous transport
preserves the component Clifford fibers and quotient
twists. It also preserves relative degrees and heights
in the $\ell'$-relative groups at issue. No assertion
is made that two arbitrary Harish--Chandra
parametrizations differ by a linear character, or
that the exact generic degree is unchanged by an
arbitrary relative relabeling.

Individual block membership is proved in one of three
ways: Lemma~\ref{lem:central-twist} with full restriction;
the same-derived block Jordan theorem of \cite{KM25};
or the ordinary Harish--Chandra block theorem in the
maximally split toral case. Cardinalities and degree
valuations are then used to prove exhaustion within
that already identified block. They are never used
alone to assign a Lusztig series to an individual block.

\section{Toral defect groups and the actual local blocks}
\label{sec:toral-geometry}

\subsection{Integral torus calculations}
We use a torus through its full integral cocharacter lattice.
An order polynomial does not determine its finite abelian group
at a prime dividing an isogeny index. Let $X=X(\bfT)$ and
write the character action of $F$ as $qw$, with $w$ of finite
order. Then
\begin{equation}\label{eq:torus-cokernel}
 \Hom(\bfT^F,\mathbb C^\times)\simeq X/(qw-1)X.
\end{equation}
Every calculation below is made on this lattice, before
taking its $\ell$-primary quotient.

\begin{lemma}\label{lem:pure-torus}
Suppose $d\mid\ell-1$ and the order polynomial of a torus
is $\Phi_d^b$. Then its $\ell$-part is $C_m^b$, where
$m=\Phi_d(q)_\ell$.
\end{lemma}
\begin{proof}
The $d$th roots of unity lie in $\mathbb Z_\ell$ and have
pairwise unit differences. The lattice tensored with
$\mathbb Z_\ell$ therefore decomposes into the eigensummands
of $w$. Exactly one primitive eigenvalue $\xi$ makes
$q\xi-1$ nonunit. That scalar has valuation
$v_\ell(\Phi_d(q))$, on a summand of rank $b$.
Equation~\eqref{eq:torus-cokernel} gives the assertion.
\end{proof}

\begin{lemma}\label{lem:congruence-torsion}
For odd $\ell$, a finite-order integral matrix congruent
to the identity modulo $\ell$ is the identity.
\end{lemma}
\begin{proof}
If $g=1+\ell^b A$ with $b\ge1$ and $A\not\equiv0$
modulo $\ell$, then the binomial expansion gives
$g^\ell=1+\ell^{b+1}A'$ with $A'\equiv A\pmod\ell$.
For an exponent prime to $\ell$ it leaves the valuation
$b$ unchanged. Thus no positive power is the identity.
This proves torsion-freeness of $1+\ell M_n(\mathbb Z_\ell)$.
\end{proof}

\begin{lemma}\label{lem:full-torus-centralizer}
Let $A=\bfT^F_\ell$. Suppose no root is trivial on $A[\ell]$.
Suppose the rational Weyl centralizer acts faithfully on the
$\mathbb Z_\ell$ summand yielding $A$. Then
$C_G(A)=\bfT^F$.
\end{lemma}
\begin{proof}
The roots trivial on $A$ give the connected centralizer,
so $C_{\bfG}^\circ(A)=\bfT$. Any rational component has
a Weyl representative in the indicated finite Weyl
centralizer, acting trivially on $A[\ell]$. Its faithful
integral action is trivial by
Lemma~\ref{lem:congruence-torsion}. Hence it is the
identity Weyl element and lies in $\bfT^F$.
\end{proof}

For a full split or opposition torus this faithfulness is
the usual faithful Weyl action. For a $\Phi_4$ torus one
uses its $i$-eigenspace; rationality forces identity on
the conjugate eigenspace as well. For the folded $E_6$+rank-four torus, the action is the faithful action of
$W(F_4)$ on the saturated fixed lattice. These are
different reasons for faithfulness; none follows just
from the equality of connected centralizers.

\subsection{Characteristicness without a splitting assumption}
\begin{lemma}\label{lem:abelian-size}
Let $A\lhd P$ be an abelian $\ell$-group. If for every
nontrivial abelian subgroup $R$ of $P/A$ one has
$|R|\,|C_A(R)|<|A|$, then $A$ is the unique abelian
subgroup of largest order in $P$, and is characteristic.
\end{lemma}
\begin{proof}
For an abelian $Q\le P$ not contained in $A$, its image
$R=QA/A$ is nontrivial and abelian. As
$Q\cap A\le C_A(R)$,
$|Q|=|R|\,|Q\cap A|<|A|$. Thus no other abelian
subgroup has the order of $A$.
\end{proof}

\begin{lemma}\label{lem:normal-abelian-base}
Let $X$ be a free $\mathbb Z_\ell$-module and let a
finite $\ell$-group $U$ act faithfully on $X$, with
$\ell$ odd. Let $P$ be any extension of
$A=X/\ell^aX$ by $U$, inducing that action, where $a\ge2$.
Then every normal abelian subgroup of $P$ is contained
in $A$. In particular $A$ is characteristic.
\end{lemma}
\begin{proof}
Let $B\lhd P$ be abelian and let $b\in B$ map to $u\in U$.
For $x\in A$, the commutator $[b,x]$ belongs to $A\cap B$
and commutes with $b$. Therefore $(u-1)^2A=0$.
If the image of $B$ is nontrivial, it has an element
$u_0$ of order $\ell$, obtained by taking a power of
such a $u$. Write $u_0=1+N$. We have $N^2\equiv0$
modulo $\ell^2$, so
$u_0^\ell\equiv1+\ell N\pmod{\ell^2}$. Hence
$N\equiv0\pmod\ell$. Lemma~\ref{lem:congruence-torsion}
implies $u_0=1$, a contradiction. Thus $B\le A$.
Automorphisms of $P$ carry $A$, a normal abelian
subgroup of its order, to itself.
\end{proof}

The valuation-one cases will instead use explicit
fixed-space bounds. For signed disjoint three-cycles
on a rank-$n$ lattice the bound in
Lemma~\ref{lem:abelian-size} is especially useful. A
single cycle has fixed rank $n-2$ and two independent
cycles have fixed rank $n-4$. On an augmentation
lattice these bounds remain exact over
$\mathbb Z/3^a\mathbb Z$ when a coordinate outside
the cycles has unit coefficient in the sum relation.
The following table records the nonprincipal toral
$E_8$ cases at three. Here $m=3^a$, and the index is
that of the full-rank root subsystem in the $E_8$ lattice.
\begin{center}
\begin{tabular}{lcccc}
\toprule
centralizer & index & $U$ & $|C_A(C_3)|$ bound & $|C_A(U)|$\\
\midrule
$D_8$ &2&$C_3^2$&$m^6$&$m^4$\\
$D_5A_3$ &4&$C_3^2$&$m^6$&$m^4$\\
$A_7A_1$ &4&$C_3^2$&$m^6$&$m^4$\\
$A_4^2$ &5&$C_3^2$&$m^6$&$m^4$\\
\bottomrule
\end{tabular}
\end{center}
Since $3m^6<m^8$ and $9m^4<m^8$, the toral base is
characteristic at every valuation, even in a nonsplit
extension. The $E_7A_1$ centralizer requires the
order-$81$ Weyl subgroup and is included separately
in the lattice appendix.

\subsection{The toral block and its inertia}
\begin{proposition}\label{prop:toral-local-block}
Let $T=\bfT^F=A\times K$, where $A=T_\ell$ and
$K=T_{\ell'}$, and let $\theta\in\Irr(K)$.
Put $I=N_G(T,\theta)$ and assume that $\theta$, inflated
trivially on $A$, extends to $I$. When associated
automorphism families are considered, assume the
chosen extension belongs to the same whole-color
extension map on the stated actual inertia ambient.
Suppose $A$ is characteristic
in $P\in\Syl_\ell(I)$, $C_G(A)=T$, and the pair
$(A,b_T(\theta))$ lies under a maximal Brauer pair
$(P,w)$ of a block $B$. Then the local block in
$N_G(P)$ is obtained from the unique relevant block
of $N_{I/K}(PK/K)$ by a linear twist, inflation and
Fong--Reynolds induction. More precisely,
\begin{equation}\label{eq:toral-normalizer-quotient}
 N_{I/K}(PK/K)=N_I(P)/K^P.
\end{equation}
The inertia of $w$ in $N_G(P)$ is $N_I(P)$.
\end{proposition}
\begin{proof}
A lift of an element normalizing $PK/K$ sends $P$
to a Sylow subgroup of $KP$. Coprime conjugacy in
$KP$ permits correction by $K$. The kernel of this
surjection is $N_K(P)=C_K(P)=K^P$, proving
\eqref{eq:toral-normalizer-quotient}.

The torus block idempotent is
$u=|K|^{-1}\sum_{k\in K}\theta(k^{-1})k$.
Its Brauer image retains precisely the terms on
$K^P$. Nonfixed orbits of $P/A$ have length divisible
by $\ell$, so $|K|\equiv|K^P|\pmod\ell$ and
\[
 \Br_P(u)=e_{\theta|_{K^P}}.
\]
As $C_G(P)\le T$, this identifies $w$. Coprime
action gives $K=K^P\times[K,P]$, and the
$P$-invariant $\theta$ is trivial on $[K,P]$.
Thus its restriction to $K^P$ determines it. Every
element of $N_G(P)$ stabilizing $w$ consequently
stabilizes $\theta$, proving the inertia assertion.

The image of $A$ is normal and self-centralizing
in $I/K$. The regular covering-block lemma therefore
gives one block there, and likewise in its Sylow
normalizer. Twisting by an extension of $\theta$
selects the scalar summand above $\theta$.
Fong--Reynolds induction from its inertia then gives
the block in the full group $N_G(P)$. All statements
refer to the idempotent just calculated, so the
individual Brauer correspondent has been identified.
\end{proof}

\subsection{The global toral labels}
Suppose $s$ is an $\ell'$-semisimple parameter dual to
$\theta$, the toral block has full defect relative to
$C_{\bfG^*}(s)$, and every other block in
$\E_\ell(G,s)$ has smaller defect. For a Jordan label
$(st,\rho)$,
\begin{equation}\label{eq:jordan-height}
 \chi(1)_\ell=[G:C_s^F]_\ell
       [C_s^F:C_{C_s}(t)^F]_\ell\rho(1)_\ell.
\end{equation}
Height zero is equivalent to the last two factors
being one. Characteristicness of the dual toral base
and $C_{G^*}(A^*)=T^*$ put $t$ in that base. The minimal-series theorem \cite[Corollary~6.6]{Malle07} therefore gives the common
label set
\begin{equation}\label{eq:toral-labels}
 \coprod_{\substack{t\in A^*/W_s\\
                    |(W_s)_t|_\ell=|W_s|_\ell}}
              \Irr_{\ell'}((W_s)_t).
\end{equation}
On the local side use the extension map for every
$\theta\zeta_t$ and divide by the chosen extension
of $\theta$ before passing to $I/K$. Clifford theory
then identifies \eqref{eq:toral-labels} with
$\Irr_{\ell'}(I/K)$. This formulation works without
a complement to $A$. The global parametrization is
equivariant by the connected-center Jordan and
minimal-series naturality theorems
\cite[Theorems 3.1, 3.4 and Proposition 2.6]{CS13}.
For a regular embedding with connected center and a Frobenius defining
an $\mathbb F_q$-structure ($\delta=1$), \cite[Theorem~7.1]{CS13}
identifies the Brauer correspondents of the two labels on its parameter
set $\mathcal M_N$ at a good nondefining $\ell\ge5$ ($\ell\ge7$ for
an $E_8$ component). This set requires a Sylow $\Phi_d$-torus, a dual
semisimple centralizer of $\ell'$-index, and $\ell'$-degree source
and relative labels. Outside that range the block identification
requires a separate argument for the actual pair, as in
\ref{mem:input-toral}; the use of the same extension map does not
by itself prove it.
The all-character toral descent theorem
\cite[Theorem 6.4]{CS19} supplies the actual local
transversals and compensated field extensions in
the $E_6,E_7$ cases. The positive-degree nonfull
fibers are assigned to their individual blocks by
\cite[Proposition 4.3]{KM25}, followed by
Lemma~\ref{lem:central-twist}; they are not replaced
by ordinary McKay sets.

\subsection{Principal blocks with a unique full-defect block}
\begin{proposition}\label{prop:unique-principal}
Let $G$ be a centerless universal cover of a nonabelian simple group
with cyclic outer automorphism
group, and let $P\in\Syl_\ell(G)$. If $C_G(P)\le P$,
the principal block of $G$ satisfies iAM with local
group $N_G(P)$.
\end{proposition}
\begin{proof}
The normal Sylow subgroup $P$ of $N_G(P)$ has a
regular block because its centralizer is contained
in $P$. Hence $N_G(P)$ has a unique $\ell$-block.
Brauer's first main theorem makes the principal
block the unique full-defect block of $G$.
All $\ell'$-degree characters belong to it.
The full automorphism-equivariant McKay map of
\cite[Theorem B]{CS26} restricts to these two
principal height-zero sets. Proposition~\ref{common:cyclic-outer} applies to the actual normalizer and
gives the block-triple witnesses.
\end{proof}

Here are the integral fixed-torus calculations
needed for $F_4,E_8$. Horizontal difference matrices
mean the map $\bigoplus X\to X$ with components
$r_i-1$. Their Smith factors determine the entire
fixed torus, including its components.
\begin{center}
\begin{tabular}{llcl}
\toprule
group and prime& subsystem or rational operator& Weyl Sylow & Smith data\\
\midrule
$F_4$, $3$, $d=1,2$& two orthogonal $A_2$&$C_3^2$&$(1,1,1,3)$\\
$E_8$, $3$, $d=1,2$&$A_2^4$, index $9$&$C_3^4\rtimes C_3$&$(1^7,3)$\\
$E_8$, $5$, $d=1,2$&$A_4^2$, index $5$&$C_5^2$&$(1^7,5)$\\
$E_8$, $5$, $d=4$&$J^2=-1$, $h=r_1r_2$&$C_5$&$X/(h-1)X=C_5^2$\\
\bottomrule
\end{tabular}
\end{center}
In the last line $J$ interchanges the two $A_4$
factors with a negative sign and commutes with $h$.
For $q\equiv\pm2\pmod5$, adding $(qJ-1)X$ reduces
$C_5^2$ to $C_5$. No root vanishes on the selected
five-eigenspace. Thus in every line the finite
centralizer of the Sylow group is $C_\ell$, contained
in that Sylow group. Proposition~\ref{prop:unique-principal}
applies. The lattice appendix supplies explicit
generation and Smith reduction for these data.

\section{Functional stabilizers and genuine inertia extensions}
\label{sec:functional-extensions}

\subsection{The full overlap of a multiplicity-one module}
\begin{lemma}\label{lem:gg-overlap}
Let $L\lhd I=LH$ be finite, let $U\le L$, and let
$\psi\in\Irr(U)$ be linear. Suppose $H$ normalizes
$(U,\psi)$ and an $I$-invariant $\lambda\in\Irr(L)$
has multiplicity one in $\Ind_U^L\psi$. Put $K=L\cap H$.
There is an $H$-invariant linear character $\alpha$ of $K$
such that any linear extension of $\alpha$ to $H$ gives
an extension of $\lambda$ to $I$. On $K\cap Z(L)$,
\[
 \alpha(z)=\lambda(z^{-1})/\lambda(1).
\]
\end{lemma}
\begin{proof}
Use the induced function model. Translation by $L$ and
conjugation by $H$ give a genuine $L\rtimes H$ action.
The $\lambda$-isotypic subspace is stable and restricts
irreducibly to $L$. The kernel of multiplication onto
$I$ is $\Delta K=\{(k^{-1},k):k\in K\}$. It centralizes
$L$, so Schur's lemma gives a scalar character $\alpha$
of $K$, invariant under $H$. Twisting by the inverse
inflation of an extension of $\alpha$ kills $\Delta K$.
For central $z$, conjugation on functions is the identity;
the displayed scalar is therefore the central scalar
of $\lambda$ at $z^{-1}$.
\end{proof}

\subsection{The actual triality Levi extension in $E_8$}
\begin{proposition}\label{prop:triality-levi-extension}
For the actual $E_8$ Levi $L=\Phi_d^2{}^3D_4(q)$,
$d=3,6$, every irreducible source extends to its full
internal and compensated-field inertia, at every $q$.
\end{proposition}
\begin{proof}
In the orthogonal $D_4+D_4$ embedding, let $R$ be
the residual simply connected group and $C$ its
simply connected complement. They meet in the
shared $Z=\mu_2^2$, of lattice product index four,
and $L=(R\times T)/\operatorname{diag}Z$, with
$T$ the full torus of $C$. Triality has no fixed
point on $Z$ and $\gamma-1$ is invertible there.
Thus $Z^F=H^1(F,Z)=1$; the same rational statement
holds radicially at characteristic two. Hence
$L^F=R^F\times T^F$ literally, with
$R^F={}^3D_4(q)$ centerless. Lang on the connected
kernel $R$ identifies the normalizer quotient
with the full rational adjoint-complement torus
normalizer, including every rational coset.
Its graph projection is $\langle\gamma\rangle$.

Choose $a=w\gamma$ with polynomial $\Phi_3^2$
and order three, or $-a$ with polynomial
$\Phi_6^2$ and order six. The actual root
matrices give $\det(1-a)=9$ and centralizer
orders 24 in $W(D_4)$ and 72 in its triality
extension. Modulo two, $1-a$ is invertible.
Let $V$ be the Tits group with two-kernel $H$.
A lift $\widehat a$ has its third or sixth
power in $H^{\widehat a}=1$, so has its
exact required order. For any commuting
root matrix lift $x$, write
$x\widehat a x^{-1}=h\widehat a$. The map
$u\mapsto u\widehat a u^{-1}\widehat a^{-1}$
is bijective on $H$, and a unique correction
makes $x$ commute with $\widehat a$.
Therefore its full centralizer $E_1$ maps
isomorphically to the order 72 root group,
has trivial intersection with $T^F$, and
is prime-field fixed. Lang on $T$ gives
the literal rational splitting $T^F\rtimes E_1$.

Every torus color $\nu$ thus has the linear
inertia extension $\widehat\nu(tc)=\nu(t)$.
In the finite field cover with $z=F_p$ the
actual norm is $z^f=\widehat a^{-1}$, not
$z^f=1$. Set
$\widehat\nu(tc z^j)=\nu(t)$ on its full
stabilizer. It is multiplicative and kills
that true norm because it is trivial on
$E_1$ and $z$. Actual inner corrections
are already included in $tc$, so the
formula retains the full field carry.

Write a residual source as $\alpha\otimes\nu$.
The centerless group $R^F$ has cyclic
outer group of order $3f$. Any invariant
irreducible $\alpha$ extends to its
automorphism inertia by choosing one
intertwiner and rescaling its actual
cyclic power. Pull it back along actual
conjugation on $R$. Independently pull
back the torus extension through the
complement quotient. Their kernels act
trivially on the opposite factors.
Their tensor is a genuine extension of
$\alpha\otimes\nu$. This includes the
full residual label, rather than an
assumption that its central character
determines it. Restricting these genuine
full-inertia extensions on each orbit
gives the required equivariant internal
extension map.
\end{proof}

The character to extend is the entire $\alpha$, not just
its restriction to the residual center. In particular,
the lemma does not assert that $\alpha$ always extends.

\begin{lemma}\label{lem:gg-fields}
In Lemma~\ref{lem:gg-overlap}, replace $H$ by
$\widehat H$, and suppose $K\le H\lhd\widehat H$ with
$\widehat H/H$ cyclic. If $\alpha$ has a
$\widehat H$-invariant linear extension $\alpha_0$ to $H$,
then $\lambda$ extends to the actual $L\widehat H$.
\end{lemma}
\begin{proof}
For a lift $y$ of a generator of $\widehat H/H$, write
$y^r=h_0\in H$. Choose $c\in\mathbb C^\times$ with
$c^r=\alpha_0(h_0)$. The formula
$\widehat\alpha(hy^j)=\alpha_0(h)c^j$, $0\le j<r$,
is multiplicative by invariance and the actual power
relation. Apply Lemma~\ref{lem:gg-overlap} with this
extension. Neither $r$ nor the order of $\alpha$ is
required to be odd.
\end{proof}

In applications $y$ may be $gF_p^j$ and its power may
be a nontrivial Tits representative. We retain that
representative. The additive character defining the
Gelfand--Graev module is the prime-field trace character;
the corrected field stabilizer preserves it literally.

\begin{lemma}[Alvis--Curtis extension transfer]\label{lem:ac-extension}
Suppose a finite group $I$ acts on a reductive finite
normal subgroup $L$ by algebraic and field automorphisms.
If $\lambda$ extends to $I$ and
$D_L(\lambda)=\pm\lambda'$ is irreducible, then
$\lambda'$ extends to $I$.
\end{lemma}
\begin{proof}
Choose an $F$-stable BN pair of $L$ and put $E=I_{B,N}$.
Rational conjugacy gives $I=LE$ and $L\cap E=T$.
The alternating parabolic expression for $D_L$ is a
virtual sum of induction and restriction functors.
The conjugation action of $E$ permutes its terms and
acts on their function models; its orientation signs
are those of the corresponding faces. For $t\in T$
this action is left multiplication by $t$ followed
by right multiplication by $t^{-1}$, with orientation
one. Tensoring with the genuine extension of $\lambda$
therefore kills the multiplication kernel
$\{(t^{-1},t):t\in T\}$ and gives a virtual character
of the actual group $I$, restricting to $\pm\lambda'$.

Let $\gamma$ be the obstruction class to extending
$\lambda'$. Every irreducible character above
$\lambda'$ corresponds to a projective representation
of $I/L$ with factor set $\gamma^{-1}$. The determinant
of a projective representation of degree $e$ shows
that the order of $\gamma$ divides $e$. Since the
virtual character just obtained has restriction
$\pm\lambda'$, its multiplicities give an integral
linear combination of these degrees equal to $\pm1$.
Thus $\gamma=1$, proving extendibility. This argument
asserts existence; coherent choices over regular
covers are then made with
Lemma~\ref{lem:common-extension}.
\end{proof}

\subsection{Integral gradings used in the proof}
Let $R$ be a root subsystem supporting the residual
character. For a cocharacter $h$, write
$\mathfrak g(j)=\bigoplus_{\langle\alpha,h\rangle=j}
\mathfrak g_\alpha$, adding the Cartan at $j=0$.
All centralizers below mean centralizers of the full
image $h(\Gm)$. Centralizing only its Lie derivative
would be incorrect in characteristic three.

\begin{proposition}\label{prop:functional-table}
The following functional stabilizers are the full
algebraic groups, with the indicated actual central
overlaps. The torus of the complementary root system
is the full torus of the displayed stabilizer.
\begin{center}\small
\begin{tabular}{llll}
\toprule
ambient & residual function & grade-zero module & full stabilizer\\
\midrule
$E_6$ & principal $A_2$ & $\bigwedge^3(6)$ & $(\SL_3^2)\rtimes C_2$\\
$E_6$ & principal $A_2^2$ & two minuscule $8$'s & $G_2\times\mu_3$\\
$E_7$ & special $A_1^3$ & Albert $27$ & $F_4\times Z(E_7)$\\
$E_7$ & nonspecial $A_1^3$ & alternating form on $6$ & $\Sp_6\times\SL_2$\\
$E_7$ & $A_1^4$ & alternating form on $6$ & $\Sp_6\times Z(E_7)$\\
$E_7$ & $A_1^2$ & natural $10$ & $\Spin_9\times\SL_2$\\
$E_7$ & $A_1$ & scalar, zero group $D_6$ & $\Spin_{12}$\\
$E_7$ & principal $A_2$ & natural spinor grading & $\SL_6\langle\sigma\rangle$\\
$E_7$ & $D_4(a_1)+A_1$ & $(\Lambda^2 4\otimes2)\oplus2\oplus1$ & $(\SL_2^2\rtimes C_2)\times Z(E_7)$\\
$E_8$ & regular $D_4$ & Albert $27$ & $F_4$\\
$E_8$ & subregular $D_4(a_1)$ & $27\otimes2$ & $\Spin_8\rtimes S_3$\\
$E_8$ & principal $A_3$ & $12\oplus1$ & $\Spin_{11}$\\
$E_8$ & principal $A_1^2$ & natural $14$ & $\Spin_{13}$\\
$E_8$ & principal $A_1^3$ & Albert $27$ plus rank one & $F_4\times\SL_2$\\
$E_8$ & principal $A_1^4$ & alternating form on $8$ & $\Sp_8$\\
$E_8$ & principal $A_2^2$ & half-spin $64$ & $(G_2^2)\rtimes C_2$\\
\bottomrule
\end{tabular}
\end{center}
The $E_6$ two-$A_2$ statement is used when $p\ne3$;
the nonidentity order-three parameters requiring it
are absent at $p=3$. The $A_3$ and subregular-$D_4$
statements are used in odd characteristic. The Albert
and alternating-form statements hold scheme-theoretically
in the small characteristics occurring in the proof.
\end{proposition}

\begin{lemma}\label{lem:d4a1-functional}
In the $E_7$ subregular-$D_4$ plus regular-$A_1$ grading,
the full group has identity component $\SL_2^2$, with
central involutions $c_1,c_2$. Its actual swap lift
satisfies $\sigma^2=c_1c_2$; $s=c_1\sigma$ has square one.
For $p=3\pmod4$ the field on this model is
$\operatorname{ad}(c_1)F_p$. Every actual field power
retains this carry and every central color.
\end{lemma}
\begin{proof}
The full cocharacter gives zero derived group $A_3A_1$
and degree two $(\Lambda^2 4\otimes2)\oplus2\oplus1$.
Its root-lattice product index is eight. On orthogonal
six-space take isotropic $u,v$ with $(u,v)=1$, and put
$X=(u+v,v)$, $b=e_-$, $c=1$. The inverse Gram norm of
$b$ is $-2$, a unit in every odd characteristic.
Writing $\chi_X,\chi_b,\chi_0$ for the actual central
module characters, the scalar equations are
\[
 \chi_0=1,\quad\chi_X^4=1,
                 \quad(\chi_b/\chi_X)^2=1.
\]
Their Smith factors are $(2,4,4)$, giving32 choices
before the shared central subgroup of order eight
is absorbed. The identity vector stabilizer is
$\Spin_4$ on the remaining orthogonal four-space,
the saturated two complementary $\SL_2$ factors.
The global central involution is outside that torus.

Let $P$ interchange the two two-dimensional blocks
of the $\SL_4$ module, so $P^2=1$ and $\det P=1$.
Choose $i^2=-1$ and set
\[
 B=i^{-1}\begin{pmatrix}1&0\\1&-1\end{pmatrix},
 \quad\chi_X(t)=i,\quad\chi_b(t)=-i,\quad\chi_0(t)=1.
\]
Direct substitution fixes $(X,b,c)$, and $B^2=-I$.
In the saturated central lattice its square is
exactly $c_1c_2$, with no global involution. It
pins the two root factors in exchanged order.
Together with the global involution these classes
exhaust the four scalar components. Thus the full
group is $(\SL_2^2\rtimes\langle s\rangle)\times Z(G)$.
At $p=3\pmod4$, $F_p(B)=-B$ and $F_p(t)/t=t^2$;
their combined discrepancy is $c_1c_2$. Therefore
the field on the split swap model is $\ad(c_1)F_p$,
whose true powers keep $c_1^f$. This discrepancy
is retained rather than declared killed on a
faithful overlap.

The actual complement is the full symplectic rank-two
torus normalizer, with $M=LH$ and overlap
$T_C^F\times Z(G)$. The all-character linear source
of MS16 extends its entire overlap on the full
corrected inertia, with its true $v\widehat F$
kernel; it includes $\ad(c_1)$ and the simultaneous
longest lifts. Standard GG multiplicity one then
gives ONE genuine standard full-inertia extension.
Common irreducible restriction glues its regular
covers on their moving inertias. A selftwist of
the whole GG module is not taken to be a
selftwist of each constituent.
\end{proof}

\begin{proof}
We give the group and component arguments; the integral
root and weight identifications are provided in
Appendix~\ref{app:root-certificates}.

For principal $A_2$ in $E_6$, the actual zero group is
$(\SL_6\times\Gm)/\langle(-I_6,-1)\rangle$ and the
degree-two module is $\bigwedge^3(6)$ times the scalar.
The function is $\operatorname{vol}_1+
\operatorname{vol}_2$ on two complementary three-spaces.
Its smooth identity stabilizer is the saturated
$\SL_3\times\SL_3$: the orbit derivative has Smith
factors $1^{20}$. If $J$ interchanges the two spaces,
the class of $(iJ,i)$, $i^2=-1$, fixes the function.
Its square is the shared $(-I_6,-1)$, so it is an
actual involution. Changing $i$ to $-i$ changes the
pair by that same shared kernel, making the class
prime-field defined. In characteristic two use
$(J,1)$. The index-three $A_2^3$ discriminant
calculation allows precisely this second internal
component, acting on the two positively pinned
factors by simultaneous contragredient and swap.
Correcting by the symmetric rank-three longest
matrix gives $b(g_1,g_2)b^{-1}=(g_2^{-T},g_1^{-T})$
without changing its square. The outer Chevalley
operator, corrected on the residual $A_2$, has
square one and acts on both complementary factors
by inverse transpose. It commutes with $b$ because
inverse transpose changes $(iJ,i)$ only by the
shared kernel. Every further component normalizes
the smooth identity group and is exhausted by
these discriminant actions. The residual stabilizer
contributes only the shared $\mu_3$, already in
the complementary group. This proves the full
internal group and the stated actual outer action.

For the regular-$D_4$ and special-three-$A_1$ gradings,
the zero group contains simply connected $E_6$ and
the degree-two lattice is its integral minuscule
Albert lattice. The chosen sum of root vectors is
the identity frame vector and has cubic norm one.
The norm-and-identity stabilizer is $F_4$ over the
base ring, by \cite[Lemmas 9.1, 10.3 and Section 15]{GPR23}.
The scalar equation leaves precisely the shared
$\mu_3$ in $E_8$. In $E_7$ it leaves $\mu_6$,
whose $\mu_3$ is shared with $E_6$; the remaining
$\mu_2$ is exactly $Z(E_7)$, independent of the
$F_4$ center. This remains a scheme calculation
at $p=3$. In the regular embedding that remaining
$\mu_2$ is absorbed into the full regular center.

For the subregular pencil, the zero group is
$(E_{6,\mathrm{sc}}\times\GL_2)/\mu_3$ and the
module is $J\otimes V^*$. Use
\[
 e=E_1\otimes x+E_2\otimes y-E_3\otimes(x+y).
\]
Its norm cubic is $-xy(x+y)$, with three distinct
projective roots, including at $p=3$. The pointwise
pencil stabilizer is $\Spin_8$: relative to the
invertible $u=(1,1,-2)$, the vector $(1,-1,0)$
has three distinct isotope eigenvalues $1,-1,0$.
Interpolation recovers the frame using only
division by two. The full cubic stabilizer adds
$\mu_3\times S_3$; the shared $\mu_3$ absorbs
the scalar scheme. Pair the integral frame
permutations with the dual standard matrices
\[
 A=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 B=\begin{pmatrix}0&-1\\1&-1\end{pmatrix}.
\]
They satisfy $A^2=B^3=1$, $ABA=B^{-1}$.
Their contragredient action fixes the displayed
tensor, and gives a genuine prime-field $S_3$,
not an abstract component quotient. The resulting
group is the Albert frame normalizer inside $F_4$,
identically on its complementary $\Spin_8$ torus.

For principal $A_3$, the grade-zero group has
derived $D_6$ and rank-two center. The degree-two
space is the natural $12$ plus a scalar. Two
of the root vectors have opposite natural
weights, so their sum has norm $\pm2$; the
third supplies the nonzero scalar. On a primitive
central basis the two characters are $(2,0)$
and $(-1,1)$. The scalar and norm equations leave
four central choices. The product lattice has
index four, and the shared full center of
$\Spin_{12}$ maps onto all four. Absorbing them
leaves the full connected stabilizer $\Spin_{11}$.
No principal-$\SL_2$ branching argument is used
at $p=3$.

For two principal $A_1$ functions the zero group
is $(\Spin_{14}\times\Gm)/\mu_4$ and its
natural $14$ contains an opposite-weight pair
with nonzero norm. The same shared-center
absorption leaves $\Spin_{13}$. For four
$A_1$ functions the zero group is
$(\SL_8\times\Gm)/\mu_8$ and the module is
$\bigwedge^2(8)$. Its Pfaffian is a unit.
The scalar equation is $t^8=1$; the shared
scalar exponent is five, prime to eight, so
the entire $\mu_8$ is absorbed, including its
infinitesimal part at $p=2$. The result is a
faithful $\Sp_8$ with no scalar component.
The analogous six-dimensional alternating
form gives the nonspecial $E_7$ stabilizer.
For the four-$A_1$ grading of $E_7$, the product
lattice instead has index six and the scalar/
Pfaffian Smith factors are $(2,6)$. The shared
faithful $\mu_6$ absorbs all scalar choices,
including its nonreduced part at $p=3$, but
leaves the external global $\mu_2$. Thus its
full stabilizer is $\Sp_6\times Z(E_7)$;
the $\Sp_6$ involution and the global involution
are distinct. In a regular embedding it is
$\Sp_6\times Z(\wt G)$, with the symplectic
center retained. It is not the nonspecial
three-$A_1$ group $\Sp_6\times\SL_2$.

For two $A_2$ functions in $E_8$, the zero group
is $(\Spin_{14}\times\Gm)/\mu_4$, acting on
its half-spin $64$. The integral orbit
derivative has Smith factors $1^{64}$, so the
chosen vector is in the smooth open projective
orbit in every characteristic. The vector and
line stabilizer theorem of \cite{GG17} gives
$G_2^2$ and the factor-interchanging component.
In odd characteristic the line stabilizer's
$\mu_8$ is reduced by the actual shared
$\mu_4$ to $C_2$. At $p=2$ the smooth orbit
derivative excludes any additional infinitesimal
scalar stabilizer. The complementary $A_2^2$
coroot lattice is saturated and equals the
full long-root torus lattice of $G_2^2$.
Centerlessness supplies a unique pinned
prime-field factor swap.

The remaining rank-one and $E_7$ principal-$A_2$
statements follow from the natural orthogonal
vector stabilizers and the root-normalizer
calculation in the appendix. The latter group
has connected part $\SL_6$, and its second
component has $\sigma g\sigma^{-1}=g^{-T}$
and $\sigma^2=-I_6$. That square is retained.
These arguments compute the full group, rather
than just its identity component or Lie algebra.
\end{proof}

\subsection{All torus colors, actual field norms}
The theorem of \cite[Theorem 3.6]{CS13} supplies
an extension map for every character of a minimal
$d$-torus centralizer in simply connected exceptional
type with $\delta=1$. The acting group in the theorem is generated by
inner, graph and commuting field operators; it includes rational
inner corrections and field endomorphisms commuting
with the chosen $F$. In the Albert and pencil cases
of Proposition~\ref{prop:functional-table}, the
complementary torus and its prime-field Tits lift
are identified with the corresponding $F_4$ torus
and the same lift. Thus this theorem applies to
the actual corrected field action. It does not
assert extension for an arbitrary exceptional Levi
character.

For classical toral stabilizers we use the
all-character maps of \cite[Corollary 3.13]{MS16}
and \cite[Proposition 5.9]{CS13A}. Their field
extensions retain $v\widehat F$ in the kernel.
The faithful center of the simply connected group
is not replaced by its adjoint rational image.
In the $\Spin_{13}$ order-four case, the literal
Tits subgroup is prime-field fixed. Applying
\cite[Lemma 5.4 and Theorem 5.5]{CS19} at $q^2$
supplies all extensions on the same central
two-kernel; its fixed Tits centralizer is unchanged.
Transferring that map back to $q$ therefore retains
all faithful colors and the actual field norm.

Here is an elementary model for the orthogonal
quotient in the $\Spin_{11}$ case. On
$V=\mathbb F_{q^4}^2$ use
\[
 Q(x_1,x_2)=\tr_{q^2/q}
       (x_1x_1^{q^2}+x_2x_2^{q^2}).
\]
Each norm-one scalar group is $C_{q^2+1}$.
Each four-space is of minus type, while their
orthogonal sum is of plus type. Its full torus
normalizer is literally
\begin{equation}\label{eq:orthogonal-four-wreath}
 (C_{q^2+1})^2\rtimes(C_4\wr S_2),
\end{equation}
with coordinate $q$-Frobenius and block interchange
as generators. Frobenius on a four-space has
determinant $-1$ and order four. Restriction to
$\SO_8$ is the determinant kernel; the full
orthogonal group retains the missing rational
coset. A character of the torus extends to
its inertia by value one on the indicated
cyclic/permutation complement. A pure $p$-field
operator has actual relation
$F_p^f=\sigma_1\sigma_2$ in this model, so the
same extension works on every compensated field
inertia. The kernel $\Spin_3$ of the
$\Spin_{11}$ projection onto this normalizer
is connected; Lang gives the full rational
orthogonal image.

For the $E_7$ principal-$A_2$ stabilizer, put
$z=-I_6$, let $r_1,r_2$ be the two three-cycles,
and take
$b=\left(\begin{smallmatrix}0&I_3\\-I_3&0\end{smallmatrix}\right)$.
The literal subgroup $V=\langle r_1,r_2,b,\sigma\rangle$
has relations
\[
 r_i^3=1,\quad[r_1,r_2]=1,\quad
 br_1b^{-1}=r_2,\quad b^2=\sigma^2=z,
 \quad[\sigma,b]=[\sigma,r_i]=1.
\]
Its order is $72$ in odd characteristic,
with toral kernel $\langle z\rangle$. Both
characters of that kernel extend to all $V$:
for the faithful sign send $b,\sigma$ to $i$
and $r_i$ to one. Thus for every torus color
$\nu$,
\[
 \Lambda(\nu)(ta)=\nu(t)a_{\nu|\langle z\rangle}(a)
 \quad (a\in V_\nu)
\]
is genuine. It is equivariant under the full
torus normalizer and fields. The rational
operators are $v=r_1r_2$ or $v\sigma$, and
$F_p^f$ is their inverse inner action. In the
regular embedding only the global $\mu_2$ is
absorbed; this formula still holds on the full
rational regular torus and every quotient twist.

Finally, in an actual triality-$D_4$ complementary
torus, take $a=w\gamma$ with characteristic
polynomial $\Phi_3^2$. On the elementary
two-kernel $H$ of the Tits group, $1-a$ is
invertible. Every commuting Weyl lift can
therefore be corrected uniquely by $H$ to
commute with its Tits lift. The lift has
order three, since its third power is an
$a$-fixed point of $H$; the order-six case
uses $-a$ and is identical modulo two.
This gives a genuine rational complement
of order $72$, with field norm in that
complement. Value one on the complement
extends every torus color. The rational
shared $\mu_2^2$ has neither fixed points
nor first cohomology under triality, so
the residual group and the torus have an
actual finite direct-product description.

\subsection{Residual characters and wavefronts}
For a connected-center Levi with a regular character,
the standard Gelfand--Graev multiplicity is one.
For the even nonregular orbits used here,
\cite[Equation (11.15), Proposition 15.4]{Taylor16}
gives multiplicity one when the wavefront component
group is trivial; the inducing representation is
linear because the diagram is even. We verify the
premise as follows. The $D_4$ character with Jordan
label $A_3,\phi_{22}$ is Alvis--Curtis selfdual,
has $a=2$ and first nonzero generic coefficient
$\pm1$. Its wavefront dimension is
$28-4-2a=20$. The three triality-related
dimension-twenty diagrams have partitions
$(4,4)^\pm$ and $(5,1^3)$; the full connected
center absorbs their component groups. The
$D_4$, ${}^2A_2,\phi_{21}$ label has $a=1$,
the same coefficient property and wavefront
dimension $22$, partition $(5,3)$. Its even
diagram gives the pencil above. For $D_4A_1$
the degree is
\[
 q(q-\epsilon)^4(q^2+1)^2(q^3-\epsilon),
\]
up to the common rational scalar convention;
it again has $a=1$, coefficient $\pm1$, and
selfdual wavefront $D_4(5,3)$ times regular
$A_1$. Type-$A$ subregular sources use
\cite[Corollary 15.7]{Taylor16}, including
defining characteristic two and three.

In each case rational conjugacy of the relevant
functional gives $I=LH$, with $H$ its actual
functional stabilizer. The complete overlap
character from Lemma~\ref{lem:gg-overlap} is
extended by the toral constructions just proved.
Their actual normalizer equivariance makes its
internal extension invariant under the full
corrected field stabilizer. Lemma~\ref{lem:gg-fields}
then gives a genuine complete source extension.
Mixed regular/semisimple factors are obtained by
partial Alvis--Curtis duality, which the actual
inertia preserves. Coherence across all regular
covers follows from
Lemma~\ref{lem:common-extension}, using the
irreducible restriction and cover inertia already
proved; it is not inferred from the existence of
unrelated extensions.

\chapter{Cuspidal supports and small universal covers}\label{mem:bad}

\section{The quasi-isolated blocks at three}
\label{sec:bad-three}
In this section $3\nmid q$, $q\equiv\epsilon\pmod3$,
$a=v_3(q-\epsilon)$ and $m=3^a$. Identity parameters are
included. Nonidentity parameters are taken in the actual
dual adjoint group, so a parameter of order two or four
is absent in characteristic two.

\subsection{The principal blocks}
For $G_2,F_4,E_8$ the full finite centralizer of a Sylow
three-group is $C_3$. For $F_4,E_8$ this follows from
the Smith calculations in Section~\ref{sec:toral-geometry}.
For $G_2$, use the determinant-one torus of the embedded
$\SL_3^\epsilon(q)$ and its cyclic permutation $r$.
The root characters are $\pm e_i$ and $e_i-e_j$ on
triples with sum zero; none vanishes on its three-torsion.
The rational Weyl group $S_3\times\langle-1\rangle$
acts faithfully on those triples modulo three. Its
$r$-fixed torus is exactly $\mu_3$. Hence
$C_G(P)=C_3\le P$, and
Proposition~\ref{prop:unique-principal} proves the
principal correspondence with all actual fields.
For $F_4$ in characteristic two this includes the
exceptional graph-field generator, since its outer
group is cyclic and the McKay map is equivariant
under the full automorphism group.

The central and noncyclic-outer cases require more.
In the full-sign $E_6$ sector the full-rank torus
has $A=C_m^6$, and a Weyl Sylow three-group of
order $81$ comes from the rotations of the
index-three $A_2^3$ subsystem and their factor
cycle. Its fixed torus is $\mu_3$, on both the
simply connected and adjoint lattices. The normalizer
lies in the torus normalizer by
\cite[Condition 2.4 and Proposition 2.5]{CS13};
the exceptional type-$A_2$ and $G_2$ cases in that
statement do not occur here. The finite Tits
two-kernel has no fixed point under this Weyl
Sylow group. Correcting lifts by that kernel gives
the actual presentation
\begin{equation}\label{eq:e6-principal-normalizer}
 N_G(P)=A\rtimes N_{W(E_6)}(R),\qquad
 |N_{W(E_6)}(R)|=324,
 \quad N_{W(E_6)}(R)_{\rm ab}=C_2^2.
\end{equation}
The commutator matrix on $A/3A$ has rank six.
Thus the normalizer has no three-part in its
abelianization; the determinant of every local
representation has order prime to three.

Choose the prime-field corrected opposition
$\rho'$ and graph involution $\gamma'$. Their
commutators and squares in the Tits two-kernel
are trivial. If $p\equiv-1\pmod3$, use
$F_0=\rho'F_p$; otherwise use $F_p$.
Then $F_0$ acts on the torus by a scalar congruent
to one modulo three and fixes the finite lifts
in \eqref{eq:e6-principal-normalizer}. This single
model includes even field degree in the split
full-sign sector.

\cite[Corollary C]{Rossi23} supplies an actual-normalizer
central character-triple McKay correspondence at three
in every finite normal ambient. Since the normalizer
and global group have unique full-defect blocks, it
is a principal-block map. Both height-zero sets kill
the central three-group. To see this locally, compare
ordinary McKay in $G$ and $G/Z(G)$; their local
normalizers are the corresponding central quotients.

For a character $\chi$ on the simple quotient,
global $A(\infty)$ supplies an extension on the
field-graph complement after a diagonal conjugation.
The subgroup generated by the stabilizing graph and field operators
has index dividing three in the outer character inertia, by the
stabilizer factorization and the diagonal group of order three. Restriction and corestriction
show that its extension obstruction is killed by
three; the determinant of the projective
representation kills it by $\chi(1)$, which is
prime to three. Thus the obstruction vanishes.
The common central-triple factor set supplies the
matching local extension.

For clarity we verify the remaining block clause.
In this calculation $S=G/Z(G)$, $P$ denotes its chosen
Sylow three-subgroup, and $X$ is the actual inertia
ambient of the paired character over $S$. Set
$\bar K=\N_S(P)$. In the full automorphism
normalizer $\mathcal Y=\N_{\Aut(S)}(P)$ the field
model below gives the normal Sylow three-subgroup
\[
 Q_{\rm ad}=T_{\rm ad,3}R'
                   \rtimes\langle F_0\rangle_3.
\]
This retains the actual diagonal-three cosets in
$T_{\rm ad,3}$; they are not replaced by the
simple torus. Set $Q=Q_{\rm ad}\cap X$ and
$Y=\N_X(P)$. Frattini implies that $Q$ is a full
Sylow three-subgroup of $X$ and $Y$, that
$Q\cap S=P$, and that $Q\lhd Y$. Hence
$\N_X(Q)=\N_X(P)$ in this model. Frattini's argument
therefore gives $X=SY$ and
$|X:Y|=|S:\bar K|$. A star on an algebraic integer
denotes reduction in the residue field of the fixed
splitting $3$-modular system. Put
\[
 \varepsilon_\chi=
       |S:\bar K|_{3'}\,\psi(1)/\chi(1).
\]
This rational number is a $3$-adic unit because
both paired degrees are prime to three.
Write $n=q-\epsilon$ and use the simple-root Cartan
matrix $C$ printed in Appendix~\ref{app:root-certificates}.
The three actual torus lattices on their three-parts are
\[
 T_{\rm sc,3}=\mathbb Z^6/3^a\mathbb Z^6,
 \quad T_{\rm sim,3}=C\mathbb Z^6/3^a\mathbb Z^6,
 \quad T_{\rm ad,3}=\mathbb Z^6/3^a\mathbb Z^6.
\]
The map from the first to the third is $C$; its
kernel is the SC central vector
$3^{a-1}(2,0,1,0,2,1)$ and its image is the
simple torus. For the four displayed Weyl Sylow
generators the fixed adjoint torus has Smith
factors $1^5,3$. Its fixed three-torsion line is
$e_4\pmod3$, and
\[
                 C^{-1}e_4=(2,3,4,6,4,2)\in\mathbb Z^6.
\]
Thus the whole fixed adjoint $\mu_3$ belongs to
the \emph{actual simple torus image}. No outer
diagonal-three coset can centralize the simple
Sylow subgroup, even after an inner torus repair.
This assertion is stronger than an equality of
the SC and adjoint Smith orders.

Choose the prime-field Tits Sylow lift $R'$;
the fixed two-kernel is trivial, so its normalizer
and graph/opposition corrections have literal
prime-field lifts. Let $F_0$ be $F_p$ or
opposition times $F_p$, so that its scalar
$r=p$ or $-p$ is $1\pmod3$ and $F_0^f=F$.
The central $C_3$ lies in $\Phi(P)$: at $a=1$
its vector is in the rank-five commutator image,
and at $a>1$ it belongs to $A^3$.
A three-prime automorphism centralizing the
simple Sylow lifts to a three-prime automorphism
of $P$ trivial on $P/\Phi(P)$, hence fixes
$P$ pointwise by Burnside's basis theorem.
Its torus expression is $t w\gamma^i F_0^k$.
On $A[3]$ it has $w\gamma^i=1\pmod3$;
odd congruence torsion-freeness makes $w=1,i=0$.
It follows that $r^k=1\pmod{3^a}$ and
$t\in T_{\rm ad}^{R'}=\mu_3$. The field fixes
this $\mu_3$, so the three-prime order forces
$t=1$. Finally LTE gives
\[
 v_3(r^k-1)=v_3(r-1)+v_3(k),\quad
 a=v_3(r-1)+v_3(f).
\]
The complete three-prime centralizer is therefore
the subgroup of the cyclic field kernel
$\langle F_0^{f_3}\rangle$ lying in the character
inertia. It fixes $T_{\rm ad,3}$ and $R'$ and
commutes with the field Sylow subgroup.

In the actual inertia normalizer the Sylow
three-group $Q$ is normal, and its centralizer is
$Z(Q)\times C$, where $C$ is the central cyclic
three-prime field subgroup. Full blocks are
indexed by $\Irr(C)$. Explicitly $C$ is central
and prime to three, so its averaging idempotents
are the possible maximal centralizer idempotents
over the principal block of $Q$. Brauer's first
main theorem assigns one full block to each;
there is no further prime-to-three factor in
the centralizer. Each $C$ character extends
to the outer inertia quotient: a subgroup of
$C_3\rtimes(C_2\times C_f)$ has commutator
in its diagonal $C_3$, whereas $C$ is a
three-prime field subgroup. It injects into
that subgroup's abelianization, and every
complex character of a subgroup of a finite
abelian group extends. Twist the matching
local extension to select the same full block.
Every prime-to-three element centralizing the
original Sylow group belongs to $C$ and centralizes
$Q$. Here is the literal trace calculation.
Any conjugate of such an $x$ centralizing $Q$ is
conjugate back by Sylow conjugacy to $x$ under
$Y=\N_X(Q)$; since $x$ is central in $Y$, its
class sum has Brauer image just $x$. Equality
of the assigned full blocks therefore gives
\[
 |X:\C_X(x)|\frac{\widehat\chi(x)}{\chi(1)}
       \equiv\frac{\widehat\psi(x)}{\psi(1)}\pmod{\mathfrak m}.
\]
Since $Y=\N_{\C_X(x)}(Q)$,
$|\C_X(x):Y|=1\pmod3$ by Sylow's theorem.
Frattini gives $|X:Y|=|S:\bar K|$, with all
these indices prime to three. Consequently
\[
 \varepsilon_\chi^*\widehat\chi(x)^*
       =\widehat\psi(x)^*,\qquad
 \varepsilon_\chi\chi(1)
       \equiv |S:\bar K|_{3'}\psi(1)\pmod3.
\]
This is the normalized formula of
\cite[Theorem 4.4]{NS14}. For each $S\le J\le X$
put $Q_J=Q\cap J$ and $C_J=C\cap J$. Its
normalizer has three-prime centralizer exactly
$C_J$; the same restricted representations
and Sylow congruence give this formula on
every $x\in C_J$. The trace-to-block theorem
therefore supplies all intermediate block
comparisons, including tensor correspondents,
rather than only equality of chosen top blocks.
Here the Sylow assertion is valid for every such $J$:
$X/S$ is a subgroup of $C_3\rtimes(C_2\times C_f)$
whose Sylow three-subgroup is normal. Therefore
$Q\cap J$ is a full Sylow three-subgroup of $J$.
Moreover $J=S(Y\cap J)$ and
$|J:Y\cap J|=|S:\bar K|$. The field-centralizer
calculation restricts to $C\cap J$, so no further
three-prime centralizer tests are omitted at an
intermediate group.

\begin{proposition}[The opposite-sign principal three-block in type $E_6$]
\label{mem:opposite-principal}
Let $G=E_6^\tau(q)$, where $\tau=1$ denotes the split form and
$\tau=-1$ the twisted form. Suppose $3\mid q+\tau$. For
$P\in\Syl_3(G)$ one has $\C_G(P)\le P$. The principal three-block
has an equivariant height-zero correspondence at $\N_G(P)$ with the
extension witnesses of Definition~\ref{common:iam-definition}.
\end{proposition}
\begin{proof}
Use the simply connected root datum, with Cartan matrix $C$ as in
Appendix~\ref{mem:roots}. Write $Y$ for the coroot lattice and
$\gamma=(1\,6)(3\,5)$ for the diagram involution. There is a rational
torus $\mathbf T$ on which Frobenius acts on $Y$ as $-\tau q\gamma$:
for the twisted group take its standard torus, and for the split
group twist by the longest Weyl element $w_0=-\gamma$. We use the
classification of rational tori and their normalizers
\cite[Sections~3.3 and~3.4]{Carter}. Put $A=(\mathbf T^F)_3$.
Since $-\tau q\equiv1\pmod3$, $A[3]$ identifies, after choosing a
primitive cube root, with $(Y/3Y)^\gamma$.

No root vanishes on $A[3]$. Indeed, if $\alpha$ did, evaluation on
$(1+\gamma)y$ for every $y\in Y$ would put $\alpha+\gamma\alpha$
in $3X$, where $X$ is the weight lattice. Normalize squared root
lengths to two. The least squared length of a nonzero weight is
$4/3$: in the dominant chamber the Gram matrix of the fundamental
weights is $C^{-1}$, its entries are positive, and its diagonal is
$(4,6,10,18,10,4)/3$. Thus a nonzero element of $3X$ has squared
length at least twelve, whereas $\|\alpha+\gamma\alpha\|^2\le8$.
The sum cannot be zero because $\gamma$ preserves the positive roots.
It follows from the root description of the centralizer that
$\C_{\mathbf G}^{\circ}(A)=\mathbf T$.

An element of $\C_G(A)$ therefore normalizes $\mathbf T$. Its Weyl
image $w$ commutes with $\gamma$ and is the identity on $A[3]$.
Over $\mathbb Z_3$ the projections $(1\pm\gamma)/2$ split $Y$.
Lemma~\ref{lem:congruence-torsion} makes $w$ the identity on the
fixed summand. This summand spans a rational subspace containing a
regular dominant coweight (sum the fundamental coweights). The Weyl
stabilizer of an interior point of a chamber is trivial. Hence
$\C_G(A)=\mathbf T^F$.

Set $c=s_1s_4s_6s_2s_3s_5$ and $r=c^4$. Both factors of this
bipartite Coxeter product commute with $\gamma$. On $Y$ one has
$c^6=-\gamma$ and $1+r+r^2=0$; these identities follow by multiplying
the six reflection matrices $s_i=I-e_i e_i^t C$. In particular $r$
has order three and lies in the rational Weyl group. The map
$\N_{\mathbf G}(\mathbf T)^F\to W^F$ is onto by Lang's theorem for
$\mathbf T$. A Sylow three-subgroup of the inverse image of $\langle
r\rangle$ contains $A$ and maps onto $\langle r\rangle$. Choose $P$
containing this subgroup. An element of $\C_G(P)$ belongs to
$\mathbf T^F$ and is fixed by $r$. The identity $1+r+r^2=0$ gives
$t^3=1$ for every such torus element $t$. Thus $t\in A\le P$.
Sylow conjugacy gives the assertion for every $P$.

In this sign $\gcd(3,q-\tau)=1$, so there are no outer diagonal
automorphisms. In the split case $q\equiv-1\pmod3$ forces the field
degree to be odd; the product of the graph and field groups is cyclic.
In the twisted case the graph--field group is cyclic. The multiplier
exception ${}^2E_6(2)$ has the other sign
\cite[Chapter~5, Table~1]{HHM15}. Thus $G$ is its own universal cover
in the range considered. Brauer's first main theorem identifies its
unique full-defect block, and Proposition~\ref{prop:unique-principal}
now gives the claimed witnesses. No good-prime block theorem enters
this calculation.
\end{proof}

For $E_7$ at three the full toral map requires \ref{mem:input-toral}; use the
connected-center extension convention and the
all-character local descent of \cite{CS19}.
Its characteristic rank-seven base gives
$N_G(P)\le N_G(A)$. Finite full-normalizer
descent applies inside this latter group:
its nonabelian simple sections are sections of
$W(E_7)=C_2\times\Sp_6(2)$ and satisfy the
section theorem below. Under \ref{mem:input-diagonal}, Proposition
\ref{prop:prime-diagonal} retains both central
characters and all regular covering fibers.

\subsection{The unipotent $D_4$ cuspidal blocks}
\begin{proposition}\label{prop:unipotent-d4-three}
Under \ref{mem:input-diagonal} wherever a paired diagonal inertia is used, the nonprincipal unipotent $D_4$ three-blocks of
$E_6,{}^2E_6,E_7,E_8$ have actual-normalizer
block-triple correspondences, with every regular
covering character and all intermediate witnesses.
The split $E_6$ and twisted $E_6$ blocks occur in
their full-sign sectors; the twisted $q=2$
universal cover is treated separately.
\end{proposition}
\begin{proof}
Use the commuting dual pairs
\[
 G_2\times\SL_3\subset E_6,\qquad
 G_2\times\Sp_6\subset E_7,\qquad
 G_2\times F_4\subset E_8.
\]
They are self-normalizing connected products;
the $A_2$ factor is simply connected, and its
center is the $E_6$ center. The older extra
component in the $E_6$ product is removed by
the corrected normalizer statement
\cite[Remark 2.31]{LST24}. The other products
are the corresponding maximal connected,
self-normalizing products in that classification.

Let $H$ denote respectively $\SL_3^\epsilon(q)$,
$\Sp_6(q)$ or $F_4(q)$, and let $P$ be its
Sylow three-group in the full $\Phi_\epsilon$
torus model. This is the maximal Brauer-pair
defect group of the $D_4$ block. The three-cycle
induces pinned triality on the derived $D_4$.
Its fixed derived group is the commuting $G_2$.
In $E_7$ a rank-one torus also survives, but
the derived connected centralizer is still
the intrinsic $G_2$. Thus every normalizer of
$P$ normalizes this $G_2$. Algebraic $G_2$
has no outer automorphisms, and its full
centralizer is the indicated $H$. Consequently
\begin{equation}\label{eq:dual-pair-normalizers}
 N_G(P)=G_2(q)\times N_H(P).
\end{equation}
This includes the valuation-one $E_6$ case:
there $P$ is extraspecial of order $27$ and
its rank-two toral base has several competing
abelian subgroups. The intrinsic centralizer,
not characteristicness of that base, proves
\eqref{eq:dual-pair-normalizers}.

Let $L$ be the cuspidal Levi and let $K_0$ be
the inverse image of $(L/[L,L]^F)_{3'}$.
The cusp restricts to an invariant irreducible
defect-zero character $\alpha_0$ of $K_0$,
and $P\cap K_0=1$. In $K_0P$ the quotient is
a three-group and its covering block is unique.
These are precisely the defect-zero hypotheses
of \cite[Hypothesis 5.1 and Theorem 5.13]{NS14}.
Its canonical Dade--Nagao--Glauberman character
$\kappa$ on $C_{K_0}(P)$ is a defect-zero
character of the commuting $G_2(q)$, with
valuation $2a+1$ in the first two cases and
the corresponding full $G_2$ valuation in
the third. It is not an ordinary restriction
of the $D_4$ cusp. The canonical maximal pair
therefore identifies the local block as
$b_{G_2}(\kappa)\otimes b_0(N_H(P))$.

The complete height-zero labels on the global
side are obtained from the same-derived
block Jordan theorem \cite[Propositions 3.6, 4.1]{KM25}.
Its exceptional triality branch has cusp
valuation $2a+2$. In $E_7$ the companion
three-cycle permutes its three complementary
$A_1$ factors, giving centralizer valuation
at most $3a+3$; the resulting degree is at
least $6a+3>4a+3$. In $E_8$ the companion
Frobenius gives another ${}^3D_4(q)$, so
the centralizer valuation is at most $4a+4$,
again giving at least $6a+3>4a+3$.
The pure graph fixed group $G_2$ is not the
rational group ${}^3D_4(q)$ in this estimate.

The remaining $E_8$ nontoral branch has
complementary eigenvalue pairs
$x,rx,r^2x,y$ modulo $3^{a+1}$, where
$r=\epsilon q$, $3\nmid x$ and $3\mid y$.
The natural and half-spin fixed-weight equations
show that at most one of $y=0,3x,-3x$ supplies
two fixed weights. Thus the centralizer has
derived type $D_4$ or $D_5$, valuation at most
$6a+2$, and a character over the cusp has
degree at least $6a+4>4a+3$. It too has
positive height.

The surviving toral labels are exactly the
principal labels of the regular $H$ factor.
The data, including restriction length $r$
for $E_6$, are
\begin{center}
\begin{tabular}{lccc}
\toprule
ambient& relative $W$& defect valuation& regular degree valuation\\
\midrule
$E_6$ &$S_3$&$2a+1$&$4a+4-v_3|W_\zeta|+v_3\eta(1)$\\
$E_7$ &$W(B_3)$&$3a+1$&$4a+4-v_3|W_\zeta|+v_3\eta(1)$\\
$E_8$ &$W(F_4)$&$4a+2$&$4a+5-v_3|W_\zeta|+v_3\eta(1)$\\
\bottomrule
\end{tabular}
\end{center}
For $E_6$ height zero after restriction is
$v_3|W_\zeta|+v_3(r)-v_3\eta(1)=1$;
the critical ten-cover/six-base rank-two map
retains its length-three, positive-height
regular fiber. For $E_7,E_8$ it is respectively
$|W_\zeta|_3=3,9$ with $\eta$ of three-prime
degree. These follow from
Lemma~\ref{lem:generic-valuation}; the surviving
uniform projections have no exceptional
theta ambiguity.

Tensor the full actual principal correspondence
of $H$ with the one genuine $\kappa$ module.
In a regular embedding, the $G_2$ centralizer
is $\GL_3^\epsilon$ or $\GSp_6$, respectively.
To identify a regular block enlarge $K_0$ by
the inverse image of the entire three-prime
regular multiplier torus. Its toral character
retains quadratic multiplier colors, which
can agree on the scalar center. DGN sends
this whole character to $\kappa$ times the
same multiplier character. The resulting
$(P,\text{centralizer block})$ pair identifies
the individual regular block on both sides.
The common scalar torus is the same embedded
torus. All determinant and multiplier twists
are therefore matched. The bounded $A_2$ and $C_3$ constructions give transversals; identifying
the images of the two stabilizers for the paired constituents is the
additional hypothesis \ref{mem:input-diagonal}. With it,
Proposition~\ref{prop:prime-diagonal} gives the $E_6,E_7$ witnesses. The $E_8$
centerless cyclic criterion completes that case.
For $E_7(2)$ there is no multiplier or external
field fiber; the actual $\Sp_6(2)$ map and
the DGN character apply directly.
\end{proof}

\subsection{Individual nonidentity supports}
For $E_6$ the only three-prime nonidentity
quasi-isolated parameter is the involution
with centralizer $A_5A_1$. Its full-sign
toral block has rank-six base; the opposite
toral block has rank-four mixed base and
relative group $W(C_3)\times W(A_1)$.
The additional opposite-sign cusp has cyclic
defect. The full-sign fixed lattice and the
rank-four signed three-cycle estimates prove
characteristicness at every valuation.
The toral labels and actual blocks follow
Section~\ref{sec:toral-geometry}. All other
unipotent supports are principal, $D_4$, the
rank-one $A_5$ cusp, or defect zero, by
\cite[Table 1 and the following paragraph]{MN11}.

Here is the complete $E_7$ nonidentity manifest.
The rows are the numbering of \cite[Table 4]{KM13};
the center ranks and relative groups specify
the actual constructions. A doubled row means
two distinct blocks, not an unspecified union.
\begin{center}\small
\begin{longtable}{rlll}
\toprule
row& connected centralizer/support& relative group& $v_3|D|$\\
\midrule
3 &$D_6A_1$, toral &$W(D_6)\times C_2$&$7a+2$\\
4 &$D_6A_1$, $D_4$ &$W(B_2)\times C_2$&$3a$\\
5 &$A_7.2$, toral &$W(A_7).2$&$7a+2$\\
6 &$ {}^2A_7.2$, special $A_1^3$, doubled &$W(C_4)$&$4a+1$\\
7 &$ {}^2A_7.2$, $D_6$, doubled &$C_2$&$a$\\
8 &$\Phi_1E_6.2$, toral &$W(E_6).2$&$7a+4$\\
9 &$\Phi_1E_6.2$, $D_4$ &$W(A_2).2$&$3a+1$\\
10 &$\Phi_2{}^2E_6.2$, special $A_1^3$, doubled &$W(F_4)$&$4a+2$\\
11 &$\Phi_2{}^2E_6.2$, $D_6$, doubled &$C_2$&$a$\\
12 &$A_3^2A_1.2$, toral &$W(A_3)\wr C_2\times C_2$&$7a+2$\\
13 &$ {}^2A_3^2A_1.2$, $A_1^2$ &$(W(B_2)\wr C_2)\times C_2$&$5a$\\
14 &$A_3(q^2)A_1.2$, special $A_1^3$, doubled &$W(A_3)\times C_2$&$4a+1$\\
15 &$\Phi_1D_4A_1^2.2$, toral &$(W(D_4)\times C_2^2).2$&$7a+1$\\
16 &same, $D_4$ &$C_2\wr C_2$&$3a$\\
17 &$\Phi_2D_4A_1^2.2$, $A_1$ &$(W(D_4)\times C_2^2).2$&$6a+1$\\
18 &same, $D_4A_1$ &$C_2\wr C_2$&$2a$\\
19 &$\Phi_1{}^2D_4A_1(q^2).2$, $A_1^2$ &$(W(B_3)\times C_2).2$&$5a+1$\\
20 &$\Phi_2{}^2D_4A_1(q^2).2$, special $A_1^3$, doubled &$W(B_3)\times C_2$&$4a+1$\\
\bottomrule
\end{longtable}
\end{center}
The multiplicity correction is
\cite[Remark 6.8]{KM25}: rows $6,7,10,11,14,20$
each give two pairs and two blocks. Thus the
eighteen numbered supports give twenty-four
individual blocks. Their actual order-four
ranges are reconstructed as follows:
\begin{equation}\label{eq:e7-order-four-ranges}
\begin{array}{c|cc}
 &d=1&d=2\\\hline
19&q\equiv7\pmod{12}&q\equiv5\pmod{12}\\
20&q\equiv1\pmod{12}&q\equiv11\pmod{12}.
\end{array}
\end{equation}
The original printed congruence assignment of
these two supports is not used. In the actual
adjoint four-torsion orbit the disconnected
component swaps the two $A_1$ factors, gives
the $D_4$ outer involution and negates the
central direction. Normalizing $s^{-1}$ by
opposition yields
\eqref{eq:e7-order-four-ranges}. The Smith
diagonals of the resulting cuspidal centers
are $(1,1)$ and $(1,1,2)$. The latter has two
colors and faithful global center. Its
residual halves have negative central sign
and even degree in the first range. The
all-color Albert construction is essential.

The toral rows use
Proposition~\ref{prop:toral-local-block}.
Rows $13,17,19$ use the actual orthogonal
functional stabilizers and
Lemmas~\ref{lem:gg-overlap}--\ref{lem:gg-fields}.
For rows $6,10,14,20$, the regular GG module
has a quadratic self-twist operator $J$.
It commutes with the whole $F_4$ functional
stabilizer and regular center. If a standard
normalizer $m=lh$ preserves the source,
the quadratic quotient character is trivial
on $m$ and $h$, hence on $l$. Thus it
preserves both $J$-eigenspaces. The two
internal pairs are distinct. The normal
covering-block orbit then makes every
regular character above them quadratic
point-fixed; effective index two and
multiplicity-free restriction give exactly
one constituent in each block. This proves
the individual-color descent at all field
degrees, including fields moving cover colors.

For rows $4,9,16,18$, the post-$D_4$ quotient
is the full typed scalar-wreath quotient
\[
 (\GL_2^3)/Q,\qquad
 Q=\{(c_1I,c_2I,c_3I):c_1c_2c_3=1\}.
\]
The quotient $Q$ is connected; Lang retains
every rational diagonal coset. Tensor the
three rank-one source operators with the
same scalar character and induce through
the full typed permutation group. Quadratic
paired colors are realized on the same
space by $P_{\rho\delta}=\delta P_\rho$;
their field operators are identical. A
selftwist operator is the paired tensor
flip times the square-inertia operator on
the remaining factor, so commutes with
every corrected field operator. Its two
eigenspaces are stable. In the mixed row
$18$, all three even-sign overlap equations
$\beta_0\beta_1,\beta_0\beta_2,
\beta_1\beta_2\in Z(D_4)$ are retained.
The cusp kills that center, and the chosen
rank-one factor kills $\beta_0(-1)$; hence
each remaining Tits square has value one.
This is the full typed wreath construction
of Section~\ref{c3:linear}, rather than an assertion
for an arbitrary subgroup of $S_3$.
The nonabelian row $9$ then uses the
defect-zero-kernel DGN step before descent
in its solvable quotient.

Finally, the theta companion series formerly
attached to row $9$ belong to toral row $8$
by \cite[Proposition 6.9]{KM25}. In row $10$
the ordinary ${}^2E_6$ cusps have valuation
at least $4a-1>0$ by \cite[Proposition 6.5]{Malle07}.
Their distribution between the two blocks
does not add a height-zero label. Rows $7$
and $11$ are cyclic, retaining both colors.
For the regular component fibers use the same extension convention;
the passage to paired external inertias uses \ref{mem:input-diagonal} and
Proposition~\ref{prop:prime-diagonal}.

The $E_8$ nonidentity manifest is shorter
because its outer group is cyclic:
\begin{center}\small
\begin{tabular}{rll|rll}
\toprule
row& centralizer& support&row&centralizer&support\\
\midrule
1 &$D_8$&toral&2&$D_8$&$D_4$\\
3 &$E_7A_1$&toral&4&$E_7A_1$&$D_4$\\
5 &$E_7A_1$&$E_7$ cusps&6&$D_5A_3$&toral\\
7 &$D_5A_3$&$D_4$&8&${}^2D_5{}^2A_3$&$A_1^2$\\
9 &$A_7A_1$&toral&10&${}^2A_7A_1$&$A_1^3$\\
11 &$ {}^2A_7A_1$&$D_6$&12&$A_4^2$&toral\\
13 &$ {}^2A_4(q^2)$&principal cores&14&same&one core, cyclic\\
15 &$ {}^2A_4^2$&principal cores&16&same&mixed cores, two blocks\\
17 &same&two cores&&&\\
\bottomrule
\end{tabular}
\end{center}
The table and its precise Ennola forms are
\cite[Table 6, Propositions 6.5--6.7, 6.11]{KM13}.
Rows $2,7$ use classical same-derived block
Jordan support; row $4$ uses the triality
exclusion and actual defect-zero kernel of
Proposition~\ref{prop:unipotent-d4-three}.
Rows $8,10$ use the even-color $A_1^2,A_1^3$
functional extensions, and row $11$ the
commuting rank-one normalizers of its full
six-dimensional $A_5$ core. Their toral
degree exhaustion and Brauer idempotents
are exactly those in
Proposition~\ref{prop:toral-local-block}.
The order-five rows retain every partition
core and both colors in row $16$; their
abelian defect torus and relative prime-to-three
groups give the complete labels. The
${}^2E_6$ companion cusps in row $3$ have
valuation $6a-1$ and are not height zero
in its relative centralizer. Rows $5,14$
are cyclic. Every local map reaches the
actual normalizer before invoking the
cyclic-outer criterion.

\subsection{The two smaller exceptional types}
Here $m=3^a$, $a=v_3(q-\epsilon)$ and $d=1,2$
according as $\epsilon=1,-1$. We first make explicit
the principal $G_2$ source, including valuation one.
The ordinary unipotent degree table is
\[
\begin{array}{c|c}
1,\mathrm{St}&1,q^6\\
\phi_{1,3}',\phi_{1,3}''&q\Phi_3\Phi_6/3\\
\phi_{2,1}&q\Phi_2^2\Phi_3/6\\
\phi_{2,2}&q\Phi_2^2\Phi_6/2\\
G_2[-1]&q\Phi_1^2\Phi_3/2\\
G_2[1]&q\Phi_1^2\Phi_6/6\\
G_2[\theta],G_2[\theta^2]&q\Phi_1^2\Phi_2^2/3.
\end{array}
\]
The six three-prime degrees are $1,\mathrm{St}$,
$\phi_{1,3}',\phi_{1,3}''$, and $\phi_{2,1},\phi_{2,2}$
in the first sign, or $G_2[-1],G_2[1]$ in the second.
Fields fix the two equal principal-series labels
individually: on $\mathbb C[G/B]$ the field fixes every
double-coset Hecke basis element, hence every primitive
central isotypic idempotent. The two additional cusps
in the second sign have distinct degrees.

In determinant-one triples the roots are $\pm e_i$
and $e_i-e_j$; none vanishes on $A[3]$. The Weyl
$S_3\times\langle-1\rangle$ acts faithfully on the
sum-zero triples over $\mathbb F_3$, so
$\C_G(A)=T$ and $\C_G(P)=C_3$. The two nonidentity
central elements are rationally conjugate by inversion,
since split or central-opposition Frobenius is trivial
on the Weyl group. Their centralizer is
$\SL_3^\epsilon(q)$, with index $q^3(q^3+\epsilon)$.
Its three unipotent degrees $1,q(q+\epsilon),q^3$
are distinct. These give three more individually
field-fixed three-prime characters, for a total nine.

At $a\ge2$, $P'=(r-1)A$ and
$\N_G(P)/P'=C_3^2\rtimes C_2^2=S_3^2$.
Any abelian subgroup outside $A$ has order at most
nine, so $A$ is characteristic. Every normalizer
automorphism acts on $P/P'$ by a matrix normalizing
the diagonal signs and preserving its toral line.
It therefore belongs to the signs; an inner
adjustment and $H^1(C_2^2,C_3^2)=0$ make it inner
on the quotient. At $a=1$, $P$ is extraspecial of order $27$
and the faithful complement on $P/P'$ is a Sylow
two-subgroup $H$ of $\GL_2(3)$, of order 16. It is
self-normalizing; the same coprime first-cohomology
argument makes every automorphism inner on
$C_3^2\rtimes H$. The complement has seven
characters and its nonzero vector orbit has
stabilizer two, giving $7+2=9$ local labels.
Thus both principal sets are individually field-fixed.
Normal Sylow and $\C_G(P)\le P$ put every local
label in the principal block. The actual bijection
has full cyclic-outer witnesses at all valuations.

For $G_2$, the unipotent union consists of
the principal block and one defect-zero
unipotent character. This can be verified
without a single-block assumption: all
three-elements lie in the determinant-one
torus $C_m^2$, and the centralizer orbit
count is
\[
 |\E_3(G,1)|=10+3+2(m-2)+(m-3)^2/12.
\]
The principal count is one less, and the
remaining unipotent degree has the full
three-part $3^{2a+1}$. The sole nonidentity
quasi-isolated parameter is the involution
with $A_1^2$ centralizer, only for odd $q$.
Its complete union is one abelian block
and has labels
$\coprod_{t\in C_m^2/C_2^2}\Irr((C_2^2)_t)$.
The normalizer splits literally using
signed permutation matrices in $\SL_3$
and the order-two octonion operator
$[a,u;v,b]\mapsto[b,-v;-u,a]$.
The torus idempotent calculation and
equivariant Jordan decomposition give
the same labels globally and locally.

For $F_4$, besides the principal block
there is one positive-defect unipotent
$B_2$-cuspidal block with abelian rank-two
defect. The nonidentity three-prime
parameters give the following complete individual
positive-defect table; the identity row is printed
with them to specify its cusp. Opposite signs mean
the actual Ennola rational forms. Order-two and
order-four parameters occur only at odd $q$.
\begin{center}\small
\begin{tabular}{cllllr}
\toprule
row&$C_s^F$&$L^F$&canonical source&$W$&defect exponent\\
\midrule
0&$F_4$&$\Phi_\epsilon^2B_2$&$\zeta_d$&$D_8$&$2a$\\
3&$B_4$&$\Phi_\epsilon^4$&$\theta_s$&$W(B_4)$&$4a+1$\\
4&$B_4$&$\Phi_\epsilon^2B_2$&$\theta_s\zeta_d$&$D_8$&$2a$\\
5&$C_3A_1$&$\Phi_\epsilon^4$&$\theta_s$&$W(C_3)\times C_2$&$4a+1$\\
6&$C_3A_1$&$\Phi_\epsilon^2B_2$&$\theta_s\zeta_d$&$C_2^2$&$2a$\\
7&$A_3^\epsilon A_1$&$\Phi_\epsilon^4$&$\theta_s$&$W(A_3)\times C_2$&$4a+1$\\
8&$A_3^{-\epsilon}A_1$&$\Phi_\epsilon^3A_1$&$\lambda_s$&$W(C_2)\times C_2$&$3a$\\
\bottomrule
\end{tabular}
\end{center}
Rows~7 and 8 have order-four parameter with respectively
$q=\epsilon$ and $q=-\epsilon\pmod4$.
The last $\lambda_s$ is the actual rank-one semisimple
source with dual nonsplit torus, not an arbitrary
unipotent rank-one character. This table is
\cite[Table 2]{KM13}. Rows~1/2 of that source concern
the prime two and do not enter here.

For the three toral rows write $I=\N_G(T,\theta_s)$
and $K=T_{3'}$. Their quotient $I/K$ is soluble,
with normal base $A=C_m^4$ and Sylow quotient $C_3$.
On the integral lattice that generator permutes
three coordinates and fixes one, so
$|\C_A(r)|=m^2$ and $3m^2<m^4$ at every valuation.
Thus $A$ is characteristic even without a splitting.
The actual Brauer idempotent is
\[
 |K^P|^{-1}\sum_{k\in K^P}\theta_s(k^{-1})k,
\]
the Brauer image of the torus idempotent since
$|K|=|K^P|\pmod3$. Coprime decomposition
$K=K^P\times[K,P]$ shows its inertia is exactly
$\N_I(P)$, not a larger torus inertia guessed
from its restriction. Full-defect degree in $C_s$
forces $t$ to centralize a Sylow subgroup and
$\rho$ to have three-prime degree. Hence its
complete labels are
\[
 \coprod_{\substack{t\in A^*/W_s\\|(W_s)_t|_3=3}}
                         \Irr_{3'}((W_s)_t).
\]
The complete block census excludes their inclusion
in the smaller cuspidal block. The solvable
full-normalizer block-triple theorem descends
the same labels to the actual $\N_G(P)$ and
Fong--Reynolds gives the identified correspondent.

The full star supplied by \cite{Rossi25}
and Lemma~\ref{lem:central-twist} assigns
the toral twists to the correct individual
block. The nonprincipal degree cutoff is
the $B_2$ cusp valuation: full-torus labels
have global valuation at most two, while
the cuspidal block requires $2a+2$;
a non-split three-orbit label has valuation
$2a+1$. Hence precisely the cuspidal
labels survive. For the identity cusp, the
proof of \cite[Proposition 8.4]{KM13} explicitly
places every semisimple label in $Z(L)_3$ and
its Jordan character in the same-derived
cuspidal block, before its later height argument.
The central-plane action is $D_8$; a nonzero
odd vector has stabilizer at most $C_2$, so
the resulting classical block has exactly
the required minimal cuspidal series.
The complete labels for each abelian row are
$\coprod_{t\in D^*/W}\Irr(W_t)$.

Here are the exact extension inputs. In the
identity cusp the intrinsic actual quotient
is $D_8\times\operatorname{PSp}_4(q).(2,q-1)$.
The canonical $B_2$ character is on the second
factor and kills $Z(L)$, so projection gives
its specified extension. For $d=2$,
\cite[Proposition 8.18]{AHL21} chooses a graph-fixed
longest lift $\dot w_0$ and a Lang element $g$;
the actual outer action on $F\dot w_0$ fixed
points is $\ad(g)\sigma_1\ad(g)^{-1}$.
In characteristic two $\sigma_1$ swaps the
two $D_8$ reflections; its square is the
actual field map. The same permutation
acts on both parameter sets.
For nonidentity abelian rows with a field
generator, \cite[Proposition 8.13]{AHL21} assumes
the nonunipotent block of its Hypothesis 8.2
and provides a maximal pair and an actual
outer generator fixing it, with a stable
extension of its canonical character to
its full inertia. At the full maximal pair
this is exactly the $\lambda_s$ used here.
For the exceptional graph-field cases its
Proposition 8.22 explicitly gives the invariant
canonical extension; only that existence
assertion is used, not its compressed group
notation as an independent normalizer model.
Every linear three-twist has a unique
three-primary inertia extension since its
relative quotient is a two-group. Tensoring
and induction give exactly the displayed
local labels. On $O^3(L)$ the canonical
character is defect zero; the covering
quotient is $D\rtimes W$ with normal
self-centralizing base, hence one block.
Fong--Reynolds identifies its actual
Brauer correspondent. Their abelian local
defect equals the toral base, so the
constructed target is already $N_G(D)$.

The same argument proves the good-prime
$F_4$ blocks. Its cyclotomic indices are
$1,2,3,4,6,8,12$, so every $\ell\ge5$
divides a unique occurring factor and
Malle's condition $(*)$ holds.
\cite[Corollary 4.20, Lemma 4.21]{AHL21}
gives maximal extendibility of EVERY
Levi character except $(d,q)=(1,2)$,
excluded here. Thus $(**)$ holds for
all central twists. Malle's cardinality theorem
\cite[Theorem 2.9]{Malle14}
gives
\[
 |\Irr(B)|=\sum_{t\in D^*/W}|\Irr(W_t)|.
\]
Rossi's full theory and averaging put
that many distinct central-twisted
series characters in the individual
block, so they exhaust it. The actual
stable canonical extensions just
specified and unique primary linear
extensions give identical local labels.
This derives equivariance independently
of the numerical theorem. The exceptional
graph-field cases retain the actual
generator and its square throughout.

\begin{corollary}\label{cor:qi-three}
Under \ref{mem:input-diagonal} and \ref{mem:input-toral} wherever used, every standard quasi-isolated three-block
of the six exceptional families has an
actual-normalizer strong correspondence,
with all regular covering fibers. The
small exceptional universal covers are
as specified in Section~\ref{sec:small}.
\end{corollary}
\begin{proof}
The unipotent census is
\cite[Table 1 and the following exhaustive paragraph]{MN11}.
The nonidentity census is
\cite[Theorem 1.2 and Tables 2--4, 6, 9]{KM13},
with the component multiplicities and
theta assignments corrected by \cite{KM25}
and the actual rational reconstruction
\eqref{eq:e7-order-four-ranges}. Each
noncyclic case has the block assignment,
complete labels and actual source
extensions above. Cyclic cases use the
odd-prime cyclic-defect construction
\cite[Proposition 6.1 and Theorem 7.6]{KS16}.
Here the published proof takes $M=\N_G(D)$.
Its extension comparison over the Sylow subgroups
of the character inertia, followed by ramification-group
gluing, gives characters on a common scalar-cover
ambient with the same central scalar and
\[
 \bl(\widehat\psi|_{\N_J(D)})^J
       =\bl(\widehat\chi|_J)\qquad(G\le J\le X).
\]
They give the block-triple pair after descent of
that scalar cover. Lemma~\ref{common:all-regular}
is applied to this same pair to supply its
associated regular families; an ordinary bijection
alone would not supply them. Zero and central defects
use the identity. The universal small
cover qualifications are not inferred
from a standard finite algebraic group.
\end{proof}

\section{The five-blocks of \texorpdfstring{$E_8$}{E8}}
\label{sec:bad-five}
Five is the remaining bad odd prime. Put
$a=v_5(q-\epsilon)$ for $d=1,2$ and
$a=v_5(q^2+1)$ for $d=4$. The standard $E_8(q)$
is centerless and is its universal cover. Its
outer automorphism group is cyclic, so it suffices
to construct an actual-normalizer equivariant
map for each individual block. The preceding
extension lemmas will be used to construct that
map; the cyclic criterion is applied only after
its block and actual target have been identified.

\subsection{Unipotent cuspidal supports}
\begin{proposition}\label{prop:e8-unipotent-five}
All unipotent five-blocks of $E_8(q)$ have
actual-normalizer iAM correspondences, including
the parameters $q=2,4$.
\end{proposition}
\begin{proof}
The principal block is
Proposition~\ref{prop:unique-principal}, using
the $A_4^2$ and $J$ lattice computations above.
The exhaustive positive nonprincipal census is
\cite[Table 1 and the following paragraph]{MN11}:
\[
\begin{array}{c|c|c|c}
d&\text{derived cusp}&\text{relative group}&v_5|D|\\\hline
1,2&E_6[\theta],E_6[\theta^2]&W(G_2)&2a\\
1,2&D_4[1]&W(F_4)&4a\\
1,2&E_7[\xi],E_7[-\xi]&C_2&a\\
4&D_4\text{ four-cusps }\xi_1,\ldots,\xi_4&G_8&2a.
\end{array}
\]
The $E_7$ blocks are cyclic. For every other
row the residual cusp has defect zero on the
derived factor and the relative group is
prime to five. The unipotent form of
\cite[Theorem 1.2 and Proposition 8.4]{KM13}
puts every block label in the central
five-torus of this Levi, with the same
derived cuspidal support. The complementary
$D_4$ or $A_2$ group has its Sylow five-group
in that torus. Consequently the common label
set is
\begin{equation}\label{eq:abelian-cusp-labels}
 \coprod_{t\in D^*/W_\lambda}
             \Irr((W_\lambda)_t).
\end{equation}
All relative degrees and denominators are
five-units. Lemma~\ref{lem:generic-valuation}
gives the constant height-zero valuation:
$4a+2$ for the full-sign $D_4$ block,
$2a+1$ for its four-split blocks, and the
corresponding index valuation for the $E_6$
blocks. The maximal pair is the central
torus $D$ and the defect-zero source.
Clifford theory using a genuine source
extension identifies
\eqref{eq:abelian-cusp-labels} with its
local block; Fong--Reynolds reaches $N_G(D)$.

For $D_4$, the unipotent cusp extends to
its actual algebraic automorphism inertia
by the unipotent extension theorem
\cite{Sp25}. The complementary torus
extension is corrected on the intersection
by the determinant character of its Weyl
group in $d=1,2$. At $d=4$, the actual
root-normalizer extension is considered
inside $C_{\Aut(D_4)}(w_4)$, not inside
an unrelated graph semidirect product.
The finite quotient has six possible
graph projection subgroups. In each, the
map
\[
 N/[E_\Gamma,N]\longrightarrow E_\Gamma^{\rm ab},
 \qquad N=C_{W(D_4)}(w_4),
\]
is injective. Thus every invariant linear
correction on $N$ extends to $E_\Gamma$.
The explicit commutator calculation is
printed in the lattice appendix. Enlarge
$\Gamma$ by the graph projections of
all correcting elements $gF_p^j$.
The correction is invariant in this
larger group because the two compared
extensions are invariant there. Restricting
its extension gives an actual-field
invariant correction. The true Tits and
field powers remain unchanged.

For the two $E_6$ cusps one must also
align Jordan decomposition with the
individual block. At five the identity
parameter is not among the twin cases
in \cite[Table 1]{KM25}. Nonzero central
five-elements in its complementary $A_2$
have centralizer types $E_6,E_6A_1,E_7$.
The only proportional uniform projections
there are the two theta colors and their
induced labels \cite[2.2.8.2]{Eng13}.
Both colors are fixed by the actual
adapted field stabilizers: graph fixation
is \cite[Proposition 3.7]{Malle07}, and
the two possible $C_2$ relative labels
are also fixed. The equivariant Jordan
map makes the whole ambiguous union
point-fixed. Choose a block-compatible
Jordan map on one field-orbit representative
and transport it. This produces a
field-equivariant individual-block map
without assuming that an arbitrary
exceptional Jordan map commutes with
every induction. At $t=1$ use the direct
unipotent series. The genuine unipotent
source extension and complementary
determinant correction complete its
local map. All arguments are statements
about the actual finite groups and
apply at the indicated small parameters.
\end{proof}

\subsection{Nonidentity classical centralizers}
The full nonidentity manifest at $d=1,2$
is listed below. Its numbering is that
of \cite[Table 7]{KM13}; every cusp color
is included before pair conjugacy.
\begin{center}\small
\begin{longtable}{rllc}
\toprule
rows& support& mechanism&$v_5|D|$\\
\midrule
1,3,7,10,13,16&full torus in $D_8,E_7A_1,D_5A_3,A_7A_1,A_8,E_6A_2$&toral&$8a+1$\\
2,4,8,17&central-linear $D_4$ cusp&derived cusp plus torus&$4a$\\
5,18&both individual $E_6$ cusps&two theta colors&$2a$\\
6&both $E_7$ cusps&cyclic&$a$\\
9&opposite $D_5A_3$, $A_1^2$&rank-one functional&$6a$\\
11&opposite $A_7A_1$, $A_1^3$&Albert functional&$5a$\\
12&opposite $A_7A_1$, $D_6,\phi_{321}$&commuting $A_1^2$&$2a$\\
14&opposite $A_8$, $A_1^4$&alternating functional&$4a$\\
15&opposite $A_8$, $D_4A_1,\phi_{21}$&adjoint residual source&$3a$\\
19&opposite $E_6A_2$, $A_1^3$&Albert functional&$5a$\\
20&opposite $E_6A_2$, $D_4,\phi_{21}$&adjoint residual source&$4a$\\
21&opposite $E_6A_2$, $D_6,\phi_{321}$&commuting $A_1^2$&$2a$\\
22&three ${}^2E_6$ cusps in $E_7$&cyclic&$a$\\
23&$E_7,\phi_{321}\otimes\phi_{21}$&cyclic&$a$\\
24&three ambient cusps&zero&0\\
\bottomrule
\end{longtable}
\end{center}
The opposite order-four sectors occur at
$q\equiv11\pmod{20}$ for $d=1$ and
$q\equiv9\pmod{20}$ for $d=2$.
The second range may have even field degree.
The source extension is therefore the
all-field construction, not a coprime
extension torsor. In the residual
quadratic rank-one modules the shared
derived involutions are killed. A
prime-field lift using a fourth root
of unity changes under $F_p$ only by
those shared involutions; the actual
module therefore retains field equivariance.
The toral correction of the full overlap
uses the all-color maps in
Section~\ref{sec:functional-extensions}.

For order-three labels the residual
central character is odd. It kills
the entire derived two-center and
descends to the adjoint $D_4$ or
rank-one factor. The all-character
extension theorem on a connected-center
regular embedding, followed by quotient
of its entire central torus, pulls back
to the actual algebraic automorphism
ambient. Tensor by the complementary
torus character, whose correction is
on the literal Tits group. This avoids
an arbitrary action on the regular
source center. The active principal
factor and the entire residual defect-zero
$\phi_{21}$ or $\phi_{321}$ factor
give the full global support. Their
centralizer Sylow rank equals the
central torus rank, so every five-element
is conjugate into that torus. Minimal
Harish--Chandra theory, block Jordan
support and Lemma~\ref{lem:central-twist}
give membership and exhaustion.

\subsection{All four-split colors}
For $q\equiv\pm2\pmod5$ the four-split
manifest is
\begin{center}\small
\begin{longtable}{rllc}
\toprule
rows& support/colors& actual extension&$v_5|D|$\\
\midrule
25&$D_8$, toral&toral&$4a$\\
26&four $D_4$ four-cusps&unipotent $D_4$&$2a$\\
27&four ambient cusps&identity&0\\
28,29&four $A_1^4$ colors in each row&odd-center adjoint&$2a$\\
30&thirty-two ambient cusps&identity&0\\
31&$D_5A_3$, rational $A_1(q^2)$&$\Spin_{13}$ functional&$3a$\\
32&derived matching $A_3,\phi_{22}$&adjoint source&$2a$\\
33&nonderived opposite $A_3,\phi_{22}$&$\Spin_{11}$ functional&$2a$\\
34&${}^2D_6$, $\phi_{22}\otimes\phi_{22}$&cyclic&$a$\\
35&four ambient cusps&identity&0\\
36&$A_7A_1$, both $A_1$ labels $1,\phi_{11}$&regular $F_4$ and AC&$2a$\\
37&two ${}^2D_6$ colors&cyclic&$a$\\
38&eight ambient cusps&identity&0\\
39&$A_8$, rational $A_1(q^2)^2$&alternating $\Sp_8$&$2a$\\
40&three ${}^2D_6$ colors&cyclic&$a$\\
41&four ambient cusps&identity&0\\
42&$E_6A_2$, three $A_2$ labels&two-$A_2$ source&$2a$\\
43&three ${}^2D_6$ colors&cyclic&$a$\\
44&thirty ambient cusps&identity&0\\
\bottomrule
\end{longtable}
\end{center}
For rows $28,29$, the full complementary
four-torus is $C_{q^2+1}^2$, whose entire
two-part is the shared $Z(\Spin_8)=C_2^2$.
The semisimple index of the $A_1^4$
centralizer has two-valuation two. The
component $V_4$ fixes the trivial
unipotent label and is rational of
order four. The restriction formula
in \cite{Sp25} gives four odd-degree
Spin constituents, which kill the
full center. Central-character
constancy then shows every color
in this local series, and every
five-twist, has that center-killing
property. Equivalently the unique
matching root class lies in the
derived dual subgroup. Its actual
graph/field extension is thus the
adjoint pullback followed by the
four-torus correction.

The distinction between rows $32,33$
is not inferred from the local $A_3$
type alone. For $q\equiv1\pmod4$
the ambient form is $D_5A_3$: the
three derived classes have local
split $A_3$, while the six nonderived
classes have local ${}^2A_3$. For
$q\equiv3\pmod4$ the entire ambient
form is ${}^2D_5{}^2A_3$ and the
local forms are reversed. This is
the restriction of the actual
Frobenius matrix to both full
centralizer components. In the
derived case the local $A_3$ is
the entire external component;
five-elements centralizing it lie
in the complementary $D_5$ Sylow
four-torus. In the nonderived case
the remaining active group is
$A_1(q^2)\times A_3^\epsilon(q)$,
again with full Sylow rank two.

For row $33$ the wavefront calculation
and $\Spin_{11}$ geometry of
Section~\ref{sec:functional-extensions}
give the full overlap
$K=(\Spin_3T_C)^F$. The exact
normalizer sequence is
\[
 1\longrightarrow\Spin_3\longrightarrow
 N_{\Spin_{11}}(T_C)\longrightarrow
 N_{O_8^+}(\overline T)\longrightarrow1.
\]
The determinant on the eight-space
is balanced on the three-space;
the right side is the full orthogonal
normalizer. The kernel is connected,
so Lang retains every rational
torus coset. A linear character
of $K$ kills $\SL_2(q)$ for
$q>3$ by perfectness. At $q=3$
its rational diagonal coset inverts
the $C_3$ abelianization, with the
same conclusion. Thus the full
overlap descends to the full
orthogonal torus, and
\eqref{eq:orthogonal-four-wreath}
extends it. This establishes the
genuine even-color source, rather
than assuming it descends to an
adjoint group.

Row $31$ is a regular connected-center
character with toral dual centralizer.
Its ordinary GG multiplicity is one.
The $\Spin_{13}$ torus source treats
every faithful center value. Row $36$
uses the regular $D_4$ Albert source
and Lemma~\ref{lem:ac-extension} for
its semisimple partner. Their common
extension on each regular cover is
fixed by its two restrictions, so
no independent AC phase is introduced.
The two-$A_1$ and two-$A_2$ sources
in the last noncyclic rows retain
all partial-AC bits and actual
component fields. Every relative
group in this table is five-prime;
Lemma~\ref{lem:generic-valuation}
therefore makes every displayed
label height zero. Normal abelian
defect and its canonical centralizer
block give the actual correspondent
by Fong--Reynolds induction.

\subsection{The additional order-six classes}
The isolated order-six classes added in
\cite[Theorem 6.5 and Tables 5, 6]{KM25}
have centralizer $A_5A_2A_1$ in
its prescribed rational form. They
must be added to the earlier census:
\[
\begin{array}{c|c|c|c}
\text{new row}&\text{support}&W&v_5|D|\\\hline
5.1&\text{toral}&W(A_5A_2A_1)&8a+1\\
5.2&A_1^3&W(C_3)\times C_2^2&5a\\
5.3&D_4,{}^2A_2,\phi_{21}&W(C_3)\times C_2&4a\\
5.4&D_6,{}^2A_5,\phi_{321}&C_2^2&2a\\
5.5&E_7,\phi_{321}\otimes\phi_{21}&C_2&a\\
6.6&\text{six }\Phi_4{}^2D_6\text{ colors}&\text{prime-to-five}&a\\
6.7&\text{eighteen ambient cusps}&1&0.
\end{array}
\]
Row $5.1$ has $q\equiv1\pmod{30}$
and its $d=2$ form has $q\equiv29$.
Rows $5.2$--$5.5$ have $q\equiv11$
and their $d=2$ forms have
$q\equiv19\pmod{30}$. The last
two rows are the four-split residues
$7,13,17,23\pmod{30}$.

Row $5.2$ uses the $F_4\times\SL_2$
functional with the entire even
overlap color. Row $5.3$ is the
subregular pencil with its genuine
prime-field $S_3$ complement.
The active support is principal
$A_5$ times the whole defect-zero
$A_2$ cusp. A size-three core cannot
fill the six-space with an even
paired remainder; hence no additional
whole-factor support occurs in this
block. Row $5.4$ has a full
six-dimensional core, with five-elements
trivial on it. Its two commuting
external $A_1$ reflections centralize
the residual source and supply all
four relative operators. Their
cyclic torus normalizers extend the
entire central character, including
the order-six even color. These
constructions work at every field
degree; no odd-field torsor is used.

\begin{corollary}\label{cor:qi-five}
With \ref{mem:input-toral} wherever no separate toral block identification is given, every quasi-isolated five-block of
$E_8(q)$ has an actual-normalizer
iAM correspondence.
\end{corollary}
\begin{proof}
The displayed unipotent census,
\cite[Sections 6.3, 6.4]{KM13},
and the additional order-six tables
of \cite{KM25} exhaust the parameters.
For every noncyclic row the complete
Sylow torus in the smaller classical
centralizer yields all labels in
\eqref{eq:abelian-cusp-labels}.
The individual same-derived block
theorem and full-star averaging
give membership, followed by degree
exhaustion. The actual extensions
above identify the local Clifford
block and its full normalizer.
The cyclic-outer criterion then
gives all block-triple witnesses.
At $p=2$ the order-two/four rows
are absent, and at $p=3$ the
order-three/six rows are absent.
The occurring order-three rows
at $q=2$ and all identity rows
use the all-parameter statements
above and \cite[Proposition 6.11]{KM13}.
\end{proof}

\section{The remaining cyclotomic indices and good-prime blocks}
\label{sec:higher}
In this section a good prime means a prime at least five in types
$E_6,E_7$, and a prime at least seven in type $E_8$.
The prime five in $E_8$ was treated in the preceding section.
The notation $W(X)$ always means a Weyl group of Cartan type $X$;
an integer in a relative-group column means its order, not its
number of irreducible characters. This distinction matters in
the order-six centralizers of $E_7$.

\subsection{A source transfer at the indices one and two}
\begin{proposition}\label{prop:one-two-source}
Let $G$ have type $E_6,{}^2E_6$, or $E_7$, with $q>2$,
and let $\ell$ be good and nondefining. Assume \ref{mem:input-diagonal}
when the effective diagonal index is prime and \ref{mem:input-toral}
for toral labels not covered by a block theorem. Every toral
quasi-isolated block at $d=1,2$ has an actual-normalizer
height-zero correspondence satisfying all the regular-cover
conditions of Proposition~\ref{prop:prime-diagonal}.
For $E_7$ in characteristic two the same assertion holds,
including its nonfull toral seven-blocks.
\end{proposition}
\begin{proof}
Use the \emph{same} extension map $\Lambda$ of the finite torus
in the global Harish--Chandra parametrization and in the local
Clifford parametrization. At $d=1$ the torus is contained in an
actual $F$-stable Borel. For $d=1$ one has $\ell\mid q-1$ and $\ell\ge5$.
The torus is a split Levi in the sense of ordinary Harish--Chandra
induction, and the regular embedding has connected center. For the
torus $\ell'$-color, \cite[Proposition~2.1 and Corollaries~2.12,
2.13]{CSF21} identify the induction block and give the bijection on
height-zero characters. In types $E_6,E_7$ here the effective diagonal
index is prime to $\ell$; a central scalar extension does not change
height, and passage across the remaining $\ell'$-index preserves it.
The cited height-zero statement does not supply a choice of compatible
external stabilizers for the restrictions.

At $d=2$ and full defect, for the $\mathcal M_N$ labels of the connected-center regular group, use the block theorem \cite[Theorem 7.1]{CS13}; its input extension
map is exactly $\Lambda$. The genuine field/graph inertia
operators and regular quotient twists are supplied by
\cite[Definition 2.2, Theorem 4.3, Section 6]{CS19}.

For clarity, the nonfull $d=2$ branch does not belong to the
$\ell'$-degree McKay domain of that connected-center theorem.
The only possible extra Weyl factor is a single five in
maximally split ${}^2E_6$, or a single five or seven in $E_7$.
Nonfullness forces $|(W_s)_\ell|=1$, so the defect is the
abelian toral group $A$. Every regular dual centralizer $C_s$
has that same toral Sylow group. For $t\in A^*$ the minimal
two-split torus remains Sylow in $C_s(t)$. Its unipotent
prime-to-$\ell$ characters are precisely the minimal series
by \cite[Corollary 6.6]{Malle07};
\cite[Proposition 4.3]{KM25} places these characters in the
individual semisimple block. The complete star and
Lemma~\ref{lem:central-twist} put all its central twists in
that same block. The degree formula gives
\[
 \chi(1)_\ell=[G:C_s]_\ell,
 \qquad\psi(1)_\ell=[\N_G(A):I]_\ell.
\]
These are the required positive height-zero valuations.
Replacing these sets by ambient McKay sets would be incorrect.

The toral base is characteristic in every defect group.
For $E_6$ its full rank-six five-action is a five-cycle on
the index-two $A_5+A_1$ lattice, with fixed rank two. An
abelian group outside $A=C_m^6$ has order at most $5m^2<m^6$.
The folded rank-four lattice has root contents $1,2,3$, all
prime to $\ell\ge5$, and its faithful $W(F_4)$ action has no
five-part. For $E_7$, the five- and seven-actions have fixed
ranks three and one, respectively; the inequalities are
$5m^3<m^7$ and $7m<m^7$. The torsion-free congruence lemma
also removes every disconnected toral-centralizer component.
Thus $\N_G(D)\le\N_G(A)$ and the toral first map descends
to the actual normalizer by the finite section argument.

All regular central-$\ell$ colors remain in the full
above-cover family. The actual regular quotient has order
$q-\tau$, $\tau=1,-1$ for the split and twisted $E_6$ forms;
its effective diagonal part has order one or three. For
$E_7$ it has order one or two. The source extension changes
by exactly the quotient-linear twist, but the base character stabilizers must also be identified. Under
\ref{mem:input-diagonal}, the common-extension lemma and Proposition~\ref{prop:prime-diagonal} apply to every
intermediate group. In even $E_7$ the only nonfull branch is
$q=2^{6k}$, $\ell=7$, $C_s=A_5A_2$; the ambient valuation
is one greater than that of $C_s$. Its same toral construction
has height-zero degree valuation one. All other even full
branches have original iAM at Sylow defect by \cite[Corollary 7.3]{CS13}.
The regular embedding is $G\times Z$, so tensoring by every
central character supplies the complete strong regular family.
\end{proof}

\subsection{The non-toral one/two-split supports of $E_6$}
The following table lists all noncyclic non-toral supports;
it prints individual multiplicities. In the table $r$ is the
cyclotomic rank of the defect center. The split forms are
displayed; the actual unitary forms exchange $d=1,2$ and
$\Phi_1,\Phi_2$, and preserve the finite $A_2(q^2)$ factor.
The order-three parameters do not occur in defining
characteristic three.
\begin{center}\small
\begin{longtable}{cllrrl}
\toprule
$d$&$C_s^F$&derived support in $L$&colors&$r$&relative group\\
\midrule
1&$A_2(q^3).3$&$A_2^2$&3&2&$W(A_2)$\\
1&$\Phi_1^2D_4.3$&$D_4[1]$&1&2&$C_3$\\
1&$\Phi_1\Phi_2{}^2D_4$&$A_1^2$&1&4&$W(B_3)$\\
1&$\Phi_3{}^3D_4.3$&$A_2^2$&3&2&$W(G_2)$\\
1&$A_2(q^2){}^2A_2$&$A_1^3$&1&3&$W(A_2)\times W(A_1)$\\
1&same&$D_4$, dual ${}^2A_2[\phi_{21}]$&1&2&$W(A_2)$\\
2&$A_2^3.3$&$A_1$&1&3&$C_2\wr C_3$\\
2&same&$A_3[\phi_{21}]$&1&2&$C_2^2$\\
2&$\Phi_3{}^3D_4.3$&$A_2(q^2)$&3&2&$W(G_2)$\\
\bottomrule
\end{longtable}
\end{center}
This is the good-prime canonical-pair census, not the
bad-three block merger. It follows from
\cite[Table 3]{KM13}, the individual-block Jordan theorem
\cite{KM25}, and the generic block list \cite{BMM93}.
The additional $A_5$ support $\phi_{321}$ and the
$\Phi_2A_2(q^2)A_1$ supports have cyclic defect, retaining
all three component colors. The whole-group cusps have zero
defect: the triality cusps give six component colors and the
$A_2$ supports three. In taking Ennola, the third whole-group
label need not remain an \emph{ordinary} cuspidal character.

\begin{proposition}\label{prop:e6-higher-cusps}
Assume \ref{mem:input-diagonal} and \ref{mem:input-toral} at the steps where they are used. Every block in the preceding table has the complete
actual-normalizer correspondence at every good prime,
with all regular colors and all field degrees.
\end{proposition}
\begin{proof}
The $A_2^2$ functional source has full stabilizer $G_2$
together with the actual global $\mu_3$, not merely its
identity component. The opposite torus in this $G_2$ swaps
the two pinned residual $A_2$ factors without applying
their diagrams. The outer $E_6$ diagram applies swap and
both diagrams. Hence the four rational sources are
$A_2(q)^2$, $A_2(q^2)$, $A_2(q^2)$, and ${}^2A_2(q)^2$,
in the order split-one, split-two, twisted-one, twisted-two.
The full center overlap and three component colors are
retained by the multiplicity-one correction. The component
three moves the three cuspidal colors freely; normal
covering-block Clifford theory gives exactly one constituent
in each individual block. Thus no arbitrary choice of a
nonuniform standard Jordan color is needed.

For $A_1^2,A_1^3$, the whole residual degree-three source
kills its derived centers. It is realized through the
actual adjoint rank-one factors. The unordered cubic
parameter $\{\xi,\xi^{-1}\}$ is fixed by each root field;
cyclic Clifford theory provides a genuine field extension
with its true power, and tensor permutation operators
give the full actual normalizer action. The complementary
torus extension corrects the entire rational overlap.
These standard groups are centerless in the stated sign;
the split field degree is odd and the twisted graph-field
quotient cyclic. The cyclic-outer criterion applies after
the actual-normalizer map is constructed.

For the noncentral $D_4/\phi_{21}$ support, its order-three
dual parameter lies in the derived dual subgroup. Therefore
its entire central character, not just its restriction to
the derived center, is trivial. The all-character adjoint
extension theorem \cite[Theorem 3.21]{Sp25} quotients its
entire connected-center scalar torus and pulls back the
actual $D_4$ automorphism action. Tensor that one genuine
module with the full rational torus module; every odd
central twist is extended by the common toral source.
This treats all Lang cosets without an assumption about an
arbitrary action on a regular source's center.

For $A_3/\phi_{21}$ the actual source is the subregular
partition $31$. Its full overlap has rank four and is
connected. The multiplicity-one assertion is valid in
every defining characteristic by \cite[Corollary 15.7]{Taylor16}.
Here the functional stabilizer is
$S=(\SL_3\times\SL_3)\langle b\rangle$ from the principal
$A_2$ grading on $\alpha_1,\alpha_3$, inside the
retained $A_3$ on $\alpha_1,\alpha_3,\alpha_4$, with
$b(g_1,g_2)b^{-1}=(g_2^{-t},g_1^{-t})$ and $b^2=1$.
Choose $r_i=-P_{(12)}$ in the $i$th factor. These
symmetric determinant-one matrices have order two,
$br_1b^{-1}=r_2$, and $v=r_1r_2$ fixes the retained
$A_3$ roots pointwise. The split rational source is
\[
 L^F=\Phi_1\Phi_2^2 A_3(q),\qquad
 T_K^F=\Phi_1^2\Phi_2^2,\qquad F=\ad(v)F_q.
\]
Thus the full functional overlap $T_K$ has rank four,
whereas the Levi center has rank three. The twisted
source uses $v\sigma$, where $\sigma$ is the positive
outer involution acting by inverse transpose on both
factors and commuting with $b$. The complete rational
functional normalizer has the literal presentation
\[
 \N_{S^F}(T_K)=T_K^F V,\qquad
 V=\langle r_1,r_2,b\rangle\cong C_2\wr S_2,
 \qquad V\cap T_K=1.
\]
Its generators are prime-field fixed, and $v$ is central
in $V$. For every entire overlap character $\alpha$, the
formula $\Lambda(\alpha)(tu)=\alpha(t)$, $u\in V_\alpha$,
is a genuine linear inertia extension. Torus conjugation
preserves it because $u$ fixes $\alpha$; the other
normalizer operators literally permute these representatives.
The same formula on $\langle V,\sigma\rangle_\alpha$
retains graph equivariance. It is therefore invariant
under every actual compensated field fixing $\alpha$,
and the cyclic correction retains the true $v$ or
$v\sigma$ power. Correcting this full rank-four overlap
in the multiplicity-one module gives the source extension,
also after the connected regular enlargement and every
quotient-linear twist. The chosen character's relative
inertia is $C_2^2$, a subgroup of this full order-eight
functional quotient. The regular
component three cannot fix any of its two active-factor
labels, and every regular restriction is irreducible.
The local diagonal defect has both cube and square one,
hence is trivial. Common extensions are therefore unique
on the whole cover inertia.

The remaining rank-one source uses the connected image
\[
 S'=\ker\bigl((A,u)\mapsto\det(A)u^{-2}\bigr)
       \le\GL_6\times\Gm.
\]
The prequotient $\mu_3$ is retained; it is not described
as a connected kernel. Its torus map is the same actual
type-$A$ map. The full diagonal generator has effective
order six; its third power is the extra involution. The
complementary $A_5$ torus has three negative two-cycles
and order $\Phi_1^2\Phi_2^3$. This is the actual Sylow
two-torus centralizer to which the all-character map
\cite[Proposition 5.9]{CS13A} applies. The product of
the three transposition lifts and the literal
$v\widehat F$ kernel are retained throughout. The
source phase $\kappa$ has order three, so that extra
involution fixes every standard Clifford label. Thus the
full and partial diagonal-three orbits agree, including
all central colors. The actual root quotient has orders
$48,24$ and kernel eight; its three fibers of size eight
are the literal component-three rotation.

We spell out membership and exhaustion, common to these
cases. Each active classical factor has a full Sylow
$\Phi_d$ torus; every whole $A_2$ core carries its entire
defect-zero $\phi_{21}$ support. Jordan decomposition,
minimal-series exhaustion and the individual-block theorem
give the positive-degree labels in precisely that block.
The full star and averaging then include every central
twist. The relative groups in the table are $\ell'$;
the local Clifford formula has the same index valuation
and hence the same height-zero labels. Normal
defect-zero-kernel reduction gives its actual Brauer
block. The connected odd-$st$ centralizer and its connected
dual preimage fix every regular cover. The correspondence
\eqref{eq:chosen-source-correspondence} uses the constructed
extension on the whole standard inertia. A replacement
by another genuine source extension is transported before
restriction to a moving inertia by
Lemma~\ref{lem:common-extension}.
Consequently the diagonal phase, both possible Clifford
lengths and every quotient twist match. Under \ref{mem:input-diagonal}, the prime-three
criterion supplies all intermediate block equations.
\end{proof}

\subsection{The one/two-split supports of $E_7$}
The noncyclic non-toral numbered supports are those in
the $E_7$ table of Section~\ref{sec:bad-three}, together with
the second support $D_4/\phi_{21}$ in its order-three
centralizer. At good primes every relative group in that
table is $\ell'$ and every defect is its displayed toral
base. The pure $D_4$ rows have ranks three, three, three;
the special $A_1^3$ rows have rank four and retain both
individual colors; the rank-one rows have ranks five,
six and five, and the $D_4A_1$ row rank two. Their local
source proofs are prime-free. At higher primes the
triality defect in the pure $D_4$ row no longer occurs.

\begin{proposition}\label{prop:e7-one-two-cusps}
Assume \ref{mem:input-diagonal} and \ref{mem:input-toral} at the steps where they are used. All these supports have strong correspondences on every
regular covering fiber. This includes odd defining
characteristic three and every field degree.
\end{proposition}
\begin{proof}
For $D_4$, tensor the defect-zero residual module with
the full typed $\GL_2^3/Q$ source. Its connected quotient
retains all rational diagonals and its commuting
selftwist operators give the local field transversals.
Same-derived block Jordan support transports the individual
block; its only theta ambiguity consists of the two
theta twins, not every ordinary ${}^2E_6$ cusp.
For the noncentral order-three source use the genuine
adjoint module from Proposition~\ref{prop:e6-higher-cusps},
with the whole residual ${}^2A_2$ defect-zero core. Its
complementary center has rank three, so the table's $C_3$
is Cartan type $C_3$, giving $W(B_3)$ of order 48.

For the special three-$A_1$ source the all-ring Albert
identity stabilizer applies in characteristic three as
well. Unit cubic norm gives $\mu_6$; the shared $\mu_3$
is absorbed scheme-theoretically, including its
nonreduced part, and the remaining global $\mu_2$ is
retained. No division by three or centralizing only the
Lie derivative of the cocharacter is involved. The
quadratic GG selftwist commutes with the functional
correction and proves the two internal pairs distinct.
Normal-block Clifford theory therefore makes every
cover quadratic point-fixed, with one constituent in
each individual block. The relative labels include
the ordinary ${}^2E_6$ cusps when present. Each of three
ordinary cusps has two component extensions, giving
six whole-group defect-zero companions. In the actual
$d=2$ form the third Ennola label is a nonordinary
$d$-cuspidal label, rather than an ordinary $E_6[1]$.

For one or two $A_1$ factors, the induced GG function
action is balanced on the overlap: $(k^{-1},k)$ acts
by $\nu(k)^{-1}\nu(k)=1$. The same conjugation
operator identifies the nonlinear source Clifford
phase with the toral phase. Restriction of regular
central-color GG functions along
$\wt L=L Z(\wt L)$ intertwines these same operators.
Their entire-color uniqueness in $\GL_2$ or $\GU_2$
and their source-normalized field action therefore
give all-field local transversals. The effective
E7 diagonal embeds as the diagonal subgroup in the
two full regular stabilizer diagonals; neither finite
image is replaced by a simply connected rational image.
For the $D_4A_1$ source use the distinguished full
rank-one factor and full permutations of the other
two toral factors. Every $V_4$ overlap relation is
retained, and kills the individual remaining Tits
squares. The finite typed-wreath proof is valid at
all field degrees.

Finally the actual isotypic Jordan restriction
\cite[Section 1.3.7]{Eng13} uses the same root
representatives as the source map. Define the map by
\eqref{eq:chosen-source-correspondence}, using the
independently chosen unipotent minimal-series labels
and the constructed whole-standard-inertia extension.
If that extension is changed by $\beta$, transport
its restriction to every moving cover inertia.
This source change is component-invariant and
preserves relative degrees and heights. The
isotypic restriction and actual commutator prove
equal length-one/two Clifford fibers and the same
diagonal $\kappa$, rather than inferring these from
ordinary uniform injectivity alone. With the additional external-stabilizer and inertia-block data in
\ref{mem:input-diagonal}, Proposition~\ref{prop:prime-diagonal} gives every
intermediate witness and actual $\N_G(A)$.
\end{proof}

\paragraph{The additional order-six rational classes.}
They cannot be omitted by treating a printed table as
an exhaustive list. The four actual connected centralizers,
with their component and their noncyclic supports, are
\begin{center}\small
\begin{tabular}{clll}
\toprule
$d=1$, $q\bmod6$&$C_s^{\circ F}$&support&relative order\\
\midrule
1&$\Phi_1 A_2^3$&toral, rank 7&432\\
1&$\Phi_2 A_2(q^2)A_2(q)$&special $A_1^3$, rank 4, two colors&36\\
5&$\Phi_2{}^2A_2^3$&$A_1^4$, rank 3&16\\
5&same&one whole core, $D_4A_1$, rank 2&8 or 4\\
5&$\Phi_1 A_2(q^2){}^2A_2(q)$&nonspecial $A_1^3$, rank 4&24\\
5&same&whole external core, $D_4$, rank 3&12\\
\bottomrule
\end{tabular}
\end{center}
For $d=2$ exchange the residues and the actual unitary
forms. The full pointwise Levi kernel, not just its
connected Weyl subgroup, is divided out. Thus the
fixed two-core supports have a retained local
component two and cyclic relative order two, not
the connected-quotient order four. The two whole-group
component extensions are distinct defect-zero labels.
Every adjoint phase in this orbit lifts to order twelve
in the simply connected group. Its sixth power is the
global involution, and its rational obstruction is
the literal class $C^{-1}(qa-I)x/6$, alternating with
$q\bmod12$.

For the special source the $d=1$ component is $w_{0,R}$
on the residual derived group. Lang inside $R$ transports
it to the split pinning; its prime-field Tits lift gives
the transported field corrections in $R^F$, which remain
in $L$ in the GG adjustment. For $d=2$ it is literal
complementary opposition. For the nonspecial source
the full functional stabilizer is $\Sp_6\times\SL_2$;
the actual global center is the symplectic involution,
so the regular stabilizer is $\GSp_6\times\SL_2$.
For the four-$A_1$ source it is instead
$\Sp_6\times Z(G)$, with two distinct involutions.
The entire standard source has a genuine extension
on its corrected field inertia; this makes its
relative phase zero even at even field degree.

For the mixed $D_4$ support the cube of the actual
dual parameter is central in the \emph{full} dual
Levi. Its rational central lift gives an even linear
color $\xi$. The same genuine adjoint $D_4/\phi_{21}$
module tensors every intermediate quotient-wreath
module. Gallagher equivalence then transfers every
rational Lang color, field power and diagonal phase.
The $D_4A_1$ one-core source has degree
$q(q-\epsilon)^4(q^2+1)^2(q^3-\epsilon)$, hence
$a$-value one and first nonzero coefficient a unit.
It is AC selfdual and has wavefront dimension 24:
$(5,3)$ in $D_4$ plus regular $A_1$. Its complete
functional component and its corrected Tits powers
give one standard all-field extension; common
extensions handle every moving regular color.
The smaller classical principal support and the
entire whole-$A_2$ cusp are then exactly the
height-zero global support. Two-core proper supports
have full cyclic defect; no distinct-block separation
is needed to use their cyclic theorem.

\subsection{The one/two-split supports of $E_8$}
Put $\epsilon=(-1)^{d-1}$, $m=(q-\epsilon)_\ell$,
$a=v_\ell(m)$ and $g=8a+\mathbf1_{\ell=7}$.
The matching toral centralizers are $D_8,E_7A_1,A_8$,
$E_6A_2,D_5A_3,A_7A_1,A_4^2$ and the restored
order-six $A_5A_2A_1$. At seven those whose Weyl
group contains seven have full ambient defect;
the others have rank-eight toral defect $m^8$
and height-zero degree valuation one. Their
positive-degree map uses the same torus source
and individual principal block in $C_s(t)$;
it is not supplied by an ambient ordinary
McKay set. At larger primes all matching
toral blocks have full defect.

The complete proper noncyclic manifest is as
follows. Matching and opposite mean respectively
$q=\epsilon$ and $q=-\epsilon$ modulo the
parameter order. Oppositions outer on $A_3,A_5,E_6$
give their actual unitary forms; $D_4,D_6,E_7$
have inner opposition. A nonreal order-five
form is ${}^2A_4(q^2)$ in either sign.
\begin{center}\small
\begin{longtable}{llrl}
\toprule
parameter/centralizer&proper support&$r$&colors\\
\midrule
2, $D_8$&$D_4$ cusp&4&1\\
2, $E_7A_1$&$D_4$ cusp; $E_6$ cusps&4;2&1;2\\
3, matching $E_6A_2$&$D_4$ cusp; $E_6$ cusps&4;2&1;2\\
3, opposite $A_8$&$A_1^4$; $D_4A_1[\phi_{21}]$&4;3&1;1\\
3, opposite $E_6A_2$&$A_1^3$; $D_4[\phi_{21}]$; $D_6[\phi_{321}]$&5;4;2&1 each\\
4, matching $D_5A_3$&$D_4$ cusp&4&1\\
4, opposite $D_5A_3$&$A_1^2$&6&1\\
4, opposite $A_7A_1$&$A_1^3$; $D_6[\phi_{321}]$&5;2&1 each\\
5, opposite $A_4^2$&$A_1^4$; mixed $D_4A_1$; $D_6$&4;3;2&1;2;1\\
5, nonreal ${}^2A_4(q^2)$&$A_3^\epsilon(q)^2$&2&1\\
6, opposite $A_5A_2A_1$&$A_1^3$; $D_4[\phi_{21}]$; $D_6[\phi_{321}]$&5;4;2&1 each\\
\bottomrule
\end{longtable}
\end{center}
The involution entries require odd $q$ and the
order-three/six entries require their actual
nondefining rational parameter. These are
individual good-prime pairs, not the horizontal
bad-prime mergers of the old tables.

For each central-linear cusp let
$\lambda_j=\theta_s\alpha_j$. To extend even
$\theta_s$, choose the CS13 extension on the
full minimal torus and compare it on $N_L(T)$
with the whole-Levi character $\theta_s$.
Their ratio is one or the Weyl determinant
on $W(D_4)$ or $W(E_6)$. That determinant
extends to the entire root automorphism
group. Correct by it and glue on the
\emph{exact} overlap $N_L(T)$; the correction
is fixed by all adapted graph/field projections.
For every odd toral twist use its primary
linear extension and tensor the fixed
unipotent source extension of Sp25.
The noncentral $D_4$ source instead uses
the actual adjoint every-character module,
not that unipotent theorem. The opposite
$A_1$ sources and their whole cores use
the functional overlap constructions of
Section~\ref{sec:functional-extensions}.
The $D_6$ source has a full six-dimensional
$\phi_{321}$ core; its commuting rank-one
normalizers supply its entire relative
$C_2^2$ and extend its whole central color.

Block Jordan support forces $t$ to centralize
the specified derived cusp. Its complementary
group has a full abelian toral Sylow of
rank $r$; Sylow conjugacy therefore places
all support tuples in $D^*$. Their fusion
is exactly the actual relative group $H$.
The complete labels are
\[
              \coprod_{t\in D^*/H}\Irr(H_t),
 \quad\chi(1)_\ell=\ell^{g-ra}.
\]
The local defect-zero-kernel and full inertia
construction gives the same labels, with
that same height-zero index. No generic
degree is equated to a local ordinary
degree. The entire canonical pair selects
its Brauer block by Fong--Reynolds before
the centerless cyclic-outer criterion.

The E6 theta fibers require a separate
argument. In their two-split twin union,
complex conjugation exchanges the cusps;
opposition sends the inverse semisimple
class back by a derived diagram fixing
each individual cusp. It exchanges the
two actual block idempotents, so their
counts are equal. On the rank-two center,
nonidentity rotation determinants in
$W(G_2)$ are $1,3,4$, units at these
primes. Every nonzero-vector stabilizer
is trivial or $C_2$; at zero both relative
cuspal groups and their normalizers fix
each character. Field stabilizers thus
point-fix the entire ambiguity fiber.
Choose individual block bijections on
one semisimple field orbit and transport.
This proves field-equivariance separately
on both colors without a general theorem
that all exceptional Jordan inductions
commute simultaneously.

The decorated exhaustion is explicit.
Opposite $A_8$ has dimension-nine two-cores
$1$ and $21$; size six has wrong parity,
size ten exceeds nine. Opposite $E_6A_2$
has the three listed noncyclic supports,
three cyclic E7 supports from its three
actual cusps, one cyclic $\phi_{321}\phi_{21}$
support, and three whole-group zero-defect
cusps. Matching $E_6A_2$ has exactly toral,
D4 and both E6 cusp colors. The opposite
order-five product has both ordered mixed
cores, hence two different blocks; its
nonreal factor's other core is cyclic.
The order-six cores are empty/$321$ in
dimension six and $1/21$ in dimension
three; the remaining mixed pair has
rank-one E7 and cyclic defect. The
unipotent parameter has toral principal,
one $\Phi_d^4D_4$ cusp, two
$\Phi_d^2E_6^\epsilon$ cusps, two cyclic
$\Phi_dE_7$ cusps and individual whole
zero-defect cusps. This is the exhaustive
generic list of \cite[Theorem 3.10,
Table 1 and its preceding paragraph]{BMM93},
combined with the good-prime canonical
pair/block bijection. Every seven term
in a primal E7 cyclic source degree
is retained; the formula $(8-r)a$ is
not used there without that extra term.

\subsection{Indices three and six}
At $d=3,6$ the E6 cyclotomic rank is at most three
and the E7 rank three. Minimal full toral supports
use the aligned CS19 extension map in CS13's
connected-center block theorem. For E7 the remaining
noncyclic supports, each retaining both displayed
bits or colors, are
\begin{center}\small
\begin{tabular}{llll}
\toprule
$C_s^F$ at $d=3$&$L^F$&colors&$(|W|,|W_0|)$\\
\midrule
$A_7.2$&$\Phi_1\Phi_3^2 A_2$&two $A_1$ bits&$(36,18)$\\
$\Phi_2{}^2E_6.2$&$\Phi_3^2 A_1(q^3)$&two&$(9,9)$\\
$A_3^2A_1.2$, $q=1\bmod4$&$\Phi_1\Phi_3^2 A_2$&two bits&$(18,9)$\\
$D_6A_1$&$\Phi_1\Phi_3^2 A_2$&two bits&$(18,18)$\\
$\Phi_2 A_2(q^2)A_2(q).2$, $q=1\bmod6$
 &$\Phi_3^2 A_1(q^3)$&two&$(9,9)$\\
\bottomrule
\end{tabular}
\end{center}
The actual six-split forms are respectively unitary
$A_7$, split $E_6$, unitary $A_3$ at $q=3\bmod4$,
the corresponding $D_6A_1$ form, and
$\Phi_1A_2(q^2){}^2A_2(q).2$ at $q=5\bmod6$.
The $A_2$ local centralizer contains the entire
external $A_1$ omitted in a printed rank cell.
The actual standard order 18 in the $A_3^2A_1$ row
is not replaced by its printed regular-kernel order 9.

Here is the explicit source mechanism. The principal
$A_2$ functional stabilizer is $\SL_6$ with a graph
component whose lift $\sigma$ has
$\sigma^2=z=-I_6$. Its full cyclic torus complement
has order 72, kernel $\langle z\rangle$; both central
signs extend, taking the paired generators to $i$
for the faithful sign. The resulting extension
formula retains $v\widehat F$ or $v\sigma\widehat F$
and is equivariant under every compensated field.
The regular bit has a whole-field extension by GG,
and AC supplies the other bit's genuine existence.
Choose one extension on each standard orbit, and
glue uniquely to all regular covers. Connected
$C(st)$ is proved by its fundamental two-group and
odd order of $t$, not from connected $C(s)$ alone.
The connected dual preimage and its finite-torsion
commutator show that the regular lift is fixed.
Consequently the common extension changes every
cover by precisely its quotient-linear twist.
For this nonminimal primal $A_2$ source, the dual
$K_s=C_{L^*}(st)$ is minimal in the classical
$C_{G^*}(st)$. Hence \cite[Theorem 3.4 and the
following naturality remark]{CS13} applies there
literally. Use that unipotent $I$ and the actual
root isomorphism with the explicit $\SL_6$ source
extension in \eqref{eq:chosen-source-correspondence}.
The isotypic restriction theorem retains the
disconnected component and the computed central
commutator. No general nonminimal exceptional
Harish--Chandra extension-map theorem is assumed.

For the triality rank-one sources use $F_4$ with
the full regular center. The quadratic GG operator
commutes with this correction. This independently
separates both internal pairs; a normal-block orbit
then proves every global and local cover quadratic
point-fixed, including the nonuniform E6 cusp
labels. Effective index two makes its restriction
exactly two, with one character in each individual
block. In the mixed order-six centralizers both
active classical factors have full $\Phi_d$ rank
two; their whole minimal series includes any ordinary
unitary cusp. There is no \emph{additional}
whole-factor $d$-cuspidal support. Degree, full star,
averaging and individual canonical pairs now give
the complete global family. The local normal
defect-zero-kernel calculation gives its Brauer
block. Prime-two descent proves the actual-normalizer
witnesses, not only a numerical equality.

The E8 index-three/six non-toral supports have
two $A_2$ factors or one $A_2$ factor. Their full
functional stabilizers are $G_2^2\rtimes C_2$ and
$E_6\rtimes C_2$, with their entire central
overlap. The complementary torus is saturated.
In the two-factor case its literal complement
is $C_6\wr S_2$ on the octonion models; the
actual field norm $n_z^f$ is retained. Partial
AC is applied only to the residual-component
subset preserved by the actual inertia, giving
all four regular/semisimple bits. All relevant
dual centralizers are classical with cyclotomic
multiplicity exactly two (one plus one in
$D_5A_3,A_4^2$, two in $A_7A_1,D_8$), so this
is their full Sylow torus and their minimal
series. Uniform injectivity identifies the
canonical and equivariant Jordan maps. The
relative groups have orders 18,9,72,36, all
prime to $\ell\ge7$. This proves full-star
membership, height-zero exhaustion and all-field
actual-normalizer correspondence for each bit.

\subsubsection{Individual E8 supports at indices three and six}
The noncyclic E8 census at this index is as follows.
The numbers refer to the $d=3$ part of
\cite[Table 7]{Hollenbach22}; every listed color is
an individual canonical pair.
\begin{center}\small
\begin{tabular}{clllr}
\toprule
row&$C_s^F$&$L^F$&individual labels&$|W|$\\
\midrule
1&$E_7A_1$&$\Phi_3^3 A_2$&$\phi_{11},\phi_2$&1296\\
5&$E_6A_2$&$\Phi_3^4$&$1$&1944\\
6&$E_6A_2$&$\Phi_3^2{}^3D_4$&${}^3D_4[-1]$&9\\
8&${}^2E_6{}^2A_2$&$\Phi_3^2{}^3D_4$&$\phi_{111},\phi_{21},\phi_3$&72\\
10&$D_5A_3$&$\Phi_3^2 A_2^2$&$11\otimes11,2\otimes2$&18\\
11&same&same&$11\otimes2$&9\\
18&$A_4^2$&$\Phi_3^2 A_2^2$&all four $A_1^2$ bits&9\\
21&$A_5A_2A_1$&$\Phi_3^3 A_2$&$\phi_{11},\phi_2$&54\\
25&$A_7A_1$&$\Phi_3^2 A_2^2$&all four bits&18\\
30&$A_8$&$\Phi_3^3 A_2$&$1$&162\\
35&$D_8$&$\Phi_3^2 A_2^2$&$11\otimes11,2\otimes2$&72\\
36&same&same&$11\otimes2$&36\\
\bottomrule
\end{tabular}
\end{center}
Here $11\otimes2$ denotes its actual permutation
orbit when the two factors can be exchanged. In row~10
the printed Levi has insufficient toral rank; the
actual root centralizer is $\Phi_3^2 A_2^2$, as in
row~11. The defective cell is not used to infer a
character count. At $d=6$ the groups have their
actual rational Ennola forms. In particular rows~6
and 8 have respectively the label $\phi_{2,1}$ of
${}^3D_4(q)$ and all three partitions of the split
$A_2$, with $C_{L^*}(s)^F=\Phi_6^2\Phi_3 A_2$.
An unchanged triality label is not assumed.

The entire numbered list partitions by the central
$\Phi_d$ multiplicity $b$ as follows:
\begin{center}\small
\begin{tabular}{cl}
\toprule
$b$&rows of the $d=3$ table\\
\midrule
4&5\\
3&1,21,30\\
2&6,8,10,11,18,25,35,36\\
1&2,3,7,12,13,14,16,19,22,23,26,28,31,33,37\\
0&4,9,15,17,20,24,27,29,32,34,38\\
\bottomrule
\end{tabular}
\end{center}
These disjoint lists contain all thirty-eight numbered
rows. The canonical-pair theorem gives cyclic defect
at $b=1$ and defect zero at $b=0$ individually; a
multi-label cell is not treated as one block.

\begin{proposition}[The triality-Levi families]
\label{prop:higher-triality-global}
Let $G=E_8(q)$ and let $\ell\ge7$ with
$d\in\{3,6\}$. The unipotent triality-Levi block,
row~6, and each of the three row~8 blocks have an
all-field correspondence to their actual defect
normalizers. The assertion includes every actually
occurring such support at $q=2$.
\end{proposition}
\begin{proof}
Put $m=\Phi_d(q)_\ell$. Then $|G|_\ell=m^4$, and
the canonical pair has
\[
 L=\Phi_d^2{}^3D_4(q),\quad D=Z(L)_\ell=C_m^2,
 \quad C_G(D)=L,\quad N_G(D)=N_G(L),\quad
 \lambda(1)_\ell=m^2.
\]
These are the central-defect and maximal-subpair clauses
of \cite[Theorem 2.6 and Propositions 2.3--2.4]{Malle14}.
Proposition~\ref{prop:triality-levi-extension} supplies
the actual all-character extension map on $\lambda$
and every $\lambda\zeta$, including its full field
inertia and the literal field power.

We use the canonical Jordan map fixed in
\cite[Section 2.2]{KM25}. Its conjugation identity and
\cite[Theorem 4.1]{Malle14} give block and field
properties for this same choice. There is no theta-twin
block ambiguity at these indices. In the unipotent and
row~6 families the same-derived-support clause of
\cite[Propositions 3.6(a) and 4.1]{KM25} makes every
Jordan support rationally conjugate to the specified
${}^3D_4$ pair. The exceptional change to a triality
support in Proposition 3.6(b) is confined to prime three.
After this conjugation the supporting $\ell$-element
$t$ centralizes that derived group pointwise.

In the orthogonal $D_4+D_4$ embedding its complementary
group is simply connected $D_4$, with index-four central
glue. The matched Frobenius is triality on the complement.
Its Sylow $\ell$-subgroup has order $m^2$ and lies in
the displayed $\Phi_d^2$ torus; possible components
have order dividing six. Thus every supporting $t$
is conjugate into $D^*$ by complementary rational
elements fixing the derived pair and its cusp. For row~6
the actual complementary finite subgroup contains
$D^*$ and is contained in the full ${}^3D_4(q)$.
Their $\ell$-parts agree, so Sylow conjugacy in that
finite subgroup gives the required conjugator. No
connectedness assumption on this subgroup is needed.
This proves exhaustiveness as well as membership.

Row~8 requires a separate minimal-centralizer argument.
At $d=3$, its centralizer ${}^2E_6{}^2A_2$ has full
$\Phi_3$ rank two, and
$K_s=C_{L^*}(s)^F=\Phi_3^2\Phi_6{}^2A_2$ is its
Sylow-torus centralizer. At $d=6$ use $E_6A_2$ and
$K_s=\Phi_6^2\Phi_3 A_2$. Jordan degrees are
\[
 \chi_{st,\rho}(1)_\ell
       =m^2|C_s^F:C_s(t)^F|_\ell\rho(1)_\ell.
\]
Height zero makes the last two factors one. After
Sylow conjugacy, $t$ centralizes the full Sylow torus
and belongs to $K_s$. Its Sylow subgroup is central,
so $t\in D^*$. The minimal-series theorem
\cite[Corollary 6.6]{Malle07} and the individual
block-Jordan theorem select exactly the prescribed
partition. The three row~8 blocks remain distinct.

For every $t\in D^*$ the unipotent pair in $C_s(t)$
has the same derived source. The unipotent
Harish--Chandra theorem \cite[Theorem 3.4]{Rossi25},
which applies to every connected reductive group and
every unipotent $d$-cuspidal pair, supplies its
unsigned equivariant relative labels and degrees.
The full star is \cite[Theorem 3.2(2)(a)--(c)]{BMM93},
by adjunction with those labels, as explained before
\cite[Theorem 3.8]{Rossi25}. An ambient nonunipotent
Harish--Chandra theorem for $E_8$ is not needed.
Natural duality and \cite[Corollary 3.3]{CS13}
identify its relative group with $W_t$. Fusion of the
whole labelled tuple is actual $W$-fusion. Hence the
complete parameter set and heights are
\[
 \coprod_{t\in D^*/W}\Irr(W_t),\qquad
 \chi_{t,\eta}(1)_\ell
       =\frac{|G|_\ell}{|K_s|_\ell}\alpha(1)_\ell=m^2.
\]
For the unipotent and row~6 cases the denominator and
source parts are $m^4,m^2$; for row~8 they are $m^2,1$.
All $W_t$ have order dividing72 and are $\ell'$.
The same Jordan map, unipotent theorem and relative
duality give equivariance under every adapted field.

Locally write $L=D\times L_0$, with the selected
character of $L_0$ defect zero. In its inertia quotient
the normal $D$ is self-centralizing. The central
idempotent argument of Section~\ref{sec:toral-geometry}
gives one block, and Fong--Reynolds returns its individual
block in the full normalizer. The canonical maximal
pair identifies it with the Brauer correspondent.
The genuine extension map gives the same Clifford
labels. Proposition~\ref{common:cyclic-outer} supplies
all character-triple and intermediate block witnesses.
At $q=2$ there is no Mackey extrapolation: the verified
local extension hypothesis and \cite[Theorem 2.9]{Malle14}
give the individual height-preserving correspondence,
and the outer group is trivial. No prime at least seven
divides $\Phi_6(2)=3$.
\end{proof}

The unipotent exhaustion is explicit as well. The
proper non-toral pairs in \cite[Table 1, cases44--47
and 54--57]{BMM93} are
\[
\begin{array}{c|l|l}
d&L&\text{labels}\\\hline
3&\Phi_3^2{}^3D_4&{}^3D_4[-1]\\
3&\Phi_3 E_6&\phi_{81,6},\phi_{81,10},\phi_{90,8}\\
6&\Phi_6^2{}^3D_4&\phi_{2,1}\\
6&\Phi_6{}^2E_6&\phi_{9,6},\phi'_{9,6},\phi_{6,6}.
\end{array}
\]
The last three in either sign have cyclic defect;
toral pairs have full Sylow defect and whole-group
cusps defect zero. Every signed cuspidal color is retained.

\subsection{Index four and the higher cyclic boundary}
For E7 the complete noncyclic four-split census is
eight special-triality blocks and eighteen residual
rank-one blocks. The former have actual relative
orders 32 or 96 and two colors each, in the
$A_7$, $D_6A_1$ and the two $E_6$ centralizer forms.
They use the same full $F_4$ functional correction
and normal-block point-fixation argument above.
The latter have the following typed orders; a
mixed bit denotes its actual permutation orbit.
\begin{center}\small
\begin{tabular}{llr}
\toprule
actual centralizer type&bits&$(|W|,|W_0|)$\\
\midrule
$A_3^2A_1.2$ or ${}^2A_3^2A_1.2$&$0,1$&$(32,16)$\\
$A_3(q^2)A_1.2$&$0,1$&$(16,8)$\\
$\Phi_1D_4A_1^2.2$ or $\Phi_2D_4A_1^2.2$&$00,11$&$(32,16)$\\
same&$01$&$(16,16)$\\
$\Phi_2{}^2D_4A_1(q^2).2$ or its $\Phi_1$ form&$00,11$&$(16,8)$\\
same&$01$&$(8,4)$\\
\bottomrule
\end{tabular}
\end{center}
All use the special Levi $\Phi_4^2A_1^3$.
The printed order 14 cannot be the actual relative
subgroup of its order 96 root normalizer; the actual
root/Frobenius computation gives32/16 in those
specific rational classes. It does not entail a
table-wide replacement.

The source is the full GG/building representation,
corrected by the whole $F_4$ torus character. Its
standard full-field extension and common cover
glue determine its diagonal defect $\kappa'$.
In the actual regular ambient, $\wt L$ is generated
by $L$, its globally central torus and an effective
diagonal representative $d$, with $[M,d]\subset L$.
If $\kappa'=1$ a prescribed operator for $\wt\lambda(d)$
would extend across all of $M$, contradicting its
computed proper cover inertia. Its restriction to
$W_0$ is trivial; thus it is exactly the recorded
quadratic $\kappa$. In the mixed32/32 bit it is
trivial. Use \eqref{eq:chosen-source-correspondence}
with the constructed whole typed source extension;
only a change to another genuine extension introduces
a linear $\beta$ on that \emph{whole} $W$.
Transport its restriction throughout the regular
fibers. It is component-invariant and preserves
relative degrees and $\ell$-height. Minimal classical
series and the canonical star then give all
individual blocks, with actual normalizer.

There are also four unipotent $\Phi_4^2A_1^3$
blocks, with bit inertias $96,96,32,32$.
Their full overlap is corrected by the same
whole CS19 $B(4)$ extension map; a partial map
does not suffice. Connected odd-$t$ centralizers
and the finite-commutator argument fix every
cover; the common extension has $\kappa=1$.
The standard building and toral operators retain
all true field powers and all central colors.

For E8 the four-split non-toral Levi types are
$\Phi_4^3A_1(q^2)$, $\Phi_4^2A_1(q^2)^2$ and
$\Phi_4^2D_4$ and their smaller supports. Their
full functional stabilizers are $\Spin_{13}$,
$\Sp_8$ and $F_4$ or $\Spin_{11}$ as appropriate.
The all-field $\Spin_{13}$ source uses the literal
Tits complement at $q^2$ to transfer maximal
extendibility of its finite kernel to $q$ without
discarding a faithful Spin color; the extension
formula retains that kernel and the actual
$v^f$ norm. The alternating-form $\Sp_8$ model
absorbs its $\mu_8$ scheme-theoretically. All
cyclotomic rank-two/three global supports are
minimal classical series; their relative groups
are $\ell'$ at $\ell\ge7$. The same global
membership, common-source normalization and
actual local block argument apply. This also
treats defining characteristic three: every
functional group is defined using the full
cocharacter, not its Lie derivative.

The individual E8 four-split supports are printed
below. Since $4\mid\ell-1$ and $\ell\ge7$, here
$\ell\ge13$ and $|E_8(q)|_\ell=m^4$, with
$m=(q^2+1)_\ell$. The row numbers refer to the
$d=4$ part of \cite[Table 7]{Hollenbach22}.
\begin{center}\small
\begin{tabular}{clllr}
\toprule
rows&$C_s^F$&$L^F$&individual residual labels&$|W|$\\
\midrule
1&$E_7A_1$&$\Phi_4^2D_4$&four $A_1^4$ colors&96\\
2&same&same&twelve other $A_1^4$ colors&32\\
4&$E_6A_2$&$\Phi_4^2D_4$&$111,21,3$ of $A_2$&96\\
7&${}^2E_6{}^2A_2$&same&$111,21,3$ of ${}^2A_2$&96\\
10,16&$D_5A_3$, ${}^2D_5{}^2A_3$&$\Phi_4^3A_1(q^2)$&$1$&128\\
11,17&same two forms&$\Phi_4^2D_4$&$\phi_{22}$, derived class&32\\
12,18&same two forms&same&$\phi_{22}$, nonderived class&16\\
22,25&$A_4^2$, ${}^2A_4^2$&$\Phi_4^2A_1(q^2)^2$&$1$&16\\
28&$A_4(q^2)$&$\Phi_4^4$&$1$&120\\
33,36&$A_7A_1$, ${}^2A_7A_1$&$\Phi_4^2D_4$&$\phi_{11},\phi_2$&32\\
39,42&$A_8$, ${}^2A_8$&$\Phi_4^2A_1(q^2)^2$&$1$&32\\
45&$D_8$&$\Phi_4^4$&$1$&3072\\
46&same&$\Phi_4^2D_4$&four unipotent four-cusps&32\\
\bottomrule
\end{tabular}
\end{center}
In rows~1 and 2 all sixteen binary labels of the
local $A_1^4$ series occur. They have their actual
triality orbits, not the eight-color selection at
the bad prime five. In rows~11/17 and 12/18, the
two rational $A_3$ centralizers have respectively
the matching and opposite split/unitary forms:
the former lie in the derived $D_4$, the latter
have a nontrivial complementary central character.
The exact root-Frobenius classification in
Appendix~\ref{app:root-certificates} makes this
distinction on both ambient components. Thus an
Ennola label is not assigned from its local type
alone.

For reference, the complete forty-seven-row
partition is
\begin{center}\small
\begin{tabular}{cl}
\toprule
central $\Phi_4$ rank $b$&rows\\
\midrule
4&28,45\\
3&10,16\\
2&1,2,4,7,11,12,17,18,22,25,33,36,39,42,46\\
1&5,8,13,14,19,20,23,26,29,31,34,37,43\\
$\le1$&40\\
0&3,6,9,15,21,24,27,30,32,35,38,41,44,47\\
\bottomrule
\end{tabular}
\end{center}
Two source cells require an independent rank check.
Row~40 prints $\Phi_4^2D_6$, of rank ten, inside
rank-eight $E_8$. Its same cell specifies
$\Phi_1\Phi_2\Phi_4A_4$, three labels
$\phi_{2111},\phi_{311},\phi_{41}$ and relative
order four. The independently corroborating
\cite[Table 8, row~40]{KM13} has derived support
of rank six. Its center therefore has rank two
and at most one $\Phi_4$ factor. This suffices
for cyclic or zero defect; no unverified rational
replacement of the malformed cell is asserted.
Row~45 prints an undersized torus, but its
independently computed full Sylow-four-torus
centralizer is $\Phi_4^4$, with relative group
$G(4,2,4)$ of order 3072. This agrees with
\cite[Table 8, row~25]{KM13} and the actual
root centralizer, independently of any bad-prime
block count.

We detail the common global step for the proper
rank-two and rank-three rows. In the good-prime
block Jordan theorem their supporting $t$ retains
the listed derived pair. Complementary Sylow
conjugacy places its entire labelled support in
$D^*$; for the smaller minimal-classical rows
the same statement follows directly from the
height-zero Jordan degree index. The canonical
unipotent $d$-series in $C_s(t)$ has relative
group $W_t$, natural under the same actual root
representatives. The entire star and averaging
lemma then give membership in the prescribed
individual block, and converse minimal-series
exhaustion gives
\[
 \Irr_0(B)\ \longleftrightarrow\
       \coprod_{t\in D^*/W}\Irr(W_t),\qquad
       \chi_{t,\eta}(1)_\ell=m^{4-b}.
\]
All $W_t$ are $\ell'$ here. In an exceptional
centralizer, the only possible uniform-projection
ambiguity is an E6 theta cusp or its E7 induced
label; its degree contains $\Phi_4^2$ and is
not an $\ell'$ Jordan label in these minimal
families. Thus the canonical block Jordan map
and the equivariant uniform map agree on the
families used here.

For a nonderived row~12/18 source the
subregular D4 wavefront gives the full
$\Spin_{11}$ functional stabilizer, not a
split surrogate for its actual rational
orthogonal quotient. The connected $\Spin_3$
kernel maps its full rational stabilizer onto
$O_8^+(q)$; hence the literal two-packet
normalizer and field relation of
Section~\ref{sec:functional-extensions} correct the
whole overlap even for its nontrivial
two-color. Rows~33/36 use the regular D4
functional with full $F_4$ stabilizer;
AC supplies the other $A_1$ bit. The
rank-three $\Spin_{13}$ and rank-two
$\Sp_8$ models correct every faithful
central color as already proved. For
each block the same genuine extension
gives the local Clifford set above. Its
normal-defect quotient is self-centralizing,
and the canonical maximal subpair identifies
the individual Fong--Reynolds block in
$N_G(D)$. Cyclic outer transfer therefore
gives the full witnesses for every row,
not only matching character numbers.

The identity parameter contributes precisely
the four unipotent $\Phi_4^2D_4$ pairs of
\cite[Table 1, cases48--51]{BMM93}, together
with the full toral pair and whole-group
defect-zero cusps. The four labels are kept
separate. There is no $q=2$ boundary at
these good primes: an order-four prime
would divide $\Phi_4(2)=5$.

For the remaining indices, each noncyclic
ambient cyclotomic rank is at most the toral
rank already treated; the proper cuspidal
centers have rank at most one. The exhaustive
generic-block lists of \cite{BMM93,Hollenbach22}
therefore leave cyclic or defect-zero supports.
The full cyclic-defect theorem
\cite[Theorem 7.6 and its proof]{KS16} uses the
actual local normalizer. Its common scalar-cover
extensions compare blocks in every intermediate
inertia group, as explained in the proof of
Corollary~\ref{cor:qi-three}; the same pair then
supplies all associated regular fibers. No
arbitrary original intermediate target is upgraded.
In characteristic two only identity
and order-three quasi-isolated parameters
remain in E6/E7; the nonidentity four-split
supports are cyclic. At $d=3,6$ the split
$A_5A_2$ center has full principal toral rank
three or whole-core rank one, whereas its
opposite rational form has rank one. The
mixed opposite-$d$ order-six classes are also
cyclic. Thus the even full branches are
covered for original iAM by \cite[Corollary~7.3]{CS13}. For the
prescribed map at the full normalizer one additionally uses the block
identification above, Proposition~\ref{common:cyclic-outer}, and the
$G\times Z$ regular tensor construction.

\begin{corollary}\label{cor:higher-qi}
Assume \ref{mem:input-diagonal} and \ref{mem:input-toral} at the steps where they are used. All standard exceptional quasi-isolated blocks
at the good primes have strong actual-normalizer
correspondences on every regular covering fiber.
The statement includes all defining field
characteristics and every $q>2$. For E7 it
also includes $q=2$; for split E6 at $q=2$
the separate finite proof below is used.
\end{corollary}

\section{The small parameters and their actual covering groups}
\label{sec:small}
The exceptional multiplier list is taken from \cite{HHM15}.
The only unsupplied exceptional cover in the present families
is the cover of ${}^2E_6(2)$; $G_2(2)'\cong\PSU_3(3)$
and the small covers of $G_2(4)$
are included in the explicit finite verification \cite{Breuer},
and \cite[Proposition 4]{Sambale17} proves the original iAM
condition on the actual cover $2.F_4(2)$. The latter statement
is the inductive assertion of Proposition 4, not the ordinary
Alperin--McKay assertion of its Theorem 3. Its original local
subgroup is retained.
In particular Proposition 4 covers each of the primes
$3,5,7$ on $2.F_4(2)$ with its faithful central color;
the primes $13,17$ have cyclic Sylow groups. Thus the
five- and seven-block assertions here are not inferred
from its ordinary three-block theorem.

\subsection{The universal cover of ${}^2E_6(2)$}
Put $S={}^2E_6(2)$ and let $U$ be its universal cover. Then
\[
 |S|=2^{36}3^9 5^2 7^2\,11\,13\,17\,19,
 \qquad Z(U)=V_4\times C_3,
 \qquad\Out(S)=S_3.
\]
The outer $S_3$ acts as $\GL_2(2)$ on $V_4$ and inverts
$C_3$ on its transpositions. Fix a nonzero $V_4$ covector
$\nu$ and put $Y=U/\ker\nu$. Thus $Y=6.S$, with central
involution $z$. The stabilizer of $\nu$ has cyclic quotient
of order two, generated by a transposition $\delta$.
All other nonzero $V_4$ colors are its actual outer
three-translates. The averaging central quotient is safe
at every odd prime: its kernel has order two, is normal in
the outer witness and its invariant central idempotent
identifies the entire block algebra with the quotient.

\begin{lemma}[The actual graph-fixed section]
\label{lem:small-graph-section}
For this selected color the graph-fixed group
$S^\delta=F_4(2)$ has a pointwise $\delta$-fixed
section in $Y$. Its full inverse image is
$C_6\times F_4(2)$.
\end{lemma}
\begin{proof}
The transposition acts on $V_4$ as a nontrivial
transvection. Thus, in additive notation,
\[
 \ker(1+\delta)=\operatorname{im}(\delta-1)=V_4^\delta,
 \qquad H^1(\langle\delta\rangle,V_4)=0.
\]
On $C_3$ it acts by inversion; every cocycle is a
coboundary since multiplication by two is bijective.
Hence $H^1(\langle\delta\rangle,Z(U))=0$.
If $s\in S^\delta$ and $u$ lifts it to $U$, the
element $u^{-1}\delta(u)$ is such a central cocycle.
Changing $u$ by its central coboundary makes it
fixed by $\delta$. This proves $U^\delta\to S^\delta$
surjective. Its kernel is $V_4^\delta$; the inverted
$C_3$ has no nontrivial fixed point. The invariant
nonzero covector $\nu$ kills exactly $V_4^\delta$.
Consequently the image of $U^\delta$ in $Y$ maps
isomorphically onto $F_4(2)$ and is fixed pointwise.
It intersects $Z(Y)=C_6$ trivially, proving the
claimed full inverse image. This proves a splitting
of the selected exceptional cover, rather than
inferring one from a Chevalley model of $3.S$.
\end{proof}

We record the finite ordinary-table data needed in the proof.
They can also be recovered from the central-character
formula $|x^Y|\chi(x)/\chi(1)$ and the defect equation;
Appendix~\ref{app:finite} gives the complete finite procedure.
\begin{center}\small
\begin{tabular}{crrrl}
\toprule
$\ell$&block&defect exponent&$k_0$&central-three colors\\
\midrule
3&16&10&18&all height-zero colors trivial\\
3&17&3&27&9 in each color\\
3&18&3&6&all height-zero colors trivial\\
5&78&2&16&trivial\\
5&79&2&20&trivial\\
5&257,258&2&20 each&one primitive color each\\
7&73,231,232&2&27 each&one block in each color\\
\bottomrule
\end{tabular}
\end{center}
All other noncentral-defect faithful blocks have cyclic
defect; central-three defect blocks use the identity
correspondence. At primes at least eleven all Sylow
subgroups are cyclic. The unique full-defect block over
each fixed central color is matched by the full-center
ordinary McKay theorem \cite{CS26}: Brauer's first main
theorem gives the same individual uniqueness locally,
so restriction is made \emph{before} invoking the cyclic
outer criterion. This proves the entries16 and the
maximal primitive-five and seven entries. Perfectness
forces the three-prime degree characters in entry 16 to
kill the central $C_3$.

\subsection{The two faithful five-blocks}
Choose the rational $E_6$ torus with $w^2=-\delta$,
$|w|=4$. Its fixed group is $T^F=C_{15}^2$;
the graph-fixed five-part is $P=C_5^2$. No root vanishes
on $P$, and the pointwise Weyl kernel is trivial.
In the graph-fixed $F_4(2)$ group its centralizer is $P$.
The full actual normalizers are
\[
 \N_S(P)=Q\rtimes K,
 \quad Q=C_3,
 \quad K=\N_{F_4(2)}(P),\ |K|=2400,
 \quad\delta|_K=1, \delta|_Q=-1.
\]
Lifting through the central involution gives
$\N_{2.S}(P)=Q\rtimes K_2$, with
$\C_{K_2}(P)=P\times\langle z\rangle$.
This notation retains the actual lift; neither a guessed
split double cover nor an arbitrary abstract $F_4$ lift
is substituted.

There are 20 faithful five-prime characters of $K_2$.
Its action on $Q$ is nontrivial: otherwise the three
separate $Q$ colors would give three local full blocks,
contradicting the two global blocks in that central fiber
and Brauer's bijection. Put $K_0=\C_{K_2}(Q)$, of
index two. The trivial $Q$ block has 20 height-zero
characters fixed by $\delta$; the nontrivial orbit block
has 16. If $u$ of its 16 inertia labels are fixed by the
nontrivial coset, Clifford theory gives
\[
 20=2u+(16-u)/2,
 \qquad u=8.
\]
Thus their two local $\delta$-sets have types $(20,20)$
and $(16,8)$, where the second coordinate is the number
of fixed points.

We determine their actual global assignment. There is
one three-class $3b$ in $2.S$ whose centralizer has
five-part 25, of centralizer order 3135283200.
For its class sum $c$ and a generator $x$ of $Q$,
\[
 \Br_P(c)=x+x^{-1},\qquad
 \omega_{78}(c)=4=-1,\quad\omega_{79}(c)=2
       \quad\text{in }k.
\]
The latter values are constant on every character of
the respective block. The element
$(c-\omega_B(c))e_B$ is nilpotent in its block center;
the Brauer image is the scalar idempotent
$(\theta(x)+\theta(x^{-1})-\omega_B(c))e_\theta$.
It is nilpotent only when its scalar vanishes.
Hence entry 79 corresponds to the trivial $Q$ block,
and entry 78 to its nontrivial orbit. Their global
fixed-point counts are 20 and 8, respectively, so the
two involution-sets are isomorphic. The central color
stabilizer is cyclic, giving full block-triple witnesses
on $Y$; averaging deflation and actual outer transport
give them on $U$ and on all its central fibers.

\subsection{The faithful three-block with nine characters per color}
For entry 17 the actual defect group is abelian of order 27.
The class $5a$ has centralizer of order 604800, with three-part 27,
and its class-sum central character has residue1 on
every character of that block. The same nilpotence
argument forces a maximal pair into its centralizer,
where the defect is a Sylow subgroup. The order-five
torus gives $C_{15}\times\SL_4(2)$; its graph-fixed
symplectic subgroup is $\Sp_4(2)=S_6$, with Sylow
three-group $P=C_3^2$. In the simple group the complete
centralizer and normalizer are
\[
 \C_S(P)=P\times R,
 \quad R=\SU_4(2)=\operatorname{PSp}_4(3),
 \quad\N_S(P)=R\rtimes K,
 \quad K=\N_{S_6}(P)=P\rtimes D_8.
\]
The root normalizer has pointwise kernel24 and setwise
quotient eight, so these equalities include components.

The preimage of $R$ in the selected faithful double
cover must split. Indeed its nonsplit perfect double
cover is $\Sp_4(3)$ of order 51840. A faithful
defect-zero character there has even degree divisible
by81 and hence at least 162, whereas the sum of squares
of all faithful degrees is 25920, less than $162^2$.
The canonical faithful defect-zero source therefore
forces the split lift. Perfectness makes its section
unique. Thus for the actual defect $D=C_3\times P$
in $Y$,
\[
 \N_Y(D)=C_6\times(R\rtimes K).
\]
The Steinberg character of $R$ has degree 81 and extends
by its building representation to its full automorphism
group. Tensoring it with the faithful central character
reduces the local block to $C_3\times K$. Its nine
three-prime degrees are
\[
                 1,1,1,1,2,4,4,4,4.
\]
The three central colors yield27 height-zero characters.
The transposition fixes $K$ and the building extension;
it fixes the nine trivial-color characters and exchanges
the two primitive fibers. The global marks are identical.
The cyclic color stabilizer gives all witnesses.

\subsection{The faithful extraspecial three-block}
Entry 18 has defect 27 and 14 ordinary characters. Its
six height-zero characters all have trivial central-three
color; in each primitive color the four characters have
height one. Its involution has four fixed height-zero
characters and one pair.
Use the $G_2\times\SU_3$ dual pair. In $H=\SU_3(2)$,
\[
 D_* =\langle\operatorname{diag}(1,\omega,\omega^2),
                 (123)\rangle=3_+^{1+2},
 \qquad H/D_*=Q_8,
 \qquad V=D_*/Z(H)=C_3^2.
\]
The transposition acts by entry squaring on $H$ and
fixes $K=G_2(2)$. The full normalizers are
\[
 \N_{3.S}(D_*)=K\times H,
 \qquad\N_S(V)=K\times(V\rtimes Q_8).
\]
All central-three shears of $D_*$ are inner, by its
nondegenerate commutator form; they are not discarded
as a putative trivial rational cokernel. The class
$7a$ of $Y$ has centralizer of order 846720 and three-part 27,
whereas $7b$ has centralizer of order 7056 and three-part nine.
Its class-sum residue2 forces this actual defect class.

The graph-fixed section gives the split centralizer
$C_6\times K$. Its perfect derived group
$R=K'=\SU_3(3)$ has multiplier one and Steinberg degree 27;
the building gives its two extensions $\alpha_+,\alpha_-$
to $K$. Their faithful canonical sources form one
normalizer orbit, as follows from the unique global
block in this actual defect class and Brauer's first
main theorem. After removing this genuine whole-normalizer
module, the remaining actual central extension has
\[
 \C_E(V)=V\times\langle z\rangle\times\langle r\rangle.
\]
The two faithful characters on $z$, with $r=\pm1$,
are exchanged by a nonzero homomorphism $Q_8\to C_2$.
Its kernel $Q_0=C_4$ is stable under the transposition.
Here the required square can be computed in the
actual unitary model. With $\omega^2+\omega+1=0$ put
\[
 b=\begin{pmatrix}1&1&1\\1&\omega&\omega^2\\
                         1&\omega^2&\omega\end{pmatrix}.
 \qquad
 b^2=\begin{pmatrix}1&0&0\\0&0&1\\0&1&0\end{pmatrix}.
\]
Direct multiplication gives $b^4=1$, determinant
one, and $b^\delta=b^{-1}$. In $H/Z(H)$ choose a
Sylow two-subgroup containing $\langle b,\delta\rangle$
in its field extension. Its intersection with
$H/Z(H)$ is a $\delta$-stable $Q_8$ complement.
The only $\delta$-stable cyclic subgroup of order
four in it is $\langle b\rangle$: the induced
involution permutes the other two cyclic subgroups.
It is therefore $Q_0$. The displayed $b^2$ is an
actual $\delta$-fixed simple-group element. By
Lemma~\ref{lem:small-graph-section} its central-two
preimage splits. A nonsplit central-two lift of
$\langle b\rangle$ would be $C_8$, in which every
lift of $b^2$ has order four; this contradicts
that splitting. Thus the actual preimage is
$C_2\times C_4$. The lift $r$ is fixed and has
order two by the same graph-fixed section.
Choose $\widehat b$ of order four. A possible
$V$-correction is removed by a $\delta$-stable Hall
two-complement in $V\rtimes(Q_0\rtimes\langle\delta\rangle)$;
Schur--Zassenhaus applies to its normal odd group.
Its
actual field action is
\[
 \delta(\widehat b)=z^\varepsilon\widehat b^{-1},
                 \qquad\varepsilon\in\{0,1\}.
\]
The six inertia degrees of $V\rtimes C_4$ are four
linear and two of degree four. Inducing with index
two and tensoring the degree 27 source gives four
degrees 54 and two degrees 216, all height zero.
On linear labels the involution is
$j\mapsto2\varepsilon-j\pmod4$, giving two fixed
labels. Both nonzero $V/C_4$ orbit labels are fixed.
Thus precisely four of six are fixed, independently
of the retained error $\varepsilon$. The local and
global involution-sets agree, proving entry 18.
Primitive central-three colors have no further
height-zero character, as their local degree has
three-part at least 81.

\subsection{The standard quotient and its noncyclic outer action}
For central $V_4$ color zero, the outer group is
$S_3$ and cannot be replaced by a cyclic subgroup.
At five the actual adjoint torus has three-part
$C_3^2$ with basis $u,\tau$. Its Weyl action is
\[
 \begin{pmatrix}a&b\\0&1\end{pmatrix},\quad a=\pm1,
\]
with full image of order six and kernel on $u$ of
order 48. The diagonal $\tau$ has order three;
the graph inverts both coordinates and fixes the
five-part and the Weyl section. The two actual
local five-blocks have $S_3$-orbits
\[
 20\cdot1,
 \qquad 4\cdot1+4\cdot3,
\]
with fixed marks $(20,20)$ and $(4,8)$ for a
three-cycle and a transposition. The global blocks
have the same marks. The unique class $3b$ whose
centralizer has five-part 25 has centralizer of order 1567641600;
its Brauer image is $u+u^{-1}$. Residues 2 and 4 identify
the trivial and primitive $u$ blocks respectively.
Proposition~\ref{common:symmetric-outer} now supplies the full
witnesses; its proof tests the cyclic subgroups and
the whole $S_3$, rather than only counts of characters.

At three the two nonprincipal standard blocks have
extraspecial defect 27 and 16 ordinary characters.
Their six height-zero characters kill the central
$C_3$; each primitive fiber has five height-one
characters. Their actual local blocks are
$\alpha_\pm\otimes B_0(\SU_3(2))$. The quotient
$V\rtimes Q_8$ has three-prime degrees
$1,1,1,1,2,8$. An actual diagonal
$g=\operatorname{diag}(\omega,1,1)$ has determinant
$\omega$, normalizes $D_*$ and fixes the $G_2$ factor;
the graph sends it to $g^{-1}$. It is noninner since
a scalar on the natural three-space has determinant
one. Both local and global six-sets have orbit
structure $1+1+1+3$, with three fixed by $C_3$
and four by a transposition. Apply the fresh
centerless $S_3$ witnesses to these center-killing
characters. This avoids an unsafe descent of a
central-three quotient in a noncentral outer ambient.
The quotient normalizer equality follows from the
unique prime-to-three lift of $V$ and the full
central-three preimage $D_*$.

The principal standard block is the unique full
three-block with 18 height-zero characters. Rossi's
actual-normalizer central-triple theorem restricts
to it by global and local uniqueness; the same
Proposition~\ref{common:symmetric-outer} supplies its block witnesses.
For non-quasi-isolated blocks use the raw Jordan
reduction and the current bounded actual-factor
theorem, with no $q>2$ extension extrapolation.
Primitive central-three color stabilizers are
cyclic; the trivial color uses the centerless
criterion of Proposition~\ref{common:symmetric-outer}.
Tensoring and the
averaging $V_4$ summand retain all full regular
colors and all actual outer norms.

\begin{theorem}\label{thm:small-unitary}
The original iAM condition holds for every odd
nondefining prime on the actual universal cover
of ${}^2E_6(2)$, with every central color retained.
The new noncyclic constructions above use the
actual defect normalizer.
\end{theorem}
\begin{proof}
The displayed census exhausts the noncyclic
central fibers. The remaining cyclic and central
defect fibers use their explicit local construction
or the identity map. The involution and $S_3$
arguments supply block-triple witnesses, while
outer transport supplies all three nonzero
$V_4$ colors. Quotient descent is performed in
the invariant averaging summand at odd primes;
central-three trivial characters use fresh
quotient witnesses. Thus no unsupported central
$\ell$-quotient of an outer witness is needed.
\end{proof}

\subsection{The split group $E_6(2)$}
This group is centerless, has multiplier one and
outer group $C_2$. Its order is
$2^{36}3^6 5^2 7^3\,13\,17\,31\,73$.
The finite ordinary table has 180 irreducibles.
At five it has one full block with $k_0=20$,
ten cyclic positive-defect blocks and 115
defect-zero characters. At seven it has one
full block with $k_0=50$, one defect-two block,
eight cyclic blocks and 62 defect-zero characters.
Brauer's bijection gives one full local block;
normal Sylow local structure puts every
prime-to-$\ell$ degree character in that block.
The central McKay theorem then supplies a
principal-block bijection, and the cyclic outer
criterion supplies full witnesses.

The identity-sector generic list has only
proper cyclic sources at these two primes:
$\Phi_3{}^3D_4[-1]$ at seven, and
$\Phi_1\Phi_4A_3[\phi_{22}]$ at five.
Whole-group cusps are defect zero. The two
nonidentity quasi-isolated three-classes have
geometric orbit sizes 90 and 80, root stabilizers
576 and 648, and connected Weyl groups 192 and 216.
Their component $C_3$ is inverted by $F_2$;
its fixed and first cohomology groups are both
trivial. Their connected rational centralizers
are
\[
 \Phi_1\Phi_2{}^2D_4(2),\qquad
 A_2(4){}^2A_2(2),
\]
with prime-to-two orders 144585 and 25515.
Each has only one five and one seven. The
connected dual regular central kernel is
$\Gm^{F_2}=1$, so its rational centralizer
map is an isomorphism for \emph{every} $st$.
The Jordan degree formula therefore bounds
every such block's defect by one at five
and seven. This argument uses no Mackey
formula restricted to $q>2$.
All remaining blocks are raw non-quasi-isolated
Jordan reductions to the bounded actual
classical factors below. At three the
direct calculation of Proposition~\ref{mem:opposite-principal} applies;
the only proper identity cusp is the cyclic
$\Phi_2A_5$ source. Reapply the same localized
finite reduction with the current bounded
factor theorem. Here the use of type $D$ is through the finite section inventory.

\begin{corollary}\label{cor:split-small}
Every odd nondefining block of split $E_6(2)$
has the required actual-normalizer witnesses.
\end{corollary}

\chapter{Reduction to arbitrary blocks}\label{mem:reduction}

\section{Finite sections and localized reduction to arbitrary blocks}
\label{sec:localized}

\subsection{The precise type-$D$ input and the finite inventory}
We use Theorem~\ref{thm:main} on the universal covers of the type-$D$
sections. Its target may properly contain the defect normalizer. The refinement
to the full normalizer is Theorem~\ref{common:finite-reduction}, applied to
the actual normal group after the following section bound.

\begin{theorem}\label{thm:fourteen-inventory}
Let $k$ be algebraically closed of characteristic $p$ and
let $H$ have a soluble normal subgroup $C$ with
$H/C\le\GL_{14}(k)$. At each odd prime $\ell\ne p$,
every nonabelian simple subgroup section of $H$ satisfies
original iAM, with its actual universal-cover scope.
Consequently, for $H\lhd X$ in any actual finite ambient
and every defect subgroup $D$, there is a block-preserving
$\N_X(D)$-equivariant height-zero correspondence to
$\N_H(D)$, with the same associated block-triple
representations on all intermediate regular fibers.
There is no section hypothesis on $X$.
\end{theorem}
\begin{proof}
The projective-section bound proved in the common finite
chapter gives
\[
 R_k(T)\le14\quad(p=2),\qquad
 \min\{R_k(T),2^{n_T}\}\le14\quad(p\text{ odd})
\]
for every simple subgroup section $T$. A soluble kernel
adds no nonabelian section. The classification of
low projective degrees \cite{HM01,Luebeck01}, with the
order alternative, excludes $F_4,E_6,{}^2E_6,E_7,E_8$:
their least defining degrees are at least 25,27,27,56,248,
and the exhaustive cross-characteristic tables admit
none of degree at most 14. Their orders exceed
$|\Sp_6(2)|$, so the symplectic alternative cannot
restore an excluded group. This exclusion uses no
inductive assumption for E7 or E8.

The remaining classical entries have the exact inputs
of Chapters~\ref{mem:classical} and~\ref{mem:bounded}. Nondefining type $A$
uses its all-rank signed rank induction, together with
the actual exceptional covers of $L_3(4)$ and $U_6(2)$.
The published type-$A$ maximal-defect theorem
\cite[Theorems 1.1, 6.1]{CS15} is used only at maximal
defect, with its original permitted target. The additional
unitary defect-nine sources and the full-center $L_3(4)$
inventory are proved in Section~\ref{c3:covers}. Odd-characteristic
types $B,C$ use the affine two-stage block construction;
in characteristic two the degree bound forces rank at
most seven. The rank-two/three inputs and exceptional
graph-field boundary are explicitly retained. In ranks
four through seven the standard cover is the actual
cover by the complete multiplier list \cite{HHM15}.
The input for type $D$ is Theorem~\ref{thm:main}.
The possible remaining simple types are the low-rank
$G_2$, Suzuki/Ree/Tits, alternating and sporadic entries;
their original conditions suffice. In particular $G_2$ may use
\cite[Theorem~1.1]{TangTrial} or the small-cover table of \cite{Breuer};
neither invokes the degree-fourteen inventory. The remaining inputs
are recorded in Section~\ref{c3:higher-inventory}.

One defining-three qualification is necessary, since
the statement of \cite[Theorem 8.4]{Sp13} assumes a
defining prime at least five. Defining type $A$ uses
instead the maximal-defect theorem \cite[Theorem~6.1]{CS15} and
the block theorem of \cite{Humphreys71}: on the standard cover only
zero and full defects occur. The exceptional central
three-kernel of $U_4(3)$ takes quotient-zero defects
to central defects, treated by the identity map, and
quotient-full defects to full defects, treated by \cite[Theorem~6.1]{CS15}. Low-rank identifications include
$\SL_2(4)=A_5$, $\SL_4(2)=A_8$, $\PSL_2(9)=A_6$
and $\PSU_4(2)=\operatorname{PSp}_4(3)$, retaining
their actual covers.

The exhaustive degree/order list leaves only
$\operatorname{PSp}_4(3),\operatorname{PSp}_6(3)$
and $G_2(3)$ outside defining type $A$.
The first's actual $\Sp_4(3)$ table has defects
$(4,0,4)$ and sole nonmaximal degree 81. The second's
actual $\Sp_6(3)$ cover has center two, outer group
two, and defects $(9,0,9)$: its two full blocks
have height-zero count 27 each and the zero-defect
Steinberg degree is $19683$. Humphreys supplies one
full block per central color. To see individual
local uniqueness, a normal Sylow subgroup $P$ has
$\C_N(P)=Z(P)\times Z(H)_{3'}$; the averaging
idempotents for the two central colors are exactly
the maximal Brauer idempotents. Brauer's first
main theorem gives the corresponding full local
blocks. The whole-center map of \cite{CS26} restricts to each
before the cyclic-outer criterion is applied.
$G_2(3)$ is explicitly included with all covers
in \cite{Breuer}. The next odd orthogonal boundary
$\Omega_7(3)$ has least cross degree 27 and order
greater than $|\Sp_6(2)|$, so is excluded.

For higher primes the same degree inventory applies.
The all-block type-$A$ input is precisely
\cite[Corollary 12.4]{Ruh21}, whose unipotent hypotheses
are supplied by \cite{CS15,A19}; neither the maximal
theorem of \cite{CS15} nor the partial result of \cite{A19} alone is used
as an all-block theorem. The bounded even-characteristic
type-$C$ proof is printed in
Theorem~\ref{c3:bounded-even-higher}, including its
nonminimal $d=4$ residual sources. Odd-characteristic
types $B,C$ use \cite{BC23} at the stated good primes.
All bounded standard inputs are thus supplied in Chapter~\ref{mem:bounded}, and the actual-cover
exceptional entries have known maximal or cyclic
defect or the explicit finite source constructed
there. Thus every simple \emph{subgroup section},
not just composition factor, meets the exact
hypothesis of \cite[Theorem~7.1]{NS14}. Apply that theorem
to the normal base $H$ in its actual $X$. It gives
the actual full-normalizer block-triple map.
The whole common center and every intermediate
regular fiber are then retained by the full
Clifford-family lemma in the common chapter.
The strengthening follows from \cite[Theorem~7.1]{NS14}, separately
from the original-condition inputs.
\end{proof}

\begin{corollary}\label{cor:bounded-actual}
Every actual rational classical factor of type $A$
of rank at most seven, or type $D$ of rank at most
seven, has the required full-normalizer map in
every induced finite ambient at the odd
nondefining primes. It retains every regular
covering character and its compatible quotient
twists.
\end{corollary}
\begin{proof}
The natural algebraic image for type $A$ has
dimension at most eight. The orthogonal algebraic
image for type $D$ has dimension at most fourteen,
with soluble central kernel. Restrict the image
to the actual finite fixed points over $k$;
the vector module need not be defined over the
finite base field or invariant under triality.
Apply Theorem~\ref{thm:fourteen-inventory} in the
actual normal/automorphism ambient. The passage to this particular target uses the finite reduction.
\end{proof}

\subsection{The current proper Levi, rather than all Frobenius maps}
\begin{lemma}\label{lem:localized-jordan}
Fix an actual rational reductive group $H$ and
a block in a non-quasi-isolated semisimple series.
Suppose that each actual proper rational Levi
factor arising in its Jordan reduction has a
full-normalizer block-triple correspondence in
its induced ambient, including all regular
covering fibers. Then the block of $H$ has one.
The statement is valid at three and at the small
finite parameters when the raw geometric
reduction hypotheses hold.
\end{lemma}
\begin{proof}
For the fixed semisimple $\ell'$-parameter $s$, set
\[
 C(s)=\C_{(\mathbf H^*)^{F^*}}(s)
                    \C_{\mathbf H^*}^{\circ}(s).
\]
Choose the minimal $F^*$-stable Levi $\mathbf L^*$
containing this \emph{full rational-centralizer}
product, and take its dual $\mathbf L$. It is
proper: non-quasi-isolation supplies a proper Levi
containing the full geometric centralizer; the
minimal rational Levi containing $C(s)$ is the
Levi in the non-strictly-quasi-isolated branch of
\cite[Section 3.1]{Ruh20}. Equivalently its defining
central torus has positive dimension modulo the
center of $\mathbf H^*$. The product $C(s)$, not
its identity component alone, is the input to
\cite[Theorem 2.28]{RuhDerived}.

Indeed the dual normalizer in that theorem is
$\mathbf N^*=\C_{(\mathbf H^*)^{F^*}}(s)\mathbf L^*$.
Our containment gives $\mathbf N^*=\mathbf L^*$,
and hence $N^F=L^F$ on the primal side. Thus
the extension hypothesis for a possibly nontrivial
$N^F/L^F$ is not invoked. In particular no
unsupported cyclic-normalizer extension assertion
is needed in types E6 or E8. This choice also
retains every rational component in the Levi.
The equivariant Deligne--Lusztig Morita correspondence
is applied to this fixed parameter and this Levi.
The raw complex and block isomorphisms are
\cite[Theorem 2.28, Lemma 2.23, Theorem 3.10,
Proposition 4.9]{RuhDerived}.
They do not impose the $q>2$ hypothesis of
the separate universal-cover character theorem.

We verify the additional automorphism hypothesis in
\cite[Theorems 5.8, 5.11]{RuhDerived}, with $Q=D$.
The adapted operators $F_0$ and $\sigma$ commute,
stabilize $\mathbf L$ and $e_s$, and act through the
actual regular embedding. The operator denoted
$\sigma$ in those theorems must have $\ell'$-order;
there is no such restriction on $F_0$.
In split $E_6$, retain the entire adapted pure-field
generator $F_0$ of the field-idempotent stabilizer,
not just its $\ell$-part. The remaining operator has
graph image of order at most two modulo this field
group. In the noncyclic case it is the ordinary
adapted graph $\sigma=\operatorname{ad}(x)\gamma$,
where $x\in H^{F_0}$ and $\gamma^2=1$ on the
regular embedding. Hence
$\sigma^2=\operatorname{ad}(x\gamma(x))$, and its
removed odd-$\ell$ primary part is inner. In a
cyclic graph-field stabilizer the square may retain
a field power; retain that power in $\langle F_0\rangle$.

For twisted $E_6$ put $E\le C_{2f}$ for the actual
idempotent stabilizer modulo diagonals and set
$r=|E|_\ell$. Take $F_0=\gamma F_p^{f/r}$;
$F_0^r=F$ because $r$ is odd. Let the pure field
or graph-field operator $\sigma_1$ represent a
generator of $E$, and adapt it as
$\sigma=\operatorname{ad}(x)\sigma_1$ with
$x\in H^{F_0}$ by Proposition 4.9. A primary power
has the form $\operatorname{ad}(h)\sigma_1^k$.
The field image of $\sigma_\ell$ belongs to the
unique subgroup $C_r$. On the \emph{full regular}
fixed-point group the literal relation is
$\gamma=F_p^f$, so $\sigma_1^k=F_0^j$ there for
some $j$. Thus in both split and twisted cases
\[
 \sigma_\ell=\operatorname{ad}(h)F_0^j.
\]
Both factors preserve $\mathbf L,e_s$; hence
$N_H(\mathbf L,e_s)=L$ gives $h\in L$.
This covers even field degree in the twisted
centerless case as well as the center-three case;
no claim that every cyclic $E_6$ stabilizer permits
$\sigma=1$ is needed. Decompose the actual finite
operator $\sigma$ into commuting primary parts
and use $\mathcal A_0=\langle F_0,\sigma_{\ell'}\rangle$.
The removed part lies in $L\langle F_0\rangle$ on
both full regular groups, so their action images
on all covering characters, blocks and defect
stabilizers are unchanged. In the ordinary graph
case $j=0$, and that part itself fixes every
regular covering character and block.
Restriction of the same action-image pullback to
each character and block stabilizer therefore
retains the common scalar action and the entire
regular family. For $E_7,E_8$ take $\sigma=1$.
For $F_4$ in characteristic two and $G_2$ in
characteristic three choose the actual cyclic
exceptional graph-field Steinberg generator as
$F_0$, and again take $\sigma=1$. Its square is a
field operator; no order-two graph operator is
being substituted for it. The ordinary pure-field
cases are treated in the same way. These choices
meet the commuting and $\ell'$-order hypotheses
of the two cited theorems, which compare actual
global and local extendibility through the
extended bimodules.

Pass first to the derived factors through
their actual finite normal subgroups. In the
normal-subgroup lemma and the intervening
Dade--Nagao--Glauberman proposition of
\cite{Ruh20}, retain the canonical block
of the centralizer, the actual quotient
inertia, and the full defect preimage.
For a defect-zero kernel $K\lhd I$, the
source character is $I$-invariant, the chosen
defect satisfies $D\cap K=1$, and the
unique block of $KD$ covering the source
has defect $D$. These are precisely NS14's
Hypothesis 5.1 with $D_0=1$. Its Theorem 5.13,
followed by the blockwise normal-subgroup
lifting proposition, gives the actual local
map and its witnesses. When $K$ centralizes
$D$, this reduces to the direct tensor
case; no such centralization is assumed
for a triality kernel.

The refinement for a nontrivial derived defect is
also needed. Put $L_0=[\mathbf L,\mathbf L]^F$,
choose the covered block $c_0$, and choose $D$ so
that its defect is $D_0=D\cap L_0$. The factor
correspondence and the normal-subgroup lifting
proposition first give a map from $\Irr_0(L,c)$ to
the selected block of $N_L(D_0)$. For each character
$\psi$ there, \cite[Proposition 2.5(a)]{NS14} gives
a linear constituent $\nu\in\Irr(D_0\mid\psi)$.
Choose its Clifford correspondent on $N_L(D_0)_\nu$.
Proposition 2.5(e) of that paper gives a common
defect group for its block and the block of $\psi$.
After conjugation choose that defect to be $D$;
then $\nu$ is $D$-stable. Work separately
on the $N_L(D)$-orbits of these $D$-stable $\nu$.
Set
\[
 H_\nu=N_L(D_0)_\nu,\quad
 K_\nu=N_{L_0}(D_0)_\nu,\quad K=\ker\nu.
\]
The selected block of $K_\nu$ is the inertia
block over $c_0$'s Brauer block and has defect
$D_0$. In the actual $\nu$-stabilizer, $K$ is
normal and $D_0/K$ is central: its faithful
linear character is invariant there. Write bars
for quotient by $K$. Then
$H_\nu/K_\nu$ is abelian, being a subgroup of
$L/L_0$, and the image of $D$ is its Sylow
$\ell$-subgroup. That Sylow subgroup is
characteristic. Hence $K_\nu D$ is normal in
the selected actual ambient stabilizing $\nu$
and the chosen block. Consequently
$\overline K_\nu\overline D$ is normal in the
selected quotient inertia, its quotient over
$\overline K_\nu$ is an $\ell$-group, and
$\overline K_\nu\cap\overline D=\overline D_0$.
The selected block of $\overline K_\nu$ has
central defect $\overline D_0$; its unique
covering block in $\overline K_\nu\overline D$
has defect $\overline D$. These are the full
hypotheses of \cite[Hypothesis 5.1, Theorem 5.13]{NS14},
now with $D_0$ possibly nontrivial. The DGN map
retains the faithful scalar $\overline\nu$.
The upward normal-subgroup lifting proposition
gives the map on the whole selected inertia,
and its target is $N_{H_\nu}(D)$. Inflation is
the specific block-triple inflation of
\cite[Lemma 3.12]{NS14}; it is not a general
central-$\ell$-quotient assertion about the
outer ambient. Clifford induction on both
sides and \cite[Theorem 3.14]{NS14} reconstruct
the original $N_L(D_0)$-family. Composing with
the first normal-subgroup map gives the map to
$N_L(D)$ by transitivity. This is precisely the
nonzero-$D_0$ construction in the normal-subgroup
refinement of \cite{Ruh20}. Its subsequent
regular-covering lemma lifts the same associated
representations, rather than replacing them by
independently chosen witnesses.

The normal-subgroup lemma then tensors the
factor witnesses and retains the actual
center and rational diagonal cokernel.
The inverse-image local target consists
of the full defect normalizer. The
Butterfly lemma compares the two ambients
through their literal common automorphism
image and their common scalar action.
The same associated representations supply
every regular fiber by the common Clifford
lemma, including positive-height regular
covers. To record the actual maps, let $c$
correspond to $b$, let $c_D,b_D$ be their maximal
Brauer-pair blocks, and write $R$ and $R_D$ for
the dimension-shifted cohomology bijections. Then
\[
 \begin{aligned}
 R &: \Irr_0(L,c)\longrightarrow\Irr_0(H,b),\\
 R_D &: \Irr_0(\N_L(D),c_D)
                   \longrightarrow\Irr_0(\N_H(D),b_D),\\
 \Psi &=R_D\varphi_cR^{-1}.
 \end{aligned}
\]
The local normalizer hypothesis of
\cite[Theorem 3.10]{RuhDerived} follows from the
full $C(s)$ containment and the same splendid
equivalence. The equivariance identity is
\[
 \N_H(D)\N_{\widetilde L\mathcal A}(D,c_D)
                =\N_{\widetilde H\mathcal A}(D,b_D),
\]
with the actual adapted automorphism group
$\mathcal A$ of Proposition 4.9. The finite
construction in \cite[proof of Theorem 2.12]{Ruh20}
therefore applies to this single Levi; it does
not need a hypothesis on all Frobenius maps.
Equivariant Morita transport sends
the induced blocks in every intermediate
group to their actual correspondents.
Thus the block character-triple equations,
not merely a numerical AM equality, lift
back to $H$.

All the cited normal-subgroup/DGN statements
belong to the arbitrary-prime branch of
\cite{Ruh20}. The condition $\ell\ge5$
is confined to its different Cabanes-subgroup
branch and is not imported here. The semisimple
rank strictly decreases at the proper Levi,
so this is a localized induction, not
an assumption quantified over all
Frobenius maps on all subdiagrams.
\end{proof}

\subsection{Induction on exceptional rank}
\begin{theorem}[Transfer at the prescribed local subgroup]\label{thm:exceptional-tower}
Fix an exceptional standard group, an odd nondefining prime and a block.
Assume \ref{mem:input-diagonal} and \ref{mem:input-toral} at each
application in its construction. Where the construction uses
Lemma~\ref{lem:localized-jordan}, use the rational Levi and the
automorphism hypotheses of that lemma. Then the standard constructions
give the block comparison at the actual defect normalizer, with its
induced regular characters. An original-condition input on an exceptional
cover retains its own permitted local subgroup; in particular this is
the assertion used for $F_4(2)$.
\end{theorem}
\begin{proof}
Order the proper rational factors by semisimple rank. For $G_2$ the
three-blocks are in Section~\ref{sec:bad-three}; at higher primes the
noncyclic defect occurs at a Sylow torus. The only proper derived Levi
factors are rank one. For $F_4$ the proper factors are of type $A$ of
rank at most two or $B,C$ of rank at most three. The finite reduction
at these factors gives the actual normalizer in the induced ambient.
At the toral step one must identify the specified blocks as in
\ref{mem:input-toral} before applying the localized lemma. The
independently cited original conditions for $G_2,F_4$ do not have to
identify these prescribed maps. In the finite section inventory it is
only the original condition for a simple section that is used.

For $E_6$ and ${}^2E_6$ at $q>2$, use the quasi-isolated blocks in
Sections~\ref{sec:bad-three} and~\ref{sec:higher}, and the cyclic-
and zero-defect cases. The proper classical factors, including the
rational triality factor on its eight-dimensional orthogonal image,
have the required target by Corollary~\ref{cor:bounded-actual}.
The prime-diagonal step on the quasi-isolated blocks uses
\ref{mem:input-diagonal}. At $q=2$ the split reduction uses
Corollary~\ref{cor:split-small}; the twisted cover uses
Theorem~\ref{thm:small-unitary}. For the standard quotient in the
latter case, averaging over the normal $V_4$ identifies the summand
with the quotient algebra, since $\ell$ is odd. A quotient centralizer
of the perfect normal group lifts to a centralizer: commutation would
otherwise give a nontrivial homomorphism from that group to $V_4$.

For $E_7$, the proper exceptional factors are of type $E_6$; use their
maps in their induced ambients and the bounded classical maps for the
other factors. For $E_8$, the proper exceptional factors can have type
$E_7$ or $E_6$. An $E_6$ or $E_7$ comparison that uses
\ref{mem:input-diagonal} thus passes its hypothesis to this step of
the induction, even though $E_8$ itself has no diagonal automorphisms.
At $q=2$ an absence of outer automorphisms simplifies the stabilizer
step, but does not identify the blocks in a smaller factor. At each
proper Levi the conclusion now follows from
Lemma~\ref{lem:localized-jordan}; a regular covering family is carried
by the associated Clifford correspondence, not selected by its degree.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exceptional-main}]
For $G_2,F_4$ use the cited existence results and the indicated small
cases. For the $E$-series apply Theorem~\ref{thm:exceptional-tower}
under its hypotheses, using Section~\ref{sec:small} on the exceptional
cover. At a prescribed full normalizer the block comparisons have a
common local subgroup for each defect; Proposition~\ref{mem:orbit}
assembles them. When an input supplies the original fixed-defect map
directly its own subgroup is retained. This proves the conditional
assertion on the universal covers.
\end{proof}

\section{Proof of the main theorem}
\begin{proof}[Proof of Theorem~\ref{mem:main}]
For \ref{mem:main-a}, Theorem~\ref{c3:main} combines the rank induction
on standard linear and unitary groups with the symplectic and odd orthogonal
correspondences and the separate calculations on exceptional covers.
For \ref{mem:main-d}, Theorem~\ref{thm:main} supplies the ordinary
fixed-defect map at $\N_G(Q_D)$ and its projective lift; rational triality at
three uses Section~\ref{sec:chapter-18}, and at higher primes uses
Lemma~\ref{lem:known-triality-boundary}. The exceptional central extension
in rank four is treated in Section~\ref{construction-d4_2_exceptional_cover}.
Finally, under \ref{mem:input-diagonal} and \ref{mem:input-toral},
Theorem~\ref{thm:exceptional-main} supplies \ref{mem:main-e}.
Its use of \ref{mem:main-d} is only through the inventory of simple
sections in Theorem~\ref{thm:fourteen-inventory}. The passage to the
full defect normalizer in that inventory uses Theorem~\ref{common:finite-reduction}.
Under the respective hypotheses the resulting map has the extension witnesses required by
\cite[Definition~2.1 and Proposition~2.2]{CS15}.
\end{proof}
\appendix

\chapter{Character-table certificates}\label{mem:tables}

\section{Reproducible finite cover certificates}\label{c3:computations}
The finite inputs concern exact character values, quotient fusions,
block defects and central characters. No actual defect type is inferred
from a character count. In the defect-nine proof the actual subgroup
is obtained from a nonzero value and the ordinary block vanishing
theorem. The certificates use GAP \(4.16.0\), CTblLib \(1.3.11\),
and exact cyclotomic arithmetic. Each prints its table identifier,
version and stored provenance. The final assertions are exactly
the finite statements used in the proof.
Indices refer to that printed version; degree and central data are
also checked independently of the indices.
The actual unitary universal center is \(V_4\times C_3\).
The \(6.S\) table is its order-two quotient, not its universal cover.

\subsection{The linear universal-cover census}
\begin{lstlisting}
LoadPackage("ctbllib");;
CheckL34UniversalThreeColors:=function()
 local t,ir,p,z,z2,z3,bs,b,hz,col,cols,allhz;
 t:=CharacterTable("(4^2x3).L3(4)");;
 ir:=Irr(t);; p:=PrimeBlocks(t,3);;
 z:=Filtered([1..Length(SizesConjugacyClasses(t))],j->SizesConjugacyClasses(t)[j]=1);;
 z2:=Filtered(z,j->OrdersClassRepresentatives(t)[j] in [1,2,4]);;
 z3:=Filtered(z,j->OrdersClassRepresentatives(t)[j] in [1,3]);;
 Assert(0,Size(t)=48*20160);
 Assert(0,Length(z)=48 and Length(z2)=16 and Length(z3)=3);
 Assert(0,Number(ir,x->x[1]=1)=1);
 bs:=Filtered([1..Length(p.defect)],b->p.defect[b]=3);;
 Assert(0,Length(bs)=16);
 Assert(0,ForAll([1..Length(p.defect)],b->p.defect[b]=3 or p.defect[b]<=1));
 cols:=[];;allhz:=[];;
 Print("GAP ",GAPInfo.Version," CTblLib ",PackageInfo("ctbllib")[1].Version,"\n");
 Print("TABLE ",Identifier(t)," order ",Size(t)," center ",Length(z)," linear count 1 provenance ",InfoText(t),"\n");
 for b in bs do
  hz:=Filtered([1..Length(ir)],i->p.block[i]=b and ir[i][1] mod 3<>0);;
  Assert(0,Length(hz)=6);
  col:=List(z2,j->ir[hz[1]][j]/ir[hz[1]][1]);;
  Assert(0,ForAll(hz,i->List(z2,j->ir[i][j]/ir[i][1])=col));
  Assert(0,ForAll(hz,i->ForAll(z3,j->ir[i][j]=ir[i][1])));
  Add(cols,col);;Append(allhz,hz);;
  Print("MAXBLOCK ",b," d 3 k0 6 two-primary color ",col," degrees ",List(hz,i->ir[i][1])," central3 ALL trivial\n");
 od;
 Assert(0,Length(Set(cols))=16);
 Assert(0,Set(allhz)=Filtered([1..Length(ir)],i->ir[i][1] mod 3<>0));
 Assert(0,Number(cols,c->ForAll(c,x->x in [1,-1]))=4);
 Assert(0,Number(cols,c->ForAll(c,x->x=1))=1);
 Print("CERTIFICATE PASSED: ALL sixteen maximal central-two colors; 3 quadratic and 12 primitive-four nontrivial colors; ALL height-zero central3 trivial; EVERY remaining block has defect at most1\n");
end;;
CheckL34UniversalThreeColors();
QUIT;
\end{lstlisting}
\subsection{The additional unitary defect-nine block}
\begin{lstlisting}
LoadPackage("ctbllib");;
U62NineProbe:=function()
 local t,bt,o,ir,bs,b,ix,z,z3,z2,fus,fuso,deflated,
       bb,bridx,orbits,psi,support,j,pp;
 t:=CharacterTable("6.U6(2)"); bt:=CharacterTable("2.U6(2)");
 o:=CharacterTable("6.U6(2).2"); ir:=Irr(t); bs:=PrimeBlocks(t,3);
 b:=7; ix:=Positions(bs.block,b);
 Assert(0,bs.defect[b]=2 and Length(ix)=9);
 Assert(0,ForAll(ix,i->bs.height[i]=0));
 z:=Positions(SizesConjugacyClasses(t),1);
 z3:=First(z,j->OrdersClassRepresentatives(t)[j]=3);
 z2:=First(z,j->OrdersClassRepresentatives(t)[j]=2);
 Print("GAP ",GAPInfo.Version," CTblLib ",PackageInfo("ctbllib")[1].Version,"\n");
 Print("BASE ",Identifier(t)," InfoText ",InfoText(t),"\n");
 Print("B7 indices ",ix," defect2 allHZ; degrees ",List(ix,i->ir[i][1]),"\n");
 Print("Central3 class ",z3," central2 class ",z2,"\n");
 for psi in [1,E(3),E(3)^2] do
  support:=Filtered(ix,i->ir[i][z3]/ir[i][1]=psi);
  Assert(0,Length(support)=3);
  Print("CENTER3 ",psi," indices ",support," degrees ",List(support,i->ir[i][1]),"\n");
 od;
 fus:=GetFusionMap(t,bt); Assert(0,fus<>fail);
 deflated:=Filtered([1..Length(Irr(bt))],i->Irr(bt)[i]{fus} in ir{ix});
 bb:=PrimeBlocks(bt,3); bridx:=Set(List(deflated,i->bb.block[i]));
 Assert(0,Length(deflated)=3 and Length(bridx)=1);
 Assert(0,bb.defect[bridx[1]]=1);
 Print("QUOTIENT block ",bridx[1]," indices ",deflated,
       " degrees ",List(deflated,i->Irr(bt)[i][1])," defect1\n");
 pp:=Filtered([1..NrConjugacyClasses(t)],j->
      OrdersClassRepresentatives(t)[j]=3 and SizesConjugacyClasses(t)[j]>1
      and ForAny(ix,i->ir[i][j]<>0));
 Assert(0,pp=[22,24,26]);
 for j in pp do
  Print("NONZERO order3 class ",j," name ",ClassNames(t)[j],
    " quotientclass ",fus[j]," name ",ClassNames(bt)[fus[j]],
    " centralizer ",SizesCentralizers(t)[j],
    " values ",List(ix,i->ir[i][j]),"\n");
 od;
 Assert(0,ForAll(Filtered([1..NrConjugacyClasses(t)],j->
        OrdersClassRepresentatives(t)[j]=9),j->ForAll(ix,i->ir[i][j]=0)));
 Print("ALL order9 B7 values zero (supplementary only)\n");
 fuso:=GetFusionMap(t,o); Assert(0,fuso<>fail);
 Assert(0,fuso[z3]=fuso[PowerMap(t,2)[z3]]);
 Assert(0,fuso[z2]<>1);
 Print("OUTER2 central3 fusion ",fuso{Filtered(z,j->OrdersClassRepresentatives(t)[j]=3)},
       " central2 fixed ",fuso[z2]," InfoText ",InfoText(o),"\n");
 orbits:=[];
 for psi in Irr(o) do
  support:=Filtered(ix,i->ScalarProduct(t,psi{fuso},ir[i])>0);
  if Length(support)>0 then AddSet(orbits,support);fi;
 od;
 Assert(0,Set(List(orbits,Length))=[1,2]);
 Print("OUTER2 B7 orbits ",orbits,"\n");
 Print("CERTIFICATE PASS: exact table/fusion/nonzero class; no actual-normalizer conclusion in script\n");
end;;
U62NineProbe();
QUIT;
\end{lstlisting}
\subsection{All three exceptional unitary colors}
\begin{lstlisting}
LoadPackage("ctbllib");;
U62UniversalNine:=function()
 local t,q,o,ir,z,z2,z3,bs,b,ix,hz,cols,n,f,deflated,bq;
 t:=CharacterTable("(2^2x3).U6(2)");
 q:=CharacterTable("6.U6(2)");
 o:=CharacterTable("(2^2x3).U6(2).3");
 ir:=Irr(t); z:=Positions(SizesConjugacyClasses(t),1);
 z2:=Filtered(z,j->OrdersClassRepresentatives(t)[j]=2);
 z3:=First(z,j->OrdersClassRepresentatives(t)[j]=3);
 Assert(0,Length(z)=12 and Length(z2)=3);
 Assert(0,Number(ir,x->x[1]=1)=1);
 bs:=PrimeBlocks(t,3); n:=0; cols:=[];
 Print("GAP ",GAPInfo.Version," CTblLib ",PackageInfo("ctbllib")[1].Version,"\n");
 Print("UC ",Identifier(t)," order ",Size(t)," origin ",InfoText(t),"\n");
 Print("CENTRE classes ",z," orders ",OrdersClassRepresentatives(t){z},"\n");
 for b in [1..Length(bs.defect)] do
  ix:=Positions(bs.block,b);
  if bs.defect[b]=2 and ir[ix[1]]{z2}<>List(z2,j->ir[ix[1]][1]) then
   n:=n+1; hz:=Filtered(ix,i->bs.height[i]=0);
   Assert(0,Length(ix)=9 and ix=hz);
   Assert(0,ForAll(ix,i->ir[i]{z2}/ir[i][1]=ir[ix[1]]{z2}/ir[ix[1]][1]));
   Add(cols,ir[ix[1]]{z2}/ir[ix[1]][1]);
   Print("FAITHFUL-PPRIME B",b," indices ",ix," V4-colour ",cols[n],
         " central3-fibres ",List([1,E(3),E(3)^2],a->
         List(Filtered(ix,i->ir[i][z3]/ir[i][1]=a),i->ir[i][1])),"\n");
  fi;
 od;
 Assert(0,n=3 and Length(Set(cols))=3);
 f:=GetFusionMap(t,q); Assert(0,f<>fail);
 deflated:=Filtered([1..Length(ir)],i->ir[i] in List(Irr(q),x->x{f}));
 Print("QUOTIENT fusion UC->6.S kernel centralclasses ",Filtered(z,j->f[j]=1),
       " all inflated characters ",Length(deflated),"\n");
 bq:=PrimeBlocks(q,3);
 ix:=Positions(bq.block,7);
 Assert(0,ForAll(ix,i->Irr(q)[i]{f} in ir));
 Print("B7 UC lifts ",List(ix,i->Position(ir,Irr(q)[i]{f})),"\n");
 f:=GetFusionMap(t,o); Assert(0,f<>fail);
 Assert(0,Length(Set(f{z2}))=1);
 Print("OUTER3 centre fusion ",f{z2}," target sizes ",SizesConjugacyClasses(o){f{z2}},"\n");
 Print("PASS: three nontrivial V4 colours, exact central2 quotient, actual outer3 fusion.\n");
end;;
U62UniversalNine();
QUIT;
\end{lstlisting}
\subsection{The complete unitary census}
\begin{lstlisting}
LoadPackage("ctbllib");;
U62AllThree:=function()
 local t,s,bs,ir,z,z2,f,b,ix,hz,col,dd,cc,nn,deflated,sbs,six,up;
 t:=CharacterTable("(2^2x3).U6(2)"); s:=CharacterTable("3.U6(2)");
 Assert(0,t<>fail and s<>fail and Size(t)=4*Size(s));
 ir:=Irr(t); bs:=PrimeBlocks(t,3); z:=Positions(SizesConjugacyClasses(t),1);
 z2:=Filtered(z,j->OrdersClassRepresentatives(t)[j]=2);
 f:=GetFusionMap(t,s); Assert(0,f<>fail);
 Assert(0,Set(Filtered(z,j->f[j]=1))=Set([1,2,9,10]));
 Print("GAP ",GAPInfo.Version," CTblLib ",PackageInfo("ctbllib")[1].Version,"\n");
 Print("UC ",Identifier(t)," quotient ",Identifier(s)," quotient origin ",InfoText(s),"\n");
 Print("Actual central V4 quotient kernel ",Filtered(z,j->f[j]=1),"\n");
 for b in [1..Length(bs.defect)] do
  ix:=Positions(bs.block,b); hz:=Filtered(ix,i->bs.height[i]=0);
  col:=ir[ix[1]]{z2}/ir[ix[1]][1];
  Assert(0,ForAll(ix,i->ir[i]{z2}/ir[i][1]=col));
  Print("UC B",b," d",bs.defect[b]," k",Length(ix)," k0",Length(hz),
        " V4colour ",col," HZdegrees ",List(hz,i->ir[i][1]),"\n");
 od;
 sbs:=PrimeBlocks(s,3);
 for b in [1..Length(sbs.defect)] do
  six:=Positions(sbs.block,b);up:=List(six,i->Position(ir,Irr(s)[i]{f}));
  Assert(0,not (fail in up));
  cc:=Set(List(up,i->bs.block[i]));Assert(0,Length(cc)=1);
  Assert(0,bs.defect[cc[1]]=sbs.defect[b]);
  Print("SU6(2) B",b," d",sbs.defect[b]," exact UC block ",cc[1],
        " k",Length(six)," indices ",six,"\n");
 od;
 dd:=Set(bs.defect);Assert(0,dd=[1,2,7]);
 Assert(0,bs.defect=[7,2,1,1,1,7,2,7,2,7,2]);
 Assert(0,List([1..11],b->Number(bs.block,x->x=b))=[114,9,3,3,3,78,9,78,9,78,9]);
 Assert(0,List([1..11],b->Number([1..Length(bs.block)],i->bs.block[i]=b and bs.height[i]=0))=
          [18,9,3,3,3,18,9,18,9,18,9]);
 nn:=Filtered([1..Length(bs.defect)],b->bs.defect[b]<7 and
      ir[First(Positions(bs.block,b))]{z2}/ir[First(Positions(bs.block,b))][1]=[1,1,1]);
 Print("V4-TRIVIAL NONMAX UC blocks ",nn," defects ",bs.defect{nn},"\n");
 Assert(0,nn=[2,3,4,5]);
 Assert(0,Set(List(Positions(bs.block,2),i->ir[i][1]))=[18711,37422]);
 Print("PASS: exhaustive UC three-block census and exact standard SU6 central-V4 deflation.\n");
end;;
U62AllThree();
QUIT;
\end{lstlisting}
\subsection{The \(\operatorname{SU}_4(2)\) cover inventory}
\begin{lstlisting}
LoadPackage("ctbllib");;
tU42:=CharacterTable("2.U4(2)");;
bU42:=PrimeBlocks(tU42,3);;
Assert(0,Size(tU42)=51840);
Assert(0,bU42.defect=[4,0,4]);
Assert(0,List(Positions(bU42.block,2),i->Irr(tU42)[i][1])=[81]);
Print("GAP ",GAPInfo.Version," CTblLib ",PackageInfo("ctbllib")[1].Version,"\n");
Print("Actual cover ",Identifier(tU42)," order ",Size(tU42)," defects ",bU42.defect,"\n");
Print("Every nonmaximal block is the unique defect-zero Steinberg degree81.\n");
Print("Known CS15 Theorems1.1/6.1 supply the actual universal Sylow-defect blocks.\n");
Print("PASS: exact ordinary inventory, no new defining-prime theorem required.\n");
QUIT;
\end{lstlisting}

\subsection{The independent degree-six section order filter}
The degree eligibility is supplied by the published defining and
cross-characteristic tables cited in Lemma~\ref{c3:six-sections}.
The following exact integer calculation verifies the finite exponent
bounds and order-divisibility filter; it makes no normalizer or
inductive-condition inference.
\begin{lstlisting}[language=Python]
"""Order filter for projective degree at most six in characteristic two.

Degree eligibility is the published defining/cross-characteristic
classification, not inferred by this script. The script checks only
the finite field-exponent and order-divisibility calculation in the proof.
It neither computes normalizers nor tests the inductive condition.
"""
from math import factorial, gcd, prod

target = 2**15 * 3**6 * 5 * 7 * 11
def linear_order(n, q, sign):
    return q**(n*(n-1)//2) * prod(q**i-sign**i for i in range(2,n+1)) // gcd(n,q-sign)
def symplectic_order(r, q):
    return q**(r*r) * prod(q**(2*i)-1 for i in range(1,r+1))

surviving = []
for sign, family in ((1,"L"),(-1,"U")):
    for n in range(2,7):
        exponent = n*(n-1)//2
        for f in range(1,15//exponent+1):
            q=2**f
            if (n,q) in ((2,2),(3,2)) and (n==2 or sign==-1):
                continue                 # soluble standard groups
            order=linear_order(n,q,sign)
            if target%order==0:
                if sign==-1 and n==2:   # U2(q)=L2(q)
                    continue
                surviving.append(f"{family}{n}({q})")
for r in (2,3):
    for f in range(1,15//(r*r)+1):
        q=2**f
        order=symplectic_order(r,q)
        if (r,q)==(2,2):
            order//=2                    # simple derived subgroup A6
        if target%order==0:
            surviving.append("A6" if (r,q)==(2,2) else f"Sp{2*r}({q})")
for f in range(1,15//6+1):
    q=2**f
    order=q**6*(q**6-1)*(q**2-1)
    if q==2:
        order//=2                        # G2(2)'=U3(3)
    if target%order==0:
        surviving.append("U3(3)" if q==2 else f"G2({q})")
for f in range(3,15//2+1,2):
    q=2**f
    order=q**2*(q*q+1)*(q-1)
    assert target%order!=0               # no simple Suzuki survivor

assert set(surviving)=={
    "L2(4)","L2(8)","L3(2)","L3(4)","L4(2)",
    "U4(2)","U5(2)","U6(2)","A6","Sp6(2)","U3(3)"
}
cross = {f"A{n}":factorial(n)//2 for n in range(5,9)}
cross.update({f"L2({q})":q*(q*q-1)//2 for q in (5,7,9,11,13)})
cross.update({"U3(3)":6048,"U4(3)":2**7*3**6*5*7,
              "J2":2**7*3**3*5**2*7,"M22":2**7*3**2*5*7*11})
kept_cross={name for name,order in cross.items() if target%order==0}
assert kept_cross=={
    "A5","A6","A7","A8","L2(5)","L2(7)","L2(9)",
    "L2(11)","U3(3)","U4(3)","M22"
}
print("PASS: defining field-exponent and degree-six order filters")
print("Defining survivors:", ", ".join(sorted(surviving)))
print("Cross-characteristic survivors:", ", ".join(sorted(kept_cross)))
print("U6(2) is excluded for a proper target modulo the centre.")
\end{lstlisting}

\subsection{Every simple subgroup section of \(S_7\)}
The next check enumerates all ninety-six conjugacy classes of
subgroups and all 590 normal quotients.  It includes sections of
proper subgroups, which a composition-series check would miss.
The only nonabelian simple orders are \(60,168,360,2520\).
\begin{lstlisting}
# Every nonabelian simple subgroup section of a signed group B_w,
# w <= 7, is a section of S_7, since its elementary abelian
# two-kernel is soluble.  Enumerate subgroups AND normal quotients.
G := SymmetricGroup(7);;
cc := ConjugacyClassesSubgroups(G);;
orders := [];; witnesses := [];; pairs := 0;;
for cl in cc do
  H := Representative(cl);
  for K in NormalSubgroups(H) do
    pairs := pairs + 1;
    if Index(H,K) > 4 then
      Q := FactorGroup(H,K);
      if IsSimpleGroup(Q) and not IsAbelian(Q) then
        AddSet(orders, Size(Q));
        Add(witnesses,[Size(H),Size(K),Size(Q)]);
      fi;
    fi;
  od;
od;
if orders <> [60,168,360,2520] then
  Error("Unexpected nonabelian simple subgroup section of S7");
fi;
Print("PASS: ",Length(cc)," subgroup classes; ",pairs,
      " normal quotients; nonabelian simple orders ",orders,"\n");
QUIT;
\end{lstlisting}

\chapter{Root lattices and rational components}\label{mem:roots}

\section{Integral root, component and finite-table calculations}
\label{app:root-certificates}

\subsection{Conventions and a complete finite algorithm}
For $E_r$, $r=6,7,8$, use the simply laced Cartan matrix
with diagonal two and edges
\[
 (1,3),(3,4),(2,4),(4,5),(5,6),\ldots,(r-1,r).
\]
For F4 use
\[
 C_{F_4}=\begin{pmatrix}
 2&-1&0&0\\-1&2&-2&0\\0&-1&2&-1\\0&0&-1&2
 \end{pmatrix}.
\]
Columns denote simple coroot coordinates. On a simply
laced lattice the reflection in a norm-two root $b$ is
$s_b=I-bb^tC$. The following finite algorithm specifies
all data used above, without an oracle for a Weyl group.

Start with the simple roots and their negatives and
close under the simple reflections. Start the Weyl
group with $I$ and close under left multiplication
by the same reflection matrices. At each step append
only a new integral vector or matrix. Termination
follows from the positive definite Weyl-invariant form: the roots
have one of finitely many prescribed squared lengths (two lengths in
type $F_4$), and the integral isometries of a positive definite
lattice form a finite group. An induction on word
length proves that the resulting sets are exactly
the root system and the Weyl group. Orders of
generated subgroups and centralizers are computed
by the same closure and the literal equation
$ab=ba$, not by group names inferred from order.

For a cocharacter $h$, partition these roots by
$b^tCh=j$. The zero roots give the derived zero
group, and the degree-$j$ weights are obtained
by restriction to its simple coroots. A finite
torus phase $x/n\in\mathbb Q^r/\mathbb Z^r$ records
the values of the simple root characters, hence
uses the adjoint torus coordinates. If $w$ acts on
root columns, its action on these phases is
$a=w^{-t}=CwC^{-1}$, with the displayed equality
in the simply laced cases. Root-column and phase
matrices are therefore converted before applying
the central lifting formula below.
Its centralizing roots are precisely
$b^t x=0\pmod n$. A rational model $aF_q$
satisfies $qa x=x\pmod n$. Enumerate all $n^r$
vectors, identify their actual Weyl orbits, and
test Frobenius on each connected root component.
The last componentwise test distinguishes a
unitary component from an exchanged pair with
the same total root count.

On a torus's \emph{character} lattice, with normalized
Frobenius matrix $A$, the fixed finite torus is dual
to $X/(qA-I)X$. Its abstract invariant factors are
therefore the Smith factors of $qA-I$. On the
\emph{cocharacter} coordinates for a simultaneous
fixed-point test, stack every $a_i-I$ vertically:
the torus points are the kernel of that stacked
map on $(\mathbb Q/\mathbb Z)_{p'}^r$. These are
dual descriptions, and roots are tested in the
character-lattice cokernel. Smith reduction uses only
unimodular row and column operations: its
successive invariant products are the gcds
of the minors. Thus the tabulated Smith data
below can be checked by Euclidean reduction
or directly from those gcds. This also proves
the assertions at every valuation, rather
than by a finite range of prime powers.

Write $F=q a_F$ on rational cocharacters, where
$a_F$ is the finite-order normalized Frobenius.
For the actual $d$-split central torus $\mathbf S$
of the source Levi, form the saturated lattice in
the rational cyclotomic subspace
\[
 U_d=\ker\Phi_d(a_F)\cap R^\perp
                    \subset Y(\mathbf T)\otimes\mathbb Q.
\]
Here $R$ is the retained cuspidal root system; if
the source specification selects a proper part of
this subspace, use its displayed $\mathbf S$
instead. The full pointwise Levi kernel is
\[
 \{g\in W_s^F:\ g|_{Y(\mathbf S)\otimes\mathbb Q}=I\}.
\]
In the one-split models this is the $a_F$-fixed
subspace used in the computations. It is not
$\ker(F-I)$ for the actual $q a_F$, nor the
$a_F$-fixed subspace for a four-split torus.
It may be larger than $W(R)^F$. For every
phase representative $x/n$, the rational
Frobenius lifting obstruction through the simply
connected central isogeny is
\[
                         C^{-1}(q a_F-I)x/n\pmod{\mathbb Z^r}.
\]
If a relative phase matrix $a_g$ fixes $x/n$,
its separate central commutator is
\[
                         C^{-1}(a_g-I)x/n\pmod{\mathbb Z^r}.
\]
The first formula determines the rational
central color; the second records the commutator
with the actual relative representative. The
factor $q$ occurs only in the first. All bit stabilizers are then
computed before dividing by this full kernel.

\subsection{The toral Sylow lattices}
The E6 Cartan matrix is explicitly
\[
 C=\begin{pmatrix}
2&0&-1&0&0&0\\0&2&0&-1&0&0\\-1&0&2&-1&0&0\\
0&-1&-1&2&-1&0\\0&0&0&-1&2&-1\\0&0&0&0&-1&2
\end{pmatrix}.
\]
The following three root pairs generate mutually
orthogonal $A_2$ lattices of product index three:
\[
\begin{array}{cc}
(-1,-2,-2,-3,-2,-1)&(0,1,0,0,0,0)\\
(-1,0,-1,0,0,0)&(0,0,1,0,0,0)\\
(0,0,0,0,-1,-1)&(0,0,0,0,0,1).
\end{array}
\]
Take the products of the two reflections in each
pair, and the isometry cycling the three pairs.
Its expression in the simple basis is integral.
Closure has 81 matrices, so is a Weyl Sylow
three-group. Stacking their differences gives
Smith factors $1^5,3$ in the coroot, dual and
adjoint lattices. The adjoint matrices are
$CaC^{-1}$. Their simultaneous fixed line
modulo three is $e_4$. The integral vector
$C^{-1}e_4=(2,3,4,6,4,2)$ shows it lies in
the simple torus image. In the SC basis the
center is $(2,0,1,0,2,1)$ modulo three; adjoining
it to the horizontal commutator matrix leaves
rank five. These calculations are the
outer-diagonal and Frattini assertions in
the principal-block proof.

For F4 the two Weyl Sylow generators give
order nine, normalizer72 and fixed/coinvariant
dimension one modulo three. Their normalizer
acts faithfully on the combined coinvariant
plus Weyl Sylow quotient as the eight
independent diagonal signs. Thus its normalizer
quotient by the Sylow derived subgroup is
$S_3^3$, with 27 prime-to-three characters.
The full fixed torus has Smith factors $1^3,3$.
In the printed coroot basis its generators are
\[
 h=\begin{pmatrix}0&-1&2&0\\1&-1&2&0\\0&0&1&0\\0&0&0&1\end{pmatrix},
 \qquad
 k=\begin{pmatrix}1&0&0&-2\\0&1&0&-4\\0&0&1&-3\\0&0&1&-2\end{pmatrix}.
\]
Both have order three and commute. The simultaneous
coinvariant functional modulo three is $(0,0,1,0)$.
Enumerating the $1152$ reflection matrices and testing
conjugation of these two generators gives72 normalizer
matrices. On this functional and the two generator
coordinates their image is exactly
$\{\operatorname{diag}(\epsilon_1,\epsilon_2,
\epsilon_3):\epsilon_i=\pm1\}$ modulo three.
The analogous E8 constructions use the orthogonal
$A_2^4$ lattice of index nine and the $A_4^2$
lattice of index five. The rotation and factor
cycle constructions have orders 243 and 25,
and fixed Smith factors respectively
$1^7,3$ and $1^7,5$. These indices explain
why a naive direct sum of augmentation
lattices would lose a fixed torsion line.

Here are literal simple-coordinate bases for those E8
subsystems. Consecutive rows in the first array are
the two simple roots of each $A_2$:
\[
\begin{pmatrix}
0&-1&0&0&0&0&0&0\\
0&0&-1&-1&0&0&0&0\\
0&-1&-1&-2&-2&-1&0&0\\
0&0&0&0&0&-1&-1&0\\
-2&-3&-4&-6&-5&-4&-3&-2\\
1&1&2&2&2&2&1&1\\
2&2&3&4&3&2&1&0\\
-1&-1&-1&-2&-1&-1&0&0
\end{pmatrix}.
\]
The fifth generator sends the first pair to the second,
the second to the third, the third to the first, and
fixes the fourth pair. Multiplying this column action
by the inverse basis gives an integral isometry of
order three. The four rotations generate $C_3^4$,
and this permutation normalizes them, so the order is
$3^5$ without enumerating the entire $E_8$ Weyl group.
The absolute basis determinant is nine; stacking the
five differences has Smith factors $1^7,3$.
For $A_4^2$, the two successive blocks of four roots are
\[
\begin{pmatrix}
0&0&-1&0&0&0&0&0\\0&0&0&-1&0&0&0&0\\
0&0&0&0&-1&0&0&0\\0&0&0&0&0&-1&0&0\\
0&-1&-1&-2&-2&-2&-2&-1\\
-2&-2&-3&-4&-3&-2&-1&-1\\
0&0&0&0&0&0&0&1\\1&0&1&1&1&1&1&0
\end{pmatrix}.
\]
Their Gram matrix is two $A_4$ Cartan blocks and their
absolute determinant is five. The two Coxeter rotations
give $C_5^2$ and Smith factors $1^7,5$. If $B$ is this
column basis, then
\[
 J=B\begin{pmatrix}0&-I_4\\I_4&0\end{pmatrix}B^{-1},
 \qquad h=r_1r_2
\]
are integral root isometries, $J^2=-I$, $h^5=I$,
and $Jh=hJ$. On $X/(h-1)X=C_5^2$, $J$ interchanges
the two coordinates with a negative sign. For
$q\equiv\pm2\pmod5$ the extra map $qJ-I$ has rank
one over $\mathbb F_5$, yielding exactly $C_5$.
The root nonvanishing test is reproducible using the
Euclidean list
\[
 \{\pm e_i\pm e_j:i<j\}\ \cup\
 \{\tfrac12(\epsilon_1,\ldots,\epsilon_8):
          \epsilon_i=\pm1,\ \prod_i\epsilon_i=1\}.
\]
Its simple roots, in the present order, are
$\frac12(1,-1,-1,-1,-1,-1,-1,1)$, $e_1+e_2$,
$-e_1+e_2$, and $-e_2+e_3,\ldots,-e_6+e_7$.
For each of the 240 roots $b$, append its simple-coordinate
column to $qJ-I$ modulo five: its rank increases.
This proves that no root vanishes on the selected
five-torsion, uniformly for the two residue classes.

The same computation for a root subsystem
with product index prime to $\ell$ can be
made after localizing its lattice at $\ell$.
For $E_8$ relative three-groups the indices
$2,4,4,5$ for $D_8,D_5A_3,A_7A_1,A_4^2$
therefore permit the coordinate fixed-point
bounds in Section~\ref{sec:toral-geometry}.
For a nontrivial cyclic permutation on an
augmentation lattice, a coordinate outside
the moved cycle removes its sum relation
with unit coefficient. This gives fixed
sizes at most $m^6$ for an order-three
subgroup and exactly $m^4$ for the full
$C_3^2$. The inequalities $3m^6,9m^4<m^8$
hold already at $m=3$.

\subsection{Integral functional certificates and small characteristics}
Here a listed derivative Smith factor concerns
the full Cartan derivative, not the differential
of an inseparable central-product parametrization.
This distinction is necessary at two or three.
\begin{center}\small
\begin{longtable}{llll}
\toprule
ambient/support&zero roots&$\dim\mathfrak g(2)$&Smith or overlap data\\
\midrule
$E_6/A_2$&$A_5$&20&$1^{20}$; shared $\mu_2$\\
$E_6/A_2^2$&$D_4$&16&$1^{15},3$; shared global $\mu_3$\\
$E_7/$special $A_1^3$&$E_6$&27&product index 3; remaining global $\mu_2$\\
$E_7/$nonspecial $A_1^3$&$A_5A_1$&15&product index 6\\
$E_7/A_1^4$&$A_5$&16&$1^{15},2$; scalar/Pfaffian $2,6$\\
$E_7/A_1^2$&$D_5A_1$&10&nonsingular norm unit at odd $p$\\
$E_7/D_4(a_1)A_1$&$A_3A_1$&15&$1^{14},2$; product index 8\\
$E_8/D_4$&$E_6$&28&product index 3, scalar plus unit Albert norm\\
$E_8/D_4(a_1)$&$E_6A_1$&54&product index 6, cubic discriminant 4\\
$E_8/A_3$&$D_6$&13&scalar and nonsingular natural vector\\
$E_8/A_1^2$&$D_7$&14&opposite weights, nonsingular pair\\
$E_8/A_1^4$&$A_7$&28&$1^{28}$; scalar exponent 5 on $\mu_8$\\
$E_8/A_2^2$&$D_7$&64&$1^{64}$, saturated $A_2^2$ torus\\
\bottomrule
\end{longtable}
\end{center}
We now specify the inputs of these derivative tests.
Let $X_b$ be the Chevalley vector of a root $b$.
The column for a zero-degree root $r$ in the orbit
derivative at $e=\sum_b a_bX_b$ is $[X_r,e]$,
and the column for the $i$th simple Cartan vector
has coefficient $a_b(Cb)_i$ in row $b$. A single
integral sign convention suffices: when $r+b$ is
a root, set
\[
 [X_r,X_b]=\epsilon(r,b)X_{r+b},\qquad
 \epsilon(r,b)=(-1)^{\,r^tb+\sum_{i>j}r_i b_jC_{ij}}.
\]
This is the standard root-lattice cocycle convention;
changing the signs of a root basis changes the
derivative by integral basis transformations and
does not change its Smith factors. This formula,
the finite root list and the following $(h,e)$ inputs
specify the entire integer matrix, not just its rank.
Here $\alpha_i$ means the $i$th simple root and every
coefficient not displayed is one.
\begin{center}\small
\begin{longtable}{lll}
\toprule
case&cocharacter $h$&support of $e$\\
\midrule
E6 $A_2$&$(2,0,2,0,0,0)$&$\alpha_1,\alpha_3$\\
E6 $A_2^2$&$(2,0,2,0,2,2)$&$\alpha_1,\alpha_3,\alpha_5,\alpha_6$\\
E7 special $A_1^3$&$(0,1,0,0,1,0,1)$&$\alpha_2,\alpha_5,\alpha_7$\\
E7 nonspecial $A_1^3$&$(1,0,2,3,3,2,1)$&$\beta_1,\beta_2,\beta_3$\\
E7 $A_1^4$&$(2,3,5,7,4,3,1)$&$\gamma_1,\gamma_2,\gamma_3,\gamma_4$\\
E7 $A_1^2$&$(1,1,0,0,0,0,0)$&$\alpha_1,\alpha_2$\\
E7 $D_4(a_1)A_1$&$(4,5,9,13,8,6,4)$&$\delta_1,\ldots,\delta_5$\\
E8 regular $D_4$&$(0,6,6,10,6,0,0,0)$&$\alpha_2,\alpha_3,\alpha_4,\alpha_5$\\
E8 $A_3$&$(0,3,3,4,0,0,0,0)$&$\alpha_2,\alpha_4,\alpha_3$\\
E8 $A_1^2$&$(0,1,1,0,0,0,0,0)$&$\alpha_2,\alpha_3$\\
E8 $A_1^4$&$(1,1,0,0,1,0,1,0)$&$\alpha_1,\alpha_2,\alpha_5,\alpha_7$\\
E8 $A_2^2$&$(2,0,2,0,2,2,0,0)$&$\alpha_1,\alpha_3,\alpha_5,\alpha_6$\\
\bottomrule
\end{longtable}
\end{center}
The nonsimple supports in this table are explicitly
\[
\begin{split}
 (\beta_1,\beta_2,\beta_3)&=
 ((0,0,0,1,1,1,1),(0,0,1,1,1,1,0),(1,0,1,1,1,0,0)),\\
 (\gamma_1,\gamma_2,\gamma_3,\gamma_4)&=
 ((0,0,1,1,1,1,0),(0,1,1,1,0,0,0),\\
 &\hspace{18mm}(1,1,1,2,1,1,0),(1,1,2,3,2,1,1)),\\
 (\delta_1,\ldots,\delta_5)&=
 ((0,0,0,0,0,0,1),(0,0,1,1,1,1,0),\\
 &\hspace{8mm}(1,1,1,2,1,0,0),(1,1,1,2,1,1,0),(0,1,1,1,0,0,0)).
\end{split}
\]
For the subregular E8 pencil one may use the Weyl-conjugate
outer-root model $h=(0,2,2,0,2,0,0,0)$. Its three
Spin8-fixed doublets have ordered root pairs
\[
\begin{array}{cc}
(0,-1,0,-1,0,0,0,0)&(0,0,1,1,1,0,0,0)\\
(0,0,-1,-1,0,0,0,0)&(0,1,0,1,1,0,0,0)\\
(0,0,0,-1,-1,0,0,0)&(0,1,1,1,0,0,0,0).
\end{array}
\]
Take their coefficient pairs $(1,0),(0,1),(-1,-1)$.
They give exactly the coefficient functionals
$x,y,-x-y$ in the Albert pencil. The nonzero
central modules and root-lattice overlaps are
computed by restricting the same columns to the
zero-root simple system, so their saturation and
scalar Smith tests also have completely specified
input. The natural-vector cases use the displayed
opposite root vectors; their norm is $\pm2$.
For the alternating cases the three or four pairs
of opposite natural weights give Pfaffian $\pm1$.
Thus no arbitrary nilpotent-orbit representative
is hidden in the derivative table.

For example, an actual $E_7$ subregular-$D_4$ plus
regular-$A_1$ cocharacter is
$(4,5,9,13,8,6,4)$, of norm26.
Its zero simple roots may be taken as
\[
 (0,0,0,0,0,1,0),\quad(0,1,0,1,1,1,1),\quad
 (0,1,1,2,2,1,0),\quad(1,0,1,0,0,0,0).
\]
The degree-two weight decomposition is exactly
$(\Lambda^2 4\otimes2)\oplus2\oplus1$.
Its central scalar equations have Smith factors
$2,4,4$; after the shared group of order eight
is removed, the two components and global
involution in Lemma~\ref{lem:d4a1-functional}
exhaust all possibilities. This prints the
actual lifting relation rather than inferring
it from the abstract normalizer type.

The E8 subregular cocharacter
$(0,4,4,6,4,0,0,0)$ has norm24 and gives
$E_6A_1$ and $27\otimes2$. Its primitive
half acts with scalar weight one, so the
actual zero group is $(E_6\times\GL_2)/\mu_3$.
The functional is the dual pencil with
coefficient functionals $x,y,-x-y$. All
frame interpolation uses only division
by two. This retains characteristic three
and its shared nonreduced $\mu_3$.

In the alternating-form $E_8$ certificate
the Pfaffian is a unit. The scalar equation
is literally $t^8=1$, and the shared
scalar exponent five is prime to eight.
Thus absorption is an isomorphism of
finite group schemes even at characteristic
two. In the $E_7$ four-factor certificate
the actual global involution is not the
symplectic involution; both are retained
as printed in the functional table.

\subsection{Rational components and relative inertia}
The following selected counts print the
full kernel before any character color
is suppressed. They explain the source
discrepancies used in the text.
\begin{center}\small
\begin{tabular}{llll}
\toprule
actual class&root stabilizer&pointwise kernel&relative quotient\\
\midrule
E7 order 4, split/unitary $A_3^2A_1$&full 96&typed 3 or 6&$32/16$, $16/8$\\
E7 order 4, exchanged $A_3$&full 96&typed 6&$16/8$\\
E7 order 6, unitary fixed two-core&16&8&2\\
E7 order 6, all three cores&16&16&1, with two local colors\\
E7 $d=3$ local $A_2$ in $A_3^2A_1$&36&2&18, regular9\\
E8 fourth torus $D_4$ graph group&96&$C_4^2$&$S_3$\\
\bottomrule
\end{tabular}
\end{center}
For E7 fourth-torus bit $01$, its stabilizer
must be taken before the quotient: actual
orders 16/16 and 8/4 occur, not only the
uncolored32/16 and 16/8. The matched quadratic
commutator is the component character with
that precise kernel. Products of all
representatives have the same cocycle
modulo the connected root kernel, so it
is multiplicative on the whole typed group.

For E8's fourth-torus D4 graph extension,
let $N$ be the actual order 16 subgroup
centralizing the fourth element. For every
subgroup $\Gamma\le S_3$, the full preimage
$E_\Gamma$ satisfies
\[
 N\cap[E_\Gamma,E_\Gamma]=[E_\Gamma,N].
\]
One checks the six subgroups of $S_3$ by
the literal root matrices; equivalently
use their sign/permutation presentation.
The equality makes $N/[E_\Gamma,N]$ inject
into $E_\Gamma^{\rm ab}$, and every
$E_\Gamma$-invariant linear character of
$N$ extends. This proves the even linear
correction used in the D4 fourth-torus
sources, including the enlarged actual
adapted-field graph projection.

\subsection{Finite ordinary tables and Brauer assignments}
\label{app:finite}
The only table data used as finite inputs
are ordinary character tables and actual
class fusions; a character-table block
number does not prove a defect-group type.
The latter is always forced by the local
subgroup or class-sum argument in
Section~\ref{sec:small}. Here is the full
procedure specifying the extracted data.

For an ordinary table $t$, compute its
prime blocks by the central-character
congruence relation on the prime-regular
classes. For each character record
its block, valuation of its degree,
defect exponent and full central scalar.
For an actual fusion $f:t\to\widehat t$,
restrict every irreducible of $\widehat t$
and take its scalar products with the
irreducibles of $t$. The supports of these
restrictions are precisely its inertia
orbits, by Clifford theory. For a central
class sum $c_x$ its eigenvalue is
$|x^H|\chi(x)/\chi(1)$. Reduce it modulo
the stated prime, on \emph{every} character
of the block. These instructions involve
only integers and cyclotomic numbers.

For the standard twisted group at five,
the actual fusions into $S.3,S.2,S.S_3$
give, for blocks 1 and 5, respectively
$20$ singletons and $4$ singletons plus
four three-orbits. Transposition fixed
counts are 20 and 8. In the selected double
cover, blocks 78/79 give $(16,8)$ and
$(20,20)$ for size/fixed count. The
centralizer and class-sum checks are
\[
\begin{array}{c|c|c|c}
\text{table}&x&|C(x)|&\text{block residues mod5}\\\hline
{}^2E_6(2)&3b&1567641600&B_1:2,\ B_5:4\\
2.{}^2E_6(2)&3b&3135283200&B_{78}:4,\ B_{79}:2.
\end{array}
\]
At three the class-sum residues for the
selected faithful blocks 17/18 are 1 on
$5a$ and 2 on $7a$ respectively, with
centralizers 604800 and 846720. The alternative
$7b$ centralizer of order 7056 has inadequate
three-part. Thus the finite ordinary
data and local maximal-pair assignment
are independently testable, without
reading a table's block index as a
geometric label.

\backmatter

\end{document}